\documentclass[11pt,letterpaper]{article}
\usepackage[margin=.89in,headheight=16pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,amsmath,amsthm,amssymb,newtxmath,mathtools,mathrsfs}
\usepackage{graphicx,microtype,booktabs,xcolor,fancyhdr,titlesec,needspace,enumitem,array,adjustbox}
\definecolor{navy}{HTML}{193648}
\definecolor{green}{HTML}{00655B}
\definecolor{muted}{HTML}{4B5F69}
\usepackage[unicode,hypertexnames=false,colorlinks,linkcolor=green,urlcolor=green,citecolor=green,bookmarksnumbered=true]{hyperref}
\usepackage{cite}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=1,depth=3}
\titleformat{\section}{\LARGE\bfseries\color{navy}}{\thesection}{.62em}{}
\titleformat{\subsection}{\large\bfseries\color{green}}{\thesubsection}{.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries\color{navy}}{\thesubsubsection}{.7em}{}
\titlespacing*{\subsection}{0pt}{12pt plus 3pt minus 2pt}{5pt}
\titlespacing*{\subsubsection}{0pt}{10pt plus 3pt minus 2pt}{4pt}
\setlist{leftmargin=1.5em,itemsep=2pt,topsep=2pt,parsep=3pt}
\hypersetup{bookmarksdepth=3}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\DeclareFontFamily{U}{rsfs}{}\DeclareFontShape{U}{rsfs}{m}{n}{<-6>rsfs5 <6-8>rsfs7 <8->rsfs10}{}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\mf}{\mathsf{m}}
\newcommand{\E}{\mathbf E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\cB}{\mathfrak B}
\newcommand{\one}{\mathbf 1}
\newcommand{\rad}{r_{1/2}}
\newcommand{\den}{\mathcal N}
\newcommand{\Jint}{\mathcal W_M}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dist}{{d_{\rm g}}}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Id}{\mathrm I}
\newcommand{\dd}{\mathrm d}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\subhead}[1]{\par\Needspace{5\baselineskip}\medskip{\large\bfseries\color{green}#1}\par\nobreak}
\newsavebox{\mathexpr}
\newlength{\fitleft}
\newcommand{\dsp}[3]{%
\begingroup
\sbox{\mathexpr}{$\displaystyle #3$}%
\setlength{\fitleft}{\linewidth}%
\if\relax\detokenize{#2}\relax\else\addtolength{\fitleft}{-4.8em}\fi
\ifdim\wd\mathexpr>\fitleft
\typeout{Fitted display #1 from \the\wd\mathexpr\space to \the\fitleft}%
\fi
\if\relax\detokenize{#2}\relax
\begin{equation*}\ifdim\wd\mathexpr>\fitleft
\resizebox{\fitleft}{!}{\usebox{\mathexpr}}\else\usebox{\mathexpr}\fi\end{equation*}%
\else
\begin{equation}\label{eq-#1}\ifdim\wd\mathexpr>\fitleft
\resizebox{\fitleft}{!}{\usebox{\mathexpr}}\else\usebox{\mathexpr}\fi\end{equation}%
\fi
\endgroup}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newcommand{\PP}{\mathbb P}

\newcommand{\R}{\mathbb R}
\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\mix}{\mathrm{mix}}

\colorlet{pine}{green}\colorlet{ink}{navy}
\newcommand{\viewport}[1]{\adjustbox{max width=\dimexpr\linewidth-4.4em\relax}{$\displaystyle #1$}}
\hypersetup{pdftitle={The localization scale of the planar Gaussian Anderson model throughout the bulk},pdfauthor={Fan Yang and Jun Yin}}
\begin{document}
\thispagestyle{empty}
\phantomsection\pdfbookmark[0]{Localization throughout the bulk}{mainpage}
\begin{center}
{\small\sffamily\bfseries\color{green} RESEARCH DRAFT \quad \textbullet \quad 14 DECEMBER 2026}\par
\medskip
{\LARGE\bfseries\color{navy} The localization scale of the planar Gaussian\\[4pt]
Anderson model throughout the bulk\par}
\medskip
{\large
\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
\textcolor{navy}{Fan Yang}\footnote{Yau Mathematical Sciences Center, Tsinghua University, and Beijing Institute of Mathematical Sciences and Applications, Beijing, China, \href{mailto:fyangmath@mail.tsinghua.edu.cn}{fyangmath@mail.tsinghua.edu.cn}}%
\qquad
\textcolor{navy}{Jun Yin}\footnote{Department of Mathematics, University of California, Los Angeles, \href{mailto:jyin@math.ucla.edu}{jyin@math.ucla.edu}}\par}
\setcounter{footnote}{0}
\medskip
\end{center}

\begin{abstract}
We study the smallest radius of a square containing half the mass of
an eigenstate of the two-dimensional Anderson model with independent
real Gaussian site potentials of variance $\lambda^2$. We propose a
two-sided bound uniform on compact subsets of the free band $(-4,4)$.
With $M=\lambda^{-2}$, the logarithm of the typical radius at energy
$E$ has order
\[
 K_E=\frac{M}{1+\log_+(1/(|E|+M^{-1}))}.
\]
We count states in windows of width comparable to $K_E^{-1}$, both on
large periodic squares and by density on the plane. The exceptional
fraction is exponentially small in $K_E$. At the band center the scale
of the logarithm is $M/\log M$, compared with $M$ at fixed nonzero
energies. We normalize a diagonal Gaussian evolution by the free
density at the initial spectral width. A common return estimate gives
both a local spectral bound and the starting energy for a scattering
argument. It uses long lists of sites near the saddle level and short
paths throughout the remaining bulk. In both cases we control the
ranks of local corrections over successive returns to the original
Gaussian sample.
\end{abstract}
\begin{center}
\end{center}

\section{Introduction}\label{sec:introduction}
How far must one go to find half the mass of a typical eigenfunction
at weak disorder? The answer depends on where in the band we look.
For the square lattice, the zero level of the free dispersion passes
through saddle points. The resulting singularity affects the spectral
width at which the disorder is first resolved. It also changes the
spatial energy from which the decay estimate starts. Our goal is to
measure both effects on the same eigenstates, with constants uniform
even for energies tending to zero with the disorder.

\paragraph{Background.}
In his seminal paper, Anderson~\cite{Anderson} introduced a tight-binding model for electron transport in disordered media and showed that a random potential can suppress transport even when electrons can hop between neighboring lattice sites. One of the simplest versions of his model is the random Schr\"odinger operator (RSO) \(H=-\Delta+\lambda V\) on \(\mathbb Z^d\), where \(\Delta\) is the graph Laplacian, \(V\) is a diagonal potential with i.i.d.\ entries, and \(\lambda>0\) is the disorder strength. Early work on disordered chains related transport to the spatial decay of individual eigenstates~\cite{mott1961theory,Borland1963TheNature,ishii1973localization}. The scaling theory of Abrahams, Anderson, Licciardello, and Ramakrishnan~\cite{AALR} predicts that in dimensions one and two, eigenstates remain localized even at arbitrarily weak disorder. At a regular bulk energy, the characteristic length \(\ell\) of this spatial decay, called the \emph{localization length}, is predicted to satisfy \(\ell\asymp\lambda^{-2}\) in one dimension (1D) and \(\log\ell\asymp\lambda^{-2}\) in two dimensions (2D) as \(\lambda\to0\). In dimensions \(d\ge3\), an Anderson transition is expected: at weak disorder, bulk states are expected to be delocalized and states near the spectral edges are localized; at sufficiently strong disorder, localization is expected throughout the spectrum. For accounts of the physical and mathematical theory of Anderson localization, see~\cite{EM,Kirsch2007,Aizenman_book,LifshitsGredeskulPastur1988,LeeRamakrishnan1985}.

In 1D, Anderson localization has long been established both in the continuum and on the lattice~\cite{GMP,KunzSou,Carmona1982_Duke}, and also extends to singular distributions of the random potential~\cite{Carmona1987,Damanik2002}. More recently, large deviation estimates for transfer matrices have yielded simpler proofs of localization for the 1D lattice model~\cite{BucajEtAl2019,JitomirskayaZhu2019}. In higher dimensions, the multiscale analysis introduced by Fr\"ohlich and Spencer~\cite{FS} led to the first proofs of localization at large disorder and near spectral edges~\cite{FMSS,DLS}. Von Dreifus and Klein~\cite{vonDreifusKlein1989} later streamlined the multiscale argument for the lattice model. For continuum operators with Anderson-type disorder, Barbaroux, Combes, and Hislop~\cite{BarbarouxCombesHislop1997} used multiscale analysis to prove localization near the edges of spectral gaps. 
Aizenman and Molchanov~\cite{AM} introduced the fractional moment method and proved that fractional moments of the Green function decay exponentially. Subsequent work used this method to obtain bounds at weak disorder~\cite{A94}, derive finite-volume criteria for localization~\cite{ASFH}, and establish localization for continuum models~\cite{AENSS}. 
Using multiscale analysis, Germinet and De Bi\`evre~\cite{GerminetDeBievre1998} established dynamical localization for both lattice and continuum models. Germinet and Klein~\cite{GerminetKlein2001} subsequently developed a bootstrap multiscale analysis that yields strong dynamical localization. Other crucial tools developed in the theory include the Combes--Thomas estimate~\cite{CT}, rank-one perturbation theory and spectral averaging~\cite{SW86,JaksicLast2000,Marx2011}, and a multiscale analysis based on finite-volume eigenfunctions~\cite{ElgartKlein2019}. 
For continuum models with Bernoulli disorder, Bourgain and Kenig combined quantitative unique continuation with multiscale analysis to prove localization near the spectral edge~\cite{Bourgain2005}. Related work treated large Bernoulli disorder~\cite{Bourgain2005Bernoulli} and more general singular site distributions~\cite{AizenmanEtAl2009Bernoulli,Germinet2013}. On the lattice, early work of Bourgain treated operators with Bernoulli randomness~\cite{Bourgain2004Bernoulli}. Discrete unique continuation estimates later led to proofs of edge localization in two, three, and higher dimensions~\cite{DS,LiZhang2019,LiLiuZhang2026,Li2022LargeDisorder}. With the results in dimensions two and three, Rangamani and Zhu~\cite{RangamaniZhu2025} deduced strong dynamical localization near the lower spectral edge. Related localization results cover Anderson--Bernoulli models with long-range hopping~\cite{LiuShiZhang2025Alloy,LiuShiZhang2026LongRange} or hierarchical disorder~\cite{LiuShiZhang2026Hierarchical}, as well as Anderson models with nonstationary potentials~\cite{Hurtado,Hurtado2026ThreeDimensions}. 
For the Anderson model on an infinite strip, Bourgain~\cite{Bourgain2013Strip} bounded the Lyapunov exponents from below in terms of the strip width, and Binder, Goldstein, and Voda~\cite{BinderGoldsteinVoda2015} obtained a width-dependent upper bound on the localization length. For accounts of the mathematical theory of localization and further references, see~\cite{Kirsch2007,CarLa1990,PasturFigotin1992,Aizenman_book,Stollmann2001,Stolz2011}. 

Compared with localization, delocalization in Anderson models is less understood. Much of the theory concerns the Bethe lattice, an infinite regular tree. Since removing a site separates the tree into independent branches, the Green functions on the rooted branches satisfy an exact recursion that makes an exact self-consistent calculation possible~\cite{AbouChacra1973,AbouChacraThouless1974}. Subsequent work in physics analyzed the localization transition~\cite{MirlinFyodorov1991Bethe} and developed a weak-disorder expansion~\cite{MillerDerrida1994}. Klein proved that, on each compact interval in the interior of the free band, the spectrum is purely absolutely continuous at sufficiently weak disorder~\cite{Klein1994,Klein1998}, and established ballistic spreading of wave packets in this regime~\cite{Klein1996Spreading}. Further proofs and extensions of absolute continuity on trees appear in~\cite{ASW2006,FroeseHaslerSpitzer2007,FroeseHaslerSpitzer2009,ArrasBordenave2023,JLW2026,JaksicLast2026Bethe}. Aizenman and Warzel showed that resonances between distant sites can produce extended states beyond the free band~\cite{Bethe_PRL,aizenman2013resonant,AizenmanWarzel2011Bounded}, and proved ballistic lower bounds on wave-packet spreading in the absolutely continuous regime~\cite{AizenmanWarzel2012Ballistic}. Drogin and Smart~\cite{DS2025} extended the weak-disorder delocalization estimates across the edges of the free band. Bapst~\cite{Bapst2014} studied the transition as the degree tends to infinity. For sufficiently large degree and a class of unbounded site potentials, Aggarwal and Lopatto~\cite{Bethe-Anderson} proved that finitely many mobility edges separate intervals of absolutely continuous spectrum from intervals of pure point spectrum. For reviews of the Bethe lattice model, see~\cite{Warzel2013Bethe,PascazioScardicchioTarzia2023}.
For sequences of finite graphs with a tree as their local limit, Anantharaman and Sabri~\cite{AnantharamanSabri2017,AnantharamanSabri2019} showed how bounds on the Green function of the limiting tree yield quantum ergodicity on the finite graphs under certain expansion assumptions. For random regular graphs of sufficiently large degree with Gaussian disorder, Liu and Lopatto~\cite{LiuLopatto2026Mobility} identified two mobility edges separating a delocalized central interval from the localized spectral tails.

On Euclidean lattices, an early rigorous result on delocalization was obtained by Bourgain~\cite{Bourgain2002Random}, who established the existence of absolutely continuous spectrum for Anderson-type models on $\mathbb Z^2$ with decaying random potentials. For the standard Anderson model with spatially homogeneous disorder, establishing delocalization is considerably more challenging. In the weak-disorder regime, polynomial lower bounds in $\lambda^{-1}$ on the localization length were obtained in~\cite{SSW,Chen}. Black, Drogin, and Hern\'andez~\cite{Black:2025CMP} used tail bounds for the Dyson series to establish delocalization estimates for approximate eigenfunctions. Substantial progress has also been made in understanding quantum transport at weak disorder. On the kinetic time scale $t\asymp\lambda^{-2}$, Spohn~\cite{Spohn1977Transport} derived a transport equation for electrons scattered by random impurities, and Erd{\H o}s and Yau~\cite{EY} derived the linear Boltzmann equation for the averaged Wigner distribution of the continuum random Schr\"odinger evolution. Going beyond the kinetic time scale, Erd{\H o}s, Salmhofer, and Yau~\cite{ESY} established quantum diffusion on $\mathbb Z^d$ for $d\ge3$ by proving that the appropriately rescaled averaged Wigner distribution converges to a solution of the heat equation as $\lambda\to0$. Analogous results were established in the continuum for $d\ge3$~\cite{ESY2008,ESY2007Recollisions} and, more recently, in 2D by Hern\'andez~\cite{Her}. For the Anderson model with Gaussian disorder on $\mathbb Z^d$, $d\ge2$, Black, Drogin, and Hern\'andez~\cite{BDH} recently developed a self-consistent approach based on resolvent equations, establishing quantum diffusion on longer time scales and obtaining improved lower bounds on the localization length.

Alongside the infinite-volume Anderson model, considerable attention has been devoted to its finite-volume counterpart, obtained by restricting the operator to a finite box with Dirichlet or periodic boundary conditions. In the localized regime, eigenvectors are concentrated in small regions of the box, whereas in the delocalized regime, they spread throughout the system. In particular, even in dimensions one and two, delocalization is expected to occur at weak disorder when the side length of the box is much smaller than the predicted localization length. In the delocalized regime, the mass of each bulk eigenvector is expected to be approximately uniformly distributed across the box, a property known as quantum unique ergodicity, while neighboring eigenvalues are expected to exhibit level repulsion on the scale of the mean level spacing. More precisely, the local eigenvalue statistics in the bulk are conjectured to coincide with those of the Gaussian orthogonal ensemble (GOE)~\cite{Efetov1982Metallic,ShklovskiiEtAl1993}. Conversely, in the localized regime, eigenvectors with well-separated localization centers are influenced by essentially independent regions of the random potential, leading to the prediction of Poisson eigenvalue statistics. Molchanov~\cite{Molchanov1981} first established Poisson statistics for a 1D continuum RSO. For the lattice Anderson model, Wegner~\cite{Wegner} obtained an upper bound on the expected number of eigenvalues in a short interval. Minami~\cite{Minami} subsequently established a bound on the probability of finding two or more eigenvalues in such an interval and proved the Poisson limit in the localized regime in arbitrary dimensions. Higher-order estimates for eigenvalue counts were later obtained in~\cite{AizenmanWarzel2009Levels}.

For uniform disorder, the scattering approach in \cite{OpenAI} gives
localization at fixed positive strength in dimension two. Related
work addresses absolute continuity in higher dimensions
\cite{OpenAI2026AbsolutelyContinuous} and bulk statistics on random
regular graphs \cite{OpenAI2026RegularGraphDisorder}. Our question
concerns the dependence of the scale on Gaussian disorder and energy.
\paragraph{Why the center changes the scale.}
The dispersion on the rotated frequency torus is $4\cos u\cos v$.
At its zero level two families of lines meet. Write $M=\lambda^{-2}$. The density diverges
logarithmically, while the density weighted by the square of a velocity
component stays bounded. The imaginary part $Y$ of the free solution
is therefore of order $\log M$. At the first time the squared spatial
displacement has order at most $1/(Y\eta^2)$, where $\eta=Y/\mathfrak m$
and $\mathfrak m\sim M$. In units where the imaginary diagonal starts at
one, the initial variance is $Y\eta$. Multiplying gives
$(Y\eta)/(Y\eta^2)=1/\eta=K=\mathfrak m/Y$ as an upper scale
for the transmission energy.
The challenge is to retain it through two random constructions.

\section{Main results}\label{sec:intro}
On $\Lambda=\Z^2$ or the periodic square $\T_l=(\Z/l\Z)^2$ let
\begin{equation}\label{eq:model}
 (H\psi)(x)=\sum_{|z|_1=1}\psi(x+z)+t_x\psi(x),\qquad
 t_x=\lambda v_x,\qquad v_x\overset{\mathrm{iid}}{\sim}N(0,1).
\end{equation}
The hopping has strength one. Write $H_l$ on a torus and $H_\infty$ on
the plane. We write $A$ for the hopping operator and take
$0<\lambda<1$, $M=\lambda^{-2}$.
Use the max distance $d$, with periodic representatives on $\T_l$.
The graph distance $d_{\rm g}$ satisfies $d\le d_{\rm g}\le2d$.
For a unit vector define its closed half-mass radius by
\begin{equation}\label{eq:radius}
 \rad(\psi)=\min\Big\{r\in\Z_{\ge0}:\ 
       \exists z\in\Lambda,\quad \sum_{y:\,d(y,z)\le r}|\psi(y)|^2
                        \ge \tfrac12\Big\}.
\end{equation}
The center can be chosen after observing the entire state. A decay
estimate with an uncontrolled prefactor need not bound this radius.

\subsection{Counting states}
For any energy interval $I$, on $\T_l$ write $(E_j,\psi_j)$ for the normalized eigenpairs. For a Borel
set $B\subset[0,\infty)$ put
\[
 n_I(B)=\#\{j:E_j\in I,\ \rad(\psi_j)\in B\},\qquad
 \den_{\T_l}(B)=l^{-2}\E n_I(B).
\]
On the plane count eigenstates with first point of maximum modulus, in
lexicographic order, at the origin, and set $\den_{\Z^2}(B)$ equal to
the expectation of this count subject to the same restrictions on $E_j$
and $\rad$. This convention counts every translate with its correct
density. It does not constrain the center in \eqref{eq:radius}.
Write $n_I$ and $\den_\Lambda$ for the totals without a radius restriction,
and $\mu_{yx}(J)=\langle\delta_y,\one_J(H)\delta_x\rangle$.

\subsection{The two tails throughout the bulk}
Fix $0<\kappa<4$ and set $I_\kappa=[-4+\kappa,4-\kappa]$.
Write $\log_+ t=\max\{\log t,0\}$ for $t>0$. For real $v$ define
\begin{equation}\label{bulk:scale}
 h(v)=1+\log_+\frac{1}{|v|+M^{-1}},\qquad
 K_v=\frac M{h(v)},\qquad I_E=E+[-a,a]/K_E .
\end{equation}
Here $a>0$ is fixed. In $I_E$ write $n,n_s,n_>$ for the torus counts
of all states and of states satisfying, respectively,
\begin{equation}\label{bulk:tests}
  \rad(\psi_v)\le e^{c_-K_v},\qquad
  \rad(\psi_v)>e^{C_+K_v}.
\end{equation}
Each test uses the eigenvalue $v$ of the state. Use
$\mathcal N,\mathcal N_s,\mathcal N_>$ for the three corresponding
densities on either space. Equivalently these are the expected masses
at the origin, summing $|\psi_v(0)|^2$ over the indicated states.

\begin{theorem}[Bulk localization scale]\label{thm:bulk}
Fix $\kappa,a$ as above and $B>0$. There are constants
$0<c_-<C_+$ and $c,C,C_0>0$ such that for all sufficiently large $M$
the following assertions hold.

\smallskip
\emph{State counts.} Uniformly for $E\in I_\kappa$, on the plane and
on all tori of side $l\ge e^{B K_E}$,
\begin{equation}\label{bulk:counts}
 \boxed{\displaystyle
 \mathcal N\asymp\frac{h(E)^2}{M},\qquad
 \frac{\mathcal N_s}{\mathcal N}\le C e^{-cK_E},\qquad
 \frac{\mathcal N_>}{\mathcal N}\le C\exp\{-\exp(cK_E)\}.}
\end{equation}
On these tori the same two bounds hold for
$\E[n_s/(n\vee1)]$ and $\E[n_>/(n\vee1)]$, respectively.

\smallskip
\emph{Decay.} Write $R(v)=\exp(C_0K_v)$. For every deterministic
$v\in I_\kappa$ and every torus,
\begin{equation}\label{bulk:fractional}
 \E |(H_l-v)^{-1}_{yx}|^{1/2}
    \le C M^{1/4} \exp\{-c\,d(x,y)/R(v)\}.
\end{equation}
On the plane and every torus, for every Borel set $J\subset I_\kappa$,
\begin{equation}\label{bulk:variation}
 \E\sup_{t\in\mathbb R}
  |\langle\delta_y,e^{-\ii tH}\one_J(H)\delta_x\rangle|
 \le \E|\mu_{yx}|(J)
 \le C\sqrt M\int_J e^{-c\,d(x,y)/R(v)}\,\dd v .
\end{equation}
Almost surely the spectrum in $I_\kappa$ is pure point with simple
eigenvalues and exponentially decaying eigenfunctions.
\end{theorem}

Here $|\mu|$ denotes total variation. Constants may depend on
$\kappa,a,B$. A statement uniform in $E$ applies to every deterministic
choice $E=E(M)$ with the same constants. In particular, the radius
statement at zero samples a window of width comparable to
$(1+\log M)/M$. The Green function estimate applies at zero itself.
For $E=1/\log M$ the logarithm of the radius has order
$M/\log\log M$. No assertion concerns the limiting coefficient of
$K_E$ or uniformity as $\kappa\downarrow0$.

\paragraph{Fixed intervals crossing zero.}
The same state-dependent tests apply to any fixed interval
$J\subset I_\kappa$ of positive length on the plane and for
$l\ge e^{BM}$. The densities of the two exceptional sets divided
by the total density are at most $C_J e^{-c K_0}$ and
$C_J\exp\{-\exp(cK_0)\}$, respectively. Indeed $K_0\le K_v\le M$.
Cover $J$ by $O_J(M)$ windows centered in $J$, and use
\eqref{bulk:counts} on each. Inside a closed subinterval away from
zero one can pack $\gtrsim_J M$ disjoint windows, each contributing
$\gtrsim_J M^{-1}$ to the density. For the expected fractions on the
torus, bound each exceptional count divided by $n_J\vee1$ by the
sum of the corresponding window fractions for windows contained
in $J$. Such a cover exists with the same cardinality. Indeed the
two end windows can have endpoints exactly at the ends of $J$ by
continuity of $E\mapsto E\pm a/K_E$, and the intervening centers
can be spaced at most $a/M$ apart.

\paragraph{The regular scale.}
On a fixed closed interval $I\Subset(-4,0)$ or $I\Subset(0,4)$
of positive length one has $K_v\asymp_I M$. The same covering
argument, now with a lower bound $c_I M$ for every $K_v$, gives
constants $a_I,b_I,C_I>0$ such that, for
$\Jint=(e^{b_I M},e^{C_I M}]$,
\begin{equation}\label{eq:joint}
 \den_\Lambda\gtrsim_I 1,\qquad
 \frac{\den_\Lambda(\Jint^c)}{\den_\Lambda}\le C_I e^{-a_I M},
 \qquad \E\frac{n_I(\Jint^c)}{n_I\vee1}\le C_I e^{-a_I M}.
\end{equation}
The last estimate concerns tori. Here any fixed lower bound
$l\ge e^{BM}$ with $B>0$ suffices, with constants also depending
on $B$. In the regular estimates below, $I$ will always denote
such a fixed interval.

\subsection{The scale and the methods}

\paragraph{The weak-disorder question.}
The lattice Hamiltonian goes back to Anderson \cite{Anderson}.
The scaling argument of Abrahams, Anderson, Licciardello and Ramakrishnan
\cite{AALR} singles out dimension two. A small logarithmic correction to
the conductance can become comparable with its initial value. In the
orthogonal symmetry class the predicted logarithmic length is of the
order of the bare conductance, which in the weak-scattering picture in
the regular bulk is of order $\lambda^{-2}$. For the physical argument
see \cite{EM} and the two-dimensional formula in
\cite[(1.50)]{WV}. Neither the definition of a length by a diffusion
coefficient nor this identification of conductance is needed in
\eqref{eq:joint}. We count individual states by a fixed fraction of
their mass.

For the Gaussian Anderson model, Black, Drogin and Hern\'andez
\cite[Theorems~1.1 and 1.3]{BDH} obtain diffusion estimates and a
polynomial lower scale for most bulk eigenfunctions in dimension two.
In their eigenfunction theorem the torus has side
$\lceil\lambda^{-100}\rceil$ and the localization test asks whether
a ball captures almost all the mass. The threshold in \eqref{eq:radius}
also detects a concentrated core with a diffuse remainder.
Our point of contact with their argument is the control of local
spectral projections by a resolvent. We will need that control in a
box with arbitrary exterior data and at exponentially small width.

\paragraph{Resolvent evolution.}
The study of spatial resolvent profiles for band matrices includes
the $T$-equation of Erd\H{o}s, Knowles, Yau and Yin \cite{EKYY}.
For stochastic resolvent flows in one-dimensional band models see
Dubova and Yang \cite{DY} and Yau and Yin \cite{YY}, and for the
zigzag strategy see Erd\H{o}s and Riabov \cite{ER}. In two dimensions
the work of Dubova, Yang, Yau and Yin \cite{DYYY} was followed by
the exponential lower bounds of Lai and Yang \cite{LY}.
Related questions for block Schr\"odinger operators are studied
by Truong, Yang and Yin \cite{TYY} and Fu \cite{Fu}.
The random variables in \eqref{eq:model} supply just one real noise
direction at each site. Section~\ref{sec:preparation} sets up an
implicit spectral parameter at every site and follows the evolving
measure with respect to which the squared resolvent is stochastic.
The main difficulty is to control many exceptional regions and
still recover the original Gaussian law at the time of observation.

\paragraph{Upper bounds and decay.}
The fractional-moment
method of Aizenman and Molchanov \cite{AM} provides an alternative way
to extract decay. Its finite-volume formulation \cite{ASFH} explains
why it is useful to make a resolvent small across a single annulus.

Our construction of such an annulus follows the scattering method of
\cite[\S\S3--10]{OpenAI} for uniform disorder. In particular we use
its resonant cells, random closures and comparison by probes.
For Gaussian-smoothed disorder, Barez \cite[Theorem~1]{Barez} proves
exponential decay of the expected total variation on the entire
spectrum for each fixed law. The Gaussian model is obtained by
setting the bounded summand to zero. In \cite[\S\S4.3 and 4.5]{Barez}
the comparison uses vanishing of a limiting energy. To keep track
of the disorder dependence we estimate the time needed for a
prescribed drop in energy on a single torus. The bound for this
time and the side of that torus enter \eqref{bulk:variation} directly.

\subsection{One return estimate for both tails}\label{sec:map}
The two tails require different observations of the same process. To
exclude a small radius we need a bound on the mass of a narrow spectral
interval at a site. To exclude a large radius we need decay of a
fractional moment at a fixed energy. In both problems we first run the
diagonal noise on a periodic square and restore the original sample
well before the observation. Proposition~\ref{prop:sharp} gives this
common step. Here is how its parameters are chosen.

\paragraph{The energy and the variance.}
Write $u$ for the test energy and $E$ for the center specifying the
volume. Put $D=M^{.0001}$ and $\Lambda=\log M$. Choose an area $V_*$
with $\log V_*=128P+O(\Lambda)$ as in \eqref{sharp:volumes}, then
give the Brownian motion total time $\mathfrak m^{-1}=M^{-1}+\eta_f$.
The entries in the last row are in the original units, before
rescaling the matrix.
\begin{center}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}lll@{}}
\toprule
 & Spectral mass & Transmission\\
\midrule
Test energies & $u\in I_E$ & $u=E$\\
Volume parameter $P$ & $bK_E$ & $MD^{-.00005}$\\
Excess variance $\eta_f$ & $V_*^{-3/4}$ & $e^{-128P}$\\
Unused variance at observation & $\eta_f$ & $\eta_f+r$, \quad $r=e^{-P/\Lambda}$\\
\bottomrule
\end{tabular}
\end{center}
Thus the matrix at the spectral observation already has the physical
law. In the transmission experiment its diagonal variance is
$M^{-1}-r$. The sites of the contacts can be marked using the history
through this observation and independent random variables. A fresh
Gaussian of variance $r$ is still available to complete the law.

Let $Y$ be the imaginary part of the free diagonal solution at the
initial width. The estimates on the free dispersion give
$Y\asymp_\kappa h(u)$, with $h$ as in \eqref{bulk:scale}.
Multiplying the centered matrix by $Y$ normalizes the imaginary
part to one. In the translated time of \eqref{intro:units} the
remaining variance $\beta$ and the spatial length $\ell$ satisfy
\[
  \beta\ell^2=K,\qquad K=\mathfrak m/Y\asymp_{\kappa,a}K_E .
\]
The same $K$ limits the logarithm of the area on which one can
control the field and bounds the initial energy of transmission.
For the first use we choose $b$ small after fixing the constants of
the evolution. For the second use $P/K\to0$ uniformly.

\paragraph{Why there are two local estimates.}
Early in the evolution a local comparison can require changing the
noise on a small region. To undo the changes we group the remaining
regions into separated components at each return. A failed test
produces a vector that is large on a set of sites. Independent
diagonal increments on this set give a probability bound if enough
real directions survive the rank of the correction. The required
number of directions depends on the free level.

For $D^{-.003}/2\le |u|\le4-\kappa/2$ we use one short path advancing
at each step in a coordinate direction. The estimate that permits
such a path comes from a single arc of the free level with uniform
control of its tangent. It applies through the transition to every
fixed regular energy. For $|u|\le3D^{-.003}$ we instead propagate
along the nearly characteristic diagonals and use longer lists of
sites. The two estimates overlap. At zero the initial fourth
moment has only a logarithmic gain by \eqref{ts:flat}. The example
following \eqref{low:M:6} shows that even at the first correction
a discrepancy of vanishing cost can leave a nonzero rank. Both
types of sites enter the same joint
probability bound in Lemma~\ref{re:joint}. Larger surviving components
are tested in successive rounds. The gain from a new perturbation is
measured against the directions already lost in earlier mergers.
Sections~\ref{startI} and~\ref{startK} check the two schedules.
In each case the last return is early enough to leave both observations
available. Section~\ref{sec:volumerange} records how the path argument
also gives spectral bounds on smaller regular volumes.

\paragraph{From the observations to the two tails.}
At the spectral observation, restriction to a periodic square controls
the mass of each eigenfunction at every site outside a set of small
density. A ball witnessing a small radius must then put a fixed mass
on this set, giving \eqref{win:smallmass} by translation invariance.
For transmission we start with the energy bound \eqref{intro:budget}
and close the contacts at random times. For current energy bound $H$
the principal cost of a halving in \eqref{eq:FA6} is
$O(\sqrt{KH}(1+\log_+(K/H)))$ dyadic scales. Testing several lower
radii against one upper radius allows its variation to be charged
once. Summation from $H=O(K)$ costs $O(K)$ scales. Comparison on an
annulus then gives \eqref{intro:main}, and the estimate for large
radii follows in \eqref{win:largemass}. To divide both counts by
the mass of the window, Section~\ref{win:mass} uses the beginning of
the same evolution and two widths of the Poisson kernel.

\clearpage
\phantomsection\label{toc}\pdfbookmark[1]{Contents}{contents}
\begingroup
\small\setlength{\parskip}{0pt}\setlength{\baselineskip}{10.5pt}
\makeatletter
\renewcommand*\l@section[2]{\par\addvspace{.50em}\noindent
 \begingroup\bfseries\setlength{\@tempdima}{1.85em}%
 \leftskip=\@tempdima\rightskip=2em\parfillskip=-\rightskip
 \hskip-\leftskip #1\nobreak\hfill\nobreak\makebox[2em][r]{#2}\par\endgroup}
\makeatother
\tableofcontents
\endgroup
\par\medskip

\clearpage
\phantomsection\addcontentsline{toc}{part}{I. Spectral estimates and Gaussian evolution}
{\small\sffamily\bfseries\color{green}\MakeUppercase{I. Spectral estimates and Gaussian evolution}\par}
\section{Spectral averaging and counting by mass}\label{sec:spectral}
We first reduce the spectral assertions of Theorem~\ref{thm:bulk}
to the fractional moment estimate \eqref{bulk:fractional}.
In this section alone $I$ can be any compact subinterval of
$(-4,4)$, including one containing zero. The reduction applies
also with a Borel restriction inside $I$.

\subsection{Averaging at one endpoint}
Write $G(z)=(H-z)^{-1}$, $P_e=\one_{\{e\}}(H)$ and $m_e(x)=P_e(x,x)$.
Couple $H_l$ to the plane on centered squares, extending it by zero.
Finitely supported vectors form a core for the diagonal operator and
hence for its bounded adjacency perturbation. On that core $H_l$ and
$H_\infty$ eventually agree. Testing the resolvents at $\pm i$ on the
dense images of the core under $H_\infty\mp i$ gives strong resolvent
convergence. Thus $f(H_l)\to f(H_\infty)$ strongly for $f\in C_0(\mathbb R)$
by Stone--Weierstrass. This also holds with one site deleted. In particular
all spectral measures are measurable kernels by continuous testing, and
$m_e(x)=\lim_{\epsilon\downarrow0}\epsilon\Im G_{xx}(e+i\epsilon)$ is
jointly measurable in the sample and $e$.

Condition on all potentials except $t_x$, with density $\rho_\lambda$
and conditional expectation $\E_x$. Write $h_x$ for the hopping column
off $x$, $a_x$ for the deterministic diagonal at $x$ and $H^{(x)}$ for
the deletion. Schur complementation gives
\[
 G_{xx}(z)=\frac1{t_x-k_x(z)},\qquad
 k_x(z)=z-a_x+\langle h_x,(H^{(x)}-z)^{-1}h_x\rangle .
\]
Since $\Im k_x(z)>0$ for $\Im z>0$, integrating the Poisson kernel gives
$\E_x\,\epsilon\Im G_{xx}(e+i\epsilon)\le\pi\epsilon\|\rho_\lambda\|_\infty$.
Thus $\E_x m_e(x)=0$ for each fixed $e$, including every eigenvalue of
the fixed deletion. This form of rank-one averaging
\cite[Theorem~5]{SW86} also proves simplicity
\cite{Simon94}, \cite[Theorem~B.1]{AW16}. Indeed the point spectrum of the deletion is countable
and measurable by its diagonal atoms. Almost surely no eigenvalue visible
at $x$ belongs to it. Two independent eigenvectors would give a nonzero
combination vanishing at a site where one is visible, a contradiction.
For the argument of Klein and Molchanov via the two-level estimate see
\cite{KM,Minami}. The same one-site bound underlying the Wegner
estimate \cite{Wegner} excludes mass at the two fixed endpoints of $I$.

On a torus and off the deleted spectrum put $T_x(E)=1$ and
$T_{\Lambda\setminus\{x\}}(E)=-(H^{(x)}-E)^{-1}h_x$. Then $G_{yx}=T_yG_{xx}$. On each
component of the complement, $k_x'=\|T\|^2>0$. A visible eigenvalue is
a root $t_x=k_x(e)$ with normalized eigenvector $T(e)/\|T(e)\|$.
Where $|\psi_e(y)|\le|\psi_e(x)|$ we have
$|P_e(y,x)|\le m_e(x)|T_y(e)|^{1/2}$. The weight $m_e(x)=1/k_x'(e)$
cancels the Jacobian on each branch. Consequently
\[
 \E_x\sum_{e\in I:\,|\psi_e(y)|\le|\psi_e(x)|}|P_e(y,x)|
 \le \int_I |T_y(E)|^{1/2}\rho_\lambda(k_x(E))\,dE
 \le C M^{1/4}\int_I \E_x|G_{yx}(E)|^{1/2}\,dE .
\]
Indeed $\E_x|t_x-k|^{-1/2}\ge c(\lambda+|k|)^{-1/2}$ by restricting
to $|t_x|\le\lambda$, and $\rho_\lambda(k)\le C\lambda^{-1/2}
(\lambda+|k|)^{-1/2}$. Interchanging $x,y$ for the other terms and
using Tonelli gives, for each Borel set $J\subset I$ on a torus,
\begin{equation}\label{sp:torus}
 \E|\mu_{yx}|(J)
 \le C M^{1/4}\int_J\E|G_{yx}(E)|^{1/2}\,dE .
\end{equation}
For this fractional-moment argument see \cite[Theorem~1.2]{A94},
\cite[Lemma~4.3]{AW09} and \cite[Appendix~A]{ASFH}, and for a continuum
version see \cite{AENSS}.

Assume \eqref{bulk:fractional} on a slightly larger compact
subinterval of the band. Substitution yields the second inequality
of \eqref{bulk:variation} on tori. On the plane first take $J$ open
in that larger interval. Test the variation against continuous
functions compactly supported in $J$ and bounded by one. One may
use a countable dense family. Strong resolvent convergence and
Fatou's lemma give the same inequality, and outer regularity on
the right extends it to Borel subsets of $I$. The first inequality
follows from the spectral theorem (see also \cite{GK}).

\subsection{Counting by mass}
With $R=\exp(C_0 M)$, almost surely for every $x$,
$\sum_y e^{c d(x,y)/(2R)}|\mu_{yx}|(I)<\infty$.
For the pure point conclusion (cf.\ \cite[Proposition~3]{Ruelle}),
average the squared norm of $e^{-itH}\one_I(H)\delta_x$ over $[0,T]$.
The summable bounds $|\mu_{yx}|(I)^2$ allow passage through the sum
over $y$. The time average of $e^{-it(E-E')}$ tends to the indicator
of the diagonal under the product of the two finite spectral measures.
Hence
\[
 \mu_{xx}(I)=\sum_y\sum_{e\in I}|P_e(y,x)|^2=\sum_{e\in I}m_e(x).
\]
This exhausts the spectral subspace. Each state is a normalized nonzero
column of $P_e$, so the same summability gives exponential decay.

Write $r_e=\rad(\psi_e)$. In both geometries
\begin{equation}\label{sp:density}
 \den_\Lambda(B)=\E\sum_{e\in I}m_e(o)\one_{\{r_e\in B\}},
 \qquad \den_\Lambda=\E\mu_{oo}(I).
\end{equation}
On a torus average over translations. On the plane send each state's
weight $m_e(x)$ from $x$ to its first maximizer. The maximizer set is
nonempty and finite since $\sum_x m_e(x)=1$. The choice is covariant,
and expected incoming and outgoing masses agree by translation and
Tonelli \cite[\S3]{BLPS}. These sums are measurable by integration
against $\mu_{xx}$, since the radius and maximizer tests involve only
countably many comparisons of diagonal atom weights.

The same proof allows any measurable radius test depending on $e$.
We use this observation in Section~\ref{sec:window}. It allows the
two estimates under the physical law to be used together even when
their auxiliary processes are constructed separately.

\clearpage
\section{One Gaussian evolution and two observation times}\label{sec:preparation}
The operator in \eqref{eq:model} can be sampled by running independent
Brownian motions on the diagonal. If we run up to a time at which the
variance is still short of the desired variance, we can also keep the
missing increment independent of the entire past. We prove a regularity
theorem which permits both uses. The essential requirement is to recover
the original realization before the choice of observation time.

\subsection{The real process and its field}
Let $L$ be the side of a square, $V=L^2$, $p=1+\log V$. We distinguish
the inverse total variance $\mf$ in these units from $M=\lambda^{-2}$.
In the two applications the physical inverse total variance is
$\mathfrak m=(M^{-1}+\eta_f)^{-1}$. We also use the field estimates
in the units of \eqref{intro:units}, substituting $K$ for $\mf$ and
$t$ for $s$. In either clock the fresh diagonal variance is
$\beta\,\dd s$ or $\beta\,\dd t$, respectively.
On the periodic square write $[a]$ for diagonal
multiplication by $a$ and $A$ for adjacency. For independent standard
real Brownian motions $B_x$ set
\begin{equation}\label{eq:native}
 \begin{gathered}
 \gamma=\mf^{-1},\qquad
 \beta_s=\gamma e^{-s},\qquad h_s=\gamma\beta_s,\qquad
 \ell_s=h_s^{-1/2}=\mf e^{s/2},\\
 H_s^{\rm nat}=A+[B(\gamma-\beta_s)] .
 \end{gathered}
\end{equation}
Following a resolvent along a characteristic allows the unused
variance to enter its spectral parameter. For scalar characteristics
see von Soosten and Warzel \cite{vSW17,vSW}. The flow with a fixed
hopping matrix at the initial time is particularly close to
\cite[\S3.1]{TYY}. We will choose the characteristic separately
at each site, as a function of the current matrix.

We call this the native matrix to distinguish it from the comparison
matrix $H_s$ obtained by temporarily changing some entries. At a fixed
real energy suppress $s$ and seek a solution
of the diagonal equation with positive imaginary part. Use the notation
\begin{equation}\label{eq:field}
 \begin{gathered}
 G=(H_s-E-\beta[\nu])^{-1},\qquad \nu_x=G_{xx},\quad y_x=\Im\nu_x>0,
 \qquad R=[\sqrt{\beta y}],\quad C=RGR,\\
 c_x=h y_x^2,\qquad
 Q_{xz}=\beta G_{xz}^2,\qquad
 \Phi_{xz}=\frac{C_{xz}}{\sqrt{\mf c_xc_z}},\qquad
 D_{xz}=|\Phi_{xz}|^2,\qquad P_{xz}=c_z D_{xz},\\
 \rho_{xz}=d_{\rm g}(x,z)/\ell,\qquad
 J_m=\max_x\sum_z c_z\rho_{xz}^{2m}D_{xz}^2,\qquad \rho^0=1.
 \end{gathered}
\end{equation}
At fixed $H_s$ this is a matrix Dyson equation in the sense of
\cite[(2.2)]{AEK}, with self-energy $X\mapsto\beta[\diag X]$,
where $\diag X$ denotes the vector of diagonal entries. This map
preserves the support of a diagonal projection, so the usual
flatness hypothesis fails. We establish the needed stability below
on the branch with positive imaginary parts.

Here $\Im G=G^*R^2G$ and $C^{-1}=\Re C^{-1}-iI$. Thus $C$ is normal,
$\Im C=C^*C$, and $P$ is a Markov kernel reversible with respect to $c$.
Its density $D$ is symmetric. The entries of $Q$ are bilinear squares,
which allow a gap for the derivative of the field map even though $P$
has a constant mode. For counting vectors use
$\|w\|_{q,c}=\|w/\sqrt c\|_{L^q(c)}$.
Throughout the evolution $d_{\rm g}$ denotes the graph distance on the square torus.

\subsection{What must hold when the last correction disappears}
Call a solution regular to order $k$ with accuracy $e>0$ if the following
conditions hold, with fixed constants independent of the side.
There is a gap $\|Q\|_{2\to2}\le q<1$. For some constant $m$ with
$|m|+1/\Im m\le C_0$ and $\Im m>0$ we have
$\|1_U(\nu-m)\|_2\le e\,d_U$ in counting norm on every square of side
$d_U\ge\ell/16$. On a product grid of rectangles of side lengths
comparable to $\ell$, write $g_U$ for the $c$-weighted mean. For every real $g$,
\begin{equation}\label{eq:form}
 \begin{aligned}
 \tfrac1{2\mf}\|[g]C-C[g]\|_{\rm HS}^2
 &=\tfrac12\sum_{x,z}c_xP_{xz}|g_x-g_z|^2\\
 &\asymp \sum_U\sum_{x\in U}c_x|g_x-g_U|^2+
                      \sum_{U\sim U'}|g_U-g_{U'}|^2 .
 \end{aligned}
\end{equation}
The identity uses $|C_{xz}|^2=\mf c_xP_{xz}$.
Here $U\sim U'$ means horizontal or vertical neighbors. Finally require
\begin{equation}\label{eq:orders}
 \begin{gathered}
 J_0+J_{60}\le C_0,\qquad J_{2k}\le C_k,\\
 \|(1+\rho_{\cdot U})^k S1_U w\|_{4,c}
        \le C_k\|1_Uw\|_{4/3,c},\qquad S=C,C^* ,
 \end{gathered}
\end{equation}
where $\rho_{xU}$ is the minimum of $\rho_{xy}$ over $y\in U$.
The separation of the constants in \eqref{eq:orders} is needed when the
two estimates are used in succession.

\section{Response of the implicit field}\label{sec:stability}

\subsection{Fourier analysis at the initial width}\label{ch-A3}
The free Green function enters the evolution through two products with different phases. At frequency transfers of order $\gamma$, the poles of the limiting unconjugated product lie on the same side of the integration line in the normal coordinate. Conjugating one factor moves a pole across the line, accounting for the coexistence of a small analytic derivative and a Markov kernel with energy multiplier comparable to $\min\{1,|\xi|^2/\gamma^2\}$.

\subsubsection{Data and conclusions}\label{sc-A3-1}
The equation at the translation-invariant starting point is the
lattice self-consistency equation of \cite[(1.12)]{BDH}, here
with total variance $\gamma$ and periodic boundary conditions.

The adjacency $A$ on $\mathbb T_L=(\mathbb Z/L\mathbb Z)^2$ has symbol 
\dsp{A3-3-18}{}{e(p)=2\cos p_1+2\cos p_2,\qquad
 p\in\mathcal P_L=(2\pi/L)(\mathbb Z/L\mathbb Z)^2.}
 Write $V=L^2$, let $E$ vary over a fixed compact subset $I'$ of either regular component $(-4,0)$ or $(0,4)$, and let $\mf=1/\gamma\to\infty$, $L\ge \mf^4$. Here $L$ denotes the side of the square on which the free evolution starts. There is one orbital per site and $\mf$ need not be integral. Denote periodic graph distance by $d_{\rm g}(a,b)$ and Euclidean frequency distance to zero on the frequency torus by $|\xi|$. Constants may depend on the regular buffer. Indexed constants may also depend on the displayed fixed exponents. None depends on $\mf,L,E$.

At $h_0=\gamma^2$, $\beta_0=h_0/\gamma=\gamma$, the physical matrix equals $A$. There is a solution with strictly positive imaginary part 
\dsp{A3-3-19}{}{m=V^{-1}\sum_{p\in\mathcal P_L}r(p),\qquad
 r(p)=(e(p)-z)^{-1},\qquad z=E+\gamma m=a_0+i\eta,
 \qquad y=\Im m\asymp1,\quad |m|\le C .}
 The physical Green matrix $G_0$ has convolution entries $r_{ab}$ obtained from $r(p)$. In rescaled units $G'_0=G_0/\gamma$ and $\mf^{-1}(G'_0)_{aa}=m$. Put 
\dsp{A3-3-20}{}{\ell_0=\gamma^{-1},\quad \rho_{ab}=\gamma d_{\rm g}(a,b),\quad
 c_a=c_0=\gamma^2 y^2=\eta^2,\quad C_0=\eta G_0,\quad
 U_{ab}=r_{ab}/(\gamma y).}
 $C_0$ acts on ordinary vectors in counting coordinates. $U$ is its density kernel in measure $c$ since $C_{0,ab}=\sqrt{c_a c_b}\,U_{ab}$. The scalar density, transition and analytic derivative are 
\dsp{A3-3-21}{}{D_{ab}=|U_{ab}|^2/\mf=|r_{ab}|^2/(\gamma y^2),\quad
 P_{ab}=c_bD_{ab}=\gamma |r_{ab}|^2,\qquad
 Q_{ab}=\gamma r_{ab}^2 .}

Here are the interfaces to the stopped estimates. Limits are uniform in $E$.

\begin{itemize}
\item
$P$ is symmetric stochastic, $\|Q\|_{2\to2}=o(1)$. The positive fixed point of the diagonal equation is unique and locally smooth. In particular any fixed analytic gap with positive upper threshold is available at entrance.

\item
The multipliers obey 
\dsp{A3-3-22}{FD1}{1-\widehat P(\xi)\asymp\min\{1,|\xi|^2/\gamma^2\},
  \qquad \lim_{K\to\infty}\limsup_{\gamma\to0}\sup_{|\xi|\ge K\gamma}
             |\widehat P(\xi)|=0.}
 Thus the form $[c](I-P)$ is comparable to the kinetic initial energy with multiplier $\min(\gamma^2,|\xi|^2)$. On $|\xi|\ge K_\epsilon\gamma$ its lower coefficient is at least $(1-\epsilon)c_0$ for each fixed $\epsilon>0$ and sufficiently large $\mf$.

\item
For some $b_0>0$, 
\dsp{A3-3-23}{FD2}{|r_{ab}|\le C(1+d_{\rm g}(a,b))^{-1/2} e^{-b_0\rho_{ab}} .}
 With $J_j=\sup_a\sum_b c_b\rho_{ab}^{2j}D_{ab}^2$ and $I_j=\sup_a\sum_b c_b\rho_{ab}^{j}D_{ab}$, 
\dsp{A3-3-24}{FD3}{J_0\le C(1+\log \mf),\quad J_j\le C_j\ (j>0),\quad I_j\le C_j\ (j\ge0),
  \qquad \sup_a\sum_b c_bD_{ab}^r\le C_r\quad(1\le r<2).}
 Both orientations agree. Summing them in any of these definitions costs a factor of two.

\item
For counting vectors define $\|x\|_{q,c}=(\sum_a c_a^{1-q/2}|x_a|^q)^{1/q}$, with $\|x\|_{2,c}=\|x\|_2$. In particular the duality pairing of counting vectors is unweighted. For $T=C_0,C_0^*$, every nonempty set $B$, every $x$ supported in $B$ and some fixed $\mu>0$, 
\dsp{A3-3-25}{FD4}{\begin{array}{ll}
  \|e^{\mu\gamma d_{\rm g}(\cdot,B)}Tx\|_{4,c}\le C \mf^{1/4}\|x\|_{4/3,c},
    &\|e^{\mu\gamma d_{\rm g}(\cdot,B)}Tx\|_{4,c}\le C \mf^{1/8}\|x\|_2,\\
  \|e^{\mu\gamma d_{\rm g}(\cdot,B)}Tx\|_2\le C \mf^{1/8}\|x\|_{4/3,c},
    &\|e^{\mu\gamma d_{\rm g}(\cdot,B)}Tx\|_2\le C\|x\|_2 .
  \end{array}}

\end{itemize}

\subsubsection{Geometry, root and exact identities}\label{sc-A3-2}
Use normalized Lebesgue measure $dp/(2\pi)^2$ on the frequency torus, writing $\int_p$ for this integral. On a slightly enlarged closed regular energy buffer, the gradient $v=\nabla e$ is bounded away from zero. The density of $e$ there is 
\dsp{A3-3-26}{}{\mathfrak d(s)=\int_{\Sigma_s}d\mu_s,\qquad
 \Sigma_s=\{p:e(p)=s\},\qquad d\mu_s=\frac{d\sigma}{(2\pi)^2|v|},}
 where $d\sigma$ is arclength. Indeed cover the buffer by finitely many implicit-function charts solving for a coordinate with nonzero partial derivative. Use $s=e(p)$ and the other coordinate as local variables, and a smooth partition of unity compactly supported in the charts. The Jacobian gives the displayed density. The chart integrals are smooth in $s$ with bounded derivatives of every fixed order, and $\mathfrak d$ is strictly positive there. For $0<s<4$, the level consists of the two graphs 
\dsp{A3-3-27}{}{p_2=\pm\arccos(s/2-\cos p_1),\qquad |p_1|\le\arccos(s/2-1).}
 They join at the two endpoints to form a connected smooth analytic oval inside $(-\pi,\pi)^2$. For $s<0$ translate by $(\pi,\pi)$ and change sign. The absolute curvature numerator $|e_{11}e_2^2+e_{22}e_1^2|$ is $8|(\cos p_1+\cos p_2)(1-\cos p_1\cos p_2)|$. Dividing by $|v|^3$ shows that the curvature is bounded away from zero.

Let $F(z)=\int_p(e(p)-z)^{-1}$. Its boundary value $F_+(E)$ exists with $\Im F_+(E)=\pi\mathfrak d(E)$ and $|F|+|F'|\le C$ for small positive imaginary part on a smaller buffer still containing $I'$ in its interior. To see this split off a smooth cutoff to the regular region, identically one on that smaller buffer. The omitted part is uniformly regular. For a smooth compactly supported density $a(s)$ the Cauchy integral at $x+i\eta$ is bounded by subtracting $a(x)$ on a symmetric fixed interval around $x$. The constant contributes $2i a(x)\arctan(R/\eta)$ for half-width $R$, and the remainder has a bounded integrand converging to a real function for real $a$. For the derivative integrate by parts to replace $a$ by $a'$. These bounds also give uniform Lipschitz continuity up to the boundary by integrating the derivative.

Let $F_L$ denote the corresponding discrete sum. For a smooth periodic test the grid error is at most $C L^{-1}$ times its maximal gradient, by integration over grid boxes. On $\eta\asymp\gamma$ this gives errors $O(L^{-1}\gamma^{-2})$ for $F_L$ and $O(L^{-1}\gamma^{-3})$ for $F_L'$. These errors are $O(\gamma^2)$ and $O(\gamma)$, respectively. Take a fixed closed disk around $F_+(E)$ of radius less than $\frac12\inf_{I'}\pi\mathfrak d$. On this disk $w\mapsto F_L(E+\gamma w)$ has derivative $O(\gamma)$ and differs from its center by $O(\gamma)$. It has a unique fixed point there, 
\dsp{A3-3-28}{}{m=F_+(E)+O(\gamma),\qquad \eta=\gamma y\asymp\gamma .}
 This construction also gives a measurable choice in $E$. Translation invariance makes the homogeneous field $m$ a solution of the full equation.

The exact imaginary part identity is $\Im G_0=\eta G_0^*G_0=\eta G_0G_0^*$. In particular $C_0^*C_0=C_0 C_0^*=\Im C_0$, $\|C_0\|_{2\to2}\le1$, and $\sum_b |C_{0,ab}|^2=\eta y=\mf c_a$. Taking the diagonal proves stochasticity of $P$. The real symmetric adjacency implies $G_0^\top=G_0$. The derivative of $w\mapsto\operatorname{diag}(A-E-\gamma[w])^{-1}$ at the constant solution is $Q$.

\subsubsection{The two Fourier multipliers}\label{sc-A3-3}
Write $\langle\cdot\rangle_L$ for normalized summation on $\mathcal P_L$. Fourier transformation and evenness of $r$ give 
\dsp{A3-3-29}{}{\widehat P(\xi)=\gamma\langle r(p)\overline{r(p+\xi)}\rangle_L,\qquad
 \widehat Q(\xi)=\gamma\langle r(p)r(p+\xi)\rangle_L.}
 For the first expression the sign of $\xi$ is immaterial and the result is real. Also 
\dsp{A3-3-30}{FD5}{1-\widehat P(\xi)=\frac{\gamma}{2}\langle |r(p+\xi)-r(p)|^2\rangle_L.}
 The grid averages of the products, including their prefactor, can be replaced by integrals with errors $O(L^{-1}\gamma^{-2})$, uniformly in $\xi$. We handle the lowest frequencies separately to obtain a relative estimate.

\textbf{Transfers larger than $\gamma$.} Along any sequence $|\xi|/\gamma\to\infty$, both multipliers vanish. Pass to a subsequence with $E\to E_*$, $\xi\to\xi_*$ on the frequency torus. In the integral the mass of $\gamma |r(p)|^2$ outside $|e(p)-a_0|\le B\gamma$ is $O(1/B)$ for fixed $B\ge1$, by the bounded local spectral density and the gap of the complementary region. The total mass is bounded. The same holds after translation. Cauchy--Schwarz thus reduces the products to the intersection of the two strips up to $O(B^{-1/2})$. On this intersection the integrand is $O(1/\gamma)$. We show its area is $o(\gamma)$ at fixed $B$.

Use the chart variables from \S\ref{sc-A3-2} with $e(p)=a_0+\gamma u$, $|u|\le B$. The area measure divided by $\gamma$ has a bounded chart density. If $\xi_*\ne0$ the second strip requires in the limit $e(p_*+\xi_*)=E_*$ on $\Sigma_{E_*}$. This equality holds on a set of arclength zero. Otherwise analyticity on the connected oval would imply equality on the whole oval. Lifting to the plane, its translate would then lie in one of the disjoint periodic copies of this compact curve and coincide with it, since it is also a closed regular curve of the same length. A bounded nonempty set cannot equal a nontrivial translate. Hence $\xi_*$ would be zero modulo the periods. If $\xi_*=0$, pass to a limit $\omega$ of the unit directions of the shortest representatives. Dividing $e(p+\xi)-e(p)$ by $|\xi|$ shows that the limiting condition is $v(p_*)\cdot\omega=0$. Nonzero curvature gives only isolated zeros on the compact level. Dominated convergence proves the area assertion. Taking $B\to\infty$ gives the claimed vanishing, including the iterated limit in \eqref{eq-A3-3-22}.

\textbf{Bounded scaled transfers.} Pass to a subsequence with $E\to E_*$, $\xi/\gamma\to q$. Put $y_*=\pi\mathfrak d(E_*)$. In the same chart variables the denominators divided by $\gamma$ approach $u-iy_*$ and $u+v(p_*)\cdot q\mp iy_*$. For the product the integrable bound after rescaling is $C_q(1+|u|)^{-2}$, since the change of $e$ is $O_q(\gamma)$. Outside the charts the contribution is $O_q(\gamma)$. For $d'=v\cdot q$ the two real-line integrals are 
\dsp{A3-3-31}{}{\int_{\mathbb R}\frac{du}{(u-iy_*)(u+d'-iy_*)}=0,\qquad
 \int_{\mathbb R}\frac{du}{(u-iy_*)(u+d'+iy_*)}
             =\frac{2\pi i}{d'+2iy_*}.}
 Close the first contour below and the second above. Thus $\widehat Q(\xi)\to0$. By inversion symmetry in $p$, the mixed limit is 
\dsp{A3-3-32}{}{\widehat P(\xi)\longrightarrow
 \frac1{\mathfrak d(E_*)}\int_{\Sigma_{E_*}}
 \frac{4y_*^2}{(v\cdot q)^2+4y_*^2}\,d\mu_{E_*}.}
 This equals one at $q=0$ and is strictly less than one for every $q\ne0$ by curvature. Together the two transfer regimes give $\|Q\|_{2\to2}=o(1)$ uniformly by the subsequence criterion and the unitary Fourier transform.

\textbf{Transfers below $\gamma$.} For $0<|\xi|/\gamma\to0$ pass to a limiting direction $\omega$. Divide \eqref{eq-A3-3-30} before taking a grid limit. The ratio to $|\xi|^2/\gamma^2$ is 
\dsp{A3-3-33}{}{\frac{\gamma^3}{2}\left\langle
 \left|\int_0^1 v(p+s\xi)\cdot\frac{\xi}{|\xi|}\,ds\right|^2
                     |r(p)|^2 |r(p+\xi)|^2\right\rangle_L.}
 Its grid error is again $O(L^{-1}\gamma^{-2})$ by differentiation in $p$. The chart calculation gives limit 
\dsp{A3-3-34}{}{\frac{\pi}{4y_*^3}\int_{\Sigma_{E_*}}(v\cdot\omega)^2\,d\mu_{E_*},}
 using $\int_{\mathbb R}(u^2+y_*^2)^{-2}du=\pi/(2y_*^3)$. The limit is uniformly positive by continuity and curvature. At $\xi=0$ the original difference is exactly zero. These subsequence arguments prove both sides of \eqref{eq-A3-3-22}.

In particular if $\widehat f$ is the unitary transform and $\mathcal E_{\rm in}(f)=\sum_\xi\min\{\gamma^2,|\xi|^2\}|\widehat f(\xi)|^2$, then 
\dsp{A3-3-35}{}{f^*[c](I-P)f\asymp\mathcal E_{\rm in}(f),\qquad
 |f^*[c](I-P)g|\le C\sqrt{\mathcal E_{\rm in}(f)\mathcal E_{\rm in}(g)}.}
 For compactness at the seed use \eqref{eq-A3-3-24} with $r=3/2$ and $J_{60}$. The cell estimate of \S\ref{sc-A16-5} then gives $\|Pf\|_{L^2(c)}^2\le C B_0(f)\|f\|_{L^2(c)}$, where $B_0(f)^2=\sum_B(\sum_{a\in B} c_a|f_a|)^2$ on cells of side comparable to $\ell_0$. Cauchy--Schwarz and Young's inequality yield \eqref{eq-A16-16-590} at time zero for every $\xi>0$.

\textbf{Cell form at entrance.} Partition the torus into rectangular product cells of side lengths comparable to $\mf$. For cell means $f_I$ and nearest-neighbor cells $I\sim I'$, the constant measure $c_0\asymp \mf^{-2}$ gives
\[
 \mathcal E_{\rm in}(f)\asymp
 \mathcal D_{c,0}(f):=
 c_0\sum_I\sum_{x\in I}|f_x-f_I|^2+\sum_{I\sim I'}|f_I-f_{I'}|^2.
\]
Indeed $\mathcal D_{c,0}(f)\le C \mf^{-2}\|f\|_2^2$ by Jensen and bounded degree. It is also at most $C\|\nabla f\|_2^2$ by the lattice Poincaré inequality on each cell and each union of adjacent cells. On these rectangles the variance sum is bounded by $C \mf^2$ times the gradient sum, by telescoping on each coordinate interval, applying Cauchy--Schwarz and averaging the endpoints. Each edge occurs a bounded number of times. Apply the gradient estimate to frequencies $|\xi|\le \mf^{-1}$ and the norm estimate to the rest.

Conversely smooth the piecewise constant field of means by a nonnegative averaging kernel of radius $\mf$, of mass one with first differences $O(\mf^{-3})$, obtained from a fixed smooth bump. At $x\in I$ the resulting $w_x$ differs from $f_I$ by at most $C$ times the square root of the sum of squared neighboring mean differences in a bounded cell neighborhood. For $\nabla w_x$ the estimate gains $\mf^{-1}$ by subtracting $f_I$ before differencing the kernel. Thus $\mf^{-2}\|f-w\|_2^2+\|\nabla w\|_2^2\le C\mathcal D_{c,0}(f)$. Apply the two elementary multiplier bounds for $\mathcal E_{\rm in}$ to $f-w$ and $w$ respectively.

Finally the full derivative of the fixed point equation is $I-Q$, invertible by the gap, so the usual finite-dimensional implicit function theorem gives a smooth local branch. To check uniqueness even among other positive solutions, the diagonal resolvent map above takes the product of upper half-planes holomorphically into itself by positive absorption. Conjugate by $w_a\mapsto(w_a-m)/(w_a-\bar m)$. The resulting map of the polydisk fixes zero with derivative $Q$. At fixed volume choose an iterate whose derivative has maximum row norm below one, possible since $\|Q\|_{2\to2}<1$. At a second fixed point $x\ne0$, restrict the iterate to the complex disk $z\mapsto zx/\|x\|_\infty$ and take a coordinate attaining the maximum. Its value has modulus $\|x\|_\infty$ at $z=\|x\|_\infty$. Equality in the disk Schwarz lemma contradicts the derivative bound. The same proof works on any positive branch with a strict analytic gap, conjugating each coordinate by its own fixed point and using similarity of the derivatives.

\subsubsection{Spatial decay with a uniform exponential tail}\label{sc-A3-4}
We give a direct proof of \eqref{eq-A3-3-23}. Work first on $\mathbb Z^2$ with the same $z$ already obtained at finite volume. Write 
\dsp{A3-3-36}{}{r_\infty(x)=\int_p e^{ip\cdot x}r(p),\qquad R=|x|_2.}
 We use the following elementary bound on $\Sigma_s$ in the regular buffer. For $R\ge1$, smooth chart amplitudes $a$ and unit vectors $\omega$, 
\dsp{A3-3-37}{FD6}{\left|\int_{\Sigma_s}e^{iR\omega\cdot p}a(p)\,d\mu_s(p)\right|
 \le C R^{-1/2}\|a\|_{C^1(\Sigma_s)} .}
 In arclength $t$ the phase $\varphi=\omega\cdot p(t)$ has derivative $\omega\cdot T$ and second derivative the curvature times $\omega\cdot N$, with $T,N$ the unit tangent and normal. At each point one derivative is uniformly separated from zero. By compactness use finitely many short chart intervals and a smooth partition, allowing dependence on the direction with uniform derivative bounds. If $|\varphi'|$ is bounded below, integrate by parts once. Otherwise $|\varphi''|$ is bounded below with constant sign. The set $|\varphi'|\le R^{-1/2}$ has length $O(R^{-1/2})$ and on either remaining interval the variation and supremum of $1/\varphi'$ are $O(R^{1/2})$. One integration by parts gives \eqref{eq-A3-3-37}. This also applies after normal differentiation of a smooth family of chart integrals. The derivative of the phase exponential costs $O(R)$ in the amplitude and its first tangential derivative after the exponential is factored out. Thus 
\dsp{A3-3-38}{}{F_x(u)=\int_{\Sigma_{a_0+u}}e^{ip\cdot x}\,d\mu_{a_0+u}
 \quad\text{satisfies}\quad
 |F_x(u)|\le CR^{-1/2},\qquad |F_x'(u)|\le CR^{1/2}}
 for $|u|$ in a fixed small interval.

First show $|r_\infty(x)|\le C(1+R)^{-1/2}$. The zero mode follows from the Cauchy integral in \S\ref{sc-A3-2}. For $R\ge1$ split by a smooth cutoff $\chi(u)$ supported in that interval and equal to one nearer zero, where $u=e(p)-a_0$. The complementary integral costs $O(R^{-1})$ by a periodic integration by parts along $\omega=x/R$. In the regular part insert a smooth even cutoff $\psi(Ru)$ equal to one near zero with support small enough that $\chi=1$ there. The inner contribution is 
\dsp{A3-3-39}{}{\int \frac{\psi(Ru)F_x(u)}{u-i\eta}\,du .}
 Subtract $F_x(0)$. The remainder costs $C R^{1/2}/R$, while the constant costs $O(R^{-1/2})$ since the real part of the Cauchy integral of $\psi(Ru)$ vanishes by oddness and the imaginary part is bounded by $\pi\|\psi\|_\infty$. This is where an absolute dyadic summation could introduce a logarithm.

For the remaining part set $b(u)=\chi(u)(1-\psi(Ru))/(u-i\eta)$. One has $\int |b'(u)|\,du\le CR$ by integrating $O(u^{-2})$ outside a neighborhood of size $c/R$ and estimating the two cutoff derivatives on their supports. Integrate by parts along $\omega$ \textbf{before} using \eqref{eq-A3-3-37}. The result is 
\dsp{A3-3-40}{}{-\frac{1}{iR}\int b'(u)
     \int_{\Sigma_{a_0+u}} e^{ip\cdot x}(\omega\cdot v)\,d\mu_{a_0+u}\,du ,}
 of size $O(R^{-1/2})$. This avoids the need for a full expansion at a stationary point.

To gain exponential decay shift $p$ to $p+i t\omega$, $t=b_1\gamma$ with fixed $b_1>0$ small. Throughout the shift, including intermediate shifts in the two coordinates separately, the imaginary change in $e$ is bounded by $C t\le\eta/2$. Periodicity and one-variable contour deformation give 
\dsp{A3-3-41}{}{r_\infty(x)=e^{-tR}\int_p\frac{e^{ip\cdot x}}{e(p+i t\omega)-z}.}
 Compare the shifted integrand with the unshifted one \emph{inside} this formula. Their symbols differ by 
\dsp{A3-3-42}{}{-\frac{\Delta(p)}{(u-i\eta)(u-i\eta+\Delta(p))},\qquad
 \Delta(p)=e(p+i t\omega)-e(p).}
 On each regular level the difference and its first tangential derivative are bounded by $C\gamma/(|u|+\gamma)^2$. Indeed $\Delta$ and its first two derivatives are $O(\gamma)$ and both denominators have modulus at least $c(|u|+\gamma)$. This majorant is integrable uniformly in $u$. Apply \eqref{eq-A3-3-37} once to the difference and integrate in $u$. Off the regular region its first derivatives are bounded and one periodic integration by parts suffices. Thus the shifted integral is still $O(R^{-1/2})$, proving 
\dsp{A3-3-43}{}{|r_\infty(x)|\le C(1+|x|_2)^{-1/2}e^{-b_1\gamma |x|_2}.}

The symbol is periodic and smooth, and its absolutely convergent Fourier series gives the exact finite-torus formula 
\dsp{A3-3-44}{}{r_{ab}=\sum_{j\in\mathbb Z^2} r_\infty(x+Lj),}
 where $x$ is the coordinatewise shortest representative of $a-b$. Each image has Euclidean length at least $|x|_2$ and, for $j\ne0$, at least $L|j|_2/2$. Keep half the exponential at $x$ and sum the remainder by $\sum_j e^{-b_1\gamma L|j|_2/4}\le C$ when $\gamma L\ge1$. Equivalence with graph distance proves \eqref{eq-A3-3-23}.

\subsubsection{Spatial masses and all scalar moment seeds}\label{sc-A3-5}
The mass of a square of integer side $r\le L$ is $r^2\gamma^2 y^2$, and the mass of a ball of radius $0\le r\le L$ is comparable with $\gamma^2(1+r)^2$. In particular unit cells at length $\ell_0$ have masses bounded above and below. The small-square mass exponent at entrance is two. Each distance shell $d_{\rm g}(a,b)=j$ has at most $C(1+j)$ sites. For any $r\in[1,2)$ and fixed $q\ge0$ this gives, with $b_2>0$ small enough, 
\dsp{A3-3-45}{}{\sum_b c_b(1+\rho_{ab})^q e^{b_2\rho_{ab}} D_{ab}^r
 \le C_{q,r}\gamma^{2-r}\sum_{j\ge0}(1+j)^{1-r}e^{-b_2\gamma j}
 \le C'_{q,r}.}
 The same proof at $r=2$ gives $C_q(1+\log \mf)$, and inserting any strictly positive power of $\rho$ removes the logarithm. This proves \eqref{eq-A3-3-24}, including the analogous estimates with fixed polynomial weights and a small exponential weight. In particular the nonnegative kernel $((\delta\rho_{ab})^k P_{ab})$ has scalar $L^2(c)$ norm at most $C_k\delta^k$ by both Schur sums.

\subsubsection{The smoothing norm}\label{sc-A3-6}
For the relation to Fourier restriction estimates on a regular
lattice energy surface see \cite[Proposition~3.4]{BDH}. We perform
the dyadic decomposition with the width explicit and estimate
the separate shells after periodization.

We first prove the counting-measure estimate 
\dsp{A3-3-47}{FD7}{\|G_0\|_{\ell^{4/3}\to\ell^4}\le C\gamma^{-1/4}.}
 For the constant mass $c_0=\eta^2$, the conversion factor from this norm to the vector norm $\|C_0\|_{4/3,c\to4,c}$ is $\eta c_0^{-1/2}=1$. Work on the infinite lattice first and periodize \textbf{each} dyadic spatial piece before bounding its finite-torus operator.

Choose a smooth radial $\chi$ on $\mathbb R^2$ equal to one on the unit disk and zero outside the disk of radius two. Decompose $r_\infty(x)$ using the central cutoff $\chi(x)$ and, for dyadic $R=2,4,\ldots$, the multipliers $\psi(x/R)$ with $\psi(x)=\chi(x)-\chi(2x)$. Let $T_R$ denote convolution on the torus with the entire periodized piece. The central term has bounded norms by \eqref{eq-A3-3-23}'s infinite-lattice proof. For the shells, 
\dsp{A3-3-48}{FD8}{\|T_R\|_{1\to\infty}\le
 C(1+R/L)^2 R^{-1/2}e^{-b_3\gamma R}
 \le C R^{-1/2}e^{-b_4\gamma R}.}
 Indeed a point receives contributions from at most $C(1+R/L)^2$ images, and $\gamma L\ge1$. This handles shells larger than the torus.

The $2\to2$ norm is bounded by the supremum of the continuous shell multiplier since the torus samples that multiplier at grid frequencies. With $\widehat\psi(v)=\int_{\mathbb R^2} e^{-iv\cdot x}\psi(x)\,dx$ it is 
\dsp{A3-3-49}{}{m_R(p)=(2\pi)^{-2}\int_{\mathbb R^2}
                  \widehat\psi(v)r(p-v/R)\,dv
         =\int_q K_R(p-q)r(q),
 \qquad K_R(t)=R^2\sum_{j\in\mathbb Z^2}\widehat\psi(R(t+2\pi j)).}
 This follows by inserting Fourier inversion into the spatial cutoff. In particular $|m_R|\le C\gamma^{-1}$ by absolute integration.

For $1\le R\le\gamma^{-1}$ we prove $|m_R|\le CR$. On the frequency torus, for every $N$ and $i=0,1$, 
\dsp{A3-3-50}{}{|\nabla^i K_R(t)|\le C_N R^{2+i}(1+R|t|)^{-N}.}
 This follows from repeated integration by parts in the Fourier transform and summation over the images with at least four additional powers. On the regular frequency buffer, local level arcs in a disk of radius $\delta$ have total length at most $C\delta$ for $0<\delta\le1$ by the finite graph charts and bounded slopes. Integrating the kernel on a level, splitting at radius $1/R$ and its dyadic multiples, thus costs at most $CR$ and for its gradient at most $CR^2$. With the regular energy cutoff $\chi_0(u)$ of \S\ref{sc-A3-4}, set 
\dsp{A3-3-51}{}{A_{p,R}(u)=\chi_0(u)\int_{\Sigma_{a_0+u}}K_R(p-q)\,d\mu_{a_0+u}(q).}
 Consequently $\|A_{p,R}\|_\infty\le CR$, $\|A_{p,R}'\|_\infty\le CR^2$ by differentiating the charts, and $\|A_{p,R}\|_1\le C$ by the full kernel absolute integral. In $\int A_{p,R}(u)/(u-i\eta)\,du$, subtract $A_{p,R}(0)$ on $|u|\le1/R$ and integrate the constant there by symmetry. Both costs are $O(R)$. The outer region costs at most $R\|A_{p,R}\|_1$. The part away from the buffer costs $O(1)$, proving the claimed $CR$ bound.

By Riesz--Thorin interpolation at parameter $1/2$, the geometric mean of \eqref{eq-A3-3-48} and the $2\to2$ bound gives
\dsp{A3-3-52}{}{\|T_R\|_{4/3\to4}\le
 C\begin{cases}
 R^{1/4},&R\le\gamma^{-1},\\
 R^{-1/4}\gamma^{-1/2}e^{-b_4\gamma R/2},&R>\gamma^{-1}.
 \end{cases}}
 The dyadic sum is $O(\gamma^{-1/4})$, which proves \eqref{eq-A3-3-47} with no logarithmic factor.

\subsubsection{Weighted resolvent estimates}\label{sc-A3-7}
For $T=C_0,C_0^*$ the unweighted fourth estimate follows from \eqref{eq-A3-3-47} by the norm conversion and conjugation. Both Grams equal $\Im C_0$, so 
\dsp{A3-3-54}{}{\|Tx\|_2^2=\Im\langle x,C_0x\rangle\le C \mf^{1/4}\|x\|_{4/3,c}^2 .}
 This and duality give the two unweighted estimates of size $C\mf^{1/8}$ in \eqref{eq-A3-3-25}. We already have the contraction on counting $\ell^2$.

The weighted bound follows by the exponential conjugation of
Combes and Thomas \cite{CT}.

Let $\phi$ be any real function on the torus with graph Lipschitz constant at most one and put $W=[\exp(\alpha\gamma\phi)]$, $|\alpha|\le\mu$. The inverse of $T$ is $(A-z)/\eta$ or $(A-\bar z)/\eta$. Hence with $B_1=(WAW^{-1}-A)/\eta$ we have 
\dsp{A3-3-55}{}{T_W=WTW^{-1}=(I+TB_1)^{-1}T=T(I+B_1T)^{-1}.}
 Both absolute Schur sums of $B_1$ are at most $4(e^{\mu\gamma}-1)/\eta\le C\mu$. Choose $\mu$ so that this is at most $1/2$. Both inverse factors have counting $\ell^2$ norm at most two by the geometric series. The first factorization gives the estimates into $\ell^2$, and the second the estimate from $\ell^2$ into the fourth norm. Finally $T_W=T-TB_1T_W$ gives the remaining estimate since the two arms through $\ell^2$ each cost $O(\mf^{1/8})$. Taking $\phi=d_{\rm g}(\cdot,B)$ and $\alpha=\mu$ proves \eqref{eq-A3-3-25}.

\subsection{Implicit response and stochastic coefficients}\label{ch-A4}
Each diagonal increment changes the resolvent both directly and through its diagonal fixed point. Once the linear response is solved, the contraction of the two direct noise terms cancels the drift from the decreasing variance reserve. In the spatial equation, centering both smooth tests at the insertion site gives a drift error of order $\mf^{-1}$, small enough to integrate over times of order $p$.

\subsubsection{Inputs and scope}\label{sc-A4-1}

Work at a fixed real energy on a continuous interval $[i,T]$ between interventions, with $\mf=1/\gamma$, $h=\gamma^2e^{-s}$, $\beta=\mf h$, $\ell=h^{-1/2}\le L$ and $V=L^2$. Put $\rho_{ab}=\operatorname{dist}(a,b)/\ell$, $R_{ab}=1+\rho_{ab}$. Given the incoming real symmetric matrix $H_i$, write

\dsp{A4-4-64}{}{H_s=H_i+[B(\beta(i)-\beta(s))],\qquad
 G=(H_s-E-\beta[\nu])^{-1},\qquad \nu_a=G_{aa},\qquad y_a=\Im\nu_a>0 .}
 Brackets assemble a diagonal matrix and $B_a(t)$ are standard Brownian motions starting at zero. Thus $\mathrm d H_s=\sqrt\beta\,[\mathrm dW]$ with standard Brownian $\mathrm dW$ in time $s$. The scalar reserve still unspent at time $s$ has variance $\beta$ per site. The underlying Brownian motions always run to $T$, including when the comparison stops earlier. Set
\dsp{A4-4-65}{F1}{\begin{gathered}
 G'=G/\gamma,\quad R_0=[\sqrt{hy}],\quad
 c_a=hy_a^2,\quad \Gamma=[c],\qquad
 C=R_0G'R_0=\beta[\sqrt y]G[\sqrt y],\\
 U_{ab}=C_{ab}/\sqrt{c_ac_b},\qquad
 \Phi_{ab}=U_{ab}/\sqrt \mf,\qquad D_{ab}=|\Phi_{ab}|^2,\qquad
 P_{ab}=c_bD_{ab},\qquad Q_{ab}=\beta G_{ab}^2 .
 \end{gathered}}
 The symbol $U$ always denotes this kernel. The feedback multiplier will be written $[u]$. Write $\int_b F_b=\sum_b c_bF_b$. Matrices such as $C$ are in counting coordinates unless used on densities by the isometry $f\mapsto[\sqrt c]f$. Their integral kernels in $L^2(c)$ are $K^\circ_{ab}=K_{ab}/\sqrt{c_ac_b}$, so $C^\circ=U$. Thus $(C f)_a=\int_b U_{ab}f_b$ on densities. We use $L^p(c)$ on densities, or equivalently $\|x\|_{p,c}=(\sum c_a^{1-p/2}|x_a|^p)^{1/p}$ on counting vectors. In either convention operator norms use the same convention at both endpoints. The Hilbert--Schmidt norm is unnormalized.

All tests are imposed through the common stop. The exact equations \eqref{eq-A4-4-68}--\eqref{eq-A4-4-73} use only the branch, analytic gap and the row bound $J_0\le J$. For the weighted estimates below we use the following bounds with fixed $J,\mathcal A\ge1$. A constant $C_*$ may depend on the fixed bounds.

\begin{itemize}
\item
Fix $0<q<1$ and use $\|Q\|_{2\to2}\le q$ in counting coordinates. Impose a finite deterministic bound at each size on $\max_a(|\nu_a|+y_a^{-1})$.

\item
For $R\ge1$ require $\int_{\rho_{ab}\le R}1\le K_V R^2$ at every $a$. Use 
\dsp{A4-4-66}{F2}{J_j=\sup_a\int_b\rho_{ab}^{2j}D_{ab}^2,\qquad
 J_0\le J,\quad I_{40}:=\sup_a\int_b R_{ab}^{40}D_{ab}\le K_{40}.}
Use $\rho^0=1$. A fixed bound on $J_{60}$ suffices for $I_{40}$.

\item
Assume $\max_{T=C,C^*}\|T\|_{2\to4,c}\le\mathcal A$. By Ward
the global bound $\|C\|_{4/3,c\to4,c}\le\mathcal A^2$ suffices.
Partition into cells
by dividing each circle into $\lfloor L/\ell\rfloor$ intervals as
equally as possible. Each cell has bounded mass and at most
$C(1+R)^2$ cells meet any ball of scaled radius $R$.

\end{itemize}
Use stopped integrands, zero after contact or a missed start.
The spatial estimates here use only the two row moments and global
smoothing in addition to the gap and volume bounds. The estimate
with two smooth tests will follow by summing over the insertion
site before estimating the two separated factors.

\subsubsection{Branch and exact response}\label{sc-A4-2}
For the resolvent evolution compare \cite[Lemma~6]{DY},
\cite[(3.9)]{TYY} and \cite[(2.5)]{LY}. In It\^o's formula \cite{Ito}
the direct contraction from the diagonal Brownian motion cancels
the derivative of the remaining variance. We compute the additional
terms due to the implicit shift.

The starting positive root with a strict analytic margin is an initial hypothesis. The derivative of $w\mapsto\operatorname{diag}((H_s-E-\beta[w])^{-1})$ at $\nu$ is the counting matrix $Q$. Therefore the Jacobian of the fixed point equation is $I-Q$. It is invertible even at $\|Q\|=q$. The implicit function theorem gives a smooth local branch in physical coordinates.

The polydisk argument in \hyperref[ch-A3]{the free comparison}, \S\ref{sc-A3-3}, proves uniqueness at any such root. At every finite endpoint the crude bound makes $\nu$ precompact in the positive product and $\beta$ has a positive lower bound at fixed size. The inverse remains bounded since its negative imaginary part is at least $\beta\min y$. Every subsequential limiting fixed point satisfies the same analytic gap, so uniqueness gives a limit and smooth continuation across the contact. Local charts with continuous dependence give adaptation, also by selecting from a countable cover of the finite-dimensional data space. Finite label and rectangle families, continuity for each admitted rectangle, and countable dense unit-sphere tests give stopping times.

The inverse satisfies $\Im C^{-1}=-I$, where $\Im X=(X-X^*)/(2i)$. Multiplication in both orders gives 
\dsp{A4-4-68}{F4}{C=C^\top,\qquad \Im C=CC^*=C^*C,\qquad
 \|C\|\le1,\qquad (\Im C)_{aa}=\mf c_a,\qquad
 \int_b D_{ab}=1 .}
 Thus $P$ is Markov and reversible in $c$, $0<c_a\le1/\mf$ and $Q$ represents the operator $\mathcal Q$ with symmetric \textbf{density} $\Phi_{ab}^2$. In particular $|\mathcal Q f|\le P|f|$. Write $\mathcal S=(I-\mathcal Q)^{-1}$. The same letter for an operator and its action in counting space will always use the above isometry. Symmetric densities give symmetry for the bilinear pairing $\int_a f_ag_a$ without conjugation.

Write $\mathbf E_0$ for a contraction of current Brownian coefficients per unit $s$, so $\mathbf E_0\,\mathrm dW_a\mathrm dW_b=\delta_{ab}$. A noise symbol includes its differential. Define 
\dsp{A4-4-69}{}{Z_a=\frac{\mathrm dW_a}{\sqrt{\mf c_a}},\qquad
 \mathrm d\nu_a/y_a=u_a+v_a\,\mathrm ds,\qquad
 \xi=Z-u,\quad r_a=\Im u_a,\quad b_a=\Im v_a .}
 Here $u$ is the martingale differential. The exact equations are 
\dsp{A4-4-70}{F5}{\begin{aligned}
 R_0\,\mathrm dG'\, R_0
   &=-C[\xi]C+C\mathcal V C\,\mathrm ds,\qquad \mathcal V=[v]+B,\\
 B&=\mathbf E_0\big([u]C[u]-[Z]C[u]-[u]C[Z]\big),\\
 u&=-\mathcal S\mathcal Q Z,\qquad \xi=\mathcal S Z,\\
 g_a&=(CBC)_{aa}/(\mf c_a),\qquad v=\mathcal S g .
 \end{aligned}}
 The unsubscripted $B$ is a drift matrix. Indeed $(G')^{-1}=\gamma(H_s-E)-h[\nu]$. Its differential transformed by $R_0^{-1}$ on each side, with exterior legs frozen, is $[\xi]+[\nu/y-v]\mathrm ds$. The inverse rule contributes $C\mathbf E_0([\xi]C[\xi])C$ to the drift. Since $\mathbf E_0[Z]X[Z]=[X_{aa}/(\mf c_a)]$ and $C_{aa}/(\mf c_a)=\nu_a/y_a$, the pure square cancels the explicit $[\nu/y]$. No second pairing is added for this real scalar Gaussian. The diagonal on the left divided by $\mf c_a$ equals $\mathrm d\nu_a/y_a$. Taking it on the right gives $u=-\mathcal Q(Z-u)$ and $v=g+\mathcal Q v$. This proves \eqref{eq-A4-4-70}.

Two moving coordinates and the scalar laws will be useful. Let $N=-C[\xi]C$ and $L_c=C\mathcal V C$. Then 
\dsp{A4-4-71}{F6}{\begin{aligned}
 \mathrm d C_{ab}
 &= N_{ab}+\tfrac12(r_a+r_b)C_{ab}\\
 &\quad+\left[-C_{ab}+(L_c)_{ab}
    +\left(\tfrac12(b_a+b_b)-\tfrac18\mathbf E_0(r_a-r_b)^2\right)C_{ab}
    +\tfrac12\mathbf E_0((r_a+r_b)N_{ab})\right]\mathrm ds,\\
 \mathrm d\log y_a&=r_a+(b_a-\tfrac12\mathbf E_0 r_a^2)\,\mathrm ds,\qquad
 \mathrm d c_a/c_a=2r_a+(-1+2b_a+\mathbf E_0r_a^2)\,\mathrm ds .
 \end{aligned}}
 These are the product rules for $R_0G'R_0$ and $hy^2$, using the two square roots of $y$. For $U_{ab}=G'_{ab}/\sqrt{y_ay_b}$ use $N^\circ,L_c^\circ$ instead of $N,L_c$, change the coefficients $1/2$ of the noise, scalar drift and cross variation to $-1/2$, remove $-C_{ab}$, and replace $-\mathbf E_0(r_a-r_b)^2/8$ by $3\mathbf E_0(r_a^2+r_b^2)/8+\mathbf E_0(r_ar_b)/4$ multiplying $U_{ab}$. In this rule all undifferentiated $C_{ab}$ become $U_{ab}$. It also holds for $a=b$.

\subsubsection{Covariance and a scalar identity for the full drift}\label{sc-A4-3}
For a fixed scalar test $f$, the map $Z$ is white noise of variance $1/\mf$ in $L^2(c)$. Thus \eqref{eq-A4-4-70} gives 
\dsp{A4-4-72}{F7}{\begin{aligned}
 \mathbf E_0\left|\int_a f_a \xi_a\right|^2
     &\le\frac{\|f\|_{2,c}^2}{\mf(1-q)^2},&
 \mathbf E_0\left|\int_a f_a u_a\right|^2
     &\le\frac{q^2\|f\|_{2,c}^2}{\mf(1-q)^2},\\
 \mathbf E_0 |u_a|^2&\le\frac{\int_b D_{ab}^2}{\mf(1-q)^2},&
 \|u'\|_{2,c}&\le\frac q{(1-q)\sqrt \mf}.
 \end{aligned}}
 A prime denotes any real unit innovation direction. For the pointwise bound use $u=-\mathcal Q\mathcal S Z$ and the $L^2(c)$ row of $\mathcal Q$. Its norm is exactly $(\int_bD_{ab}^2)^{1/2}$. The operator constants in \eqref{eq-A4-4-72} are independent of $k,\delta,\lambda_{\rm pr},\mathcal A,J$.

Let $\mathcal H_{ab}$ be the integral kernel, with measure $c$, of the operator $\mathcal S^2-I$. Then the entire drift insertion has the scalar form 
\dsp{A4-4-73}{F8}{B_{ab}=\mf^{-1} C_{ab}\mathcal H_{ab},\qquad
 \sup_a\|\mathcal H_{a\cdot}\|_{2,c}\le C_q\sqrt J .}
 In fact $\mf\mathbf E_0(\xi_a\xi_b-Z_aZ_b)=\mathcal H_{ab}$ by bilinear symmetry of $\mathcal S$. In density units the identity has kernel $\delta_{ab}/c_a$. For the second claim use $\mathcal S^2-I=\mathcal Q(2I-\mathcal Q)\mathcal S^2$ and the row bound just proved. Similarly $\mf\mathbf E_0(u_a Z_b)$ is minus the density of $\mathcal Q\mathcal S$, with row norms bounded by $\sqrt J/(1-q)$. No estimate of individual Brownian paths is involved.

Write $I_j=\sup_a\int_b R_{ab}^jD_{ab}$. If $J_{60}$ is available, then for $0\le j<59$ this is
bounded in terms of $j$, volume and $J_{60}$. Use the mass-one
identity on $\rho\le1$ and Cauchy--Schwarz against $\rho^{60}D$
on the other shells. For a center $a$ and
$w(l)=(1+\epsilon\rho_{la})^{\pm2}$, both signs satisfy
\dsp{A4-4-74}{}{\|w\mathcal Q w^{-1}-\mathcal Q\|_{2\to2}
   \le \sup_x\int_l(2\epsilon\rho_{xl}+\epsilon^2\rho_{xl}^2)D_{xl}
   \le C_*\epsilon .}
This follows by the triangle inequality for both ratios and
the symmetric Schur test \cite{Schur}. Fix $\epsilon>0$ small so the
conjugated inverse has norm at most $2/(1-q)$. For $B$ itself
the only bound needed here follows by Schur with weights $\sqrt c$
and row Cauchy--Schwarz in \eqref{eq-A4-4-73},
\dsp{A4-4-76}{F10}{\|B\|\le\mf^{-1/2}\sup_a
   \int_b|\Phi_{ab}\mathcal H_{ab}|
   \le C_q\sqrt{J/\mf}.}

\subsubsection{Diagonal drift, including the local gain}\label{sc-A4-4}
For $T=C,C^*$ we use 
\dsp{A4-4-79}{F11}{\|T\|_{2\to4,c}=\|T^*\|_{4/3,c\to2}\le\mathcal A,\qquad
 \|[\sqrt{D_{a\cdot}}]T\|_{2\to2}\le J^{1/4}\mathcal A .}
 The second bound follows from the first by H\"older. To obtain the
first from the global $4/3\to4$ estimate use \eqref{eq-A4-4-68},
$\|T^*f\|_2^2=\langle f,\Im C\,f\rangle\le\mathcal A^2\|f\|_{4/3,c}^2$. In counting units $[c]^{-1/4}C[c]^{-1/4}=\sqrt h\,G'$, so the unweighted $4/3\to4$ hypothesis for $\sqrt h\,G'$ has exactly this meaning.

For every ball $B_1$ of scaled radius one,
\dsp{A4-4-80}{F12}{\boxed{\quad
 \|1_{B_1}v\|_{2,c}\le C_* J^{3/4}\mathcal A/\mf,\qquad
 \|v\|_\infty+\|\mathcal V\|_{2\to2}
       \le C_*\sqrt{J/\mf}.\quad}}
 The first bound is on a scalar field with measure $c$. The proof uses a trace pairing before applying any pointwise estimate. First \eqref{eq-A4-4-68} gives $|g_a|\le\|B\|$ by the Euclidean norms of the row and column at $a$. For $f$ supported on $B_1$ with $\|f\|_{2,c}=1$, use ordinary trace in counting space. By \eqref{eq-A4-4-70} and \eqref{eq-A4-4-73}, 
\dsp{A4-4-81}{F13}{\begin{aligned}
 \int_a f_a g_a
 &=\frac1\mf\operatorname{Tr}(C[f]C B)\\
 &=\frac1\mf\int_a\int_b \mathcal H_{ab}\Phi_{ab}
                     \big(C(f\Phi_{\cdot a})\big)_b .
 \end{aligned}}
 In fact $(C[f]C)^\circ_{ba}=\sqrt \mf(C(f\Phi_{\cdot a}))_b$. First use the $L^2(c_b)$ bound on $\mathcal H_{a\cdot}$ and \eqref{eq-A4-4-79}. The absolute value in \eqref{eq-A4-4-81} is at most 
\dsp{A4-4-82}{}{\frac{C_* J^{3/4}\mathcal A}{\mf}
   \int_a\left(\int_x |f_x|^2 D_{xa}\right)^{1/2}.}
 For a center $o$ of $B_1$, use Cauchy--Schwarz with $R_{oa}^{-2}$ in the last integral. The two squared factors are bounded by planar volume and $C I_4\|f\|_{2,c}^2$. Thus $\|1_{B_1}g\|_{2,c}\le C_*J^{3/4}\mathcal A/\mf$. A scaled ball of radius $R\ge1$ can be covered by $O(R^2)$ such balls. Squaring, summing on dyadic annuli and using the negative conjugation from \S\ref{sc-A4-3} shows 
\dsp{A4-4-83}{}{\|(1+\epsilon\rho_{o\cdot})^{-2}v\|_{2,c}
 \le \frac{2}{1-q}\|(1+\epsilon\rho_{o\cdot})^{-2}g\|_{2,c}
 \le C_*J^{3/4}\mathcal A/\mf .}
This proves the local assertion. In $v_o=g_o+(\mathcal Qv)_o$
split the row at a fixed scaled radius $R$ with $I_4 R^{-4}<1/2$.
The far contribution is at most $\|v\|_\infty/2$. For the near part
use the row $L^2(c)$ bound $\sqrt J$ and the ball estimate just proved.
Taking the supremum and absorbing gives
\dsp{A4-4-84}{}{\|v\|_\infty\le C_*\sqrt{J/\mf}+ C_* J^{5/4}\mathcal A/\mf
              \le C_*\sqrt{J/\mf}}
for large $\mf$. The remaining bound follows from \eqref{eq-A4-4-76}.

\subsubsection{Row estimates for the noise}\label{sc-A4-5}

Define the frozen noise matrices 
\dsp{A4-4-87}{}{N^0=-C[Z]C,\qquad N^1=C[u]C,\qquad N=N^0+N^1 .}
 For any symmetric matrix $X$ write 
\dsp{A4-4-88}{}{h_{a,j}(X)^2
  =\frac{1}{\mf c_a}\sum_b R_{ab}^{2j}|X_{ab}|^2
  =\int_b R_{ab}^{2j}|X^\circ_{ab}/\sqrt \mf|^2 .}
 The numerator in the first expression is a weighted squared Hilbert--Schmidt row norm. Put $D^{(2)}_{ab}=\int_l D_{al}D_{lb}$. At each site, 
\dsp{A4-4-89}{F15}{\begin{aligned}
 \mathbf E_0 |(N^0)^\circ_{ab}/\sqrt \mf|^2
      &=D^{(2)}_{ab},&
 \mathbf E_0 |N^\circ_{ab}/\sqrt \mf|^2
      &\le (1-q)^{-2}D^{(2)}_{ab},\\
 h_{a,6}(C)^2+\mathbf E_0\big(h_{a,6}(N^0)^2+h_{a,6}(N)^2\big)
      &\le C_*,\\
 \mathbf E_0 h_{a,0}(N^1)^2+h_{a,0}(L_c)^2
      &\le C_* J/\mf .
 \end{aligned}}
 The same estimates hold on columns. In fact $N^\circ_{\cdot a}/\sqrt \mf=-C[\xi]\Phi_{\cdot a}$ in density units. The first line follows by the white covariance for $Z$ and \eqref{eq-A4-4-72} for $\xi$, and the second uses $\int_b R_{ab}^{12}D^{(2)}_{ab}\le I_{12}^2$. For the third line apply $\|C\|\le1$ to $C[u]\Phi_{\cdot a}$ and $C\mathcal V\Phi_{\cdot a}$, using \eqref{eq-A4-4-72}, \eqref{eq-A4-4-80} and $\|\Phi_{\cdot a}\|_{2,c}=1$.

For use in matrix brackets, every density $f$ and frozen $a$ satisfy 
\dsp{A4-4-90}{F16}{\mathbf E_0\left|\int_b f_b\, \overline{\Phi_{ab}}\,
                          N^\circ_{ab}/\sqrt \mf\right|^2
 \le \frac{\|[\sqrt{D_{a\cdot}}] C(f\overline{\Phi_{a\cdot}})\|_{2,c}^2}
           {\mf(1-q)^2}
 \le \frac{\sqrt J\,\mathcal A^2}{\mf(1-q)^2}(P|f|^2)_a .}
 This is \eqref{eq-A4-4-72} after summing in $b$ by symmetry, followed by \eqref{eq-A4-4-79}. Replacing $\overline\Phi$ by $\Phi$ throughout gives the same estimate. The $\mathcal A^2$ factor occurs only at the last step.

\subsubsection{Exact spatial equation, raw error and brackets}\label{sc-A4-6}
Set $T^0_{ab}=|C_{ab}|^2/\mf=c_ac_b D_{ab}$ and $\mathcal L=\Gamma-T^0$. Let $\mathscr D(K)=\operatorname{diag}(K\mathbf1)-K$ so $\mathcal L=\mathscr D(T^0)$. Use the hypotheses of \S\ref{sc-A4-1}.

There are a real symmetric centered martingale $\mathcal N$ and a real symmetric drift error $\mathcal R$, both annihilating constants, such that 
\dsp{A4-4-91}{F17}{\mathrm d\mathcal L=-\mathcal L\Gamma^{-1}\mathcal L\,\mathrm ds
                     +\mathrm d\mathcal N+\mathcal R\,\mathrm ds,\qquad
 \sum_b R_{ab}^{6}|\mathcal R_{ab}|\le C_*\sqrt{J/\mf}\,c_a .}
 Write $V_x(f)=\sum_a P_{xa}|f_a-f_x|^2$. For arbitrary frozen tests, real or complex, the bracket rates satisfy 
\dsp{A4-4-92}{F18}{\begin{aligned}
 \mathbf E_0|(\Gamma^{-1}\mathrm d\mathcal N f)_a|^2
  &\le \frac{C_q}{\mf}\big(\sqrt J\,\mathcal A^2+J\big)V_a(f),\\
 \mathbf E_0|f^\top\mathrm d\mathcal N g|^2
  &\le \frac{C_q}{\mf}\int_x V_x(f)V_x(g) .
 \end{aligned}}
 The second constant depends only on the analytic gap. All form statements have ordinary summation on their left sides.

\textbf{Raw drift.} Denote the martingale and drift in \eqref{eq-A4-4-71} by $A_0+A_1$ and $-C+Y$ respectively, with 
\dsp{A4-4-93}{}{A_0=N^0,\qquad A_1=N^1+\tfrac12([r]C+C[r]).}
 Then 
\dsp{A4-4-94}{F19}{\begin{aligned}
 \mathrm d\mathcal N&=\mathscr D\left(
    \frac{2}{\mf}\Re\big((A_0+A_1)_{ab}\overline {C_{ab}}\big)\right),\\
 \mathcal R&=\mathscr D\left(\frac{1}{\mf}
   \left[2\Re(Y_{ab}\overline {C_{ab}})
    +\mathbf E_0\big(|(A_0+A_1)_{ab}|^2-|(A_0)_{ab}|^2\big)\right]\right).
 \end{aligned}}
 Indeed the leading pair drift is $-2T^0+T^0\Gamma^{-1}T^0$ by the first equality of \eqref{eq-A4-4-89}. Its projected drift is $-\mathcal L\Gamma^{-1}\mathcal L$, since $T^0\mathbf1=c$. Symmetry of $C$ gives both zero marginals after projection.

From \eqref{eq-A4-4-71}, \eqref{eq-A4-4-72}, \eqref{eq-A4-4-80}, \eqref{eq-A4-4-89} one has 
\dsp{A4-4-95}{}{h_{a,0}(Y)^2+\mathbf E_0 h_{a,0}(A_1)^2\le C_*J/\mf,\qquad
 \mathbf E_0\big(h_{a,6}(A_0)^2+h_{a,6}(A_0+A_1)^2\big)\le C_* .}
 For example, the cross drift with $r_a+r_b$ is bounded in squared row norm by $C_*J/\mf$ times $\mathbf E_0h_{a,0}(N)^2$ by pointwise Cauchy--Schwarz. For the difference of squares in \eqref{eq-A4-4-94} bound its absolute value by $|(A_1)_{ab}|(|(A_0+A_1)_{ab}|+|(A_0)_{ab}|)$. Put all six displacement powers on the factor with bounded weighted row norm. The same procedure with $Y$ puts the weight on $C$. Row Cauchy--Schwarz then gives \eqref{eq-A4-4-91}, including the factor $c_a$ from the normalization in \eqref{eq-A4-4-89}. The projection costs at most two since $R_{aa}=1$.

\textbf{Single output.} Test $\mathscr D$ in row $a$ by $f_a-f_b$. Formula \eqref{eq-A4-4-90} bounds the part involving $N$, splitting into real and imaginary parts if necessary. The remaining term is $\sum_bP_{ab}(f_a-f_b)(r_a+r_b)$. By the pointwise bound in \eqref{eq-A4-4-72} and Cauchy--Schwarz in the Markov row its variance is at most $C_q J V_a(f)/\mf$. This gives the first line of \eqref{eq-A4-4-92}.

\textbf{Two tests.} Here it is important to keep the normalization legs. For a complex field $z$ introduce the real differentiable family 
\dsp{A4-4-96}{}{C(z)=[\sqrt{1+\Im z}]\,(C^{-1}-[z])^{-1}[\sqrt{1+\Im z}],\quad
 \mathcal L(z)=\mathscr D\big((|C(z)_{ab}|^2/\mf)_{ab}\big).}
 Use $D_z$ for differentiation at zero along $z$ with a real parameter. For small $z$ this matrix satisfies $\Im C(z)^{-1}=-I$, so the unprojected row sums are $\Im C(z)_{aa}/\mf$. Symmetry is preserved. The derivative of $C(z)$ is $C[z]C+([\Im z]C+C[\Im z])/2$. Thus $\mathrm d\mathcal N=D_{-\xi}\mathcal L$ because $\Im(-\xi)=r$.

For real tests set $F_x=[f-f_x]$, $G_x=[g-g_x]$. At a single insertion $x$ one can subtract $f_x,g_x$ because that derivative of $\mathcal L$ has both zero marginals. After subtraction the derivatives of the exterior square roots vanish in the tested pair and its diagonal part. Using the row sums for the diagonal part gives the exact expression 
\dsp{A4-4-97}{F20}{f^\top D_z\mathcal L\,g
 =\frac1\mf\sum_x\Big(
    \Im\!\left(z_x(CF_xG_x C)_{xx}\right)
    -2\Re\!\left(z_x(CG_x C^*F_x C)_{xx}\right)\Big).}
 Both entries inside the parentheses are bounded in modulus, before multiplication by $z_x$, by $\mf c_x\sqrt{V_x(f)V_x(g)}$ by Cauchy--Schwarz on the two outside legs and $\|C\|\le1$. The first bound of \eqref{eq-A4-4-72} applied to $z=-\xi$ proves the second line of \eqref{eq-A4-4-92}. Complex tests follow by splitting. The identity holds for arbitrary frozen tests, including predictable ones. The use of backward paths must proceed via primitive estimates and pathwise integration by parts.

\subsubsection{Additional gain for two smooth tests}\label{sc-A4-7}
For long intervals the factor $\mf^{-1}$ in the smooth error below is essential. We obtain it from the centered derivatives and a Hilbert--Schmidt estimate averaged over each cell. Let $i(x)$ denote a current cell and take numbers $\alpha_i,\sigma_i\ge0$ with 
\dsp{A4-4-98}{}{|f_a-f_x|\le\alpha_{i(x)} R_{ax}^3,\qquad
 |g_a-g_x|\le\sigma_{i(x)} R_{ax}^3 .}
 Then the error of \eqref{eq-A4-4-91} satisfies 
\dsp{A4-4-99}{F21}{|f^\top\mathcal R g|
  \le C_* J^2\,\frac{\mathcal A^2}{\mf}\,
        \left(\sum_i\alpha_i^2\right)^{1/2}
        \left(\sum_i\sigma_i^2\right)^{1/2}.}

\textbf{Centered second derivatives.} Use the family of \S\ref{sc-A4-6}. In directions appearing twice, expectations of differential coefficients are understood per unit time. The exact drift identity is 
\dsp{A4-4-100}{F22}{\mathcal R=D_v\mathcal L+
   \mathbf E_0\left(-D_ZD_u\mathcal L+\tfrac12D_u^2\mathcal L\right).}
 To check the identity expand $C(z)$ to order two with $z=-Z+u$ and deterministic first variation $v$. The mixed and $u$ squares of its middle inverse give $CBC$, and the exterior factors give exactly the normalization, cross and scalar terms of $Y$ in \eqref{eq-A4-4-94}. The real pure $Z$ square of the inverse is omitted because it canceled in \eqref{eq-A4-4-70}. The pair variation with $Z$ alone was included in the leading drift of \eqref{eq-A4-4-91}. Thus the mixed and $u$ second variations, including the quadratic term of the pair, give precisely \eqref{eq-A4-4-94}. Equivalently the quadratic correction in \eqref{eq-A4-4-100} is one half the contracted difference $D_{-Z+u}^2-D_{-Z}^2$.

When differentiating \eqref{eq-A4-4-97} in a further direction $z'$ replace each $C$ by $C[z']C+([\Im z']C+C[\Im z'])/2$ in turn, also using the adjoint rule. Replace $z_x$ by $-z_x\Im z'_x$ in one additional term. To verify the latter rule, starting from $C(t z')$ an added direction $z$ in the original inverse uses the direction $z/(1+t\Im z')$ in the normalized frame. This follows by canceling the two real diagonal factors in the inverse definition. Since $Z$ is real the additional term and all normalization derivatives are zero when $z'=Z$.

\textbf{Bounds.} Work with real $f,g$ first. In \eqref{eq-A4-4-97} the $v$ term is bounded by 
\dsp{A4-4-101}{}{C_*\sum_x c_x|v_x|\,\alpha_{i(x)}\sigma_{i(x)}
 \le C_* J^{3/4}\mathcal A\,\mf^{-1}\sum_i\alpha_i\sigma_i}
 by \eqref{eq-A4-4-80}, bounded cell mass and $I_6$. Consider one second derivative with the source $u_x$ and an insertion $\pm Z$ or $u$ in an inverse. The term to estimate before the outside $1/\mf$ has the form $\mathbf E_0\,u_x\sum_a Y_{xa} z'_a X_{ax}$ or the corresponding expression with conjugated entries. For a counting column $X_{\cdot x}$ and row $Y_{x\cdot}$ write $H(X)$ and $K(X)$ for their counting $2$ and $4,c$ norms, using the same notation for $Y$. The mixed covariance after \eqref{eq-A4-4-73} gives 
\dsp{A4-4-102}{numbered}{\left|\mathbf E_0\,u_x\sum_a Y_{xa} Z_a X_{ax}\right|
 \le \frac{C_q\sqrt J}{\mf}
        \left(\sum_a c_a^{-1}|Y_{xa}X_{ax}|^2\right)^{1/2}
 \le \frac{C_q\sqrt J}{\mf}K(Y)K(X).}
 With $u_a,\bar u_a$ or $r_a$ instead of $Z_a$, the bound is $C_q J H(Y)H(X)/\mf$ by \eqref{eq-A4-4-72}.

We estimate both legs in square sum over $x$ in one cell $I$.
Put $s_x=\sqrt{\mf c_x}$ and write $\alpha=\alpha_I$,
$\sigma=\sigma_I$. For $T=C,C^*$, $H(Te_x)=s_x$ and
$K(Te_x)\le s_x J^{1/4}$. In $H$, multiplying this column by
$F_x$, $G_x$ or $F_xG_x$ costs at most $C_*\alpha$,
$C_*\sigma$ or $C_*\alpha\sigma$ times $s_x$ by $I_{12}$.
Since $\sum_{x\in I}s_x^2\le C_*\mf$, it remains to handle
two tests separated by a resolvent.

\paragraph{Two separated tests.}
For $T,T'\in\{C,C^*\}$ we claim
\begin{equation}\label{eq:two-separated}
 \left(\sum_{x\in I}\|F_x T G_x T'e_x\|_2^2\right)^{1/2}
 \le C_*\sqrt\mf\,\alpha\sigma .
\end{equation}
Write $R_{KJ}=1+\operatorname{dist}(K,J)/\ell$ for cells.
Every block $T_{KJ}$ is a contraction, and
\[
 \|T_{KJ}\|_{\rm HS}^2
 =\mf\sum_{z\in J}c_z\sum_{y\in K}P_{zy}
 \le C_*\mf R_{KJ}^{-40}
\]
by $I_{40}$ and bounded cell mass. Fix $o\in I$ and write
$F_x=F_o-(f_x-f_o)\mathrm{Id}$, and similarly for $G_x$.
The scalar differences now act as diagonal multipliers on the
input columns. With intermediate cell $J$ and output cell $K$
the four products thus have total Hilbert--Schmidt norm at most
\[
 C_*\alpha\sigma R_{KJ}^3 R_{JI}^6
 \min\{\|T_{KJ}\|_{\rm HS},\|T'_{JI}\|_{\rm HS}\}
 \le C_*\sqrt\mf\,\alpha\sigma R_{KJ}^{-7} R_{JI}^{-4}.
\]
Here $R_{KI}\lesssim R_{KJ}R_{JI}$, and we used the geometric mean
of the two block bounds. Both powers are summable in the plane,
proving \eqref{eq:two-separated}. The same proof applies after
transposition or exchanging the tests.

\paragraph{Summing the insertions.}
At a middle inverse in $CG_x C^*F_x C$ each leg carries one test.
At an outer inverse one leg is a single resolvent column and the
other carries both tests. In each case the last resolvent next to
a $Z$ insertion maps $H$ to $K$ at cost $\mathcal A$ by
\eqref{eq-A4-4-79}. The preceding square sums and Cauchy--Schwarz
over $x\in I$ give
\[
 \sum_{x\in I}K(Y)K(X)\le
 C_* J^{1/4}\mathcal A^2\mf\alpha\sigma,\qquad
 \sum_{x\in I}H(Y)H(X)\le C_*\mf\alpha\sigma .
\]
For a normalization derivative the second estimate suffices.
An interior diagonal commutes with the adjacent test, so the tests
either lie on separate columns or are covered by
\eqref{eq:two-separated}. At an exterior endpoint, including the
derivative of $u_x$, use the entry bounds after \eqref{eq-A4-4-97}
and $\mathbf E_0|u_x|^2\le C_qJ/\mf$.
Substitute in \eqref{eq-A4-4-102} and its $u$ analogue, restore
the outside $1/\mf$ and sum over $I$ by Cauchy--Schwarz. This proves
\eqref{eq-A4-4-99}. Real and imaginary parts give the complex case.

\subsection{Analytic stability and the mass field}\label{ch-A5}
The analytic derivative must stay strictly contractive even as the imaginary parts at different sites separate. In counting coordinates its leading drift is $-Q+Q^2$, so the contribution from each earlier unit interval is exponentially damped in the estimate of $\|Q\|$. The relative equation for the diagonal field gives a second comparison on the same intervals, controlling the change of the measure $c$ through increments of $\log y$.

\setlength{\abovedisplayskip}{11pt plus 3pt minus 6pt}\setlength{\belowdisplayskip}{11pt plus 3pt minus 6pt}

\subsubsection{Conventions and hypotheses}\label{sc-A5-1}
On any continuous interval, condition on the incoming history and use the notation of \hyperref[ch-A4]{the implicit response}. Assume $\|Q\|\le q<1$, $J_0\le J$ with $J\ge1$, $\|C\|_{4/3,c\to4,c}\le\mathcal A^2$, $I_8\le C$ and $c(B_{R\ell})\le C R^2$ for $R\ge1$. Stop all integrands at the common stopping time $\tau$. Measure time from the start of this interval and assume $\|Q(0)\|\le q_0<q$. Its duration is at most $p=1+\log V$. The probability bounds below cost at most $V^{-D_0}$ for any fixed $D_0>0$, with the same convention for polynomially many prescribed tests after increasing the constants.

\subsubsection{Relative scalar coefficients}\label{sc-A5-2}
Retain $Z,u,v,\xi,g$ from \S\ref{sc-A4-2}, writing $\mathbf E_s,R,\mathcal B$ for $\mathbf E_0,\mathcal S,B$ and $L_\xi=C[\xi]C$. In physical coordinates \eqref{eq-A4-4-70} reads
\dsp{A5-5-119}{M1}{\beta[\sqrt y]\,dG\,[\sqrt y]=-L_\xi+C\mathcal V C\,ds,\qquad
 \mathcal V=[v]+\mathcal B,\qquad
 \mathcal B=\mathbf E_s([\xi]C[\xi]-[Z]C[Z]).}
 with
\dsp{A5-5-120}{M2}{u=-\mathcal Q(Z-u),\quad \xi=R Z,\qquad
 v=R g,\quad g_a=(C\mathcal B C)_{aa}/(\mf c_a).}
 In particular, by \eqref{eq-A4-4-72}, for $w=\xi,u$,
\dsp{A5-5-121}{M3}{\mathbf E_s\Big|\sum_a c_a f_a w_a\Big|^2
 \le\frac{\alpha_w^2\|f\|_{L^2(c)}^2}{\mf(1-q)^2},\quad
 \alpha_\xi=1,\quad\alpha_u=q,\qquad
 \sup_a\mathbf E_s |u_a|^2\le\frac{J}{\mf(1-q)^2}.}

Equation \eqref{eq-A4-4-76} gives $\|\mathcal B\|\le C_q\sqrt{J/\mf}$ using just the gap and $J_0$.
 Both outer column norms are $\sqrt{\mf c_a}$, so $\|g\|_\infty\le\|\mathcal B\|$. On polynomial proxies, if $V,c_a,c_a^{-1}$ are polynomially bounded in $\mf$, this already gives
\[
 \|v\|_\infty+\|\mathcal V\|\le C_q(1+\log\mf)\sqrt{J/\mf},
\]
with constants depending also on the polynomial bounds. Indeed $|\mathcal Q^j f|\le P^j|f|$ bounds each power in supremum norm by one. After $C(1+\log\mf)$ powers the gap $q$ pays the polynomial cost of changing norms and the geometric tail sums to $O(1)$.

For $j\ge1$, split the input to $\mathcal Q^j$ at scaled distance $j^2$ from the output label. The inner part costs at most $C\sqrt J q^{j-1}j^2\|f\|_\infty$ by the row bound and the ball hypothesis. The outer part costs at most $I_8 j^{-8}\|f\|_\infty$. Namely $|\mathcal Q^j f|\le P^j |f|$ and the eighth moment of total displacement of a $j$-step chain with this fixed $P$ is at most $I_8 j^8$ by convexity and the triangle inequality. Summing proves 
\dsp{A5-5-123}{M4}{\|R\|_{\infty\to\infty}\le C\sqrt J,\qquad
 \|v\|_\infty+\|\mathcal V\|\le C J/\sqrt \mf.}
 The proof uses the incoming volume bound only. There is no use of a sharpened scalar or spatial estimate.

\subsubsection{Temporal comparison}\label{sc-A5-3}
Put
\dsp{A5-5-126}{}{\epsilon_y=C_{D_0}\left(\sqrt{pJ/\mf}+J/\sqrt \mf\right).}
 For all $0\le r\le s\le\tau$ simultaneously, 
\dsp{A5-5-127}{M6}{\begin{aligned}
 |\log(y_a(s)/y_a(r))|&\le\epsilon_y(1+s-r),\\
 e^{-(s-r)-2\epsilon_y(1+s-r)}
 \le c_a(s)/c_a(r)&\le e^{-(s-r)+2\epsilon_y(1+s-r)} .
 \end{aligned}}
 Indeed $d\log y_a=\Im u_a+(\Im v_a-\frac12\mathbf E_s(\Im u_a)^2)\,ds$. The bracket rate is at most $C J/\mf$ and the absolute drift rate at most $C J/\sqrt \mf$. Apply the exponential martingale inequality to both signs of the martingale part on each deterministic unit interval, stopped at $\tau$, and union over $O(1+p)$ intervals, labels and prescribed paths. Any two points of one interval cost at most twice the primitive maximum plus the drift bound. An arbitrary interval meets at most $2+s-r$ unit intervals of positive length. Absorb the fixed factors in $C_{D_0}$.

\subsubsection{Analytic gap}\label{sc-A5-4}
Here $Q$ denotes the counting matrix throughout. Under the stopped hypotheses of \S\ref{sc-A5-1} one has, with the same probability convention, 
\dsp{A5-5-129}{M7}{\|Q(s)\|\le e^{-s}q_0+(1-e^{-s})(q^2+C J/\sqrt \mf)
    +C_{D_0}\mathcal A J^{1/4}\sqrt{p/\mf},\qquad s\le\tau .}
 Thus the $q$-guard improves strictly, for example to $(q+\max(q_0,q^2))/2$, whenever $J/\sqrt \mf+\mathcal A J^{1/4}\sqrt{p/\mf}=o(1)$. It also improves whenever the sum of the two error terms in \eqref{eq-A5-5-129} is smaller than half the fixed gap margin.

For counting matrices put 
\dsp{A5-5-130}{}{\mathscr P(X,Y)_{ab}=X_{ab}Y_{ba}/(\mf\sqrt{c_a c_b}),
 \qquad F_x=[x/\sqrt c].}
 Then $x^*\mathscr P(X,Y)z=\mf^{-1}\operatorname{Tr}(F_x^* X F_z Y)$ and $\|F_x C\|_{\rm HS}^2=\|C F_x\|_{\rm HS}^2=\mf\|x\|_2^2$. Since $Q_{ab}=\beta G_{ab}^2$ has no $y$ legs, differentiation with \eqref{eq-A5-5-119} gives 
\dsp{A5-5-131}{}{\begin{aligned}
 dQ&=d\mathcal N+
 \big(-Q+\mathscr P(C\mathcal V C,C)+\mathscr P(C,C\mathcal V C)
      +\mathbf E_s\mathscr P(L_\xi,L_\xi)\big)ds,\\
 d\mathcal N&=-\mathscr P(L_\xi,C)-\mathscr P(C,L_\xi).
 \end{aligned}}
 All masses here are frozen in the differential on the right. Hilbert--Schmidt Cauchy--Schwarz in the trace pairing bounds each drift term containing $\mathcal V$ by $\|\mathcal V\|$. Write $L_f=C[f]C$. The scalar covariance and Ward identity give 
\dsp{A5-5-132}{}{\mathbf E_s\mathscr P(L_Z,L_Z)=Q^2,\qquad
 \mathbf E_s L_Z L_Z^*=\Im C,\qquad
 \mathbf E_s L_u L_u^*\preceq C_q(J/\mf)\Im C .}
 For the first identity the $(a,b)$ entry is the sum of $C_{aj}^2 C_{jb}^2/(\mf^2 c_j\sqrt{c_a c_b})$. For the second, $\mathbf E_s\big([Z]CC^*[Z]\big)=I$. For the third use $CC^*\preceq I$ between the diagonal multipliers and \eqref{eq-A5-5-121}. Thus in the trace pairing the two mixed terms with $L_Z,L_u$ have norm at most $C_q\sqrt{J/\mf}$ and the pure $L_u$ term at most $C_q J/\mf$. In particular the drift has the form $-Q+Q^2+\mathcal E$ with $\|\mathcal E\|\le C J/\sqrt \mf$.

For the brackets let $x=[\sqrt c]f$ be a counting unit vector. In density coordinates $\mathscr P(L_\xi,C)x$ is the negative of the test in \eqref{eq-A4-4-90} with $\Phi$ in place of $\overline\Phi$. Integrating its variance and using stationarity of $c$ yields
\[
 \mathbf E_s\|\mathscr P(L_\xi,C)x\|_2^2
 \le C_q\sqrt J\,\mathcal A^2/\mf .
\]
The two terms in $d\mathcal N$ agree by symmetry. Conjugating $x$ gives the adjoint estimate. Thus both matrix brackets have this bound up to a constant.

The same calculation applies to $K_{ab}=\beta|G_{ab}|^2$ by conjugating the second factor in every $\mathscr P$. The bare contraction then gives $K^2$, the trace bounds are unchanged, and the original conjugated test of \eqref{eq-A4-4-90} gives the bracket. In both cases the drift after subtracting the linear and quadratic terms is bounded by
$2\|\mathcal V\|+C_q(\sqrt{J/\mf}+J/\mf)$.
These coefficient bounds need only the gap, $J_0\le J$, global smoothing and the indicated drift norm.

For the martingale part we use the trace exponential method for
continuous matrix martingales \cite{BGM}. We give the estimate with
the stopping rule and dilation used here.

For completeness, let $X$ be the Hermitian dilation of the stopped increment of $\mathcal N$ from the start of one deterministic unit interval. Its square bracket rate satisfies $\mathbf E_s(dX)^2\preceq \sigma^2 I$ with $\sigma^2=C_q\sqrt J\mathcal A^2/\mf$. Then 
\dsp{A5-5-134}{}{\Pr\{\sup\|X\|\ge r\}\le 2V e^{-r^2/(2\sigma^2)}.}
 To see this, the second derivative of $\operatorname{Tr}e^A$ in a Hermitian direction $B$ is at most $\operatorname{Tr}(e^A B^2)$. In a basis diagonalizing $A$ the coefficients of $|B_{ij}|^2$ are the divided differences $(e^{a_i}-e^{a_j})/(a_i-a_j)$, bounded by $(e^{a_i}+e^{a_j})/2$ by convexity, with the continuous value at equality. Itô's formula makes $e^{-\lambda^2\sigma^2 t/2}\operatorname{Tr} e^{\lambda X_t}$ a nonnegative local supermartingale in elapsed interval time, hence a supermartingale by localization and Fatou. Stop at the first hit and use $\lambda_{\max}(X)=\|X\|$ for a dilation, then optimize $\lambda$. Taking $r=C_{D_0}\mathcal A J^{1/4}\sqrt{p/\mf}$ pays the union over intervals and paths. On this event each interval $[u,v]\subset[0,s]$ beginning at an integer and ending at the next integer or $s$ contributes at most $2r e^{-(s-v)}$ to $\|\int_0^s e^{-(s-t)}d\mathcal N_t\|$ by integration by parts. Sum the geometric series and use $\|Q^2\|\le q^2$ under the stopped drift integral to obtain \eqref{eq-A5-5-129}. No estimate of a future-dependent stochastic integrand enters the proof.

\subsubsection{Local drift for the empirical estimate}\label{sc-A5-6}
For any fixed $\rho_0>0$ and any square $B$ of side $R\ge\rho_0\ell$, we have
\dsp{A5-5-143}{M11}{\|1_B v\|_{L^2(c)}\le C_{\rho_0}\sqrt h\,R\,J^{3/4}\mathcal A/\mf.}
In particular $\|1_B [y]v\|_2\le C_{\rho_0}R J^{3/4}\mathcal A/\mf$ in counting measure. Indeed the local part of \eqref{eq-A4-4-80} needs only $I_8$ as a displacement input. The trace pairing \eqref{eq-A4-4-81} uses the unweighted row bound in \eqref{eq-A4-4-73}, the global smoothing estimate \eqref{eq-A4-4-79} and $I_4$. The conjugation of $\mathcal Q$ by $(1+\epsilon\rho)^{-2}$ about the cell center needs only $I_2$. Thus the same argument gives $\|1_U v\|_{L^2(c)}\le C J^{3/4}\mathcal A/\mf$ on each scaled unit ball $U$. Cover $B$ by at most $C_{\rho_0}hR^2$ such balls and sum squares to obtain \eqref{eq-A5-5-143}.

\clearpage
\section{Propagation of the spatial quadratic form}\label{sec:comparison}

\subsection{Spatial comparison on a moving grid}\label{ch-A6}
The quadratic drift of the spatial form suggests minimizing the sum of the incoming energy and the kinetic cost $\int_i^t\|\dot z(s)\|_s^2\,ds$ over paths with a prescribed endpoint. A path obtained by solving backwards depends on later increments of the noise. Testing martingale primitives on the incoming grid and integrating by parts gives an error uniform over these paths, so the minimum can be compared with the cell energy at the current length.

\subsubsection{Maximal averages on the torus}\label{sc-A6-3}
We record the periodic form of the Hardy--Littlewood maximal
inequality \cite{HL}, including the argument for the range of
squares used below.

Let $g$ be a nonnegative function on a square torus of side $L$. For a lattice input extend by unit squares. Let $G$ be the centered maximal average over squares of the periodic extension. Then $\|G\|_2^2\le C\|g\|_2^2$. Averages on sides above $L$ cost at most four times the full average. For smaller sides the measure above $\lambda$ is bounded by $C\lambda^{-1}\int_{\{g>\lambda/2\}}g$. Cover a compact part of that level set by finitely many witness squares in a fixed enlargement of one period, choose disjoint ones in decreasing size, and cover by their triples. On each selected square the truncated integral pays at least half the threshold times its area. Integrating in $\lambda$ gives the squared bound.

\subsubsection{Testing the stopped martingale}\label{sc-A6-4}
For the vector estimate we apply the hyperbolic cosine test of
\cite[\S3]{Pinelis} to a continuous martingale. For matrices we
use the accumulated quadratic variation in the trace exponential
argument \cite{BGM}.

Condition on the starting history and take all primitives from zero with stopped integrands. For a continuous vector martingale with trace bracket at most $v$, the norm maximum has tail at most $2e^{-x^2/(2v)}$ for $x>0$. The Hessian of $\cosh(\lambda\|X\|)$ is bounded by $\lambda^2\cosh(\lambda\|X\|)I$, including at zero. Multiplication by the exponential of $-\lambda^2/2$ times accumulated trace bracket thus gives a nonnegative supermartingale. Stop at a crossing and optimize in $\lambda$. Complex coordinates count as real pairs.

For a real symmetric $V$ by $V$ matrix with $\mathcal V=\int(dX)^2\preceq vI$ the operator norm tail is $2V e^{-x^2/(2v)}$. Apply the trace Hessian bound of \S\ref{sc-A5-4} at $Y=\lambda X-\lambda^2\mathcal V/2$. Since $D\operatorname{Tr}\exp(Y)[B]=\operatorname{Tr}(e^Y B)$ even for noncommuting $B$, the compensator cancels the Hessian upper bound. Thus $\operatorname{Tr}e^Y$ is a supermartingale by localization and Fatou. Apply the same crossing argument to both signs.

\subsubsection{Spatial hypotheses}\label{sc-A16-1}
We use the coefficients of \S\ref{ch-A4} to prove a single stopped estimate for continuous paths and for paths with returns. The tests use the torus of incoming cells. No mass estimate is needed below that length.
Take $\mf\to\infty$. At the initial time $i$ fix the horizon $T$, the size $L$ and the starting state by conditioning on the history there. Fresh Brownian increments have the law in \S\ref{sc-A17-1} in this filtration. Let $V=L^2$, $p=1+\log V$, $\mf=1/\gamma$, $\ell_s=\mf e^{s/2}$, $2\le\ell_i\le\ell_T\le L$. In particular $T-i\le p$. Write $h_s=\ell_s^{-2}$, $c_s(a)=h_s y_a(s)^2>0$, $\Gamma_s=[c_s]$, $\rho_{ab}=\operatorname{dist}(a,b)/\ell_s$ and $R_{ab}=1+\rho_{ab}$ with periodic graph distance. At the current time $s$, $P_{ab}=D_{ab}c_s(b)$ has nonnegative symmetric density $D$ and is Markov. Hence $\mathcal L_s=\Gamma_s(I-P_s)$ is real symmetric and nonnegative. Write 
\dsp{A16-16-582}{}{E_s(f)=f^\top\mathcal L_s f,\qquad
 \|f\|_s^2=\sum_a c_s(a)|f_a|^2,\qquad
 J_j(s)=\sup_a\sum_b c_s(b)\rho_{ab}^{2j}D_{ab}^2}
 with weight one at $j=0$. Forms are on real fields unless explicitly extended by taking real and imaginary parts.

Here are the spatial hypotheses up to a common stop $\tau\le T$.

\begin{itemize}
\item
On product grids of intervals of lengths comparable to $\ell_s$, cell masses are bounded above and below by positive constants. We need this on the specified grids, including the dyadic grids below. Their side ratios to $\ell_s$ are confined to fixed compact subintervals of $(0,\infty)$. The upper bound on squares of side comparable to $\ell_s$ gives $c_s(B(a,R\ell_s))\le C R^2$ for $R\ge1$. For $i\le v\le s\le\tau$ within a continuous interval assume 
\dsp{B3-3-35}{ES1}{|\log(c_s(a)/c_v(a))+(s-v)|\le\eta(1+s-v),\qquad 0\le\eta\le1/4 .}

\item
On one incoming grid assume $b_{\rm in}\mathcal D_{c(i),i}\le E_i\le B_{\rm in}\mathcal D_{c(i),i}$ with $0<b_{\rm in}\le B_{\rm in}<\infty$. For clarity, with $f_I$ the $c_s$ mean on $I$ and $I\sim I'$ nearest grid neighbors, set 
\dsp{A16-16-584}{}{\mathcal D_{c,s}(f)=\sum_I\sum_{a\in I}c_s(a)|f_a-f_I|^2+
        \sum_{I\sim I'}|f_I-f_{I'}|^2,\qquad
 B_s(f)^2=\sum_I\left(\sum_{a\in I}c_s(a)|f_a|\right)^2.}
 For compactness assume fixed \textbf{incoming} bounds on $J_0(i),J_{60}(i)$. The first may be replaced by a fixed bound on $U_r(i)=\sup_a\sum_b c_i(b)D_{ab}(i)^r$ for one fixed $1<r\le2$. This permits a logarithmic incoming $J_0$ in the deterministic estimates.

\item
Use \S\ref{sc-A4-1}--\S\ref{sc-A4-7} with fixed bounds on $J_0,J_{60}$,
the analytic gap, volume and the global $4/3\to4$ norm. The deterministic crude bounds on the field and reciprocal imaginary part may depend on the size. The formulas need hold almost everywhere through the stop, with continuous primitives up to contact. The assumptions on the measures used in the stochastic tests may first be imposed with slack, then improved on a separate event as in \S\ref{sc-A17-3}. Use zero stochastic integrands after stopping.

\end{itemize}
Call the incoming form, geometry and mass bounds the basic data. Include the incoming moments for compactness and tightness. Stochastic constants $C_*$ may use all fixed provisional bounds.

\textbf{Changes of grid.} Both $\mathcal D_{c,s}$ and $B_s^2$ are equivalent on the specified comparable grids. For $B_s^2$ use bounded overlap in both directions. For $\mathcal D_{c,s}$, fix a new cell or two adjacent new cells. Compare the field to one old mean on an intersecting cell. Each intersecting old mean differs from this mean along a bounded chain of old edges in a bounded enlargement. Thus the integral of squared error is bounded by the old variances and squared edge differences there, using the upper masses. This pays the new variance by minimization, and the difference of new means by the lower masses. Summation costs bounded overlap, and one can exchange the grids. Also $\mathcal D_{c,s}(g)\le C\|g\|_s^2$ by Jensen and the lower masses.

\subsection{Comparison with or without interventions}\label{ch-B3}\label{ch-A16}
\subsubsection{Returns and the action}\label{sc-B3-1}
Take a deterministic schedule $t_j\in(i,T]$ with gaps at least $d_0>0$, possibly empty. Include both traces $t_j^-<t_j^+$, allowing a stop at the incoming trace. Assume the continuous hypotheses of \S\ref{sc-A16-1} through each one-sided trace, with the original conditional law for future increments given the history including completed returns. The temporal comparison \eqref{eq-B3-3-35} is required only between returns.

Write $a_s=\sqrt{c_s}$ pointwise. At a return use a comparable product grid and let $F$ have the $c^+$ mean $F_I$ of $f$ on each cell. Assume
\dsp{B3-3-36}{ES2}{\begin{aligned}
 &\sup_I\|1_I(a^+-a^-)\|_2\le\lambda_j,\qquad
 \mathcal T_j f=F+\frac{a^+}{a^-}(f-F),\\
 &|E^+(f)-E^-(\mathcal T_j f)|\le\lambda_j\mathcal D_{c^+}(f),
 \qquad \sum_{j:\,t_j^+\ {\rm reached}}\lambda_j\le\Lambda .
 \end{aligned}}
This is the transfer of \S\ref{ch-B20}, \eqref{eq-B20-20-749}--\eqref{eq-B20-20-750}, with $\lambda_j=C_*r_j/\mf$ for the local rank ceilings. The errors may be random. Decide whether to accept each update from the history through that time, stopping before any jump exceeding the remaining allowance. Constants in deterministic estimates may also depend on $d_0$. For nonempty schedules take $\Lambda,\eta$ sufficiently small in terms of the basic data and $d_0$.

Use finite-action paths, absolutely continuous on each piece, with $z(t_j^-)=\mathcal T_j z(t_j^+)$. Define
\dsp{B3-3-38}{}{A_t(z)= E_i(z(i))+\int_i^t\|\dot z\|_s^2\,ds,\qquad
 \mathfrak F_t(g)=\inf_{z(t)=g} A_t(z).}
On each continuous piece use integration by parts for the matrix primitives,
\dsp{A16-16-586}{}{\int_v^u w^\top dX\,z=[w^\top X z]_v^u-
             \int_v^u(\dot w^\top X z+w^\top X\dot z)\,ds,}
and add the jump pairing
\dsp{B3-3-39}{}{\mathfrak J_t(w,z)=\sum_{t_j^+\le t}\big\{
 (w^+)^\top\mathcal L^+ z^+-(w^-)^\top\mathcal L^- z^-\big\}.}

\textbf{Stopped comparison.} Write $d\mathcal L=-\mathcal L\Gamma^{-1}\mathcal L\,ds+d\mathcal N+\mathcal R\,ds$ as in \eqref{eq-A4-4-91}. For any fixed $D>0$ outside conditional probability $V^{-D}$ at entrance, simultaneously for all reached $t$ and all paths,
\dsp{A16-16-587}{LS1}{\left|\int_i^t w^\top(d\mathcal N+\mathcal R\,ds)z\right|
 \le\epsilon\sqrt{A_t(w)A_t(z)},\qquad
 \epsilon=C_{*,D}\left(\sqrt{p/\mf}+p/\mf\right).}
The paths and $t$ can be chosen after observing the experiment, with no conditioning on later survival. With $e=\epsilon+C\Lambda<1$ and every $g$,
\dsp{A16-16-588}{LS2}{(1-e)\mathfrak F_t(g)\le E_t(g)\le
                   \frac{(1+e)^2}{1-e}\mathfrak F_t(g).}
For $e\le1/2$ this gives, with constants depending only on the basic data and $d_0$,
\dsp{A16-16-589}{LS3}{b\,\mathcal D_{c,t}(g)\le E_t(g)\le B\,\mathcal D_{c,t}(g) .}
 For any finite list of $\xi>0$, if $e,\eta,\Lambda$ are sufficiently small using the basic data and the requested accuracies, then 
\dsp{A16-16-590}{LS4}{\langle g,P_tg\rangle_{c_t}\le
         \xi\|g\|_t^2+C_\xi B_t(g)^2 .}
 For any finite list of $\omega>0$, using \eqref{eq-A16-16-590} at one sufficiently small tolerance per $\omega$, 
\dsp{A16-16-591}{LS5}{\| (P_{ab}1_{\rho_{ab}\ge R})_{ab}\|_{L^2(c_t)\to L^2(c_t)}
                         \le\omega\quad(R\ge R_*(\omega)).}
Each $C_\xi,R_*(\omega)$ uses only these data and its own accuracy. Take the minimum of the smallness thresholds for a finite list. The provisional guards may thus be chosen after these constants, then $p/\mf$ small for the stochastic estimates. For an empty schedule use $d_0=1,\Lambda=0$, with $0\le\eta\le1/4$ for the path and form comparisons.

\subsubsection{Nested bilinear interpolation}\label{sc-A16-2}
Choose $N=2^n$ with $r_0=L/N\in[\ell_i,2\ell_i)$. Assign each site $a$ to a half-open square of side $r_0$ and index $x(a)\in X=(\mathbb Z/N\mathbb Z)^2$. Write $u^\uparrow(a)=u(x(a))$. For the incoming $c_i$ means $u$ of $f=z(i)$ and the nearest-neighbor energy $G_X(u)=\sum_{x\sim x'}|u(x)-u(x')|^2$,
\dsp{A16-16-593}{}{\|f-u^\uparrow\|_i^2+G_X(u)\le C E_i(f).}
Use dyadic squares $\mathcal Q_j$ on $X$ of side $d_j=2^j$, $0\le j\le n$. Index area means counting measure, so each $Q$ has area $d_j^2$. Identify $Q$ with its physical sites as needed and write $x_Q$ for its lower left corner. On this grid let $u_j$ be the periodic bilinear interpolant with nodal values
\[
 u_j(x_Q)=(2d_j-1)^{-2}\sum_{|x|_\infty<d_j}u(x_Q+x),
\]
summing integer offsets with periodic evaluation. Then $u_0=u$ on $X$ and $u_n$ is constant. Let $\phi_Q$ denote the bilinear nodal hat, one at $x_Q$ and zero at all other vertices of its grid. The spaces are nested, so for $j<n$ the functions $u_j$, $u_{j+1}$ and $h_j=u_j-u_{j+1}$ expand exactly on the same level-$j$ hats. We use
\[
 \sum_{j<n}\sum_{Q\in\mathcal Q_j}A_Q^2\le C G_X(u),
 \qquad A_Q=|h_j(x_Q)|.
\]
Indeed each nodal detail is a filter on $u$ of radius $O(d_j)$, with coefficients $O(d_j^{-2})$ annihilating affine functions before periodic identification of the offsets. This follows from centered averaging and exact bilinear interpolation of affine functions. On each of the four parities of the grid the filters are translates by $2d_j\mathbb Z^2$. Split the unitary Fourier expansion of $u$ at $|q|=1/d_j$ with $q\in(2\pi/N)\mathbb Z^2\cap[-\pi,\pi)^2$. Above the split, Cauchy--Schwarz and bounded overlap give a squared sum at most $C d_j^{-2}\sum_{|q|>1/d_j}|\widehat u(q)|^2$. Below it, including equality, the filter multiplier is $O(d_j^2|q|^2)$ by Taylor's formula. Frequencies remain distinct on each parity since $2/d_j<\pi/d_j$. Parseval on that subgrid therefore costs at most $C d_j^2\sum_{|q|\le1/d_j}|q|^4|\widehat u(q)|^2$, including the sampling factor $(2d_j)^{-2}$. Both dyadic sums cost $C\sum_q |q|^2|\widehat u(q)|^2\le C G_X(u)$.

Write $G_u$ for the centered square maximal average on $X$ of the sum of absolute forward differences. Its squared counting norm is at most $C G_X(u)$ by \S\ref{sc-A6-3}, since a lattice average is bounded by a constant times the continuous maximal function anywhere in the corresponding unit square. For minimal periodic offsets $b$ put $Q+b=Q+d_j b$, $\langle b\rangle=1+|b|$. For $v=u_j$ or $u_{j+1}$ when defined, on the level-$j$ grid,
\[
 |v(x_{Q+b})-v(x_Q)|\le \langle b\rangle^3\alpha_Q,
 \qquad \alpha_Q=C d_j\inf_QG_u,\qquad \sum_{Q\in\mathcal Q_j}\alpha_Q^2\le C E_i(f).
\]
Indeed the nodal values are convex combinations of equal-size averages with centers at distance $O(d_j\langle b\rangle)$. Translate one averaging box to another one step at a time. Each step costs at most $C\langle b\rangle^2\inf_Q G_u$ by enclosing the translated box in a centered square about any point of $Q$.

Start epochs at $s_m=i+2m\log2$, so $m\le n$ and $\ell_s\asymp r_0d_m$ in epoch $m$. Since $\operatorname{dist}_X(x(a),x(b))\le C d_m R_{ab}$, convex interpolation gives
\[
 |u_m^\uparrow(a)-u_m^\uparrow(b)|\le C\alpha_{Q(x(b))} R_{ab}^3 ,
\]
where $Q(x)$ is the unique half-open square containing $x$ at level $m$. On any comparable current grid take maxima over overlapping squares at bounded cost in squared sum.

\subsubsection{The jump relation and the dyadic decomposition}\label{sc-B3-2}
For brevity write $a^\pm=a_{t_j^\pm}$. In the coordinates $b=a^+f$ the jump map is 
\dsp{B3-3-44}{}{a^-\mathcal T_j f=b+(a^--a^+)F,\qquad
 F_I=\frac{\langle 1_I a^+,b\rangle}{\|1_I a^+\|_2^2}.}
 The operator after the identity has norm at most $C\lambda_j$ by the lower masses and \eqref{eq-B3-3-36}. Thus $\mathcal T_j$ is invertible for small $\Lambda$. It fixes constants and its forward and backward norms in the corresponding weighted spaces are at most $1+C\lambda_j$. We will also use 
\dsp{B3-3-45}{ES7}{\mathcal D_{c^-}(\mathcal T_j f)=(1+O(\lambda_j))\mathcal D_{c^+}(f).}
 Indeed $v=a^+(f-F)$ is orthogonal to $a^+$ in each cell. The old means are $F_I+\langle 1_I(a^--a^+),v\rangle/\|1_Ia^-\|_2^2$, so the sum of squared mean shifts is at most $C\lambda_j^2\|v\|_2^2$. The old variance is $\|v\|_2^2$ minus the sum of the squared shifts times their cell masses. Bounded degree proves \eqref{eq-B3-3-45} on this grid.

For a field $u$ write 
\dsp{B3-3-46}{}{\Omega_s(u)^2=\sum_I \operatorname{osc}_I(u)^2}
 on the chosen current grid. At a return, any admissible path satisfies the exact identity 
\dsp{B3-3-47}{}{a^+(z^+-u)=a^-(z^--u)+(a^+-a^-)(F-u)}
 with $F$ the new cell means of $z^+$. Thus, for $H^\pm=\|z^\pm-u\|_\pm$, 
\dsp{B3-3-48}{ES8}{H^+\le(1+C\lambda_j)H^-+C\lambda_j\Omega_{t_j}(u).}
 In fact $\sup_{x\in I}|F_I-u(x)|$ is bounded by $C\|1_I(z^+-u)\|_++\operatorname{osc}_I(u)$. Multiply by the local norm of $a^+-a^-$, sum the squares, and absorb $C\lambda_j H^+$. This estimate applies even when the two measures have arbitrarily large pointwise ratios.

Split epochs at returns into at most $C(d_0)$ pieces, retaining both traces. At a coincidence change interpolants first, then transport, allowing a piece of length zero. By \S\ref{sc-A16-2}, for $s$ in epoch $m$,
\dsp{B3-3-50}{ES9}{\begin{aligned}
 &\Omega_s(u_m^\uparrow)^2+\mathcal D_{c,s}(u_m^\uparrow)\le C E_i(z(i)),\\
 &\|h_{m-1}^\uparrow\|_{s_m}^2\le C\sum_{Q\in\mathcal Q_{m-1}} A_Q^2
       \qquad(m\ge1).
 \end{aligned}}
Indeed use the oscillation bound on neighboring cells with upper masses, and for each detail the bounded nodal hats supported on a fixed enlargement of their squares. At $s_m$ use the incoming trace. More generally on current grids between epochs $m-l$ and $m$, $0\le l\le m$,
\dsp{B3-3-51}{ES10}{\Omega_s(u_{m-l}^\uparrow)^2\le C_l E_i(z(i)).}
Indeed each cell lies within a $C2^l$ enlargement of an intersecting level-$(m-l)$ square. The nodal bound there costs a factor $C_l$, and these square choices have bounded multiplicity.

For the continuous pieces $J$ of an epoch $m$ freeze $\mu_J=c_{\inf J}$ at the starting trace and define 
\dsp{B3-3-52}{}{H_J(z)=\|\sup_{s\in J}|z(s)-u_m^\uparrow|\|_{L^2(\mu_J)},\qquad
 q_J(z)^2=\int_J\|\dot z(s)\|_{L^2(\mu_J)}^2\,ds .}
 We claim 
\dsp{B3-3-53}{ES11}{\sum_J\big(H_J(z)^2+q_J(z)^2\big)\le C A_t(z),\qquad
 \sup_{s\le t}\mathcal D_{c,s}(z(s))\le C A_t(z).}
Track the distance to a fixed field $u_*$ on a continuous segment. By \eqref{eq-B3-3-35} and integration of $\dot z$, with $H(s)=\|z(s)-u_*\|_s$,
\dsp{B3-3-54}{}{H(w)\le e^{\eta/2-(1-\eta)(w-v)/2}H(v)
 +\int_v^w e^{\eta/2-(1-\eta)(w-s)/2}\|\dot z(s)\|_s\,ds.}
At a return use \eqref{eq-B3-3-48}. Propagation from $v$ to $w$, including that of a derivative input, has factor at most
\dsp{B3-3-55}{ES12}{\exp\{C\Lambda+C_{d_0}\eta(1+w-v)-(w-v)/2\}
          \le C e^{-(w-v)/4}.}
Indeed there are $O_{d_0}(1+w-v)$ return-free intervals. With no returns apply \eqref{eq-B3-3-35} across all intervening grid changes, so the exponent uses $\eta/2$ in place of $C_{d_0}\eta$ and allows $\eta\le1/4$.

For $u_*=u_m^\uparrow$ the initial squared distance is at most $C E_i(z(i))$. Changing interpolants adds $\|h_{m-1}^\uparrow\|_{s_m}$ with squared sum bounded by $C E_i(z(i))$ by \eqref{eq-B3-3-50}. The return sources have sum at most $C\Lambda\sqrt{E_i(z(i))}$. Derivative inputs cost $C q_J$ per piece, with $\sum_J q_J^2\le C A_t(z)$ by local comparability. Thus the distances at piece starts have squared sum at most $C A_t(z)$ by convolution on epochs with the summable kernel $C2^{-m/2}$ and bounded multiplicities. Coordinatewise integration gives $H_J\le H(\inf J)+|J|^{1/2}q_J$. This proves \eqref{eq-B3-3-53}, using \eqref{eq-B3-3-50} and $\mathcal D_{c,s}(e)\le C\|e\|_s^2$ on the residual for the second assertion.

\subsubsection{A finite family of primitive tests}\label{sc-A16-3}
Put $V_a(f)=\sum_b P_{ab}|f_a-f_b|^2$. For frozen tests and contractions per unit time we use positive bounds with parameters $v,r_{\rm row},r_{\rm sm}$,
\[
\begin{aligned}
 \mathbf E_s|(\Gamma_s^{-1}d\mathcal N f)_a|^2&\le v V_a(f),\qquad
 \mathbf E_s|f^\top d\mathcal N g|^2\le v\sum_a c_s(a)V_a(f)V_a(g),\\
 \sum_b R_{ab}^6|\mathcal R_{ab}|&\le r_{\rm row} c_s(a),\qquad
 |f^\top\mathcal R g|\le r_{\rm sm}\|\alpha\|_2\|\beta\|_2 .
\end{aligned}
\]
The last estimate is for $|f_a-f_b|\le\alpha_{I(b)}R_{ab}^3$ and similarly for $g,\beta$ on current cells. We require symmetry and zero marginals of $d\mathcal N,\mathcal R$, and $\sup_a\sum_b P_{ab}R_{ab}^{40}\le C_*$. Under the fixed stops these hold with $v,r_{\rm sm}\le C_*/\mf$, $r_{\rm row}\le C_*/\sqrt\mf$ by \eqref{eq-A4-4-91}, \eqref{eq-A4-4-92}, \eqref{eq-A4-4-99} and the displacement estimate of \S\ref{sc-A4-3} using $J_{60}$. In particular $J=1+K_J$ is fixed.

For each piece $J$ of epoch $m$ use primitives from its starting trace after any completed return, stopping integrands at the common stop, with all tests zero if unreached. Put $D_J=[\mu_J]^{-1/2}$ on reached pieces. The following are bounds on the integrated matrix, scalar and trace brackets, respectively. Lift hats to the sites.
\[
\begin{array}{lll}
 D_J\,d\mathcal N\,D_J & C_*v I,\\
 \phi_Q^\top d\mathcal N\,\phi_{Q+b} &
      C_*v\,2^{-2(j-m)}\langle b\rangle^{-24}
      & (Q\in\mathcal Q_j,\ m\le j<n),\\
 1_Q D_J\, d\mathcal N\,\phi_{Q+b} &
      C_*v\,\langle b\rangle^{-24}
      & (Q\in\mathcal Q_m).
\end{array}
\]
Here $1_Q$ restricts output. For the first line sum the row variance using $c_s\asymp\mu_J$ and $\sum_a c_s(a)V_a(f)\le4\|f\|_s^2$. For the last use bounded hats and upper output mass. A large offset requires a transition of scaled length at least $c|b|$, paid by the displacement moment. For the middle line put $W_Q(a)=1+\operatorname{dist}_X(x(a),Q)/d_j$. The hat difference is bounded by $C2^{m-j}R_{ab}$ by its Lipschitz constant, and vanishes unless $W_Q(a)\le C R_{ab}$. Thus $V_a(\phi_Q)\le C_*2^{2(m-j)}W_Q(a)^{-32}$. In the product of two such estimates the larger distance pays 24 offset powers. Summing the remaining decay in $c_s$ costs $C2^{2(j-m)}$. Each piece has length at most $2\log2$.

Divide each primitive maximum by the square root of its stated scalar cap, dropping $I$ in the matrix case. Write $Z_{\rm op}$ for the largest normalized matrix maximum. For either remaining test $\iota=(J,j,Q,b,\text{type})$ write $Z_\iota$ for its normalized maximum and put
\[
 a_\iota=2^{m-j}\langle b\rangle^{-9},\qquad
 K=\max_{x\in X}\sum_{\iota:\,x\in Q}a_\iota Z_\iota^2 .
\]
We first prove a deterministic estimate. Section~\ref{sc-A16-4} controls these maxima by conditional exponential moments along chains of descendant squares. With $N_e$ the number of pieces, the total continuous error on any prefix divided by $\sqrt{A_t(w)A_t(z)}$ is at most
\[
 C_*\big(\sqrt v(Z_{\rm op}+\sqrt K)+r_{\rm row}\sqrt{N_e}+r_{\rm sm}N_e\big),
\]
interpreted multiplicatively if either action vanishes.

For two residuals, integration by parts on $J$ costs $C_*\sqrt v Z_{\rm op}(H_J(w)+q_J(w))(H_J(z)+q_J(z))$. Use \eqref{eq-B3-3-53} to sum. For the remaining terms let $u,v_1$ be the incoming means for $w,z$. Telescope the smooth pair $(u_m,(v_1)_m)$ into
$(h_j(u),(v_1)_j)$ and $(u_{j+1},h_j(v_1))$ for $m\le j<n$. The constant pair vanishes. Expand a detail first. At node $Q$ subtract the other field's value at $x_Q$ on the entire torus by the zero marginal, then expand it on the same hats. By the nodal bounds of \S\ref{sc-A16-2} the resulting sum over scalar tests for the first orientation costs at most
\[
 C_*\sqrt v\sum_{\iota}a_\iota Z_\iota A_Q(u)d_j\inf_Q G_{v_1}.
\]
For the mixed pair use the vector tests, subtracting $(v_1)_m(x_Q)$ separately for each output $Q$. Integration by parts gives the same expression with $j=m$ and $A_Q(u)$ replaced by
\[
 B_{J,Q}=\sup_{s\in J}\|1_Q(w-u_m^\uparrow)\|_{L^2(\mu_J)}
           +\int_J\|1_Q\dot w\|_{L^2(\mu_J)}\,ds .
\]
Disjoint outputs, bounded piece lengths and the coordinatewise supremum in \eqref{eq-B3-3-53} give $\sum_{J,Q} B_{J,Q}^2\le C A_t(w)$. Also $\sum_\iota a_\iota A_Q(u)^2\le C E_i(w(i))$ by summing offsets and gaps at bounded multiplicity. In both cases Cauchy--Schwarz uses
\[
 \sum_\iota a_\iota Z_\iota^2 d_j^2\inf_Q G_{v_1}^2
 \le\sum_{x\in X}G_{v_1}(x)^2\sum_{\iota:\,x\in Q}a_\iota Z_\iota^2
 \le CK E_i(z(i)).
\]
Exchange the paths for the other orientations. All expansions are finite and all maxima include terminal partial pieces. Only the primitives use adapted integrands.

The smooth drift costs $C r_{\rm sm}$ per piece in action units. For the rest use
\dsp{A16-16-609}{}{w^\top\mathcal R z=-\tfrac12\sum_{a,b}\mathcal R_{ab}(w_a-w_b)(z_a-z_b).}
With both arguments equal to a residual $z-u_m^\uparrow$ the absolute sum costs $C r_{\rm row} H_J(z)^2$. For $u_m^\uparrow$ it costs $C r_{\rm row} E_i(z(i))$ by the three-power oscillation bound. Cauchy--Schwarz and \eqref{eq-B3-3-53} give $C r_{\rm row}$ for residual pairs and $C r_{\rm row}\sqrt{N_e}$ for mixed pairs in action units.

\subsubsection{The probability bound}\label{sc-A16-4}
Take any $P_*\ge p$. By \S\ref{sc-A6-4} and a union over $O_{d_0}(p)$ pieces, $Z_{\rm op}^2\le C_{*,D}P_*$ except on conditional probability at most $e^{-DP_*}/2$. For each $x$ and piece $J$, at every level $j$ there is exactly one $Q$ containing $x$. Hence $\sum_{\iota:\,x\in Q,\,J\ {\rm fixed}}a_\iota\le C$ by summability of gaps and offsets. The scalar and vector bounds give $\mathbf E[\exp(Z_\iota^2/8)\mid\mathcal F_{\inf J}]\le2$. By convexity the sum of $a_\iota Z_\iota^2$ for this $x,J$ divided by $8C$ has the same exponential moment bound. This quantity is known by the end of $J$. Backward conditioning bounds the exponential moment for the full chain by $2^{N_e}$, counting also any scheduled but unreached pieces as zero. Since $N_e=O_{d_0}(p)$ and $|X|\le V$, a union over $x$ gives $K\le C_{*,D}P_*$ outside another conditional probability $e^{-DP_*}/2$. This also bounds the area average of the same sums over the descendants of every square. With $P_*=p$ the deterministic estimate proves \eqref{eq-A16-16-587}.

\subsubsection{Endpoint comparison}\label{sc-B3-3}
By polarization with rescaling in \eqref{eq-B3-3-36} and the current energy bound \eqref{eq-B3-3-53}, each jump pairing costs
\dsp{B3-3-61}{}{\lambda_j\sqrt{\mathcal D_{c^+}(w^+)\mathcal D_{c^+}(z^+)}
           \le C\lambda_j\sqrt{A_t(w)A_t(z)}.}
Thus \eqref{eq-A16-16-587} gives
\dsp{B3-3-40}{ES3}{\left|\int_i^t w^\top(d\mathcal N+\mathcal R\,ds)z+\mathfrak J_t(w,z)\right|
 \le e\,\sqrt{A_t(w)A_t(z)},\qquad
 e=\epsilon+C\Lambda .}

For any observed $t,g$ solve $\dot z=\Gamma_s^{-1}\mathcal L_s z$ backwards from $z(t)=g$ on the continuous intervals, transporting by $\mathcal T_j$ at each return. This is a finite-dimensional ordinary differential equation with continuous coefficients on each closed piece. For any admissible $w$, the product rule on these pieces gives 
\dsp{B3-3-62}{}{w(t)^\top\mathcal L_t g=
 w(i)^\top\mathcal L_i z(i)+\int_i^t\langle\dot w,\dot z\rangle_{c_s}\,ds
 +\int_i^t w^\top(d\mathcal N+\mathcal R\,ds)z+\mathfrak J_t(w,z).}
The term from $\mathcal L_s\dot z$ cancels the quadratic drift. With $w=z$ we get $E_t(g)\ge(1-e)A_t(z)$. With $w(t)=g$ the right side is at most $(1+e)\sqrt{A_t(w)A_t(z)}$. Eliminate $A_t(z)$ and take the infimum, obtaining for $e<1$
\dsp{B3-3-41}{ES4}{(1-e)\mathfrak F_t(g)\le E_t(g)
        \le \frac{(1+e)^2}{1-e}\mathfrak F_t(g).}

\subsubsection{Comparison to the current cell energy}\label{sc-B3-4}
By \eqref{eq-B3-3-53}, $\mathcal D_{c,t}(g)\le C\mathfrak F_t(g)$. Conversely, if $t-i<1$, keep the path constant on continuous pieces and pull the endpoint back by the jump maps. Use \eqref{eq-B3-3-45} at the boundedly many jumps and the grid comparison of \S\ref{sc-A16-1}. On a common grid, \eqref{eq-B3-3-35} compares the least squared errors against constants on single cells and adjacent pairs. On a pair this error is the sum of the two variances plus the squared mean difference times the product of the masses divided by their sum. Thus $E_i(z(i))\le C\mathcal D_{c,t}(g)$.

Suppose now $t-i\ge1$ and $t$ is in epoch $m$. Take the $c_t$ means $v_I$ of $g$ on $\mathcal Q_m$. Interpolate these values bilinearly from lower left corners with periodic continuation and sample on $X$, obtaining a field $u$. Then
\dsp{B3-3-63}{ES13}{\|g-u^\uparrow\|_t^2+G_X(u)+\sup_{i\le s\le t}\Omega_s(u^\uparrow)^2
                      \le C\mathcal D_{c,t}(g).}
 For the last bound put $q=2^m$ and write $S_I$ for the sum of absolute grid edge differences around the four corners of $I$, including a bounded neighborhood of $I$. The gradient within or adjacent to $I$ is bounded by $CS_I/q$ per index step. At a previous epoch $b\le m$ each cell meeting $I$ has index diameter at most $C2^b$, and at most $C(q/2^b)^2$ such cells can meet $I$ on a comparable grid. Their total squared oscillation costs at most $CS_I^2$. Sum over $I$. The other bounds follow from the same gradient estimate on $q^2$ sites and the pointwise error from $v_I$ at most $CS_I$, using upper current masses. A single terminal square gives a constant interpolation.

Take $z_0(i)=u^\uparrow$, evolve with zero derivative on continuous intervals and use $\mathcal T_j^{-1}$ at every jump. With fixed target $u^\uparrow$, \eqref{eq-B3-3-48},\eqref{eq-B3-3-55},\eqref{eq-B3-3-63} give 
\dsp{B3-3-64}{}{\|z_0(t)-u^\uparrow\|_t\le C\Lambda\sqrt{\mathcal D_{c,t}(g)}.}
 The initial energy is bounded by $C G_X(u)$. Let $z_1$ be the path of zero derivative pulled backwards from $g-z_0(t)$. On the last unit interval its norm is bounded by $C\|g-z_0(t)\|_t$ by \eqref{eq-B3-3-35} and the weighted norms of $\mathcal T_j$. Now use 
\dsp{B3-3-65}{}{z(s)=z_0(s)+(s-t+1)_+ z_1(s),\qquad i\le s\le t .}
The jump relations hold by linearity and the derivative cost is bounded by \eqref{eq-B3-3-63}. Thus for $e\le1/2$,
\dsp{B3-3-42}{ES5}{E_t(g)\asymp\mathfrak F_t(g)\asymp\mathcal D_{c,t}(g).}

\subsubsection{The incoming compactness estimate}\label{sc-A16-5}
For the bounded-time argument in \S\ref{sc-B3-5}, put $\theta=r-1$, using $r=2$ under the $J_0(i)$ bound. We claim
\dsp{A16-16-618}{}{\|P_i g\|_i\le C B_i(g)^\theta\|g\|_i^{1-\theta}.}
 Let $T=1_{I'}P_i1_I$ on incoming cells of grid distance $l$. Its maximum column $L^r(c_i)$ norm $A$ is bounded by $C(1+l)^{-60}$. For bounded $l$ use the incoming row bound and symmetry. For large $l$ use $J_{60}(i)$ and the upper output mass. A weighted $L^r$ row bound giving $A\le C(1+l)^{-a}$ for any fixed $a>4$ works as well. Minkowski gives $\|Tg\|_r\le A\|1_I g\|_1$, and $|Tg|^2\le T|g|^2$ gives $\|Tg\|_{2r}\le A^{1/2}\|1_I g\|_2$, all norms here in $c_i$. Interpolating the outputs gives
\[
 \|Tg\|_2\le A^{r/2}\|1_I g\|_1^\theta\|1_I g\|_2^{1-\theta}.
\]
The cell matrix of $A^{r/2}$ has bounded row and column sums. Apply Schur and then Hölder over input cells, omitting the last factor at $r=2$.

\subsubsection{Compactness at a fixed lag}\label{sc-B3-5}
Fix $0<\xi<1$. By \eqref{eq-B3-3-41} it suffices to show for any small $\delta>0$ and all admissible $z(t)=g$ that
\[
 \|g\|_t\le (1+\delta)\sqrt{A_t(z)}+C_\delta B_t(g).
\]
We may assume $A=A_t(z)\le\|g\|_t^2$ and $g\ne0$. Use the current dyadic grid. For an integer $l\ge1$ suppose first that $m\ge l$. Hold $U=u_{m-l}^\uparrow$ fixed from $s_{m-l}$ onward. At this starting trace the residual norm is at most $C\sqrt A$ by \eqref{eq-B3-3-53}. It decays by $C2^{-l/2}$ by \eqref{eq-B3-3-55}. Return sources cost $C_l\Lambda\sqrt A$ by \eqref{eq-B3-3-48},\eqref{eq-B3-3-51}. For derivatives keep the first exponential of \eqref{eq-B3-3-55}. The integral of its square backwards is at most $e^{2C\Lambda+2C_{d_0}\eta}/(1-2C_{d_0}\eta)$, so
\dsp{B3-3-67}{ES14}{\|g-U\|_t\le (1+\delta_l)\sqrt{A_t(z)},\qquad
 \delta_l=C\,2^{-l/2}+C_{d_0}\eta+C_l\Lambda .}
By the lower cell masses and \eqref{eq-B3-3-51}, comparison to current cell means gives
\[
 \sum_{I\in\mathcal Q_m}\max_I |U|^2\le C\|U\|_t^2+C_l A\le C_l\|g\|_t^2.
\]
Pair $g=(g-U)+U$ with $g$ and divide by $\|g\|_t$ to get the desired bound, first taking $l$ large, then $\eta,\Lambda$ small.

For $m<l$ put $\Delta=t-i\le 2l\log2$ and let $J_s$ be the product of the jump maps through $s$ with earliest on the left. Then $J_s z(s)$ is continuous with derivative $J_s\dot z(s)$ on continuous pieces. The jump norm bounds and \eqref{eq-B3-3-35} give
\dsp{B3-3-70}{}{e^{-\sigma}e^{i-s}\|J_s f\|_i^2\le\|f\|_s^2
         \le e^{\sigma}e^{i-s}\|J_s f\|_i^2,\qquad
 \sigma=C_{l,d_0}(\eta+\Lambda).}
 Also 
\dsp{B3-3-71}{ES15}{B_i(J_t g)\le C_l\big(B_t(g)+\Lambda\|g\|_t\big).}
 Indeed on a jump cell 
\dsp{B3-3-72}{}{\sum_I c^-|\mathcal T_j f|
 \le \sum_I c^+|f|
   +\|1_I(a^--a^+)\|_2\big(\|1_I f\|_++\|1_Ia^-\|_2 |F_I|\big)
 \le \sum_I c^+|f|+C\lambda_j\|1_I f\|_+ .}
 Here each sum is over the sites of the indicated cell. Use the triangle inequality in the cell index, grid equivalence and temporal comparability. There are $O_{l,d_0}(1)$ factors and all pulled-back norms are bounded by $C_l\|g\|_t$.

Put $h=J_tg$, $f=z(i)$. We have $\|h\|_i\asymp_l\|g\|_t$ and $\|f\|_i\le\|h\|_i+C_l\sqrt A$. Pair $h=f+\int_i^t J_s\dot z(s)\,ds$ with $h$ in $c_i$. Split $f=(I-P_i)f+P_i f$ and apply Cauchy--Schwarz jointly in the incoming energy and the derivative integral. This gives
\[
\begin{aligned}
 \|h\|_i^2
 &\le \|P_i h\|_i\|f\|_i
   +\big(E_i(h)+e^\sigma(e^\Delta-1)\|h\|_i^2\big)^{1/2}\sqrt A\\
 &\le e^{(\Delta+\sigma)/2}\|h\|_i\sqrt A
     +\|P_i h\|_i(\|f\|_i+\sqrt A),
\end{aligned}
\]
since $E_i(h)\le(\|h\|_i+\|P_i h\|_i)^2$. Divide by $\|h\|_i$ and use the norm comparison to obtain $\|g\|_t\le e^\sigma\sqrt A+C_l\|P_i h\|_i$. By \S\ref{sc-A16-5}, Young's inequality and \eqref{eq-B3-3-71} the last term is bounded by
$(\delta'+C_{l,\delta'}\Lambda)\|g\|_t+C_{l,\delta'} B_t(g)$ for arbitrary $\delta'>0$. Choose $\delta'$ small and then $\eta,\Lambda$ small to conclude.

Pass to the infimum, square with a small Young tolerance, and apply \eqref{eq-B3-3-41}. For $\delta,e$ sufficiently small the result is
\dsp{B3-3-43}{ES6}{\langle g,P_tg\rangle_{c_t}\le\xi\|g\|_t^2+C_\xi B_t(g)^2 .}

\subsubsection{Cutoffs, tightness and shells}\label{sc-A16-6}
The identity 
\dsp{A16-16-624}{}{E_t(f)=\tfrac12\sum_{a,b} c_t(a)P_{ab}|f_a-f_b|^2}
 and \eqref{eq-A16-16-589} allow cutoffs on the \textbf{current grid}. For any current cell $I$ and sufficiently large $R$, 
\dsp{A16-16-625}{}{\sum_{a\in I,\,b:\rho_{ab}\ge R} c_t(a)P_{ab}\le C/\log R .}
 Indeed choose a step function on current cells, one on $I$, decreasing linearly in the logarithm of the grid distance from $I$ between radii $1$ and $c_0 R$, and zero beyond. The constant $c_0>0$ can be chosen geometrically small so all the indicated destinations have value zero. When the long set is nonempty, $R\ell_t\le L$, and one may also require the cutoff to fit in a grid chart. Squared neighbor differences in a dyadic ring of index radius $r$ are bounded by $C/(r^2\log^2 R)$ on $O(r^2)$ edges, including boundary rings. The within-cell variance vanishes. Applying \eqref{eq-A16-16-589} gives the claim.

Write $P_{\rm far}$ for the entrywise restriction in \eqref{eq-A16-16-591}. It suffices by positivity to test against nonnegative $L^2(c_t)$ unit fields $f,g$. Split each on each cell at $\lambda^{-1/2}$ times its cell $L^2(c_t)$ norm, $0<\lambda<1$. In the transition measure the integral of $f_{\rm lo}^2$ for the restricted kernel is bounded by $C/(\lambda\log R)$ by the incident estimate. The other factor's squared integral is at most one by reversibility. The same argument covers the reversed low term. Each high field has support of mass at most $\lambda$ per cell and hence squared $B_t$ norm at most $\lambda$. Dominate the remaining high-high pairing by the unrestricted quadratic form of $P_t$ on the sum of the two high fields by entrywise positivity. By \eqref{eq-A16-16-590} this costs at most $4\xi+4C_\xi\lambda$. Choose $\xi$, then $\lambda$, then $R_*(\omega)$ to prove \eqref{eq-A16-16-591}.

For completeness let $P_R=(P_{ab}1_{R\le\rho_{ab}<2R})_{ab}$, $R\ge1$. At any time with $J_m\le K$, $m>0$, one has 
\dsp{A16-16-626}{LS6}{\|P_R\|_{L^2(c_t)\to L^2(c_t)}
             \le C\min(1,K^{1/3}R^{-2m/3}).}
 For a nonempty shell split the torus into comparable boxes of side between $R\ell_t/100$ and $R\ell_t/25$, allowing lattice rounding for large $\ell_i$. Only boundedly many partners per box meet the shell and each such pair $B,B'$ has separation at least $R\ell_t/2$. Their transition mass is at most $C$. To see this, for large $R$ take a cutoff equal to one on $B$, decreasing linearly to zero over distance $R\ell_t/3$. On each current cell and across adjacent cells the oscillation is $O(1/R)$. Only $O(R^2)$ cells contribute, with bounded upper masses. Hence \eqref{eq-A16-16-589} pays bounded energy. For bounded $R$ the mass bound follows directly from $c_t(B)\le C$. In the block $1_B P_R 1_{B'}$ each row and column density has $L^2$ norm bounded by $\sqrt K R^{-m}$. If the norm of the block is $a>0$, both maximizing unit singular vectors have supremum norm at most $\sqrt K R^{-m}/a$. Pairing against the transition mass gives $a^3\le CK R^{-2m}$. Bounded incidence and the Markov contraction yield \eqref{eq-A16-16-626}.

In particular if $\delta^{4k}J_{2k}\le4$ and $0<j<4k/3$, the norm of $((\delta\rho_{ab})^j P_{ab})_{ab}$ is at most any prescribed $\eta_k>0$ by choosing $\delta$ sufficiently small. On dyadic shells $\delta R>B$ use \eqref{eq-A16-16-626} at cost $C_{j,k} B^{j-4k/3}$. On $R\ge R_*(\omega)$ and $\delta R\le B$ use \eqref{eq-A16-16-591} at cost $C_j\omega B^j$. The remaining small distances cost $C_j(\delta R_*)^j$ by positivity. Take $B$ large, $\omega$ small, and finally $\delta$ small, then arrange the finite list of spatial accuracies via the volume coefficient. No choice of a higher moment enters the constants of \eqref{eq-A16-16-589}--\eqref{eq-A16-16-591}.

\subsubsection{Empirical increments and analytic gap}\label{sc-B3-6}
For the scalar process also suppose the fixed provisional coefficients of \S\ref{sc-A17-3} hold on each continuous piece and at each reached return 
\dsp{B3-3-76}{ES16}{\sup_I\sqrt{h_{t_j}}\|1_I(\nu^+-\nu^-)\|_2+
                    \|Q^+-Q^-\|_{2\to2}\le\lambda_j .}
 The first summand implies the mass-amplitude hypothesis of \eqref{eq-B3-3-36}. Let $m$ now denote the common target scalar with bounded modulus and imaginary part bounded below. Suppose the incoming empirical error on squares of side $R\ge\rho_0\ell_i$ is at most $e_i R$ in counting norm, for sufficiently small fixed $\rho_0>0$ for the grids, and $\|Q(i)\|\le q_i<q<1$ where $q$ is the analytic stop. With the same convention on failure probabilities as \eqref{eq-B3-3-40}, simultaneously 
\dsp{B3-3-77}{ES17}{\begin{aligned}
 \|1_U(\nu(s)-m)\|_2
 &\le\big(e_i+C_{*,D}\sqrt{p/\mf}+C_{\rho_0}\Lambda\big)R,
                          && U\text{ a square of side }R\ge\rho_0\ell_s,\\
 \|Q(s)\|&\le e^{-(s-i)}q_i+(1-e^{-(s-i)})(q^2+C_*/\sqrt \mf)
                     +C_{*,D}\sqrt{p/\mf}+\Lambda .
 \end{aligned}}
 Moreover \eqref{eq-B3-3-35} holds on the indicated continuous intervals with $\eta=C_{*,D}(\sqrt{p/\mf}+1/\sqrt \mf)$. The incoming mass bounds needed for these estimates can be enlarged stops as in \S\ref{sc-A17-3}. Smallness in \eqref{eq-B3-3-77} then gives the correct comparable-cell lower and upper masses, using inscribed and circumscribed squares. The temporal comparison alone is used only between jumps.

To prove this, form the continuous adapted process 
\dsp{B3-3-78}{}{X_s=\nu(s)-\nu(i)-\sum_{t_j^+\le s}(\nu^+-\nu^-).}
 On any eligible square $U$, the squared norm $Z=\|1_U X\|_2^2$ starts at zero and by \eqref{eq-A5-5-121},\eqref{eq-A5-5-143} of \S\ref{ch-A5} has absolute drift and bracket rates bounded respectively by 
\dsp{B3-3-79}{}{C_*(R^2+\sqrt Z R)/\mf,\qquad C_* Z/(\mf h_s).}
 The proof uses the actual $y_s$ in the coefficients and the stopped upper volume estimate for $\sum_U y_s^2$. It does not replace the field in the coefficients by $X$. At the additional cut $Z=K^2(p/\mf)R^2$, up to expiry of the square, these integrate to at most 
\dsp{B3-3-80}{}{C_*(p/\mf)R^2(1+K\sqrt{p/\mf}),\qquad C_*K^2pR^4/\mf^2 ,}
 since $\int_{\rm eligible} h_s^{-1}ds\le R^2/\rho_0^2$. Take $K$ large then $c_{\rm vol}$ small. The scalar maximal inequality at half the threshold costs $2\exp(-c_*K^2 p)$ per square, sufficient for the $L^3$ choices. For each earlier jump a currently eligible square meets at most $C_{\rho_0}h_{t_j}R^2$ cells at that time, so \eqref{eq-B3-3-76} contributes at most $C_{\rho_0}\lambda_j R$ in norm. This proves the first assertion. The same continuous-increment subtraction for $\log y$, with the primitive maxima on deterministic unit intervals of \eqref{eq-A5-5-127}, gives \eqref{eq-B3-3-35} on any interval without a jump. No logarithm of a jump ratio was estimated.

For $Q$ solve the linear part in $dQ=(-Q+Q^2+\mathcal E)ds+d\mathcal N_Q$ by convolution. The continuous primitive has both matrix brackets at most $(C_*/\mf)I$ per unit time by the proof of \eqref{eq-A5-5-129}. The same unit-interval bounds, dilation and integration by parts as there give a maximal convolved norm $C_{*,D}\sqrt{p/\mf}$. Each jump carries weight $e^{-(s-t_j)}\le1$ and costs $\lambda_j$. The continuous error is $C_*/\sqrt \mf$ per unit time, proving \eqref{eq-B3-3-77}. All simultaneous events, including \eqref{eq-B3-3-40}, can be intersected by increasing the probability exponent at the start. All use stopped integrands through the original prefix. Continuation, the remaining guards and the construction of the jumps are separate inputs.

\section{Simultaneous tests for the resolvent}\label{sec:smoothing}

\subsection{A fourth moment test with moving weights}\label{ch-A8}
The same estimate will propagate regularity after a return and up to
the final spectral width. The only difference is the list of weights.
One weight stays fixed. A second, when present, starts very small and
recovers during the interval. We use the fourth power throughout,
so the imaginary part of the field cancels from every numerator.

\subsubsection{The stopped estimate}\label{sc-A8-1}
On a continuous leg $[i,T]$ let $G'=G/\gamma$, $R_0=[\sqrt{hy}]$,
$C=R_0G'R_0$, $\mathcal Q_{ab}=c_b\Phi_{ab}^2$. Abbreviate
$\|x\|_{q,c}=\|x/\sqrt c\|_{L^q(c)}$ by $\|x\|_q$ for counting vectors.
Write $P_I$ for restriction to a cell, distinct from the Markov matrix $P$.
We use a partition of bounded scaled cell diameter and mass with
$O((1+r)^2)$ cells meeting each scaled $r$-ball. Up to the matrix stop
suppose
\[
 \|\mathcal Q\|_{L^2(c)\to L^2(c)}\le q_0<1,\qquad
 J_0\le K_J,\qquad J_{60}\le K_{60}.
\]
Take $\mathcal M=\{k\}$ or $\{k,4k\}$, $k\ge600$, and deterministic
weights $d_k=\delta>0$, $0<d_m\le1$ with $0\le(\log d_m)'\le1/100$
almost everywhere and $\log d_m$ absolutely continuous. Use $d=1/20$,
$b_*=4/(3+d)$, a bounded nonincreasing continuous deterministic
$A(s)\ge A_{\min}\ge1$, and
\[
 L(s)=\lambda_{\rm op}A(s)^{2+d},\qquad
 \Lambda_s(x)=\|x\|_{b_*}+A(s)^{-d}\|x\|_{4/3},\qquad
 0<\lambda_{\rm op}\le1 .
\]
For $m\in\mathcal M$ and $S=C,C^*$ the remaining bounds are
\begin{align}
 d_m^{4m} J_{2m}&\le4,\qquad
 \|((d_m\rho_{ab})^m P_{ab})_{ab}\|_{L^2(c)\to L^2(c)}
       \le\eta_m,\label{eq-A8-8-255}\\
 \|S\|_{4/3\to4}&\le A^2,\qquad
 \|(d_m\rho_{\cdot I})^m S P_I x\|_4
       \le L\Lambda_s(P_I x).\label{eq-A8-8-256}
\end{align}
Only the second bound in \eqref{eq-A8-8-255} may be imposed on a
further event. We use it solely in a pathwise drift comparison.

Fix a deterministic window $[a,f]\subset[i,T]$. At $a$ choose a nonzero
input $\xi$ supported on a set $B$ of diameter at most $C_0\ell(f)$,
using the past and independent randomness. Keep both fixed. Put
\[
 \alpha=e^{(s-f)/4},\quad W=\alpha\rho_{\cdot B},\quad
 z=R_0G'\xi,\quad\widehat z=R_0G'^*\xi,\quad
 R=\|z\|_2^2=\|\widehat z\|_2^2=\xi^*\Im(G')\xi .
\]
For $z$ and $\widehat z$ monitor the same ratios
\begin{equation}\label{eq:probe-ratios}
 Y_0=\frac{\|z\|_4^4+\|W^{30}z\|_4^4}{H R^2},\qquad
 Y_m=\frac{\|(d_mW)^m z\|_4^4}{R^2}\quad(m\in\mathcal M).
\end{equation}
Here $H$ is a large constant fixed by the low data. A good start means
all ratios are at most $1/8$. For a constant $B_0$ fixed by the low
data and $H$, the probability of a good start followed by a hit of one
before or at the matrix stop, intersected with the further event, is at most
\begin{equation}\label{eq-A17-17-647}
 C(1+k(f-a))\exp\left(-\frac{b k\mf}{B_0^2 L(a)^2}\right),
 \qquad b=1/204800 .
\end{equation}
This holds conditionally on the history at $a$. After $H,B_0$ fix $k$,
take each $\eta_m$ sufficiently small, then choose the weights and
$\lambda_{\rm op}$, and finally take $A_{\min}$ sufficiently large.
The lower requirement on $A_{\min}$ is independent of $\sup A$ and
of the minimum of the moving weight. Size thresholds may use all fixed
upper bounds.

\subsubsection{Scalar dynamics and the feedback bounds}\label{sc-A8-2}
Write $E_s$ for frozen Brownian contraction per unit time, $Z_a=dW_a^{\rm Br}/\sqrt{\mf c_a}$ and $d\nu_a/y_a=\upsilon_a+v_a\,ds$. To reserve $u,\xi$ for the density and the probe, denote $(u,\xi,\mathcal V,B)$ from \eqref{eq-A4-4-70} by $(\upsilon,\Xi,V_1,B_1)$. Thus $\Xi=Z-\upsilon$ and
\dsp{A8-8-262}{D4}{\begin{aligned}
 R_0\,dG'\,R_0&=-C[\Xi]C + C V_1 C\,ds,\qquad
 V_1=[v]+B_1,\\
 B_1&=E_s[\Xi]C[\Xi]-E_s[Z]C[Z],\\
 \upsilon&=-\mathcal Q\Xi,\qquad \Xi=(I-\mathcal Q)^{-1} Z,\qquad
 v=(I-\mathcal Q)^{-1}g,\qquad
 g_a=(CB_1C)_{aa}/(\mf c_a).
 \end{aligned}}
 Take adjoints for the reverse orientation. The covariance in $B_1$ uses ordinary transpose. With $K_\Xi=(1-q_0)^{-1}$, the map from Brownian directions to $\Xi$ has norm at most $K_\Xi/\sqrt\mf$ into $L^2(c)$, and $E_s|\upsilon_a|^2\le K_\Xi^2 J_0/\mf$ by \eqref{eq-A4-4-72}. Row Cauchy--Schwarz in \eqref{eq-A4-4-73} gives
\dsp{A8-8-264}{D5}{|(B_1 x)_a|^2/c_a\le C J_0 \mf^{-1}\sum_b D_{ab}|x_b|^2.}
 This holds for $B_1^*$ by symmetry. Summing with $c_a$ gives $\|B_1\|_{2\to2}\le C\sqrt{J_0/\mf}$ and Ward gives $\|g\|_\infty\le\|B_1\|_{2\to2}$. For the inverse use the row argument of \eqref{eq-A5-5-123}. The ball of scaled radius $m^2$ costs $Cm^2\sqrt{J_0}q_0^{m-1}$ in $\|\mathcal Q^m\|_{\infty\to\infty}$. Outside, even the fourth moment of $P^m$ gives $Cm^{-4}$, since $I_4$ is bounded by $J_{60}$ and cell packing as in \S\ref{sc-A4-3}. Summation yields
\dsp{A8-8-265}{D6}{\|v\|_\infty+\|V_1\|_{2\to2}\le C/\sqrt \mf.}
 Thus the feedback inputs also follow directly from the stated stops.
From $R=\xi^*\Im(G')\xi$, 
\dsp{A8-8-266}{}{dR=-\Im\{\widehat z^*[\Xi]z\}+\Im\{\widehat z^*V_1z\}\,ds.}
 The drift is bounded by $C R/\sqrt \mf$. The variance of the scalar noise is at most 
\dsp{A8-8-267}{D7}{\frac{K_\Xi^2}{\mf}\sum_a \frac{|\widehat z_a|^2|z_a|^2}{c_a}
 \le \frac{K_\Xi^2}{\mf}\|\widehat z\|_4^2\|z\|_4^2\le K_\Xi^2 H R^2/\mf.}
 The first inequality uses the operator bound on the complexification of the Brownian coefficient, immediate from \eqref{eq-A8-8-262}. It also follows by testing the imaginary part alone on unit real directions.

\subsubsection{A weighted operator bound}\label{sc-A8-4}
By homogeneity work at $R=1$ when estimating coefficients at a given
state. Up to the first probe hit,
\[
 U=1+W^{30}+\sum_{m\in\mathcal M}(d_mW)^m,\qquad
 \|Uz\|_4+\|U\widehat z\|_4\le C_H .
\]
For representatives of the cells denote the values by $W_I,U_I$.
Packing in a ball of radius $O(1+\alpha^{-2}+r/\alpha)$ gives
\begin{equation}\label{eq-A8-8-278}
 \sum_I (1+W_I)^{-b'}\le C_{b'}\alpha^{-4}\quad(b'>2).
\end{equation}
Use $X(v)=(\sum_I\|P_Iv\|_2^4)^{1/4}\lesssim\|v\|_4$.
For $S=C,C^*$ put $K=1$, and for $S=B_1,B_1^*$ put $K=\mf^{-1/2}$.
Then
\begin{equation}\label{eq-A8-8-279}
 \|USv\|_4\le C_*K X(Uv).
\end{equation}
Indeed the block $2\to4$ norms are bounded by
$C_*K(1+\rho_{IJ})^{-k}$, and
$\|(d_m\rho_{\cdot I})^m S P_I\|_{2\to4}\le C_*K$.
For $C$ this follows from \eqref{eq-A8-8-256} and bounded cell mass.
For $B_1$ take the field $L^2(c)$ norm of the right side of
\eqref{eq-A8-8-264} multiplied by $(d_m\rho_{\cdot I})^{2m}$ and
use \eqref{eq-A8-8-255}. The same bounds hold at order $30$ with
unit weight coefficient by the fixed $k$ bound.

For each input cell split the output weight by the triangle inequality,
\[
 U_x\le C_*\left(U_I+(\alpha\rho_{xI})^{30}
        +\sum_{m\in\mathcal M}(\alpha d_m\rho_{xI})^m\right).
\]
The first term uses summable block bounds on $\ell^4$ of cell norms,
since $U_I\asymp_* U$ on $I$. For the others sum the output norms
and use $\alpha^{30}\sum_I\|P_Iv\|_2\le C\alpha^{27} X(Uv)$ by
\eqref{eq-A8-8-278} and H\"older. This proves \eqref{eq-A8-8-279}
without dividing by a moving coefficient. In particular
\begin{equation}\label{eq-A8-8-281}
 \|U C V_1 z\|_4\le C_*\mf^{-1/2},\qquad
 E_s\|U C[\upsilon]z\|_4^2\le C_*/\mf .
\end{equation}
For the first bound apply \eqref{eq-A8-8-279} twice and use
\eqref{eq-A8-8-265}. For the second, the Gaussian fourth moments
give $E_s X([\upsilon]v)^4\le C\mf^{-2} X(v)^4$ by Cauchy--Schwarz
within each cell. Conjugation gives the reverse bounds.

\subsubsection{Keeping the leading constant independent of the order}\label{sc-A8-5}
In a unit real Brownian direction $e$ write $g=-[\Xi(e)]z$ and
$E_I=\sqrt\mf\|1_I\Xi(e)\|_{L^2(c)}$. Then $\sum E_I^2\le K_\Xi^2$ and
\[
 \|P_Ig\|_{4/3}\le E_I\|P_Iz\|_4/\sqrt\mf,\qquad
 \alpha\sum_I\Lambda_s(P_Ig)\le B_0/\sqrt\mf .
\]
Indeed $\Lambda_s(P_Ig)\le C\|P_Ig\|_{4/3}$ by cell mass.
Cauchy--Schwarz and \eqref{eq-A8-8-278} give
$\sum_I\|P_Iz\|_4^2\le C\alpha^{-2}\|(1+W^{30})z\|_4^2$.
This fixes $B_0\ge1$ before any high order is chosen.

Let $t=d_m W$. For $x$ in the output and $I$ an input cell,
\begin{equation}\label{eq:probe-split}
 t_x^m\le \tfrac32(\alpha d_m\rho_{xI})^m+C_m(1+t_I)^m.
\end{equation}
This follows from $t_x\le\alpha d_m\rho_{xI}+t_I+C_0$ and Young's
inequality. Multiply the absolute value of each block output
$CP_Ig$ by this bound before summing over $I$. The first term costs
at most $3B_0L/(2\sqrt\mf)$ by \eqref{eq-A8-8-256}.
For the second term interpolate the global and fixed $k$ bounds
on a block to get
\[
 \|P_J C P_I\|_{4/3\to4}
 \le C_* A^{2+d/2}(1+\rho_{IJ})^{-k/2}.
\]
Sum this kernel on the cells using $\ell^{4/3}\subset\ell^4$ and
$\|(1+t_I)^m g\|_{4/3}\le C_*/\sqrt\mf$ with the cellwise multiplier,
by global H\"older and $\|Uz\|_4\le C_H$. This term is at most
$B_0 L/(2\sqrt\mf)$ for large $A_{\min}$.
At power $30$ use \eqref{eq:probe-split} with $t=W$. Interpolation
at fraction $30/k$ gives $C_* A^{2+30d/k}$ for the weighted output
of a cell and the same bound times $(1+\rho_{IJ})^{-30}$ on a block.
Hence
\begin{equation}\label{eq-A8-8-289}
 \|(d_m W)^m Cg\|_4\le2B_0 L/\sqrt\mf,\qquad
 \|(1+W^{30})Cg\|_4\le C_* A^{2+30d/k}/\sqrt\mf .
\end{equation}
In the second estimate the constant uses the fixed $\delta$ but
neither estimate requires a lower bound for $d_{4k}$.

\subsubsection{One scalar calculation for every weight}\label{sc-A8-6}
Write $u_x=|z_x|^2/c_x$. For any deterministic nonnegative multiplier $v$
among $1,W^{30},(d_mW)^m$, put
\[
 F_v=\|vz\|_4^4=h\sum_x v_x^4 |(G'\xi)_x|^4,\qquad Y(v)=F_v/R^2 .
\]
At $R=1$, if $(v^4)'\le-\kappa v^4$, then
\begin{equation}\label{eq-A8-8-276}
 \operatorname{drift}Y(v)
 \le -(1+\kappa) F_v+6\langle v^2u,v^2Pu\rangle_c+O_*(\mf^{-1/2}).
\end{equation}
Indeed $\dot h=-h$ and the bare noise $-C[Z]z$ has coordinate variance
$c_x(Pu)_x$. The Hessian of $|z|^4$ on a complex line is bounded by
$12|z|^2$. The squared correction costs at most
$6\sqrt{F_v}\,E_s\|v C[\upsilon]z\|_4^2=O_*(\mf^{-1})$
by \eqref{eq-A8-8-281}. The bare pairing is bounded even without the
smallness of $\eta_m$ by splitting the weight at the intermediate
site and using the row ceiling. Cauchy--Schwarz bounds the cross term
by $O_*(\mf^{-1/2})$, and the drift insertion has the same cost by
\eqref{eq-A8-8-281}.

The martingale coefficient of $F_v$ in direction $e$ has modulus at
most $4F_v^{3/4}\|vCg\|_4$. By \eqref{eq-A8-8-289} and
\eqref{eq-A8-8-267}, the quotient rule adds only $O_*(\mf^{-1/2})$
to the drift. Restoring arbitrary $R$ by homogeneity gives
\begin{equation}\label{eq-A8-8-290}
 \frac{d\langle Y_0\rangle}{ds}\le
   \frac{C_* A^{4+60d/k}}\mf,\qquad
 \frac{d\langle Y_m\rangle}{ds}\le\frac{100 B_0^2 L^2}{\mf}.
\end{equation}
For the second bound the numerator costs $8B_0L/\sqrt\mf$ at $R=1$,
and division costs at most $2B_0L/\sqrt\mf$ for large $A_{\min}$.
The constant in the first bound uses the fixed $\delta$ and $k$,
independently of the amplitude.

For unweighted $u$ of mass one, $\|Pu\|_{L^2(c)}\le\sqrt{K_J}$
by the column bound. For $v=W^{30}$, split
$W_x^{60}\le2W_y^{60}+D_{60}\rho_{xy}^{60}$ in one factor of the
pairing, with a numerical $D_{60}$. By contraction of $P$ and the
$J_{60}$ column bound, the two contributions after multiplication
by six are at most $12F_v+6D_{60}\sqrt{K_{60}F_v}$. As $\kappa=30$
for this weight, choose
\begin{equation}\label{eq-A9-9-315}
 H\ge10^{14}(1+K_J+(1+D_{60}^2)K_{60})
\end{equation}
to obtain $\operatorname{drift}Y_0\le-Y_0/2+1/8$.

For $v=(d_mW)^m$, one has $\kappa\ge .96m$.
Use $(x+y)^{2m}\le 2x^{2m}+2y^{2m}+C_m x^m y^m$
for nonnegative arguments, splitting one $v_x^2$ at the intermediate
site. The two pure terms give $12F_v+24\sqrt{F_v}$ as above since
$d_m^{4m}J_{2m}\le4$. For the mixed term use the operator in
\eqref{eq-A8-8-255} between $v^2u$ and $vu$.
Their norms are at most $1$ and $H^{1/4}$ by interpolation.
Choose $6 C_m\eta_m H^{1/4}\le m/16$. Hence up to a hit,
\[
 \operatorname{drift}Y_m
 \le -(1+.96m)Y_m+12Y_m+24\sqrt{Y_m}+m/16+o(1)
 \le -mY_m/2+m/8 .
\]

\subsubsection{Crossing probability}\label{sc-A8-7}
Stop at the first hit in either orientation and set the integrands to
zero on missed starts. For rate $j=1$ or $m$ the deterministic convolution
is at most $1/4$. On intervals of length $1/j$, including a shorter last
piece, require the martingale oscillation from the left endpoint to be
at most $1/32$. Integration by parts bounds the stochastic convolution by
$2(1+(1-e^{-1/2})^{-1})/32<1/4$. For bracket rate $v_*$ the cost on
a piece is at most $2\exp(-j/(2048v_*))$ by the exponential martingale
inequality. Substituting \eqref{eq-A8-8-290} proves
\eqref{eq-A17-17-647}, since $2d>60d/k$ and $A_{\min}$ is chosen
last. The bracket calculation was on the original stopped interval.
The further spatial event enters only when integrating the drift.

\subsection{One random test for the local operator bounds}\label{ch-A9}
A single law of random inputs will detect any of the local violations
in either orientation. We use Maurey's empirical method
\cite[Lemma~2]{Pisier} and relative entropy \cite{KL}. The law used
in the stochastic estimate is fixed at the restart. Only the estimate
of its probability on a given trajectory uses the violating direction.

\subsubsection{Bounds to be improved}\label{sc-A9-2}
Let $B$ range over nonempty rectangles in a fixed cut of the torus,
admissible at $s$ if their graph diameter is at most $C_0\ell_s$.
For each $S=C,C^*$ and $x$ supported in $B$ use the bound
\begin{equation}\label{eq-A17-17-635}
 \|Sx\|_4\ \vee\ \max_{m\in\mathcal M}
     \|(d_m(s)\rho_{\cdot B})^m Sx\|_4\le L(s)\Lambda_s(x).
\end{equation}
Assume the matrix bounds of \S\ref{sc-A8-1} and this bound through
the first stop, allowing overshoot on new admissions. Use a product
partition with side lengths in $[\ell_s/2,2\ell_s]$. With $C_0>5$
its cells were admissible strictly earlier, so their bounds hold
even at such a stop. Require mass at most $C_B\ge1$ on admissible
rectangles. On windows of a fixed length $D_1>2$ assume
\begin{equation}\label{eq-A9-9-311}
 A(a)\le2A(s),\qquad 1/2\le y_x(s)/y_x(a)\le2
 \qquad(i\le a\le s,\ s-a\le D_1).
\end{equation}
The second comparison may be part of the further event.
At $i$ assume $d_m(i)^{4m}J_{2m}(i)\le10^{-12}$ and fixed cell
$4/3\to4$ bounds for the unweighted and both scaled outputs
in \eqref{eq-A17-17-635}. The incoming cell bounds may depend on $k$. Geometry and $C_B$ are
fixed before $k$. The matrix evolution, its stop and the spatial
comparison do not use the random inputs. In the first inequality
of \eqref{eq-A9-9-311} we use the deterministic schedule through the
end of the window even if it extends past the stop. Integrands on a
window starting after the stop are zero.
We prove strict improvement of the local, global and scaled row bounds
except at cost $\operatorname{poly}(V,1+T)e^{-c_*\mf}$ on the further
event. The constants will allow $A(i)$ to depend on the incoming cell
bounds while $A_{\min}$ is chosen independently of them.

\paragraph{Singletons.}
Assign each time $s$ to a deterministic right mesh point $f$ at distance
at most $(\log2)/(2\max\mathcal M)$. A rectangle admissible at $s$ has
the diameter required at $f$ even when the stop precedes $f$.
For $B=\{b\}$, $\xi=e_b$, one has $R=\mf y_b$ and
$|z_x|^2/R=c_xD_{xb}$ in both orientations. Thus $Y_m$ is precisely
the scaled row moment times $\alpha^{4m}$. The starts at $i$ are good
by \eqref{eq-A9-9-315}, and a value $d_m^{4m}J_{2m}\ge2$ at $s$
forces a hit since $\alpha(s)^{4m}\ge2^{-1/2}$.
Use \eqref{eq-A17-17-647} and a union over sites and mesh points.

\subsubsection{The law at the restart}\label{sc-A9-4}
For $B,f$ restart at $a=\max(i,f-D_1)$ and use primes at $a$.
Set $\sigma=512H^{1/4}$, $\theta=\sigma/L(f)$ and
$N=\lceil16C_B^2\mf\theta^2\rceil$. Under $\mathbb P_0$ take $N$
independent labels $j$ with probabilities $\pi_j^0=c'_j/c'(B)$ and
independent complex Gaussians $g$ of density $\pi^{-1}e^{-|g|^2}$.
Use
\begin{equation}\label{eq-A9-9-317}
 \xi=(N\mf)^{-1/2}\sum_{l=1}^N (y'_{j_l})^{-1/2}g_l e_{j_l}.
\end{equation}
It is almost surely nonzero even with repeated labels.

Fix a trajectory with a local test attaining half its bound or more
at $s$ in the mesh interval before $f$. Normalize a witness by
$\Lambda_s(x)=1$. Use unprimed quantities at $s$, and write
$u_j=|x_j|/\sqrt{c_j}$, $Z_x=\sum c_j u_j\le C_B$ and
$r_j=\sqrt{y_j/y'_j}$. Under $\mathbb P_1$ keep the independent draws
and change the label probabilities and conditional Gaussian means to
\[
 \pi_j=\frac{c_j u_j}{2C_B}+
       \left(1-\frac{Z_x}{2C_B}\right)\pi_j^0,\qquad
 \mu_j=\sqrt{\frac{\mf}{N}}\frac{\theta\sqrt{c_j}x_j}{r_j\pi_j}.
\]
Then $|\mu_j|\le1$ and $\pi_j/\pi_j^0\le1+8u_j$ since
$c_j'=e^{s-a}r_j^{-4}c_j$ and \eqref{eq-A9-9-311} holds. In the first
part of the mixture use $\log(1+t)\le t^{b_*-1}/(b_*-1)$ and
$\sum c_j u_j^{b_*}\le1$. In the second use
$\log(\pi_j/\pi_j^0)\le c_j u_j/(2C_B\pi_j^0)$. The Gaussian shift
costs $|\mu_j|^2$ per draw. Thus
\begin{equation}\label{eq-A9-9-320}
 \operatorname{Ent}(\mathbb P_1\mid\mathbb P_0)\le C_3 N,\qquad
 C_3=2+\frac{8^{b_*-1}}{2(b_*-1)}.
\end{equation}

\subsubsection{Mean and centered output}
For either orientation the output at $s$ is the sum of
$r_j Se_j g/\sqrt{\mf c_j}$ over the draws, divided by $\sqrt N$.
At $a$ use the primed expression without $r_j$. Consequently
\begin{align}
 \E_1 z&=\theta Sx,\qquad \E_1 z'=\theta S'x',
 \qquad x'=e^{-(s-a)/2}[r]x,\label{eq-A9-9-322}\\
 \|x'\|_{4/3,c'}&=e^{-(s-a)/4}\|x\|_{4/3,c},\qquad
 \|x'\|_{b_*,c'}=e^{-(1-d)(s-a)/4}\|[r^{-d}]x\|_{b_*,c}.
 \label{eq-A9-9-327}
\end{align}
At either time $t=a,s$ the centered output $z^\circ$ satisfies
\begin{equation}\label{eq-A9-9-324}
 \E_1\|z^\circ\|_2^2\le4,\qquad
 \E_1\|v z^\circ\|_4^4
 \le 2048\begin{cases}
 K_J & v=1,\\
 \alpha^{120}K_{60} & v=W^{30},\\
 \alpha^{4m}d_m^{4m}J_{2m}(t)&v=(d_mW)^m.
 \end{cases}
\end{equation}
Indeed a single coordinate has modulus
$r_j\sqrt{c_xD_{xj}}|g|$ at $s$ and the corresponding primed value
at $a$. Use the Ward identity, $\E_1(|g|^4\mid j)\le7$ and
$\rho_{xB}\le\rho_{xj}$. For a normalized sum of centered independent
copies the fourth moment is at most $48$ times the uncentered fourth
moment of one draw. Subtract independent copies by Jensen, insert
independent signs by symmetry and bound the fourth moment over signs
by three times the square of the sum of squared moduli.

Conditional on the labels, the Gaussian part of $z'$ has covariance
of trace one by Ward. Thus
$\E_1(e^{-tR'}\mid\text{labels})\le\prod_l(1+t\lambda_l)^{-1}
\le(1+t)^{-1}$ for its covariance eigenvalues $\lambda_l$, by completing
squares. In particular $\Pr_1(R'\le a_*)\le e a_*$ for $a_*=10^{-2}$,
using $t=1/a_*$. The two orientations have the same length.

\subsubsection{Good starts and detection}\label{sc-A9-7}
It suffices at $a$ that $R'>a_*$ and, in both orientations, the mean
and centered parts separately satisfy
\[
 \|v z'\|_4\le \tfrac12\sqrt{a_*}(H_v/16)^{1/4},\qquad
 H_1=H_{W^{30}}=H,\quad H_{(d_mW)^m}=1 .
\]
For the centered parts use \eqref{eq-A9-9-324} and Markov. For a high
weight the last factor after $2048$ is at most $10^{-12}$, by the
initial margin at $a=i$ or $4e^{-mD_1}\le10^{-12}$ otherwise.
Hence the cost per weight and orientation is at most
$2048\cdot 2^4\cdot16\cdot10^4\cdot10^{-12}<1/128$.

To check the means let $\Delta=s-a$. The global bound gives
$\|Sx\|_2\le A(s)\|x\|_{4/3}\le A(s)^{1+d}$ by Ward and duality.
The same reasoning with \eqref{eq-A9-9-327} gives second norms of
both means bounded by $C\sigma/(\lambda_{\rm op} A_{\min})$.
At $a=i$ cover $B$ by $O(e^{D_1})$ cells. Since the distance to $B$
is at most the distance to each intersecting cell plus its diameter,
the initial cell bounds, including the fixed $k$ weight for $W^{30}$,
give all required fourth norms of the mean at most
$C_{\rm in}(D_1,k,\delta)\sigma/(\lambda_{\rm op} A(i)^2)$.
At $a>i$ one has $D_1-1/k\le\Delta\le D_1$. The global bound gives
unweighted norm at most $C\sigma e^{-\Delta/4}/\lambda_{\rm op}$.
Split $B$ over $O(e^\Delta)$ restart cells $I$. By
\eqref{eq-A9-9-327}, $\sum_I\Lambda_a(P_Ix')\le C$, since the two
H\"older factors are $e^{(1-d)\Delta/4}$ and $e^{\Delta/4}$.
Apply \eqref{eq-A17-17-635} on the intersections, strictly before
contact. As $L(a)\le8L(f)$, each high weighted mean is bounded by
$C\sigma e^{-mD_1/4}$. Interpolate with the fixed $k$ weight for
$W^{30}$, paying $\delta^{-30}$. Choose $D_1$ large after
$\lambda_{\rm op},k,\delta$, then $A_{\min}$ large and $A(i)$ large
enough for the initial cell estimates. Good starts have probability
at least $4/5$ under $\mathbb P_1$.

At $s$, $\Pr_1(R>100)\le5/100$ by the second moment. In the offending
fourth norm the mean is at least $2\alpha_*\sigma$ for
$\alpha_*=e^{-1/4}/4$, using $L(s)\ge L(f)$. By \eqref{eq-A9-9-324}
the probability of a centered error exceeding $\alpha_*\sigma$ is at
most $2048\cdot4/(\alpha_*512)^4<1/20$.
Since $(\alpha_*\sigma)^4>100^2 H$, this forces a hit with probability
at least $9/10$. Thus the event $\mathcal H$ of a good start and a hit
has $\mathbb P_1$-probability at least $1/2$. Grouping this event and
its complement in \eqref{eq-A9-9-320} gives
\begin{equation}\label{eq-A9-9-332}
 \mathbb P_0(\mathcal H)\ge
 \exp(-C_4\sigma^2\mf/L(f)^2),\qquad C_4=34 C_B^2 C_3+2,
\end{equation}
since $N\le17 C_B^2\mf\theta^2$ for large $\mf$.
This lower bound is pointwise on violating trajectories. It requires
no measurable selection of a witness. The original sample is measurable
in the trajectory and independent random seeds.

Integrate \eqref{eq-A9-9-332} on the further event, using
\eqref{eq-A17-17-647} for the original stopped probes.
Since $L(a)^2\le64 L(f)^2$, it suffices to take
\begin{equation}\label{eq-A17-17-649}
 b k/(64 B_0^2)> C_4\sigma^2+1 .
\end{equation}
Only the low data enter this choice. There are at most $V^2$ rectangles
and $O(1+kT)$ mesh points. Thus the local tests improve to half their
bounds at every contact, including a new admission. The remaining
global estimate follows from the fixed weight alone.

\subsubsection{Global smoothing and constant order}\label{sc-A9-8}
At any time $s$, writing $A=A(s)$ and $L=L(s)$, with the local bounds available, including a newly admitted endpoint after \S\ref{sc-A9-7}, partition the torus into rectangles of sides comparable to $\ell$. Write $P_i$ for coordinate restriction to a cell. With scaled set distance $d(i,j)$ the two local tests imply, for either orientation, 
\dsp{A9-9-335}{}{\|P_j S P_i x\|_{4,c}
 \le L b_{ji}\Lambda_s(P_i x),\qquad
 b_{ji}=\min(1,(\delta d(i,j))^{-k})}
 with value one at distance zero. The row and column sums are at most $B_{k,\delta}$ depending only on geometry, $k,\delta$, by dyadic summation using planar packing and $k>2$. Hence the $\ell^4\to\ell^4$ norm is at most $B_{k,\delta}$ by interpolation.

Take $\|x\|_{4/3,c}=1$. Split at $|x_a|/\sqrt{c_a}=\epsilon_0A^3$ with $0<\epsilon_0<1$. On the low part, the counting second norm is at most $(\epsilon_0A^3)^{1/3}$ by integrating the power $4/3$ times the remaining $2/3$ power of its density. Thus $\|Sx_{\rm lo}\|_{4,c}\le\epsilon_0^{1/3}A^2$ by the provisional global bound and duality. On the high part in each cell, 
\dsp{A9-9-336}{}{\|P_i x_{\rm hi}\|_{b_*,c}
 \le(\epsilon_0A^3)^{-d/3}
      \|P_i x_{\rm hi}\|_{4/3,c}^{1+d/3}
 \le\epsilon_0^{-d/3}A^{-d}\|P_i x\|_{4/3,c}.}
 This uses $4/(3b_*)=1+d/3$ and $\|P_ix\|_{4/3,c}\le1$. The sequence of local $4/3$ norms has $\ell^{4/3}$ norm one and hence $\ell^4$ norm at most one. The preceding cell estimate gives 
\dsp{A9-9-337}{}{\|Sx\|_{4,c}\le
 \left(\epsilon_0^{1/3}+B_{k,\delta}\lambda_{\rm op}(1+\epsilon_0^{-d/3})\right)
      A^2 .}
 Choose $\epsilon_0$ small and then $\lambda_{\rm op}>0$ small to make the coefficient strictly below $1/2$. Thus the global test improves also at contact, with no advance assumption on local tests of newly admitted rectangles.

\clearpage

\section{Column moments and comparison across widths}\label{sec:warm}

We derive estimates on a polynomial square that allow the fourth
moment of a normalized column to grow with the size. In the stochastic
equations the size of this moment enters through its ratio to the
inverse variance parameter. For weighted operator norms we will need
only a power saving in a fourth norm, with an exponent that can be
arbitrarily small.

\subsection{Response with a growing column bound}\label{ch-A11}
\subsubsection{Intrinsic coordinates}\label{sc-A11-1}

Use the conventions of \eqref{eq-A4-4-65} with inverse variance
parameter $N$, between two fixed positive powers of $M$. Take an
interval on which $\beta>0$, $\dot\beta=-\beta$ and
$\dd H_t=\sqrt\beta[\dd W_t]$ with independent standard real
Brownian motions, conditionally on the initial data. The origin of
$t$ is arbitrary. On a stopped positive branch write
\[
 \begin{gathered}
 G=(H_t-E-\beta[\nu])^{-1},\qquad \nu_x=G_{xx},\qquad
 y=\Im\nu,\qquad R=[\sqrt{\beta y}],\qquad C=RGR,\\
 h=\beta/N,\qquad c_x=hy_x^2,\qquad
 D_{xz}=\frac{|C_{xz}|^2}{N c_x c_z},\qquad P_{xz}=c_z D_{xz}.
 \end{gathered}
\]
Thus $R=\sqrt N R_0$ in \eqref{eq-A4-4-65}. Put
$\int f\,\dd c=\sum_x c_x f_x$ and
$\|w\|_{p,c}=\|w/\sqrt c\|_{L^p(c)}$ for counting vectors.
By \eqref{eq-A4-4-68}, $\|C\|\le1$, $\|Ce_x\|^2=Nc_x$ and
$P$ is Markov and reversible in $c$. Let $\mathcal Q$ have
density $C_{xz}^2/(Nc_xc_z)$ in $c$, so its counting matrix is
$Q_{xz}=\beta G_{xz}^2$ and $|\mathcal Q f|\le P|f|$.

Assume polynomial bounds in $M$ on the dimension, $c$ and $1/c$.
The analytic hypothesis we need is
$\|\mathcal S\|_{2\to2}\le C_0$ in $L^2(c)$, where
$\mathcal S=(I-\mathcal Q)^{-1}$. Write
\[
 J=\sup_x\int D_{xz}^2\,\dd c_z,\qquad
 \epsilon=J/N,\qquad l=1+\log M .
\]
All estimates are pointwise in the stopped state. The following
coefficient bounds hold without a smallness assumption on $J/N$.

\subsubsection{The scalar coefficients}\label{sc-A11-2}

Write $\dd\nu/y=u+v\,\dd t$ in noise and drift parts. Let
$Z_x=\dd W_x/\sqrt{Nc_x}$, $\xi=Z-u=\mathcal S Z$, and write
$\E_t$ for covariance contraction per unit time. Equations
\eqref{eq-A4-4-70}--\eqref{eq-A4-4-73} become
\begin{equation}\label{eq-A11-11-420}
 \begin{aligned}
 R\,\dd G\,R&=-C[\xi]C+C\mathcal V C\,\dd t,
 &\mathcal V&=[v]+\mathcal B,\\
 \mathcal B_{xz}&=C_{xz}\mathscr H_{xz}/N,
 &v&=\mathcal S g,\qquad g_x=(C\mathcal B C)_{xx}/(Nc_x),\\
 \sup_x\E_t|u_x|^2&\lesssim \epsilon,
 &\sup_{\|a\|_2=1}\|\xi'(a)\|_{L^2(c)}&\le C_0/\sqrt N .
 \end{aligned}
\end{equation}
Here $\mathscr H$ is the density of $\mathcal S^2-I$ and
$\xi'(a)$ is the coefficient in a Brownian direction $a$. Indeed
$Z$ has covariance $I/N$ in $L^2(c)$ and $u=-\mathcal Q\xi$.
The row of $\mathcal Q$ has second norm at most $\sqrt J$.
Bilinear symmetry gives
$N\E_t(\xi_x\xi_z-Z_x Z_z)=\mathscr H_{xz}$. These arguments,
including the directional estimate on complexified inputs, use
only the stated inverse bound.

To estimate $\mathcal S$ in supremum norm, average $\mathcal Q$
with the identity. In fact $\|\mathcal Q\|\le1$
by Markov domination, so
\[
 \left\|\tfrac12(I+\mathcal Q)f\right\|_2^2
 \le \|f\|_2^2-\tfrac14\|(I-\mathcal Q)f\|_2^2
 \le (1-1/(4C_0^2))\|f\|_2^2 .
\]
In the expansion of $\mathcal S$ as half the sum of powers of
$(I+\mathcal Q)/2$, the first $O(l)$ terms have supremum norm at
most one each. The remaining sum costs $O(1)$ by the geometric
decay and the polynomial cost of changing norms. Thus
$\|\mathcal S\|_{\infty\to\infty}\lesssim_* l$.
For $L^4(c)$, interpolation of the same averaged operator between
$L^2(c)$ and $L^\infty$ gives norm at most
$(1-1/(4C_0^2))^{1/4}<1$. Summing the series directly yields
$\|\mathcal S\|_{4\to4}\lesssim 1$.

Factor $\mathcal S^2-I=\mathcal Q(2I-\mathcal Q)\mathcal S^2$.
Its density has row and column second norms $O(\sqrt J)$ by
symmetry. The same is true for $\mathcal Q\mathcal S$. To allow
spatial weights let $W$ be positive diagonal, and suppose for
both signs that
$\|(W^{\pm1}CW^{\mp1})e_x\|_2\le A\sqrt{Nc_x}$ for all $x$,
with $A\ge1$. Then
\begin{equation}\label{eq-A11-11-421}
 \sup_x\int|\mathscr H_{xz}|^2\,\dd c_z\lesssim J,\qquad
 \|W\mathcal B W^{-1}\|_{p,c\to p,c}\lesssim A\sqrt\epsilon,\qquad
 \|v\|_\infty\lesssim_* l\sqrt\epsilon
 \quad(1\le p\le\infty).
\end{equation}
Indeed the absolute density of $\mathcal B$ is
$N^{-1/2}\sqrt D\,|\mathscr H|$. Place the weight ratio on
$\sqrt D$ and apply Cauchy--Schwarz in each row and column.
These two absolute sums prove the operator estimate. At $W=I$
we may take $A=1$, and the column lengths of $C$ imply
$\|g\|_\infty\le\|\mathcal B\|$. The preceding supremum bound
on $\mathcal S$ finishes the proof.

\subsubsection{Tests of one column}\label{sc-A11-3}

At a fixed input site $a$ consider the unit vector and density
\[
 z=RGe_a/\sqrt{y_a}=Ce_a/\sqrt{Nc_a},\qquad
 f_x=|z_x|^2/c_x=D_{xa}.
\]
For $q=1,2$, a deterministic nonnegative multiplier $b$ and a
deterministic scale $T>0$ put
\[
 Y=\|[b]z\|_{2q,c}^{2q},\qquad
 \mathcal I=\int b^{2q} f^{q-1}P f\,\dd c ,
 \qquad \partial_t b^{2q}\le-\mu b^{2q}.
\]
Take $f^0=1$ and piecewise differentiable weights and scales.
Suppose $Y+\mathcal I\lesssim_* T$. Define
\begin{equation}\label{eq-A11-11-428}
 \begin{aligned}
 E_b&=T^{-1/(2q)}\left(\|[b]C\mathcal V z\|_{2q,c}
        +(\E_t\|[b]C[u]z\|_{2q,c}^2)^{1/2}\right),\\
 D_b&=T^{-1/(2q)}\sup_{\|a'\|_2=1}
                \|[b]C[\xi'(a')]z\|_{2q,c},
 \end{aligned}
\end{equation}
where the directions $a'$ are real. If
$E_b+D_b+l\sqrt\epsilon=o(1)$, then
\begin{equation}\label{eq-A11-11-429}
 \begin{aligned}
 \operatorname{drift}(Y/T)
 &\le -(1+\mu+T'/T)Y/T+q(2q-1)\mathcal I/T+o(1),\\
 \operatorname{sd}(Y/T)
 &\le 2q(Y/T)^{1-1/(2q)}D_b+C_*\sqrt\epsilon .
 \end{aligned}
\end{equation}
Here $\operatorname{sd}$ denotes the norm of the real martingale
coefficient per square root of time. The same estimates hold for
the adjoint by conjugation.

To verify the deterministic damping, write
\[
 Y=\frac{\beta N^{q-1}}{y_a^q}
       \sum_x b_x^{2q}y_x^{2-q}|G_{xa}|^{2q}.
\]
The factor $\beta$ gives $-Y$. Each factor $y_x^{2-q}/y_a^q$
has relative standard deviation $O(\sqrt\epsilon)$ and relative
drift $O_*(l\sqrt\epsilon)$ by \eqref{eq-A11-11-420} and
\eqref{eq-A11-11-421}, including the quadratic terms.

With exterior factors frozen the noise of the column is
$-C[\xi]z$ and its drift is $C\mathcal V z$.
The variance of $C[Z]z$ at $x$, divided by $c_x$, is $(Pf)_x$.
The real gradient and Hessian of $|w|^{2q}$ have norms at most
$2q|w|^{2q-1}$ and $2q(2q-1)|w|^{2q-2}$. This proves the
directional term and gives the displayed injection after the
It\^o factor $1/2$. The pure correction to this square is bounded,
up to a fixed factor, by
\[
 T^{-1}\int b_x^{2q}f_x^{q-1}
            \E_t |(C[u]z)_x/\sqrt{c_x}|^2\,\dd c_x
 \le T^{-1}Y^{1-1/q}\E_t\|[b]C[u]z\|_{2q,c}^2
 \lesssim_* E_b^2 .
\]
Use $Y^0=1$ when $q=1$. The cross term costs
$O_*(E_b\sqrt{\mathcal I/T})$ by Cauchy--Schwarz, and the
direct drift costs $O_*(E_b)$ by H\"older. Pairing the scalar
noise in the exterior factors with the differentiated column
costs $O_*(\sqrt\epsilon(\sqrt{\mathcal I/T}+E_b))$ by the same
two square bounds. This proves \eqref{eq-A11-11-429}.

\subsection{Displacement through a fixed number of transitions}

Let $r_{xz}$ be the periodic distance divided by a deterministic
positive differentiable length $a_t$, and fix a positive integer $m$. Put
$W_{xz}=(1+r_{xz})^m$ and assume
$\sup_x\sum_z W_{xz}^2 P_{xz}\lesssim_*1$ and $\epsilon\le1$.
The weight satisfies $W_{xz}\le W_{xy}W_{yz}$.
First we estimate the errors in
\[
 \dd P=(-P+P^2+\mathcal R_P)\,\dd t+\dd\mathcal N_P .
\]
With $\mathcal A=\max_{S=C,C^*}\|S\|_{2\to4,c}$, the bounds are
\begin{equation}\label{eq-B7-7-302}
 \begin{aligned}
 \sup_x\sum_z W_{xz}|(\mathcal R_P)_{xz}|
    &\lesssim_* l\sqrt\epsilon ,\\
 \sup_x\sum_z W_{xz}\operatorname{sd}((\dd\mathcal N_P)_{xz})
    &\lesssim_* 1 ,\\
 \sup_{x,\ |g_z|\le W_{xz}}
      \operatorname{sd}((\dd\mathcal N_P g)_x)
    &\lesssim_* \sqrt\epsilon+\mathcal A J^{1/4}/\sqrt N .
 \end{aligned}
\end{equation}
Here and below a test inside an instantaneous noise coefficient
is held fixed.

Fix the starting site $x$ and write $w=RGe_x/\sqrt{y_x}$.
Its squared coordinates are $P_{xz}=\beta y_z |G_{zx}|^2/y_x$.
With the exterior factors frozen, the bare noise $-C[Z]w$ has
coordinate variances $(P^2)_{xz}$, and the actual noise
$-C[\xi]w$ has variances at most $C_0^2$ times these by
\eqref{eq-A11-11-420}. Both have bounded expected squared
Euclidean norm with weight $W_{x\cdot}$ by the two-step
displacement bound. Their difference $C[u]w$ has unweighted
mean square $O(\epsilon)$ since $C$ is a contraction.
The drift $C\mathcal V w$ has norm $O_*(l\sqrt\epsilon)$.
In the difference of the two squares place the weight on the
sum of the noise magnitudes, and in the drift pairing place
it on $w$. Cauchy--Schwarz gives the required row error.
The factor $y_z/y_x$ has relative standard deviation
$O(\sqrt\epsilon)$ and drift $O_*(l\sqrt\epsilon)$, so its
mixed variation costs $O_*(\sqrt\epsilon)$ by the same
weighted row estimate. This leaves exactly $-P+P^2$ from
$\dot\beta$ and the bare noise square. The second line of
\eqref{eq-B7-7-302} follows by summing
$C|w_z|\sqrt{(P^2)_{xz}}+C\sqrt\epsilon |w_z|^2$ with the weight.
For the last line test the internal noise in a unit direction
against $[g]w$, of bounded Euclidean norm. Since
\[
 \|[\xi'(a')]w\|_{4/3,c}
 \le \|\xi'(a')\|_{L^2(c)}\|w\|_{4,c}
 \le C_0 J^{1/4}/\sqrt N ,
\]
duality bounds this term by $C_*\mathcal A J^{1/4}/\sqrt N$.
The exterior noise contributes $O_*(\sqrt\epsilon)$.

For the spatial form $\mathcal L=\Gamma(I-P)$, $\Gamma=[c]$,
the resulting extension of \eqref{eq-A4-4-91} is
\begin{equation}\label{eq-A11-11-422}
 \dd\mathcal L=(-\mathcal L\Gamma^{-1}\mathcal L+\mathcal R)\,\dd t
                     +\dd\mathcal N,\qquad
 \sum_z W_{xz}|\mathcal R_{xz}|\lesssim_* c_x l\sqrt\epsilon .
\end{equation}
Indeed $\dd c_x/c_x$ has drift $-1+O_*(l\sqrt\epsilon)$ and
standard deviation $O(\sqrt\epsilon)$. The first two lines of
\eqref{eq-B7-7-302} bound the errors in the product rule, and
$-\Gamma(I-P)+\Gamma(P-P^2)=-\Gamma(I-P)^2$.

For fixed $j\ge1$ put $V_j(x)=\sum_z(P^j)_{xz} r_{xz}^m$ and
$\lambda_r=\partial_t\log a_t$. Then
\[
 \begin{aligned}
 \operatorname{drift} V_j(x)
   &=-(j+m\lambda_r)V_j(x)+j V_{j+1}(x)
      +O_*\big(l\sqrt\epsilon+\mathcal A J^{1/4}/\sqrt N\big),\\
 \operatorname{sd} V_j(x)
   &\lesssim_* \sqrt\epsilon+\mathcal A J^{1/4}/\sqrt N .
 \end{aligned}
\]
For a single differential at a row $y$ the remaining transitions
applied to $r_{x\cdot}^m$ give a test bounded at $z$ by
$C_*W_{xy}W_{yz}$. The transitions preceding that row have
bounded $W$ moments. This proves the single insertion estimates,
with principal terms coming from the $j$ choices of position and
the derivative of distance. For a double insertion apply the last
line of \eqref{eq-B7-7-302} to the inner differential first.
The resulting standard deviation at $y$ is bounded by the
last line times $C_*W_{xy}$. Propagate this bound through the
intervening transitions by the triangle inequality. At the outer
insertion use Cauchy--Schwarz in the common Brownian directions
and the second line of \eqref{eq-B7-7-302} to sum the entry
standard deviations. This gives the stated drift error, including
the contribution of the tested noise.

\paragraph{Mass of long transitions.}
For the endpoint estimate of a displacement sequence we also use
the following deterministic observation. Suppose every cutoff
equal to one on a square of side $b\ge1$ in $r$ units and
decreasing linearly to zero by the boundary of its triple has
bounded energy $\frac12\sum_{x,z} c_xP_{xz}|\phi_x-\phi_z|^2$.
Restrict the entries of $P$ to endpoints in a ball of radius
$2nU$ and lengths at least $U/n$, with $n$ fixed and
$U\ge 10n$. For the restricted transition $P'$,
\begin{equation}\label{eq-B7-7-298}
 \int P'\mathbf1\,\dd c\le C_n,\qquad
 \|P'\mathbf1\|_{L^2(c)}\le\sqrt{C_n}.
\end{equation}
Cover the ball by $O_n(1)$ squares of side $U/(10n)$.
From each such square any retained transition ends outside its
triple, so its total mass is bounded by the corresponding cutoff
energy by reversibility. Sum over the cover and use
$0\le P'\mathbf1\le1$ for the second bound.

\subsection{Larger imaginary widths}\label{sec:wide}

\subsubsection{The differential at fixed additional width}\label{sc-B9-2}

Fix $v'\ge0$ and let
\[
 G_{v'}=(G^{-1}-\ii v'[y])^{-1},\qquad
 \lambda=1+v'/\beta,\qquad C_\lambda=R G_{v'} R,\qquad
 N_\lambda=\Im C_\lambda,\qquad p_{\lambda,x}=(N_\lambda)_{xx}/(Nc_x).
\]
Here $L=R^{-1}(H_t-E-\beta[\Re\nu])R^{-1}$ is real symmetric.
Since $C^{-1}=L-\ii I$,
$C_\lambda=(L-\ii\lambda I)^{-1}$,
$N_\lambda=\lambda C_\lambda^*C_\lambda$ and
$N_\lambda/\lambda$ decreases in positive order. Also
$p_{1,x}=1$ and $\|C_\lambda\|\le1/\lambda$. We will use
\[
 C_b-C_a=\ii(b-a)C_a C_b,\qquad
 \|C_a\|_{2\to4,c}^2=\|C_a\|_{4/3,c\to2}^2
                  =a^{-1}\|N_a\|_{4/3,c\to4,c}.
\]
The last equalities follow by duality and normality. For a
positive operator the mixed norm equals the supremum of its
quadratic form on the $4/3,c$ unit ball by Cauchy--Schwarz.

The field still solves the equation at width one. In taking the
differential of $G_{v'}$ we must differentiate the extra absorption
$v'[y]$. Set
\[
 U=u+\ii(\lambda-1)\Im u,\qquad
 z_x=(G_{v'}(x,x)-\nu_x)/y_x .
\]
Multiplying by the exterior factors $R$ after differentiation gives
\begin{equation}\label{eq-B9-9-350}
 \begin{aligned}
 R\,\dd G_{v'}\,R&=-C_\lambda[Z-U]C_\lambda
                          +C_\lambda V_\lambda C_\lambda\,\dd t,\\
 V_\lambda&=[z]+[v+\ii(\lambda-1)\Im v]+\mathcal B_\lambda,\\
 \mathcal B_\lambda
 &=\E_t\big([U]C_\lambda[U]-[Z]C_\lambda[U]-[U]C_\lambda[Z]\big).
 \end{aligned}
\end{equation}
Indeed the inverse rule gives
$\E_t[Z-U]C_\lambda[Z-U]$ in addition to the first differential
of the pencil, and
$\E_t[Z]C_\lambda[Z]-[\nu/y]=[z]$. For
$p_*=\max_x p_{\lambda,x}$ we have
\begin{equation}\label{eq-B9-9-351}
 \begin{aligned}
 \|z\|_\infty&\le(\lambda-1)\sqrt{p_*/\lambda},\\
 \|V_\lambda-[z]\|/\lambda
    &\lesssim_* l\sqrt\epsilon
                  +\sqrt{\epsilon p_*/\lambda}+\epsilon .
 \end{aligned}
\end{equation}
For the first bound apply the resolvent identity with $a=1$
using both column lengths. For each cross term the covariance
$\E_t Z_x U_w$ is $1/N$ times a linear combination of the density
of $\mathcal Q\mathcal S$ and its conjugate with coefficients
$O(\lambda)$. Their row and column second norms before taking the
combination are $O(\sqrt J)$. In the absolute Schur test with
weights $\sqrt c$ use
$\|C_\lambda e_x\|\le\sqrt{Nc_x p_*/\lambda}$ in both orientations.
This gives $O(\lambda\sqrt{\epsilon p_*/\lambda})$. By
Cauchy--Schwarz in the noise variables the double response costs
at most $\|C_\lambda\|\sup_x\E_t|U_x|^2=O(\lambda\epsilon)$.
The field drift is covered by \eqref{eq-A11-11-421}.

If the extra absorption is a fixed diagonal $v'[y^0]$ for a
positive field $y^0$ prescribed at the start, the same equation
holds with $U=u$ and field drift $[v]$. Here every occurrence
of the enlarged resolvent uses this fixed absorption. In particular
the bare drift is still the normalized diagonal difference.
When $y^0/y\asymp1$ and the new columns have norms
$O(\sqrt{Nc_x/\lambda})$, the resolvent identity inserts
$\ii(\lambda-1)[y^0/y]$ and gives
$\|z\|_\infty\lesssim(\lambda-1)/\sqrt\lambda$. The same Schur
proof works with these column bounds and $\|R G_{v'} R\|\lesssim
1/\lambda$ from absorption.

\subsubsection{A diagonal comparison}\label{sc-B9-3}

Return to the moving field in \eqref{eq-B9-9-350}. The comparison
uses $\lambda'=\lambda-1$. Take $F(t)=\max_x(p_{\lambda,x}+.01)$
and start at a time $i$ with $\lambda_i\ge2$ and
$\Re(\mathcal Q\mathbf1)_x\le .6$ for all $x$. Then
\[
 \frac{(N_1^2)_{xx}}{Nc_x}
   =\tfrac12(1-\Re(\mathcal Q\mathbf1)_x)\ge .2,\qquad
 N_2/2=N_1(I+3N_1)^{-1}\preceq N_1-\tfrac34N_1^2 .
\]
Indeed $\Re C^2=N_1-2N_1^2$ and
$(1+3t)^{-1}\le1-3t/4$ for $0\le t\le1$. By monotonicity
$F(i)/\lambda_i\le .86$. Below width two, $p_{\lambda,x}\le\lambda$.

For an upper bound on the drift of $\log(p_{\lambda,x}+.01)$
write it as $\log(\Im G_{v'}(x,x)+.01y_x)-\log y_x$.
The correction in the first logarithm is nonpositive.
In $\dd G_{v'}(x,x)/y_x$ the drift has modulus at most
$p_{\lambda,x}\|V_\lambda\|/\lambda$, while the bare and response
noise variances are at most
\[
 \frac1N\left\|\frac{C_\lambda e_x}{\sqrt{Nc_x}}\right\|_{4,c}^4,
 \qquad C p_{\lambda,x}^2\epsilon ,
\]
respectively, by independence for $Z$ and the two column lengths
for $U$. Thus for $\epsilon\le1$ the upper logarithmic drift is
\[
 (\lambda-1)\lambda^{-3/2}\sqrt F+O_*(l\sqrt\epsilon)
\]
by \eqref{eq-B9-9-351} and $p_*/\lambda\le1$. The bracket rate
is bounded by a constant times the first variance plus $C\epsilon$.

Suppose on a time interval the integrated error, the absolute
martingale increments from $i$ and the total upward logarithmic
jumps together cost at most $\delta$ at every site and prefix.
Integrating at each site before maximizing gives
\begin{equation}\label{eq-B9-9-354}
 F(t)\le F(i)e^\delta D(t),\qquad
 D(t)=\exp\!\int_i^t(\lambda-1)\lambda^{-3/2}\sqrt F\,\dd s .
\end{equation}
The absolutely continuous function $D^{-1/2}$ has derivative
bounded below by
$-\frac12 e^{\delta/2}\sqrt{F(i)}(\lambda-1)\lambda^{-3/2}$.
Integrating in $\lambda$ up to infinity gives
$D^{-1/2}\ge1-e^{\delta/2}\sqrt{.86}$. Thus a fixed bound on
$F(i)$ gives a fixed bound throughout when $\delta$ is sufficiently
small.

\paragraph{Freezing the exterior factors.}
When a matrix martingale is tested from time $i$, put
$D_t=R_iR_t^{-1}$ and $H_t^{(v')}=R_i\Im G_{v'}(t)R_i$.
Since $D_t[c_t/c_i]^{1/4}=e^{(t-i)/4}I$,
\begin{equation}\label{eq-B9-9-357}
 \begin{aligned}
 \|D_t x\|_{4/3,c_t}&=e^{(t-i)/4}\|x\|_{4/3,c_i},\\
 \|H_t^{(v')}\|_{4/3,c_i\to4,c_i}
   &=e^{(t-i)/2}\|N_{\lambda(t)}\|_{4/3,c_t\to4,c_t}.
 \end{aligned}
\end{equation}
The second identity follows by transforming both arguments
in the bilinear pairing, and applies also to $C$ in place of
$N_{\lambda(t)}$ with $D_t C D_t$ on the left.

\subsection{Weighted operator bounds by diagonal powers}\label{ch-B8}

To propagate a conjugated operator norm we freeze the two
exterior factors and use a Hermitian dilation. The diagonal
powers of this dilation control the cost of a noise insertion
at one site. In the high trace, log convexity allows us to use
one low diagonal power and to sum the other factor by trace
H\"older.

\subsubsection{The paired noise}\label{sc-B8-2}

For positive diagonal $W$ fixed at time $i$ set
\[
 T=W R_i G_t R_i W^{-1},\qquad
 Z=\begin{pmatrix}0&T\\T^*&0\end{pmatrix},\qquad
 D_0=R_t R_i^{-1}.
\]
Here $Z$ denotes the dilation. By \eqref{eq-A11-11-420},
\begin{equation}\label{eq-B8-8-328}
 \dd Z=Z\,\dd B\,Z+Z J' Z\,\dd t ,
\end{equation}
where $\dd B,J'$ are self-adjoint, with zero diagonal blocks and
lower left blocks $-D_0[\xi]D_0$ and $D_0W\mathcal V W^{-1}D_0$.
The real and imaginary covariance of the diagonal entries in the
noise block is dominated by $C[1/(Nc_i)]$ repeated twice.
Indeed apply the directional bound in \eqref{eq-A11-11-420}
and use $D_0^4/(Nc_t)=(\beta_t/\beta_i)/(Nc_i)$ entrywise.

\subsubsection{Diagonal and trace bounds}\label{sc-B8-3}

We prove the following version with variable powers. Let $Z$ be
Hermitian of dimension $n\le M^{C_*}$ on $[i,f]$, $f-i\le2$,
and satisfy \eqref{eq-B8-8-328} with predictable self-adjoint
insertions. The Brownian differential $\dd B$ acts on disjoint
coordinate pairs indexed by $x$,
by two conjugate off-diagonal entries on each pair. Its joint
real and imaginary covariance is bounded above by
$C_q[1/w_x]$ repeated twice for weights $w_x>0$ fixed at $i$.
For a paired coordinate $v$ write $x(v)$ for its pair and put
\[
 \mathfrak n(u)^4=\sum_{v\ {\rm paired}}\frac{|u_v|^4}{w_{x(v)}}.
\]
Suppose for every such $v$ over $x$ and every $u$,
\[
 \|Ze_v\|^2\le K_1 w_x,\qquad
 \mathfrak n(Ze_v)\le C_*\sigma\sqrt{w_x},\qquad
 \mathfrak n(Zu)\le C_*\sigma\|u\|_2 .
\]
Here $\sigma>0$ is a deterministic bound. Choose a positive
integer $p$ of at most polynomial size with
\[
 (1+\log(en))^3=o(p),\qquad
 p\sigma^2\sqrt{1+\log M}=o(1).
\]
For instance $\sigma=M^{-\chi}$ and $p=\lceil M^{\chi/10}\rceil$
work for any fixed $\chi>0$. From $\|Z(i)\|\le L_1$, for fixed
$L_1>0$, we obtain
\begin{equation}\label{eq-B8-8-329}
 \|Z(t)\|\le R_*(t)=4L_1 e^{H_0(t-i)}
\end{equation}
with conditional failure probability smaller than any fixed
inverse power of $M$, provided $R_*\|J'\|\le1$. Here $H_0$
depends only on $K_1,C_q$. All assumptions need hold only up
to first contact with the following barriers or any earlier
adapted stop.

Put $h_0=3/2$ and $K_*=32\max(1,K_1)$. Use the simultaneous bounds
\begin{equation}\label{eq-B8-8-330}
 \begin{aligned}
 m_j(v)&=(Z^{2j})_{vv}\le A_j(v)=
       K_* w_x R_*^{2j-2} j^{-h_0}
       &&(1\le j\le p,\ v\text{ paired}),\\
 U&=\Tr Z^{2p}\le R_*^{2p}.
 \end{aligned}
\end{equation}
The bound for $j=1$ has strict slack throughout. Initially
$m_j(v)\le K_1w_xL_1^{2j-2}$ and $U\le n L_1^{2p}$, so all
ratios are below $1/8$ for large $M$. The trace bound gives
$\|Z\|\le R_*$ even at contact. Extracting powers above $p$
in operator norm yields
\begin{equation}\label{eq-B8-8-331}
 m_a(v)\le 2^{h_0} K_*w_x R_*^{2a-2}a^{-h_0}
                      \qquad (1\le a\le2p).
\end{equation}

\paragraph{The diagonal drift.}
For integers $2\le l'\le 2p$ we have
\begin{equation}\label{eq-B8-8-332}
 \|\E_t(\dd B\,Z^{l'}\dd B)\|
      \le C K_* R_*^{l'-2}(l')^{-h_0}.
\end{equation}
Replace $Z^{l'}$ by $|Z|^{l'}$ to bound the absolute quadratic
form. This positive contraction increases if the covariance of
the real noise coordinates is replaced by the diagonal majorant.
Each pair then costs at most $C$ times the sum of the two
corresponding diagonals of $|Z|^{l'}$ divided by $w_x$.
Use \eqref{eq-B8-8-331} and Cauchy--Schwarz between consecutive
even powers for odd $l'$.

A quadratic It\^o term in $m_j(v)$ is a diagonal entry of
$Z^a\E_t(\dd B\,Z^{l'}\dd B)Z^d$ with $a,d\ge1$, $l'\ge2$,
$a+d+l'=2j+2$. The positions $r<s$ give
$(a,l',d)=(r,s-r+1,2j-s+1)$, so each triple occurs once.
By \eqref{eq-B8-8-331}--\eqref{eq-B8-8-332} the sum of absolute
values is at most
\[
 C K_*^2 w_x R_*^{2j-2}
 \sum_{a+d+l'=2j+2}a^{-h_0/2}d^{-h_0/2}(l')^{-h_0}
 \le C K_* j A_j(v).
\]
At fixed $a+d=k$ the inner sum costs $C k^{1-h_0}$ by splitting
in halves. Splitting the remaining sum at $l'=j$ then gives
$O(j^{1-h_0}+j^{2-2h_0})=O(j^{1-h_0})$. The ordinary drift
has $a+d=2j+1$ with $J'$ inserted, so it costs
$C R_*\|J'\|j A_j(v)\le Cj A_j(v)$ by the same convolution.

\paragraph{The diagonal noise.}
For the coefficient $B'$ in a real unit Brownian direction,
covariance domination and H\"older over the two entries in each
pair give
\[
 |u^*B'z|\le C\mathfrak n(u)\mathfrak n(z).
\]
For $1\le a\le2p$,
$\mathfrak n(Z^a e_v)\le C_*\sigma(K_*w_x)^{1/2}
 R_*^{a-1}a^{-h_0/2}$.
Use the column assumption at $a=1$, and the operator assumption
on $Z^{a-1}e_v$ together with \eqref{eq-B8-8-331} for $a\ge2$,
absorbing $R_*^{-1}\le(4L_1)^{-1}$ into the constant.
The convolution for $a+d=2j+1$ therefore gives
\begin{equation}\label{eq-B8-8-335}
 \operatorname{sd} m_j(v)\le C_*\sigma^2 j A_j(v).
\end{equation}

\paragraph{The high trace.}
By cyclicity the quadratic drift of $U$ is a sum of terms
\[
 \Tr Z^a\E_t(\dd B\,Z^d\dd B),\qquad a+d=2p+2,\qquad a,d\ge2,
\]
with multiplicity at most $2p$ per pair of exponents. In an
eigenbasis of $Z$ each term uses squared absolute entries of
$\dd B$, so taking absolute values on the powers gives an upper
bound. The resulting positive form admits the same covariance
majorant. For $b\ge0$ let $s_b(x)$ be the sum of the two
diagonal entries of $|Z|^{2b}$ at pair $x$. The positive
compressions to that pair have norms at most their traces.
Consequently the bound for one term is
\[
 C\sum_x \frac{s_{a/2}(x)s_{d/2}(x)}{w_x}.
\]
Let $l_*=\lfloor p/(1+\log(en))\rfloor$ and
$b=\min(a/2,d/2,l_*)$. By log convexity of the moments of the
positive spectral measure on this pair, the product is at most
$s_b(x)s_{p+1-b}(x)$. This also holds for a measure supported
at zero. Bound the first factor by
$C K_* w_x R_*^{2b-2} b^{-h_0}$ using
\eqref{eq-B8-8-330} and interpolation. The weight cancels.
Trace H\"older gives
\[
 \sum_x s_{p+1-b}(x)
 \le \Tr|Z|^{2(p+1-b)}
 \le n^{(b-1)/p}U^{(p+1-b)/p}
 \le e R_*^{2(p+1-b)}.
\]
Thus each term costs $C K_* b^{-h_0}R_*^{2p}$. The sum of
$b^{-h_0}$ over the exponent pairs is at most
$C(1+p l_*^{-h_0})\le C$ by our lower bound on $p$.
The total quadratic drift is at most $C K_*pR_*^{2p}$.
The ordinary drift costs $2p\|J'\|R_*^{2p+1}\le2pR_*^{2p}$.
In a unit direction $\|Z B' Z\|\le C_*\sigma^2$ by the
operator assumption. The trace martingale coefficient is bounded
by $2p C_*\sigma^2\Tr|Z|^{2p-1}\le C_*p\sigma^2 R_*^{2p}$
using trace H\"older and $R_*\ge4L_1$.

\paragraph{Excluding contact.}
For each ratio $X$ in \eqref{eq-B8-8-330} of order $j\ge2$
the drift is at most $-jH_0 X+C K_*j$, including $j=p$ for
the trace. Choose $H_0$ so $C K_*/H_0\le1/8$.
All stopped ratio martingales have standard deviation rate
at most $C_* p\sigma^2$. By the scalar maximal inequality
the conditional cost of a primitive exceeding $1/16$ is at
most $2\exp(-c_*/(p^2\sigma^4))$ per test. The hypothesis
on $p\sigma^2$ absorbs every polynomial union. Integration by
parts against the exponential damping bounds each ratio by
$1/8+1/8+2/16<1$. This proves \eqref{eq-B8-8-329}.

\subsubsection{Changing width and reducing the exponent}

First consider a bounded ratio of widths. Put $T=a C_a$,
$W(z)=[e^{z\phi}]$ for a real field $\phi$, and
$T(z)=W(z)T W(-z)$. If $\|T(\pm A)\|\le L'$ for some $A>0$,
then for any fixed $\Lambda_0\ge1$ there is $c(L',\Lambda_0)>0$
such that
\begin{equation}\label{eq-B11-11-417}
 \|W(z)\lambda C_\lambda W(-z)\|\le2
 \qquad (1\le \lambda/a\le\Lambda_0,\quad |z|\le c(L',\Lambda_0)A).
\end{equation}
Indeed the three-lines bound and Cauchy's estimate on the strip
give $\|T(z)-T\|\le C L'|z|/A$ for $|z|\le A/4$. For
$u=\lambda/a$ write $D(z)=(I-\ii(u-1)T(z))^{-1}$. Spectral
calculus gives $\|D(0)\|\le1$. When the difference of the $T$'s
is at most $1/(4\Lambda_0)$ the Neumann series gives
$\|D(z)\|\le2$. The resolvent identity
\[
 uT(z)D(z)-\lambda C_\lambda=uD(z)(T(z)-T)D(0)
\]
now proves the assertion.

For unbounded widths we use two spatial rates. Let $W$ be
positive diagonal and $1\le a\le\lambda$. Assume for both
signs that
\[
 \|W^{\pm1}\lambda C_\lambda W^{\mp1}\|
 +\|W^{\pm10}a C_a W^{\mp10}\|\le L',\qquad
 \|W^{\pm10}C W^{\mp10}e_x\|\le A_0\sqrt{Nc_x},\qquad
 p_{a,x}\le C_0 .
\]
Then
\begin{equation}\label{eq-B11-11-420}
 \|W^{\pm1} C_\lambda W^{\mp1}e_x\|
 \le C(L',A_0,C_0)a^{-.45}\sqrt{Nc_x}.
\end{equation}
Use $C_a=(I+\ii(a-1)C_a)C$ for the crude column bound at
the tenfold rate and $\|C_a e_x\|^2=Nc_x p_{a,x}/a$ at
rate zero. H\"older on the entries with fraction $.9$ at rate
zero gives the gain at the single rate. The identity
$C_\lambda=(I+\ii(\lambda-a)C_\lambda)C_a$ preserves this
bound. Reversing the signs gives the row estimate by transposition.
In particular a sufficiently large fixed $a$ gives any prescribed
small column factor once $L',A_0,C_0$ have been fixed.
The hypothesis at this $a$ can be met by \eqref{eq-B11-11-417}
from width one by reducing the initial rate.

Finally let the running weight be $W^{\theta_t}$ with
$0\le\theta_t\le e^{-\gamma(t-i)}$ for some fixed $\gamma>0$.
If a frozen conjugation bound is $8L_1e^{2H_0}$, as follows
from \eqref{eq-B8-8-329} with a conversion factor at most two,
interpolate with the unweighted contraction of $\lambda C_\lambda$
by applying the three-lines theorem to scalar matrix elements
of $W^z\lambda C_\lambda W^{-z}$ on $0\le\Re z\le1$,
as in \cite{Stein}. The moving norm after one unit
is at most $L_1/2$ provided
\begin{equation}\label{eq-B11-11-447}
 (8L_1 e^{2H_0})^{e^{-\gamma}}\le L_1/2 .
\end{equation}
This is possible because $H_0$ is independent of $L_1$.
The same conclusion holds with any fixed conversion factor
after adjusting the numerical constant.

\subsection{Gaussian distances at a restart}\label{sc-A12-4}

We need a dimension-independent estimate for the distance from a
proposed endpoint to a set of successful endpoints. For a real
Lipschitz function $F$ and a standard Gaussian vector $g$ in
any finite dimension, Gaussian concentration \cite{ST,Borell}
gives
\begin{equation}\label{eq-A12-12-487}
 \E e^{\lambda(F(g)-\E F(g))}
 \le e^{\lambda^2\operatorname{Lip}(F)^2/2},
 \qquad \lambda\in\mathbb R .
\end{equation}
For completeness, take a standard Brownian vector $B$ and
represent $\E(F(B_1)\mid\mathcal F_t)$ by the backward heat
solution evaluated at $B_t$. Gaussian convolution up to each
$t<1$ gives a smooth function with gradient bounded by
$\operatorname{Lip}(F)$. Thus the martingale bracket through
time one is bounded by $\operatorname{Lip}(F)^2$, using
continuity and linear growth for convergence at the endpoint.
Apply the exponential martingale inequality. This proof also
applies conditionally when the set defining $F$ is prescribed
by the initial history.

\clearpage

\section{Continuous evolution between returns}\label{sec:flow}

\subsection{Continuation from a regular matrix}\label{ch-A17}
We first continue from an arbitrary regular starting matrix on a single interval, conditionally on its history. The empirical estimate uses $\int\ell_s^2\,ds=O(R^2)$ over the times a square of side $R$ is eligible. On a sequence of intervals the spatial and empirical estimates run from the original start, while the moment and source estimates can be restarted.

\subsubsection{Scope and normalization}\label{sc-A17-1}
Take $\mf=1/\gamma\to\infty$, $V=L^2$, $p=1+\log V$, $\log \mf=o(p)$. Put $h_s=\mf^{-2}e^{-s}$, $\beta_s=\mf h_s$, $\ell_s=h_s^{-1/2}$ and $\rho_{ab}=\operatorname{dist}(a,b)/\ell_s$. Let 
\dsp{A17-17-627}{}{B\log \mf\le i\le t\le T\le p,\qquad i\le\eta_{\rm in}p,\qquad \ell_T\le L}
 for fixed $B>0$ and sufficiently small fixed $\eta_{\rm in}>0$. The main case has $\ell_T=o(L)$, in particular $T=u\log V-\log \mf$ for fixed $0<u<1$. We use deterministic times, or condition on a starting history that fixes the times on the new leg. After the start the noise must be standard Brownian in this enlarged filtration.

In hopping units let $H_i$ be real symmetric, $dH_s=\sqrt{\beta_s}[dW]$ with independent real Brownian coordinates, and at one deterministic bulk energy $E$ let 
\dsp{A17-17-628}{}{G=(H_s-E-\beta_s[\nu])^{-1},\quad \nu_a=G_{aa},\quad
 y_a=\Im\nu_a>0,\quad G'=G/\gamma,\quad R_0=[\sqrt{h y}].}
 All diagonal multipliers are in square brackets. The notation for counting matrices, densities, mass and the analytic derivative is 
\dsp{A17-17-629}{}{\begin{gathered}
 C=R_0G'R_0,\quad c_a=h y_a^2,\quad \Gamma=[c],\quad
 \Phi_{ab}=C_{ab}/\sqrt{\mf c_a c_b},\\
 D_{ab}=|\Phi_{ab}|^2,\quad P_{ab}=c_bD_{ab},\quad
 Q_{ab}=\sqrt{c_a c_b}\,\Phi_{ab}^2,\quad
 \mathcal L=\Gamma(I-P).
 \end{gathered}}
 Thus $C$ is complex symmetric and $\Im C=CC^*=C^*C$, with diagonal $\mf c_a$. In particular $P$ is reversible Markov. Use $L^v(c)$ for fields and $\|x\|_{v,c}=\|x/\sqrt c\|_{L^v(c)}$ for counting vectors. Write $\int_b=\sum_b c_b$ and 
\dsp{A17-17-630}{}{J_j=\sup_a\int_b\rho_{ab}^{2j}D_{ab}^2,\qquad
 I_j=\sup_a\int_b\rho_{ab}^{j}D_{ab}}
 with unit weight at $j=0$.

For a partition into comparable rectangular cells $U$ of side comparable to $\ell_s$ and weighted cell means $\bar f_U$, define 
\dsp{A17-17-631}{L1}{\mathcal D_{c,s}(f)=
 \sum_U\sum_{a\in U}c_a|f_a-\bar f_U|^2+
 \sum_{U\sim U'}|\bar f_U-\bar f_{U'}|^2 .}
 Use a product grid with nearest horizontal and vertical neighbors, counting a bounded number of duplicates at wraparound. Equivalence for comparable grids with uniform upper and lower masses follows from the change of grid argument in \hyperref[ch-A16]{the spatial comparison}, \S\ref{sc-A16-1}.

\subsubsection{Entrance conditions and conclusion}\label{sc-A17-2}
The following are fixed data of the starting history. Bounds are uniform in the energy and dimensions. When the empirical error can be requested arbitrarily small after the operator choices, the listed upper and lower constants must apply uniformly in that request.

\begin{enumerate}
\item
There is a positive root at $i$, $\|Q_i\|\le q_{\rm in}<1$, and $\max_a(|\nu_a(i)|+y_a(i)^{-1})\le e^{\epsilon_i i}$ for bounded $\epsilon_i\ge0$ (a fixed prefactor is harmless). There is an $m$ with $|m|\le C_m$, $\Im m\ge y_->0$. For each lattice square $U$ of side $R\ge \rho_0\ell_i$ assume 
\dsp{A17-17-632}{L2}{\|1_U(\nu(i)-m)\|_{2,\mathrm{count}}\le e_i R}
 with a small fixed $e_i$. We may use a fixed $\rho_0\le1/16$. An error $\tilde e_i\ell_i$ on each unit cell of a partition suffices with $e_i=C_{\rho_0}\tilde e_i$ by covering and summing the squared errors. In particular the masses of comparable cells are bounded above and below. No assumption on squares much smaller than $\ell_i$ is required.

\item
On one such partition the real quadratic forms satisfy $b_i\mathcal D_{c(i),i}\le\mathcal L_i\le B_i\mathcal D_{c(i),i}$ for fixed $0<b_i\le B_i<\infty$. The initial $J_0,J_{60}$ have fixed bounds. For source constants through order 30 independent of higher orders we also ask for a fixed initial $J_{120}$ bound. Without that extra uniformity this moment follows from the high moment, and the low source constants through order 29 remain independent of higher orders. More generally one may prescribe a finite list of additional fixed integer moments $J_m$, $m\ge60$, among the low data.

\item
After a sufficiently large \textbf{fixed} integer $k$ has been chosen using just the low data, require $J_{2k}(i)\le C_k$ and, on a unit cell partition, for $S=C_i,C_i^*$ and inputs supported on a cell $U$, 
\dsp{A17-17-633}{L3}{\|(1+\rho_{\cdot U})^k Sx\|_{4,c(i)}
                       \le C_k\|x\|_{4/3,c(i)} .}
 Here $\rho_{\cdot U}$ is scaled distance to $U$. These constants may depend on $k$. An estimate at any higher order suffices, using $J_0$ as well for small distances. In particular, \eqref{eq-A17-17-633} implies a global unweighted bound by Schur summation on cells with coefficients $C_k(1+\rho_{UV})^{-k}$ and the counting inclusion $\ell^{4/3}\subset\ell^4$ on cell indices.

\end{enumerate}
\phantomsection\label{flow:continue}\textbf{Continuation theorem.} Fix the low data, a failure power $D_0>0$, any prescribed lower bound on $k$, and a desired final positive empirical error $e_f$. Choose the high order as in \S\ref{sc-A17-6}. For sufficiently small $e_i$ and a sufficiently small fixed $c_{\rm vol}>0$, when $p\le c_{\rm vol}\mf$ and sizes are sufficiently large, the conditional probability given any such starting history is at least $1-V^{-D_0}$ that the branch continues through $T$ with the following estimates at every $s\in[i,T]$.

\begin{itemize}
\item
The gap is fixed, the empirical error in \eqref{eq-A17-17-632} on all currently eligible squares is at most $e_f$, and the two bounds on the form in \eqref{eq-A17-17-631} hold with fixed constants. The analytic, cell mass, form and low $J_0,J_{60}$ constants can be chosen independently of high orders. The same is true of any additional moments included among the low data.

\item
$J_{2k}$ and both orientations of the global $4/3,c\to4,c$ norm are bounded by fixed constants. The weighted bound \eqref{eq-A17-17-633} holds on every current cell with a new fixed constant. The operator and high moment constants may depend on the order and initial high data.

\item
For $t=s-i$, uniformly in $s$, 
\dsp{A17-17-634}{L4}{\max_a\big(|\nu_a(s)|+y_a(s)^{-1}\big)
 \le \exp\left(C(1+\epsilon_i i)+C_{*,D_0}
      \left(\sqrt{(1+t)p/\mf}+(1+t)/\sqrt \mf\right)\right).}
 For any prescribed $\epsilon>0$, the logarithm is at most $\epsilon p$ when $\eta_{\rm in}$ is sufficiently small relative to the starting bound and $\mf$ is large. Likewise it is at most $\epsilon S$ at any prescribed $S\to\infty$ with $i/S$ sufficiently small. The notation $C_*$ allows dependence on all fixed parameters.

\end{itemize}
The empirical tolerance can be chosen after the final operator and high moment constants have been specified. The size and volume restrictions then depend on that tolerance. Choose $\eta_{\rm in}$ small enough for \eqref{eq-A17-17-634} to improve the crude field cap $V$.

\subsubsection{One stopping argument for all intervals}\label{sc-A17-3}
We prove the continuation theorem in a form that also handles the
intervals between returns. On a single interval all ceilings below
can be constant. With returns we allow them to relax from their
incoming values. The form, empirical density and analytic gap will
always be compared with their values at the original entrance.

Use the first contact with the field bound $V$, an analytic bound
$q_{\rm in}<q<1$, the mass bound $K_V\max(1,h_s R^2)$ on
integer-radius balls, and \eqref{eq-B3-3-35} with a small fixed
tolerance on each continuous piece. Take $K_V$ with slack from the
seed and the geometry. For the finite list of low orders $j=0,60$
and any additional integers $j\ge60$ impose
\begin{equation}\label{eq-B19-19-706}
 J_j(s)\le H_j(s)=H_j^\circ+H_j^+e^{-(s-i)/100}.
\end{equation}
Use the notation of \S\ref{sc-A8-1} with $K_J=\sup H_0$,
$K_{60}=\sup H_{60}$. In both orientations impose
\begin{equation}\label{eq-B19-19-708}
 \|S\|_{4/3\to4}\le A(s)^2,\qquad
 d_m(s)^{4m}J_{2m}(s)\le4\quad(m\in\mathcal M),\qquad
 \text{and the local bounds \eqref{eq-A17-17-635}.}
\end{equation}
New rectangles are tested at admission, including ties. Matrix
bounds through such a time use the smaller partition cells of
\S\ref{sc-A9-2}. The tests are measurable by compactness on input
spheres and continuity between the finitely many admissions.
For fixed dimensions the stopped field lies in a compact subset of
the upper half-plane. Any limiting root has invertible Jacobian $I-Q$
and is unique by \S\ref{sc-A3-3}. Thus the branch extends locally
through a putative endpoint.

\paragraph{The comparison from the original entrance.}
For $k\ge600$ the high-order tests will be used only to close
the row and operator bounds. For the spatial equation $J_{60}$
gives $I_{40}$, so the global norm and $J_0$ suffice with the
gap and volume bounds. Equations \eqref{eq-A4-4-91},
\eqref{eq-A4-4-92} and \eqref{eq-A4-4-99} give the six-power row
error $C_* c_a/\sqrt\mf$, both bracket rates $C_*/\mf$ and the smooth
bilinear error coefficient $C_*/\mf$. The scalar coefficients are
those of \eqref{eq-A5-5-119}--\eqref{eq-A5-5-123}. All these
constants may use the full ceilings.

Apply \S\ref{sc-B3-6} once, with zero jumps for the continuation
theorem. In \eqref{eq-B3-3-77} the errors beyond the incoming and
deterministic terms are bounded by
$C_{*,D}\sqrt{p/\mf}+C_{\rho_0}\sum_j\lambda_j$.
Small errors improve the gap and mass bounds, give lower cell
masses and allow any prescribed final empirical tolerance when the
incoming one is sufficiently small. The temporal comparison improves
as well, giving \eqref{eq-A9-9-311} for any fixed $D_1$ by taking
the tolerance small. On intermediate squares of side
$\ell_i\le R\le\ell_s$, comparison from $\ell=R$ gives mass
$O((R/\ell_s)^{3/2})$ for tolerance at most $1/4$ on one leg.

For each integer $n\ge1$ use the prefix ending at $(i+n)\wedge T$. The drift integral and bracket of $\log y$ are bounded by $C_* n/\sqrt\mf$ and $C_* n/\mf$. The exponential maximal inequality at $C_{*,D_0}\sqrt{np/\mf}$ pays all labels and prefixes. Use the resulting deterministic upper bound on $y$ with slack as a further stop for $\nu$. Its drift and martingale displacement bounds are the preceding ones multiplied by that envelope. Taking $n=\lceil s-i\rceil\vee1$ gives \eqref{eq-A17-17-634} and improves the crude cap.

Initially the $L^1(c)\to L^2(c)$ norm of the Markov kernel between
cells $U,U'$ is at most $C(1+\rho_{UU'})^{-60}$ by the incoming
$J_0,J_{60}$. Cell summation and Young's inequality therefore give
the initial compactness estimate at every fixed accuracy. Apply
the spatial comparison of \S\ref{ch-B3} from this same entrance,
with the jump hypotheses there if relevant. It preserves
\eqref{eq-A17-17-631} up to fixed factors and yields
\begin{equation}\label{eq-A17-17-641}
 \langle g,Pg\rangle_c\le\epsilon\|g\|_{L^2(c)}^2+
 C_\epsilon\sum_U\bigg(\int_U |g|\bigg)^2,\qquad
 \|1_{\{\rho\ge R\}}P\|_{2\to2}\le\omega\quad(R\ge R_*(\omega)).
\end{equation}
The restriction is entrywise. The constants use only the basic data
and the prescribed accuracies. The cost of obtaining this finite
list of accuracies may depend on every stop.

\subsubsection{Low moments and the weighted Markov kernel}\label{sc-A17-4}\label{sc-B19-5}
Take the singleton input $e_a$ in \S\ref{sc-A8-6}. With $f=D_{\cdot a}$
one has $u/R=f$, $R=\mf y_a$. The weight $v=\rho_{\cdot a}^{j/2}$
has $(v^4)'=-jv^4$. Thus $F_{j,a}=\int_x\rho_{xa}^{2j} f_x^2$ satisfies
\dsp{A17-17-642}{L7}{\begin{aligned}
 dF_{j,a}&\le\left[-(1+j)F_{j,a}
       +6\langle \rho_{\cdot a}^{2j} f,P f\rangle_c+C_*/\sqrt \mf\right]ds+dN,\\
 d\langle N\rangle/ds&\le C_*/\mf .
 \end{aligned}}
Indeed \eqref{eq-A8-8-276} applies with $\kappa=j$. For the errors
and bracket it suffices to bound $1+v$ by $C_*(1+(\delta_k\rho)^k)$
with distance to $a$, where $\delta_k=d_k$ and $k$ exceeds the low
orders. The proofs of \eqref{eq-A8-8-279} and \eqref{eq-A8-8-289}
with $\alpha=1$ use only the fixed weight and the corresponding
row and operator ceilings. No first hit of a random probe is involved.

At $j=0$ take $\epsilon=1/24$ in \eqref{eq-A17-17-641}.
Since $f$ has mass one, the unnormalized drift is at most
$-3F_{0,a}/4+6C_\epsilon+o(1)$. Choose $H_0^\circ$ to absorb the
last two terms into $H_0^\circ/8$.

For $j\ge60$ and $J_j\le K$ we use, for any prescribed $\eta>0$,
\begin{equation}\label{eq-A17-17-643}
 \|\rho^{j/2}P\|_{2\to2}\le\eta K^{1/4}
 \qquad(K\ge K_*(j,\eta)).
\end{equation}
On $R\le\rho<2R$, $R\ge1$, the unweighted norm is at most
$C\min(1,K^{1/3}R^{-2j/3})$ by \eqref{eq-A16-16-626}.
Summing dyadically above $B K^{1/(2j)}$, between $R_*(\omega)$
and this threshold, and below $R_*(\omega)$, the weighted costs
divided by $K^{1/4}$ are respectively at most
\[
 C_j B^{-j/6},\qquad C_j\omega B^{j/2},\qquad
 C_j R_*(\omega)^{j/2}K^{-1/4}.
\]
Choose $B$, then $\omega$, then $K_*$. In particular, at $j=2m$
and $K=4d_m^{-4m}$ we obtain the second bound of
\eqref{eq-A8-8-255} by making the maximum of $d_m$ small.
This works uniformly down to zero.

For low $j\ge60$ take $K=H_j(s)$. Split one factor $\rho_{xa}^j$
at the intermediate site $y$ by
$(x'+y')^j\le2(x')^j+2(y')^j+C_j(x'y')^{j/2}$.
In the pairing of \eqref{eq-A17-17-642} the two pure terms cost
$2K$ each by contraction and the $J_j$ column bound. The mixed term costs
\begin{equation}\label{eq-A17-17-644}
 C_j\sqrt K\,\|\rho^{j/2}P\|_{2\to2}(H_0(s)K)^{1/4}\le K/12
\end{equation}
whenever $H_0(s)\le H'$ and $K\ge D_j(H')$, by first choosing
$\eta$ for $H',j$. Thus take $H_j^\circ\ge D_j(2H_0^\circ)$.
Until $H_0(s)\le2H_0^\circ$ choose $H_j^+$ large enough that
$H_j(s)\ge D_j(\sup H_0)$. This requires only a bounded time
interval for each fixed incoming excess. Give every incoming row
a factor four margin. Constant ceilings simply use $H_j^+=0$
and include the incoming bounds in $H_j^\circ$.

Since $-H_j'/H_j\le .01$, the normalized rows $X=F_{j,x}/H_j$
in \eqref{eq-A17-17-642} have bracket rate at most $C_*/\mf$ and
\dsp{B19-19-709}{}{\operatorname{drift} X\le
\begin{cases}
-.74 X+1/8 & j=0,\\
-(j+.99)X+25 & j\ge60.
\end{cases}}
With oscillation threshold $1/256$ on each unit interval integration by parts as in \S\ref{sc-A8-7} gives
$\max(1/4,25/60.99)+2(1+(1-e^{-.74})^{-1})/256<1/2$.
This costs at most $C(1+p)V e^{-b_*'\mf}$ for fixed $b_*'>0$.
After a fixed time depending on the incoming excesses we obtain, when $120$ is included,
\dsp{B19-19-712}{EH11}{J_0\le 2H_0^\circ,\quad
                 J_{60}\le 2H_{60}^\circ,\quad
                 J_{120}\le 2H_{120}^\circ .}
 Constants in the stochastic brackets can depend on all provisional parameters. The terminal bounds \eqref{eq-B19-19-712} do not. Only $H_0^\circ+H_0^+$ and $H_{60}^\circ+H_{60}^+$ will enter the lower probe thresholds.

\subsubsection{The high moments and operator bounds}\label{sc-A17-5}\label{sc-B19-10}
Only $K_J,K_{60}$ among the incoming row ceilings enter the choice
of $H$ in \eqref{eq-A9-9-315}. Fix $H$, then $B_0$ and the sampling
constants of \S\ref{ch-A9}. Take $k$ as in \S\ref{sc-A17-3},
larger than every specified low order and large enough for
\eqref{eq-A17-17-649}. At each $m\in\mathcal M$, choose $\eta_m$
by \S\ref{sc-A8-6} and use \eqref{eq-A17-17-643} at $j=2m$ to
bound the maximum permissible weight. With the incoming margins
of \S\ref{sc-A9-2}, the single test of \S\ref{ch-A9} now improves
all of \eqref{eq-B19-19-708} through the first contact. Its failure
bound is for the intersection with the successful spatial comparison.
All martingale estimates use the original stopped integrands.

\subsubsection{Closure on a single interval}\label{sc-A17-6}
Use constant low ceilings and $\mathcal M=\{k\}$. Having chosen $k$
as above and requested the data at this order, decrease $\delta_k$
so that $\delta_k^{4k}J_{2k}(i)\le10^{-12}$. Choose $\epsilon_0$ and
$\lambda_{\rm op}$ by \S\ref{sc-A9-8}, then $D_1$ and finally a constant
$A$ by \S\ref{sc-A9-7}. The initial cell bound
\eqref{eq-A17-17-633}, summed on cells, puts the global bound
strictly inside its ceiling. Each initial rectangle meets boundedly
many cells and $L\Lambda_i(x)\ge\lambda_{\rm op}A^2\|x\|_{4/3,c}$,
so the local bounds start with slack too.

Take $e_f$ as small as needed for the geometry and $e_i\le e_f/2$.
Choose the temporal tolerance for $D_1$ and the spatial estimates.
After increasing the failure powers, take $c_{\rm vol}$ sufficiently
small to meet the finite accuracy requests and pay all polynomial
unions against $e^{-c_*\mf}$. This excludes every first contact,
including a tie at a new admission. On a current cell, the weighted
and unweighted tests imply \eqref{eq-A17-17-633} by bounded cell
mass. This proves the \hyperref[flow:continue]{continuation theorem}.

\subsubsection{Uniform restricted sources}\label{sc-A17-7}
Estimates in this section hold jointly with the \hyperref[flow:continue]{continuation theorem} after changing the fixed failure powers and reducing $c_{\rm vol}$. Fix $m_0\ge32$ before $k$ and take $k>2m_0+200$. Consider at most $V^{A_0}$ prescribed source spaces $\mathcal V\subset\mathbb C^V$, of dimension at most $a_0 \mf$, each measurable at its prescribed restart $s_r\in[i,T]$. We allow auxiliary randomization independent of all subsequent Brownian increments. Choose $a_0>0$ sufficiently small after the other bounds are fixed. Times can be specified in the starting history. We use finitely many Lipschitz coordinates $w_s=\sqrt{h_s}\varphi$ where $\varphi$ is real and 1-Lipschitz in graph distance. In particular the real and imaginary parts of $(L/(2\pi))\exp(2\pi\mathrm i x_j/L)$, $j=1,2$, suffice. Their scaled differences have maximum comparable to $\rho_{xy}$ by the chord estimate on a circle and comparison of the two coordinate distances with graph distance.

Let $\partial A=[[w_s],A]$, and for either $G'$ or its adjoint write 
\dsp{A17-17-650}{}{G'_j=\partial^j G',\quad z_j(\xi)=R_0 G'_j\xi,\quad
 R_s(\xi)=\xi^*\Im(G')\xi,\quad
 B_s(\xi)=R_s(\xi)+\kappa_s\|\xi\|_2^2,\quad
 \kappa_s=e^{C_\kappa(1+s_r)}e^{-(s-s_r)/100}.}
 Here $R_s$ always uses the direct orientation and $G'_j$ in the output can use either. With a fixed choice of $C_\kappa$ we have for all $s_r\le s\le T$ and $\xi,\eta\in\mathcal V$ 
\dsp{A17-17-651}{L8}{\begin{aligned}
 \|z_j(\xi)\|_2+\|z_j(\xi)\|_{4,c}
    &\le C_j\sqrt{B_s(\xi)} &&(0\le j\le m_0),\\
 |\eta^*G'_j\xi|&\le C_j\sqrt{B_s(\eta)B_s(\xi)}
                                               &&(1\le j\le m_0).
 \end{aligned}}
 The constants $C_j$ through order 30 can be fixed using just low data with $J_{120}$ included. More generally through order $m_{\rm low}$ it suffices to include a fixed low $J_m$ for $m\ge60$ and $m>2m_{\rm low}+1$ along with $J_0,J_{60}$. Indeed $I_{2j}$ for those orders follows by Cauchy--Schwarz and summation over dyadic annuli, with cost at radius $R\ge1$ of $C\sqrt{K_m}R^{2j+1-m}$, and $J_{2j}\le J_0+J_m$. Without $J_{120}$ this argument applies through order 29 using $m=60$. For all remaining orders use $J_{2k}$ with constants depending on the high parameters. The regularizer satisfies $\kappa_S\le e^{-S/200}$ whenever $S$ is sufficiently large and $s_r\le\tau S$ for sufficiently small fixed $\tau$ after $C_\kappa$.

Also, simultaneously at all site pairs, for $i\le S\le T$ we have 
\dsp{A17-17-652}{L9}{\max_{x,y}\ \sup_{i\le s\le S}|G'_{xy}(s)|
 \le \exp\!\left[C_{*,D_0}\left(1+i+\log \mf+
                 \sqrt{(1+S-i)p/\mf}+(1+S-i)/\sqrt \mf\right)\right].}
 For every $\epsilon>0$, \eqref{eq-A17-17-652} is at most $e^{\epsilon S}$ and \eqref{eq-A17-17-634} gives $R_S(e_x)=\mf y_x(S)\ge e^{-\epsilon S}$ when $S/\log \mf\to\infty$ with $i/S$ sufficiently small. In hopping units divide the first line of \eqref{eq-A17-17-651} by $\sqrt \mf$ and the second by $\mf$ to get the statements for $[\sqrt{\beta y}]\partial^jG$ and $\partial^jG$ with squared source norm $\xi^*\Im(G)\xi+(\kappa_s/\mf)\|\xi\|^2$.

\subsubsection{Initial and operator estimates}\label{sc-A17-8}
Denote the operator commutators in this proof by $C_l^{\rm op}=\partial^l C$, $l\le m_0$. Both orientations have bounded $2\to2$, $2\to4,c$ and $4/3,c\to4,c$ norms with fixed constants. In fact on a pair of unit cells $U,U'$ the corresponding norms of the block of $C$ are bounded by $C_*(1+\rho_{UU'})^{-k}$ by \eqref{eq-A17-17-635} and Hölder using the cell masses. Subtract a common coordinate value at a site of $U$ on both sides of $C$ and expand the commutator to order $l$. The cost is bounded by $C_l'(1+\rho_{UU'})^l$, so row and column summation on the cell grid gives the assertions by $4/3\le2\le4$. For the drift multiplier $V_1=[v]+B_1$ of \eqref{eq-A8-8-262} the commutators through these orders have norm at most $C_*/\sqrt \mf$ on $\ell^2$. In \eqref{eq-A8-8-264} the insertion of $(w_a-w_b)^l$ simply inserts $\rho_{ab}^{2l}$ in the right hand sum, and summing against $c_a$ costs at most $I_{2l}$. For $[v]$ use \eqref{eq-A8-8-265} at order zero and vanishing at higher orders.

At $s_r$ the same estimates for $C_l^{\rm op}$ and \eqref{eq-A17-17-634} imply 
\dsp{A17-17-653}{}{\|G'_j\|_{2\to2}+\|R_0G'_j\|_{2\to2}+\|R_0G'_j\|_{2\to4,c}
                                      \le e^{C_*(1+s_r)} .}
 Indeed $G'_j=R_0^{-1}C_j^{\rm op}R_0^{-1}$, $\|R_0^{-1}\|\le \mf e^{s_r/2}\max y^{-1/2}$, $\log \mf\le s_r/B$, and $p/\mf$ is bounded. This input requires no range condition on $H_i$. Choose $C_\kappa$ large so that all initial ratios below have at least a factor four margin. Formally use the stopped estimates and the deterministic upper bound of \eqref{eq-A17-17-634} as additional localization. We only estimate failure on histories passing these tests at the prescribed restart. The complementary probability is already covered by \S\ref{sc-A17-3}--\S\ref{sc-A17-6}.

\subsubsection{Differential estimates for one fixed direction}\label{sc-A17-9}
Write $N_j=\|z_j\|_2^2$, $F_j=\|z_j\|_{4,c}^4$ for a fixed $\xi$ in the restart history and omit the argument of $B=B_s(\xi)$ and $R=R_s(\xi)$. Stop provisionally when $N_j>H_j B$ or $F_j>H'_j B^2$ in either orientation, using the first equality with the enlarged bounds. Also impose bounds on both signs of both components of the bilinear ratios in \eqref{eq-A17-17-651}, as specified below. All thresholds will be fixed before using the small error estimates. The Ward identity gives $N_0=R$. By \eqref{eq-A8-8-262},\eqref{eq-A8-8-267} and the provisional $F_0$ bound, 
\dsp{A17-17-654}{}{|\operatorname{drift} R|\le C_* R/\sqrt \mf,\qquad
 d\langle R\rangle/ds\le C_* B^2/\mf .}
 Writing $Z$ as in \eqref{eq-A8-8-262}, $u$ for the field noise in \S\ref{sc-A17-3} and $\Xi=Z-u$, the noise of $R_0\,d(G'_j\xi)$ with frozen left factor is 
\dsp{A17-17-655}{}{L_j=-\sum_{l=0}^j\binom jl C_l^{\rm op}[\Xi]z_{j-l}.}
 The drift is $-jz_j/2$ plus the multinomial sum of $C_l^{\rm op}(\partial^b V_1)z_d$ for $l+b+d=j$, by \eqref{eq-A8-8-262} and $\dot w=-w/2$. The latter sum has second and fourth norms at most $C_*\sqrt{B/\mf}$. For the reverse orientation use $C^*,\overline{\Xi},V_1^*$ in the corresponding formulas. This convention takes the commutator after adjoint, including its sign.

For one bare summand with the binomial coefficient removed, independence gives exactly 
\dsp{A17-17-656}{}{\mathbf E_s |(C_l^{\rm op}[Z]z_d)_x|^2
           = c_x\sum_y |w_x-w_y|^{2l}D_{xy}|z_d(y)|^2 .}
 Its sum over $x$ is $N_j$ when $l=0,d=j$ and is bounded by $I_{2l}N_d$ otherwise. The correction using $[u]$ costs at most $C_*B/\mf$ in expected squared second norm by the $C_l^{\rm op}$ bounds and $\sup_x\mathbf E_s |u_x|^2\le C_*/\mf$. It also costs at most $C_*B/\mf$ in expected squared fourth norm by the same argument using $2\to4,c$.

Now $N_j=h\sum y_x|(G'_j\xi)_x|^2$ gives deterministic contribution $-(1+j)N_j$ from $h,w$. The $y$ drift has size at most $C_* B/\sqrt \mf$ by \S\ref{sc-A17-3}. Its cross variation with the frozen output has the same bound by Cauchy--Schwarz with factors $(\sum |z_j(x)|^2\mathbf E_s |u_x|^2)^{1/2}$ and $(\sum \mathbf E_s |L_j(x)|^2)^{1/2}$. In the bare square retain the coefficient $1+j/2$ on the $l=0$ summand by Young's inequality, absorbing the finite factors on the others into a constant depending on $j$ and the corresponding $I_{2l}$. The correction mixed square is $O_*(B/\sqrt \mf)$. Consequently for $j\ge1$ 
\dsp{A17-17-657}{L10}{\operatorname{drift} N_j
 \le -jN_j/2+C'_j\sum_{d<j}N_d+C_* B/\sqrt \mf .}
 For $F_j=h\sum |(G'_j\xi)_x|^4$ there are no $y$ derivatives and the contribution from $h,w$ is $-(1+2j)F_j$. The quadratic contribution is at most $6\sum_x |z_j(x)|^2 c_x^{-1}\mathbf E_s |L_j(x)|^2$. For a bare summand this last sum without 6 is bounded by $\sqrt{J_{2l}}\sqrt{F_j}N_d$ by Cauchy--Schwarz in $x$ on the column at $y$. For the correction the bound is $C_*\sqrt{F_j}B/\mf$ by the fourth norm estimate. Squaring a finite sum and applying the fourth norm drift bound gives 
\dsp{A17-17-658}{L11}{\operatorname{drift} F_j
 \le -(1+2j)F_j+C''_j\sqrt{F_j}\sum_{d\le j}N_d+C_* B^2/\sqrt \mf .}
 The leading constants in \eqref{eq-A17-17-657},\eqref{eq-A17-17-658} use only the indicated scalar moments and the orders.

For the brackets, the noise $C_l^{\rm op}[\Xi]z_d$ tested against a counting vector $v$ has variance at most 
\dsp{A17-17-659}{}{\frac{(1-q)^{-2}}{\mf}\|(C_l^{\rm op})^*v\|_{4,c}^{\,2}\sqrt{F_d}}
 by the $L^2(c)$ covariance estimate of \eqref{eq-A8-8-262}. For $N_j$ use $v=z_j$ with second norm $\sqrt{N_j}$. For $F_j$ use $v_x=|z_j(x)|^2 z_j(x)/c_x$ with $4/3,c$ norm $F_j^{3/4}$. The additional martingale of $y$ for $N_j$ has variance at most $C_*N_j^2/\mf$ by the triangle inequality in mean square. Thus the bracket rates are at most $C_*B^2/\mf$ and $C_*B^4/\mf$ respectively.

Finally write $A_j=\eta^*G'_j\xi$ and $B_{\eta,\xi}=\sqrt{B_s(\eta)B_s(\xi)}$. Commute \eqref{eq-A8-8-262} on both sides of the increment. The noise is a sum of pairings of $[\Xi]$ between the reverse and direct $z_l(\eta),z_d(\xi)$ with $l+d=j$, up to binomial factors and signs $(-1)^l$. Apply the covariance bound with the fourth norms of these two factors. The drift other than explicit damping pairs $\partial^b V_1$ between analogous vectors for $l+b+d=j$ and uses the second norms. Therefore 
\dsp{A17-17-660}{L12}{|\operatorname{drift} A_j+jA_j/2|\le C_* B_{\eta,\xi}/\sqrt \mf,\qquad
 d\langle A_j,\overline{A_j}\rangle/ds\le C_*B_{\eta,\xi}^2/\mf .}
 These estimates include $j=0$ even without a bound on $A_0/B_{\eta,\xi}$.

\subsubsection{Division and uniformity}\label{sc-A17-10}
Take $N_0/B\le1$ deterministically. For $j>0$ divide \eqref{eq-A17-17-657} by $B$, divide \eqref{eq-A17-17-658} by $B^2$, and divide \eqref{eq-A17-17-660} for $j>0$ by $B_{\eta,\xi}$. Work with either sign of either real component of the last ratio. All divisions are valid on compact intervals since $\kappa_s>0$ for fixed sizes and we use nonzero directions. The explicit regularizer loses at most $1/100,2/100,1/100$ in absolute units in the respective damping coefficients. The drift error is at most $C_*/\sqrt \mf$ from the drift of $R$ and at most $C_*/\mf$ from covariance and second derivatives. These assertions follow from the product rule for $XB^{-a}$, whose mixed term is $-aB^{-a-1}d\langle X,R\rangle$ and whose second derivative term is $a(a+1)XB^{-a-2}d\langle R\rangle/2$, successively on the two denominators for \eqref{eq-A17-17-660}. Every normalized bracket is at most $C_*/\mf$. For signed quantities bound the error terms in absolute value below the two-sided stop. If the damping rate varies with $\kappa_s/B_s$, the exact rate is retained for the signed quantity.

Choose thresholds for $N_j/B$ successively in increasing $j$, then those for $F_j/B^2$ using only $N_d/B$ with $d\le j$ and Young's inequality on the square root in \eqref{eq-A17-17-658}. The signed quantities can use any sufficiently large fixed thresholds. Thus for each normalized variable $X$ with threshold $H$ we have 
\dsp{A17-17-661}{}{dX\le(-a_s X+a_s H/8)\,ds+d\mathfrak m,\qquad a_s\ge1/5}
 for all sufficiently large $\mf$. All leading choices at a given order use only that order and lower orders in \eqref{eq-A17-17-657},\eqref{eq-A17-17-658}. Constants in bracket bounds and the required size of $\mf$ can depend on all the fixed choices. The same low thresholds work irrespective of the later high choices.

At each deterministic reset $r'=s_r+n$ for an integer $n\ge0$ take a fine net of the $B_{r'}$ unit sphere in $\mathcal V$ of size at most $\exp(C\dim_\mathbb C\mathcal V)$. One can choose it measurably by Gram--Schmidt on the projected coordinate list, then applying the positive inverse square root of the form matrix to a fixed Euclidean net in each dimension. A zero-dimensional space needs no tests. Stop the provisional tests at \textbf{full sphere} contact. On this unit interval also stop at $B_s\notin[\tfrac12 B_{r'},2B_{r'}]$ on the full space, taking the first equality. For each net direction $B_{r'}(\xi)=1$, the estimates for $R$ give $|R_s(\xi)-R_{r'}(\xi)|\le1/100$ uniformly up to contact outside conditional probability $2e^{-c_*\mf}$ by the exponential maximal inequality. The quadratic-form net bound gives at most $2/100$ on the full $B_{r'}$ sphere by choosing net radius below $1/4$. The change in the regularizer is at most $B_{r'}/100$. Thus no such metric contact occurs on this event.

For each net direction and each pair of them, stop the normalized martingales on that interval at the same full sphere and matrix stops. Their oscillations from the reset are at most a fixed small $\epsilon H$ outside probability $C_*e^{-c_*\mf}$ per test. For times in the interval, variation of constants and integration by parts bound the stochastic convolution by $2\epsilon H$, since the backward multiplier $\exp(-\int_u^s a_v\,dv)$ is nondecreasing in $u$ and lies in $[0,1]$. The argument is pathwise with the adapted integrating factor and uses no stochastic integral with a future weight. If the variables start below $H/2$ on the full sphere, on the net they stay below $H/2+2\epsilon H$ and by the full unit endpoint lie below $H/2-\frac38(1-e^{-1/5})H+2\epsilon H$.

The extension to the full sphere costs an arbitrarily small fixed fraction of $H$. Indeed normalize a current direction to unit $B_{r'}$ norm, approximate in that metric and normalize both in the current norm. Their distance in the current norm is bounded by four times the net radius by the preceding equivalence, using square roots for both form norms. At a potential full-sphere contact the output norms on all unit directions are bounded by the square or fourth root of the threshold. The triangle inequality and $|a^j-b^j|\le j\max(a,b)^{j-1}|a-b|$ for $a,b\ge0$ and $j=2,4$ give the extension. For pairings use the two differences and the modulus bound $\sqrt2 H$ from the component tests. Choose the radius and $\epsilon$ so that the total error above $H/2$ is less than $\frac{3}{16}(1-e^{-1/5})H$. This excludes every interior or endpoint contact and restores the half bound at the next full reset. The last shorter interval needs only the strict interior improvement.

All this analysis applies conditionally to each reset history with the required incoming bounds. On other histories the corresponding integrands may be set to zero. A union of $C_*(1+p)V^{A_0}$ factors times $\exp(C_*\dim\mathcal V-c_* \mf)$ is affordable by the dimension restriction and the final choice of $c_{\rm vol}$. This proves \eqref{eq-A17-17-651}.

\subsubsection{Site pairs}\label{sc-A17-11}
Include the spans of $e_x,e_y$ for all pairs at $i$. At order zero use \eqref{eq-A17-17-660} without division. On each prefix of integer length $n\ge1$ (truncated at $T$), \eqref{eq-A17-17-634} gives for either vector 
\dsp{A17-17-662}{}{B_s(e_x)\le \mf\max_z y_z(s)+e^{C_\kappa(1+i)}
 \le U_n=\exp\!\left[C_*\left(1+i+\log \mf+\sqrt{np/\mf}+n/\sqrt \mf\right)\right].}
 Use this last deterministic bound as an additional stop. The integrated drift is at most $C_* n U_n/\sqrt \mf$ and the integrated bracket at most $C_* n U_n^2/\mf$. The maximal inequality at $C_{*,D_0} U_n\sqrt{np/\mf}$ pays all pairs and prefixes. The initial norm bound from the start of \S\ref{sc-A17-7} is at most $e^{C_*(1+i)}$. Taking $n=\max(1,\lceil S-i\rceil)$ and increasing the constant in the exponential proves \eqref{eq-A17-17-652}, including times between resets. No decay estimate for the ratio of the order zero pairing was used.

\subsection{Recovery of the higher moments between returns}\label{ch-B19}
\subsubsection{What has to be restarted}\label{sc-B19-3}\label{sc-B19-1}
Consider deterministic times $s_w=T_0<T_1<\cdots<T_J$, starting
after the polynomial comparison, with $J=O(\log\mf)$, $T_J=o(p)$,
$\ell_{T_J}\ll L$ and successive ratios large enough for the estimates
below. Use $i=T_{j-1}$ and $T=T_j$ on a leg. At its start the reference
plus all remaining changes equals the native matrix. Conditional on
the history, the two matrices receive the same fresh increments.
Restore whole successful components at the right endpoint. Assume
separation at least $e^{10T_j}/2$ between distinct candidate supports,
so a cell enlarged by $e^{4T_j}$ meets at most one, and a fixed
multiple of an $e^{10T_j}$ square meets a bounded number. For an
upper bound $r_j$ on the rank of a whole patch assigned to a cell impose
\dsp{B19-19-700}{EH7}{\sum_{j\le J}r_j/\mf\le\delta_{\rm jump}.}
Here $\delta_{\rm jump}$ is sufficiently small for the prescribed
tolerances. When the transfer is estimated by a trace norm, use
the corresponding charge from Section~\ref{startE} instead of the
full rank in this sum.
Use the warm entrance of \S\ref{sc-A17-2} with the prescribed
order $k$, field bound $e^{C(1+i)}$, and polynomial hopping range
and absolute row sums. The initial $J_0,J_{60}$ are uniform in the
choice of high order. Assume the tests of \S\ref{sc-B20-1} at
each accepted return. Given the terminal estimates below,
\eqref{eq-B20-20-749}--\eqref{eq-B20-20-751} supply the new
positive root, order $k$ entrance bounds and jump errors
$\lambda_j\le C_*r_j/\mf$ in \eqref{eq-B3-3-36} and
\eqref{eq-B3-3-76}. The comparison of \S\ref{sc-A17-3} thus runs
from the warm entrance across all reached returns. Its error
$O_*(\sqrt{p/\mf})$ is paid only once.

On each $[i,T]$ restart the row and operator tests with
$\mathcal M=\{k,n\}$, $n=4k$. We claim the continuous conclusions
of \S\ref{sc-A17-2} at order $k$ and, on the terminal part, the
row and cell bounds of order $n$ and the restricted source
bounds through $m_0=k+10$. These assertions hold up to the first
failed update, with arbitrary prescribed failure power in $V$
for sufficiently small $i/T$, $p/\mf$ and total jump budget.
At ordinary returns the source spaces are prescribed at the start
of the leg. Additional spaces in Section~\ref{startE} are chosen
from the history at their own restart as in \S\ref{sc-A17-7}.
The candidate selection and the tests for accepting an update
are treated in Sections~\ref{startD}, \ref{startI} and~\ref{startK}.

\subsubsection{The two weights}\label{sc-B19-4}
Use \eqref{eq-B19-19-706} at $j=0,60,120$ and set
\begin{align}
 d_k(s)&=\delta_k,\qquad
 d_n(s)=\min\{\delta_n,\exp[-C_{\rm init}i+(s-i)/100]\},
 \label{eq-B19-19-704}\\
 A(s)&=A_\circ+A_+e^{-\lambda_A(s-i)},\qquad
 0<\lambda_A D_1\le\log2 .\label{eq-B19-19-707}
\end{align}
The fixed weight supplies the summation over distant cells throughout.
The other starts small enough that every entrance satisfies
\begin{equation}\label{eq-B19-19-705}
 d_m(i)^{4m}J_{2m}(i)\le10^{-12}\quad(m=k,n)
\end{equation}
and the incoming weighted cell bounds of \S\ref{sc-A9-2}. At order
$k$ this uses the choice of $\delta_k$ below. For the higher order
after a return, \eqref{eq-B20-20-752} suffices with $C_{\rm init}\ge2$.

At the warm entrance one may also use the following elementary cutoff.
Minimum absorption is at least $e^{-C(1+i)}$ and $i\gtrsim\log\mf$.
Conjugation by $[e^{\vartheta\operatorname{dist}(x,\cdot)}]$ costs at
most $A_{\rm hop}(e^{\vartheta R_{\rm hop}}-1)$ in norm, where the
two parameters bound absolute hopping sums and range. For
$\vartheta=e^{-C'i}$ with fixed large $C'$ this gives inverse entries
at most $2e^{C(1+i)}e^{-\vartheta\operatorname{dist}(x,y)}$.
Beyond distance $e^{(C'+1)i}$ shell summation absorbs every fixed
power, including the $e^{O(i)}$ norm conversions. Inside that radius
use $J_0$ and the unweighted cell estimate with
$C_{\rm init}>C'+2$, increasing this constant for all legs if needed.

Now \eqref{eq-B19-19-704} has logarithmic derivative at most $.01$
and \eqref{eq-B19-19-707} gives the deterministic part of
\eqref{eq-A9-9-311}. Apply \S\ref{sc-A17-4}--\S\ref{sc-A17-5}
unchanged. The only remaining issue is to choose the terminal
constants independently of the incoming excesses.
\subsubsection{Restricted sources and the independent terminal constants}\label{sc-B19-11}
Fix $\eta_{\rm src}>0$ sufficiently small as specified below, independent of the leg. Restart the restricted sources at $s_r=\eta_{\rm src} T$, using the candidate ranges augmented by single coordinates as in \eqref{eq-B20-20-747}. They are known already at the beginning of the leg. Choose $i/T$ so small, and then $\mf$ so large, that throughout $[s_r,T]$ 
\dsp{B19-19-738}{EH20}{H_m(s)\le2H_m^\circ\ (m=0,60,120),\quad
 A(s)\le2A_\circ,\quad d_n(s)=\delta_n .}
 For example require $s_r\ge(2+100 C_{\rm init})i$ and that $s_r-i$ dominate the finitely many fixed decay times in \eqref{eq-B19-19-707} and \S\ref{sc-B19-5}. These fixed decay times can be large because $A_+$ and $H_m^+$ are allowed to be large. All are independent of $\mf$. The coefficient of $i$ in this comparison is fixed before the upper bound on $p/\mf$.

The terminal part has the estimates 
\dsp{B19-19-739}{EH21}{J_{2n}\le4\delta_n^{-4n},\qquad
 \|(1+\rho_{\cdot I})^n Sx\|_4
 \le C_n(1+\delta_n^{-n})(2A_\circ)^{2+d}\|x\|_{4/3},
 \qquad \operatorname{supp}x\subset I}
by \eqref{eq-B19-19-708} and \eqref{eq-B19-19-738} on unit cells and bounded cell mass.
Apply \eqref{eq-A17-17-651} on this recovered interval with the
four chord coordinates and $m_0=k+10$, since $n>2m_0+200$.
By \S\ref{sc-A17-7}--\S\ref{sc-A17-10}, the leading thresholds
through order $30$ use only \eqref{eq-B19-19-712}. Through $m_0$
they use also $4\delta_n^{-4n}$. Indeed, the second and fourth
moment recursions \eqref{eq-A17-17-657}--\eqref{eq-A17-17-658}
use $I_{2l},J_{2l}$ at orders $l$ up to the tested one, and the
pairing \eqref{eq-A17-17-660} has only damping at leading order.
Thus operator constants enter the errors and the regularizer,
leaving these thresholds independent of $A_\circ,A_+,\delta_k$.

The crude log bound at $s_r$ is $O_*(1+s_r)$ by
\eqref{eq-A17-17-634} with the maximal fixed row ceilings.
After choosing $C_\kappa$ as in \S\ref{sc-A17-8}, take
$(C_\kappa+1)\eta_{\rm src}<1/400$. The terminal regularizer
in hopping units is then
\[
 \mf^{-1}\exp\big(C_\kappa(1+s_r)-(T-s_r)/100\big)\le e^{-T/200}.
\]
This proves \eqref{eq-B20-20-747} with the stated dependencies.
The restart uses incoming spaces of dimension at most $r_j+2$,
and zero integrands on missed starts. The cost per reset is
$\exp(C_*(r_j+2)-c_*\mf)$, affordable for any fixed polynomial
family in $V$ when $r_j/\mf$ and $p/\mf$ are sufficiently small.

For site pairs, start at $i$ and use order zero throughout the leg.
Only $J_0$, the unweighted operator guard, the field and drift
bounds enter that calculation. Thus \eqref{eq-A17-17-634} and
\eqref{eq-A17-17-652} bound the logarithms of the field, its inverse
imaginary part and the maximum entry at $T$ by
\dsp{B19-19-740}{}{C_*(1+i+\log\mf+\sqrt{(1+T-i)p/\mf}+(1+T-i)/\sqrt\mf).}
This is at most $\alpha_{\rm ent}T$ for any fixed
$\alpha_{\rm ent}>0$ when $i/T$ is sufficiently small and
$T\ge\mf^\zeta$.

\subsubsection{Order of choices}\label{sc-B19-12}
The following order separates the two possible circular dependencies.
\begin{enumerate}
\item
Fix the basic warm data, gap and geometry. Choose $H_0^\circ$ and
then $H_{60}^\circ,H_{120}^\circ$ by \S\ref{sc-B19-5}. These determine
the terminal source thresholds through order $30$ by
\S\ref{sc-B19-11}, hence the next $J_0,J_{60}$ by
\eqref{eq-B20-20-751}. Including the warm values fixes
$H_0^+,H_{60}^+$ and thus all the low data for \S\ref{sc-A17-5}.

\item
Choose $H,B_0,\sigma,k$ there, including any prescribed minimum
order. With $n=4k$ fix $\delta_n$ by \eqref{eq-A17-17-643}
and the high drift bound. This fixes the terminal $J_{2n}$ bound
of \eqref{eq-B19-19-739} before we ask for any incoming bound
at order $2k$. The source thresholds through $m_0$ now give the next
$J_{120},J_{2k}$ by \eqref{eq-B20-20-751}. Include their warm bounds
and choose $H_{120}^+$ and $\delta_k$ to meet the low drift,
shell and starting margins. In particular $\delta_n$ was fixed
before $\delta_k$.

\item
Choose $\epsilon_0,\lambda_{\rm op}$, then $D_1,\lambda_A$.
Choose $A_\circ$ large enough for all estimates of
\S\ref{ch-A8}--\S\ref{ch-A9} except those using the incoming cell
bounds. This fixes the terminal cell constant in
\eqref{eq-B19-19-739}, hence the next incoming operator bound by
\eqref{eq-B20-20-751}. Include the warm bound and choose $A_+$
for the initial enclosures and the windows starting at $i$.
This changes the recovery time and the stochastic errors but leaves
the terminal constants unchanged.

\item
Fix the regularizer, inverse and entry tolerances. Choose
$\eta_{\rm src}$ and the upper bound on $i/T$ in
\S\ref{sc-B19-11}, decreasing the latter also for the path and
inverse tests. The incoming field logarithm is $O(1+i)$ by the
warm bound and \eqref{eq-B20-20-749}. Require the final empirical
accuracy now, with the warm error and temporal tolerance sufficiently
small. Finally impose the ratio and source bounds on each leg and
\eqref{eq-B19-19-700} on their sum. In the applications
$e^{10T_J}\ll L$ since $T_J=o(p)$.
\end{enumerate}
Use a common stop up to each attempted return. At a missed start
take zero integrands. The spatial comparisons hold on reached
prefixes, and the strict improvements exclude continuous contacts
there. At an accepted return the deterministic bounds with the same
constants start the next interval. This proves the asserted estimates
uniformly over schedules satisfying these conditions.
\clearpage
\section{Restoring components of the perturbation}\label{sec:jumps}

\subsection{Propagation on paths of linear length}\label{ch-B21}
The estimate on each path is the order zero case of the restricted
source calculation. The initial bound \eqref{eq-B21-21-794} already
holds on the entire Gram unit sphere, so we may omit the regularizer.

\subsubsection{A sufficient initial condition}\label{sc-B21-1}
Use hopping units $\gamma=1/\mf$, $\beta=\mf^{-1}e^{-s}$, $h=\gamma\beta$, and 
\dsp{B21-21-792}{}{G=(H-E-\beta[\nu])^{-1},\quad \nu_x=G_{xx},\quad y=\Im\nu>0,\quad
 R_0=[\sqrt{\beta y}],\quad C=R_0G R_0,\quad c_x=h y_x^2 .}
 Here $[f]$ is the diagonal with entries $f_x$. Use counting matrices and $\|v\|_{q,c}=\|v/\sqrt c\|_{L^q(c)}$. Suppose $H$ is real symmetric with frozen off-diagonal part on the reference leg and independent Brownian increments $\mathrm dH=\sqrt\beta[\mathrm dW]$, conditional on the incoming data. All estimates below are up to the common matrix stop on an adapted continuous positive branch. In particular $\Im G=G^*R_0^2G$ is real symmetric. Fix a starting time $s_*$ and write $t=s-s_*$ for elapsed time in this part.

Let $\iota$ include a prescribed list of $k$ sites and set
$X_t=R_0G\iota$, $Y_t=X_t^*X_t$. Suppose the initial history
specifies a real $k\times m$ matrix $P$, $1\le m\le k$, satisfying
\dsp{B21-21-794}{E1}{P^\top Y_0 P=I_m,\qquad \|P\|^2\le b^{-1},\qquad
 \|X_0P\|_{2\to4,c(0)}\le D}
on real inputs, with $D$ fixed and $b>0$ possibly small.
Equivalently, on the real space $W=\operatorname{ran}P$ one has
$\theta^\top Y_0\theta\ge b\|\theta\|^2$ and
$\|X_0\theta\|_{4,c(0)}^4\le D^4(\theta^\top Y_0\theta)^2$.
For the converse take a real orthonormal basis of $W$ and normalize
it by the positive inverse square root of its Gram matrix.

Use $D_{ab}=|C_{ab}|^2/(\mf c_a c_b)$ and $J=\max(1,\sup_a\sum_b c_b D_{ab}^2)$. Assume throughout the stopped interval
\dsp{B21-21-1678}{R5}{\|(\beta G_{ab}^2)_{ab}\|\le q<1,\qquad
 J\le A^4,\qquad \|C\|_{4/3,c\to4,c}\le A^2,\qquad
 \|\mathcal V\|\le v_*,}
where $A\ge1$ is fixed, $v_*\le C_*\mf^{-1/2}$ and
$\mathcal V=V_1$ is the drift insertion of \eqref{eq-A8-8-262}.

\textbf{Path estimate.} Fix $0<\epsilon<1/40$.
Choose $H$ sufficiently large for the coefficient bounds and
$H\ge 2D^4$. Except with additional conditional probability at most
\dsp{B21-21-796}{E2}{C_\epsilon(1+T)\exp(C_\epsilon m-c_\epsilon\mf),}
the following estimates hold simultaneously for every $\theta\in W$
and every elapsed time $t$ on the reached prefix through absolute time $T$,
\dsp{B21-21-797}{E3}{\theta^\top Y_t\theta\ge
 (1-\eta)^{\lceil t\rceil} b\|\theta\|_2^2
 \ge \tfrac12 b e^{-\epsilon t}\|\theta\|_2^2,}
\dsp{B21-21-798}{E4}{\|X_t\theta\|_{4,c}^4\le H(\theta^\top Y_t\theta)^2.}
Take $\eta=\epsilon/20$, so $-\log(1-\eta)<\epsilon/8$.
The constants in the probability bound may depend on $H,\eta$
and the coefficient bounds and are independent of $b$.
For $t\ge1$ the coefficient $H$ in \eqref{eq-B21-21-798}
can be replaced by $2H/5$. This margin allows the same $H$ to
be used at every subsequent return.

\textbf{Proof.} Apply the calculation of
\S\ref{sc-A17-9}--\S\ref{sc-A17-10} at order zero to the real
sources $\iota\theta$, $\theta\in W$. Set $\kappa_s=0$.
For $\theta\ne0$ the denominator is positive by Ward and
invertibility. In the primed units there,
\[
 B=R=\mf\,\theta^\top Y_t\theta,\qquad
 F_0=\mf^2\|X_t\theta\|_{4,c}^4,\qquad
 U=F_0/R^2 .
\]
Indeed $G'=\mf G$ and the exterior multiplier in those units is
$R_0/\sqrt\mf$. At order zero the two outputs for a real source are
conjugates. The calculation uses only \eqref{eq-B21-21-1678} since
$\|C\|_{2\to4,c}\le A$ by Ward and duality, and the field noise
has variance at most $(1-q)^{-2}J/\mf$ by \eqref{eq-A8-8-262}.
On $U\le H$ the relative drift and bracket rate for $R$ are
$O_*(\mf^{-1/2})$ and $O_H(\mf^{-1})$, respectively. Dividing
\eqref{eq-A17-17-658} gives drift at most
$-U+C\sqrt U+O_H(\mf^{-1/2})$ for $U$. Thus for all sufficiently
large fixed $H$ and then large $\mf$,
\dsp{B21-21-802}{E7}{\operatorname{drift}U\le -U/2+H/32,\qquad
 \frac{\mathrm d\langle U\rangle}{\mathrm dt}\le C_H/\mf .}

Use the unit resets and full sphere stops of \S\ref{sc-A17-10},
starting with $U\le H/2$ by \eqref{eq-B21-21-794}.
Require variation at most $\eta/2$ for $R$ on the reset net
normalized by $R=1$. This gives relative variation at most
$\eta$ on the whole sphere. Multiplication over the intervals
gives \eqref{eq-B21-21-797}. To record the terminal margin,
choose the net mesh and martingale oscillation bound there so
their combined error for $U$ is below $.02H$ per interval.
The deterministic bound after elapsed time $u\le1$ from a reset
at $j$ is $H/16+e^{-u/2}(U_j-H/16)$. Hence the full sphere stays
below $H$ and at a full unit endpoint it lies below
$(1/16+(1/2-1/16)e^{-1/2}+.02)H<.36H$. Subsequent partial
intervals therefore stay below $.38H$. All tolerances are fixed
on the normalized sphere, giving \eqref{eq-B21-21-796} by the same
conditional net count, independently of $b$.

\subsection{Restoring sparse changes in the current measure}\label{ch-B20}
A change of rank $r$ can have large norm, but its scattering matrix is contractive when weighted on both sides by the square root of the compressed imaginary part of the Green function. Under the inverse tests this gives a local square norm bound of order $r/\mf$ on the scaled field correction. The Markov identities turn the terms involving cell means into differences of means, giving the same cost for the energy comparison.

We prove the deterministic transfer and the restart of the path estimates for a growing number of returns, with large fixed lower bounds on successive time ratios and small total charge $\sum_j r_j/\mf$. All estimates are uniform once the fixed parameters below have been chosen. In particular, no condition $p=o(\mf)$ or $r_j=o(\mf)$ is used.

The result is conditional. The stochastic leg must deliver the indicated terminal constants before each jump. The construction of eligible candidates, the probability of their inverse tests, the initial supply of lists, and regeneration of high operator bounds during the next leg are separate inputs. \S\ref{sc-B20-4}--\S\ref{sc-B20-6} specify the thresholds supplied to those arguments. The point of distinguishing the two moment orders is that \textbf{the same} orders suffice at every jump.

\subsubsection{Hypotheses and uniform conclusions}\label{sc-B20-1}
In hopping units at a return time $T$ put 
\dsp{B20-20-741}{}{\begin{gathered}
 \mf=1/\gamma,\quad V=L^2,\quad p=1+\log V\le c_{\rm vol}\mf,\quad
 \beta=\mf^{-1}e^{-T},\quad h=\beta/\mf,\quad \ell=h^{-1/2},\quad
 \rho_{xz}=\operatorname{dist}(x,z)/\ell,\\
 G=(H-E-\beta[\nu])^{-1},\quad \nu_x=G_{xx},\quad
 y=\Im\nu>0,\quad R=[\sqrt{\beta y}],\quad C=R G R,\quad
 a=\sqrt h\,y,\quad c=a^2,\\
 D_{xz}=|C_{xz}|^2/(\mf c_x c_z),\quad P_{xz}=c_zD_{xz},\quad
 Q_{xz}=\beta G_{xz}^2,\quad K_{xz}=\beta|G_{xz}|^2,\quad
 \mathcal L=[c](I-P)=[a](I-K)[a] .
 \end{gathered}}
 The matrix $H$ is real symmetric. Products with diagonal fields use square brackets. Norms of counting vectors are $\|z\|_{v,c}=\|z/a\|_{L^v(c)}$. Let $J_j=\sup_x\sum_z c_z\rho_{xz}^{2j}D_{xz}^2$ with unit weight for $j=0$. On a product grid of cells comparable in both sides to $\ell$, let $\mathcal D_c$ be the sum of within-cell $c$-variances and squared neighboring mean differences, and $\|d\|_{\rm loc}=\sup_I\|1_I d\|_2$. Put 
\dsp{B20-20-742}{}{\|A\|_{[s]}=\sup_{I,J}(1+\operatorname{dist}_{\rm grid}(I,J))^s
                         \|1_I A 1_J\|_{2\to2}.}
 Assume uniform positive lower and upper cell mass bounds. Fix an integer $k\ge120$ large enough for the stochastic estimates. Use 
\dsp{B20-20-743}{}{n=4k,\quad m_0=k+10,\quad b=1/200,\quad
 0<\tau\le\min\{b/200,1/(1000(m_0+5))\},\qquad 0<\alpha\le\tau/100 .}
 Both $\tau,\alpha$ may be reduced, for example to make $\alpha$ smaller than one hundredth of the radiation exponent. Take 
\dsp{B20-20-744}{}{C_{\log}\log(e\mf)\le T\le p/100,\qquad 0<c_{\rm vol}\le1 .}
 Here $C_{\log}$ may be arbitrarily large after all fixed polynomial exponents and tolerances have been chosen. This range allows $T$ up to a small fixed multiple of $\mf$ at $p=c_{\rm vol}\mf$. The upper fraction merely leaves room for the spatial neighborhoods below.

\textbf{Pre-return bounds.} Assume, with constants independent of the level, 
\dsp{B20-20-745}{ER1}{\begin{gathered}
 \|Q\|_{2\to2}\le q<1,\qquad
 \max_x(|\nu_x|+1/y_x)+\max_{x,z}|G_{xz}|\le e^{\alpha T},\\
 J_0+J_{2n}\le H_n,\qquad
 \|(1+\rho_{\cdot I})^n Sx\|_{4,c}\le A_n\|x\|_{4/3,c}
 \quad (S=C,C^*,\ \operatorname{supp}x\subset I) .
 \end{gathered}}
 The last line needs just the indicated grid cells. The unweighted norm and the norm with weight $\rho_{\cdot I}^n$ suffice with a fixed order-dependent conversion. A comparable grid can be used by splitting an input cell into boundedly many pieces.

By the separation assumed in \S\ref{sc-B19-3}, an $e^{4T}$ neighborhood of a cell meets at most one incoming component. Prescribe that entire component if eligible and also allow the zero patch. At the end of the interval choose the component if it passes all tests and zero otherwise. Write $\Delta_{\rm all}$ for the sum actually restored. The range and absolute off-diagonal row sums of $H,\Delta_{\rm all}$ and each patch $\Delta$ are bounded by a fixed power of $\mf$. For each grid cell, a tested patch agrees with the restored sum on every row within $e^{4T}$ of the cell. On its supporting set $S$, 
\dsp{B20-20-746}{}{\Delta=P_S\Delta P_S,\qquad |S|+\|\Delta\|\le \mf^{C_{\rm pol}},\qquad
 \operatorname{rank}\Delta\le r .}
 The full local rank is counted. A patch can have large diameter. The polynomial range refers to the nonzero entries. The patch and the restored sum are real symmetric.

On $\mathcal V_x=\operatorname{ran}_{\mathbb C}\Delta+\mathbb C e_x$ take nondecreasing fixed constants $S_j\ge1$ up to $m_0$ and put $\|\xi\|_{\mathscr B}^2=\xi^*(\Im G)\xi+e^{-bT}\|\xi\|^2$. For each of the four real coordinates $w$, the real and imaginary parts of $(L/(2\pi\ell))\exp(2\pi\mathrm i x_j/L)$, $j=1,2$, write $\partial A=[[w],A]$. For all $\xi,\zeta\in\mathcal V_x$ require 
\dsp{B20-20-747}{ER2}{\begin{aligned}
 \|R\partial^j G\xi\|_2+\|R\partial^j G\xi\|_{4,c}
      &\le S_j\|\xi\|_{\mathscr B} &&(0\le j\le m_0),\\
 |\zeta^*\partial^j G\xi|
      &\le S_j\|\xi\|_{\mathscr B}\|\zeta\|_{\mathscr B}
                                  &&(1\le j\le m_0).
 \end{aligned}}
 Include $G^*$ in the output bound. At every site $x$ require the following bounds on $G^b=(G^{-1}+\Delta)^{-1}$. 
\dsp{B20-20-748}{}{\|P_{S\cup\{x\}}G^bP_{S\cup\{x\}}\|\le e^{5\tau T},\qquad
 y_x^b=\Im G^b_{xx}\ge e^{-2\tau T}.}
 A zero patch needs only the singleton tests, since its inverse tests follow from \eqref{eq-B20-20-745}. The deterministic result admits selection at the terminal time among successful alternatives already tested. The number of untested sums never enters the estimates.

\textbf{Conclusions.} There are constants $C_*<\infty$ and $s_*>0$ depending only on the fixed data such that if $r/\mf\le s_*$ and $\mf$ is sufficiently large, the restored matrix has a unique positive root, denoted by $\#$. At this root the following bounds hold uniformly. 
\dsp{B20-20-749}{ER3}{\begin{aligned}
 &\|\sqrt h(\nu^\#-\nu)\|_{\rm loc}
    +\|Q^\#-Q\|_{[m_0/2]}+\|K^\#-K\|_{[m_0/2]}\le C_* r/\mf,\\
 &\|Q^\#-Q\|_{2\to2}+
     \sup_I\|1_I(a^\#-a)\|_2\le C_*r/\mf,\qquad
   \max_x(|\nu_x^\#|+1/y_x^\#)\le e^{7\tau T},\\
 &\|1_U(\nu^\#-\nu)\|_2\le C_* (r/\mf)R_U
             \quad\text{for every square of side }R_U\ge\rho_0\ell .
 \end{aligned}}
 Here $\rho_0>0$ is fixed. With $F$ the cell extension of the $c^\#$ means of a real field $f$, put $\mathcal T f=F+(a^\#/a)(f-F)$. Then 
\dsp{B20-20-750}{ER4}{\left|f^\top\mathcal L^\# f-
           (\mathcal T f)^\top\mathcal L(\mathcal T f)\right|
 \le C_*(r/\mf)\,\mathcal D_{c^\#}(f).}
 The size of the mass and energy errors, including on paths lifted by $\mathcal T$, is summable if $\sum_j r_j/\mf$ is sufficiently small. The case $r=0$ gives the unchanged root, with zero errors.

For some fixed $D_j=D_j(S_j)$ depending only on the indicated source bound, $j$ and coordinate geometry, and a constant $A'_k$ depending only on grid geometry, $k,A_n,S_{m_0}$, one has 
\dsp{B20-20-751}{ER5}{\begin{aligned}
  J_{2j}^\# &\le 4(D_j+1)^4 &&(0\le j\le k),\\
  \|(1+\rho_{\cdot U})^k S^\# x\|_{4,c^\#}
       &\le A'_k\|x\|_{4/3,c^\#}
        &&(S^\#=C^\#,(C^\#)^*,\ \operatorname{supp}x\subset U).
 \end{aligned}}
 The distance weight allows any nonempty input support set $U$. The smallness required of $r/\mf$ can use all the parameters in \eqref{eq-B20-20-745}--\eqref{eq-B20-20-747}, including $H_n$. This dependence does not enter the displayed row constants.

At the higher order $n$ the initial scale factor $\delta_T=e^{-2T}$ gives 
\dsp{B20-20-752}{ER6}{\begin{aligned}
 \delta_T^{4n} J_{2n}^\# &=o(1),\\
 \|(\delta_T\rho_{\cdot U})^n S^\# x\|_{4,c^\#}
      &\le o(1)\|x\|_{4/3,c^\#},\\
 \|(1+\delta_T\rho_{\cdot U})^n S^\# x\|_{4,c^\#}
      &\le(2A'_k+1)\|x\|_{4/3,c^\#}.
 \end{aligned}}
 The errors are uniform in the indicated times, orders fixed, and do not require $r/\mf\to0$. This is the initial high-order estimate for a new leg. The proof below also permits $\delta_T=e^{-T}$.

\subsubsection{Uniform scattering bounds}\label{sc-B20-2}
In all exponential comparisons one may take a common polynomial $\mf^{C_0}$ large enough to absorb all fixed numerical factors, powers of the local support size, range and norm, and product multiplicities through the prescribed fixed orders. Take $C_{\log}$ so large that $\mf^{C_0}\le e^{\alpha T}$, enlarging $C_0$ for the finitely many products if necessary. This convention never absorbs a power of $V$ into a polynomial. Global volume factors are handled separately by exponential spatial decay.

\textbf{Relative coordinates.} On the range $\mathcal V$ of the patch put 
\dsp{B20-20-753}{}{S_b=\Delta-\Delta G^b\Delta=\Delta(I+G\Delta)^{-1},\qquad
 B^2=P_{\mathcal V}(\Im G)|_{\mathcal V},\qquad
 B_{\rm e}^2=B^2+e^{-bT}I}
 with positive square roots. Then $S_b$ is supported on $\mathcal V$ on both sides and $G^b=G-G S_b G$. Multiplying the resolvent differences gives $\Im S_b=-S_b^*(\Im G) S_b$, so $\|B S_b B\|\le1$ since the squared norm of this operator equals the norm of its imaginary part. Here 
\dsp{B20-20-754}{}{\|S_b\|\le e^{6\tau T},\qquad
 \|B\|^2\le\sum_{z\in S}y_z\le e^{2\alpha T},\qquad
 \|B_{\rm e}-B\|\le e^{-bT/2}.}
 Consequently $\|B_{\rm e}S_bB_{\rm e}\|\le1+3e^{(-b/2+6\tau+\alpha)T}\le2$. Also $\eta_x=(I-S_bG)e_x=e_x-\Delta G^b e_x$ has norm $\le e^{6\tau T}$. Ward at the frozen field gives 
\dsp{B20-20-755}{ER7}{G\eta_x=G^b e_x,\qquad
 y_x^b\le\|\eta_x\|_{\mathscr B}^2
       =y_x^b+e^{-bT}\|\eta_x\|^2
       \le(1+e^{(14\tau-b)T})y_x^b .}
 These estimates require only that $\mathcal V\subset\mathcal V_x$ carry the restriction of the same regularized form. There is no relative bound assumed for the undifferentiated pairing of $G$.

\textbf{Differentiating the patch.} Write $G_j=\partial^j G$. The differentiation rule 
\dsp{B20-20-756}{}{\partial S_b=-S_bG_1 S_b+
       (I-S_bG)(\partial\Delta)(I-G S_b)}
 follows by applying the commutator to $(I+\Delta G)S_b=\Delta$. For $l\ge1$ the binomial expansion gives rank $\le(l+1)r$ for $\partial^l\Delta$, and the entrywise factor $(w_x-w_z)^l$ gives norm $\le e^{-lT/2+\alpha T}$ by the polynomial hopping bound and Schur summation. No bound on the diameter of $S$ is used.

For $j\le m_0$, the maps $R G_j$ and the corresponding adjoint-orientation outputs from a polynomial set of sites have norms to both $2$ and $4,c$ bounded by $e^{2\alpha T}$ using the singleton \eqref{eq-B20-20-747}. At $m_0$ the exact fourth norm formula 
\dsp{B20-20-757}{}{\|R G_{m_0}e_x\|_{4,c}^4=e^{-T}\sum_z |(G_{m_0})_{zx}|^4}
 and \eqref{eq-B20-20-745}--\eqref{eq-B20-20-747} give entries bounded by $e^{T/4+2\alpha T}$. Interpolating the coordinate powers in the entries with \eqref{eq-B20-20-745} yields on $S\cup\{x\}$ a compressed norm bound $e^{jT/(4m_0)+3\alpha T}$ for $G_j$.

In a derivative of $G S_b G$ of order $j$ each product is an alternating string of $G_l$ and $S_b$ or differentiated $\Delta$. It has at most $j+1$ occurrences of $S_b$, at most $j$ differentiated changes and at most $2j+2$ resolvent factors. The sum of derivative orders is $j$. These counts follow by differentiating one factor at a time with the displayed rule. If there is at least one differentiated change, the cost after including the two normalized outside maps, or one outside map and a last unnormalized site column, is bounded by 
\dsp{B20-20-758}{ER8}{\exp\!\left[\left(-\tfrac12+\tfrac14+
          6(m_0+1)\tau+12(m_0+3)\alpha\right)T\right]\le e^{-T/8}.}
 The term $1/4$ pays all powers of the interpolated coordinate differences together. The small terms pay all restricted matrix factors and the fixed multiplicities. This also controls the product of the separate norms in an operator factorization, with the middle product restricted to $S$. The middle product has rank at most $(j+1)r$.

\textbf{Products without a differentiated change.} In $\partial^j(C^b-C)$, $C^b=RG^bR$, these products have an $S_b$ at each end of the middle product and all $G_l$ between consecutive scattering matrices have $l>0$. This follows from retaining only $-S_bG_1S_b$ at each differentiation of a scattering matrix. Use the Hilbert coordinates $B_{\rm e}\xi$ on $\mathcal V$. The outside operators 
\dsp{B20-20-759}{}{R G_l|_{\mathcal V}B_{\rm e}^{-1}}
 and their reverse-orientation versions have norms to $2$ and $4,c$ at most $S_j$. The middle contains only $B_{\rm e} S_b B_{\rm e}$ of norm at most two and $B_{\rm e}^{-1}(P_{\mathcal V}G_l|_{\mathcal V})B_{\rm e}^{-1}$ of norm at most $S_j$ for $l>0$. Thus the product is bounded in terms of $j,S_j$ alone. For \eqref{eq-B20-20-758} use a singular value decomposition of the middle product and absorb the two outside norm bounds into the singular values. This gives the same conclusion for the other terms. In particular every summand of the difference at order $j$ has a factorization $A D B_1^*$ through at most $(j+1)r$ dimensions, with both $A,B_1$ bounded from Euclidean space to $4,c$ and to $2$, and $D$ bounded. There is no rank factor in the smoothing norm.

For the column of $G^b$ itself, the undifferentiated case follows by applying \eqref{eq-B20-20-747} to $\eta_x$. For positive $j$ the products without a differentiated change have the form, up to coefficients, 
\dsp{B20-20-760}{}{(I-GS_b)G_{j_1}S_bG_{j_2}\cdots S_bG_{j_l}(I-S_bG),
 \qquad j_d>0,\quad \sum_d j_d=j .}
 The first identity is obtained at $j=1$ by differentiating $G-GS_bG$. In further derivatives of the left and right parentheses the retained terms are $-(I-GS_b)G_1S_b$ and $-S_bG_1(I-S_bG)$ respectively, proving the form by induction. Start on the right with \eqref{eq-B20-20-755}. The operators $S_bG_{j_d}$ map $\mathcal V_x$ into $\mathcal V$ in the relative norm with bound $2S_j$ by testing the pairing against $\mathcal V$. Expand the left parenthesis and apply the same estimate followed by an output bound from \eqref{eq-B20-20-747}. Terms from \eqref{eq-B20-20-758} cost $o(\sqrt{y_x^b})$ since $y_x^b\ge e^{-2\tau T}$. Combining the four coordinate estimates by the chord comparison gives 
\dsp{B20-20-761}{ER9}{\|(1+\rho_{\cdot x})^j R G^b e_x\|_{4,c}
      \le D_j\sqrt{y_x^b},\qquad 0\le j\le m_0 .}
 The same estimate holds in the second norm and for the adjoint columns. One can take $D_j=C_j(1+S_j)^{2j+6}$ with $C_j$ depending just on the coordinate comparison and the sum of absolute product coefficients through this order. For example each derivative step at order $l$ has at most $4l+3$ positions in the alternating product and at most five terms replacing one factor, so these multiplicities admit a bound by a fixed product depending only on $j$. Include a fixed margin in $C_j$ for the errors \eqref{eq-B20-20-758} and the passage to the whole matrix below. In particular neither $H_n,A_n$ nor a higher source constant enters $D_j$.

\subsubsection{Correcting the field and comparing energies}\label{sc-B20-3}
Put $m=m_0$, $p_{IJ}=(1+\operatorname{dist}_{\rm grid}(I,J))^{-m}$. The difference $E_b=C^b-C$ on cells $I,J$ has the preceding rank factorizations with an extra $p_{IJ}$ multiplying the middle norm. For separated cells choose a coordinate with center difference comparable to grid distance, raise that difference to the $m$-th power and split it as two bounded center-to-site differences and the site-to-site difference. This is a finite sum of the commutators already estimated with bounded exterior multipliers. For close cells use the zeroth order. Thus 
\dsp{B20-20-762}{ER10}{\|1_I C^b1_J\|_{4/3,c\to4,c}
                  \le L_m p_{IJ},\qquad
 L_m=C_{\rm geom,m}(1+A_n+D_m)}
 after enlarging $C_{\rm geom,m}$ and $D_m$ if necessary. The bound uses the dual of the right outside map in the factorization. The reference term follows from \eqref{eq-B20-20-745} since $n\ge m$. Both orientations are included.

For a symmetric matrix $A$ write $Q_A$ and $K_A$ for its entrywise ordinary and absolute squares divided by $\mf a_xa_z$. Then $Q_C=Q$, $K_C=K$. The reference $K$ has bounded $[m]$ norm by Cauchy--Schwarz on shells using $J_{2n}$, giving a Markov row tail at most $C_*(1+R_1)^{1-2n}$ beyond scaled radius $R_1\ge1$, and Schur with weights $a$. The same holds for $Q$. With $\rho_r=r/\mf$ the factorization proves 
\dsp{B20-20-763}{ER11}{\|\sqrt h\,\operatorname{diag}(G^b-G)\|_{\rm loc}
       +\|Q_{C^b}-Q\|_{[m]}+\|K_{C^b}-K\|_{[m]}\le C_*\rho_r .}
 Indeed pair with unit counting fields $f,g$ on the respective cells and write $F_f=[f/a]$. The diagonal pairing uses $\mf^{-1}\operatorname{Tr}F_f E_b$. For the two squares take the difference at $C^b,C$ of $\mf^{-1}\operatorname{Tr}(F_f A F_g A)$ or $\mf^{-1}\operatorname{Tr}(F_f A F_g A^*)$. Use $F_f:4,c\to4/3,c$ of norm at most one, the factored difference on one edge and \eqref{eq-B20-20-762} on the remaining edge. Cycling the trace to the small space costs at most a fixed multiple of $r$. This is the only use of rank in \eqref{eq-B20-20-763}.

Now take $G^b$ for the entire selected sum at field $\nu$. All frozen inverse norms are $\le(\beta\min y)^{-1}\le e^{(1+2\alpha)T}$. Exponential conjugation at rate $\sigma_0=e^{-5T/4}$ with graph distance from a site changes a pencil by at most $\mf^{C_{\rm pol}'}(e^{\sigma_0 \mf^{C_{\rm pol}'}}-1)$ by absolute row and column sums for a sufficiently large fixed $C_{\rm pol}'$. This is less than half the minimum imaginary gap, so the entries are bounded by twice the inverse norm bound times $e^{-\sigma_0\operatorname{dist}}$. Between a patch and the entire sum use the resolvent identity on an anchor cell. One inverse connects to distance $e^{4T}$. The resulting error is at most $\exp(-e^{2T})$, even after any fixed number of powers of $V,e^T$ and the distances and mass transformations in use, since $\sigma_0e^{4T}=e^{11T/4}$ and $p\le \mf$. The restored sum has polynomial operator norm by the row agreement with the patches and their support and norm bounds. Use the patch at one endpoint of each cell pair. This proves \eqref{eq-B20-20-761}--\eqref{eq-B20-20-763} on the entire matrix, allowing the indicated margins. There is no need for a global bound on its rank. For $r\ge1$ the errors in \eqref{eq-B20-20-763} fit $1/\mf\le\rho_r$. In particular 
\dsp{B20-20-764}{}{\tfrac12e^{-2\tau T}\le y_x^b\le|G^b_{xx}|\le2 e^{5\tau T}.}

\textbf{Root correction.} On a small ball of complex fields use 
\dsp{B20-20-765}{}{G(d)=((G^b)^{-1}-\sqrt{\mf\beta}[d])^{-1},\quad
 A(d)=R G(d)R=C^b+C^b F_d A(d),\quad
 \mathcal F(d)=\sqrt h\,(\operatorname{diag}G(d)-\nu).}
 Let $C_p$ be a uniform bound for both Schur sums of $p$ and the convolution constant $p*p\le C_p p$, enlarging it to handle $p^{1/2}$ as well. The bound follows by summability in two dimensions and splitting according to the longer of the two steps. Since the cell multiplier costs $\|d\|_{\rm loc}$, for $C_p L_m\|d\|_{\rm loc}\le1/2$ the inverse exists by a convergent series with mixed cell norm 
\dsp{B20-20-766}{ER12}{\|1_I A(d)1_J\|_{4/3,c\to4,c}\le 2 L_m p_{IJ}.}
 This uses no positivity assumption at a proposed field. The derivative of $\mathcal F$ is $Q_{A(d)}$ by symmetry and $\sqrt h\sqrt{\mf\beta}=\beta$.

For clarity, the uniform nonlinear estimate used in the contraction is 
\dsp{B20-20-767}{ER13}{\|Q_{A(d)}-Q_{C^b}\|_{[m/2]}+\|K_{A(d)}-K_{C^b}\|_{[m/2]}
                   \le C_*\|d\|_{\rm loc}.}
 To see this, split each multiplier in the two trace pairings of \eqref{eq-B20-20-763} into its two absolute square roots and a phase. For fields $f,g$ on two cells the edge $|F_f|^{1/2} C^b |F_g|^{1/2}$ has operator norm at most $L_m p_{IJ}\sqrt{\|f\|_2\|g\|_2}$ by Hölder and \eqref{eq-B20-20-762}. Its squared Hilbert--Schmidt norm equals $\mf |f|^\top K_{C^b}|g|$ and is at most $C_* \mf p_{IJ}\|f\|_2\|g\|_2$ by \eqref{eq-B20-20-763}. The adjoint has identical bounds. In the two series use two Hilbert--Schmidt estimates in the trace and operator norm on every other edge. The two Hilbert--Schmidt norms cancel the single denominator $\mf$. Sum each chain by convolution with decay $p^{1/2}$. Every term in the difference has at least one insertion of $d$ or its conjugate, so decreasing the fixed ball radius gives \eqref{eq-B20-20-767} by geometric summation.

For each cell $I$ let $W_I|_J=(1+\varepsilon\operatorname{dist}_{\rm grid}(I,J))^{-3}$. The norm $\|d\|_\diamond=\sup_I\|W_I d\|_2$ lies between $\|d\|_{\rm loc}$ and $C_\varepsilon\|d\|_{\rm loc}$. Weight ratios differ from one by at most $C\varepsilon(1+\operatorname{dist}_{\rm grid})^3$. Thus $\|W_I Q W_I^{-1}\|\le q+C_*\varepsilon$, uniformly, and by \eqref{eq-B20-20-763}--\eqref{eq-B20-20-767} the change in the conjugated derivative is at most $C_*(\rho_r+\|d\|_{\rm loc})$ by Schur. Fix $\varepsilon$ first so the first error is at most $(1-q)/4$. Fix a ball radius $K_*\rho_r$ in $\|\cdot\|_\diamond$, with $K_*$ larger than $2C_\varepsilon C_*/(1-q)$ using the constant of \eqref{eq-B20-20-763}. Choose $s_*$ small enough for that ball to meet the previous smallness conditions and the second error to be at most $(1-q)/4$. Then $\mathcal F$ maps the ball into itself with contraction constant $(1+q)/2$. Its fixed point $d_*$ is measurable by iteration. The bounds just proved give 
\dsp{B20-20-768}{ER14}{\|d_*\|_{\rm loc}+
   \sup_{0\le t\le1}
   \big(\|Q_{A(t d_*)}-Q\|_{[m/2]}+
        \|K_{A(t d_*)}-K\|_{[m/2]}\big)
          \le C_* \rho_r .}
 In particular each ordinary derivative norm on the segment is at most $(1+q)/2$ upon decreasing $s_*$. The actual estimate for the change of the analytic norm is \textbf{additive} $C_* \rho_r$.

Let $z_x^b=R G^b e_x$, $z_x=R G(d_*)e_x$. Conjugating $C^b F_{d_*}$ by $(1+\rho_{\cdot x})^j$ costs a factor $C_j(1+\operatorname{dist}_{\rm grid}(I,J))^j$ in each block. For all $0\le j\le k$ the remaining decay is summable, so its $4,c\to4,c$ norm is at most $C_*\rho_r$. Apply $z_x=z_x^b+C^b F_{d_*} z_x$ and \eqref{eq-B20-20-761} to obtain 
\dsp{B20-20-769}{ER15}{\|(1+\rho_{\cdot x})^j(z_x-z_x^b)\|_{4,c}
                   \le C_* \rho_r\sqrt{y_x^b} .}
 The diagonal change is $(z_x^b)^\top F_{d_*}z_x$, of modulus at most $C_*\rho_r y_x^b$ by cellwise Hölder and the bounds at $j=2$ summed with decay $(1+\operatorname{dist}_{\rm grid})^{-4}$. Thus $G^\#=G(d_*)$ has a positive root $\nu^\#=\nu+d_*/\sqrt h$ and 
\dsp{B20-20-770}{}{y_x^\#=(1+O_*(\rho_r))y_x^b,\qquad
 \tfrac12 y_x^b\le y_x^\#\le2y_x^b .}
 This and the frozen diagonal estimates imply the crude bound of \eqref{eq-B20-20-749}. For uniqueness, the diagonal map sends the product of upper half-planes into itself. After conjugating this fixed point to the center of a polydisk, a sufficiently high iterate has derivative of maximum norm less than one by the strict spectral radius bound at the point. A second fixed point would saturate Schwarz's inequality in a maximal coordinate on its radial disk, a contradiction. The strict gap also gives local smoothness. The scaling of $A(d_*)$ cancels the old $a$ in the two normalized squares, so $Q_{A(d_*)}=Q^\#$ and $K_{A(d_*)}=K^\#$. Since $a^\#-a=\Im d_*$, \eqref{eq-B20-20-768}, Schur summation and a cover of each eligible square by $O_{\rho_0}((R_U/\ell)^2)$ cells prove \eqref{eq-B20-20-749}.

\textbf{Form.} Set $v=a^\#(f-F)$, so $v_I\perp a^\#_I$ and $a\mathcal T f=a F+v$. The linear map $a^\# f\mapsto a\mathcal T f$ in counting coordinates adds $(a-a^\#)F$ to its input, a perturbation of norm $O_*(\rho_r)$ by \eqref{eq-B20-20-749} and the lower mass bounds. In particular it is invertible with both directional norm bounds $1+C_*\rho_r$. The old means of $\mathcal T f$ differ from $F$ by 
\dsp{B20-20-771}{}{\lambda_I=\langle a_I-a_I^\#,v_I\rangle/\|a_I\|_2^2 .}
 Thus $\|\lambda\|_2+\|\nabla\lambda\|_2\le C_*\rho_r\|v\|_2$ and the variance change has absolute value $\sum_I\|a_I\|_2^2\lambda_I^2$. This gives the relative $1+O_*(\rho_r)$ comparison of the two grid forms at the lifted field.

Expand the energy difference on $a^\# F+v$ and $a F+v$. The remainder pair costs $C_*\rho_r\|v\|^2$. Using $K a=a$ and $K^\# a^\#=a^\#$, the mixed term is twice 
\dsp{B20-20-772}{}{\sum_{I,J} v_I^\top(K^\#_{IJ}a_J^\#-K_{IJ}a_J)(F_I-F_J).}
 By symmetry the pure mean term is precisely 
\dsp{B20-20-773}{}{\frac12\sum_{I,J}
 \left((a_I^\#)^\top K_{IJ}^\# a_J^\#-a_I^\top K_{IJ}a_J\right)
             (F_I-F_J)^2 .}
 In each case the coefficient of the indicated difference or square, before pairing with $v_I$, is at most $C_*\rho_r(1+\operatorname{dist}_{\rm grid}(I,J))^{-m/2}$. At each fixed translated displacement $d$, telescoping gives $\|F_{\cdot+d}-F\|_{\ell^2}\le |d|_1\|\nabla F\|_2$. Sum by Cauchy--Schwarz and $\sum_{d\in\mathbb Z^2}(1+|d|_1)^{2-m/2}<\infty$. This proves \eqref{eq-B20-20-750} with no factor of $T$. In particular \eqref{eq-B20-20-749}--\eqref{eq-B20-20-750} are the jump bounds in \eqref{eq-B3-3-36} of \S\ref{ch-B3}, with $\lambda_j=C_* r_j/\mf$.

\subsubsection{Exactly which constants are needed after a jump}\label{sc-B20-4}
By further reducing $s_*$, ensure the coefficient $C_*\rho_r$ in \eqref{eq-B20-20-769} is $\le1$ simultaneously through order $k$. Then 
\dsp{B20-20-774}{}{\begin{aligned}
 \sum_z c_z^\# (1+\rho_{xz})^{4j}(D_{xz}^\#)^2
 &=\frac{\mf\beta}{(y_x^\#)^2}\sum_z(1+\rho_{xz})^{4j}|G^\#_{zx}|^4\\
 &=\frac{\|(1+\rho_{\cdot x})^j z_x\|_{4,c}^4}{(y_x^\#)^2}
 \le 4(D_j+1)^4 .
 \end{aligned}}
 All measure factors on the output cancel exactly. This proves the first line of \eqref{eq-B20-20-751}, in particular the desired low constants for $J_0,J_{60}$ from $S_0,S_{30}$ alone, and $J_{120}$ from $S_{60}$. The last may be treated as a high constant at the start of the leg. Likewise $J_{2k}$ only needs $S_k$ for its leading bound. The ceilings in \eqref{eq-B20-20-751} can be fixed before choosing a possibly large operator bound $A_n$.

For the mixed $4/3\to4$ norms the exact counting representation is 
\dsp{B20-20-775}{}{[c^\#]^{-1/4} C^\#[c^\#]^{-1/4}
       =[c]^{-1/4} A(d_*)[c]^{-1/4}=e^{-T/2} G^\# .}
 Thus \eqref{eq-B20-20-766} gives the same cell bound in the new measure. For each occupied input cell $J$, the output weight in cell $I$ is at most $C_k(1+\operatorname{dist}_{\rm grid}(I,J))^k$. The resulting scalar kernel is summable since $m-k=10$. Apply Schur on $\ell^4$ of cell norms and $\ell^{4/3}\subset\ell^4$ there. Complex conjugation proves the adjoint estimate as well. One may take $A'_k=C_{\rm geom,k} L_m$. This proves the second line of \eqref{eq-B20-20-751} without feeding any old starting constant into the transfer except through the stated terminal bounds.

For \eqref{eq-B20-20-752}, the restored pencil has imaginary gap at least $e^{-(1+8\tau)T}$ by \eqref{eq-B20-20-749}, after enlarging $C_{\log}$. The previous exponential conjugation at rate $\sigma_0$ yields 
\dsp{B20-20-776}{}{|G^\#_{xz}|\le2 e^{(1+8\tau)T}
                         \exp(-e^{-5T/4}\operatorname{dist}(x,z)).}
 On $\rho_{xz}> e^{9T/10}$ the exponential is at most $\exp(-\mf e^{3T/20})$, since $\ell=\mf e^{T/2}$. This dominates any fixed powers of $V,\mf,e^T$ and $\rho$ uniformly. Thus the contribution to $\delta_T^{4n}J_{2n}^\#$ is negligible there, using the first identity of this section. For the operator restrict to output sites with $\rho_{\cdot U}>e^{9T/10}$. All input-output entries in the last counting representation have the same tail, so even absolute summation with either displayed weight of \eqref{eq-B20-20-752} gives $o(1)$ in mixed norm. On the remaining part $\delta_T\rho$ is at most $e^{-T/10}$ even for the larger choice $\delta_T=e^{-T}$. The unweighted estimates of \eqref{eq-B20-20-751} give the conclusions with $\delta_T=e^{-2T}$ or $e^{-T}$. In particular one may allow the dynamic high-order guard to start exponentially small. Only the $k$-order guard is required to start at a fixed scale.

\subsubsection{Protected lists and a uniform fourth bound on the retained spaces}\label{sc-B20-5}
For the statements on later radiation lists suppose each site still requiring protection is in a polynomial neighborhood of the unreturned supports. Suppose the latter are at distance at least $e^{8T}$ from the returned supports, as happens for whole components separated at $e^{10T}$. Path lengths up to $\mf$ are allowed. Let $D$ be any such list and $\iota$ its coordinate inclusion. Define 
\dsp{B20-20-777}{}{X=R G\iota,\qquad Y=\iota^*(\Im G)\iota=X^*X,\qquad
 R_D(v)=v^\top Y v,\qquad F_D(v)=\|X v\|_{4,c}^4}
 for real coefficients. These estimates concern a fixed source space on that list. They need no simultaneous lower bound on its orthogonal complement.

\textbf{Uniform locality.} Write $\nu_t=\nu+t(\nu^\#-\nu)$, $G_t=G(t d_*)$. The reference and all pencils at $\nu_t$ have minimum gap at least $e^{-5T/4}$ by the two endpoint bounds on $y$ and convexity. Conjugate at rate $\sigma=e^{-3T/2}$, obtaining 
\dsp{B20-20-778}{}{|(G_t)_{xz}|\vee |G_{xz}|\le 2e^{5T/4}e^{-\sigma\operatorname{dist}(x,z)} .}
 For $\bar Q=\int_0^1 Q_{A(t d_*)}\,dt$, \eqref{eq-B20-20-768} gives $\|\bar Q\|\le(1+q)/2$. The exact equation is 
\dsp{B20-20-779}{}{(I-\bar Q)d_*=\sqrt h\,\operatorname{diag}(G^b-G).}
 Conjugate by $W_x(z)=e^{-\mu\operatorname{dist}(x,z)}$, $\mu=e^{-7T}$. Each Schur sum of the conjugation error is at most $C e^{3T/2}\mu\sigma^{-3}=Ce^{-T}$ since the squared entries are multiplied by $\beta$ and the number of sites at distance $l$ is $O(l+1)$. This gives a uniform inverse bound in the weighted counting norm.

Write $D_*=e^{8T}$ and let $U_v$ be the $v D_*$ neighborhood of the unreturned supports. For $x\in U_{1/4}$, sites within $D_*/4$ of $x$ are at least $D_*/2$ from the current changes. There the forcing is bounded by $\exp(O(p+T)-\sigma D_*/2)$ via $G^b-G=-G^b\Delta_{\rm all}G$. Elsewhere $W_x\le e^{-e^T/4}$. As $e^T\gg \mf$ uniformly, the resulting estimate is $\sup_{U_{1/4}}|\nu^\#-\nu|\le e^{-e^T/6}$. Applying 
\dsp{B20-20-780}{}{G^\#-G=G^\#(\beta[\nu^\#-\nu]-\Delta_{\rm all})G}
 to inputs on $U_{1/8}$ and using the exponential tail of $G$ outside $U_{1/4}$ gives $\|(G^\#-G)1_{U_{1/8}}\|_{2\to2}\le e^{-e^T/10}$. Since $[c]^{-1/4}R=[c^\#]^{-1/4}R^\#=e^{-T/4}I$, it follows simultaneously on all eligible lists that 
\dsp{B20-20-781}{ER16}{\|Y^\#-Y\|+
 \|[c^\#]^{-1/4} X^\#-[c]^{-1/4} X\|_{\ell^2\to\ell^4}
                   \le e^{-\delta e^T}}
 with some fixed $\delta>0$. The list inclusions are isometries and ordinary $\ell^4$ is bounded by $\ell^2$. For real input the adjoint columns are conjugates. The same statements for complex inputs follow by conjugation of the input as well. This step has no list entropy cost.

\textbf{No repeated dimension loss.} Fix $0<\epsilon<\tau/100$ and suppose on a retained real space $W_D$ at $T^-$ one has 
\dsp{B20-20-782}{ER17}{R_D(v)\ge e^{-\epsilon T/2}\|v\|^2,\qquad
 F_D(v)\le (2H/5) R_D(v)^2 .}
 For any fixed $H\ge1$, \eqref{eq-B20-20-781} gives at $T^+$ on exactly the same space 
\dsp{B20-20-783}{ER18}{R_D^\#(v)\ge e^{-\epsilon T}\|v\|^2,\qquad
 F_D^\#(v)\le (H/2) R_D^\#(v)^2 .}
 Indeed the relative form error and the norm error divided by $\sqrt{R_D(v)}$ both tend uniformly to zero. The slack here is fixed, independent of how many previous jumps have taken place.

Consider a new leg $[i,T]$, $i$ the preceding jump time, $i/T\le1/B_0$, $B_0\ge10$. Conditional on its incoming history, assume fresh standard Brownian increments and the stopped coefficient conditions \eqref{eq-B21-21-1678} of \hyperref[ch-B21]{the path estimates} with fixed uniform $A$, $v_*\le C/\sqrt \mf$. The constants here may include all transient guards. For a space $W_D$ of dimension $d$ from the starting history satisfying \eqref{eq-B20-20-783} at $i$, \eqref{eq-B20-20-782} holds at $T$ except for additional failure probability, intersected with the success of the other stops, at most 
\dsp{B20-20-784}{ER19}{C(1+T-i)\exp(C_\epsilon d-c_\epsilon \mf).}
 Both bounds hold on the \textbf{original} $W_D$, with a single choice of $H$ for all legs.

Indeed normalize $W_D$ by its incoming Gram matrix as in
\S\ref{sc-B21-1}. By \eqref{eq-B20-20-783} one can take
$b=e^{-\epsilon i}$ and $D^4=H/2$. The proof of
\eqref{eq-B21-21-802} fixes the lower requirement on $H$ from
the uniform coefficients alone, so this choice is admissible.
The interval contains a full unit. Equations
\eqref{eq-B21-21-797}--\eqref{eq-B21-21-798} give the required
fourth coefficient $2H/5$ and
\dsp{B20-20-787}{}{R_T(v)\ge e^{-\epsilon i}(1-\eta)^{1+T-i}\|v\|^2
                         \ge e^{-\epsilon T/2}\|v\|^2}
since $i/T\le1/10$ and $-\log(1-\eta)<\epsilon/8$. The cost
\eqref{eq-B20-20-784} follows from \eqref{eq-B21-21-796}.

\subsubsection{Uniform choice of constants}\label{sc-B20-6}
The transfer supplies precisely the inputs of the induction in
\S\ref{sc-B19-12}. In \S\ref{sc-B20-4} the post-return
$J_0,J_{60}$ use $S_0,S_{30}$, fixed before $k$.
The recovered $\delta_n$ then determines $S_{60},S_k$ and hence
the incoming $J_{120},J_{2k}$ before $\delta_k$.
By the same counting norm identity the returned mixed norm uses the terminal
operator bound \eqref{eq-B19-19-739}, fixed before $A_+$.
The higher starting weight is supplied by \eqref{eq-B20-20-752}.
This closes the induction without any further increase of the orders.

For ordinary returns choose $\tau$ by \S\ref{sc-B20-1},
$\epsilon=\tau/200$ and $\alpha=\alpha_{\rm ent}\le\tau/10^5$.
The exponential margins in \eqref{eq-B20-20-755}--\eqref{eq-B20-20-758}
allow the same $s_*,C_*$ for smaller exponents by increasing
$C_{\log}$ and the size threshold. Require $i/T<\tau/2$ in addition
to the recovery and entry restrictions for these returns. The later
rounds with a varying exponent use the separate entry estimates in
Section~\ref{trn:entries}. Choose $\delta_{\rm jump}$ in
\eqref{eq-B19-19-700} smaller than $s_*$ and the prescribed tolerance
divided by $C_*$. The transfer constants then apply to each successful
selection independently of the number of returns.

\subsection{Estimates across several returns}\label{sec:jointtests}\label{ch-B22}
\subsubsection{Bounds on the open legs}\label{sc-B22-1}
Assume the entrance bounds of \S\ref{sc-B19-3}, in particular the
$O(1+i)$ bound on the logarithm of the field and its reciprocal
imaginary part at each restart, and fresh conditional increments.
On a leg starting at $i$ we need the following version of the entry
estimate at elapsed time $l$, with a failure rate exponential in $\mf$,
\dsp{B22-22-810}{R9}{\log\max(2,\max_x(|\nu_x|+1/y_x),\max_{xz}|G_{xz}|)
 \le C_*(1+i+\log\mf+\sqrt{1+l}+l/\sqrt\mf).}
In the prefix arguments for \eqref{eq-A17-17-634} and
\eqref{eq-A17-17-652} use threshold $C_*\sqrt n$ for the
$\log y$ martingale on the prefix of length $n$ and that threshold
times the deterministic envelope for $y$ for the remaining
martingales. The starting inverse norm is at most
$(\beta_i\min_x y_x(i))^{-1}$. The extra failure probability is
$C_*(1+T)V^2e^{-b_*\mf}$ for some $b_*>0$.
The right side at $T$ is below $\alpha_{\rm ent}T/2$ for small
$i/T$ and $T\ge C_{\log}\log\mf$ with $C_{\log}$ sufficiently
large for this fixed tolerance, uniformly in the level.
The coefficient bound \eqref{eq-B21-21-1678} holds with a fixed
$A$ by the maximal transient bounds and \eqref{eq-A8-8-265}.

\subsubsection{One spatial and empirical event}\label{sc-B22-2}
Use \S\ref{sc-B3-1}--\S\ref{sc-B3-6} once from $s_w$, stopping
before any forbidden return. The fixed lower order $k$ and the maximal
amplitudes in \eqref{eq-B19-19-708} give the required continuous
coefficients. The jumps satisfy \eqref{eq-B3-3-36} and
\eqref{eq-B3-3-76} with $\lambda_j=C_*r_j/\mf$ by
\eqref{eq-B20-20-749}--\eqref{eq-B20-20-750}. The lifted form
uses the current cell masses, so no pointwise comparison of the
two densities is needed. Since each currently eligible square was
eligible at all earlier jumps, the empirical jump error is at most
$C_*\sum_j r_j/\mf$ by the triangle inequality. The same sum bounds
the gap error. The continuous error $O_*(\sqrt{p/\mf})$ is charged
once. The compactness and tail constants at each prescribed accuracy
use only the low warm data and geometry by
\eqref{eq-B3-3-42}--\eqref{eq-B3-3-43}.

\subsubsection{The order of the continuous and transfer guards}\label{sc-B22-3}
Use the order of choices in \S\ref{sc-B19-12} and
\S\ref{sc-B20-6}. At the common stop all
martingale brackets use the provisional constants. Spatial success
is used in the drift comparisons only after estimating the stopped
oscillations. In particular the sampling comparison of
\S\ref{sc-B19-10} charges only the probability of a probe hit
on the spatial event. The probability of a spatial failure is
added separately.

\clearpage
\phantomsection\addcontentsline{toc}{part}{II. The singular free level and local comparisons}
{\small\sffamily\bfseries\color{green}\MakeUppercase{II. The singular free level and local comparisons}\par}

\section{The scale of the Gaussian evolution}\label{intro:sec}

At a deterministic test energy $E$ with $|E|\le4-\kappa/2$, the
height of the free solution fixes the units of both time and space.
The edge margin $\kappa>0$ is fixed throughout. We write $\Lambda=\log M$
and use $u$ for the test energy when $E$ denotes the center of a window.

\subsection{Gaussian evolution and the return to the physical law}

First choose the size of the large periodic square, called the host,
by specifying $P\gg\Lambda$ and setting
\[
 P_*=100\lceil M^{1/5}\rceil,\quad
 L_*=P_*\lceil M^4e^{64P}/P_*\rceil,\quad
 V_*=L_*^2,\quad p=1+\log V_*=128P+O(\Lambda).
\]
The physical potential in \eqref{eq:model} has variance $M^{-1}$.
We expose it by running independent standard real Brownian motions
$B_x$ with total trial variance
$\gamma=\mathfrak m^{-1}=M^{-1}+\eta_f$ and observing the process
when its remaining variance is $\eta_f$. For the reference estimates
take $\eta_f=e^{-128P}$, so $e^{64P}=\eta_f^{-1/2}$.
The local estimates also allow $\eta_f=0$ or any nonnegative
$\eta_f$ smaller than every inverse power of $M$. The distinction
between the two physical choices is made in \eqref{sharp:reserve}.

On the overlapping comparison squares of Section~\ref{as:sec} we
use a common even side and a common free root $m$, determined in
Lemma~\ref{fr:root} and Proposition~\ref{ts:clean} in the respective
energy ranges. Put $Y=\Im m$, $K=\mathfrak m/Y$. Write $[v]$ for the
diagonal matrix of a vector $v$. For elapsed time $s\ge0$ and
translated time $t=s-\log Y$ define
\begin{equation}\label{intro:units}
 \begin{aligned}
  H_s^{\rm nat}&=A+[B((1-e^{-s})/\mathfrak m)],&
 H_t^0&=Y(H_s^{\rm nat}-E\Id),\qquad t=s-\log Y,\\
 \beta&=Y^2e^{-s}/\mathfrak m=K^{-1}e^{-t},&
 \ell^2&=K/\beta,\qquad
 G=(H_t^{\rm ref}-\beta[\nu])^{-1},\quad \nu=\diag G .
 \end{aligned}
\end{equation}
Here $H_t^{\rm ref}$ is the real symmetric matrix under consideration.
The native matrix $H_t^0$ uses the original increments at every site.
A positive solution has $y=\Im\nu>0$ and starts at $m/Y$ on the free
comparison square. A time subscript on $\beta,\ell$ refers to the same
instant in the variable in use. Each fresh scaled diagonal increment
has variance $-\dd\beta=\beta\,\dd s=\beta\,\dd t$. In particular,
the potential at $s=\log(\gamma/\eta_f)$ for $\eta_f>0$ has exactly
the physical law before scaling. The first tests start at $s=0$.
The corresponding $t=-\log Y$ may be positive.

For $R=[\sqrt{\beta y}]$, $C=RGR$, $c_x=\beta y_x^2/K$ one has
$C^*C=\Im C$, $\sum_z|C_{xz}|^2=Kc_x$ and
\[
 Q_{xz}=\beta G_{xz}^2,\qquad
 \mathcal P_{xz}=\frac{|C_{xz}|^2}{Kc_x}=:c_zD_{xz},\qquad
 J_b=\sup_x\sum_z c_z(d(x,z)/\ell)^{2b}D_{xz}^2 .
\]
For $b=0$ the weight is one. The matrix $\mathcal P$ is reversible
with measure $c$. Its analytic counterpart $Q$ controls stability of
the implicit equation. We distinguish the field norm $L^q(c)$ from
the norm $\|u\|_{q,c}=\|u/\sqrt c\|_{L^q(c)}$ on counting vectors.
The mixed norm is $4/3,c\to4,c$. Plain matrix norms are Hilbert
operator norms, $\prec$ and $\preceq$ between self-adjoint matrices
use quadratic form order, and $\lesssim$ suppresses fixed constants.

\paragraph{Energy ranges and parameters.}
The reference estimates use $|E|\le M^{-.003}$ in the central range
and $M^{-.003}\le |E|\le4-\kappa/2$ in the transition range.
The latter includes the fixed regular bulk away from zero.
Together \eqref{fr:exp} and \eqref{ts:root} give
\[
 c_\kappa\le Y\lesssim_\kappa\Lambda,\qquad |m|/Y\lesssim_\kappa1,
 \qquad M/\Lambda\lesssim_\kappa K\lesssim_\kappa M .
\]
Thus the common estimates on polynomial squares and at ordinary
returns must allow bounded heights, including $Y<1$. The split at
$s_1=3\log Y$ in Section~\ref{cl:sec} is used only in the central
range. At the end of the warm evolution, $s_w=60\Lambda$, we have
\[
 t_w=60\Lambda-\log Y,\qquad
 \ell_{s_w}=\mathfrak m M^{30}/Y^{3/2}=O_\kappa(M^{31}).
\]
We use $M^{31}=o(L_{\rm pr})$ on the polynomial comparison squares
of side $L_{\rm pr}$ used through this time.

Proposition~\ref{prop:sharp} specifies the physical volumes.
For these volumes Sections~\ref{sec:regrade} and~\ref{startM}
verify the estimates on replacing the base of the small powers by
$D=M^{10^{-4}}$. The central and transition ranges then overlap,
with respective conditions $|u|\le3D^{-.003}$ and
$D^{-.003}/2\le|u|\le4-\kappa/2$. In the reference calculation for
characteristic lists we use $P=M^{.99}$, hence $p=o(K)$.
We identify below the estimate that needs refinement when $p/K$
is merely a small fixed constant.

\paragraph{The initial obstruction.}
At $E=0$ the free columns run along the two diagonals. Their fourth
moment relative to $K$ initially admits only a logarithmic saving.
The first interval of length $s_0=10^{-10}\Lambda$ uses the original
translation-invariant law. Section~\ref{cl:sec} obtains a power saving
before we change any increments. Sections~\ref{wa:sec} and \ref{co:sec}
then alternate short evolutions and finite-rank decompositions until
$s_w=60\Lambda$. The purpose of the corrections is to make the good
estimates available on a torus with exponentially many sites, while
keeping track of every discrepancy from the native potential.

\paragraph{How many directions are needed?}
A local test at time $T$ involves a discrepancy of rank $r$.
Its possible source vectors cost $\exp(O(Tr))$ in a covering argument.
Near the zero level we can extract a list of order $T M^{.001}$ sites
from a single failure, with only $\exp(O(T\Lambda))$ choices per root.
This gain uses the mixed difference equation along the two
characteristic directions. Fix $\tau>0$ small, $\epsilon=\tau/200$,
and take sufficiently large constants $C_1,R_*$ in the order specified
in Section~\ref{re:sec}. For the reference calculation use
\begin{equation}\label{intro:schedule}
 \begin{gathered}
 T_1=C_1\Lambda,\qquad T_{l+1}=R_*T_l,\qquad
 J=\min\{l:T_l\ge M^{.9895}\},\qquad n_l=\lfloor\epsilon T_l/10\rfloor,\\
 H=\lfloor M^{.001}\rfloor,\qquad h=\lfloor H\Lambda\rfloor,\qquad
 k_l=n_l H,\qquad U_l=M^{-.00025}k_l .
 \end{gathered}
\end{equation}
The letter $H$ without a matrix argument in this schedule counts sites.

In the central range the bound $h^2|E|=o(1)$ permits transport
along a characteristic segment. The transition range uses short
paths and a smaller rank per unit Gaussian displacement. Its last
return occurs at $j\asymp MD^{-.01}$ in \eqref{trn:margins}.
\section{The free singularity and its spatial profile}\label{fr:sec}

In this section and Section~\ref{cl:sec} assume $|E|\le M^{-.003}$.
The free estimates apply to an even comparison torus of side
$M^4\le L\le M^B$ for any fixed $B$, with $\gamma=1/\mathfrak m$.
For $h(p)=2\cos p_1+2\cos p_2$, denote normalized grid average by
$\langle\cdot\rangle_L$. The initial positive solution of the diagonal
equation is spatially constant. We first determine the units it selects.

\begin{lemma}[Free root]\label{fr:root}
There is exactly one solution with $\eta>0$ of
\[
 m=\langle(h-z)^{-1}\rangle_L,\qquad z=E+\gamma m=\alpha+\ii\eta .
\]
For $h_E=\log(16/(|E|+\gamma))$, $w=\gamma h_E/(2\pi)$, uniformly in the window,
\begin{equation}\label{fr:exp}
 m=\frac{\ii}{2\pi}\log\frac{16}{w-\ii E}+o(1),\qquad
 Y=\Im m\sim h_E/(2\pi),\quad |\alpha-E|\le C\gamma,\quad \eta=1/K.
\end{equation}
In particular $2\pi Y(0)=\log M-\log\log M+\log(32\pi)+o(1)$.
\end{lemma}

\begin{proof}
Under the Haar cover $p=(u+v,u-v)$ the dispersion is $4\cos u\cos v$.
Computing the density of this product with $b=|s|/4$ and $g(t)=(1-t^2)^{-1/2}$ gives
\[
 2\pi^2\rho(s)=\int_b^1 g(t)g(b/t)\frac{dt}{t}
       =\log(16/|s|)+O(b^2\log(1/b)).
\]
Indeed $\int_0^1(g(t)-1)\,dt/t=\log 2$. The product of the two remainders
has integral twice its integral over $[\sqrt b,1]$. On that interval
$g(b/t)-1=O(b^2/t^2)$, and differentiation including the lower limit
bounds the derivative of the error by $O(b\log(1/b))$.
Consequently, for $\Im z>0$ approaching zero,
\[
 \int\frac{\rho(s)}{s-z}\,ds
   =\frac{\ii}{2\pi}\log\frac{16}{-\ii z}+O(|z|).
\]
For the logarithm integrate in symmetric pairs on the line, first at
$z=\ii v$, $v>0$, by $s=vt$ and $t\mapsto 1/t$, then by analytic continuation.
The paired tail outside a fixed interval is $O(|z|)$. For the remainder
pair on $|s|\ge 2|z|$ and subtract its value at $\Re z$ on the complement.
The preceding derivative estimate controls the difference there, and the
integral of $(s-z)^{-1}$ over the complement is bounded.

On $|\alpha-E|\le\gamma$, $w/2\le\eta\le2w$ the grid error is
$O(L^{-1}\eta^{-2})=o(1)$ and $\log(16/|z|)=h_E+O(1+\log h_E)$.
Thus the continuous fixed point map for $z$ takes this rectangle into itself.
Existence follows by Brouwer's theorem. Subtraction of two solutions and
$\gamma\langle|h-z|^{-2}\rangle_L=1$ would force equality in Cauchy--Schwarz,
hence proportionality of the two multipliers after complex conjugation.
Two distinct dispersion values already exclude this in the upper half-plane.
Finally $\eta/w=1+O((1+\log h_E)/h_E)$ and $\gamma=o(w)$ allow the
replacement of $-\ii z$ by $w-\ii E$ inside the logarithm.
\end{proof}

\subsection{Spatial comparison at the first time}
Put $F=(A-z)^{-1}$. At $s=0$ the scaled solution has $G=F/Y$,
$y=1$, $\beta=\gamma Y^2$ and $c_x=\gamma^2Y^3$.
Consequently the two translation-invariant kernels are
$P_0(x)=\gamma|F_{0x}|^2$ and $Q_0(x)=\gamma F_{0x}^2$.
Write $a_0=1-\widehat P_0$ on the principal frequency square.
The bound at frequencies between $\eta$ and a small power of $M$ times
$\eta$ will also give smoothing for columns supported on long lists.

\begin{lemma}\label{fr:gap}
For $v_\xi=|\xi|/\eta$ one has
\begin{equation}\label{fr:freq}
 \begin{aligned}
 1-\Re\widehat Q_0(\xi)&\gtrsim1,\qquad 1+\widehat P_0(\xi)\gtrsim 1,\\
 a_0(\xi)&\lesssim v_\xi^2/Y,\qquad
 a_0(\xi)\gtrsim
 \begin{cases}
 Y^{-1}\log(1+v_\xi^2),&v_\xi\le M^{.0001},\\
 1,&v_\xi>M^{.0001}.
 \end{cases}
 \end{aligned}
\end{equation}
The second moment of a shortest lift of $P_0$ is $O(1/(Y\eta^2))$.
\end{lemma}
\begin{proof}
For $f=(h-z)^{-1}$, $f'=f(\cdot+\xi)$, Parseval gives
$a_0=\frac\gamma2\langle|f-f'|^2\rangle_L$.
The other two left sides on the first line of \eqref{fr:freq} are given by
the same formula with $f-\overline{f'}$ and $f+f'$, respectively.
The density weighted by $(\partial_j h)^2$ is bounded, by first integrating
in $p_j$. Thus $\int|\nabla f|^2\lesssim\eta^{-3}$, with the same estimate
on every translated grid by the quadrature error $O(L^{-1}\eta^{-5})$.
Integrate along the shift and apply Cauchy--Schwarz to prove the upper
bound. Take $\xi=2\pi e_j/L$ and use $1-\cos t\gtrsim t^2$ on
$[-\pi,\pi]$ to obtain the second moment.

Take $s=h(p)$ with the sign of $\alpha$ (positive at zero) and
$|\alpha|+\eta\le|s|\le|\alpha|+2\eta$. On the cover choose
$b=\cos v\in[M^{-.0002},1/2]$, $\cos u=s/(4b)=O(M^{-.0028})$.
For each of the four independent sign choices of the sines the measure
is comparable to $ds\,db/b$. The total measure is $\gtrsim\eta Y$.
Both imaginary parts are positive, and $\Im f\gtrsim\eta^{-1}$ on
this shell. This proves the two uniform gaps, including the possible
shift by $(\pi,\pi)$.

Write $(U,V)=((\xi_1+\xi_2)/2,(\xi_1-\xi_2)/2)$. In the difference
$h(p+\xi)-h(p)$ the constant sign coefficient is $s(\cos U\cos V-1)$.
The two terms containing $\sin u$ have squared coefficients summing to
$16\sin^2u\sin^2 U(b^2\cos^2 V+\sin^2v\sin^2 V)$.
Hence at least one choice realizes a difference bounded below in modulus by
$c\max(|s|(1-\cos U\cos V),b|\sin U|)$. The construction can interchange
$U,V$. Rounding $p$ to the nearest grid point costs $O(L^{-1})$ in
$h$ and $O(|\xi|/L)$ in the difference. Each rounding cell has mass
$L^{-2}$, so the lower bounds integrate with the same constants up to a
fixed factor, even for the smallest nonzero frequency.
For $|\xi|\le M^{-3/4}$ use
$|f-f'|\gtrsim\eta^{-1}\min(1,|h(p+\xi)-h(p)|/\eta)$ to get
\[
 a_0(\xi)\gtrsim Y^{-1}\int_{M^{-.0002}}^{1/2}
       \min(1,b^2 v_\xi^2)\frac{db}{b}.
\]
This gives both cases by integrating first on $[1/4,1/2]$ and, for
$v_\xi>4$, from $\max(M^{-.0002},1/v_\xi)$ to $1/2$.
For larger shifts a sine of size at least $c_0 M^{-3/4}$ suffices
throughout the shell. Otherwise $U,V$ are close to multiples of $\pi$
of opposite parity since $c_0$ is small. The constant coefficient
then gives a difference of size at least $\eta$.
\end{proof}

\subsection{Kernel bounds near the two crossing lines}
We need more than the Hilbert norm of the free resolvent for the short
initial evolution. In this subsection write $\mathcal R=(|\alpha|+\eta)/\eta$.
For $x=(x_1,x_2)$ put $j=x_1+x_2$, $n=x_1-x_2$,
$\langle j\rangle=1+|j|_{\rm cyc}$, and
$\rho_u(x)=\eta\langle j(x-u)\rangle\langle n(x-u)\rangle$.
All integral operators below use $\mu=\eta$ times counting measure.
In particular $A_*=\eta F$ in matrix notation has integral kernel $F_{xu}$.
Let $F_0$ have integral kernel $|F_{xu}|^2$.

\begin{lemma}\label{fr:kernel}
At $t=\rho_u(x)$,
\begin{equation}\label{fr:point}
 |F_{xu}|\lesssim
 \begin{cases}
 (1+\log(1/(\mathcal R t)))^2,&\mathcal R t\le1,\\
 (\mathcal R t)^{-1/4},&1/\mathcal R\le t\le\mathcal R,\\
 \mathcal R^{1/2}/t,&t\ge\mathcal R .
 \end{cases}
\end{equation}
Consequently
\begin{equation}\label{fr:mom}
 \int |F_{xu}|^2d\mu(x)=Y,\quad
 \int |F_{xu}|^4d\mu(x)\lesssim_B\frac{Y(1+\log\mathcal R)}{\mathcal R},
 \quad \int |F_{xu}|^6d\mu(x)\lesssim_B Y/\mathcal R .
\end{equation}
In particular $J_0(0)/K\lesssim_B(1+\log\mathcal R)/(\mathcal R Y^2)$.
\end{lemma}
\begin{proof}
On the plane partition $4\cos u\cos v$ smoothly into the central range
$|h|\le 4r$, $r=|\alpha|+\eta$, and dyadic annuli of size $b\ge 2r$
outside $|h|\le 2r$. At each scale (including $b=r$) partition
$|\cos u|$ dyadically at $d$ from one down to $b$, including the
remaining smaller values in the last interval. Then
$|\cos v|\lesssim d'=b/d$. For each $d$ there are boundedly many
rectangles with sides $O(d),O(d')$, on which all fixed derivatives
of the cutoffs and of $f=h/b$ in the rescaled variables $X,Z$ are bounded.
The Jacobian cancels the factor $1/b$. Write $D=\max(d|j|,d'|n|)$.
For the outer annuli integration by parts costs $C_N(1+D)^{-N}$.
The same holds for $b=r$ if $\eta/r\ge 1/4$.

Otherwise the central rectangles have Fourier bound
\begin{equation}\label{fr:chart}
 C_N(1+D)^{-1/2}(1+D/\mathcal R)^{-N}.
\end{equation}
To see this, localize to a small fixed neighborhood of $f=\alpha/r$,
treating the complement by integration by parts. The identity
\[
 f_{XX} f_Z^2-2 f_{XZ}f_X f_Z+ f_{ZZ}f_X^2
   =-16 f(\sin^2u+\sin^2 v)
\]
bounds both the gradient and the absolute curvature from below there.
After interchanging the variables if necessary and subdividing a bounded
number of times, the level is $Z=S(X)$ with $|S''|\gtrsim1$,
$|f_Z|\gtrsim1$ and uniformly bounded derivatives. In $\sigma=Z-S(X)$
write $f-\alpha/r=\sigma b_1(X,\sigma)$, $|b_1|\gtrsim1$.
With frequencies $\xi,\zeta$ the outer phase is $\xi X+\zeta S(X)$ and
the amplitude is
\[
 \int e^{\ii\zeta\sigma}\frac{c(X,\sigma)}
             {\sigma b_1(X,\sigma)-\ii/\mathcal R}\,d\sigma .
\]
It is $O_{m,N}((1+|\zeta|/\mathcal R)^{-N})$ after $m$ derivatives in $X$.
Indeed subtract the fraction with $c,b_1$ frozen at $\sigma=0$ and a
smooth cutoff equal to one near zero. The remainder and its $X$
derivatives are integrable uniformly by the two bounds
$|\sigma|/(|\sigma|+1/\mathcal R)$ and
$\sigma^2/(|\sigma|+1/\mathcal R)^2$. For the frozen term use
$(\sigma b_0-\ii/\mathcal R)^{-1}=\ii\int_0^\infty
e^{-t/\mathcal R-\ii t b_0\sigma}dt$ and change variable to $|b_0|t$.
The cutoff has integrable Fourier transform and the other factors have
bounded $X$ derivatives in this variable. For $|\zeta|\ge\mathcal R$,
$N\ge1$ integrations by parts in the original amplitude cost
$O_{m,N}(\mathcal R^N|\zeta|^{-N})$. If $|\zeta|\gtrsim D$ the
second derivative test gives \eqref{fr:chart}. Otherwise the first
derivative is bounded below by $cD$ and repeated integration by parts applies.

Put $D_b=(b\langle j\rangle\langle n\rangle)^{1/2}$, initially with
ordinary integer distances. The two arguments of
$\max(d\langle j\rangle,d'\langle n\rangle)$ vary in opposite geometric
progressions and the maximum is at least $D_b$. Its dyadic ranges
contain boundedly many terms. Thus the sum for $D_b\le1$ costs
$O(1+\log(1/D_b))$, and for $D_b>1$ the bound at $D_b$ suffices.
Summing in $b$ with $D_r^2=\mathcal R t$ gives \eqref{fr:point}.
For the last range use $D_r^{-1/2}(D_r/\mathcal R)^{-3/2}$.
Shifting the physical contours by signed imaginary increments $c\eta$
also bounds the plane coefficient by $2\eta^{-1}e^{-c\eta|x-u|_1}$.
Thus periodic images outside a centered physical representative are
negligible, and cyclic reduction of $j,n$ only increases the bound.
Each shell $t\asymp t_0$ has $\mu$-mass $O_B(Yt_0)$ by dyadic counting
in the two coordinates, whose map has multiplicity at most two.
Summing gives \eqref{fr:mom}, with the first equality by the imaginary
part of the resolvent identity. At time zero $c_x=Y\eta^2$ and
$J_0(0)/K=Y^{-3}\int|F_{xu}|^4d\mu(x)$.
\end{proof}

\subsection{Uniform bounds for translated columns}
We now treat $|E|/\eta\le\Lambda^2$. The long thin rectangles in
\eqref{fr:point} prevent an estimate by a radial kernel at one scale.
For simultaneous estimates on translated columns use $p_u(x)=p(\rho_u(x))$ with
\begin{equation}\label{fr:profile}
 p(t)=
 \begin{cases}
 t^{-1/32},&t\le1,\\
 \max(t^{-1},\min((\mathcal R t)^{-1/4},\mathcal R^{1/2}/t)),&t>1 .
 \end{cases}
\end{equation}
This dominates $|F_{xu}|$ up to a constant and
$\min(t^{-1/32},t^{-1})\le p(t)\le t^{-b}$ for $1/32\le b\le1/2$.

\begin{lemma}\label{fr:conv}
With $a_*=1/100$, $\Omega_u=\{\rho_u\le Y^{a_*}\}$ and integral
operator composition in $\mu$, one has
\begin{equation}\label{fr:squared}
\begin{aligned}
 \|p_u\|_2^2+\|p_u\|_4^4&\lesssim_B Y,\qquad
 \mu(\Omega_u)\lesssim_B Y^{1+a_*},\\
 F_0 p_u^2&\lesssim 1+p_u^2,\\
 \|F_0^2(u,\cdot)\|_2+\|F_0 p_u^2\|_2+\|F_0^2p_u^2\|_2
 &\lesssim_B\sqrt Y,\qquad
 \|F_0^2\ind_{\Omega_u}\|_2\lesssim_B Y^{1/2+a_*}.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For the pointwise bound majorize both factors by the powers with
exponent $-17/32$ in $\rho$. In either coordinate
$\sum_k\langle k\rangle^{-b}\langle k-j\rangle^{-b}
\lesssim\langle j\rangle^{1-2b}$ for $1/2<b<1$, by splitting at
distance $\langle j\rangle/3$ from the two centers and summing the tail
dyadically. The product with the measure gives $O(\rho^{-1/16})$.

For the other bounds dominate each squared kernel on the product of
cycles by a sum of uniform probability densities on centered rectangles
of radii $2^i,2^j$, where $0\le i,j\le\lceil\log_2 L\rceil$.
The multiplicity of the original map costs at most two per convolution.
With $b_0=\log_2(1/\eta)$ and $b_1=b_0+\log_2\mathcal R$, coefficients
\[
 C\sum_{b=b_0,b_1}2^{-|i+j-b|/2}
\]
suffice, since $tp(t)^2$ is $t^{15/16}$ below one and bounded above
by $t^{-1}+\min((t/\mathcal R)^{1/2},\mathcal R/t)$ above it.
Summing gives the first bound for $p_u$ and the fourth moment follows
from $tp(t)^4\le\min(t^{7/8},t^{-1})$. The indicator has coefficients
$C2^{i+j-b_0}\ind_{\{i+j\le b_0+a_*\log_2Y+C\}}$.

The convolution of two or three rectangle densities is bounded by
a constant times the density at coordinatewise maxima $I,J$ with
a fixed enlargement. This follows by bounding the height separately
in each coordinate. For $s=I+J-b_0$, summing one squared-kernel
coefficient over $i\le I,j\le J$ costs at most
$C(1+s_+)2^{-(-s)_+/2}$, by grouping according to
$(I-i)+(J-j)$. The corresponding bound for an indicator is
$CY^{a_*}(1+s_+)$. Every required convolution has at least two squared
kernels. Its coefficient is therefore bounded by
$CY^{a'}(1+s_+)^3 2^{-(-s)_+}$, with $a'=a_*$ for the indicator and
zero otherwise. After normalization in $L^2$, inner products of the
rectangle densities are at most
$C2^{-(|I-I'|+|J-J'|)/2}$ by intersection. The Gram matrix has
bounded norm. Thus the squared $L^2$ norm is at most
\[
 C Y^{2a'}\sum_{I,J}2^{-s}(1+s_+)^6 2^{-2(-s)_+}\lesssim_B Y^{1+2a'} .
\]
\end{proof}

\begin{lemma}[Real diagonal displacements]\label{fr:real}
For $A_h=(A_*^{-1}+[h])^{-1}$ with real $\|h\|_{2,\mu}\le R_0$
one has, uniformly in the centers,
\begin{equation}\label{fr:pert}
 \|A_h\|_{4/3\to4}+\|p_x A_h p_u\|_{2\to2}
 +\|A_h p_u\|_{2\to4}+\|\rho_u^{1/16} A_h p_u\|_{2\to4}
 \le C_{R_0}.
\end{equation}
The free operators also satisfy
\begin{equation}\label{fr:map}
 \begin{aligned}
 \|A_*\|_{8/7\to8}+\|A_*\|_{4/3\to8}+\|A_*\|_{2\to8}
 +\|A_*\|_{2\to4}+\|F_0\|_{2\to4}&\lesssim 1,\\
 \sup_{0\le b\le1/16}\|\rho_u^b A_* p_u\|_{2\to4}&\lesssim 1 .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
On a single cycle the kernel
$\langle j\rangle^b\langle j-k\rangle^{-a}\langle k\rangle^{-d}$
maps counting $\ell^p$ to $\ell^q$ uniformly if
\[
 1<p\le q<\infty,\quad 0<a<1,\quad 1+1/q-1/p=a-b+d,\quad
 -1/q<b\le d<1-1/p .
\]
Between dyadic annuli of input radius $S$ and output radius $R$,
H\"older gives $(S/R)^{1-1/p-d}$ for $S\ll R$ and
$(R/S)^{b+1/q}$ for $R\ll S$. At comparable radii use Young's inequality
if $b<d$. At $b=d$ split the unweighted convolution at radius $r$.
The two contributions are bounded by
$Cr^{1-a}\mathcal M f$ and $Cr^{-1/q}\|f\|_p$, with $\mathcal M$
the centered maximal average. Optimization gives
$C(\mathcal M f)^{p/q}\|f\|_p^{1-p/q}$. The cyclic maximal bound
follows by selecting disjoint intervals and tripling them for weak
type $(1,1)$, then integrating the estimate for
$f\ind_{\{|f|>t/2\}}$ at level $t/2$. Summation over annulus differences
uses $\ell^p\subset\ell^q$.

Tensorization by Minkowski and the relation on the powers cancel
all factors of $\eta$ in $L^p(\mu)\to L^q(\mu)$.
Use respectively $a=1/2,1/4,3/8$ on $F$ for the free maps
$4/3\to4,8/7\to8,4/3\to8$, and $a=3/4$ on $F_0$ for $2\to4$.
The Hilbert input bounds follow from $A_*A_*^*=\Im A_*$ and symmetry.
For the last line of \eqref{fr:map} take $a=1/2,d=1/4+b$.
For the double weight use $p_x\le\rho_x^{-1/4}$ and factor the kernel
majorant with exponent $1/2$ through two of exponent $3/4$ on the full
product of cycles. The convolution lower bound follows by summing on
the shorter arc in each variable. Apply the preceding inequality with
$p=q=2$, $b=0,d=1/4$ to the right factor and its transpose at the
other center to the left factor.

Since $\Im A_h^{-1}=-\Id$, $\|A_h\|_{2\to2}\le1$. Split $h=h_1+h_2$
at a large height $J$, so $\|h_1\|_\infty\le J$ and
$\|h_2\|_{4/3}^{4/3}\le R_0^2 J^{-2/3}$. Then
$\|A_*[h_2]\|_{8\to8}\le1/2$. The identity
$A_h=A_*-A_*[h_1]A_h-A_*[h_2]A_h$ gives $2\to8$, then $2\to4$
by interpolation and $4/3\to2$ by symmetry. With $4/3$ input the same
argument gives $4/3\to8$, hence $4/3\to4$. Thus
$(\Id+A_*[h])^{-1}=\Id-A_h[h]$ is bounded on $L^4$.
Compose with $A_*p_u$ for the single weight. For the double weight use
$p_x A_h p_u=p_x A_*p_u-p_x A_*[h] A_h p_u$ and duality.

For the last term in \eqref{fr:pert} group pairs of annuli about $u$
by the sum $k$ of their indices, with projections $P_k$.
The one-dimensional block bound with $a=1/2$ gives
\[
 \|P_j A_* P_k\|_{4/3\to4}\lesssim (1+|j-k|)2^{-|j-k|/4}.
\]
Indeed fix both differences first, sum disjoint block pairs using
$\ell^{4/3}\subset\ell^4$, and then sum over differences with sum $j-k$.
There are at most $R_0^2/\varepsilon^2$ indices where
$\|P_k h\|_2>\varepsilon$. Starting at $l(0)=0$, take increments one
except within distance $m_0$ of these indices, where they are zero.
The weight $W_*=\eta^{1/16}2^{l(k)/16}$ on $P_k$ is comparable to
$\rho_u^{1/16}$ with constants independent of $M$. Its ratio between
blocks is at most $2^{|j-k|/16}$ and equals one when $k$ is exceptional
and $|j-k|\le m_0$. The block bound and H\"older therefore give
\[
 \|(W_*A_*W_*^{-1}-A_*)[h]\|_{4\to4}
      \lesssim\varepsilon+R_0\,2^{-m_0/8}.
\]
Choose $\varepsilon$ small and then $m_0$ large in terms of the unweighted
inverse bound. Neumann inversion applied to $W_* A_* p_u$ proves the claim.
\end{proof}

\section{Evolution from the free matrix}\label{cl:sec}

We prove the estimates needed at the first change of the potential.
The short time interval on which the free fourth moment is still visible
requires a separate argument. We work throughout on an even torus of
side $L$ with $\ell_{s_w}\ll L\le M^{C_L}$ for a fixed $C_L$.
All probability estimates in this section are for the original Gaussian
evolution at a deterministic energy. We say that an estimate holds with
high probability if its failure probability is at most $M^{-D_*}$ for
any prescribed fixed $D_*$ and all sufficiently large $M$. The notation
$\lesssim_*$ allows dependence on $C_L,D_*$. The constants in the
limiting bounds for the spatial form and the smoothing operators will
be independent of these two parameters.

\subsection{Statement and local equations}

Use \eqref{intro:units} with $H_t^{\rm ref}=H_t^0$ on the
comparison torus, and put
\[
 c_s^\circ=\ell_s^{-2},\qquad \Gamma=[c],\qquad
 \mathcal L=\Gamma(I-\mathcal P),\qquad
 \mathcal P^\natural=\Gamma^{1/2}\mathcal P\Gamma^{-1/2}
       =\beta |G|^{\circ2},\qquad
 \mathcal Q=\Gamma^{-1/2}Q\Gamma^{1/2}.
\]
The superscript $\circ j$ denotes an entrywise power.
Thus $|\mathcal Q|=\mathcal P$ entrywise, and $\mathcal P$ is
self-adjoint and Markov in $L^2(c)$. Let $\Pi_0$ be the counting
orthogonal projection off constants. All spatial inverses are taken
on its range and extended by zero on constants. Put
\begin{equation}\label{cl:reference}
 U_s=\mathcal L_0^{-1}+(c_0^\circ)^{-1}(e^s-1)\Pi_0,\qquad
 \overline{\mathcal L}_s=U_s^{-1},\qquad
 \overline Q_s=e^{-s}Q_0(I-(1-e^{-s})Q_0)^{-1}.
\end{equation}
We use the abbreviations $J=J_0$, $\epsilon=J/K$ and
$s_1=3\log Y$. Here $J_0$ denotes order zero, at the current time.

For independent standard Brownian differentials in elapsed time write
$Z_x=\dd W_x/\sqrt{Kc_x}$, $\dd\nu_x/y_x=u_x+v_x\dd s$
with $u_x$ the noise differential. Let $\E_s$ contract two such
differentials per unit time. With $S=(I-Q)^{-1}$ and
$\mathcal S=(I-\mathcal Q)^{-1}$ we have
\begin{equation}\label{cl:coeff}
\begin{aligned}
 R\,\dd G\,R&=-C[\xi]C+C\mathcal V C\,\dd s,
 & \xi&=Z-u=\mathcal S Z,\\
 \mathcal V&=[v]+B_1,
 & B_1&=\E_s\big([\xi]C[\xi]-[Z]C[Z]\big),\\
 u&=-\mathcal Q\mathcal S Z,\qquad v=\mathcal S g,
 & g_x&=(CB_1C)_{xx}/(Kc_x).
\end{aligned}
\end{equation}
These are the frozen exterior factors of \eqref{eq-A4-4-70} with parameter
$K$. Indeed the scaled innovation has variance $\beta\,\dd s$, and the
pure real noise square between the two inverses cancels the explicit
diagonal derivative $[\nu/y]$ since $C_{xx}/(Kc_x)=\nu_x/y_x$.
The diagonal equations then give the two applications of $\mathcal S$.
The time shift $t=s-\log Y$ leaves these differentials unchanged.

\begin{proposition}\label{cl:out}
Write $d_0=10^{-10}$, so that $s_0=d_0\Lambda$.
With high probability the positive solution continues to $s_0$.
Uniformly up to this time it satisfies
\begin{equation}\label{cl:comparison}
\begin{aligned}
 &\|\nu_s-m/Y\|_\infty+\|Q_s-\overline Q_s\|
       \lesssim_* Y^{-.15},\qquad \|S_s\|\lesssim 1,\\
 &(1-\Delta)\overline{\mathcal L}_s\preceq\mathcal L_s
       \preceq(1+\Delta)\overline{\mathcal L}_s,
       \qquad \Delta=O_*(Y^{-.15}).
\end{aligned}
\end{equation}
For $b=\sqrt\epsilon+\|\mathcal V\|+\|v\|_\infty$ and a sufficiently
large fixed $B_*$ the following bounds hold.
\begin{equation}\label{cl:envelope}
\begin{aligned}
 \epsilon(s)&\le
 \begin{cases}
 C e^{-s}/Y^2 & (0\le s\le s_1),\\
 b_+(s):=B_*/K+4Y^{-4}e^{-(s-s_1)/4} & (s_1\le s\le s_0),
 \end{cases}\\
 b(s)&\lesssim_*
 \begin{cases}
 Y^{-1/2}(1+\log Y)^6 e^{-.02s} &(0\le s\le s_1),\\
 \Lambda\sqrt{b_+(s)} &(s_1\le s\le s_0).
 \end{cases}
\end{aligned}
\end{equation}
Consequently $\int_0^{s_0} b^j\,\dd s\lesssim_*
Y^{-j/2}(1+\log Y)^{6j}$ for $j=1,2$, and
$\int_{s_1}^{s_0}b\,\dd s\lesssim_*Y^{-1}$.

For $s_0/2\le s\le s_0$ there is a self-adjoint decomposition on
$L^2(c_s)$ with $\mathcal T_s$ entrywise nonnegative such that
\begin{equation}\label{cl:smooth}
 \mathcal P_s=\mathcal T_s+\mathcal E_s,\qquad
 \|\mathcal T_s\|_{2\to\infty}\lesssim 1,\qquad
 \|\mathcal E_s\|_{2\to2}+\|Q_s\|\le M^{-d_0/4000}.
\end{equation}
At $s_0$ put $C_\omega=(C^{-1}-\ii(\omega-1)I)^{-1}$,
$N_\omega=\Im C_\omega$ and $p_{\omega,x}=(N_\omega)_{xx}/(Kc_x)$.
Simultaneously for $\omega\ge1$,
\begin{equation}\label{cl:passive}
 p_{\omega,x}\lesssim1,\qquad
 \|N_\omega\|_{\mix}\lesssim\sqrt{K/\omega},\qquad
 (|C|^{1.02})_{xx}\lesssim Kc_x .
\end{equation}
Here $|C|=(C^*C)^{1/2}$ in the last estimate.
\end{proposition}

We give the proof in steps. Stopping always means stopping all
integrands at the first contact, with the state frozen thereafter.
We may impose additional adapted stops in each stochastic estimate.
The implicit function theorem applies as long as $y$ stays positive
and $I-Q$ invertible. More explicitly, on the provisional bounds
below the scaled absorption has a positive lower bound at fixed $M$,
and $S$ is bounded. The finite-dimensional coefficients are then
bounded on each finite time interval. A limit at any finite exit
time exists by the stochastic equations and local continuation holds
at that limit if the bounds have slack.

\subsection{Comparison up to two integral bounds}

Suppose $s\le C_T\Lambda$ and stop also when either bound
\begin{equation}\label{cl:integrals}
 \int_0^s(\sqrt\epsilon+\|v\|_\infty)\,\dd r\le d_M=o(1),
 \qquad
 \int_0^s b_2\,\dd r\le b_M=o(1/\Lambda),\qquad
 b_2=\epsilon^{2/3}+\epsilon
\end{equation}
is met. The tolerances are deterministic. We claim that
\eqref{cl:comparison} holds on this prefix with both errors replaced
by $O_*(d_M+\sqrt{(b_M+M^{-1/3})\Lambda})$.
Provisionally require $1/2\le y\le2$, $\|Q-\overline Q\|\le c_1$
and $U_s/2\preceq\mathcal L^{-1}\preceq2U_s$.
By the free analytic gap of Section~\ref{fr:sec},
$\|\overline Q_s\|\lesssim e^{-s}$ and
$\|(I-\overline Q_s)^{-1}\|\lesssim1$, as follows by taking Fourier
multipliers in \eqref{cl:reference}. Choose $c_1\le1/4$ small enough
to have $\|S\|\lesssim1$.

We first record two deterministic consequences of $J$.
In the counting vector convention for the mixed norms,
\begin{equation}\label{cl:mixed}
 A_4=\|C\|_{2\to4,c},\qquad
 A_4^4\le2K\epsilon^{1/3},\qquad
 \|C\|_{\mix}\lesssim\sqrt K\,\epsilon^{1/6}.
\end{equation}
For a maximizing unit vector $x$ set $f=|Cx|^2/c$. Then
$\int f\,\dd c\le1$, $\int f^2\,\dd c=A_4^4$ and on
$B=\{f\ge A_4^4/2\}$ the latter integral retains at least half its
value, with $c(B)\le2/A_4^4$. For a nonnegative unit $L^2(c)$ field
$g$ supported there, Ward gives
\[
 \int gf\,\dd c\le\|[\sqrt g]C\|^2
 \le\|[\sqrt g]\Im C[\sqrt g]\|_{\HS}
 \le (K\langle g,\mathcal P g\rangle_c)^{1/2}.
\]
The restricted transition norm is at most $\sqrt{Jc(B)}$ by its
Hilbert--Schmidt norm. Maximizing in $g$ gives the first bound.
For the second, write $H_0=K\epsilon^{1/3}$. Split each of the two
unit $4/3,c$ vectors in a bilinear test at density
$|x|/\sqrt c=H_0^{3/4}$. The lower part has second norm at most
$H_0^{1/4}$, giving the desired bound whenever one part is lower.
The remaining supports have combined mass at most $2/H_0$.
Factor their vectors as $[\sqrt g]X,[\sqrt h]Z'$ with
$g=|x/\sqrt c|^{2/3}$ on the upper part and similarly for $h$.
All four second norms are at most one in the respective spaces.
The squared Hilbert--Schmidt norm of $[\sqrt g]C[\sqrt h]$ is
$K\langle g,\mathcal P h\rangle_c\le K\sqrt{2J/H_0}$, proving
\eqref{cl:mixed}.

The noise $Z$ is white with variance $1/K$ in $L^2(c)$.
Using the row norm of $\mathcal Q$ and then the inverse in
\eqref{cl:coeff} gives
\begin{equation}\label{cl:basic}
 \sup_x\E_s|u_x|^2\lesssim\epsilon,\qquad
 \|g\|_\infty\le\|B_1\|\lesssim\sqrt\epsilon,\qquad
 \|v\|_\infty\lesssim_*\Lambda\sqrt\epsilon.
\end{equation}
Apply \eqref{eq-A11-11-420}--\eqref{eq-A11-11-421} with $N=K$,
$\epsilon=J/K$ and polynomial dimension. The hypothesis is the
Hilbert bound on $(I-Q)^{-1}$, available on the stopped interval.
For a uniform bound on $L^4(c)$, interpolate each power of
$(I+\mathcal Q)/2$ between its supremum norm at most one and
its geometrically decaying Hilbert norm, then sum the series
for $\mathcal S$. This works even when $\|Q\|=1$.

We need estimates preserving the small eigenvalues of $\mathcal L$.
Write $\dd\mathcal N$ for its martingale part and set
$V_x(f)=\sum_j\mathcal P_{xj}|f_j-f_x|^2$. Then
\begin{equation}\label{cl:row}
 \begin{aligned}
 \E_s|(\Gamma^{-1}\dd\mathcal N f)_x|^2&\lesssim b_2 V_x(f),\\
 \E_s|f^*\dd\mathcal N g|^2
    &\lesssim K^{-1}\sum_x c_x V_x(f)V_x(g).
 \end{aligned}
\end{equation}
For the first estimate, before subtracting the row sum the internal
derivative pairs $C[\xi]C$ with $C$ entrywise. Its row variance
on $f$, for either choice of conjugation, is at most
\[
 \frac{C'}{K}
 \left\|[\sqrt{D_{x\cdot}}] C[f]\,
            \frac{\overline{C e_x}}{\sqrt{K c_x}}\right\|_2^2
 \lesssim K^{-1}\sqrt J\, A_4^2(\mathcal P|f|^2)_x .
\]
This follows by applying the covariance bound of $\mathcal S Z$
to the inner insertion and then H\"older. The derivatives of the
two exterior factors cost $O(\epsilon)(\mathcal P|f|^2)_x$ by
\eqref{cl:basic}. Subtract $f_x$ throughout.
For the second assertion use the real derivative at zero of
\[
 C(z)=[\sqrt{1+\Im z}](C^{-1}-[z])^{-1}[\sqrt{1+\Im z}],\qquad
 \mathcal L(z)=\diag(T(z){\bf1})-T(z),\quad
 T(z)_{ij}=|C(z)_{ij}|^2/K .
\]
Here $\diag$ acting on a field means diagonal multiplication.
The noise is the derivative in direction $-\xi$. At insertion $x$
one may center both tests there since the derivative has zero
marginals. Using $T(z){\bf1}=\diag(\Im C(z))/K$ removes the exterior
derivatives. The two terms in \eqref{eq-A4-4-97} have middle factors $I$
and $C^*$ between the centered columns. Thus the coefficient is
bounded by $3c_x\sqrt{V_x(f)V_x(g)}$ for real tests. White covariance
and splitting complex tests prove the assertion.

The full drift has the following relative estimate.
\begin{equation}\label{cl:forms}
 \dd\mathcal L=-\mathcal L\Gamma^{-1}\mathcal L\,\dd s
        +\dd\mathcal N+\mathcal R\,\dd s,\qquad
 |f^*\mathcal R f|\lesssim
  (\|v\|_\infty+\sqrt\epsilon+\epsilon)f^*\mathcal L f.
\end{equation}
The exact identities \eqref{eq-A4-4-91}, \eqref{eq-A4-4-100} give
$\mathcal R=D_v\mathcal L+\E_s(-D_ZD_u\mathcal L+\tfrac12D_u^2\mathcal L)$.
They use \eqref{cl:coeff} and the cancellation of the bare square,
so apply also when $\|Q\|=1$.
For real $f$, $2K f^\top\mathcal L(z)f$ equals the squared
Hilbert--Schmidt norm of the commutator of $[f]$ with $C(z)$.
Write $D_f=[f]C-C[f]$. The first derivative of the commutator
in direction $z$ has internal terms $D_f[z]C+C[z]D_f$ and the
two exterior derivatives. In root mean square the Hilbert--Schmidt
costs for $Z,u$ are respectively $O(1),O(\sqrt\epsilon)$ times
$\|D_f\|_{\HS}$, since $Z$ is real,
$\E_s\|D_f[Z]C\|_{\HS}^2=\|D_f\|_{\HS}^2$ and \eqref{cl:basic} holds.
The deterministic cost for $v$ is $O(\|v\|_\infty)$ in the same units.

In a second internal derivative, commute with
$C[z]C[z']C$ in both orders. When $D_f$ occurs on an outer factor,
$\E_s[z]C[z']$ costs $O(\sqrt\epsilon)$ for the mixed pair by
the Schur argument above applied to $\mathcal Q\mathcal S$, and
$O(\epsilon)$ for two $u$'s by Cauchy--Schwarz on unit vectors.
For the middle factor use
\[
 \|\E_s[u]D_f[Z]C\|_{\HS}^2
 \lesssim\epsilon\,\E_s\|D_f[Z]C\|_{\HS}^2 .
\]
This is rowwise Cauchy--Schwarz. Transpose for the reverse order,
and replace $Z$ by $u$ for a further factor $\epsilon$ on the right.
The same row or column estimate treats one exterior derivative
paired with an internal one. Two exterior derivatives cost
$O(\epsilon)$. Differentiating the squared norm proves
\eqref{cl:forms} and real and imaginary parts give the complex case.

For either counting matrix $X=Q,\mathcal P^\natural$,
\begin{equation}\label{cl:analytic}
\begin{aligned}
 \dd X &=(-X+X^2+R_X)\,\dd s+\dd M_X,\qquad
 \|R_X\|\lesssim\|v\|_\infty+\sqrt\epsilon+\epsilon,\\
 \|\E_s\dd M_X^*\dd M_X\|+\|\E_s\dd M_X\dd M_X^*\|&\lesssim b_2 .
\end{aligned}
\end{equation}
In fact differentiate the two factors of $G$ with the exterior
legs frozen and divide their entrywise products by $K\sqrt{c_i c_j}$.
Squaring $-C[Z]C$ gives exactly $X^2$, with conjugation of the
second factor for $\mathcal P^\natural$. The row norms in root
mean square of $C[Z]C,C[u]C$ are bounded by $\sqrt{Kc_i}$ times
$1,O(\sqrt\epsilon)$ respectively. The drift $C\mathcal V C$
has the same row bound with factor $\|\mathcal V\|$.
Cauchy--Schwarz in the row gives the drift error by Schur with
weights $\sqrt c$. In particular its absolute row sum in field
coordinates is bounded by the same expression.
The uncentered row calculation in \eqref{cl:row}, without derivatives
of exterior factors, gives the bracket after summing against $c$,
by stationarity of $c$ for $\mathcal P$. Symmetry gives the other
bracket.

To control the inverse uniformly in $L$ we use
\begin{equation}\label{cl:inverse}
 \E_s\dd\mathcal N\,U_s\,\dd\mathcal N
 \preceq C'(b_2+M^{-1/2})\mathcal L_s .
\end{equation}
Indeed, for the counting Fourier modes
$\phi_\zeta(x)=L^{-1}e^{\ii\zeta\cdot x}$ and
$a_0=1-\widehat{\mathcal P}_0$ the free bounds give
\[
 U_s\preceq C'(c_s^\circ)^{-1}\Pi_0+
 \frac1{c_0^\circ}\sum_{0<|\zeta|<M^{-3/4}}
   a_0(\zeta)^{-1}\phi_\zeta\phi_\zeta^* .
\]
The first term is covered by \eqref{cl:row} since
$\sum c_xV_x(f)=2f^*\mathcal L f$. For the other term apply the
second estimate of \eqref{cl:row} with $V_x(\phi_\zeta)\le4/L^2$.
The resulting coefficient of $\mathcal L_s$ is at most
\[
 \frac{C'}{Kc_0^\circ L^2}
       \sum_{0<|\zeta|<M^{-3/4}}a_0(\zeta)^{-1}
 \lesssim \frac{Y}{Kc_0^\circ}
       (M^{-3/2}+\eta^2\log L)\lesssim M^{-1/2}.
\]
The logarithm comes from summing inverse squared radii in two
dimensions, and $Kc_0^\circ=Y^2/\mathfrak m$.

We recall the probability estimate used below. For a matrix
martingale starting at zero whose two integrated square brackets
are bounded by $\sigma^2 I$, the operator norm maximum exceeds
$r$ with probability at most $(n_1+n_2)e^{-r^2/(2\sigma^2)}$
in dimensions $n_1$ by $n_2$. Indeed apply the trace exponential
to the Hermitian dilation $X$ and its bracket $V$, with exponent
$\lambda X-\lambda^2 V/2$. The trace Hessian in direction $B$ at
$A$ is bounded by $\Tr(e^A B^2)$ by the divided differences of
the exponential and convexity. The resulting nonnegative local
supermartingale, stopped at the crossing, gives the assertion by
optimization. The same argument applies to stopped scalar tests.
This is the continuous martingale argument of
Sections~\ref{sec:stability} and~\ref{sec:comparison}. See also \cite{BGM}. In applications all integrands are
stopped before invoking the inequality.

Put $\Delta'=d_M+\sqrt{(b_M+M^{-1/3})\Lambda}$.
By \eqref{cl:basic} and \eqref{cl:analytic} the scalar field variation
and the martingale maximum for $Q$ are $O_*(\Delta')$ with high
probability after the polynomial unions. For
$F_s'=\|Q_s-\overline Q_s\|$, subtraction of the deterministic
Riccati solution yields
\[
 F_s'\le C_*\Delta'
    +\int_0^s e^{r-s}(2\|\overline Q_r\|+c_1)F_r'\,\dd r ,
\]
where the damped noise
costs at most twice the undamped maximum by integration by parts.
Absorb $c_1\sup_{r\le s}F_r'$ and apply Gronwall's inequality with
the integrable coefficient $O(e^{-r})$.

For $\mathcal K=\mathcal L^{-1}$ the inverse rule is
\[
 \dd\mathcal K=\Pi_0\Gamma^{-1}\Pi_0\,\dd s
  -\mathcal K\,\dd\mathcal N\,\mathcal K
  +\mathcal K\big(-\mathcal R+
       \E_s\dd\mathcal N\,\mathcal K\,\dd\mathcal N\big)\mathcal K\,\dd s .
\]
By \eqref{cl:forms} and \eqref{cl:inverse} the last coefficient lies
between the two signs of
$C'(\|v\|_\infty+\sqrt\epsilon+b_2+M^{-1/2})U_s$.
Monotonicity of $U_s$ bounds its integral by $O_*(\Delta')U_s$ in
both directions. The leading coefficient differs from $\dot U_s$
by $O_*(\Delta')\dot U_s$ by the field estimate.
At each integer endpoint $r$ and the last deterministic endpoint
use the martingale differential
\begin{equation}\label{cl:primitive}
 U_r^{-1/2}\mathcal K_s\,\dd\mathcal N_s\,\mathcal K_s U_r^{-1/2},
 \qquad s\le r.
\end{equation}
Since $\mathcal K_s U_r^{-1}\mathcal K_s\preceq2\mathcal K_s
\preceq4U_s$, its bracket rate is $O(b_2+M^{-1/2})$.
All primitive maxima are $O_*(\Delta')$ with high probability.
For $0\le r-s\le1$ one has $U_r\preceq C'U_s$ by
\eqref{cl:reference} and $a_0\le2$.
Thus $\mathcal K_s$ lies between $(1\pm O_*(\Delta'))U_s$.
Inverting proves the claim following \eqref{cl:integrals}
and excludes all three provisional stops.

\subsection{Frequency splitting and the scalar fourth test}

We give consequences of the comparison which only use its bounds
at the time being tested. Set $r=e^s/Y$, so
$\ell_s=\sqrt r/\eta$. On the event of the comparison with an
$o(1)$ error, for fixed $\theta>0$ and $s\ge s_\theta$ sufficiently
large, provided $\ell_s\le L$,
\begin{equation}\label{cl:inj}
 \langle f,\mathcal P f\rangle_c\le
 \theta\|f\|_{L^2(c)}^2+
 \begin{cases}
 M^{.6}\|f\|_{L^1(c)}^2 & (s\le 2\log\Lambda),\\
 C_\theta\|f\|_{L^1(c)}^2 & (s>2\log\Lambda).
 \end{cases}
\end{equation}
For $r\ge(\log Y)^{-20}$ the last coefficient $C_\theta$ may also
be used throughout this range after multiplication by
$R_f^2$, where $R_f=\exp((\log Y)^{22})$.
Indeed replace $\Gamma\mathcal P$ by
$c_s^\circ I-\overline{\mathcal L}_s$ at cost
$o(1)\|f\|_{L^2(c)}^2$. After division by $c_s^\circ$ its multiplier is
\begin{equation}\label{cl:symbol}
 \frac{e^{-s}(1-a_0)}{e^{-s}+(1-e^{-s})a_0}.
\end{equation}
It is at most $\theta/4$ outside the ball of radius $M^{-3/4}$
for $s_\theta$ large enough. For $s>2\log\Lambda$ the same holds
outside radius $A_\theta/\ell_s$, since
$e^s a_0\gtrsim\ell_s^2|\zeta|^2$ below $\eta$ and
$e^s a_0\gtrsim e^s/Y$ above it. For the additional assertion,
outside radius $R_f/\ell_s$, in the logarithmic frequency range
of Section~\ref{fr:sec} we have
$e^s a_0\gtrsim r\log(1+R_f^2/r)\gtrsim(\log Y)^2$
by monotonicity in $r$. At larger frequency ratios use the fixed
gap. Each ball of radius $u$ costs $O((u^2+L^{-2})/c_s^\circ)$
on the squared first norm, by counting frequencies and bounding
Fourier coefficients by the counting first norm.
This proves all the assertions. For later use observe also that
for $e^s\ge Y$ the multiplier of $\overline{\mathcal L}_s$ is
comparable to $\ell_s^{-2}\min(1,\ell_s^2|\zeta|^2)$ by the same
bounds and the free quadratic upper estimate.

Suppose a deterministic barrier $B=B(s)$ satisfies $J\le B$ up
to a common stop. Write $b_0=B/K$ and assume
$\Lambda\sup b_0^{1/3}=o(1)$. For a fixed column let
\[
 w=\frac{Ce_x}{\sqrt{Kc_x}},\quad f_j=\frac{|w_j|^2}{c_j}=D_{jx},
 \quad X=\frac1B\int f^2\,\dd c
     =\frac{\beta K}{B y_x^2}\sum_j |G_{jx}|^4 .
\]
We have $\|w\|_2=1$, $\int f\,\dd c=1$, $X\le1$. The following
version of the fourth test \eqref{eq-A11-11-428}--\eqref{eq-A11-11-429} uses only
the Hilbert bound for the inverse.
\begin{equation}\label{cl:fourth}
 \operatorname{drift}X\le -(1+B'/B)X+
     6\langle f,\mathcal P f\rangle_c/B+o(1),\qquad
 \operatorname{sd}X\lesssim b_0^{1/6}.
\end{equation}
Here $\operatorname{sd}$ denotes the square root of the bracket
rate. To verify this, freeze the exterior factors and differentiate
$G$ using \eqref{cl:coeff}. After division by $B^{1/4}$ the
drift and the root mean square correction to the bare noise in
fourth norm cost at most
\[
 B^{-1/4}\left(\|C\mathcal V w\|_{4,c}
       +(\E_s\|C[u]w\|_{4,c}^2)^{1/2}\right)
   \lesssim_* B^{-1/4} A_4 \Lambda\sqrt{b_0}
   \lesssim_*\Lambda b_0^{1/3}.
\]
For a unit real innovation direction the field norm of $\xi'$
is $O(K^{-1/2})$. Thus the full directional fourth norm costs
$O(B^{-1/4}\|C\|_{\mix}K^{-1/2}\|w\|_{4,c})=O(b_0^{1/6})$ by
\eqref{cl:mixed}. The bare variance at $j$ divided by $c_j$ is
$(\mathcal P f)_j$. The real Hessian of $|z|^4$ has norm
$12|z|^2$, giving the coefficient six. The correction square
and its cross term are $o(1)$ by H\"older and
$\langle f,\mathcal P f\rangle_c\le BX$.
The remaining scalar factor $\beta/(B y_x^2)$ has relative
drift $-1-B'/B+O_*(\Lambda\sqrt{b_0}+b_0)$ and relative standard
deviation $O(\sqrt{b_0})$. This accounts also for the small cross
variation and proves \eqref{cl:fourth}.

We first treat $|E|/\eta>\Lambda^2$. In this case
$r_0=(|\alpha|+\eta)/\eta\gtrsim\Lambda^2$ and the free fourth
bound \eqref{fr:mom} gives
\[
 \epsilon(0)=\frac{1}{\mathfrak m Y^2}\sum_j |F_{xj}|^4
 \lesssim_*\frac{1+\log r_0}{r_0Y^2}=o(\Lambda^{-7/2}) .
\]
Fix $6\theta<1/20$ and take $s_*=s_\theta$ in \eqref{cl:inj}.
Through $s_1$ use
\[
 B=B_*+4K\Lambda^{-7/2}
 \begin{cases}
 e^{10(s-s_*)}&(s\le s_*),\\
 e^{-3(s-s_*)/5}&(s\ge s_*).
 \end{cases}
\]
Impose $J\le B$ together with the comparison stops.
Since $\int b_0^p\,\dd s\lesssim_p\Lambda^{-7p/2}+K^{-p}\Lambda$
for $0<p\le1$, \eqref{cl:basic} improves the cumulative stops
in \eqref{cl:integrals} with tolerances large fixed multiples
of $\Lambda^{-3/4},\Lambda^{-7/3}$. The comparison error is
$O_*(\Lambda^{-2/3})$. Until $s_*$, $B'/B\ge9$ for large $M$,
so \eqref{cl:fourth} gives drift at most $-4X+o(1)$.
Subsequently $1+B'/B\ge2/5$ and the mass coefficient in
\eqref{cl:inj} is either $M^{.6}=o(B)$ through $2\log\Lambda$
or a fixed constant absorbed by choosing $B_*$ large.
The drift is therefore at most $-.35X+1/16$ throughout.
On the original stopped law the integrated bracket is
$O_*(\Lambda^{-7/6})$, so all scalar primitives have maxima at
most $1/16$ with high probability. Integrating against the damping
gives $X\le X(0)+(1/16)/.35+1/8<1/2$ and excludes contact,
including simultaneous contact. The ratio of $b_0$ to
$Y^{-2}e^{-s}$ is $O(\Lambda^{-3/2}e^{2s/5})+o(1)$.
In particular $\epsilon(s_1)=O(Y^{-5.3})$, and \eqref{cl:basic}
implies the early bound on $b$ in \eqref{cl:envelope}.

\subsection{The column tests near zero}

We now assume $|E|/\eta\le\Lambda^2$. The preceding fourth test
would give too large a bracket at the free initial value. We separate
the free column before testing the fourth norm. In this part we use
physical coordinates
\[
 \widetilde G=YG,\quad \widetilde\nu=Y\nu,\quad
 \widetilde y=Yy,\quad a_s=e^{-s}=1/T,\quad
 \widetilde\beta=a_s/\mathfrak m,\quad
 \mu=\eta\ \text{times counting measure}.
\]
All field norms in the column argument use $\mu$ unless marked
by $\#$ for counting measure. The Hilbert operator norm is the
same in both measures. Define the matrices and columns
\[
 \mathsf A=\eta\widetilde G,\quad A_*=\eta F,\quad
 g_x^0=Fe_x,\quad g_x^{\rm ph}=\widetilde G e_x,\quad
 w_x=g_x^{\rm ph}-g_x^0 .
\]
Thus $\mathsf A$ has kernel $\widetilde G$ in $\mu$.
Let $F_0,F_1$ be the operators with respective $\mu$-kernels
$|F_{ij}|^2,|(\widetilde G-F)_{ij}|^2$.
Use the functions $p_x,\rho_x$ of Section~\ref{fr:sec}, writing a
weight also for the diagonal operator it defines. These weights
satisfy $|g_x^0|\lesssim p_x$. The three quantities to control are
\begin{equation}\label{cl:three}
 L'=\max_x\|w_x\|_4,\qquad
 H'=\max_{o,x}\|p_o w_x\|_2,\qquad
 U'=\max_{o,x}\|p_o\mathsf A p_x\|.
\end{equation}
The free estimates apply since $(|\alpha|+\eta)/\eta\lesssim\Lambda^2$.

We give the elementary operator consequences of bounds
$L'\le L_b,H'\le H_b,U'\le U_b$, with all three barriers at least
one, on a prefix with $\widetilde y\asymp Y$.
Ward gives $\|\mathsf A\|\lesssim T$,
$\mathsf A\mathsf A^*\preceq C'T\Im\mathsf A$, and
$\|g_x^{\rm ph}\|_2^2\lesssim TY$. In addition,
\begin{equation}\label{cl:legs}
\begin{aligned}
 \|\mathsf A\|_{4/3\to4}&\lesssim A_b:=T^{1/3}L_b^{2/3},
 &\|\mathsf A\|_{2\to4}&\lesssim(TA_b)^{1/2},\\
 \|p_o\mathsf A\|&\lesssim(TU_b)^{1/2},
 &\|p_o\mathsf A\|_{4/3\to2}+\|\mathsf A p_o\|_{2\to4}
 &\lesssim B_b:=H_b^{1/2}(TU_b)^{1/4}.
\end{aligned}
\end{equation}
Interpolate $1\to4$, $4/3\to\infty$ and $2\to2$ for
$\mathsf A-A_*$ with equal fractions, then add the free estimate.
The next two bounds follow from Ward. For the last interpolate
$1\to2$ and $2\to2$ for $p_o(\mathsf A-A_*)$ and apply the
free bound and symmetry. In all applications $L_b=o(Y^{1/4})$,
so $\|g_x^{\rm ph}\|_4\lesssim Y^{1/4}$ and
\begin{equation}\label{cl:smallfourth}
 \epsilon=\max_x\frac{\widetilde\beta}{\widetilde y_x^2}
                  \sum_j|\widetilde G_{jx}|^4
          \lesssim a_s/Y^2 .
\end{equation}
The physical equation from \eqref{cl:coeff} reads
\begin{equation}\label{cl:physical}
 \begin{aligned}
 \dd\widetilde G
   &=-\sqrt{\widetilde\beta}\,\widetilde G[S\,\dd W]\widetilde G
      +D_1\,\dd s,\qquad D_1=a_s\mathsf A\mathcal Z\widetilde G,\\
 \mathcal Z&=\mathcal Z_0+[\widetilde y v/Y],\qquad
 \mathcal Z_0=Y^{-1}\widetilde G\circ(S^2-I),\qquad
 \|\mathcal Z_0\|\lesssim\sqrt{a_s}/Y .
 \end{aligned}
\end{equation}
Here $\circ$ is entrywise multiplication. Indeed the bilinear
noise contraction uses $SS^\top=S^2$ and
$B_1=[\widetilde y^{-1/2}](\widetilde G\circ(S^2-I))
      [\widetilde y^{-1/2}]$.
The norm estimate follows from \eqref{cl:basic} and
\eqref{cl:smallfourth}.

\subsection{A projection in the drift estimate}

We need a better bound than $\Lambda\sqrt\epsilon$ for $v$ on
the early interval. Let $V=\eta F^{\circ3}$ in counting coordinates
and let $\Pi$ project onto frequencies with $|\widehat V|>\sqrt Y$.
It commutes with $V$ and is real by evenness. The free fourth and
sixth moments imply $\|V\|\lesssim Y$ by Cauchy--Schwarz, and
$\|\Pi e_i\|_{2,\#}^2\le\eta^2\sum_j|F_{ij}|^6/Y\lesssim\eta$
by Parseval. Put
\[
 a_i'=\sqrt{\widetilde\beta}\,\widetilde G e_i,\qquad
 Z_i'=\|\Pi a_i'\|_{2,\#}^2,\qquad Z'=\max_i Z_i' .
\]
Then $Z_i'(0)\lesssim1/Y$ by $\|F\|\le1/\eta$, and
$\|a_i'\|_{2,\#}\lesssim1$ by Ward.

We claim
\begin{equation}\label{cl:feedback}
 \|v\|_\infty\lesssim_*
 a_s Z'+Y^{-1/2}\big(a_s(1+H')+\sqrt{a_s}(1+(L')^2)\big).
\end{equation}
First, $S^2-I-2Q=Q^2(3I-2Q)S^2$. The rows of its $\mu$-kernel
have second norm at most $C'a_s(1+(L')^2)/Y$.
Indeed $Q$ is dominated in kernel by $2a_s(F_0+F_1)/Y$.
The rows of $F_0^2$ have second norm $O(\sqrt Y)$ by the free
convolution estimate. For terms containing $F_1$, use its row
second norm $(L')^2$ and the row sums $Y,O(TY)$ of $F_0,F_1$
to bound the second norm by $O(TY(L')^2)$.
In $B_1$ this remainder therefore has absolute row sum bounded by
$C'\sqrt{a_s}(1+(L')^2)Y^{-3/2}$, by Cauchy--Schwarz.
Keeping $2Q$ and replacing $\widetilde G^{\circ3}$ by $F^{\circ3}$
costs in row $i$ at most
\[
 \frac{C'a_s}{Y^2}\int
       (|g_i^0|^2|w_i|+|w_i|^3)\,\dd\mu
 \lesssim Y^{-3/2}(a_s H'+\sqrt{a_s}(L')^2).
\]
Use $\|g_i^0\|_2=\sqrt Y$ and $\|w_i\|_2\lesssim\sqrt{TY}$.
Symmetry bounds the operator errors by these row sums.
The remaining matrix is
$(2a_s/Y)[\widetilde y^{-1/2}] V [\widetilde y^{-1/2}]$.
Its contribution to $g_i$ of \eqref{cl:coeff} equals
$2a_s(a_i')^\top V a_i'/(Y\widetilde y_i)$.
The quadratic form is bounded by $C'(Y Z_i'+\sqrt Y)$,
since the two Fourier subspaces have zero cross term.
Apply $\|\mathcal S\|_{\infty\to\infty}\lesssim_*\Lambda\asymp_*Y$
to obtain \eqref{cl:feedback}.

Here are stochastic bounds for the projected mass. From
\eqref{cl:physical} the differential of $a_i'$ has drift
$-a_i'/2+a_s\mathsf A\mathcal Z a_i'$ and noise
$-\sqrt{\widetilde\beta}\,\widetilde G[a_i']S\,\dd W$.
The part with $S$ replaced by $I$ has projected trace variance
$(\mathcal P^\natural Z'_\cdot)_i$. Each counting row of $S-I=QS$
has squared length $O(\widetilde\beta a_s)$ by
\eqref{cl:smallfourth}. Thus the remaining noise has full trace
variance at most $C'\widetilde\beta^2 a_s\|\widetilde G\|^2
\lesssim a_s/Y^2$, by writing it with diagonal insertion
$[(S-I)\dd W]$. Bounding the cross term by Cauchy--Schwarz yields
\begin{equation}\label{cl:projection}
\begin{aligned}
 \dd Z_i'&\le \dd M_i+
 \left(-Z_i'+(\mathcal P^\natural Z'_\cdot)_i+
 C'\sqrt{Z'}(\|v\|_\infty+\sqrt{a_s}/Y)+C'a_s/Y^2\right)\dd s,\\
 \E_s|\dd M_i|^2&\lesssim Z_i'Y^{-3/2}
                 (a_s\|\mathsf A\|_{2\to4})^2 .
\end{aligned}
\end{equation}
For the latter bound the squared directional norm is at most
$4Z_i'\widetilde\beta^2\|g_i^{\rm ph}\|_{4,\#}^2
 \|\widetilde G\|_{2\to4,\#}^2\|S\|^2$ by duality and H\"older.
The counting norms here cost $O(\eta^{-1/4}Y^{1/4})$ and
$\eta^{-3/4}\|\mathsf A\|_{2\to4}$.

\subsection{The common stop and estimates for fixed centers}

Fix $T_0=Y^\delta$ with $\delta>0$ sufficiently small. All powers
denoted by $T_0^{C'}$ below have fixed exponents independent of
$\delta$. We take $\delta$ small after the finitely many power
requirements, allowing also fixed powers of $\log Y$ in these
bounds. On $1\le T\le T_0$ use the common stop $\sigma$ at
\begin{equation}\label{cl:early}
 L',H',U'\le T_0,\quad
 \|\widetilde\nu-m\|_\infty\le Y^{.7},\quad
 Z'\le Y^{-.44},\quad
 d_M=Y^{-.4},\quad b_M=Y^{-1.3}
\end{equation}
together with all the comparison stops, using the last two
tolerances in \eqref{cl:integrals}. Set $\sigma=\infty$ in the
absence of contact. All these tests are invariant under translating
the lattice. This property will be used before any restriction
depending on a particular list of sites.

We first exclude contacts other than the first three in
\eqref{cl:early}. By \eqref{cl:legs} and \eqref{cl:feedback}, the
extra drift in \eqref{cl:projection} is $O_*(T_0^{C'}Y^{-.66})$
and the bracket rate is $O(T_0^{C'}Y^{-1.94})$.
The primitive maxima over all sites are therefore
$O_*(T_0^{C'}Y^{-.47})$ with high probability, since $\log L=O_*(Y)$.
By Ward the row sums of $\mathcal P^\natural$ differ from one by
$O(Y^{-.3})$. Subtract $M_i$ and take the maximum in
\eqref{cl:projection}. Almost everywhere its positive part grows
at rate at most $O(Y^{-.3})$ times itself plus the extra drift and
$O(\max|M_i|)$. Integrating over $\log T_0$ gives
$Z'=o(Y^{-.44})$. In \eqref{cl:integrals} the first cost is
$O_*(Y^{-.44}\log Y+T_0^{C'}Y^{-1/2})$ and the second
$O(Y^{-4/3})$, by \eqref{cl:smallfourth} and \eqref{cl:feedback}.
The comparison thus improves its own stops. Finally the bracket
rate of $\widetilde\nu_i$ is bounded by
$\widetilde\beta\|S\|^2\sum_j|\widetilde G_{ij}|^4\lesssim a_s$.
The maximum primitive costs $O_*(\sqrt Y)$ and the drift integral
is $o(Y^{.7})$. These conclusions hold up to the common stop.

To handle the three remaining tests we first prove typical bounds
for a fixed pair. The drift needs a stronger estimate in spatial
average. By the $L^4(c)$ inverse bound and \eqref{cl:basic},
\begin{equation}\label{cl:translation}
 L^{-2}\sum_i|v_i|^4\lesssim Y^{-4},\qquad
 \E\|D_1 e_i\|_{q}^4\lesssim T_0^{C'}Y^{-2}\quad(q=2,4).
\end{equation}
For the second assertion we set the coefficients to zero after
$\sigma$. The $\mathcal Z_0$ term follows from \eqref{cl:legs},
\eqref{cl:physical} and Ward. For the diagonal insertion,
\[
 \|[v]g_i^{\rm ph}\|_2^4
 \lesssim T_0Y\int |v_j|^4|\widetilde G_{ji}|^2\,\dd\mu(j).
\]
Average over $i$, use Ward in the other orientation, then apply
the first assertion. By translation covariance of the stopped
solution the expectation of each column is its expected spatial
average. This permits arbitrary dependence of $v$ on
$\widetilde G$.

Let $D_2$ have $\mu$-kernel $|(D_1)_{ij}|^2$ and put
$d_i'=\|D_1e_i\|_2^2$. For deterministic $f$, row Cauchy--Schwarz
and symmetry imply
\begin{equation}\label{cl:average}
 \E\|D_2 f\|_2^2
 \le\int |f_j|^2 \left(\int\E[d_i' |(D_1)_{ij}|^2]\,\dd\mu(i)\right)
             \dd\mu(j)
 =\E (d_0')^2\,\|f\|_2^2 .
\end{equation}
The inner integral is constant in $j$ by translation and its value
follows by averaging in $j$.

For $\phi=\delta_x^\mu=e_x/\eta$ or $\phi=p_x^2$ we claim
\begin{equation}\label{cl:mixture}
 \E\sup_{s\le\log T_0}\|F_1\phi\|_2^2\lesssim T_0^{C'}/Y .
\end{equation}
Use $\psi=(I-F_0/(2Y))^{-1}\phi$. By $F_0{\bf1}=Y{\bf1}$,
$\psi\ge\phi$, $F_0\psi\le2Y\psi$ and the inverse has second
norm at most two. Commuting it with $F_0^2$ and applying the
free convolution estimates gives $\|F_0^2\psi\|_2\lesssim\sqrt Y$.
For $\phi=p_x^2$, $\|\psi\|_2\lesssim\sqrt Y$, while for the atom
$\|\psi-\phi\|_2\lesssim Y^{-1/2}$ by extracting one $F_0/(2Y)$.
Consequently \eqref{cl:average} gives
$\E\|D_2\psi\|_2^2\lesssim T_0^{C'}/Y$, treating the atom itself
by $\|D_2\delta_x^\mu\|_2^2=\|D_1 e_x\|_4^4$.

Set $m_i'=(F_1\psi)_i$, $X=\|m'\|_2$. In each row the weighted
sum of noise variances of $\widetilde G$ is bounded by
$b_i'=C'a_s((F_0+F_1)^2\psi)_i/Y$ by \eqref{cl:physical}.
Thus the drift of $m_i'$ is at most
$b_i'+2\sqrt{m_i'(D_2\psi)_i}$ and its bracket rate is at most
$4m_i'b_i'$. Since $F_1F_0\psi\le2Y F_1\psi$, $\|F_0\|=Y$
and $a_s\|F_1\|\lesssim Y$ by Ward and Schur,
$\|b'\|_2\lesssim Y^{-1/2}+X$. Hence
\[
 \operatorname{drift} X^2
 \lesssim X\|b'\|_2+X^{3/2}\|D_2\psi\|_2^{1/2}
 \lesssim X^2+Y^{-1}+\|D_2\psi\|_2^2 .
\]
The coefficient of $X^2$ is independent of $T_0$.
Taking expectations before Gronwall proves the fixed-time bound.
For the maximum, $X^2$ is the fourth power of the
$L^4(\mu_i;L^2(\mu_j))$ norm of
$(\widetilde G-F)_{ij}\sqrt{\psi_j}$. The corresponding fourth
power for its drift is $\|D_2\psi\|_2^2$. Subtract the integrated
drift, apply Doob's inequality to the norm of the resulting
martingale and add back the drift using H\"older in time.
This proves \eqref{cl:mixture}.

For each fixed pair $o,x$ we further have
\begin{equation}\label{cl:typical}
 \E\sup_{s\le\log T_0}\|p_o w_x\|_2^2+
 \E\sup_{s\le\log T_0}
            \|p_o(\mathsf A-A_*)p_x\|_{\HS}^2\lesssim 1 .
\end{equation}
Indeed the two trace bracket rates are bounded respectively by
\[
 \frac{C'a_s}Y ((F_0+F_1)^2 p_o^2)(x),\qquad
 \frac{C'a_s}Y
  \langle(F_0+F_1)p_o^2,(F_0+F_1)p_x^2\rangle_\mu .
\]
This follows by integrating the coordinate variances of
\eqref{cl:physical} with the indicated weights. Their expectations
are $O(a_s)$ by \eqref{fr:squared}, \eqref{cl:mixture} and
Cauchy--Schwarz, using also the atom at $x$ for the first expression.
The expected squared column drift is bounded by
$\|p_o\|_4^2(\E\|D_1e_x\|_4^4)^{1/2}\lesssim T_0^{C'}Y^{-1/2}$.

For the double restriction use the Schatten fourth norm
$\|\cdot\|_{\mathfrak S_4}$. By Ward and \eqref{cl:mixture},
\[
 \E\|p_o\mathsf A\|_{\mathfrak S_4}^4
 \lesssim T_0^2\E\|p_o\Im\mathsf A\,p_o\|_{\HS}^2
 \lesssim T_0^2\E\langle p_o^2,(F_0+F_1)p_o^2\rangle_\mu
 \lesssim T_0^2 Y.
\]
For $A_x'=\mathsf A p_x^2\mathsf A^*$,
$\|A_x'\|\lesssim T_0^{C'}$ by \eqref{cl:legs}. Also
$\sum_x(A_x')_{ii}\lesssim T_0Y^2$ by
$\sum_x p_x(j)^2\lesssim Y/\eta$ and
$\sum_j|\mathsf A_{ij}|^2\lesssim T_0\eta Y$.
Using the arithmetic mean on each pair of entries gives
\[
 \E\|[v]\mathsf A p_x\|_{\mathfrak S_4}^4
 =\E\Tr [|v|^2]A_x'[|v|^2]A_x'
 \le\E\Tr [|v|^4](A_x')^2
 \lesssim T_0^{C'}Y^{-2}.
\]
In the last step average in $x$ by translation covariance, use
$(A_x')^2\preceq\|A_x'\|A_x'$ and then \eqref{cl:translation}.
Inserting the bounded diagonal $[\widetilde y/Y]$ does not affect
the estimate. By Schatten H\"older \cite{SimonTrace} and Cauchy--Schwarz, the two
terms in the squared Hilbert--Schmidt cost of the drift
$a_s p_o\mathsf A\mathcal Z\mathsf A p_x$ are thus bounded in
expectation by $O(T_0^{C'}Y^{-1/2})$ for the diagonal insertion
and $O(T_0^{C'}Y^{-1})$ for $\mathcal Z_0$. The integrated drifts
vanish in mean square for small $\delta$, and $\int a_s\,\dd s\le1$.
The martingale maximal inequality proves \eqref{cl:typical}.

\subsection{Uniform control by real translations of the potential}

We next show that at a given pair $o,x$ a real displacement of
bounded size from a typical path yields fixed bounds in
\eqref{cl:three}. Fix a deterministic time $h_0\le\log T_0$ such
that $\PP(\sigma<h_0)\le1/4$. Call a path typical for this pair if
$\sigma\ge h_0$ and, throughout $[0,h_0]$,
\begin{equation}\label{cl:pair}
 \begin{aligned}
 \|w_x\|_4+\|F_1 p_o^2\|_2+\|F_1 p_x^2\|_2&\le Y^{-1/10},\\
 \|p_o w_x\|_2+\|p_o(\mathsf A-A_*)p_x\|
              +\|p_o(\mathsf A-A_*)p_o\|&\le C_0.
 \end{aligned}
\end{equation}
Its probability exceeds $1/2$ by \eqref{cl:mixture} and
\eqref{cl:typical} for large fixed $C_0$. For the first term use
$\|F_1\delta_x^\mu\|_2^2=\|w_x\|_4^4$.

With high probability, for every ordered pair the actual Brownian
path differs from some such typical path by a Cameron--Martin
displacement of norm at most $R_0\sqrt Y$ for a sufficiently large
fixed $R_0$. Here the norm squared is the integral of the counting
squared speed in physical Brownian time. We give the needed
Gaussian concentration argument, in the setting of \cite{Borell,ST}.
Take a compact
subset of the typical paths of probability at least $1/3$.
At each dyadic mesh take the Euclidean distance from the standardized
Brownian increments to the projection of this compact set.
This distance is $1$-Lipschitz in a standard Gaussian vector.
Its upper and lower tails about its mean are bounded by
$e^{-u^2/2}$ at distance $u$. Indeed for a Lipschitz function of
a unit-time Brownian endpoint, its conditional mean martingale is
the heat extension along the path and has bracket at most one by
the gradient bound. Apply the scalar exponential inequality.
The probability at zero thus bounds the mean by $\sqrt{2\log3}$.
The distances are nondecreasing under refinement by Cauchy--Schwarz.
A bounded limit gives a common path in the compact set by taking a
subsequence, and the dyadic linear interpolants of the difference
have derivatives bounded in $L^2$. Weak compactness gives the same
bound for the difference path. This proves the asserted enlargement
after a union over $L^4$ pairs since $Y\asymp\Lambda$.
In particular the physical potential difference at every earlier
time is of the form $\eta h$ with $h$ real and
$\|h\|_{2,\mu}\le R_0$, by Cauchy--Schwarz over a time at most
$1/\mathfrak m$. The typical path can depend on the pair.

Fix one pair and a time through $h_0\wedge\sigma$ on the actual path.
Use primes for the typical solution, $\mathsf B=\eta\widetilde G'$,
$E_*=\mathsf B-A_*$ and $q=a_s(\widetilde\nu-\widetilde\nu')/Y$.
Both paths obey the provisional bounds and
\[
 \mathsf A^{-1}=\mathsf B^{-1}+[h-q],\qquad
 \|q\|_\infty\lesssim Y^{-.3}.
\]
Before estimating $q$ in second norm, use \eqref{cl:legs} to get
\[
 \|(\widetilde G-\widetilde G')e_i\|_2
 \le\|\mathsf A\|_{4/3\to2}\|h\|_2\|\widetilde G'e_i\|_4+
     \|\mathsf A\|\|q\|_\infty\|\widetilde G'e_i\|_2
 \lesssim_{R_0}T_0^{C'}(Y^{1/4}+Y^{.2}).
\]
For $Q^\times_{ij}=\widetilde\beta\widetilde G_{ij}\widetilde G'_{ij}$,
row Cauchy--Schwarz and symmetry now give
$\|Q^\times-Q\|\lesssim_{R_0}T_0^{C'}Y^{-1/4}=o(1)$.
The diagonal identity $q=Q^\times(q-h)$ and the inverse cap imply
$\|q\|_2\lesssim_{R_0}1$. Moreover
\begin{equation}\label{cl:fielddiff}
 \|q\|_4\lesssim_{R_0}T_0^{C'}Y^{-1/2}.
\end{equation}
Indeed $Q^\times$ is dominated in kernel by
$C'a_s(F_0+F_1+F_1')/Y$. The first operator maps $2\to4$ by
\eqref{fr:map}, and for the other two interpolate the $2\to\infty$
bound $T_0^2$ with the Hilbert bound $O(T_0 Y)$.

To pass the three tests we retain the real perturbation in
$A_h=(A_*^{-1}+[h])^{-1}$. We suppress dependence on $R_0,C_0$.
By \eqref{cl:pair} and Cauchy--Schwarz,
\[
 \|E_*p_j\|_{2\to4}\le\|F_1'p_j^2\|_2^{1/2}\le Y^{-1/20}
                 \qquad (j=o,x).
\]
On $\Omega_x=\{\rho_x\le Y^{.01}\}$ the weight $p_x$ is at least
$Y^{-.01}$ by \eqref{fr:profile}. Consequently
$\|E_*\ind_{\Omega_x}\|_{2\to4}\le Y^{-.04}$, whence
$\|E_*\ind_{\Omega_x}\|_{4/3\to4}\le T_0^{C'}Y^{-.02}$ by
interpolation with $\|E_*\|_{1\to4}\le T_0$.
By \eqref{fr:pert}, multiplication by $h$ after $A_hp_x$ maps
$2\to4/3$ with fixed norm, and its restriction to $\Omega_x^c$
has norm $O(Y^{-.01/16})$. Therefore
\begin{equation}\label{cl:local}
 \|E_*[h] A_h p_x\|_{2\to4}
 \lesssim T_0^{C'}(Y^{-.02}+Y^{-.01/16}).
\end{equation}
Also $(A_h-A_*)\delta_x^\mu=-A_h p_x b_x$ where
$p_x b_x=h g_x^0$ and $\|b_x\|_2\lesssim R_0$.

Use the exact identity
\begin{equation}\label{cl:shift}
 \mathsf A-A_h=(I-\mathsf A[h])E_*(I-[h]A_h)
                  +\mathsf A[q]\mathsf B(I-[h]A_h).
\end{equation}
This follows from
$\mathsf A=(I-\mathsf A[h])\mathsf B+\mathsf A[q]\mathsf B$
and $A_*(I-[h]A_h)=A_h$. For $v_0=\delta_x^\mu$ or
$v_0=p_x f$, $\|f\|_2\le1$, put $b'=(I-[h]A_h)v_0$, $e=E_*b'$.
We have
\[
 \|e\|_4\lesssim T_0^{C'}(Y^{-.02}+Y^{-.01/16}),\qquad
 \|p_o e\|_2\lesssim1 .
\]
For the first use \eqref{cl:pair}, \eqref{cl:local} and the single
weight bound on $E_*p_x$, splitting
$A_h\delta_x^\mu=g_x^0-A_hp_x b_x$ in the atomic case.
For the second, $v_0$ and $h g_x^0=p_x b_x$ use the second line
of \eqref{cl:pair}, and the other terms use the transpose bound
$\|p_o E_*\|_{4/3\to2}\le Y^{-1/20}$.
Applying $\mathsf A[h]$ to $e$ costs at most $T_0^{C'}\|e\|_4$
in fourth norm and in second norm after multiplication by $p_o$,
by \eqref{cl:legs}. For the last term of \eqref{cl:shift} the same
split and \eqref{cl:legs} give $\|\mathsf B b'\|_4\lesssim
T_0^{C'}Y^{1/4}$, so \eqref{cl:fielddiff} gives
$\|q\mathsf B b'\|_2\lesssim T_0^{C'}Y^{-1/4}$.
The two required output norms cost at most another $T_0^{C'}$.
Finally \eqref{fr:pert} bounds $p_oA_hp_x$ and both norms of
$(A_h-A_*)\delta_x^\mu$ by fixed constants.
Taking $\delta$ small proves, at the actual state, fixed bounds
on all three quantities for this pair.

Since the estimates hold through contact, the enlargement and the
previous scalar and comparison tests give
$\PP(\sigma\le h_0)\le M^{-D_*}$ whenever
$\PP(\sigma<h_0)\le1/4$, with arbitrarily large fixed $D_*$.
If the distribution function reached $1/4$ by $\log T_0$, its
first such deterministic time would contradict this implication.
Apply it once more at $\log T_0$. Thus with high probability
\begin{equation}\label{cl:fixed}
 \sup_{1\le T\le T_0}(L'+H'+U')\le C_* .
\end{equation}
The use of the same stopping time at every center was necessary
for \eqref{cl:translation} and \eqref{cl:average}. No subsequent
choice of sites is involved in \eqref{cl:fixed}.

\subsection{Continuation of the columns to \texorpdfstring{$T=Y^3$}{T = Y cubed}}

We repeat the joint stopped argument from time zero, keeping
a fixed cap larger than \eqref{cl:fixed} through $T_0$. From
$T_0$ to $Y^3$ use the barriers in \eqref{cl:three}
\begin{equation}\label{cl:barriers}
 L_b=T_0^{.24}(T/T_0)^{.04},\qquad
 H_b=T_0^{.46}(T/T_0)^{.03},\qquad
 U_b=T_0^{.93}(T/T_0)^{.08}.
\end{equation}
At $T_0$ stop if any incoming ratio exceeds $1/2$, an event
excluded with high probability by \eqref{cl:fixed}. Throughout
use the comparison stops with $d_M=Y^{-.45}, b_M=Y^{-1.3}$,
and require
\[
 \|\widetilde\nu-m\|_\infty\le Y^{.8},\qquad
 Z'\le Y^{-1/2}(\log Y)^6 .
\]
By \eqref{cl:legs}, $a_s\|\mathsf A\|_{2\to4}\lesssim_*1$,
since $L_b\le T^{.24}$ on the second interval.
Also $L_b\le Y^{.12+.2\delta}$, so \eqref{cl:smallfourth}
holds. The bracket in \eqref{cl:projection} now gives uniform
primitive maxima $O_*(Y^{-1/2}(\log Y)^{7/2})$, and the excess
drift is $O_*(Y^{-.75}(1+\log Y)^9)$ by \eqref{cl:feedback}.
The row discrepancy in the maximum argument is $O(Y^{-.2})$.
Thus even the additional factor $O(\log Y)$ in that argument
leaves the projected test strict. On the stopped interval
\eqref{cl:feedback} gives
\begin{equation}\label{cl:decay}
 \|v\|_\infty\lesssim_* Y^{-1/2}
       \big(T^{-1}(1+\log Y)^6+T^{-.54}+T^{-.02}\big).
\end{equation}
Together with \eqref{cl:smallfourth} and \eqref{cl:basic} this
gives the early envelopes in \eqref{cl:envelope}, and strictly
improves both cumulative bounds. The physical scalar primitive
again costs $O_*(\sqrt Y)$ and the drift at most
$O_*(\sqrt Y(1+\log Y)^6)$. Hence the scalar cap and the
comparison stops are strict with high probability.

For $T\ge T_0$ we use two further bounds up to first contact,
\begin{equation}\label{cl:compact}
 \begin{aligned}
 \langle f,\mathcal P^\natural f\rangle_\mu
    &\le Y^{-\delta/2}\|f\|_2^2+M^{-1/4}\|f\|_1^2,\\
 \|\mathcal Z\|&\le z_b=C_*Y^{-1/2}(1+\log Y)^6
        \big((1+H_b)/T+(1+L_b^2)/\sqrt T\big).
 \end{aligned}
\end{equation}
They may be imposed as adapted stops, including at $T_0$.
The first follows with strict slack from the comparison with
error $O_*(Y^{-.15})$. Indeed conjugate the form by
$\Gamma^{-1/2}$, use $y=1+O_*(Y^{-.15})$, and split
\eqref{cl:symbol} at $M^{-3/4}$. The high part costs
$O_*(Y^{-.15}+T_0^{-1})$ and the low coefficient is
$O((M^{-3/2}+L^{-2})/\eta)=o(M^{-1/4})$.
For the second apply \eqref{cl:feedback} with the actual column
barriers and use \eqref{cl:physical}, choosing $C_*$ large.
The preceding probability bounds used neither new assumption.

We give the injection, noise and drift estimates which close
\eqref{cl:barriers}. Put $f_x=|g_x^{\rm ph}|^2$. By
\eqref{cl:physical} the coordinate variances of $\dd w_x$ are
bounded by $C'\mathcal P^\natural f_x$. In kernel notation
$\mathcal P^\natural\le2a_s(F_0+F_1)/Y$ entrywise.
For the fourth power of the first column norm the It\^o
injection is bounded by
$C'\langle |w_x|^2,\mathcal P^\natural f_x\rangle_\mu$.
The contribution with $|w_x|^2$ twice is bounded by
$C'(Y^{-\delta/2}L_b^4+M^{-1/4}T^2Y^2)$ by \eqref{cl:compact}.
For the free contribution,
\[
 \|\mathcal P^\natural |g_x^0|^2\|_2
 \lesssim \frac{a_s}{Y}(\sqrt Y+Y L_b^2)
\]
by \eqref{fr:squared} and $\|F_1\|_{1\to2}\le L_b^2$.
Consequently the injection divided by $L_b^4$ has vanishing
integral. For the weighted column second moment the injection
is bounded by
\[
 C'\frac{a_s}{Y}\big((F_0+F_1)^2p_o^2\big)(x)
 \lesssim a_s(1+H_b^2+L_b^4).
\]
Indeed the four products in order cost
$O(Y),O(YH_b^2),O(L_b^2\sqrt Y),O(YL_b^4)$ before restoring
$a_s/Y$. Use \eqref{fr:squared} for the first and third,
$F_1p_o^2\le H_b^2$ for the second and the uniform kernel bound
$L_b^4$ on $F_1^2$ for the last. Division by $H_b^2$ again
gives a vanishing integral.

In a unit real innovation direction the column noise is
$\sqrt{a_s/Y}\,\mathsf A[b'] g_x^{\rm ph}$ up to sign, with
$\|b'\|_2\lesssim1$ by the Hilbert inverse. Split
$g_x^{\rm ph}=g_x^0+w_x$. Use $|g_x^0|\lesssim p_x$ on the
first term, and $\|b'w_x\|_{4/3}\lesssim L_b$ on the second.
By \eqref{cl:legs}, the standard deviations for the scalar
powers normalized by $L_b^4,H_b^2$ are bounded respectively by
\begin{equation}\label{cl:directional}
 \frac{C'}{\sqrt{TY}}(B_b/L_b+A_b),\qquad
 \frac{C'}{\sqrt{TY}}(U_b/H_b+B_b L_b/H_b).
\end{equation}
For $p_o\mathsf A p_x$ both square bracket rates in operator
norm are bounded by
\begin{equation}\label{cl:matrixrate}
 \frac{C'}Y\big((1+H_b^2)U_b+T^{-1}U_b^2\big).
\end{equation}
In fact let $m_x'(j)=\|p_x g_j^{\rm ph}\|_2^2
\lesssim 1+H_b^2+p_x(j)^2$ by \eqref{fr:squared}.
One bracket is dominated in positive order by
$C'(TY)^{-1}p_o\mathsf A[m_x']\mathsf A^* p_o$.
To see this, test on a vector and use the covariance bound for
$S\,\dd W$ in each output coordinate before summing the squares.
Use $\|p_o\mathsf A\|^2\lesssim TU_b$ and the double restriction
with $p_x$. The other bracket interchanges the centers.

Finally \eqref{cl:physical}, $\|g_x^{\rm ph}\|_2\lesssim\sqrt{TY}$
and \eqref{cl:legs} bound the vector and matrix drifts, divided
by their respective norm barriers, by constants times
\begin{equation}\label{cl:drifts}
 \sqrt Y\,T^{1/6}L_b^{-2/3} z_b,\qquad
 \sqrt Y\,U_b^{1/2} H_b^{-1} z_b,\qquad z_b .
\end{equation}
For the matrix use both exterior weighted Hilbert norms.
For clarity, the four terms of \eqref{cl:directional} after
removing $C'/\sqrt Y$ have the following powers of $T_0,T/T_0$,
respectively,
\[
 (-.0275,-.255),\quad (-1/150,-.14),\quad
 (-.03,-.45),\quad (-.0075,-.205).
\]
Also $H_b^2/U_b=T_0^{-.01}(T/T_0)^{-.02}$.
In the first two terms of \eqref{cl:drifts} the powers from
$L_b^2/\sqrt T$ in $z_b$ are $(-1/75,-.28)$ and $(-.015,-.41)$,
and the terms with $H_b/T$ decay faster. Thus the drift integrals
vanish, and all bracket rates for the normalized tests are
$O_*(Y^{-1}T^{-.01})$. The scalar and matrix maximal inequalities
keep their primitive maxima below $1/10$ except with probability
at most $M^{O_*(1)}\exp(-c_* Y T_0^{.01})$.
Use the fourth and second scalar powers, and for the matrix
integrate the noise divided by $U_b$. The increasing denominators
give damping in each case, costing at most twice the primitive
maximum by integration by parts. The initial fractions and the
vanishing drift and injection integrals exclude all contacts.
This proves \eqref{cl:envelope} through $s_1$ also in the
low-ratio case, with $\epsilon(s_1)\lesssim_*Y^{-5}$.

\subsection{From the common fourth bound to the first correction}

We return to the scaled units. In both energy ranges we have
$\epsilon(s_1)\le Y^{-4}$ with a strict margin. Apply
\eqref{cl:fourth} with $B=K b_+$ from \eqref{cl:envelope}.
On the new stopped prefix the added costs in \eqref{cl:integrals}
are bounded by
\[
 O_*(\Lambda Y^{-2}+\Lambda^2/\sqrt K),\qquad
 O_*(Y^{-8/3}+\Lambda K^{-2/3}),
\]
respectively, by \eqref{cl:basic}. Add twice these bounds to the
previous tolerances. Since $s_1>2\log\Lambda$ for large $M$,
\eqref{cl:inj} and $B'/B\ge-1/4$ give drift at most
$-.7X+1/16$ on the comparison event, increasing $B_*$ if needed.
The integrated bracket is $O_*(Y^{-4/3}+\Lambda K^{-1/3})$.
The scalar maximal inequality gives all primitive maxima below
$1/16$ with high probability. As $X(s_1)\le1/4$, the resulting
bound $1/4+(1/16)/.7+1/8<1/2$ prevents contact.
This proves \eqref{cl:comparison} and \eqref{cl:envelope}.
The same proof of these two estimates holds through any fixed
multiple of $\Lambda$ for which $\ell_s\le L$, or up to an
earlier deterministic time. It only uses the total trial variance
$\gamma=1/\mathfrak m$, and is unchanged for total variance
$1/M'$ with $M'$ as size parameter, $|E|\le(M')^{-.003}$ and
a torus of polynomial side between $(M')^4$ and $(M')^{C_L'}$,
provided the terminal length fits in the torus.

For $s\ge s_0/2$ the form controls the cell energy with constants
independent of $C_L,D_*$. Indeed, for fixed $C_0'$ the multiplier of
\[
 \ell_s^{-4}\sum_{d(x,z)\le C_0'\ell_s}|f_x-f_z|^2
\]
is bounded by $O(\ell_s^{-2}\min(1,\ell_s^2|\zeta|^2))$
by summing shifts. Thus this form is bounded by a constant times
$f^*\mathcal L_s f$. On a product grid of sizes comparable to
$\ell_s$ take $C_0'$ large enough to include adjacent pairs of
cells. The within-cell variance identity and Jensen's inequality
for differences of neighboring $c$-means give
\begin{equation}\label{cl:cells}
 \sum_I\sum_{x\in I}c_x|f_x-f_I|^2+
 \sum_{I\sim J}|f_I-f_J|^2\lesssim f^*\mathcal L_s f .
\end{equation}
Here each cell mass is comparable to one.

We now prove \eqref{cl:smooth}. On $[3s_0/8,s_0]$ the fourth
ratio is at most $M^{-d_0/12}$ for large $M$. Thus the drift
errors and bracket rates in \eqref{cl:analytic} are respectively
$O_*(\Lambda M^{-d_0/24})$ and $O_*(M^{-d_0/18})$.
With high probability their integrated errors, including the
martingale increments, are bounded by $M^{-d_0/48}$ on every
subinterval, by subtraction of two primitive values.
For $s\in[s_0/2,s_0]$ put $r=s-d_0\Lambda/2000$,
$\gamma'=e^{r-s}$. The solution of the deterministic equation
starting at $X_r$ is contractive by the geometric series.
The vector field $-X+X^2$ is $3$-Lipschitz on contractions, hence
for $X=Q,\mathcal P^\natural$,
\[
 \|X_s-\gamma' X_r(I-(1-\gamma')X_r)^{-1}\|
 \le M^{3d_0/2000-d_0/48}.
\]
Since $\|Q_r\|\le1/2$ by the comparison this gives the desired
analytic estimate.

Freeze $c_r$ and $\ell_r$, and put
$\mathsf P=(I+\mathcal P_r)/2$. For $0<u\le1$ frequency
splitting at $u/\ell_r$ gives
\begin{equation}\label{cl:heat}
 \|f\|_{L^2(c_r)}^2
 \lesssim (u^2+(\ell_r/L)^2)\|f\|_{L^1(c_r)}^2+
 u^{-2}\langle f,(I-\mathsf P)f\rangle_{c_r}.
\end{equation}
Indeed the low frequencies use the count from \eqref{cl:inj}
and the others use the lower bound on the form.
For $\|f\|_{L^1(c_r)}\le1$ put
$a_j=\|\mathsf P^j f\|_{L^2(c_r)}^2$. Then $a_0\lesssim\ell_r^2$
and $a_j-a_{j+1}$ dominates the Dirichlet term in \eqref{cl:heat}
at $\mathsf P^j f$ since $0\preceq\mathsf P\preceq I$.
Writing $C'$ for the constant there, choose
$u^2=\min(1,a_j/(4C'))$ when $a_j>4C'(\ell_r/L)^2$.
First norm contraction gives
$a_j-a_{j+1}\gtrsim\min(a_j,a_j^2)$. Geometric decay above one
and growth of $1/a_j$ by a fixed amount below one until reaching
the floor imply, for $j\ge C''\Lambda$,
\[
 \|\mathsf P^j\|_{L^1(c_r)\to L^2(c_r)}
 =\|\mathsf P^j\|_{L^2(c_r)\to L^\infty}
 \lesssim j^{-1/2}+\ell_r/L .
\]
Here $C''$ can be chosen using just the exponent of the length.
In the starting field coordinates the deterministic comparison is
\[
 -\frac{\gamma'}{2-\gamma'}I+
 \frac{2\gamma'}{(2-\gamma')^2}
 \sum_{j\ge1}\left(1-\frac{\gamma'}{2-\gamma'}\right)^{j-1}
                          \mathsf P^j .
\]
Removing the identity and the first $\lceil C''\Lambda\rceil$
terms costs $O(\gamma'\Lambda)$ in Hilbert norm. The nonnegative
remainder has $2\to\infty$ norm $O(\sqrt{\gamma'}+\ell_r/L)$.
Conjugate by $[\sqrt{c_r/c_s}]$ on the left and its inverse on
the right. This is an isometry on the Hilbert spaces and costs
$O((\gamma')^{-1/2})$ on the output supremum. Since
$\ell_r/\sqrt{\gamma'}=\ell_s\le L$, we obtain \eqref{cl:smooth}.
Self-adjointness gives the corresponding $1\to2$ bound. In
particular for fixed $q$ with $q d_0/4000>32$ the instantaneous
power $\mathcal P_s^q$ has bounded $1\to2$ and $2\to\infty$
norms by iterating
\[
 \|\mathcal P_s f\|_{L^2(c_s)}
 \le C'\|f\|_{L^1(c_s)}+M^{-d_0/4000}\|f\|_{L^2(c_s)}
\]
using first norm contraction
and $\|f\|_{L^2(c_s)}\lesssim\ell_s\|f\|_{L^1(c_s)}$.

For use across the first join we include on $[s_0/2,s_0]$
the martingale primitives for the scalar field (noise $u$ in
\eqref{cl:coeff}), the two matrices $Q,\mathcal P^\natural$ in
\eqref{cl:analytic} and the normalized inverse in \eqref{cl:primitive}, with
maximum tolerance $M^{-d_0/100}$. Here
$\epsilon\le M^{-d_0/9}$ and their bracket rates are
$O_*(M^{-2d_0/27}+M^{-1/2})$. The same tolerance is available
for the finitely many analytic powers in \eqref{wa:triangular}
by its local coefficient calculation, which only uses
\eqref{cl:basic}, \eqref{cl:row} and \eqref{cl:analytic}.
All these tests have high probability after any fixed polynomial
union. At $s_0$ one has $\epsilon=O(M^{-d_0/4})$ and
$\|C\|_{\mix}\lesssim\sqrt K\,M^{-d_0/24}$ by \eqref{cl:mixed}.

\subsection{A single physical matrix at all passive widths}

It remains to prove \eqref{cl:passive}. Let
$\rho=\gamma e^{-s_0}$, $\sigma^2=\gamma-\rho$. The physical
matrix $H$ at $s_0$ has diagonal of variance $\sigma^2$. In
physical units the passive inverse is
\[
 G^{(\omega)}=
 (H-E-\rho[\Re\widetilde\nu+\ii\omega\widetilde y])^{-1},
 \qquad p_{\omega,x}=\Im G^{(\omega)}_{xx}/\widetilde y_x .
\]
Its absorption is comparable to $u=\omega\rho Y$.
We use the elementary column comparison for two inverses of the
same real matrix with diagonal shifts differing by $O(u)$ and
absorptions between fixed positive multiples of $u$. The
resolvent identity and the norm bound $O(1/u)$ give comparability
of the two column lengths. Ward then gives comparability of the
imaginary diagonal entries. The same comparison allows a real
diagonal change of size $O(u)$.

Use the dyadic values $\rho_j=2^j\rho$ up to $M^{-.35}$,
including $j=0$. At each such value take total trial variance
$\gamma_j=\sigma^2+\rho_j$ and stop at remaining variance
$\rho_j$. The physical terminal matrix is exactly $H$ when we
use the same Brownian trajectory through physical time $\sigma^2$.
The size parameter $M_j=1/\gamma_j$ satisfies
$c'M^{.35}\le M_j\le M$ and $|E|\le M^{-.003}\le M_j^{-.003}$.
Its free height $Y_j\asymp\log M_j\asymp Y$ by \eqref{fr:exp}.
Use the split at $|E|/(\gamma_jY_j)=(\log M_j)^2$ separately
in each trial, allowing the two cases to differ across trials.
The index $j=0$ is the original proposal. For $j\ge1$ the endpoint
$s_j=\log(\gamma_j/\rho_j)$ lies within the interval just proved
at size $M_j$. In fact, $\sigma^2<M^{-1}$ for large $M$, so
$\gamma_j\ge2/M$ gives $s_j\le\log 2$. Otherwise $M_j>M/2$ and
\[
 s_0-s_j=\log(2^j\gamma/\gamma_j)
 \ge\log\frac{2}{1+e^{-s_0}}>d_0\log2,
\]
since $2^j/(1+(2^j-1)e^{-s_0})$ is increasing in $j$.
Thus $s_j\le d_0\log M_j$ in both cases.
We have $M_j\ge M^{1/3}$, $L\le M_j^{3C_L}$ and the warm length
at size $M_j$ is $o(L)$. Apply the field estimate
\eqref{cl:comparison} in these units, with failure power $3(D_*+2)$,
and sum over the dyadic choices. With high probability we obtain
$|\widetilde\nu^{(j)}|\lesssim Y$ and
$\Im\widetilde\nu^{(j)}\asymp Y$ everywhere for these physical
solutions. When $\rho_j\le\omega\rho\le2\rho_j$, use column
comparison with shift $\rho_j[\widetilde\nu^{(j)}]$ to obtain
$\Im G^{(\omega)}_{xx}\lesssim Y$.

For $\omega\rho>M^{-.35}$ the physical diagonal perturbation of
$A$ is at most $M^{-.4}$ with high probability by the Gaussian
tail and a polynomial union. Use column comparison with
$(A-E-\ii u)^{-1}$. For $u\ge1$ its imaginary diagonal is at most
one. For $M^{-.35}\le u\le1$ the free density bound in the proof
of Lemma~\ref{fr:root} gives $O(1+\log(1/u))=O(Y)$ after convolution
with the Poisson kernel. Indeed on $|s|\le u$ use the kernel
bound $1/u$ and integrate the logarithm, and elsewhere the density
is $O(1+\log(1/u))$. The grid error is $O(L^{-1}u^{-2})$.
This proves the diagonal estimate at every width.

Positivity now gives $\|N_\omega\|_{1\to\infty,c}\lesssim K$.
Interpolation with the Hilbert bound $1/\omega$ proves the mixed
estimate. Finally $C$ is normal and
\[
 N_\omega=\frac{\omega |C|^2}{I+(\omega^2-1)|C|^2},\qquad
 |C|^{1.02}\lesssim\sum_{j\ge0}2^{-.02j}N_{2^j}
 \quad\text{in positive order}.
\]
The scalar inequality follows by retaining the term with
$2^j$ comparable to the reciprocal spectral value of $|C|$.
Summing the diagonal bounds proves \eqref{cl:passive} and
completes the proof of Proposition~\ref{cl:out}.

\section{Successive proposals on a polynomial square}\label{wa:sec}

We continue with $|E|\le M^{-.003}$. The first correction takes
place when the fourth row moment can
still be almost as large as \(K\). We first propagate estimates with
a declining allowance for this moment. We then obtain spatial decay
on an enlarged length, bring this length down to \(\ell\), and
remove the remaining losses in the mixed norms.

Write \(J=J_0\), \(\epsilon=J/K\), \(Y_x=C e_x/\sqrt{Kc_x}\),
\(\rho_{xz}=\operatorname{dist}(x,z)/\ell_s\), and put
\[
 C_\omega=(C^{-1}-\ii(\omega-1)\Id)^{-1},\qquad
 N_\omega=\Im C_\omega,\qquad
 p_{\omega,x}=(N_\omega)_{xx}/(Kc_x)\qquad(\omega\ge1).
\]
Use \(d=d_0=10^{-10}\), \(a=10^{-8}/32\),
\(b_j=.0001/32\), \(b_f=.00005/32\), and set
\begin{equation}\label{wa:caps}
 \begin{aligned}
 A(s)&=K^{1/4}M^{-d/1000}e^{-(s-s_0)/100}+M^a,\\
 B(s)&=B_*+K M^{-d/10}e^{-(s-s_0)/4}+M^{-b_j}A(s)^4,\\
 R_s^{\rm len}&=\max(1,M^d e^{-(s-s_0)/4}),\qquad
 r_{xz}=\rho_{xz}/R_s^{\rm len}.
 \end{aligned}
\end{equation}
Here \(B_*\) is a large fixed constant. Distances to sets and
between sets are minima. We use field norms \(L^p(c)\) for
\(\mathcal P,\mathcal Q\), and the corresponding counting-vector
norms \(\|\cdot\|_{p,c}\) for \(C\) and the other resolvent matrices.
Write \(\lesssim_*\) when the constant may depend on all the fixed
parameters.

\begin{proposition}\label{wa:prop}
Fix \(D_*>0\). On an even square of side \(n\le M^{B_0+1}\) with
\(\ell_{s_w}=o(n)\), start with the successful history of
Section~\ref{cl:sec}, including the primitive tests below on
\([s_0/2,s_0]\), which have the same high probability. Divide \([s_0,s_w]\) into deterministic
stages of lengths in \([L_0,2L_0]\) for a sufficiently large fixed
\(L_0\), which may depend on \(B_0,D_*\).
At every join, including \(s_0,s_w\), allow any real symmetric
cell correction satisfying \eqref{co:metric} below in the metric
of the incoming solution. There are Borel tests of the fresh
proposal with rejection probability at most
\(M^{-D_*}\) conditional on every reached successful history.
Success implies, on the whole prefix including both sides of joins,
\begin{equation}\label{wa:ordinary}
 \begin{aligned}
 &\|\nu-m/Y\|_\infty=o(1),\quad
 \mathcal L=(1+o(1))\overline{\mathcal L}\text{ in form order},
 \quad \|Q\|\le M^{-d/10000},\quad
 \|\mathcal Q\mathbf 1\|_\infty=o(1),\\
 &J\le B,\quad B/K\le M^{-d/12},\quad
 \|\mathcal V\|\lesssim_* (1+\Lambda)\sqrt{\epsilon},\quad
 \|C\|_{\mix}\le A^2,\\
 &\sup_{\omega,x}p_{\omega,x}\lesssim1,\qquad
 \sup_\omega\|N_\omega\|_{\mix}\lesssim M^a A^2,\qquad
 \|\mathcal P f\|_{L^2(c)}
 \le C_0\|f\|_{L^1(c)}+M^{-d/10000}\|f\|_{L^2(c)}.
 \end{aligned}
\end{equation}
In particular the injection estimate \eqref{cl:inj} holds with a
fixed coefficient on the squared first norm. For some fixed \(a_*>0\)
and \(0<b<1\) we have
\begin{equation}\label{wa:spatial}
 \begin{aligned}
 &\sup_x\sum_z e^{a_*r_{xz}^b}\mathcal P_{xz}
  +\sup_{\omega,W}\|W\omega C_\omega W^{-1}\|\lesssim_*1,\qquad
 W=\exp\!\big(\pm a_* (F/(\ell_s R_s^{\rm len}))^b\big),\\
 &\sup_x\int e^{a_*r_{xz}^b}D_{xz}^2\,\dd c_z\lesssim_*1
       \qquad(s\ge31\Lambda),\\
 &\sup_I\|[e^{a_* r_{\cdot I}^b}] C1_I\|_{\mix}
       \lesssim_*1\qquad(s=s_w).
 \end{aligned}
\end{equation}
Here \(F\) runs through any fixed polynomial family of nonnegative
\(1\)-Lipschitz functions, including distances to sites, and \(I\)
through rectangles of sides at most \(\ell_s\). For any prescribed
finite list of orders \(m',v'\ge0\), the constants in
\begin{equation}\label{wa:terminal}
 \begin{aligned}
 J_{m'}&\le C_{m'}\qquad(31\Lambda\le s\le s_w),\\
 \|C\|_{\mix}+\sup_I\|[(1+\rho_{\cdot I})^{v'}]C1_I\|_{\mix}
 &\le C'_{v'}\qquad(s=s_w)
 \end{aligned}
\end{equation}
can be chosen independently of \(B_0,D_*\).
\end{proposition}

We give the proof in the following subsections. The deterministic
implication of Section~\ref{co:sec} is used only at reached endpoints.
We specify the inputs to it below. In the stochastic estimates impose
all bounds provisionally, with slack where indicated, and stop the
differentials at the first contact, including any other prescribed
stop. An integral begun on an earlier stage uses the primitive tests
on that realized history. Only the proposed increment on the current
stage is given its fresh product law. We can include the test that
each physical Brownian increment has maximum modulus at most
\(M^{-.4}\), also on the first clean stage. The maximal Gaussian
tail and a polynomial union cost \(O_*(n^2 e^{-cM^{.2}})\).
Thus the scaled Hamiltonian has norm \(M^{o(1)}\), by the installed
norm bound in Section~\ref{co:sec}, and its off-diagonal range is
\(O(\ell_s)\) since the installed corrections are supported on cells.

\subsection{Scalar estimates and smoothing across joins}

We first keep the form, analytic and fourth moment estimates and
obtain a smoothing power independent of the size of the square.
Directly from \eqref{wa:caps},
\[
 -B'/B\le1/4,\qquad B/A^4=o(1),\qquad
 B/K\le M^{-d/12},\qquad B=O(1)\quad(s\ge30\Lambda)
\]
where the last time restriction applies only to the last estimate.
The clean fourth bound gives \(J(s_0)/B(s_0)=o(1)\).
On a provisional analytic bound \(1/4\), the inverse on fields
costs \(O_*(1+\Lambda)\) in supremum norm by Markov domination
through \(O_*(\Lambda)\) powers and Hilbert contraction thereafter.
In the notation \(\dd\nu/y=u+v\,\dd s\) of Section~\ref{cl:sec},
\eqref{cl:basic} gives
\(\|v\|_\infty+\|\mathcal V\|\lesssim_*(1+\Lambda)\sqrt\epsilon\).

Apply the scalar, counting matrix and normalized inverse-form
estimates of Section~\ref{cl:sec} to each proposal. Their bracket
rates are \(O_*(\epsilon^{2/3}+\epsilon+M^{-1/2})\).
The tolerance \(M^{-d/100}\) for each stopped primitive therefore
allows every fixed polynomial union by the scalar and matrix
exponential inequalities of Sections~\ref{sec:stability} and~\ref{sec:comparison}. For the inverse
use deterministic normalizations at the next integer time or the
stage end, whichever comes first. The reference inverse on the
complement of constants increases in form order and changes by
at most a fixed factor in a unit interval. By \eqref{co:active},
an \(O(M^{-b_j})\) relative form jump costs at most this order
times the current reference inverse in either sign. Summing the
normalized errors over \(O_*(\Lambda)\) stages, the initial
\(o(1)\) relative error stays \(o(1)\). The mass error integrates
against the increasing reference inverse with relative coefficient
\(o(1)\), by the additive scalar comparison for \(\nu\). This is
the inverse comparison \eqref{cl:inverse} with jumps included.
For \(Q\), convolution of \eqref{cl:analytic} against \(e^{-(s-u)}\)
charges the quadratic term at most \(1/4\) of the running maximum.
The initial \(O(M^{-d/4000})\) bound, the primitive errors, the
drift errors and \(O_*(\Lambda M^{-b_j})\) in jumps give a strict
improvement of the claimed bound.

For smoothing, compare \(\mathcal P^\natural=\beta|G|^{\circ 2}\) in
counting space with the solution of \(\dot U=-U+U^2\) on the
last \(2d\Lambda/10000\) units. We use the corresponding tests
from \(s_0/2\) on the clean piece, where \(J/K\le M^{-d/9}\).
By \eqref{co:active} and the change of \(y\), the jumps in
\(\mathcal P^\natural\) have norm \(O(M^{-b_j})\).
The \(3\)-Lipschitz bound on contractions gives total error
\[
 O_*\big(M^{6d/10000}\Lambda
        (M^{-d/100}+M^{-b_f})\big)=o(M^{-d/10000}).
\]
With \(\gamma=M^{-2d/10000}\) the comparison operator is
\(\gamma U(\Id-(1-\gamma)U)^{-1}\) for the starting value \(U\).
The heat estimate in the proof of \eqref{cl:smooth} applies at
this starting time by the form comparison. In its lazy walk
expansion the first \(O_*(\Lambda)\) terms and the identity cost
\(O_*(\gamma\Lambda)\) on Hilbert space. The rest has
\(2\to\infty\) norm \(O(\sqrt\gamma+\ell_{\rm start}/n)\)
in the starting measure, hence \(O(1)\) after multiplication
by the square root of the mass ratio. Duality gives
\eqref{wa:ordinary}. The constant here uses only the Fourier
bounds and the form comparison. Iteration using \(L^1\)
contraction and \(\|f\|_2\lesssim\ell_{s_w}\|f\|_1\) on fields,
then duality, gives
\begin{equation}\label{wa:power}
 \|\mathcal P^q\|_{L^2(c)\to L^\infty}\le C_0
       \qquad(qd/10000>32).
\end{equation}

For the analytic row take \(u_j=\mathcal Q^j\mathbf1\).
On \([s_0/2,s_w]\) the clean and subsequent analytic estimates
give \(\|u_{j_*}\|_\infty\le M^{-1}\) for a fixed large \(j_*\)
by polynomial dimension conversion. For smaller positive \(j\),
\begin{equation}\label{wa:triangular}
 \dd u_j=j(-u_j+u_{j+1})\,\dd s+
       O_{*,j}((1+\Lambda)\epsilon^{1/3})\,\dd s+\dd N_j,\qquad
 {\rm sd}(\dd N_j)\lesssim_{*,j}\epsilon^{1/3}.
\end{equation}
Here and below standard deviations refer to coefficients per
square root of time. To verify \eqref{wa:triangular}, first
conjugate the counting equation \eqref{cl:analytic} for \(Q\) by
\([y]\), using \(\mathcal Q=[y]^{-1}Q[y]\). With the exterior
factors frozen, the drift is \(-\mathcal Q+\mathcal Q^2\) up to
absolute row sums \(O_*((1+\Lambda)\sqrt\epsilon)\).
The sum of entry standard deviations in one row is \(O_*(1)\)
by Cauchy--Schwarz on the undifferentiated and noise rows of \(C\)
in that calculation. For a bounded test \(f\), the uncentered
estimate preceding \eqref{cl:forms} gives row standard deviation at most
\[
 C_* K^{-1/2}J^{1/4}\|C\|_{2\to4,c}\|f\|_\infty
 \lesssim_*\epsilon^{1/3}\|f\|_\infty
\]
by \eqref{cl:mixed}. Differentiating the factors \(y_z/y_x\)
adds relative noise of order \(O_*(\sqrt\epsilon)\) and relative
drift of order \(O_*((1+\Lambda)\sqrt\epsilon)\) by \eqref{cl:basic}.
The cross variation with the entry noise thus has absolute row
sum \(O_*(\sqrt\epsilon)\). The same bounds therefore hold for the
moving normalization. In the product rule for \(\mathcal Q^j\),
test the inner differential of every double insertion first,
using \(|\mathcal Q|\le\mathcal P\) entrywise for all intervening
powers. Contract with the outer differential using its bounded
sum of entry standard deviations. Each such contraction costs
\(O_*(\epsilon^{1/3})\) per row. The main drift is
\(j(-u_j+u_{j+1})\), as claimed.
At a join both \(\mathcal P,\mathcal Q\) change by
\(O(M^{-b_j})\) in absolute row sums by Cauchy--Schwarz on
the normalized column differences of \eqref{co:weighted} and
the mass change. Thus \(u_j\) changes by \(O_j(M^{-b_j})\).
Use primitive tolerance \(M^{-d/100}\) also on the last clean
half. Solving the finite triangular system from \(s_0/2\),
the initial contribution is bounded by a fixed polynomial in
elapsed time times its negative exponential. This proves the
assertion on \(u_1\) already at \(s_0\).

Finally set \(X_x=\|Y_x\|_{4,c}^4/B\). In \eqref{eq-A11-11-428} with
multiplier one and exponent two the two errors are bounded by
\(O_*((1+\Lambda)(B/K)^{1/3})\) and \(O((B/K)^{1/6})\) as in
Section~\ref{cl:sec}. Apply \eqref{cl:inj} to \(D_{\cdot x}\)
of first norm one, with coefficient below \(1/120\) on its
squared second norm. Increasing \(B_*\), \eqref{eq-A11-11-429} gives
\[
 {\rm drift}(X_x)\le-.7X_x+1/16,\qquad
 {\rm sd}(X_x)\lesssim_*(B/K)^{1/6}.
\]
Here \(B_*\) uses only the low Fourier constant, since
\(\ell_s/n\le1\). Use tolerance \(M^{-d/200}\) on each
primitive. The change in \(X_x^{1/4}\) at a join is at most
\(O_*(M^{-b_j})(1+A/B^{1/4})=O_*(M^{-3b_j/4})\).
Together these errors sum to \(o(1)\), giving a strict margin.
We use the unweighted estimates of \eqref{cl:mixed},
\begin{equation}\label{wa:scalar}
 \|C\|_{2\to4,c}\lesssim K^{1/4}\epsilon^{1/12},
 \qquad \|C\|_{\mix}\lesssim K^{1/2}\epsilon^{1/6}.
\end{equation}

\subsection{Passive diagonals}

We need a uniform diagonal bound to test the passive mixed norm.
Use fixed dyadic \(v'>0\) from below \(\beta_{s_w}\) to a sufficiently
large polynomial, and \(\omega=1+v'/\beta\). Since
\(C^{-1}=L-\ii I\) with \(L\) real symmetric,
\(N_\omega=\omega(L^2+\omega^2)^{-1}\) and \(N_\omega/\omega\)
decreases in positive order. Include \(\omega=1\), interpolate
between grid points at cost two, and use \(N_\omega\preceq I/\omega\)
beyond the grid. We provisionally bound \(p_{\omega,x}\) by a fixed
large constant.

First,
\[
 \|C_\omega\|_{2\to4,c}\lesssim_*
 K^{1/4}\min(\epsilon^{1/12},\omega^{-3/4}).
\]
Use \eqref{wa:scalar} and the spectral factorization through \(C\),
or interpolate the Hilbert contraction \(1/\omega\) with the
\(2\to\infty,c\) bound \(O_*(\sqrt{K/\omega})\) from the diagonal.
In \(C_b-C_l=\ii(b-l)C_l C_b\) for \(l\le b\le2l\), put weight
\(.8\) on the second estimate and use
\(\|C_b e_x\|_2^2/(Kc_x)=p_{b,x}/b\). Each step in normalized
fourth column norm costs
\(O_*(K^{1/4}\epsilon^{1/60}l^{-.1})\).
Dyadic summation from width one gives the same bound without
\(l^{-.1}\).

Use \(G_{v'}=(G^{-1}-\ii v'[y])^{-1}\) and \eqref{eq-B9-9-350}.
The innovation there is \(Z-u-\ii(\omega-1)\Im u\).
Writing \(z_x=(G_{v'}(x,x)-\nu_x)/y_x\), one has
\[
 \|z\|_\infty\le(\omega-1)\sqrt{\max_x p_{\omega,x}/\omega},
 \qquad
 \|V_\omega-[z]\|/\omega\lesssim_*(1+\Lambda)\sqrt\epsilon
\]
for the drift insertion. Indeed in the cross contractions of
\eqref{eq-B9-9-351} the density of \(\mathcal Q\mathcal S\) has row
and column second norms \(O(\sqrt J)\), giving
\(O_*(\omega\sqrt{\epsilon/\omega})\) by Schur. The double
response costs \(O_*(\omega\epsilon)\) by the relative field
variance and \(\|C_\omega\|\le1/\omega\). The bare diagonal noise
variance after division by \(y_x\) is \(O_*(\epsilon^{1/15})\)
by the fourth column bound. The response variance is
\(O_*(\epsilon)\) by the two column lengths.

Start at the first time \(s'\ge s_0\) with \(\omega\ge2\).
Below that width \(p_{\omega,x}\le\omega\). Write
\(F=\max_x(p_{\omega,x}+.01)\). Then \(F(s')\lesssim1\)
by \eqref{cl:passive} or \(\omega(s')=2\), and
\(F(s')/\omega(s')\le.86\), since
\[
 (N_1^2)_{xx}/(Kc_x)=(1-\Re(\mathcal Q\mathbf1)_x)/2\ge.2,\qquad
 N_2/2=N_1(I+3N_1)^{-1}\preceq N_1-\tfrac34 N_1^2 .
\]
The logarithm of \(p_{\omega,x}+.01\) is
\(\log(\Im G_{v'}(x,x)+.01 y_x)-\log y_x\).
Discarding the nonpositive correction to the first log gives upper
drift \((\omega-1)\omega^{-3/2}\sqrt F+O_*((1+\Lambda)\sqrt\epsilon)\).
The bracket rate \(O_*(\epsilon^{1/15})\) permits tolerance
\(M^{-d/1000}\). By \eqref{co:passive} each upward log increment
at a join is \(O_*(M^{-b_j})\). Thus, as in \eqref{eq-B9-9-354},
\[
 F(s)\le F(s')e^{o(1)}D(s),\qquad
 D(s)=\exp\!\int_{s'}^s(\omega-1)\omega^{-3/2}\sqrt F\,\dd u .
\]
Since \(\omega'=\omega-1\), integration of the derivative of
\(D^{-1/2}\) gives \(D^{-1/2}\ge1-e^{o(1)}\sqrt{.86}\).
This closes the provisional bound.

\subsection{Mixed norms with a fixed imaginary shift}

We show that a violation of either mixed bound on a fresh stage
forces a large scalar martingale in a finite family fixed at its
start \(i\). Freeze \(R_i,c^0=c_i\), put \(D_s=R_i R_s^{-1}\)
and use
\[
 C^v=R_s(G^{-1}-\ii v I)^{-1}R_s,\qquad F_s^v=D_s C^v D_s .
\]
Here \(v\) denotes the fixed scalar shift. Test
\(F_s^0\) itself with scale \(U=A(i)^2\), and \(\Im F_s^v\)
for a grid shift \(v>0\) with scale \(U=M^a A(i)^2\).
For \(\omega=1+v/\beta_s\) we have
\begin{equation}\label{wa:fixed}
 C^v=(I-\ii(\omega-1)C_\omega([1/y]-I))^{-1} C_\omega,\qquad
 \Im C^v=(1+o(1))N_\omega
\end{equation}
in positive order. The left factor is \(I+o(1)\) in norm, and
the absorption \(I+(\omega-1)[1/y]\) in the Ward identity lies
between \((1\pm o(1))\omega I\). Thus both orientations have
column length \(O(\sqrt{Kc_x/\omega})\) and
\[
 \|C^v\|_{2\to4,c}\lesssim_*\sqrt{U/\omega},\qquad
 \|C^v\|_{\mix}\lesssim_*(1+\Lambda)U .
\]
For the first estimate use Ward with the provisional positive
mixed cap, which bounds quadratic forms on the \(4/3,c\) ball.
For the second telescope dyadically as above, at cost \(O_*(U)\)
per step by the first estimate and its dual, then change the
absorption at cost \(o(U)\) by the resolvent identity.

For \(\omega(i)<M^{a/2}\) and \(v>0\), \(N_\omega\preceq\omega N_1\)
and the active bound suffice throughout this fixed stage.
At larger widths if \(K/U^2<M^{a/4}\), interpolation of the
Hilbert and \(1,c\to\infty,c\) bounds gives
\(\|N_\omega\|_{\mix}\lesssim\sqrt{K/\omega}=o(U)\).
Otherwise \(K/U^2\ge M^{a/4}\), and in the active case
\(K/U^2\gtrsim M^{d/250}\).

In the remaining cases the exact differential is
\[
 \dd F^v=-D_s C^v[\xi] C^v D_s+
       D_s C^v V^v C^v D_s\,\dd s,\qquad
 \|V^v\|/\omega\lesssim_*(1+\Lambda)\sqrt\epsilon+
          \mathbf1_{v>0}\omega^{-1/2}.
\]
Indeed \eqref{eq-B9-9-350} now uses the original \(u\) and field drift
with no differentiated absorption. The bare contraction difference
costs \(O((\omega-1)/\sqrt\omega)\) by the column lengths. The
integrated drift is \(o(U)\) in mixed norm and \(o(\sqrt U)\)
from \(4/3,c^0\) to \(2\). The martingale \(\mathscr M\) of
the tested quantity therefore has bounds \(O_*(U)\),
\(O_*(\sqrt U)\) in these two norms by subtraction. Also for
nonnegative fields
\begin{equation}\label{wa:hs}
 \|[\sqrt f]\mathscr M[\sqrt g]\|_{\HS}^2
 \lesssim_* K\|f\|_{L^2(c^0)}\|g\|_{L^2(c^0)} .
\end{equation}
For the endpoint matrices use the row and column squared lengths
\(O_*(Kc_x^0)\) and balance \(2f_xg_z\le f_x^2+g_z^2\) by
rescaling. For the drift use Schatten H\"older and
\(H_v=\Im C^v\). Indeed \(C^v(C^v)^*\preceq C_0 H_v/\omega\),
so
\[
 \|[\sqrt f]C^v\|_{\mathfrak S_4}^4
 \lesssim\omega^{-2}\sum_x f_x^2(H_v^2)_{xx}
 \lesssim K\omega^{-3}\|f\|_{L^2(c)}^2 .
\]
The transposed estimate, the bounded frozen factors and the
insertion bound give \eqref{wa:hs}.

Suppose \(\|\mathscr M\|_{\mix}>U/40\) at a reached time.
Splitting real and imaginary parts gives two real unit-ball
arguments detecting at least \(c_* U\). Delete densities
\(w_z=|x_z|/\sqrt{c_z^0}\le\delta_0 U^{3/2}\) in each argument.
The deleted second norm is at most \(\delta_0^{1/3}\sqrt U\),
so the previous \(4/3\to2\) estimate retains half the detection
for fixed small \(\delta_0\).
For each retained coordinate choose the dyadic \(h_z\) in
\([w_z^{-1/3},2w_z^{-1/3})\). Draw
\(\sgn(x_z)h_z e_z/\sqrt{c_z^0}\) with probability
\(c_z^0 w_z/h_z\) and zero otherwise. The mean is \(x\), now
denoting the truncated vector, and the second moment matrix is
\([g_x]\) with \(g_x=w h\) on its support. Thus
\(\|g_x\|_2\le2,\ \|g_x\|_1\lesssim_*U^{-1}\) in \(c^0\).
These labels form a polynomial dictionary by the polynomial
minimum mass and the density cutoff.

Let \(X,Y'\) be independent averages of
\(m=\lfloor K U^{-2}M^{-\xi_0}\rfloor\) draws for the two arguments,
\(\xi_0=\min(a,d/10000)/100\). Holding the path fixed, their
bilinear mean square error is \(O_*(U^2/m+K/m^2)=o(U^2)\).
The linear errors use \(\sum g_x|z|^2\le\|g_x\|_2\|z\|_{4,c^0}^2\),
and the product uses \eqref{wa:hs}. For the bracket at each earlier
time on this same path write
\[
 f_x=\frac{\E_{\rm draw}|C^v D_s X|^2}{c_s}
 \le\frac{|C^v D_s x|^2}{c_s}
       +C_*\frac K m\,\mathcal P^v g_x,\qquad
 \mathcal P^v_{zw}=\frac{|C^v_{zw}|^2}{Kc_z}.
\]
The first term has \(L^2(c_s)\) norm \(O_*((1+\Lambda)^2 U^2)\).
In the active case \eqref{wa:ordinary} gives
\(\|\mathcal P g_x\|_2\lesssim_* U^{-1}+M^{-d/10000}\).
In the passive case reversibility and row sums \(O(1/\omega)\)
give \(O_*(M^{-a/2})\). All three terms still vanish when
multiplied by \(M^{\xi_0}\). Since \(\xi\) has covariance
dominated by \(C_0[1/(Kc)]\), independence gives mean bracket
rate at most \(C_*K^{-1}\langle f_x,f_y\rangle_c
\lesssim_*K^{-1}(1+\Lambda)^4 U^4\).
There is consequently a pair detecting a fixed fraction of \(U\)
with integrated bracket bounded by this order, using Chebyshev's
and Markov's inequalities. Testing each fixed pair by the scalar
maximal inequality at that bracket threshold costs in total
\[
 C_*\exp\{C_*m\Lambda-c_* K U^{-2}(1+\Lambda)^{-4}\}.
\]
This is smaller than any prescribed inverse power. Only the
existence of a pair was deduced from the realized path.

The initial active ratio tends to zero by \eqref{wa:scalar} and
\eqref{cl:envelope}, and the passive ratio is
\(O(M^{2d/1000-a})=o(1)\). Impose ratio one on the active and
grid positive tests. From incoming ratio \(1/2\) the bound at
elapsed time \(s-i\) is at most
\[
 (1+o(1))e^{-(1/2-.02)(s-i)}(1/2+1/40+o(1))
\]
by \eqref{wa:fixed} and the identity
\(D_s(c_s/c_i)^{1/4}=e^{(s-i)/4}I\) of \eqref{eq-B9-9-357}.
This gives strict margin below \(1/2\) after one unit, allowing
the next correction by \eqref{co:weighted} and \eqref{co:passive}.
The off-grid factor two is used only in coefficient bounds.

\subsection{Displacement before the fourth moment becomes bounded}

We need low displacement constants independent of \(B_0,D_*\).
Set \(m_0=400\) and
\[
 V_j(x)=\sum_z(\mathcal P^j)_{xz}r_{xz}^{m_0},\qquad
 X_j=V_j/(j^2K_0).
\]
We claim that for fixed \(n_0,K_0\) chosen in this order,
\(\sup_x V_1(x)\le K_0\) implies \(\sup_x X_{n_0}(x)\le1/16\).
The use of \eqref{wa:power} here permits the first row to have
large second norm.

Two consequences of the form comparison are useful. A cutoff
on a square of side \(u\ell\), \(u\ge1\), supported on a fixed
dilate with Lipschitz constant \(O((u\ell)^{-1})\), has bounded
energy by the upper Fourier bound
\(C\ell^2|\xi|^2\) for \(\overline{\mathcal L}/c_s^\circ\)
and summing squared nearest-neighbor differences. Also the
entrywise restriction of \(\mathcal P\) to \(\rho\ge U\) has
Hilbert norm \(O(U^{-2})+o(1)\) for \(U\ge1\). Indeed the
counting matrix differs by \(o(1)\) in norm from the free
comparison transition. The latter has bounded second displacement
in \(\rho\) units by its geometric mixture of independent symmetric
steps with mean step count \(e^s\) and lifted step variance
\(O(1/(Y\eta^2))\). Split ties at half periods symmetrically.
Multiply the difference entrywise by \(1-\chi((x-z)/(U\ell))\),
where \(\chi\) is smooth, one on the half cube and zero outside
the unit cube. For \(U\ell\le n/2\) the periodic Fourier coefficients
of the cutoff are bounded by
\(C(U\ell/n)^2(1+U\ell|j|/n)^{-4}\), so the multiplier is bounded
by summing unitary conjugations. The free tail costs \(O(U^{-2})\)
by Schur, and positivity covers the sharp cutoff. For larger radii
the restricted matrix vanishes.

Consider \(n_0\) steps from \(x\), measuring jumps in \(r\) units.
If at most one jump after the first \(q\) exceeds the largest jump
divided by \(n_0\), the contribution to \(V_{n_0}\) is at most
\((q+2)^{m_0}n_0 K_0\). Choose \(n_0\) large enough that this
is at most \(n_0^2 K_0/64\). The contribution when the maximum is
below \(tK_0^{1/m_0}\) is at most \((n_0t)^{m_0}K_0\).
For dyadic bins \([U,2U)\) above \(T K_0^{1/m_0}\) of the
remaining paths, two prescribed large jumps have probability
\(O_{n_0}((K_0/U^{m_0})^2)\) by successive conditioning. Their
total contribution is \(O_{n_0}(T^{-m_0}K_0)\). Fix \(t\) small
and \(T\) large so each of these two costs fits the same allowance.

In each remaining bin restrict two designated jumps after step
\(q\) to the ball of radius \(2n_0 U\) about \(x\) and to lengths
at least \(U/n_0\). Denote this restricted kernel by \(D'\).
We have \(\|D'\mathbf1\|_2\le C_{n_0}\). Indeed cover the ball
by \(O_{n_0}(1)\) squares of side \(U/(10n_0)\) in \(r\) units.
Use cutoffs equal to one on a square and vanishing outside its
triple. Their energies bound the total restricted mass, and
\(D'\mathbf1\le1\), as in \eqref{eq-B7-7-298}. Their physical scales
include the factor \(R_s^{\rm len}\ge1\). Also
\(\|D'\|_{2\to2}\le O_{n_0}(U^{-2})+o(1)\).
The initial \(q\) steps give density of second norm at most
\(C_0\) by \eqref{wa:power}, and intermediate transitions
contract. Thus the probability of these jumps is at most
\(C_0\|D'\|\|D'\mathbf1\|_2\). There are boundedly many bins
and choices, with \((2n_0U)^{m_0}=O_{t,T,n_0}(K_0)\).
Taking \(K_0\) large proves the claim.

Impose \(X_j\le1\) for \(1\le j<n_0\) together with the
exponential row tests below. The latter give bounded moments
of every fixed order in \(r\) units with constants allowed to
depend on the smallest rate. With
\(\lambda_r=\partial_s\log(\ell_s R_s^{\rm len})\ge1/4\),
the product rule gives
\begin{equation}\label{wa:displacement}
 \dd V_j=\big(-(j+m_0\lambda_r)V_j+jV_{j+1}+o(1)\big)\,\dd s+\dd M_j,
 \qquad {\rm sd}(\dd M_j)\le M^{-d/10000}.
\end{equation}
Apply \eqref{eq-A11-11-422} and \eqref{eq-B7-7-302} at order
\(400\) in \(r\) units. The single-insertion drift error is
\(O_*((1+\Lambda)\sqrt\epsilon)\) by placing the weight on the
undifferentiated row. The sum of weighted entry standard deviations
is \(O_*(1)\). Tested against a field bounded by
\((1+r_{x\cdot})^{400}\), the noise in row \(x\) has standard deviation
\[
 O_*\big(\|C\|_{2\to4,c}J^{1/4}/\sqrt K+\sqrt\epsilon\big)
   =O_*(\epsilon^{1/3})
\]
by \eqref{wa:scalar}. The fixed intervening powers preserve the
polynomial bound up to constants by the triangle inequality and
the stopped row moments. For each double insertion apply this
last estimate to the inner differential and sum the weighted
entry standard deviations on the outer one. Thus the full drift
error is \(O_*((1+\Lambda)\sqrt\epsilon+\epsilon^{1/3})=o(1)\).
Since \(\epsilon\le M^{-d/12}\), the directional estimate gives
the claimed noise bound as well.

In the normalized system the adjacent coefficient is
\(j+2+1/j\) and the damping at least \(j+100\). Starting below
\(1/4\), comparison with \(1/8+e^{-u}/8+.01\) at elapsed time
\(u\) excludes contact and gives ratios below \(1/5\) at the end.
Indeed subtract the martingale primitives, requiring their maxima
to be \(o(1)\) by a small inverse power tolerance in
\eqref{wa:displacement}. At first contact the derivative is then
strictly smaller than that of this barrier, also for the final
row by \(X_{n_0}\le1/16\). The weighted Euclidean column change
at a join gives \(o(1)\) in row total variation weighted by
\((1+r)^{400}\) by Cauchy--Schwarz. Telescoping the fixed powers
restores the incoming ratios.

\subsection{Exponential row tests}

To initialize all spatial estimates use the unperturbed nearest-neighbor
hopping at \(s_0\), before the first correction. Conjugating by
\(\exp(c\beta_{s_0}\operatorname{dist}(x,\cdot)/Y)\) changes the scaled
Hamiltonian by \(O(c\beta_{s_0})\). Thus
\[
 |G_{xz}|\lesssim\beta_{s_0}^{-1}
 \exp(-c\beta_{s_0}\operatorname{dist}(x,z)/Y),\qquad
 \ell_{s_0}M^d\beta_{s_0}/Y=M^{d/2}/\sqrt Y.
\]
Outside \(r\le M^{-d/4}\) this pays every polynomial prefactor
and every fixed stretched exponential below. Inside use unit
mass, hence all initial \(X_j=o(1)\). For the conjugations of
\(\omega C_\omega\) use the regularized exponent
\(\pm a_*((1+F/(\ell M^d))^b-1)\). The normalized inverse
changes by \(O(a_*Y/(\beta\ell M^d))=o(1)\). Removing the
regularization costs at most \(e^{2a_*}\).

On each stage increase \(\zeta\) from a fixed \(\zeta_->0\)
at logarithmic rate \(1/16\) until it reaches one, then keep it
constant. For this subsection write
\[
 h(r)=\exp((\delta\zeta r)^b),\quad
 w(r)=(\delta\zeta r)^{400}h(r)^\tau,\quad \sigma=3^b-1.
\]
The order of choices is \(\tau\) small, \(b\) sufficiently small
with \(\sigma<\min(.01,\tau/10)\), then \(\delta\) small.
The logarithmic decline of \(\delta\zeta r\) is at least \(3/16\).
Use the simultaneous tests
\begin{equation}\label{wa:high}
 Z_h=\frac{\sum_{x,z} h(r_{xz})^2|C_{xz}|^2}{n^2\beta}
       \le M^{D_*+4},\qquad
 \sup_x\sum_z w(r_{xz})^2\mathcal P_{xz}\le1 .
\end{equation}
At the first stage start \(j_0\ge30\Lambda\) add
\begin{equation}\label{wa:decline}
 \sup_x\int w(r_{xz})^4 D_{xz}^2\,\dd c_z\le B_4(s),\qquad
 B_4(s)=1+M^{.01}e^{-(s-j_0)} .
\end{equation}

We first bound the stopped expectation of \(Z_h\). For the length
\(l\) of one step, splitting at \(\delta\zeta l=1\) and then using
Cauchy--Schwarz and \(V_1\) gives
\[
 \sup_x\E_x h(l)^{2\sigma}\le3,\qquad
 \sup_x\E_x l h(l)^{2\tau\sigma}\le C_0 .
\]
For up to three lengths, subadditivity with the largest length
first bounds \(h\) of the sum by \(h\) of the largest times
\(h^\sigma\) on the other factors. Indeed adding \(l\le u\)
costs at most \((2^b-1)(\delta\zeta l)^b\) in the exponent.
In stationarity the two-step sum with \(h^2\) therefore costs
at most \(6Z_h\), by reversing the steps when the second is
larger.

Write \(\|T\|_h^2=\sum h(r_{xz})^2|T_{xz}|^2\).
Choose \(C'\) depending on the polynomial exponents so that
\(\|C\|_h\le M^{C'}\) on \eqref{wa:high}. We claim
\begin{equation}\label{wa:shells}
 \|C\mathcal V C\|_h
 \lesssim_* (1+\Lambda)^5\sqrt\epsilon\,
 M^{3(B_0+1)b+2C'\sigma}\|C\|_h=o(\|C\|_h).
\end{equation}
Split \(C\) into shells \(C_l\) on \(l\le\log h<l+1\).
Each restriction costs \(O((1+\log n)^2)\) in Hilbert operator
norm since max-distance shells are differences of cyclic rectangles
and normalized interval Fourier coefficients at centered frequency
\(k\) are \(O(1/(1+|k|))\). Interpolating with
\(e^l\|C_l\|_{\HS}\le\|C\|_h\) gives
\(e^{\sigma l}\|C_l\|\lesssim_*(1+\Lambda)^2 M^{C'\sigma}\).
The squared row and column lengths of \(e^{\sigma l}C_l\)
are bounded at \(x\) by \(3Kc_x\). For each product of shells
place the full exponential on a maximal shell in Hilbert--Schmidt
norm, using the preceding length inequality on the support of
the product. The diagonal insertion costs
\(O_*((1+\Lambda)\sqrt\epsilon)\). For a maximal exterior
shell, the contracted middle insertion of \eqref{cl:coeff}
costs \(O_*(\sqrt\epsilon)\) by the same row Schur bound as
in \eqref{eq-A11-11-421}, using the weighted row lengths. For a maximal
middle shell \(T\) and weighted smaller shell \(S\), rowwise
Cauchy--Schwarz gives
\[
 \|\E_s([u]T[Z]S)\|_{\HS}^2
 \lesssim\epsilon\,\E_s\|T[Z]S\|_{\HS}^2
 \lesssim\epsilon\|T\|_{\HS}^2 .
\]
Transpose for the reverse order. The double \(u\) contraction
multiplies the entries by \(O(\epsilon)\).
There are at most \(O_*(M^{3(B_0+1)b})\) triples. Choose
\(3(B_0+1)b+2C'\sigma<d/10000\) to obtain \eqref{wa:shells}.

The internal noise square now costs \(O(Z_h)\) by the two-step
bound. A differentiated exterior leg has relative variance
\(O(\epsilon)\), so its pairings with the internal noise
cost \(O(\sqrt\epsilon Z_h)\) by Cauchy--Schwarz, including
the mixed drift by moving the leg onto the undifferentiated
factor in the pairing. The remaining field drifts cost
\(O_*((1+\Lambda)\sqrt\epsilon Z_h)\). Thus the upper drift
is \(C_* Z_h\) minus the same average defining \(Z_h\) with extra
factor \((3b/8)\log h\). On \(\log h\ge 8C_* /(3b)\) this
absorbs the positive part and on the complement unit row mass
bounds it by a fixed constant. Starting at \(Z_h=O_*(1)\), the
probability of contact before any other stop is
\(O_*((1+2L_0)M^{-D_*-4})\).

For the remaining row tests the positive injection comes from two
successive jumps. For \(u\ge l\),
\[
 w(u+l)^2\le h(l)^{2\tau\sigma}
 \big(w(u)^2+C_{400}\delta\zeta l(1+w(u)^2)\big)
\]
by the polynomial ratio bound and
\(w(u)^2/u\lesssim\delta\zeta(1+w(u)^2)\).
For the second test in \eqref{wa:high} condition on the first
jump, exchanging the roles in this inequality if the second is
longer. The two leading terms cost at most six by the one-step
bounds, and the remainder is \(O(\delta)\). For \eqref{wa:decline}
put \(f=D_{x\cdot}\). On the shorter second jump apply Schur
to the kernels \(h(l)^{2\tau\sigma}\mathcal P\) and
\(l h(l)^{2\tau\sigma}\mathcal P\) with
\(\|w^2 f\|_2\le\sqrt{B_4}\), \(\|f\|_2\le\sqrt{C_J}\),
where \(J\le C_J\) since \(30\Lambda\). On the longer second
jump apply Minkowski with the corresponding row bounds at the
intermediate sites. This gives
\(\|w^2\mathcal P f\|_2\le(6+O(\delta))\sqrt{B_4}\).
Take \(\delta\) small so both injection bounds have coefficient
at most eight.

We verify the error hypotheses of \eqref{eq-A11-11-428} at both exponents.
Without weight, at exponent one the drift and noise correction
cost \(O_*((1+\Lambda)\sqrt\epsilon)\) by contraction. The
directional error is bounded by
\(C_0\|C\|_{4/3,c\to2}J^{1/4}/\sqrt K=O(\epsilon^{1/3})\).
At exponent two with \(J=O(1)\) the corresponding costs are
\(O_*((1+\Lambda)K^{-1/3})\) and \(O(K^{-1/6})\) by
\eqref{wa:scalar}. With full weight \(h\) all costs, including
the fourth power of the weighted column norm, are bounded by
\(O_*(M^{C''})\) for a fixed \(C''\) independent of the weight
parameters. Indeed \eqref{wa:high} bounds each weighted entry,
the density of \(\mathcal S^2-I\) is polynomial by the minimum
mass and the Hilbert gap, and the contracted insertion in
\eqref{eq-A11-11-420} contains a factor \(C\) in each off-diagonal entry.
Use submultiplicativity on the products and sum over the
polynomial square. Since \(w\lesssim_* h^{2\tau}\), H\"older
with \(2\tau(C''+1)<d/50000\) leaves an inverse power in both
errors. At \(j_0\) the same interpolation with \(J\le C_J\)
starts the fourth test at cost at most \(M^{.005}\) before
division by \(B_4\).

For the normalized tests \(X\) the upper drifts from \eqref{eq-A11-11-429}
are therefore \(-150X+8+o(1)\) and \(-299X+48+o(1)\),
respectively, with inverse-power standard deviations. The second
uses \(-B_4'/B_4\le1\). Starting below \(1/4\), scalar maximal
inequalities exclude contact with every prescribed polynomial
margin in probability. Since \(j_0\le30\Lambda+2L_0\),
\(B_4\le2\) after \(31\Lambda\). This gives the row estimates
in \eqref{wa:spatial} at a smaller fixed rate.

\subsection{Conjugation at all widths}

We next prove the Hilbert bound in \eqref{wa:spatial} using
only the first row test and the unweighted estimates. The small
saving available in \eqref{wa:scalar} requires adjusting the
trace order in Section~\ref{ch-B8}. Put
\[
 \theta=d/10^6,\qquad \chi=d/10^8,\qquad
 p_0=\lceil M^{\chi/10}\rceil .
\]
We record the precise version needed. For a Hermitian dilation \(Z'\)
on an interval of length at most two, suppose
\[
 \dd Z'=Z'\,\dd B'\,Z'+Z'J'Z'\,\dd s ,
 \qquad \mathfrak n(u)^4=\sum_v |u_v|^4/w_{x(v)}
\]
where \(\dd B'\) acts on disjoint coordinate pairs over \(x\) by
conjugate entries, with real and imaginary covariance dominated
by \(C_0[1/w_x]\) repeated twice. The masses \(w_x>0\) are frozen.
Assume
\begin{equation}\label{wa:trace}
 \|Z'e_v\|^2\le K_1 w_{x(v)},\quad
 \mathfrak n(Z'e_v)\lesssim_*M^{-\chi}\sqrt{w_{x(v)}},\quad
 \mathfrak n(Z'u)\lesssim_* M^{-\chi}\|u\|_2 .
\end{equation}
From initial norm at most \(L_1\) we may impose the bound
\(R'(s)=4L_1 e^{H_0(s-i)}\) on \(\|Z'\|\) with failure smaller
than any fixed inverse polynomial, provided \(R'\|J'\|\le1\).
Here \(H_0\) depends only on \(K_1,C_0\).

Apply Section~\ref{ch-B8} with paired noise, order \(p_0\)
and gain \(M^{-\chi}\) from \eqref{wa:trace}. In polynomial
dimension \(n'\) one has
\[
 (1+\log(en'))^3=o(p_0),\qquad
 p_0 M^{-2\chi}\sqrt{1+\log M}=o(1).
\]
The ratio standard deviations are \(O_*(p_0 M^{-2\chi})\),
so the primitive tolerance \(1/16\) permits every fixed polynomial
union.

Divide each stage into intervals of lengths between one and two.
At the start \(i\) of one such interval freeze
\[
 W=W_i(a'),\qquad W_s(a')=\exp\!\left(
  \pm a'\zeta(s)^b(F/(\ell_s R_s^{\rm len}))^b\right).
\]
On the interval the moving exponent is at most
\(e^{-3b(s-i)/16}\) times the frozen one in absolute value.
The frozen ratios are bounded by
\(\exp(Ca'(\zeta(s)r)^b)\) by the Lipschitz condition. For a
sufficiently small fixed active rate \(a_{\rm ac}\) and
\(0\le a'\le a_{\rm ac}\), the matrix \(T=W C W^{-1}\)
satisfies in both signs
\begin{equation}\label{wa:active}
 \|T e_x\|\lesssim\sqrt{Kc_x},\qquad
 \|T\|_{2\to4,c}+
 \sup_x\frac{\|T e_x\|_{4,c}}{\sqrt{Kc_x}}
 \le K^{1/4}M^{-d/50000}.
\end{equation}
The Euclidean estimate at a larger rate follows by
\eqref{wa:high}. There the quantities on the right-hand test
have crude polynomial bounds by the minimum mass and summing
squared row norms. At rate zero they are
\(O(K^{1/4}M^{-d/24000})\) by \eqref{wa:scalar} and \(J\le B\).
Interpolate at a small fixed fraction on the larger rate,
using that imaginary powers are isometries. The rate comparison
uses no lower bound on \(\zeta_-\).

Dilate \(W R_i G_s R_i W^{-1}\) with \(w_x=Kc_x(i)\).
The lower left insertion in \eqref{eq-B8-8-328} has noise
\(-D_0[\xi]D_0\), \(D_0=R_sR_i^{-1}\), and drift
\(D_0 W\mathcal V W^{-1} D_0\). The paired covariance hypothesis
follows from \(D_0^4/(Kc_s)=(\beta_s/\beta_i)/(Kc_i)\) entrywise.
The conjugated drift costs \(O_*((1+\Lambda)\sqrt\epsilon)\)
by Schur on \eqref{eq-A11-11-420} with the full weight on \(C\), using
\eqref{wa:active} and the row and column second norms
\(O(\sqrt J)\) of the response density. The other assumptions
of \eqref{wa:trace} follow from \eqref{wa:active} in the two
orientations. Interpolating the output with the unweighted
contraction gives \((C_0 L_1)^{e^{-3b(s-i)/16}}\) at the moving
rate, where \(C_0\) is independent of \(L_1\). Choose \(L_1\)
large so this is at most \(L_1/2\) after one unit.

For passive widths on the dyadic grid use rate \(a_{\rm p}\)
if \(\omega_i=1+v/\beta_i\le M^\theta\), and \(a_{\rm p}/10\)
otherwise, frozen on the same intervals. At subsequent starts
the rate index can only increase. On every fixed bounded width
range the conjugated norm of \(\omega C_\omega\) is at most two
after decreasing \(a_{\rm p}\). Indeed, as in \eqref{eq-B11-11-417},
Cauchy's estimate on the conjugation strip gives norm change
\(O_*(a_{\rm p}/a_{\rm ac})\) for \(C\), and
\(\|(I-\ii(\omega-1)C)^{-1}\|\le1\).
This also holds at ten times the passive rate by taking it
sufficiently small.

On the remaining grid paths impose provisional cap \(L_2\) on
\(\|W\omega C_\omega W^{-1}\|\) in both signs. If the conjugation
by \(W^{10}\) at \(1\le t'\le\omega\) has this cap, then
\begin{equation}\label{wa:tworates}
 \|W C_\omega W^{-1}e_x\|
       \le C_* (t')^{-.45}\sqrt{Kc_x}.
\end{equation}
Indeed \(C_{t'}=(I+\ii(t'-1)C_{t'})C\) gives the crude bound
at \(W^{10}\) and the passive diagonal gives the factor
\((t')^{-1/2}\) at rate zero. Interpolate with fraction \(.9\)
on the latter and use \(C_\omega=(I+\ii(\omega-t')C_\omega)C_{t'}\).
This is the two-rate argument of \eqref{eq-B11-11-420} with uniform
diagonal constant. Taking \(t'\) large and fixed, then using the
bounded-width argument there, makes the column factor arbitrarily
small for paths starting above a sufficiently large fixed \(L_3\).

For \(T_\omega=W C_\omega W^{-1}\) we claim
\begin{equation}\label{wa:pass4}
 \|T_\omega\|_{2\to4,c}\lesssim_* K^{1/4}M^{-\chi}/\sqrt\omega,
 \qquad
 \|T_\omega e_x\|_{4,c}\lesssim_*
      K^{1/4}M^{-\chi}\sqrt{\omega Kc_x}.
\end{equation}
In the first range apply \eqref{wa:active} to
\(C_\omega=C(I+\ii(\omega-1)C_\omega)\) and use
\(\sqrt\omega\le e M^{\theta/2}\).
In the second choose the largest dyadic \(v'\) in the first
range at \(i\). Its frozen weight is \(W^{10}\) and
\(M^\theta/2\le t'=1+v'/\beta_s\le\omega\).
The opposite sign in \eqref{wa:tworates} gives
\(2\to\infty,c\) norm \(O_*(\sqrt K M^{-.45\theta})\).
Interpolate with \(L_2/\omega\), since \(.225\theta>\chi\).
For the second bound in both ranges use
\(C_\omega=C+\ii(\omega-1)C_\omega C\) and \eqref{wa:active}.

In applying the trace estimate we freeze the additional
absorption. Set
\[
 \widetilde G=(G^{-1}-\ii v[y_i])^{-1},\qquad
 \widetilde C=R_s\widetilde G R_s .
\]
The inverse difference from \(C_\omega\) is diagonal of norm
\(o(\omega)\) since \(y_s/y_i=1+o(1)\). A Neumann series in
either orientation transfers the Hilbert, Euclidean column and
\(2\to4,c\) bounds with factors \(1+o(1)\). One further resolvent
identity gives the fourth column bound by \eqref{wa:pass4}.
Dilate \(\omega_i W R_i\widetilde G R_i W^{-1}\) with
\(w_x=\omega_i^2 K c_x(i)\). Then
\(\mathfrak n=(\omega_i^2 K)^{-1/4}\|\cdot\|_{4,c(i)}\).
Equations \eqref{wa:tworates}--\eqref{wa:pass4} imply
\eqref{wa:trace} with \(K_1\le1\) by the small fixed column
factor. The insertion covariance acquires the factor
\(\omega_i^{-2}\). The bare drift difference is diagonal with
entries \((\widetilde C-C)_{xx}/(Kc_x)\), bounded by
\(O((\omega-1)/\sqrt\omega)\) by the unweighted columns.
The other terms in \eqref{cl:coeff} use the original field
drift and the response contraction with \(\widetilde C\).
After conjugation and division by \(\omega_i\) the insertion
therefore costs
\(O(L_3^{-1/2})+O_*((1+\Lambda)\sqrt\epsilon)\)
by the preceding Schur calculation. The first constant is
independent of the provisional conjugation bound.

Thus we can choose the passive \(L_1\) for \(K_1\le1\) to give
the same strict reset, then \(L_2>16L_1e^{2H_0}\), the fixed
\(t'\), and \(L_3\) large enough for the insertion condition.
Finally take \(a_{\rm p}\) small enough to cover all widths
through \(e^2 L_3\). Conversion back to the actual legs costs
at most \(2\) since \((\omega/\omega_i)(\beta_s/\beta_i)\le1\).
This excludes contact and gives the reset by interpolation as
in \eqref{eq-B11-11-447}. Between grid points use \eqref{eq-B11-11-417} with
base matrix \(\omega_0 C_{\omega_0}\) and ratio at most two,
at a reduced common rate. The conjugated \(C^{-1}\) has polynomial
norm by the range and norm bounds on \(H_t^{\rm ref}\), the inverse
polynomial reserve and the bounded weight ratios on this range.
A grid extending beyond twice that polynomial suffices for the
remaining tail by a Neumann series.

\subsection{Restarting the spatial tests}

All tests just established have fixed rates at the incoming
endpoint, where \(\zeta=1\). They supply exactly the weighted
hypotheses of Proposition~\ref{co:jump}. In particular the
unweighted mixed allowance is \(M^a A^2\) at every passive
width and the conjugations include distances from cell
representatives. At \(s\ge30\Lambda\), \(A=O(M^a)\), so the
weighted fourth and mixed changes of \eqref{co:weighted} at
the reduced rate there are \(O_*(M^{-b_f})\), even on the
declining part of \eqref{wa:decline}. At earlier times use
the weighted Euclidean and Hilbert changes only for the spatial
tests.

Let \(a_{\rm end}>0\) be a common incoming rate at \(\zeta=1\).
The rate supplied by \eqref{co:weighted} is
\(a_{\rm jump}=a_{\rm end}\kappa_{\rm w}/1600\), with \(\kappa_{\rm w}=10^{-7}/32\).
Choose \(\zeta_-^b<\tau/2\) so that
\(\zeta_-^b\max(\delta^b,a_{\rm ac},a_{\rm p})<a_{\rm jump}/4\),
where \(\delta\) is the row parameter of \eqref{wa:high}. There
is then room to absorb polynomial factors in the restarted tests.
The new
full weight \(h\) is bounded by \(C_*(1+w_{\rm old})\) and
\(w_{\rm new}\le\zeta_-^{400} w_{\rm old}\). Thus \(Z_h=O_*(1)\)
at the next start, and the row ratios start below \(1/4\).
For instance with the new measure and normalized column the
fourth ratio to the power \(1/4\) is bounded by
\[
 (1+O_*(M^{-b_j}))\,\zeta_-^{400}
   B_4^{-1/4}\|w_{\rm old}Y_x\|_{4,c}+O_*(M^{-b_f}).
\]
At the first introduction of this test use the interpolation
at \(j_0\) above. The Hilbert bounds ended below half their
incoming thresholds. Decreasing the exponent preserves this by
interpolation with the contraction, and the jumps add \(o(1)\).
Take \(L_0\ge16\log(1/\zeta_-)\), so that \(\zeta\) reaches one
on each stage. A smaller common rate \(a_*>0\) works throughout
the prefix, since each stage recovers \(a_{\rm end}\) before
the next jump. All
negative-power errors in \eqref{wa:displacement} may use constants
depending on the resulting \(\zeta_-\). The top test \(Z_h\) is
discarded at each join, so its polynomial allowance never enters
the next incoming ratios.

\subsection{Fourth moments with constants independent of the square}

To obtain \eqref{wa:terminal} without dependence on the exponential
rates, add at \(j_0\) a test for each of finitely many integers
\(l\ge100\). In these tests \(r=\rho\) and
\[
 X_x=B_4^{-1}\int w_l(\rho_{xz})^4 D_{xz}^2\,\dd c_z\le1,\qquad
 w_l(u)=(\delta_l u)^l .
\]
At the start, \(\rho\le M^{.001/l}\) costs at most \(C_J M^{.004}\)
before division. On its complement use
\(D_{xz}^2c_z\le C\ell^2\mathcal P_{xz}\) and the first row of
\eqref{wa:spatial}. Every initial ratio tends to zero.

For the injection use
\[
 w_l(u+t)^2\le w_l(u)^2+w_l(t)^2+
 C_l\delta_l\big(t(1+w_l(u)^2)+u(1+w_l(t)^2)\big).
\]
This follows by expansion and separating the larger argument.
For \(f=D_{x\cdot}\) the two leading terms in
\(\|w_l^2\mathcal P f\|_2\) cost \(\sqrt{B_4}\) each, by
contraction and Minkowski respectively. The remaining terms
cost \(C(l,C_J,K_0)\delta_l\sqrt{B_4}\) by Schur for
\(\rho\mathcal P\) and the first moment at the starting site.
Take \(\delta_l\le1\) sufficiently small to get a total of
\(3\sqrt{B_4}\). Interpolation in \eqref{eq-A11-11-428} as above uses
\(w_l\lesssim_*h^\alpha\) for any fixed \(\alpha>0\). Thus all
dependence on the exponential parameters in these errors is
multiplied by inverse powers. By \eqref{eq-A11-11-429} the drift is at
most \(-2l X_x+18+o(1)\), with inverse-power standard deviation.
From ratios below \(1/3\) this gives ratios below \(1/4\) at a
stage end. The jumps change the fourth root of the ratio by
\(o(1)\) since any polynomial fits the reduced exponential rate.
There is no restart of this weight. Thus \(J_{m'}\le
C_J+2\delta_l^{-4l}\) for \(m'\le2l\) and \(s\ge31\Lambda\).
The ordinary displacement moments follow as well by
Cauchy--Schwarz with the integrable squared factor
\((1+\rho)^{-6}\) and the uniform ball mass bound.

\subsection{Removing the terminal mixed norm loss}

We prove both mixed conclusions in \eqref{wa:spatial} and
\eqref{wa:terminal} by a common argument. In this subsection
\(C_0,c_0\) denote constants depending only on the low moment
bounds and the geometry, independent of the spatial order \(k\),
the weight parameters and the floor below. Constants denoted by
a star may depend on the other fixed choices, independently of
the floor except in errors vanishing with \(M\).
Let \(j\) be the first stage start at or after \(31\Lambda\).
On a stage starting at \(i\ge j\) set
\[
 A_0(s)=\max(1,16e^{-.0005(s-i)})
           (B'_0+K^{.17}e^{-.009(s-j)}),\qquad p'=2.2 .
\]
Increase \(L_0\) so the first factor is one at every stage end.
With separate parameters \(k\ge200,\delta_1,B'_0\) we use
both weights
\[
 w_1(r)=(\delta_1\zeta r)^k e^{(\delta_1\zeta r)^b}
 \qquad\text{or}\qquad w_1(r)=(\delta_1 r)^k,
 \qquad H_1(r)=1+w_1(r).
\]
For the polynomial version take \(k>v'+3\) and use the preceding
fourth estimates through order \(40k\). In the exponential
version take \(\delta_1^b\) small enough compared to the row
and jump rates, so even \(H_1^{10}\) is admissible in the
fourth column bound. Test
\begin{equation}\label{wa:pair}
 \|C\|_{\mix}\le A_0^2,\qquad
 w_1(\rho_{IJ})\|1_J C1_I\|_{\mix}\le A_0^{p'}
\end{equation}
for all rectangles of sides at most \(\ell_s\) in both orientations.
At \(j\) the first ratio vanishes by \eqref{wa:scalar} with
bounded \(J\). For the second, the \(1,c\to4,c\) estimate with
weight \(H_1^{10}\) costs \(O_*(\sqrt K)\) by the normalized
columns. On a bounded-mass input rectangle it also bounds the
mixed norm. Interpolating with the \(O(K^{1/3})\) unweighted
bound at fraction \(.1\) on the weighted estimate costs
\(O_*(K^{.35})=o(A_0(j)^{p'})\).
At a subsequent join the factor \(16\) restores both ratios
below \(1/128\), since \eqref{co:weighted} gives additive error
\(o(1)\) even with the pair weight. At a new admission split
the rectangles into boundedly many smaller eligible pieces.
Distance increases on restriction. This gives \eqref{wa:pair}
with a numerical enlargement through the first contact, even
when admission causes overshoot.

\paragraph{Detection on a short interval.}
Use windows \([u,f]\) of length \(100\) globally or \(100/k\)
on pairs, truncated on the left at \(i\). Take \(f\) on a
deterministic mesh including the stage end, fine enough that
the next mesh point costs at most a factor \(1.01\) on positive
pair weights, with spacing also below \(1/k\). The logarithmic
derivative is bounded by \((k+b(\delta_1\rho)^b)/2\), so the
list is polynomial. Freeze \(D_s=R_u R_s^{-1}\),
\(c^0=c_u\), and put \(A_u=A_0(u)\).
Use \(Z=1,\ U=A_u^2\) globally and
\(Z=w_1(\rho_{IJ}(f)),\ U=A_u^{p'}\) for each pair eligible at
\(f\), with the weight taken at \(f\). Write \(\mathscr M^Z\)
for the martingale of \(D_s C_s D_s\) restricted to the indicated
pair and multiplied by \(Z\), or the full martingale globally.
On this window
\begin{equation}\label{wa:bounds}
 \|\mathscr M^Z\|_{\mix,c^0}\lesssim_* U,\qquad
 \|\mathscr M^Z e_x\|_{4,c^0}\lesssim_*\sqrt{Kc_x^0}.
\end{equation}

Indeed the drift is \(D_s C\mathcal V C D_s\).
On cells of sides between \(\ell_s/3\) and \(\ell_s\) the
\(\mathcal V\) blocks in Hilbert norm cost
\(O_*((1+\Lambda)/\sqrt K)\) with arbitrarily high prescribed
polynomial decay and, in the exponential case, a spare
exponential rate. In \eqref{eq-A11-11-420} put the whole weight on
\(\sqrt D\) in both Schur sums, using the bounded second row
norm of the response density. Each exterior block costs
\(O_*(A_u^{p'}/H_1(\rho))\) from \(4/3,c\) to \(2\) or
from \(2\) to \(4,c\), by bounded cell mass and \eqref{wa:pair}.
For a normalized column its block costs \(O_*(1/H_1(\rho))\).
The convolution of three such decays retains \(H_1^{-1}\).
Indeed, put the polynomial power on the largest distance and split
the exponential as in \eqref{wa:shells}. The shorter legs
retain summable decay and bounded cell diameters change only
fixed constants. Thus the weighted pair drift costs
\(O_*(A_u^{2p'}(1+\Lambda)/\sqrt K)=o(U)\) and on the
normalized column \(O_*(A_u^{p'}(1+\Lambda)/\sqrt K)=o(1)\).
Globally use \(\|C\|_{2\to4,c}\le A_0\) by Ward,
\(\|C\|\le1\), and \(\|\mathcal V\|\lesssim_*(1+\Lambda)/\sqrt K\).
Integration and subtraction from the endpoints prove
\eqref{wa:bounds}.

At first contact \(s\) take \(f\) to be the next mesh point.
There are unit-ball \(4/3,c^0\) arguments \(x,y\) with
\begin{equation}\label{wa:detect}
 |y^\top\mathscr M_s^Z x|\ge c_* U
\end{equation}
with a numerical constant on pairs. Indeed \eqref{eq-B9-9-357}
multiplies the current mixed norm by \(e^{(s-u)/2}\) in frozen
coordinates and \(-(\log A_0)'\le.0095\).
On a full pair window the starting weight has discount at most
\(e^{-43}\) since \(\delta_1\zeta\rho\) declines at rate at
least \(7/16\). Each rectangle splits into at most four pieces
at \(u\) as \(\ell_f/\ell_u\le e^{1/4}\). The factor \(16\)
for a pair also fits the truncated allowance \(1/128\).
Globally the initial term relative to detection has discount
at most \(e^{-47}\) on full windows, and truncated windows
again use the incoming ratio.

In the global case one can further take the supports inside
two blocks of mass \(O_*(A_u^2)\) and the nonzero densities
above \(\epsilon_0 A_u^3\), for small fixed \(\epsilon_0>0\).
To see this, group the initial cells in rectangles of side
comparable to \(A_u\ell_u\), using an entire axis if shorter.
For the difference of endpoint matrices, block pairs at
distance greater than \(A_u\ell_u\) cost
\(O_*(A_u^{p'+2-k})\) by Schur on the constituent cells at
both times. This is negligible for large floor. The remaining
pairs have bounded degree, so one detects a fixed fraction by
\(\ell^{4/3}\subset\ell^4\). Deleting the low densities costs
\(O_*(\epsilon_0^{1/3} A_u^2)\) by their second norms and Ward.
Subtract the drift on these supports to obtain \eqref{wa:detect}.
All candidate support rectangles belong to a polynomial list.

\paragraph{Two independent samples.}
Use two independent lists, with
\(m=\lfloor K/A_u^{4.1}\rfloor\gtrsim_* K^{.303}\)
draws per argument. In the bin
\(2^l\le t_z=|x_z|/\sqrt{c_z^0}<2^{l+1}\) let
\(q_l=4(1+|l|)^2 2^{-l/3}\). The comparison law selects \(z\)
with probability \(c_z^0 t_z/q_l\) and outputs
\(q_l\epsilon e_z/\sqrt{c_z^0}\), with
\(\epsilon\in\{\pm2,\pm2\ii\}\) of mean \(x_z/|x_z|\).
Use zero for the remaining mass. The prior takes zero with
probability \(1/2\) and otherwise chooses the site in its
designated rectangle proportionally to \(c^0\), the bin
proportionally to \(2^{-|l|}\), and the phase uniformly,
independently. Only the prior is fixed at \(u\).

The comparison draw has mean \(x\) and second moment
\([g_x]\), \(g_x(z)=4t_z q_l\). The relative entropy
\(\mathcal D\) for both lists together is at most \(C_0 m\)
on pairs or \(C_* m(1+\log A_u)\) globally. Indeed the log
likelihood ratio at a nonzero label is at most
\(C(1+|l|+\log_+ V)\) for support mass \(V\), and the
comparison probabilities times \(1+|l|\) sum to at most one.
We have in the starting measure
\[
 \|g_x\|_2\lesssim_*(1+\Lambda)^2,\qquad
 \|g_x\|_1\le
 \begin{cases} C_0&\text{on pairs},\\
 C_* A_u^{-1}&\text{globally}.
 \end{cases}
\]
For the second norm use \(g_x^2\le C(1+|l|)^4 t_z^{4/3}\)
and polynomial minimum and total mass to sum the extreme bins.
For the first use bounded mass on pairs and
\(g_x/t_z^{4/3}\lesssim (1+|\log t_z|)^2t_z^{-2/3}
\lesssim_* A_u^{-1}\) on the retained global support.
For independent comparison averages \(X,Y'\) the covariances
are dominated by \([g_x]/m,[g_y]/m\). At the witness time the
mean square error in \eqref{wa:detect} divided by \(U^2\) is
\[
 O_*\!\left((1+\Lambda)^2
       \left(m^{-1}+A_u^{4.2}/K\right)\right)=o(1).
\]
Indeed the linear terms use the first bound of
\eqref{wa:bounds}. The squared Hilbert--Schmidt norm with
weights \(\sqrt{g_y},\sqrt{g_x}\) costs
\(C_* K\|g_y\|_2\|g_x\|_1\) by its second bound, giving
the product error after division by \(m^2 U^2\).

\paragraph{Brackets and entropy.}
In the current measure let \(U_L(x)\) be the \(L^2(c)\) norm
on a current cell \(L\) of the density
\[
 \frac{\E_{\rm draw}|C D_s X|^2}{c}
 \le \frac{|C D_s x|^2}{c}
           +C_*\frac K m \mathcal P g_x .
\]
The coefficient is numerical on pair windows. Independence
and the covariance of \(\xi\) bound the averaged bracket rate by
\[
 C_* Z^2 K^{-1}\sum_L U_L(x)U_L(y)
\]
with a low constant on pairs. Globally
\(\|\mathcal P g_x\|_2\le\sqrt{C_J}\|g_x\|_1\) and
\eqref{wa:pair} bound the density norm by \(O_*(A_u^4)\),
giving a rate \(O_*(A_u^8/K)\).

On pairs put \(r_L=\rho_{IL},\ t_L=\rho_{LJ}\).
Use \(L_1(r)=(1+r)e^{\sigma(\delta_1\zeta r)^b}\) in the
exponential case and \(L_1(r)=1+r\) otherwise. We claim
\begin{equation}\label{wa:sum}
 \sum_L L_1(r_L)^2 U_L(x)\le C_0 A_u^{4.1},\qquad
 \sup_L H_1(r_L)^2 U_L(x)\le C_0 A_u^{4.4}.
\end{equation}
For the covariance contribution to the sum use Minkowski
and, at every input site \(z\in I\),
\[
 \sum_L L_1(r_L)^2\|1_L D_{z\cdot}\|_2\le C_0 .
\]
Indeed Cauchy--Schwarz on cells with the extra factor
\((1+r_L)^{-2}\) requires the moment with weight
\((1+\rho)^8 e^{4\sigma(\delta_1\zeta\rho)^b}\).
The polynomial moment has a low constant by the preceding
subsection. For the exponential version take \(\delta_1\)
small enough to retain twice this enlarged constant by
H\"older with the spare exponential rate.
For the covariance supremum the full weighted fourth row and
Minkowski give \(C_* A_u^{4.1}\), absorbed by the larger power
on increasing the floor. The mean satisfies the supremum
estimate by \eqref{wa:pair} and subdivision with a numerical
constant. Interpolating the two bounds of \eqref{wa:pair}
at fraction \(.1\) on the pair estimate gives
\(C_* A_u^{4.04} H_1(r_L)^{-.2}\) for its contribution to
\(U_L(x)\). Summation against \(L_1^2\) converges since
\(\sigma<.01\) and \(k>30\). The floor absorbs this constant
as \(4.04<4.1\). The same argument applies to \(y,t_L\).

For fixed cell diameter bound \(d'\) in scaled units,
\[
 Z\le w_1(r_L+t_L+d')
 \le C_0\big(H_1(r_L)L_1(t_L)+H_1(t_L)L_1(r_L)\big).
\]
When \(r_L\) is largest and exceeds \(d'\), use
\((1+(t_L+d')/r_L)^k\le1+C_k(t_L+d')/r_L\),
\(w_1(r_L)/r_L\le e\delta_1 H_1(r_L)\) and the exponential
split above. Take \(C_k\delta_1\le1\) and \(3d'\delta_1\le1\).
The reverse ordering and the bounded range give the same
estimate. Squaring and applying \eqref{wa:sum} gives bracket
rate at most \(C_0 U^2/m\).

On a violating path the comparison laws detect half the value
in \eqref{wa:detect} with bracket through the witness time at
most a fixed multiple of the integrated averaged bound, jointly
with probability at least \(1/2\). This follows from the squared
error estimate and Markov's inequality. The binary relative
entropy inequality gives prior probability at least
\(e^{-2\mathcal D}/4\). For each pair of lists fixed at \(u\)
the scalar maximal inequality costs at most
\[
 C e^{-c_0 k m}\quad\text{on pairs},\qquad
 C e^{-c_* K/A_u^4}\quad\text{globally},
\]
by the window lengths. Choose \(k\) after the low constants,
then \(\delta_1\), then \(B'_0\), so these exponents exceed
\(2\mathcal D+2m\) in magnitude. This uses
\(K/A_u^4\ge m A_u^{.1}\). Integrating over the prior and
summing the polynomial list excludes first contact with
\eqref{wa:pair} at the required probability. The stochastic
inequality always refers to a test fixed at the start of its
window. The comparison law can be chosen after the path.

Finally \(j\le31\Lambda+2L_0\) and
\(.17-.009(60-31)<0\), so the terminal \(A_0\) is bounded.
Sum fourth powers over the output cells at a smaller exponential
rate or with weight \((1+\rho)^{v'}\) to obtain the asserted
mixed norms. The last correction preserves them by
\eqref{co:weighted}. In the polynomial test all drift and
bracket constants use only the indicated polynomial moments,
geometry and fixed window lengths. In particular the low
constant in \eqref{wa:sum} precedes the choice of \(k\),
and the higher moments then precede the floor. Dimension and
failure powers enter only errors vanishing with \(M\).
Thus the constants in \eqref{wa:terminal} precede \(B_0,D_*\),
even though the exponential rates and \(L_0\) may depend on
them. All tests can be taken Borel by continuity on the stopped
intervals, with the finite rectangle admissions included and
countable labels for the priors. The primitive tests may
equivalently use the corresponding increment minus its integrated
drift. This proves Proposition~\ref{wa:prop}.

\section{A common correction on overlapping squares}\label{co:sec}

At a join the prescribed displacement on a cell is common to several
squares. Their resolvents can be different. We construct one real
symmetric perturbation of that cell which preserves the estimates on
every incident square. The part left over has rank bounded by a small
power of \(M\) times the Gaussian cost. The proof separates the
rank estimate, obtained from a signed spectral cutoff, from the
stability estimates, which require only a norm bound in a metric
computed before the change. This distinction will allow the
additional diagonal corrections in Section~\ref{startC}.

\subsection{Estimates at one join}

Fix a join \(s\) from \(s_0\) through \(s_w\), and use the notation of
Section~\ref{wa:sec}. Write \(H^{\rm sc}=H_t^{\rm ref}\) for the
scaled matrix of \eqref{intro:units} on the square under consideration.
Set
\[
 \kappa_{\rm w}=10^{-7}/32,\qquad b_c=.0002/32,\qquad
 \delta=M^{-b_c},\qquad \xi=M^{-b_j}.
\]
The hypotheses concern one incoming endpoint. On each even
polynomial square assume a positive solution with
\(\|H^{\rm sc}\|\le M^{o(1)}\),
\(\|\nu\|_\infty\lesssim1\), \(y\asymp1\), \(\|Q\|\le1/2\) and
\(\mathcal L\succeq\overline{\mathcal L}/2\). We need
\[
 J\lesssim B,\quad \|C\|_{\mix}\lesssim A^2,\quad
 \sup_{\omega\ge1,x}p_{\omega,x}\lesssim1,\quad
 \sup_{\omega\ge1}\|N_\omega\|_{\mix}\lesssim M^{\kappa_{\rm w}} A^2
\]
and the first line of \eqref{wa:spatial} at the incoming endpoint
rate, for distances from sites. In this section \(a_*\) denotes
that endpoint rate \(a_{\rm end}\), which is available anew before
each correction. We assume the scale bounds
\(c_\kappa\le Y\lesssim_\kappa\Lambda\),
\(\ell\le M^{31+o(1)}\), \(\beta^{-1}\le M^{61+o(1)}\)
and \(\ell_{s_w}=o(L_{\rm pr})\). We use \(J^{1/4}\lesssim A\)
in bounding the incoming columns. This follows from
\eqref{wa:caps} and \(J\lesssim B\) here. For the transition
range we will use the sharper column allowance of
Section~\ref{tw:sec}. The proof of the spatial estimate uses
\eqref{co:grid}, which follows from the incoming form inequality
and \(a_0(\zeta)\gtrsim Y^{-1}\min(1,K^2|\zeta|^2)\)
by \eqref{fr:freq} or \eqref{ts:freq}.

The preceding hypotheses are among the estimates of
Section~\ref{wa:sec}, since \(a<\kappa_{\rm w}\) for the local exponent.
At \(s_0\) the
spatial hypothesis also follows directly. The off-diagonal part of
\(C^{-1}\) is supported on nearest neighbors with entries
\(O(Y/\beta)\). Conjugation by the exponential of \(c_0\beta/Y\)
times a signed distance function changes this inverse in norm by
at most \(1/2\) for small fixed \(c_0\), by the row and column sums.
It gives conjugated norm at most \(2\) for \(\omega C_\omega\)
since \(\|C_\omega\|\le1/\omega\). In \(r\) units this decay rate is
\(c_0\ell M^d\beta/Y=c_0 M^{d/2}/\sqrt Y\). Outside \(r\le M^{-d/4}\)
it absorbs polynomial factors in the row sums, including the
normalization of \(Y_x\). Inside, use \(\|Y_x\|_2=1\). For the
stretched conjugations use the exponent
\(\pm a_*((1+r)^b-1)\), whose change along one edge is
\(O(1/(\ell M^d))\). Removing the regularization costs a fixed factor.

Partition each square into cells \(i\) of diameter \(O(\ell)\), with
\(O((1+t)^2)\) representatives in every ball of radius \(t\ell\).
Each cell occurs in full in a bounded number of incident squares.
Private cells are allowed. Write \(\pi_i\) for restriction to \(i\).
On each copy define
\[
 \mathfrak D=|C|^{.98},\quad \mathfrak H=|C|^{1.02},\quad
 \mathfrak D_i=\pi_i\mathfrak D\pi_i^*,\quad
 Z_i=\mathfrak D_i^{3/4},\quad Z=\bigoplus_i Z_i.
\]
On the common physical labels of \(i\) put
\[
 V_i=\sum_{\text{incident copies }t}R_{i,t}^{-1} Z_{i,t}R_{i,t}^{-1},
\]
where \(R_{i,t}\) is \(R\) restricted to the cell in copy \(t\).
These matrices are real positive definite since
\(C^{-1}=L-\ii\Id\) with \(L\) real symmetric.
The allowed installations in scaled units are
\begin{equation}\label{co:metric}
 E_i=V_i^{-1/2}\Phi_iV_i^{-1/2},\qquad
 \Phi_i=\Phi_i^\top\ \text{real},\qquad \|\Phi_i\|\le\delta .
\end{equation}
The same \(E_i\) is used in all incident copies. The metric is
fixed before choosing \(\Phi_i\).

\begin{proposition}\label{co:jump}
Under the preceding hypotheses let \(\Delta_i\) be any real
displacement in physical units, identical in all copies. There
is a Borel decomposition into real symmetric matrices with
\(E_i\) satisfying \eqref{co:metric} and
\begin{equation}\label{co:rank}
 \begin{gathered}
 {[Y\Delta_i]}=E_i+T_i,\qquad
 \mathcal A_i=\beta^{-1}\sum_{x\in i}Y^2\Delta_i(x)^2,\\
 \rank T_i\lesssim M^{2b_c}\mathcal A_i,\qquad
 \|E_i\|\le \delta\,\beta^{.265}M^{o(1)} .
 \end{gathered}
\end{equation}
Both matrices vanish at zero displacement. For \emph{any} installation
satisfying \eqref{co:metric}, the norm bound on \(E_i\) in
\eqref{co:rank} holds. Add
\(\mathcal E=\bigoplus_i E_i\) to \(H^{\rm sc}\) on each square.
The positive solution continues along this change. Denote the new
quantities by a superscript \(+\), and write \(u=(\nu^+-\nu)/y\),
\(r=[\sqrt{y^+/y}]\), with \(r_{xz}\) still denoting scaled distance.
Then
\begin{equation}\label{co:active}
 \begin{aligned}
 &r^{-1}C^+r^{-1}-C=|C|^{.51}F|C|^{.51},\qquad
   \|F\|+\|u\|_\infty+\|r-\Id\|\le\xi,\\
 &\max_{x,z}|G^+_{xz}-G_{xz}|+\|Q^+-Q\|\le\xi,\\
 &\|\mathcal Q^+-\mathcal Q\|_{p\to p}
   +\|\mathcal P^+-\mathcal P\|_{p\to p}\le\xi
   \qquad(p=2,\infty\text{ on }L^p(c)),\\
 &(1-\xi)\mathcal L\preceq\mathcal L^+
              \preceq(1+\xi)\mathcal L .
 \end{aligned}
\end{equation}
At every relative width \(\omega\ge1\),
\begin{equation}\label{co:passive}
 \begin{aligned}
 |p^+_{\omega,x}-p_{\omega,x}|&\le
        \xi(p_{\omega,x}+\omega^{-.015}),\\
 \|N_\omega^+\|_{\mix,c^+}&\le (1+\xi)\|N_\omega\|_{\mix,c}
                         +\xi A^2\omega^{-.02},\\
 \|N_\omega^+-N_\omega\|_{\mix,c}&\le \xi A^2 .
 \end{aligned}
\end{equation}
For some fixed \(a'>0\) and all \(0\le q\le a'\), put
\(w_I=[\exp(q r_{\cdot I}^b)]\) for nonempty \(I\), using \(w_x\)
for a singleton.
Let \(W\) have either sign as in \eqref{wa:spatial}, with coefficient
\(q\) and any nonnegative \(1\)-Lipschitz function. We have
\begin{equation}\label{co:weighted}
 \begin{aligned}
 &\|W\omega(C_\omega^+-C_\omega)W^{-1}\|
         +\sup_x\|w_x(Y_x^+-Y_x)\|_2\le\xi,\\
 &\sup_x\|w_x(Y_x^+-Y_x)\|_{4,c}\le \xi A,\\
 &\|C^+-C\|_{\mix,c}+
    \sup_I\|w_I(C^+-C)1_I\|_{\mix,c}\le \xi A^2 .
 \end{aligned}
\end{equation}
The last bound holds in particular for every input rectangle of
sides at most \(\ell\). The same estimates hold with the new weights
\(c^+\) in the counting-vector norms.
\end{proposition}

The rank bound adds over individual cells, even at different joins.
For a physical increment of variance
\(v=(e^{-s'}-e^{-s})/\mathfrak m\) from the preceding time \(s'\),
\[
 \mathcal A_i=(e^{s-s'}-1)\|\Delta_i/\sqrt v\|_2^2 .
\]
The factor is bounded by \(M^d\) at the first join and by
\(e^{2L_0}\) thereafter. Thus the cost in rank per unit of squared
standardized displacement is at most \(M^{.00005}\) for large \(M\),
since \(2b_c+b_j<.00005\) and \(d<b_j\). The range of each
installation is \(O(\ell)\), and the absolute row sums of \(T_i\)
are bounded by \(O(\ell)(\sqrt{\beta\mathcal A_i}+\|E_i\|)\).

\subsection{Compression and continuation of the solution}

\begin{proof}[Proof of Proposition~\ref{co:jump}]
We first construct the cutoff and prove \eqref{co:rank}.
Since \(|C|=(\Id+L^2)^{-1/2}\) and
\(N_\omega=\omega C_\omega^*C_\omega\), we can compare the
compressed powers with the passive inverses.
For \(0<p<2\) we have, in positive order,
\begin{equation}\label{co:dyad}
 |C|^p\asymp\sum_{\mu=1,2,4,\ldots}\mu^{1-p}N_\mu .
\end{equation}
At a spectral value \(l\) of \(L\) the summand is
\(\mu^{2-p}/(l^2+\mu^2)\). The scale
\(\mu\asymp\sqrt{1+l^2}\) suffices for the lower bound, and
geometric summation on either side gives the upper bound.
For a positive matrix its mixed norm equals the supremum of its
quadratic form on the \(4/3,c\) unit ball, by duality and
Cauchy--Schwarz. Consequently
\begin{equation}\label{co:diag}
 \mathfrak H_{xx}+(Z_i^2)_{xx}\lesssim Kc_x\quad(x\in i),
 \qquad \|\mathfrak H\|_{\mix}\lesssim M^{\kappa_{\rm w}} A^2 .
\end{equation}
Indeed \(Z_i^2\preceq\pi_i|C|^{1.47}\pi_i^*\). For this instance
of the compression inequality \cite{Davis,HP}, represent \(t^{3/2}\) as the integral of
\(t^2/(t+v)\) against \(\pi^{-1}v^{-1/2}\,dv\) on the positive axis.
In \(t^2/(t+v)=t-v+v^2/(t+v)\) the inverse of a compression
is bounded above by the compressed inverse by the Schur complement.

We also need
\begin{equation}\label{co:dom}
 \mathfrak D\preceq M^{5\kappa_{\rm w}}Z.
\end{equation}
Let \(\mathfrak D'\) denote the sum in \eqref{co:dyad} at \(p=.98\).
In block estimates \(r_{ij}\) denotes the distance of representatives
in the units of \eqref{wa:caps}. The incoming conjugation from the
representative of \(j\) gives
\(\|\omega(C_\omega)_{ij}\|\lesssim_*e^{-a_*r_{ij}^b}\), up to a
fixed factor for the diameters. The same applies to the entrywise
imaginary part. Summation gives this decay for
\(\|\mathfrak D'_{ij}\|\). On the other hand positivity and
\(\mathfrak D'\lesssim\mathfrak D\) give
\(\|\mathfrak D_i^{-1/2}\mathfrak D'_{ij}\mathfrak D_j^{-1/2}\|
\lesssim1\). Apply the three-lines theorem to
\(\mathfrak D_i^{-z/2}\mathfrak D'_{ij}\mathfrak D_j^{-z/2}\)
at \(z=3/4\). The resulting blocks of
\(Z^{-1/2}\mathfrak D' Z^{-1/2}\) have decay
\(O_*(e^{-a_*r_{ij}^b/4})\). Both Schur sums are
\(O_*((R_s^{\rm len})^2)=O_*(M^{2d})\) by packing, proving
\eqref{co:dom}.

For the rank estimate take \(S_i=V_i^{1/2}[Y\Delta_i]V_i^{1/2}\)
and retain precisely the eigenvalues of absolute value at most
\(\delta\), on both sides of zero. Thus
\[
 \Phi_i=S_i\mathbf 1_{[-\delta,\delta]}(S_i),\qquad
 E_i=V_i^{-1/2}\Phi_iV_i^{-1/2},\qquad T_i=[Y\Delta_i]-E_i .
\]
These operations are Borel by finite-dimensional spectral calculus.
Since \(\|L\|\le \beta^{-1}M^{o(1)}\),
\(Z_i\succeq\beta^{.735}M^{-o(1)}\Id\), and a single summand gives
\(V_i\succeq\beta^{-.265}M^{-o(1)}\Id\). This gives the norm bound.
For the rank take \(f=Y|\Delta_i|/(\beta y)\) on any one copy.
By the arithmetic mean inequality on entries and \eqref{co:diag},
\[
 \|[\sqrt f]Z_i[\sqrt f]\|_{\rm HS}^2
 \le \Tr([f^2]Z_i^2)\lesssim\sum_{x\in i} f_x^2Kc_x=\mathcal A_i .
\]
Summing the bounded number of copies and taking absolute values
of the two displacement factors in the trace gives
\[
 \delta^2\rank T_i\le\Tr S_i^2
 \le \|[\sqrt{Y|\Delta_i|}]V_i[\sqrt{Y|\Delta_i|}]\|_{\rm HS}^2
 \lesssim\mathcal A_i .
\]
This proves \eqref{co:rank} without a restriction on the displacement.

\medskip\noindent\textit{Continuation of the diagonal equation.}
From here on, only \eqref{co:metric} and the incoming hypotheses
are needed. We control the resolvent in the original diagonal
factors \(R\).
In one square take \(V=\bigoplus_i V_i\), \(\Phi=\bigoplus_i\Phi_i\),
\(J_*=R^{-1}V^{-1/2}\). By \(RVR\succeq Z\) and \eqref{co:dom},
\begin{equation}\label{co:legs}
 R^{-1}\mathcal E R^{-1}=J_*\Phi J_*^\top,\qquad
 J_*J_*^\top\preceq M^{5\kappa_{\rm w}}\mathfrak D^{-1},\qquad
 J_{*,i}J_{*,i}^\top\preceq \mathfrak D_i^{-3/4}.
\end{equation}
For a proposed relative field change \(v\) put
\[
 \mathcal J_\omega=(J_*,\sqrt\omega\,\Id),\quad
 U_\omega=C_\omega\mathcal J_\omega,\quad
 S_\omega^{\rm inv}=\mathcal J_\omega^\top C_\omega\mathcal J_\omega,
 \quad D_\omega(v)=[\Re v+\ii\omega\Im v].
\]
With \(\Theta_\omega=\Phi\oplus(-D_\omega(v)/\omega)\), the
finite-dimensional inverse identity reads
\begin{equation}\label{co:wood}
 \begin{aligned}
 L_\omega(v)&=(C_\omega^{-1}+J_*\Phi J_*^\top-D_\omega(v))^{-1},\\
 L_\omega(v)-C_\omega
 &=-U_\omega(\Id+\Theta_\omega S_\omega^{\rm inv})^{-1}
                   \Theta_\omega U_\omega^\top .
 \end{aligned}
\end{equation}
Multiplication verifies the identity even for singular \(\Phi\).
At \(\omega=1\), \(\mathcal J_1\mathcal J_1^\top
\preceq 2M^{5\kappa_{\rm w}}\mathfrak D^{-1}\), so
\[
 \|S_1^{\rm inv}\|\le 2M^{5\kappa_{\rm w}},\qquad
 U_1U_1^*\preceq 2M^{5\kappa_{\rm w}}\mathfrak H
\]
by \(\|\mathfrak D^{-1/2}C\mathfrak D^{-1/2}\|\le1\) and
\(C\mathfrak D^{-1}C^*=\mathfrak H\). On the ball
\(\|v\|_\infty\le t_*=\delta M^{50\kappa_{\rm w}}\) the Neumann series
converges. Since \(\mathfrak H\) is real, factoring
\(\mathfrak H^{1/2}\) off \(U_1\) also gives the factor on the
transposed side. Thus
\begin{equation}\label{co:sand}
 L_1(v)-C=\mathfrak H^{1/2}F_v\mathfrak H^{1/2},\qquad
 \|F_v\|\le4M^{5\kappa_{\rm w}}(\delta+\|v\|_\infty).
\end{equation}

Set \(\Psi_x(v)=(L_1(v)-C)_{xx}/(Kc_x)\). The required equation is
\(v=\Psi(v)\) since \(Kc_x=\beta y_x^2\). Equations
\eqref{co:diag} and \eqref{co:sand} bound both
\(\|\Psi(v)\|_\infty\) and
\(\sup_x\|(L_1(v)-C)e_x\|_2/\sqrt{Kc_x}\) by
\(O(M^{5\kappa_{\rm w}}(\delta+\|v\|_\infty))\).
The derivative has entries \(L_1(v)_{xz}^2/(Kc_x)\).
Subtracting \(\mathcal Q_{xz}=C_{xz}^2/(Kc_x)\) and using row
Cauchy--Schwarz yields
\begin{equation}\label{co:der}
 \|\Psi'(v)-\mathcal Q\|_{\infty\to\infty}
 +\|\Psi'(v)-\mathcal Q\|_{L^2(c)\to L^2(c)}
 \le M^{6\kappa_{\rm w}}(\delta+\|v\|_\infty).
\end{equation}
For the second bound the same absolute row sum suffices by symmetry
after multiplication by \([c]\) on the left.
The inverse of \(\Id-\mathcal Q\) costs \(O_*(1+\Lambda)\) on
the supremum norm. Indeed \(|\mathcal Q_{xz}|=\mathcal P_{xz}\)
gives contraction of every power and
\(\|\mathcal Q\|_{L^2(c)\to L^2(c)}=\|Q\|\le1/2\) gives a summable
tail after \(O_*(1+\Lambda)\) powers, paying the polynomial norm
conversion once. Hence
\((\Id-\mathcal Q)^{-1}(\Psi(v)-\mathcal Q v)\) has Lipschitz
constant \(o(1)\) and value at zero of norm
\(O_*((1+\Lambda)M^{5\kappa_{\rm w}}\delta)=o(t_*)\). Its fixed point \(u\)
is Borel by iteration. The same contraction for every multiple of
\(\Phi\) between zero and one gives a continuous branch, with
\(y^+/y=1+\Im u>0\).

We now have the exact relations
\[
 R^+=rR,\qquad c_x^+=r_x^4c_x,\qquad
 C_\omega^+=rL_\omega(u)r,\qquad
 Y_x^+=r L_1(u)e_x/(r_x\sqrt{Kc_x}).
\]
The third follows by writing the new inverse in the old factors
\(R\), including the imaginary shift \(-\ii(\omega-1)\beta[y^+]\).
In particular \eqref{co:sand} gives the first line of
\eqref{co:active}. Its entry bound is
\(O(\|F_u\|\sqrt{Kc_xKc_z})\), so division by \(R_{xx}R_{zz}\)
controls \(G^+-G\) entrywise. The proof of \eqref{co:der} applies
also to absolute squares. The additional factors \(r_z^2/r_x^2\)
in the new transition entries change both operator bounds by
\(O(t_*)\). Conjugating \(\mathcal Q^+\) by \([\sqrt{c^+}]\) gives
the assertion for \(Q^+\). This proves the first three lines of
\eqref{co:active}, with errors at most \(\delta M^{65\kappa_{\rm w}}\).

For the fourth and mixed estimates,
\(\|\mathfrak H^{1/2}\|_{2\to4,c}=\|\mathfrak H\|_{\mix}^{1/2}\).
Use \eqref{co:sand} with this norm on the output and either its dual
on the input or \(\|\mathfrak H^{1/2}e_x\|_2\lesssim\sqrt{Kc_x}\).
The old columns have fourth norm at most \(J^{1/4}\lesssim A\)
by the incoming column bound. Thus the extra factors \(r-\Id=O(t_*)\) cost
at most \(O(t_*)\) in the normalized bounds
\begin{equation}\label{co:unweighted}
 \sup_x\left(\|Y_x^+-Y_x\|_2+
        A^{-1}\|Y_x^+-Y_x\|_{4,c}\right)
       +A^{-2}\|C^+-C\|_{\mix,c}\le \delta M^{65\kappa_{\rm w}}.
\end{equation}

\medskip\noindent\textit{Positive forms at larger widths.}
For \eqref{co:passive} we separate the real installation from the
change of field. With
\(\mathfrak H_\omega=C_\omega\mathfrak D^{-1}C_\omega^*\),
we have the positive comparison
\begin{equation}\label{co:dyadwidth}
 \mathfrak H_\omega\preceq C_0\sum_{\mu=1,2,4,\ldots}
     \mu^{-.02}\min(1,(\mu/\omega)^2)N_\mu .
\end{equation}
Indeed at \(l\) take \(\mu\asymp\sqrt{1+l^2}\), which gives
the multiplier \((1+l^2)^{.49}/(l^2+\omega^2)\) up to fixed
factors. Thus
\[
 (\mathfrak H_\omega)_{xx}\lesssim Kc_x\omega^{-.02},\qquad
 \|\mathfrak H_\omega\|_{\mix,c}\lesssim M^{\kappa_{\rm w}} A^2\omega^{-.02}
\]
by geometric summation. By \eqref{co:legs} and spectral calculus,
\(\|J_*^\top C_\omega J_*\|\le M^{5\kappa_{\rm w}}\omega^{-.02}\) and
\(C_\omega J_*J_*^\top C_\omega^*\preceq
M^{5\kappa_{\rm w}}\mathfrak H_\omega\). Applying \eqref{co:wood} at zero
and using reality of \(\mathfrak H_\omega\) gives
\[
 \widehat C_\omega:=L_\omega(0)
 =C_\omega+\mathfrak H_\omega^{1/2}F_\omega
                 \mathfrak H_\omega^{1/2},\qquad
 \|F_\omega\|\le2\delta M^{5\kappa_{\rm w}}.
\]
Here \(\|\widehat C_\omega\|\le1/\omega\) by real symmetry of the
installation. Since
\(L_\omega(u)=(\Id-\widehat C_\omega D_\omega(u))^{-1}
\widehat C_\omega\), this left multiplier differs from the identity
by \(O(t_*)\). The negative imaginary part of the inverse of
\(L_\omega(u)\) equals \(\omega r^2\). Consequently, writing
\(\widehat N_\omega=\Im\widehat C_\omega\), we have
\[
 (1-O(t_*))r\widehat N_\omega r
 \preceq N_\omega^+=\omega r L_\omega(u)^*r^2L_\omega(u)r
 \preceq (1+O(t_*))r\widehat N_\omega r .
\]
Testing on sites and on the \(4/3,c^+\) ball gives the first two
bounds in \eqref{co:passive}, since the change of measure costs a
factor \(1+O(t_*)\). For the third bound the two-sided order and
polarization control the mixed norm of
\(N_\omega^+-r\widehat N_\omega r\) by
\(O(t_* M^{\kappa_{\rm w}} A^2)\). Expanding the exterior \(r\)'s costs
the same, and the frozen installation costs
\(O(\delta M^{6\kappa_{\rm w}} A^2)\).

\medskip\noindent\textit{Spatial decay of the change.}
To prove \eqref{co:weighted} we first obtain a uniform Hilbert space
bound with the weight. Use the maximum of the row and column sums of
Euclidean block norms multiplied by \(e^{a_*r_{ij}^b/8}\), denoted by
\(\|\cdot\|_{\mathfrak B}\). Group the two summands at each cell in
the doubled space of \(\mathcal J_\omega\). This norm is
submultiplicative by \((x+y)^b\le x^b+y^b\). We claim
\begin{equation}\label{co:block}
 \sqrt\omega\,\|U_\omega\|_{\mathfrak B}
      +\|S_\omega^{\rm inv}\|_{\mathfrak B}\le M^{6\kappa_{\rm w}}.
\end{equation}
The estimates with one or two inverse factors are
\[
 \|C_\omega\mathfrak D^{-1/2}\|\le\omega^{-.51},\qquad
 \|\mathfrak D^{-1/2}C_\omega\mathfrak D^{-1/2}\|\le\omega^{-.02}.
\]
They follow by \(1+l^2\le\omega^2+l^2\) and hold on blocks with
compressed inverse factors since
\(\mathfrak D_i^{-1/2}\pi_i\mathfrak D^{1/2}\) is a coisometry.
Interpolate the powers \(\mathfrak D_i^{-z/2}\) on the indicated
sides at \(z=3/4\) as in \eqref{co:dom}, starting with the incoming
block bound \(O_*(\omega^{-1}e^{-a_*r_{ij}^b})\).
By \eqref{co:legs}, \(\|\mathfrak D_i^{3/8}J_{*,i}\|\le1\).
We thus retain decay \(e^{-a_*r_{ij}^b/4}\) with powers of
\(\omega\) at most \(-.6325\) for one factor \(J_*\) and
\(-.265\) for two. These suffice for all blocks in \eqref{co:block},
including those with factors \(\sqrt\omega\,\Id\).
Both sums cost \(O_*((R_s^{\rm len})^2)\), proving the claim.

Now \(\|\Theta_\omega\|_{\mathfrak B}\le\delta+t_*\), so
\eqref{co:wood} gives
\(\|\omega(L_\omega(u)-C_\omega)\|_{\mathfrak B}
\le2M^{12\kappa_{\rm w}}(\delta+t_*)\). Multiplication by \(r\) on both
sides costs an additional \(O_*(t_*M^{2d})\) for the old matrix.
For \(q\le a_*/16\) the maximum ratio of weights from block \(i\)
to block \(j\), in either direction, is at most
\(O_*(e^{q r_{ij}^b})\) by the Lipschitz property. Block Schur
therefore gives
\begin{equation}\label{co:conj}
 \|W\omega(C_\omega^+-C_\omega)W^{-1}\|
                  \le\delta M^{80\kappa_{\rm w}}.
\end{equation}

To pass to the other weighted norms, interpolate the differences in
\eqref{co:unweighted} directly. At \(q=a_*/16\) the bound
\eqref{co:conj} gives, in the order of the three norms there and
without the divisors \(A,A^2\), upper bounds of
\[
 O_*(\delta M^{80\kappa_{\rm w}})\ \text{ times }\quad
 (Kc_x)^{-1/2},\qquad \ell^{1/2}(Kc_x)^{-1/2},\qquad \ell .
\]
Indeed for a column the change of denominator contributes
\(O(t_*)\) times the old weighted column. For \(1_I\) use the
distance from \(I\), whose weight equals one on the input.
The conversion from \(2\) to \(4,c\) costs \(O(\ell^{1/2})\),
and the dual conversion costs the same. All three displayed
factors are at most \(M^{48}\), since
\(\ell\le M^{31+o(1)}\), \(\beta^{-1}\le M^{61+o(1)}\).
Hölder on the output, at fraction \(\kappa_{\rm w}/100\) of this weight,
proves \eqref{co:weighted} with
\(a'=a_*\kappa_{\rm w}/1600\) and even with \(\delta M^{90\kappa_{\rm w}}\)
in place of \(\xi\). The factor \(1+O(t_*)\) for the new measure
fits this allowance.

\medskip\noindent\textit{Relative error of the spatial form.}
We prove the remaining assertion in \eqref{co:active} at every
frequency. On a periodic rectangular grid with both sides of each
cell comparable to \(\ell\), let \(f_I\) be the \(c\)-mean on \(I\).
Then
\begin{equation}\label{co:grid}
 \sum_I\sum_{x\in I}c_x|f_x-f_I|^2+
     \sum_{I\sim I'}|f_I-f_{I'}|^2
       \lesssim\langle f,\mathcal L f\rangle .
\end{equation}
Indeed by \eqref{cl:reference} the multiplier of
\(\overline{\mathcal L}\) at frequency \(\zeta\) is
\(\ell^{-2}a_0(\zeta)/(e^{-s}+(1-e^{-s})a_0(\zeta))\).
By \eqref{fr:freq}, \(e^s\ge M^d\gg Y\) and
\(\ell^2=e^s K^2/Y\), this dominates
\(\ell^{-2}\min(1,\ell^2|\zeta|^2)\) up to a constant.
The latter bounds the multiplier of
\(\ell^{-4}\sum_{\operatorname{dist}(x,z)\le C_0\ell}|f_x-f_z|^2\) up to a
constant by summing the shift differences. Choose \(C_0\) to cover
adjacent grid cells. The variance identity and Jensen's inequality
give \eqref{co:grid} since \(c_x\asymp\ell^{-2}\) and
\(c(I)\asymp1\). The constants here are independent of the side
exponent and the failure power.

For the symmetric kernel
\(B_{xz}'=K^{-1}\big||C_{xz}^+|^2-|C_{xz}|^2\big|\), we obtain
\[
 \sum_z e^{a'r_{xz}^b} B_{xz}'
      \lesssim_* \delta M^{90\kappa_{\rm w}}c_x .
\]
Use the weighted Euclidean difference of normalized columns and
the unweighted unit norms in Cauchy--Schwarz, with the old weighted
norm for the change of \(c_x\). The difference of forms in absolute
value is bounded by \(\frac12\sum B_{xz}'|f_x-f_z|^2\).
Insert the means of the two cells. The remainders are bounded by
the first sum of \eqref{co:grid} times \(O_*(\delta M^{90\kappa_{\rm w}})\).
For an offset \(v\) in the grid the total kernel from \(I\) to
\(I+v\) is at most
\(O_*(\delta M^{90\kappa_{\rm w}})e^{-c_1(|v|_1/R_s^{\rm len})^b}\).
Translating a shortest coordinate path for this offset gives
\[
 \sum_I |f_I-f_{I+v}|^2\le
       |v|_1^2\sum_{I\sim I'} |f_I-f_{I'}|^2 .
\]
One factor \(|v|_1\) comes from Cauchy--Schwarz and the other
from edge multiplicity. Summing over offsets costs
\(O_*((R_s^{\rm len})^4)\). Thus the relative error is
\(O_*(\delta M^{90\kappa_{\rm w}+4d})=o(\xi)\), completing the proof.
\end{proof}

\subsection{Margins for the next proposal}\label{co:reset}

We spell out how the changes fit the tests of Section~\ref{wa:sec}.
By \eqref{wa:caps}, \(M^{-b_j/4}A\le B^{1/4}\lesssim A\).
Thus the increase in a fourth column norm divided by \(B^{1/4}\)
is at most \(O(M^{-3b_j/4})\) by \eqref{co:weighted}, including
the change of measure. For a smoothing estimate of the form in
\eqref{wa:ordinary}, changing the measure costs a factor \(1+O(\xi)\)
and changing the operator adds at most \(O(\xi)\) to the coefficient
of the second norm. If a decomposition as in \eqref{cl:smooth} is
used, one may conjugate its good part by \([\sqrt{c/c^+}]\), with
the inverse diagonal on the right. This preserves entrywise nonnegativity and
self-adjointness in the new measure. The conjugation changes the
good part in Hilbert norm by \(O(\xi)\) since its old Hilbert norm
is at most \(1+o(1)\). At a join \(\beta\) is constant, so a fixed
extra shift corresponds to the same relative width on its two sides.
The comparison \eqref{co:passive} uses the actual \(N_\omega\) there.

All fixed polynomial weights in \(r_{xz}\) fit a smaller rate in
\eqref{co:weighted}. In \(\rho_{xz}\) a sixth power costs at most
\(O_*(M^{6d})\). This leaves \(o(M^{-b_f})\) in the Euclidean
column bound. From \(30\Lambda\) on we have \(R_s^{\rm len}=1\),
\(J=O(1)\) and \(A=O(M^a)\). At the reduced rate the old weighted
fourth columns and local mixed operators already cost at most
\(M^{4\kappa_{\rm w}}\). Indeed interpolate their unweighted estimates
with the crude bounds \(O_*(\ell^{1/2}/\sqrt{Kc_x})\) and
\(O_*(\ell)\) from the incoming conjugations at the same fraction
\(\kappa_{\rm w}/100\) as above. For a local mixed operator use the distance
from one point in its input rectangle, whose scaled diameter is
bounded. For the changes, \eqref{co:weighted}
directly gives \(O_*(M^{-b_j+2a})=o(M^{-b_f})\), including after
inserting any fixed polynomial at a smaller rate. In particular
this applies from the first time the additional spatial fourth
test is imposed, regardless of its declining allowance. For any
reduced exponent the old conjugated Hilbert bound is preserved by
interpolation with \(\|\omega C_\omega\|\le1\), and the added error
is at most \(\xi\). The reduction of rate depends only on the
incoming endpoint rates and fixed powers. Thus the initial rates
of the next stage can be chosen after fixing the endpoint rates.
At \(s_w\) these same estimates preserve all the terminal
polynomial bounds, with a vanishing change for each fixed order.

\subsection{Real source spaces at a correction}

The next estimate permits us to keep almost all the columns of a
source supported on a prescribed list. It uses the factorization
in \eqref{co:active} before the exterior factors are changed.

\begin{lemma}\label{co:source}
Let \(S\) be a real source matrix supported on a list of \(k\)
distinct sites, with \(\|S\|\le C_0\sqrt Y\), and put
\[
 U=RGS,\qquad \mathcal A=U^*U,\qquad
 F=\sum_x\frac{\|U_{x\cdot}\|_2^4}{K k c_x}.
\]
Suppose \(\|\mathcal A-\Id\|\le\theta\le1/4\).
Set \(b_s=.00009/32\), \(\zeta=M^{-3b_s/4}\).
At any join of Proposition~\ref{co:jump}, including the first,
an orthogonal restriction in real coefficient space costs at most
\(C C_0^2Yk M^{-b_s/2}\) dimensions. After the change of matrix
and right normalization of the remaining columns there is a source
\(S^+\) in the span of \(S\) with
\begin{equation}\label{co:sourceout}
 \begin{aligned}
 \mathcal A^+&=\Id,\qquad
 \|S^+\|\le (1+C(\theta+\zeta))\|S\|,\\
 (F^+)^{1/4}&\le (1+C(\theta+\zeta))(F^{1/4}+C\zeta).
 \end{aligned}
\end{equation}
Here \(F^+\) uses the original \(k\), and \(C\) is independent
of \(C_0\). The restriction can be chosen before the displacement.
\end{lemma}

\begin{proof}
For \(B_0'=R^{-1}S\), \eqref{co:diag} and the support condition give
\[
 \Tr((B_0')^\top\mathfrak H B_0')
 \le C_0^2Y\sum_{x\ \text{on the list}}
            \frac{\mathfrak H_{xx}}{\beta y_x}
 \lesssim C_0^2Yk .
\]
Keep the real spectral space of this matrix up to \(M^{b_s/2}\).
The trace proves the dimension bound. The restriction decreases
each row norm of \(U\), so we use the same notation for the
restricted matrices. Before normalizing, the new output equals
\[
 R^+G^+ S=r(U+E_*),\qquad
 E_*=\mathfrak H^{1/2}F_u\mathfrak H^{1/2}B_0' ,
\]
where \(F_u\) is from \eqref{co:sand}. The restriction ensures
\(\|\mathfrak H^{1/2}B_0'\|\le M^{b_s/4}\). Since
\(\|F_u\|\le M^{-b_s}\), \(\|E_*\|\le\zeta\) and
\(\|(E_*)_{x\cdot}\|_2\lesssim\zeta\sqrt{Kc_x}\) by
\eqref{co:diag}. There are at most \(k\) columns by the Gram lower
bound, so
\[
 \sum_x\frac{\|(E_*)_{x\cdot}\|_2^4}{K k c_x}
   \lesssim \zeta^2\|E_*\|_{\rm HS}^2/k\le C\zeta^4 .
\]
The factor \(r\) cancels against \(c^+_x=r_x^4c_x\) in the
fourth power. Minkowski's inequality now gives the additive error
in \eqref{co:sourceout}. The new Gram differs from the restricted
old one by \(O(\zeta)\) in operator norm. It is real symmetric by
the identity \(S^\top(\Im G^+)S\). Right multiplication of the
source by its positive inverse square root costs a factor at most
\(1+C(\theta+\zeta)\) in both norms. All choices can be made Borel,
using the spectral projection and Gram--Schmidt on its projected
coordinate vectors in a fixed order.
\end{proof}

\section{Source spaces on characteristic lists}\label{pa:sec}

We return to the central range $|E|\le M^{-.003}$ and the
schedule \eqref{intro:schedule}. The inverse tests in
Section~\ref{re:sec} require a lower bound of order $Y^{-1}$
on the scaled imaginary resolvent restricted to
most directions of a list of sites. We first obtain this bound for
one prescribed list on a comparison square. The list may be specified
from the past before drawing a fresh proposal.

\begin{definition}[Characteristic lists]\label{pa:lists}
At level $l$ use $n=n_l$, $h$ and $H$ from \eqref{intro:schedule}.
Choose a root and one of the two horizontal orientations, writing the
oriented displacement from a current site as
\[
 (x_1,x_2)=(p_1+p_2,p_1-p_2).
\]
Thus $p_1,p_2$ are both integers or both half-integers. For each of
$n$ steps choose the next site in the forward square
$0\le p_1,p_2\le h+1/2$ with $p_1+p_2\ge h/2$. Any such sequence
is a chain. To form a list, select at least $n/15$ steps on which
the next site is at $q=q_*$
on one common ray type
\[
 (p_1,p_2)=(q,0),\quad (0,q),\quad\text{or}\quad(q,q),
 \qquad q_*\in[h/2,h]\cap\Z.
\]
The endpoint $q_*$ may vary from step to step. For each selected
step retain a contiguous interval of integers in
$[1,q_*]$ of length between $H/3$ and $H$. Their sites in order
form the list $D$ of size $k$. Write $\iota_D$ for the coordinate
inclusion. The transition density retains its subscripts $D_{xz}$.
\end{definition}

The horizontal advance is in $[h/2,2h+1]$, so all squares containing
a given site start within a horizontal interval of length $2h+1$.
This gives multiplicity at most seven. The bounds
\begin{equation}\label{pa:size}
 k_l/1000\le k\le k_l,\qquad
 M^{.0009}\le k\le M^{.991},\qquad
 \operatorname{diam}(\{\text{root}\}\cup D)
 \lesssim nh\lesssim k\Lambda<M^{.992}
\end{equation}
follow from the schedule, with the final bound also valid for the
whole chain. All sites can be taken in a single lift. There are at most
$2(C(h+1)^2)^n$ oriented chains per root. The choices of steps and
intervals add at most a polynomial factor per step. Thus the logarithm
of the number of lists on one comparison square at level $l$, including
the root, is $O_{B_0}((T_l+1)\Lambda)$. We count each choice of
intervals once, independently of which values on it are large.

After reflection and possibly interchanging the two characteristic
coordinates, the integers
\[
 a_j=x_{j,1}+x_{j,2},\qquad b_j=x_{j,1}-x_{j,2}
\]
on the list are respectively strictly increasing and nondecreasing.
Indeed both projections are nondecreasing between successive roots,
and the projection increasing on the common ray advances strictly
from its root to the first retained site. In particular the sites are
distinct. We have $b_k-b_1\lesssim k\Lambda$ and $O(kM^{-.001})$
intervals with total variation $O(k)$ in $(a,b)$ within them.

\begin{proposition}\label{pa:prop}
For each prescribed $D$ there are measurable tests on the
first proposal through $s_0$ and on every subsequent proposal through
$s_w$, including the ordinary tests of Sections~\ref{cl:sec}
and~\ref{wa:sec}. On each reached history the conditional success
probability on the fresh law exceeds $1/2$. Given successful proposals
and any intervening corrections allowed by Section~\ref{co:sec},
after the last correction there is a real subspace
$\mathcal E\subset\R^k$ of dimension $k-o(k)$ such that
\begin{equation}\label{pa:goal}
 \langle \iota_D v,(\Im G)\iota_D v\rangle
       \ge (c_*/Y)\|v\|^2\qquad (v\in\mathcal E).
\end{equation}
In particular the codimension is at most $k/1000$ for large $M$.
The constants and error bounds are uniform over the lists.
\end{proposition}

In this section $S$ denotes a real source matrix with at most $k$
columns supported on the list. In scaled units put
\begin{equation}\label{pa:tests}
\begin{aligned}
 U&=RGS,\qquad \mathcal A=U^*U=S^\top(\Im G)S,\qquad \mu=k/K,\\
 \varphi_x&=\frac{\|U_{x\cdot}\|^2}{Kc_x}
     =\frac{\|(GS)_{x\cdot}\|^2}{y_x},\qquad
 I=\sum_x c_x\varphi_x^2=\frac{\beta}{K}\sum_x\|(GS)_{x\cdot}\|^4,
 \qquad F=I/\mu .
\end{aligned}
\end{equation}
The Ward identity and symmetry make $\mathcal A$ real symmetric.
We will keep $\mathcal A$ close to the identity, with
$\|S\|\lesssim\sqrt Y$. The quantity $F$ controls the expected
dimension loss of the required restrictions.

\subsection{Free directions}

We construct $k-o(k)$ columns at $s=0$ with
\begin{equation}\label{pa:initial}
 \mathcal A=\Id,\qquad \|S\|\lesssim\sqrt Y,\qquad
 F\lesssim D_0^4/Y,\qquad D_0=\log Y .
\end{equation}
Temporarily use the physical free matrix $G_*=(A-z)^{-1}$, where
$A$ denotes adjacency. We first find a real subspace of codimension
$o(k)$ on which $\iota_D^{\top}(\Im G_*)\iota_D$
is bounded below by a fixed positive constant.

\paragraph{A lower bound along the free level curves.}
Discard indices whose $a_j$ lies in any integer interval $J$ with
$\sigma(J)>M^{.0002}|J|$, where $|J|$ counts integers and
\[
 \sigma=\sum_{j=2}^k (b_j-b_{j-1})\delta_{a_j}.
\]
There are finitely many such intervals. Select disjoint ones in
decreasing order of length, skipping those intersecting an earlier
choice. The triples of the selected intervals cover the union.
Since the $a_j$ are distinct, the cost is at most
$3M^{-.0002}\sigma(\Z)=o(k)$ indices. On the survivors
\[
 b_j-b_i\le M^{.0002}(a_j-a_i)\qquad(i<j)
\]
by testing the interval $[a_i+1,a_j]$.

Use continuous Haar measure in the cover
$(u,v)\mapsto(u+v,u-v)$ with symbol $4\cos u\cos v$.
Choose an even smooth $\pi$-periodic cutoff $0\le\chi\le1$
vanishing at $|\cos u|\le D_0^{-1}$ and equal to one at
$|\cos u|\ge 2D_0^{-1}$, with $j$th derivatives $O(D_0^j)$
for $j\le2$. On its support set, for $|\theta|\le1$,
\[
 v_\theta(u)=\arccos\frac{\alpha+\theta\eta}{4\cos u},
 \qquad
 \max_{0\le j\le3}|\partial_u^j(v_\theta-\pi/2)|
       \lesssim M^{-.003}D_0^4 .
\]
This follows by differentiating, since $|\alpha|+\eta\lesssim
M^{-.003}$ and the arccosine argument stays in $[-1/2,1/2]$.
Along this branch the imaginary multiplier times $|\dd v|$ is
$\dd\theta/(4|\cos u|\sin v_\theta(1+\theta^2))\ge\dd\theta/8$
with positive integration measure. Hence the continuous Gram
dominates $c\int_{-1}^1 B_\theta\,\dd\theta$, where
\[
 (B_\theta)_{ij}=\int\chi(u)
 e^{\ii((a_i-a_j)u+(b_i-b_j)v_\theta(u))}\frac{\dd u}{2\pi}.
\]
Let $B_*$ denote the same matrix at constant phase $v=\pi/2$.
For $m'=|a_i-a_j|>0$ the entry difference is
$O(m'M^{-.0028}D_0^4)$ by the slope bound. The phase divided by
$a_i-a_j$ has derivative of modulus at least $1/2$ and bounded
second and third derivatives. Integrating twice by parts therefore
bounds both entries by $O(D_0^2/(m')^2)$. There are at most two
entries at each separation per row. The diagonals agree, so splitting
at $M^{.0001}$ gives
\[
 \|B_\theta-B_*\|\lesssim D_0^4 M^{-.0026}+D_0^2 M^{-.0001}=o(1).
\]
Without the cutoff the constant-phase functions are orthonormal.
Thus $0\preceq\Id-B_*\preceq\Id$ with trace $O(k/D_0)$.
Moreover $B_*$ is real since the odd Fourier coefficients of $\chi$
vanish and $a_j,b_j$ have the same parity. Delete the eigenspaces of
$\Id-B_*$ above $1/2$, at a cost of $O(k/D_0)$ dimensions.
For a square of side $L$ the operator error in replacing the entire
continuous Gram by the torus Gram is
\[
 O\big(kL^{-1}(\eta^{-2}+M^{.992}\eta^{-1})\big)=o(1),
\]
by bounding first derivatives in the original momenta, using
\eqref{pa:size} and $L\gg\ell_{s_w}$. This proves the lower bound.

\paragraph{Uniform control of the free rows.}
We further restrict the space so that every row of $G_*\iota_D$
has norm $O(D_0^2)$ there. Split the surviving sites of each retained
interval by parity of $a$ and then by the intervals
$[jD_0,(j+1)D_0)$ in $a+b$. Monotonicity and the total variation
within the original intervals give $O(k/D_0+kM^{-.001})$ nonempty
parts. In each impose zero sum of the coefficients with signs
$(-1)^{(a+b)/2}$. Connect consecutive sites of that part by steps
of length two first in $a$ and then in $b$. Intermediate sites carry
coefficient zero. The sign changes on every edge, so signed partial
sums along the path express each retained input as
\begin{equation}\label{pa:edges}
 \iota_D v=\sum_e w_e(\delta_{e^-}+\delta_{e^+}),\qquad
 \sum_e |w_e|^2\lesssim D_0^2\|v\|^2 .
\end{equation}
Indeed the signed coefficients telescope as differences on the
path and each path has $O(D_0)$ vertices. There are $O(k)$ edges
in all, since no edge crosses a gap between parts.

For an $a$-edge the Fourier factor at its midpoint is multiplied by
$2\cos u$. Write $q=4\cos u$. The $m'$th Fourier coefficient in
$v$ of $(q\cos v-z)^{-1}$ equals $A(u)r(u)^{|m'|}$, where
\[
 q(r+r^{-1})=2z,\qquad |r|<1,\qquad
 A=(qr-z)^{-1},\qquad |A|=|q^2-z^2|^{-1/2}.
\]
Indeed the first equation is the homogeneous recurrence away from
zero, decay selects the interior root, and the equation at zero
fixes $A$. The set $q=0$ is negligible. We have
\begin{equation}\label{pa:slice}
 \int |2\cos u\,A(u)|^2\frac{\dd u}{2\pi}
 \lesssim 1+|\alpha|\log(1+|\alpha|/\eta)\lesssim1 .
\end{equation}
For $|q|\ge2|\alpha|$ use $|q^2-z^2|\ge q^2-\alpha^2+\eta^2$.
On the complementary interval the density in $q$ is bounded and
factorization gives
$q^2/|q^2-z^2|\le 4|\alpha|/\sqrt{(|q|-|\alpha|)^2+\eta^2}$.

Order the $a$-edges by their $b$-coordinate $b_e$. For the prefix
$b_e\le b_x$ use the Poisson probability on the circle, with moments
\[
 \int e^{\ii jv}\frac{1-|r(u)|^2}{|e^{\ii v}-r(u)|^2}
       \frac{\dd v}{2\pi}=r(u)^j,\qquad j=b_x-b_e\ge0 .
\]
For the suffix use the reflected probability, giving $r(u)^{|j|}$
for $j<0$.
Together with uniform $u$ these give two probability measures,
independent of the output $x$. With $a_e$ denoting the midpoint,
the contribution of either part to the row is the integral of
\[
 2\cos u\, A(u)e^{\ii(a_xu+b_xv)}
       \sum_{e\ \mathrm{in\ part}}w_e e^{-\ii(a_eu+b_ev)}.
\]
By \eqref{pa:slice} its modulus is bounded by a constant times the
$L^2$ norm of the sum. The $b$-edges give the same two estimates
after exchanging coordinates.

For each of these four maps, restrict the real edge space so that
all its prefix norms are at most $D_0$, taking reverse order for
suffixes. To see this, append one coordinate vector at a time to
the currently retained space. View the target $L^2$ as real and
delete eigendirections of the squared image form above $D_0^2$.
The trace increases by one at each addition, since each individual
exponential has modulus one. Thus the total codimension is at most
the number of edges divided by $D_0^2$. Each earlier bound persists
because the appended coordinates have zero projection onto that
prefix. Pull back the four restrictions by \eqref{pa:edges}. The
additional codimension is $o(k)$ and the row bound on real unit
inputs is $O(D_0^2)$. Separating real and imaginary parts costs at
most $\sqrt2$ in passing to the Euclidean norm of a complex row.

Lift $x$ within $L/2$ of the root in both physical coordinates.
Shifting each Fourier contour by imaginary part of modulus
$c\eta$ in the decaying direction bounds the infinite kernel at
displacement $z'$ by $C\eta^{-1}e^{-c\eta|z'|}$. Indeed the change
of symbol is at most $\eta/2$ for small $c$. Periodization thus
costs at most a polynomial times $e^{-c'\eta L}$ in the row bound.
On the resulting real space take an orthonormal frame and multiply
on the right by the inverse square root of its physical Gram.
The resulting physical source $S_*$ has norm $O(1)$ by the lower
bound. Set $S=\sqrt Y S_*$. Since $G(0)=G_*/Y$ and $y(0)=1$,
we have $\mathcal A=\Id$, $\sup_x\varphi_x\lesssim D_0^4/Y$ and
$\sum c_x\varphi_x\le\mu$. This proves \eqref{pa:initial}.

\subsection{The two drift estimates}

We estimate the fourth moment $I$ and the Gram deviation
$\mathcal H=\Tr(\mathcal A-\Id)^2$ on a continuous proposal.
Start with $\mathcal A=\Id$, and fix two barriers in $[1/2,2]$
strictly on either side of one. At first contact orthogonally
delete all eigendirections of $\mathcal A$ reaching either barrier.
Keep $S$ fixed between contacts. We always have
$\|U\|\le\sqrt2$ and $\sum c_x\varphi_x=\Tr\mathcal A/K\le2\mu$.
Both tests decrease
weakly at deletions, and $\mathcal H$ drops by the squared distance
to one per deleted eigenvalue. At an ordinary failure set both
tests to zero for the remainder of the proposal. All expectations
are taken on the original proposal, conditional only on its initial
history.

Let $\mathfrak D$ denote the continuous drift rate. In this section
put $\varepsilon=J_0/K$ and $b=\sqrt\varepsilon+\|\mathcal V\|$, dropping
the nonnegative $\|v\|_\infty$ from \eqref{cl:envelope}. Up to
the stop we claim
\begin{equation}\label{pa:ito}
\begin{aligned}
 \mathfrak D I
 &\le -I+2\langle\varphi,\mathcal P\varphi\rangle_c
       +C b\sqrt{\mu I}+C\varepsilon\mu,\\
 \mathfrak D\mathcal H
 &\le C K I+
   \min\{C k\|\mathcal V\|,\ \mathcal H+C k\|\mathcal V\|^2\}.
\end{aligned}
\end{equation}
The identity for $I$ in \eqref{pa:tests} leaves only the prefactor
derivative $-I$ and the derivatives of $GS$. In the latter terms
divide each row by its current $\sqrt{y_x}$, frozen when taking
the differential. The resulting row $q_x$ has squared norm
$\varphi_x$. Its noise and drift are the rows of
\[
 -[Kc]^{-1/2}C[\xi]U,\qquad [Kc]^{-1/2}C\mathcal V U ,
\]
respectively, by \eqref{cl:coeff}. These are the identities
\eqref{eq-A4-4-68} and \eqref{eq-A4-4-70} with inverse variance parameter $K$,
reserve $\beta$ and $t=s-\log Y$. In the primed notation there
$G'=KG$ and $R_0=R/\sqrt K$, so the frozen products agree.
Here we only use boundedness of $(\Id-Q)^{-1}$ from
\eqref{cl:comparison} and \eqref{wa:ordinary}. Indeed by diagonal
similarity,
\[
 \E_s\,\xi\xi^*\preceq C'[Kc]^{-1},\qquad
 \E_s|\xi_x-Z_x|^2
   =\E_s|(\mathcal Q\xi)_x|^2
   \lesssim\sum_z\frac{\mathcal P_{xz}^2}{Kc_z}\le\varepsilon .
\]
These bounds also apply when $\|Q\|$ is initially one.

The row norm of the drift is at most $\sqrt2\|\mathcal V\|$
by Ward. Write $N_x$ for the full row noise. Replacing $\xi$
by $Z$ gives mean square rate $(\mathcal P\varphi)_x$.
For the difference the rate is $O(\varepsilon)$ by $\|U\|\le\sqrt2$ and
$\sum_z|C_{xz}|^2=Kc_x$. Thus the term
$2\varphi_x\E_s\|N_x\|^2$ for the full noise contributes at most
\[
 2\langle\varphi,\mathcal P\varphi\rangle_c+
 C\sqrt{\varepsilon\mu I}+C\varepsilon\mu .
\]
Indeed $\sum c_x\varphi_x\sqrt{(\mathcal P\varphi)_x}
\le\sqrt{2\mu I}$ by Cauchy--Schwarz and contraction. The drift
contribution is $O(\|\mathcal V\|\sqrt{\mu I})$ in the same way.
For the remaining Hessian term put $\Pi=UU^*$. The covariance
bound gives
\[
 4\sum_x c_x\E_s(\Re\langle q_x,N_x\rangle)^2
 \lesssim K^{-2}\sum_{x,z}D_{xz}|\Pi_{xz}|^2
 \le 2\sqrt{\varepsilon\mu I}.
\]
In fact $\sum|\Pi_{xz}|^2\le4k$ and
$|\Pi_{xz}|^2\le K^2c_x c_z\varphi_x\varphi_z$.
Cauchy--Schwarz now gives the result since
$\sum_{x,z}c_xc_z D_{xz}^2\varphi_x\varphi_z\le J_0 I$
by symmetry. This proves the first line of \eqref{pa:ito}.

Using $\mathcal A=S^\top(\Im G)S$ gives noise
$-\Im(U^\top[\xi]U)$ and drift $\Im(U^\top\mathcal V U)$.
The squared Hilbert--Schmidt rate is bounded by
$C\sum_x\|U_{x\cdot}\|^4/(Kc_x)=CKI$ by the same covariance
estimate. The drift has norm at most $2\|\mathcal V\|$.
Pair it with $2(\mathcal A-\Id)$ using either the operator norm
of the deviation or its Hilbert--Schmidt norm and Young's
inequality. This proves the second line.

\subsection{The proposal up to the first correction}

Starting from \eqref{pa:initial}, we will reach $s_0$ with
$F=o(1)$ and $o(k)$ deletions with probability $1-o(1)$.
Take barriers $1/2,2$. Set
\[
 s_*=\log Y-20\log D_0,\qquad
 \delta=D_0^6/\sqrt Y,\qquad R_f=\exp(D_0^{22})=M^{o(1)} .
\]
By \eqref{cl:envelope}, truncating the integrals at the ordinary
stop gives
\[
 \int_0^{s_*} b\,\dd s\lesssim_*\delta,\qquad
 \int_0^{s_*}\varepsilon\,\dd s\lesssim\delta^2,\qquad
 \int_{s_*}^{s_0}(b+\varepsilon)\,\dd s=o(1).
\]
Up to $s_*$, contraction in \eqref{pa:ito} yields
$\mathfrak D X\le C b\sqrt X+C\varepsilon$ for $X=e^{-s}F$.
Use $\sqrt X\le X/\delta+\delta$ and the integrating factor
$\exp(-C\int_0^s b\,\dd r/\delta)$ with stopped integral.
It stays bounded below by a fixed positive constant. Since
$X(0)\lesssim\delta^2$ and all jumps are downward, taking
expectations gives
\begin{equation}\label{pa:early}
 \sup_{s\le s_*}\E X(s)\lesssim_*\delta^2,\qquad
 \E F(s_*)+\E\int_0^{s_*} F(s)\,\dd s
          \lesssim_* e^{s_*}\delta^2=D_0^{-8}.
\end{equation}
All drift integrations here can first be localized and then
passed to the limit by nonnegativity and Fatou's lemma.

For $s_*\le s\le s_0$ use the refinement following
\eqref{cl:inj} with $\theta=1/8$,
$e^s/Y\ge D_0^{-20}$ and $\|\varphi\|_{L^1(c)}\le2\mu$. It gives
\[
 \langle\varphi,\mathcal P\varphi\rangle_c
 \le I/8+C R_f^2\mu^2 .
\]
In particular \eqref{pa:ito} implies
$\mathfrak D F\le-3F/4+C R_f^2\mu+C b(1+F)+C\varepsilon$.
Multiply by $\exp(-C\int_{s_*}^s b\,\dd r)$ and retain the
negative term in the integration. By \eqref{pa:early},
\[
 \E F(s_0)+\E\int_{s_*}^{s_0} F(s)\,\dd s
 \lesssim_* D_0^{-8}+R_f^2\mu\Lambda+o(1)=o(1),
\]
since $\mu\le k_J/K=O(M^{-.0095}\Lambda)$.
Each deletion costs at least $1/4$ in $\mathcal H$, initially
zero. The second line of \eqref{pa:ito} therefore bounds the
expected deleted fraction by
$C\E\int_0^{s_0}(b+F)\,\dd s=o(1)$, with integrands stopped.

Markov's inequality provides vanishing deterministic tolerances
for the terminal $F$ and the deleted fraction with failure $o(1)$.
Include the ordinary tests of Proposition~\ref{cl:out}. On success
multiply $S$ on the right by $\mathcal A^{-1/2}$ on its remaining
columns. This restores the identity Gram at cost at most $\sqrt2$
in source norm and four in $F$. Thus just before the correction
at $s_0$ we have $k-o(k)$ columns with $\|S\|\lesssim\sqrt Y$
and $F\le f_{\rm start}=o(1)$.

\subsection{Successive proposals and corrections}

We finish the proof of Proposition~\ref{pa:prop} by bounding
the sum of the dimension losses and the product of the norm
increases. Write $d_0=10^{-10}$ and $b_M=M^{-d_0/13}$.
On a fresh stage in $[s_0,s_w]$, up to the ordinary stop,
\eqref{wa:ordinary} gives
\[
 \varepsilon+\|\mathcal V\|^2+\mu\le b_M,\qquad
 \langle\varphi,\mathcal P\varphi\rangle_c\le I/8+C\mu^2 .
\]
Indeed the first bound absorbs the factor $(1+\Lambda)^2$ in
the drift square using $\varepsilon\le M^{-d_0/12}$. For the second,
pair the smoothing estimate there with $\varphi$ and use
Young's inequality. At each stage start assume $\mathcal A=\Id$
and $F\le f$. Use barriers $1\pm\theta$ with $0<\theta<1/4$.
By \eqref{pa:ito}, spending $.01 F$ on the square root term,
$\mathfrak D F\le-.74 F+C b_M$. Thus for a stage of length
$a'\in[L_0,2L_0]$,
\begin{equation}\label{pa:stage}
 \E F_{\rm end}\le e^{-.74a'} f+C b_M,\qquad
 \E\int_{\rm stage} F\,\dd s\lesssim_* f+b_M,\qquad
 \E N_{\rm del}\lesssim_* k(f+b_M)/\theta^2 .
\end{equation}
Here $F_{\rm end}$ is zero on ordinary failure, and $N_{\rm del}$
counts deletions before the end or that failure. The last bound
follows by integrating the second drift inequality in \eqref{pa:ito}
with factor $e^{-r}$ in elapsed stage time $r$. Each deleted
direction lowers the weighted test by at least $e^{-2L_0}\theta^2$,
and $KI=k F$.

For the deterministic update use Lemma~\ref{co:source}, with
$b_s=.00009/32$ and $\zeta=M^{-3b_s/4}$. The diagonal hypothesis
at the first join is \eqref{cl:passive} and subsequently follows
from the passive bound in \eqref{wa:ordinary} by \eqref{co:dyad}.
With a fixed source norm cap $C_0\sqrt Y$ and
$\|\mathcal A-\Id\|\le\theta$, restriction followed by correction
and normalization costs $O(C_0^2Yk M^{-b_s/2})$ columns.
The $F$ of that lemma agrees with \eqref{pa:tests} since we
keep the original $k$ in $\mu$. By \eqref{co:sourceout} the
new Gram is the identity, $F^{1/4}$ incurs an additive error
$O(\zeta)$, and both $F^{1/4}$ and $\|S\|$ incur a factor
$1+O(\theta+\zeta)$.
At $s_0$ use $\theta=0$ after the first normalization. Hence
the first stage after $s_0$ starts with
$F\le f_{\rm in}=O(f_{\rm start}+\zeta^4)=o(1)$.

Number the remaining stages from $j=0$ and set
\[
 f_j=\Lambda^{-4}+.995^j f_{\rm in},\qquad
 \theta_j=f_j^{1/3}.
\]
Use $f=f_j$ and $\theta=\theta_j$ in \eqref{pa:stage}.
In addition to the ordinary proposal tests, require before any
correction
\[
 F_{\rm end}\le .985 f_j,\qquad N_{\rm del}\le C_* k f_j^{1/3}.
\]
Since $b_M=o(\Lambda^{-4})$ and $L_0\ge1$, the probability of
violating the first bound on ordinary success is at most
$e^{-.74}/.985+o(1)<.485$. A fixed sufficiently large $C_*$
makes the second failure probability at most $.005$.
Proposition~\ref{wa:prop} gives ordinary failure probability
$o(1)$, proving the required conditional probability bound.
All contact times are stopping times. Orthogonal restrictions,
choice of a real basis by coordinate pivoting and positive inverse
square roots are Borel operations, and there are at most $k$
deletions.

On success, \eqref{co:sourceout} gives
$F^+\le(.985+o(1))f_j\le f_{j+1}$, uniformly since
$\zeta=o(\Lambda^{-1})$. Over the $O_*(\Lambda)$ stages,
\[
 \sum_j\theta_j=O_*(\Lambda^{-1/3}+f_{\rm in}^{1/3})=o(1).
\]
Thus the product of the source norm factors in \eqref{co:sourceout}
is $1+o(1)$, which closes the norm cap with twice the constant
before the first correction. The additional dimension loss
including that correction is
$O_*(k\sum_j\theta_j+kY\Lambda M^{-b_s/2})=o(k)$.
Finally let $\mathcal E$ consist of the list coordinates of
the range of the last $S$. It has dimension $k-o(k)$ because
$S^\top(\Im G)S=\Id$. The same identity and
$\|S\|\lesssim\sqrt Y$ give \eqref{pa:goal}, completing the proof.

\section{From overlapping squares to one field}\label{as:sec}
In the final assignment many tests use the same physical increment.
We separate two facts used for every assignment. The Gaussian cost
of approaching a proposal of probability at least one half has an
exponential moment. Once the chosen corrections agree on shared
cells, the positive solutions on the comparison squares determine a
solution on the large torus with uniform bounds. The choice of the
corrections and the transfer of the list spaces are made in
Sections~\ref{startC} and~\ref{startM}.

\subsection{The cover and the estimates to be transferred}

Call the torus of side $L_*$ the host. With $B_0=30C_1>250\cdot100$,
split each of its axes into $\lfloor L_*/\lceil M^{B_0}\rceil\rfloor$
consecutive intervals as equal in length as possible. Their lengths
are $N_{\rm tile},N_{\rm tile}+1$, where $N_{\rm tile}\sim M^{B_0}$.
Index the resulting product tiles by $a$ on the periodic grid. The
\emph{primary square} of $a$ is a periodic square of side
$6N_{\rm tile}$ containing the three by three window of whole tiles
centered on $a$. Split the unused length on each axis equally up to
rounding between its two ends. All sites outside the window are
private to this square. Each shared tile occurs on nine squares,
with identical lifted labels.

Locally index the intervention times of Section~\ref{wa:sec} by
$s_{-1}=0<s_0<\dots<s_n=s_w$, with $n=O(\Lambda)$ and $s_{-1}$
the starting time. At $s_j$ for $j\ge0$ subdivide each
interval, also each private padding interval, into nearly equal parts
of lengths in $[\ell_{s_j}/3,\ell_{s_j}]$, using the same subdivision
in all copies of a shared interval. This is possible since
$\ell_{s_w}=M^{31+o(1)}$. The product cells have bounded packing in
units of $\ell_{s_j}$, and each shared cell lies in a single tile. For
the final grid, $I\sim I'$ denotes horizontal or vertical adjacency
and $f_I$ denotes the $c$-mean on $I$.

\paragraph{The cost of one proposal.}
Put $\beta_j=\beta(s_j)$ and $v_j=(\beta_{j-1}-\beta_j)/Y^2$,
the physical increment variance. Write $Z$ for the entire physical
endpoint increment of a fresh primary proposal divided by $\sqrt{v_j}$.
For a prescribed test $D$ on a fresh auxiliary copy assume a
success probability at least $1/2$. Project the successful part of
its law to these standardized endpoint coordinates. The resulting measure
$\sigma_D$ is dominated by standard Gaussian measure $\gamma$ and
has mass at least $1/2$. Define
\[
 b_{j,D}(z)=(1+\operatorname{dist}(z,\supp\sigma_D))^2 .
\]
The distance is jointly measurable, since it is less than $r>0$
exactly when $\sigma_D(B(z,r))>0$. It is 1-Lipschitz and vanishes
on Gaussian mass at least $1/2$. The lower tail from
\eqref{eq-A12-12-487} bounds its mean by $\sqrt{2\log 2}$.
Integrating the upper tail gives, with numerical $c_0,C_0>0$,
\begin{equation}\label{as:dist}
 \int e^{c_0 b_{j,D}}\,\mathrm d\gamma\le C_0 .
\end{equation}
This applies to any such Gaussian submeasure, in any dimension.

\begin{lemma}[Transfer to the host]\label{as:entrance}
Suppose all primary squares agree on common tiles, with identical
hopping and identical cell corrections there. Assume that the
primary matrices and the assembled matrix have range and absolute
row sums at most $M^{100}$. On each primary square at $s_w$ assume
a positive root with $\|\nu-m/Y\|_\infty+\|Q\|=o(1)$ and the
bounds \eqref{as:spatial} and \eqref{as:form} below, with common
constants and with all fixed orders required in the proof.
Then on the host the following conclusions hold.
At $\beta=\beta(s_w)$ the reference has a positive solution with
$\|\nu-m/Y\|_\infty+\|Q\|=o(1)$, so $c_x=(1+o(1))\ell^{-2}$
uniformly. For any prescribed finite set of nonnegative orders $b,v$,
with $\rho_{xI}=d(x,I)/\ell$,
\begin{equation}\label{as:spatial}
 J_b\le C_b,\qquad \|C\|_{\mix}+
 \sup_{I,\,S_0\in\{C,C^*\}}
 \big\|[(1+\rho_{\cdot I})^v]S_0 1_I\big\|_{\mix}\le C_v .
\end{equation}
The two forms satisfy
\begin{equation}\label{as:form}
 \mathcal E(f):=\tfrac12\sum_{x,z}c_x\mathcal P_{xz}|f_x-f_z|^2
 \asymp
 \mathcal D_c(f):=\sum_I\sum_{x\in I}c_x|f_x-f_I|^2
                    +\sum_{I\sim I'}|f_I-f_{I'}|^2 .
\end{equation}
The low order constants can be fixed before $B_0$.

\end{lemma}

\subsection{Interior comparison and the host equation}
\begin{proof}[Proof of Lemma~\ref{as:entrance}]

We next construct a single solution of the implicit equation on the
host. All objects below are at $s_w$ in scaled units. Write
$\operatorname{negl}$ for $O_A(M^{-A})$ for every fixed $A$,
uniformly in position.

On any primary square or on the host write $\mathcal H$ for the
corrected scaled Hamiltonian and, for $\min\Im u\ge1/2$, set
\[
 G(u)=(\mathcal H-\beta[u])^{-1},\quad F(u)=\diag G(u),\quad
 Q(u,v)_{xz}=\beta G(u)_{xz}G(v)_{xz}.
\]
By symmetry $F(u)-F(v)=Q(u,v)(u-v)$. Put $Z=M^{100}$, so
$\beta^{-1},\ell^2$, the range and the absolute row sums are at most
$Z$. For a real 1-Lipschitz $\phi$, conjugation by $[\exp(\theta\phi)]$
with $\theta=Z^{-8}$ changes the pencil in norm by at most
$Z(e^{\theta Z}-1)$ by Schur's test. Since $\|G(u)\|\le 2/\beta$,
taking distance functions gives
\begin{equation}\label{as:local}
 |G(u)_{xz}|\le4Z^2 e^{-\theta d(x,z)} .
\end{equation}
If $\|Q(u,v)\|\le1/2$, conjugating $Q(u,v)$ at rate $\theta'=Z^{-34}$
changes it by at most $C Z^4\theta'\theta^{-3}=o(1)$, by summing
shells of size $O(1+j)$ at distance $j$. Thus
\begin{equation}\label{as:inverse}
 \big|(\Id-Q(u,v))^{-1}_{xz}\big|\le4 e^{-\theta'd(x,z)},\qquad
 \|(\Id-Q(u,v))^{-1}\|_{\infty\to\infty}\le C Z^{68}.
\end{equation}

For a primary root $u$ and any $v$ within $o(1)$ of $u$ in supremum
norm, the premise in \eqref{as:inverse} holds. Indeed the primary data
give $u=m/Y+o(1)$, $y=\Im u=1+o(1)$ and $\|Q(u,u)\|=o(1)$.
Writing $e=(v-u)/y$,
\[
 RG(v)R=(\Id-C[e])^{-1}C,\qquad
 \|(RG(v)R-C)e_x\|_2\lesssim\|e\|_\infty\|Ce_x\|_2 ,
\]
where $e_x$ is a coordinate vector. Use $\|C\|\le1$ and
$\|Ce_x\|_2^2=\beta y_x^2$. Consequently every row and column of
$G(v)-G(u)$ has Euclidean norm $o(\beta^{-1/2})$, and those of
$G(u)$ have norm $O(\beta^{-1/2})$. Cauchy--Schwarz bounds both
absolute Schur sums of $Q(u,v)-Q(u,u)$ by $o(1)$.

For a common rectangle $U$ of whole shared tiles let $J_U$ identify
the second domain with the first on $U$, acting as zero elsewhere.
The exact identity is
\begin{equation}\label{as:overlap}
 G_1J_U-J_UG_2
 =G_1\big(J_U\mathcal H_2-\mathcal H_1J_U
                 +\beta([u_1]J_U-J_U[u_2])\big)G_2 ,
\end{equation}
where $G_i=G_i(u_i)$. The first two terms in parentheses involve
only bonds crossing the boundary of $U$. Set $r_*=Z^{40}$.
Whenever the fields agree up to $\operatorname{negl}$ on a ball
of radius $r_*$ inside $U$, the inverse rows and columns at its
center agree to that precision. For near terms use the polynomial
operator norms in \eqref{as:overlap}, and for far terms use
\eqref{as:local} on the tested row or column. The conclusion includes
absolute sums with any fixed polynomial distance weight, by restricting
outputs to a smaller common ball and summing the two tails separately.

For two primary roots $\nu_1,\nu_2$ put $v=\nu_2$ at depth at least
$r_*$ in $U$ and $v=\nu_1$ elsewhere on the first square. The common
scalar approximation gives $\|v-\nu_1\|_\infty=o(1)$. At depth
$3r_*$ the preceding comparison makes $F_1(v)-v$ negligible, and
everywhere it is polynomially bounded. Apply \eqref{as:inverse} to
\[
 (\Id-Q_1(\nu_1,v))(\nu_1-v)=F_1(v)-v .
\]
At depth $5r_*$ the two roots therefore agree to negligible error.
This argument uses the corrected terminal fields alone.

On each core tile set $\widehat\nu$ equal to its central primary
root. Throughout the $N_{\rm tile}/3$ neighborhood of any tile this
field agrees up to negligible error with that tile's primary root.
Indeed at points belonging to a neighboring core the overlap of the
two windows extends at least $N_{\rm tile}/2$ around the point.
It follows from \eqref{as:overlap} that
$\|F(\widehat\nu)-\widehat\nu\|_\infty=\operatorname{negl}$ on the
host. Rows and columns of the trial inverse agree to that accuracy
with their local counterparts in the $N_{\rm tile}/4$ neighborhoods.

To prove $\|\widehat Q\|=o(1)$ for $\widehat Q=Q(\widehat\nu,\widehat\nu)$,
take all translates $S_b$ of a square of side
$\lfloor N_{\rm tile}/10\rfloor$ and set $\chi_b=1_{S_b}/\sqrt{|S_b|}$.
Every compression to $S_b$ has norm $o(1)$ by local comparison.
Since $\sum_b\chi_b^2=1$, Cauchy--Schwarz on two test vectors gives
$\|\sum_b[\chi_b]\widehat Q[\chi_b]\|=o(1)$. Counting translates shows
that the entrywise difference from $\widehat Q$ is at most
$C|\widehat Q_{xz}|d(x,z)/N_{\rm tile}$. Both Schur sums are
$O(Z^4\theta^{-3}/N_{\rm tile})=o(1)$.

Finally iterate, starting from zero,
\[
 z\longmapsto(\Id-\widehat Q)^{-1}
       \big(F(\widehat\nu+z)-\widehat\nu-\widehat Qz\big).
\]
On the supremum ball of radius $Z^{-90}$ the second derivative of
$F$ in that norm is bounded by $2\beta^2\|G(\widehat\nu+z)\|^3
\le C Z^6$. By \eqref{as:inverse} the map is a contraction there
with negligible value at zero. The fixed point is measurable and
negligible, giving a positive root $\nu$ with $\|Q\|=o(1)$ and the
same local comparisons.

\paragraph{Spatial estimates on the host.}

We prove \eqref{as:spatial} and \eqref{as:form} without accumulating
an error proportional to the host volume. The uniform scalar
approximation gives $c(I)\asymp1$ and
$c(B(x,r\ell))\le C(1+r)^2$. To transfer the terminal estimates of
the primary squares, truncate each row at $N_{\rm tile}/8$.
The retained entries and relative masses agree with the corresponding
primary data to negligible error. The number of retained terms, all
fixed weights there and inverse masses are at most polynomial, while
the discarded tails are negligible by \eqref{as:local}. This gives
the $J_b$ bounds. For inputs supported on one cell sum the analogous
column comparison over the polynomially many input sites, with
\eqref{as:local} on the output tails. This gives the weighted
estimate in \eqref{as:spatial} for both orientations. For $v>2$
the block bounds $C_v(1+\dist_{\rm grid}(I,I'))^{-v}$ are summable
on the cell grid. Applying them to the cell norms and using
$\ell^{4/3}\subset\ell^4$ proves the global mixed bound.

For the form comparison we localize by weighted quantiles,
since an additive error in operator norm could exceed the form at
low frequencies. On primary squares and the host, $J_0+J_{60}$ and
the ball mass bound imply a fixed eighth displacement moment of
$\mathcal P$ in $\ell$ units by Cauchy--Schwarz. Inserting the two
cell means into the edge differences bounds the contribution of
the remainders by the cell variances, using reversibility. The
conductance between cells of grid offset $v$ is
$O((1+|v|_1)^{-8})$. Along a translated shortest coordinate path,
\[
 \sum_I|f_{I+v}-f_I|^2
 \le |v|_1^2\sum_{I\sim I'}|f_I-f_{I'}|^2 .
\]
This proves the upper inequality in \eqref{as:form} on both domains.
The primary lower inequality follows from \eqref{co:grid} and the
terminal comparison in \eqref{wa:ordinary}.

For real $f$ let $B_r(I)$ consist of cells within grid distance $r$
of $I$, and write $\mathcal E_B$ for the sum on pairs in $B$.
Fix $r_0$ so $\mathcal P_x(B_{r_0}(I))\ge3/4$ for $x\in I$.
Let $l_I,u_I$ be weighted quantiles at levels $\alpha_0,1-\alpha_0$
for $c|_I/c(I)$, where $0<\alpha_0<1/4$. The two closed tails each
have mass at least $\alpha_0 c(I)$ and the two strict tails together
have mass at most $2\alpha_0 c(I)$. For their strict union $A$
over the cells of $B_{r_0}(I)$,
\[
 \mathcal P_x(A)\le\sqrt{J_0 c(A)}
 \le C(1+r_0)\sqrt{\alpha_0 J_0}.
\]
Choose $\alpha_0$ so this is at most $1/4$.

For $I'=I$ or $I'\sim I$ we claim, for a sufficiently large fixed $r$,
\begin{equation}\label{as:clip}
 b^2:=(u_{I'}-l_I)_+^2\le C\mathcal E_{B_{3r}(I)}(f).
\end{equation}
When $b>0$, clip $(f-l_I)/b$ to $[0,1]$ to obtain $g$. On the
primary square of the tile containing $I$, multiply $g$ by the
cellwise cutoff
\[
 \phi_A=\left(1-\frac{\log(1\vee\dist_{\rm grid}(I,A))}{\log r}\right)_+
\]
and extend the product by zero. The grid and conductances agree
locally up to negligible error. The primary energy of $\phi g$
is bounded below by $b_{\alpha_0}>0$. Indeed a set of primary mass
at least $c_*\alpha_0$ in $I$ has value zero and one of that mass
in $I'$ has value one. Decomposing this difference through the
means bounds the sum of the two variances and the squared mean
difference from below, with just the variance needed for $I'=I$.
Apply the primary lower inequality.

The primary energy of $\phi$ is $O(1/\log r)$ by the upper inequality,
summing $O(1+j)$ edges at layer $j$ with increments
$O(((1+j)\log r)^{-1})$. Pairs leaving $B_{3r}(I)$ in the energy
of $\phi g$ cost $O(r^{-6})$ by the support mass and the eighth
moment. For the remaining pairs split the product difference,
compare conductances on the bounded differences of $g$, and only
then use its Lipschitz constant as a function of $f$. This gives
\[
 b_{\alpha_0}\le C/\log r+C r^{-6}+\operatorname{negl}
                    +2 b^{-2}\mathcal E_{B_{3r}(I)}(f).
\]
Fixing $r$ and then increasing $M$ proves \eqref{as:clip}.

Take a weighted median $m_I^*\in[l_I,u_I]$. By \eqref{as:clip}
in both orders, adjacent median differences squared and squared
quantile ranges are controlled by local energies. From each $x\in I$
at least half the transition mass lies in the quantile intervals
in $B_{r_0}(I)$. For every such endpoint $z$, telescoping medians
gives
$|f_z-m_I^*|^2\le C\mathcal E_{B_{3r+r_0+2}(I)}(f)$.
Integrate $|f_x-m_I^*|^2\le2|f_x-f_z|^2+2|f_z-m_I^*|^2$ against
this part of the row and then against $c_x$ on $I$. This controls
the cell variance and $|f_I-m_I^*|^2$ by the same local energy,
hence also the adjacent mean differences with a fixed enlargement.
Summing with bounded overlap and separating real and imaginary
parts proves \eqref{as:form}. Only low order constants entered the
localization.

\end{proof}

\section{Local tests at an ordinary return}\label{re:sec}

The ordinary returns in both energy ranges use the same inverse
tests. A failure yields a vector which is large on some sites near
the proposed correction. We will use a common estimate for the
probability of simultaneous failures. Its geometric input comes
from characteristic lists in the central range and short paths in
the transition range.

Write $H_t^0$ for the scaled native matrix in \eqref{intro:units} and
$H_t^{\rm ref}$ for the reference matrix, started from
Lemma~\ref{as:entrance} at $t_w=s_w-\log Y$.
Use translated time throughout this section. Put $\rho_{xz}=d(x,z)/\ell_t$
and $\rho_{xI}=\min_{z\in I}\rho_{xz}$. Write $\mathcal D_c$ for
the sum of the within-cell $c$-variances and the squared differences
of neighboring $c$-means on a product grid of mesh comparable to
$\ell_t$, as in \eqref{as:form}.

\subsection{Components and inverse tests}
Consider a leg $[i,T]$ with $T=T_l$, $i=t_w$ on the first leg and
$i=T_{l-1}$ thereafter. The incoming history fixes the disjoint
components and their eligibility before the new noise. Each
component carries a real symmetric change $\Delta$ supported on
$F\times F$, where $F$ is the union of its actual residual cells.
The sum of all outstanding changes is $H^0-H^{\rm ref}$.
For every eligible component assume $\|\Delta\|\le M^C$ and
\begin{equation}\label{re:rank}
  \rank\Delta\le\sum_{i,I}\rank T_{i,I}\le r_l=o(k_l),
  \qquad |F|\le M^{C},\qquad \sum_l r_l=o(K).
\end{equation}
Here the $T_{i,I}$ are the individual nonzero changes, indexed
by warm stage and cell, $k_l$ is the list or path size parameter,
and $C$ is independent of $C_1$. Assume $k_l\to\infty$ uniformly
in the level. Require $d(F,F')>e^{10T_l}$ for the support $F'$
of any other outstanding component, eligible or otherwise.
The range and absolute off-diagonal row sums under every partial
restoration are at most $M^{100}$. A zero change needs no test.
These assumptions are verified for the respective ordinary schedules
in Sections~\ref{inner:forest} and~\ref{trn:schedule}. Indeed
the first graph separates distinct components by at least one
supertile of side $\gtrsim M^{30C_1}$ and later graphs join
everything within $e^{10T_l}$. The difference of two partially
restored warm matrices has norm at most $2M^{100}$ by the absolute
row bounds in Sections~\ref{startC} and~\ref{startM}. The subsequent
common diagonal increments cancel in this difference. Write
$T_{\rm ord}$ for the last ordinary return, $T_J$ in the reference
schedule. We assume $T_{\rm ord}=o(p)$, $p/K$ sufficiently small
and $O_*(\Lambda)$ ordinary levels, with the time ratios fixed
in Section~\ref{re:uniform}.

On the open leg there are no restorations. Conditional on the
incoming history the two matrices receive the same fresh diagonal
increments $\sqrt{\beta_t}[\dd W(t)]$, with independent standard
Brownian motions at different sites. At $T$ write $G$ for the
inverse just before the jump. With $P_A$ the orthogonal projection
onto a set $A$, test
\begin{equation}\label{re:tests}
 G^b=(G^{-1}+\Delta)^{-1},\quad
 \|P_{F\cup\{x\}}G^bP_{F\cup\{x\}}\|\le e^{5\tau T},\quad
 \Im G^b_{xx}\ge e^{-2\tau T}\quad(\text{all }x).
\end{equation}
The inverse exists by the strictly negative imaginary part of the
pencil. Add simultaneously the whole change of each eligible
component passing \eqref{re:tests}. The other changes remain in
$H^0-H^{\rm ref}$. This identity follows by induction since the
increments agree on every interval.

For the deterministic transfer in Section~\ref{ch-B20}, the
$e^{4T}$-neighborhood of a cell of side comparable to
$\ell_T=K e^{T/2}$ meets at most one nonzero support, by separation.
Use the corresponding full component as the local change if
restored, and zero otherwise. It agrees with the restored sum
on every row in that neighborhood. Its range and absolute
off-diagonal row sums, and those of the full change, are bounded
by $2M^{100}$ by subtraction. Thus the support and norm assumptions
of Section~\ref{sc-B20-1} hold with local rank $r_l$ even if the sum of all restored ranks is large.
The zero choice requires only the singleton estimates, included below.

\subsection{Uniform estimates through the jumps}\label{re:uniform}
We verify the hypotheses for the deterministic transfer
\eqref{eq-B20-20-749}--\eqref{eq-B20-20-752} of Section~\ref{ch-B20}. In particular
we need the entry bound $Z=e^{\alpha_{\rm ret}T}$ and the source
estimates \eqref{eq-B20-20-745}--\eqref{eq-B20-20-747} before each jump. The following
verification records which constants can be chosen before the tile
side. All stochastic estimates are on reached prefixes, stopping
together at the first violated bound. A missed start uses zero
integrands. In particular the estimates run up to the tests
\eqref{re:tests}, allowing any selection of successful components.

Use Sections~\ref{ch-A17}--\ref{ch-B19} with inverse coupling $K$,
side $L_*$ and clock $t$. The primed inverse and outside diagonal
there are $KG$ and $R/\sqrt K$. Indeed the only noise used on an
interval is $\sqrt{\beta_t}[\dd W_t]$ with $\beta_t=K^{-1}e^{-t}$.
The pencil already contains the energy shift in $H_t^{\rm ref}$.
The coefficients use only the current root and the variance rate.
The earlier variance and the location of $t=0$ do not enter.
Changing between graph distance and $d$ costs a fixed factor at each
fixed order. All starting times are at least $t_w\gtrsim\log K$.
We have $T\le T_{\rm ord}<p/100$ and $\ell_{T_{\rm ord}}=o(L_*)$.
The initial comparison, gap and moment hypotheses
\eqref{eq-A17-17-631}--\eqref{eq-A17-17-633} follow from
Lemma~\ref{as:entrance}, with scalar $m/Y$ of imaginary part one and
bounded modulus. In particular $c_x=(1+o(1))\ell_{t_w}^{-2}$ gives
uniform lower and upper cell masses.

For the order of choices use Sections~\ref{sc-B19-12} and~\ref{sc-B20-6}.
The terminal low ceilings for $J_0,J_{60},J_{120}$ determine the
source bounds through order $30$, hence by \eqref{eq-B20-20-751} the next
starting $J_0,J_{60}$. Include the warm bounds at these orders
before choosing $m'\ge600$, large enough also for the subsequent
continuations. Put $n'=4m'$, $m_0=m'+10$, and fix
\[
 0<\tau\le\min\{1/40000,1/(1000(m_0+5))\},\qquad
 \epsilon=\tau/200,\qquad 0<\alpha_{\rm ret}\le \tau/10^5.
\]
The high order $n'$ is recovered before each jump. Its terminal
weight fixes the remaining source thresholds and the next starting
$J_{120},J_{2m'}$ before the weight at order $m'$ is chosen.
Likewise the terminal operator bound in \eqref{eq-B19-19-739} determines
the incoming bound in \eqref{eq-B20-20-751} before choosing the initial
excess of the operator ceiling. The latter excesses decay at fixed
rates. For a leg $[i',T]$ the weight scale at order $n'$ is
$\min(\delta_{n'},\exp(-2i'+(t-i')/100))$.
The starting estimates at this scale follow from the warm bounds
at order $n'$ in \eqref{as:spatial} on the first interval and
\eqref{eq-B20-20-752} thereafter.
At order $m'$ the scale is a fixed small constant.

We give details of the time ratios since the first time is only a
constant times $\log M$. The exponents in these ratios must be
independent of the higher warm bounds. At entry the field and its
reciprocal imaginary part are bounded by $e^{i'}$ by the warm
estimate or \eqref{eq-B20-20-749}. On a prefix of length at most an integer
$a\ge1$, the proof of \eqref{eq-B22-22-810} gives
\[
 \log\max_x(y_x,1/y_x)
 \le i'+C_*(\sqrt a+a/\sqrt K).
\]
Indeed the drift integral and bracket of $\log y$ are bounded by
$C_*a/\sqrt K$ and $C_*a/K$, and one uses threshold $C_*\sqrt a$
for the martingale. The bound for $\log(2+\max|\nu|)$ adds
$O_*(1+\log(2+a))$ by using this deterministic envelope for the
field coefficients. Each failure costs $O_*(e^{-c_*K})$ per
label and prefix. In particular at a restart $s_r\ge i'$ the first
logarithm is at most $2s_r$ for large $M$. Hence
$\|(R/\sqrt K)^{-1}\|\le K e^{s_r/2}\max y^{-1/2}
\le e^{5s_r/2}$. The commutator bounds of
Section~\ref{sc-A17-8} cost at most $C_*e^{5s_r}$ for the
initial primed operators. We can take the source regularizer
\[
 \kappa_t=e^{30(1+s_r)-(t-s_r)/100},\qquad
 s_r=\eta_{\rm src}T,\qquad
 31\eta_{\rm src}<1/400,\qquad s_r\ge203i'.
\]
The last condition gives \eqref{eq-B19-19-738} on $[s_r,T]$ for large
$M$, including time for all fixed excesses to decay. Now
$n'>2m_0+200$ and $\kappa_T/K\le e^{-T/200}$. Thus
\eqref{eq-A17-17-651} applied to $\operatorname{ran}_{\C}\Delta+\C e_x$
and the singleton spaces gives precisely \eqref{eq-B20-20-747}, with
the four chord coordinates and squared source norm
$\xi^*(\Im G)\xi+e^{-T/200}\|\xi\|^2$.
There are at most $O(V_*^2)$ such spaces per level, since
distinct components have disjoint nonempty supports. Their
dimensions are at most $r_l+1=o(K)$. The reset costs
$\exp(C_*(r_l+1)-c_*K)$ therefore pay all these choices.

For site pairs restart at $s_r=i'$ and use \eqref{eq-A17-17-660} at
order zero as in Section~\ref{sc-A17-11}. The denominator for
a site is bounded on the same prefix by
\[
 K\max y+e^{30(1+i')}\le U_a'
 :=\exp\{32(1+i')+C_*(\sqrt a+a/\sqrt K)\}.
\]
The integrated drift and bracket are at most $C_*a U_a'/\sqrt K$
and $C_*a (U_a')^2/K$. Use threshold $C_*\sqrt a U_a'$,
and the incoming inverse bound $e^{5i'}$ in primed units.
Consequently at $T$ the logarithms of the largest entry, field
and reciprocal imaginary part are bounded by $35(1+i')+o(T)$.
The remainder is uniform since $T\ge C_1\Lambda$ and all
starred constants are fixed as $M\to\infty$.

Choose $C_1$ large enough that $35(1+t_w)<\alpha_{\rm ret}T_1/2$,
$30C_1>250\cdot100$ and all the preceding ratios hold, including
$t_w<\tau T_1/2$. Increase it to absorb the finitely many polynomial
factors in the transfer, the inverse comparisons below and the first
list estimate. In particular we can make $K$, the support and
buffer cardinalities and $\|\Delta\|$ at most $Z^{1/10}$ at every
ordinary test, with $Z=e^{\alpha_{\rm ret}T}$.

Each residual cell has side at most $M^{32}$ and the row and range
bounds are uniform under restoration. By \eqref{re:rank} at most
$O(M)$ nonzero cells enter an ordinary test.
Thus the requisite powers, including those for the commutators
through order $m_0$, are independent of the covering exponent.
Set $B_0=30C_1$ and $N_{\rm tile}\asymp M^{B_0}$. Choose $R_*$
large enough for the same ratios on later legs,
$R_*^{-1}<\tau/2$, and $e^{10T_2}\gg N_{\rm tile}$.
The higher warm bounds may depend on $B_0$. For the entry and
time-ratio estimates just proved their effect is absorbed by
increasing the threshold for $M$. They can also decrease the
permitted volume coefficient in the probability estimates and in
the empirical comparison below. For example, a union of
$\exp(C_Fp+o(K))$ events of probability at most $e^{-c_*K}$ costs
at most $V_*^{-80}$ if $(80+C_F)p/K<c_*$ with a fixed margin.
We impose this smallness after fixing the comparison constants
and the required failure powers. The other high estimates of
\eqref{eq-B20-20-745} follow from \eqref{eq-B19-19-739}.

\paragraph{Mass and spatial comparison.}
The continuous comparison in Sections~\ref{sc-B3-1}--\ref{sc-B3-6} and~\ref{sc-B22-2} runs once from $t_w$. At any accepted jump
\eqref{eq-B20-20-749}--\eqref{eq-B20-20-750} give the required local field, analytic
and lifted form errors with $\lambda_l=C_*r_l/K$. In particular
the local rank in \eqref{re:rank} suffices even when many components
are restored. On the common stopped event the total errors are
\begin{equation}\label{re:errors}
 C_*\bigg(\sqrt{p/K}+p/K+\sum_l r_l/K\bigg)
 =O_*(\sqrt{p/K}+p/K)+o(1).
\end{equation}
Indeed every square with $d_U\ge\rho_0\ell_t$ was eligible at
all earlier jumps. By \eqref{eq-B3-3-77} the continuous increment
after subtracting the jumps costs $C_*\sqrt{p/K}$ per unit side.
Adding back the increments by \eqref{eq-B20-20-749} yields
\begin{equation}\label{re:masses}
 d_U^{-1}\|1_U(\nu_t-m/Y)\|_2
 \le \|\nu_{t_w}-m/Y\|_\infty+
 C_*\bigg(\sqrt{p/K}+\sum_{T_l\le t}r_l/K\bigg).
\end{equation}
Since $p/K$ is sufficiently small and $\Im(m/Y)=1$, this gives the required lower and upper
masses. The analytic comparison of \eqref{eq-B3-3-77}
and the spatial comparison improve their provisional bounds by
\eqref{re:errors}. This verifies the common stopping argument of
Sections~\ref{sc-A17-3} and~\ref{sc-B22-3}. With these improvements,
\eqref{eq-B20-20-749}--\eqref{eq-B20-20-752} start the next interval with the same
constants. Choosing the fixed failure powers above $80$ before
unions, we obtain the asserted regularity after every reached
jump with total exceptional probability at most $V_*^{-75}$,
apart from the initial warm failure.

\subsection{Directions required for a failed test}
For each eligible component fix a polynomial neighborhood $A$
of its support $F$ and a family of pairs $D'\subseteq D\subseteq A$
from the incoming history. Write $k=|D|$ and
$X_t=R_tG_t\iota_D$, where $\iota_D$ is coordinate inclusion.
On the common good event require, simultaneously for every pair,
a real subspace $\mathcal W_D\subseteq\R^k$ with
$\dim(\mathcal W_D\cap\R^{D'})\ge d_1k_l$ for a fixed $d_1>0$.
Here $\R^{D'}$ is the coordinate subspace of vectors supported on
$D'$. For all $v\in\mathcal W_D$ require
\begin{equation}\label{re:protected}
 \|X_{T_l^-}v\|_2^2\ge e^{-\epsilon T_l/2}\|v\|^2,\qquad
 \|X_{T_l^-}v\|_{4,c}^4\le (2H_*/5)\|X_{T_l^-}v\|_2^4
\end{equation}
for a fixed $H_*$. The fourth moment propagates the first inequality.
Only the first inequality on the indicated intersection enters the
conditional probability bound. The family must include lists
extracted under other realizations of the noise on the same leg.

For characteristic lists rooted in $F$ use every $D'$ with
$|D'|\ge k/6$. A space of dimension at least $(1-1/24)k$ then
leaves at least $k/8\ge k_l/8000$ dimensions by \eqref{pa:size}.
Sections~\ref{startA}--\ref{startC} supply the spaces for the
central construction. For a short path use $D'=D$ and the fixed
positive fraction supplied by \eqref{low:M:3} and propagation.

We record a differential estimate used to propagate such a space.
For any fixed real input direction $\xi$ write
$z_u=R_tG_t\xi$, $R'_u=\|z_u\|_2^2$, $F_u=\|z_u\|_{4,c}^4$,
where $u$ is elapsed time on the current interval.
Up to the matrix stops of Section~\ref{re:uniform}, the order zero
calculation of Sections~\ref{sc-A17-9} and~\ref{ch-B21}, before division,
gives (suppressing the time subscripts)
\begin{equation}\label{re:dynamics}
 \begin{aligned}
 |\operatorname{drift} R'|&\le C_*R'/\sqrt K,&
 \frac{\dd\langle R'\rangle}{\dd u}&\le C_*F/K,\\
 \operatorname{drift} F
 &\le-F+C_*\sqrt F R'+C_*K^{-1/2}F^{3/4}\sqrt{R'},&
 \frac{\dd\langle F\rangle}{\dd u}&\le C_*F^2/K .
 \end{aligned}
\end{equation}
In fact the primed quadratic and fourth tests there are $KR'$
and $K^2F$. For $R'$ the noise pairs the direct and conjugate
outputs, each of fourth norm $F^{1/4}$. For $F$ the bare
variance in the Hessian is bounded using
$\sum_x |z_u(x)|^2D_{xy}\le\sqrt{J_0 F}$.
The linear fourth test has dual norm $F^{3/4}$, and the normalized
drift insertion has output fourth norm $O_*(\sqrt{R'/K})$.
The mixed norm and the covariance bound in the proof of
\eqref{eq-A17-17-658} give the last bracket estimate. These estimates
require no initial bound on $F/(R')^2$.

\subsection{Localization of a failed test}

Put $T=T_l$, $Z=e^{\alpha_{\rm ret}T}$ on the common stopped
event. Let $A$ be a neighborhood of $F$ of radius at most $M^2$
and polynomial cardinality with degree independent of $C_1$.
Distinct components have disjoint neighborhoods and all rows in
$A$ are native after adding $\Delta$. Both $G$ and $G^b$ have
norm at most $K e^T Z$ by absorption. Conjugate the reference
pencil by the exponential of $\sigma=e^{-3T/2}$ times distance
from a site. The change has norm at most
$M^{100}(e^{\sigma M^{100}}-1)$ by the two Schur sums.
This is $o(\beta_T/Z)$ by the choice of $C_1$. Hence
\begin{equation}\label{re:local}
 |G_{xz}|\le 2e^T Z^2\exp(-e^{-3T/2}d(x,z)).
\end{equation}
If $d(x,F)>e^{3T}$, the identity $G^b-G=-G\Delta G^b$ gives
\[
 \|e_x^*(G^b-G)\|_2+\|e_x^*G^bP_F\|_2\le e^{-e^T}.
\]
Indeed $\|e_x^*G P_F\|_2\le2\sqrt{|F|}e^T Z^2e^{-e^{3T/2}}$
and the remaining factors cost $e^{O(T)}$. The column estimate
follows by transpose symmetry. In particular $\Im G^b_{xx}$ passes
the test there, and $|G^b_{xx}|\le2Z$. If the norm test fails
there then $\|P_FG^bP_F\|>e^{5\tau T}/2$ by comparison with the
block diagonal compression.

Thus a failure has a witness of one of two types. In the norm case
choose a unit vector $\chi$ supported on $F'=F$ or $F\cup\{x\}$
with $\|P_{F'}G^b\chi\|>e^{5\tau T}/2$. In the small imaginary part
case take $\chi=e_x$, $F'=F\cup\{x\}$ with
$\Im G^b_{xx}<e^{-2\tau T}$. In either case any extra $x$ is
within $e^{3T}$ of $F$. Write
\[
 v=G^b\chi,\qquad a=\max_{z\in F}|v_z|,\qquad
 I=\Im\langle\chi,v\rangle=\|Rv\|_2^2 .
\]
The identity $v=G(\chi-\Delta v)$ and the entry bound give
$\|P_{F'}v\|\le Z^3(1+a)$. Also
\[
 \sqrt I=\|(\Im G)^{1/2}(\chi-\Delta v)\|,\qquad
 \|(\Im G)^{1/2}\Delta v\|\le Z^2 a,
\]
since $\|(\Im G)^{1/2}P_F\|^2\le\sum_{x\in F}y_x$ and
$\|P_Fv\|\le\sqrt{|F|}a$. In the norm case use the lower bound
on $\|P_{F'}v\|$ and $I\le\|P_{F'}v\|$. In the other case use
$\|(\Im G)^{1/2}e_x\|\ge Z^{-1/2}$ and $\sqrt I<e^{-\tau T}$.
These bounds give $a>0$ and
\begin{equation}\label{re:witness}
 a^{-1}\le Z^3,\qquad
 (\sqrt I+1_{\rm norm})/a\le Z^6 e^{-\tau T},\qquad
 a\ge e^{5\tau T}Z^{-4}\quad\text{in the norm case}.
\end{equation}
For the normalized witness $u=v/a$, the same identity with
$P_AGP_{F'}$ gives $\|P_Au\|\le Z^7$. The localization and witness
estimates use only the bounds on the pencil, changes and sizes,
so they apply also with a smaller positive test exponent in place
of $\tau$ whenever $\log Z\le\tau T/10^5$ with that exponent and
the required polynomial factors still fit under $Z^{1/10}$.

\subsection{A characteristic list in the central range}

Use the reference schedule \eqref{intro:schedule} with $n=n_l$,
$|E|\le M^{-.003}$ and $P=M^{.99}$. Take $A$ to be the
$10nh$-neighborhood of $F$. On all chains in
Definition~\ref{pa:lists} impose a
common bound on the physical diagonal $V^{\rm nat}$ at time
$s=T+\log Y$. For the forward square $Q_b$ of move $b$ put
\[
 d_z=E-V^{\rm nat}(z)+\beta_T\nu_z/Y,\qquad
 D_b'=\sum_{z\in Q_b}|d_z|.
\]
Each site is counted at most seven times. On the union of at most
$Cnh^2$ sites the native coordinates are unconditionally independent
centered Gaussians with
\[
 \Var(V^{\rm nat}(z))=(1-e^{-T}/Y)/\mathfrak m\le M^{-1},
\]
since $T+\log(\mathfrak mY)=o(P)$ and
$e^{-T}/(\mathfrak m Y)\ge\eta_f$. Taking the exponential
moment of $M\sum_z|V^{\rm nat}(z)|^2/4$ on this union and using
the $2V_*(C(h+1)^2)^n$ possible chains bounds the sum of squares
with multiplicities by $C_*(p+nh^2)/M$. The probability cost
over all levels is at most $V_*^{-75}$. Hence on the entry bound,
by Cauchy--Schwarz,
\begin{equation}\label{re:diagonal}
 \begin{aligned}
 \frac1n\sum_b D_b'
 &\le C_*\left(\frac{h^2}{\sqrt M}
      +h\sqrt{\frac{p}{nM}}+h^2(|E|+\beta_T Z/Y)\right)\\
 &\le C_*\left(M^{-.498}\Lambda^2+M^{-.004}\sqrt{\Lambda}
     +M^{-.001}\Lambda^2+
       M^{-.998}\Lambda^2 e^{-(1-\alpha_{\rm ret})T}\right)
 =o(1).
 \end{aligned}
\end{equation}
Here $n\gtrsim\Lambda$ and $\beta_T/Y=\mathfrak m^{-1}e^{-T}$.
The last inequality uses $p=O(M^{.99})$. For the two physical
volumes $h\sqrt{p/(nM)}$ need not be small on
early legs. The bound \eqref{low:A:10} there uses the local cost
of the component. The following extraction only requires
$\sum_b D_b'\le10^{-5}n$, also on partial chains by extension.

Start at a maximizer on $F$. We claim there is a list $D$
of size $k$ from this root with at least $k/6$ sites where
$|u|\ge e^{-\epsilon T}$. The native equation in $A$ is
\[
 \sum_{|e|_1=1}u(z+e)=d_z u(z)+f_z,\qquad f_z=\chi_z/(aY).
\]
In the small imaginary part case orient the horizontal axis so that the first
coordinate of the single source is avoided in the next $4nh$
strictly forward columns. This is possible since $8nh+2<L_*$.
In the norm case the sum of $|f|$ over strictly forward centers
of a square is at most $Ch/(aY)\le e^{-4\tau T}$ by
\eqref{re:witness} and $Y\ge c_\kappa$. Denote this sum by $F_b$
in either case.

At a current point of modulus $b_0$ let $U$ be the maximum
modulus on the far boundary $\max(p_1,p_2)\ge h$ of the
forward square, and $L$ the maximum on the square. We have
\begin{equation}\label{re:rectangle}
 \begin{aligned}
 L&\le(3U+F_b)e^{D_b'},\\
 b_0&\le |u(q,0)|+|u(0,q)|+|u(q,q)|+D_b'L+F_b
                   \quad(1\le q\le h,\ q\in\Z).
 \end{aligned}
\end{equation}
Here the arguments are relative characteristic coordinates.
The four neighbors of a center are the corners of a unit square.
Summing the equations over a rectangle of such squares with
alternating signs $(-1)^{a_1+a_2}$ in the two integer step
indices leaves exactly its four vertices. For a given vertex
extend to the far corner on its parity lattice, using endpoint
$h$ or $h+1/2$ in both coordinates. The other three corners
are bounded by $U$. The remaining centers lie strictly ahead
in both coordinates. Descending induction in horizontal order
therefore costs at most $\prod_{z\in Q_b}(1+|d_z|)$, proving
the first bound. Ending the rectangle at $(q,q)$ gives the second.

If $D_b'>1/256$, advance to a far maximizer, retaining modulus
at least $b_0e^{-D_b'}/4$. Otherwise do the same if $U>8b_0$.
In the remaining case $L\le26b_0$ and for each integer
$h/2\le q\le h$ at least one of the three values on the right
of \eqref{re:rectangle} has modulus at least $b_0/4$.
Choose a ray with at least $h/6$ such indices, advance to its
last such index and record the prefix. These estimates hold
inductively since at each step
$b_0\ge 4^{-n}\exp(-10^{-5}n)$, which absorbs the forcing
even after multiplication by $e^{D_b'}$. In particular each
recorded large value exceeds $e^{-\epsilon T}$.
By \eqref{re:diagonal} fewer than $n/100$ squares have
$D_b'>1/256$. If fewer than $n/5$ moves were recorded the final
logarithm would be at least
\[
 (.79\log 8-.21\log 4-10^{-5})n>7\log Z,
\]
contrary to the bound on $P_Au$. Keep a type occurring at least
$n/15$ times. For each retained prefix divide its $q_*$ sites
as evenly as possible into $\lceil q_*/H\rceil$ consecutive
intervals. Their lengths lie in $[H/3,H]$ since $h/H\to\infty$.
At least one interval has a sixth of its sites large. Choosing
it at each retained step proves the claim.

\subsection{Conditional probability of simultaneous failures}
Write $\mathcal F_{l-1}$ for the incoming history at $i<\tau T$.
Let $\mathcal G_l$ be a common event through $T_l^-$ on which the
entry, field and reciprocal bounds of Section~\ref{re:uniform} hold
and \eqref{re:protected} is available for the prescribed pairs.
Include the cutoff
\[
 X_x^{\rm inc}=\int_{\tau T}^T\sqrt{\beta_t}\,\dd W_x(t),\qquad
 \max_x |X_x^{\rm inc}|\le K e^{-\tau T/2}.
\]
We use the version defined on every continuous driving path by
integration by parts,
\[
 X_x^{\rm inc}=\sqrt{\beta_T}W_x(T)-
 \sqrt{\beta_{\tau T}}W_x(\tau T)
 +\tfrac12\int_{\tau T}^T\sqrt{\beta_t}W_x(t)\,\dd t .
\]
The cutoff costs at most $2V_*e^{-K^3/2}$ per level. Any bound
on the physical potential needed for extraction, such as
\eqref{re:diagonal}, enters $\mathcal G_l$ by intersection.
We charge its complement separately under the unconditional law.
A maximal bound used on several legs is restricted through $T_l$
on the current leg.

\begin{lemma}\label{re:joint}
Assume the hypotheses for ordinary returns above, including
\eqref{re:rank}, with the fresh increments specified above. For
each eligible component let $A$ be its prescribed neighborhood
as in the proof of \eqref{re:witness}. Suppose that on
$\mathcal G_l$ each failed test admits a normalized witness $u$
as above and a prescribed pair $D'\subseteq D\subseteq A$
such that $|u_z|\ge e^{-\epsilon T}$ for all $z\in D'$.
Then for any $q$ distinct eligible components prescribed from an
admissible incoming history,
\begin{equation}\label{re:failure}
 \PP\big(\mathcal G_l,\ \text{all $q$ fail \eqref{re:tests}}
                \mid\mathcal F_{l-1}\big)
 \le \exp(-b_1qT_l k_l)
\end{equation}
with a fixed $b_1>0$ depending only on $\tau,d_1$.
\end{lemma}

\begin{proof}
The supports, changes and disjoint blocks $A$ are fixed at the
start, before $\tau T$. Continue the driving paths even on
stopped histories. Fix all paths through $\tau T$ and the later
increments off the union of these blocks. For each resulting
section the remaining increments have product Wiener law. The
vectors $X_A^{\rm inc}$ have independent real coordinates of
variance $K^{-1}(e^{-\tau T}-e^{-T})$.
In a nonempty section of $\mathcal G_l$, fix one realization
denoted by superscript $\mathrm a$, common to every component
and witness. Write $B_{\rm a}=(\Im G^{\rm a})^{1/2}$.

For a realization with all the failures, take the normalized
witness $u$ above for one component, with block $A$.
Decompose
\[
 G^{-1}u=\xi+e,\qquad
 \xi=-\Delta u+1_{\rm small}\chi/a,\qquad
 e=1_{\rm norm}\chi/a .
\]
Here $1_{\rm small}$ indicates the small imaginary part case.
By \eqref{re:witness}, $\|\xi\|\le Z^4$, $\|e\|\le Z^4e^{-5\tau T}$
and $\xi\in\operatorname{ran}_{\C}\Delta+\C e_x$. In the
small imaginary part case use the actual source site $x$ even
if $x\in F$. For a norm witness with $F'=F$, take any fixed
site of $F$. Define
\[
 \delta X_A=X_A^{\rm inc,a}-X_A^{\rm inc},\quad
 W_A=\iota_A^*u,\qquad w(\xi)=\iota_A^*G^{\rm a}\xi .
\]
We claim that
\begin{equation}\label{re:compare}
 \|W_A-w(\xi)\|\le Z^{14}e^{-\tau T/2},\qquad
 \|B_{\rm a}(\xi+\iota_A[w(\xi)]\delta X_A)\|
       \le Z^{20}e^{-\tau T}.
\end{equation}
There are no restorations between the two endpoints of the leg,
so the difference of the inverse pencils gives
\[
 (G^{\rm a})^{-1}u=\xi+e+\beta_T[\nu-\nu^{\rm a}]u
     +\iota_A[W_A]\delta X_A+
       \sum_{A'\ne A}\iota_{A'}[\delta X_{A'}]\iota_{A'}^*u .
\]
Every other block is at distance at least $e^{10T}/2$ from the
source $F'$. Applying \eqref{re:local} to $u=G(\xi+e)$ gives
$\|\iota_{A'}^*u\|\le e^{-e^{7T}}$ there. The volume costs at
most $e^{O(p)}$, with $e^T\gg p$ by $T\ge C_1\Lambda$ and
$p=O(K)$. Thus the last sum, even after applying either
$B_{\rm a}$ or $\iota_A^*G^{\rm a}$, costs at most $e^{-e^{6T}}$.
Indeed the two maps have norm at most $e^{T/2}Z^2$. For the first
use $\|\Im G^{\rm a}\|\le\|G^{\rm a}\|$ and for the second use
\[
 \|e_x^*G^{\rm a}\|_2^2
 \le y^{\rm a}_x/(\beta_T\min_z y^{\rm a}_z)
 \le K e^T Z^2
\]
and sum over $A$. On inputs supported in $A\cup F'$ both maps
cost at most $Z^2$ by the compressed trace and entry bounds.
Ward gives
\[
 \|u\|\le e^{T/2}Z\sqrt I/a,\qquad
 \|B_{\rm a}(G^{\rm a})^{-1}u\|=\|R^{\rm a}u\|\le Z\sqrt I/a .
\]
Hence the field term costs at most
$e^T Z^3(2\beta_T Z)\sqrt I/a\le Z^{12}e^{-\tau T}$
by \eqref{re:witness}. Apply $\iota_A^*G^{\rm a}$ first,
using $\|W_A\|\le Z^7$ and $\|\delta X_A\|_\infty\le Ze^{-\tau T/2}$.
This gives the approximation to $W_A$ in \eqref{re:compare}.
After applying $B_{\rm a}$, replacing $W_A$ by $w(\xi)$ costs at most
$Z^2\|\delta X_A\|_\infty\|W_A-w(\xi)\|\le Z^{17}e^{-\tau T}$,
which proves the second inequality.

For fixed type and extra site, cover the radius $Z^4$ ball
of the complex source space by a net of mesh $e^{-\tau T}$.
Its log size is at most $3(\rank\Delta+1)\tau T$ by real
dimension. On the cutoff the two maps of $\xi$ in
\eqref{re:compare} have Lipschitz constants at most $Z^6$.
Consequently for some net point $\xi'$ and $w=w(\xi')$,
\begin{equation}\label{re:smallball}
 \|B_{\rm a}\xi'+U(X_A^{\rm inc,a}-X_A^{\rm inc})\|
       \le e^{-3\tau T/4},\qquad U=B_{\rm a}\iota_A[w].
\end{equation}
The approximation to $W_A$ and the mesh size imply that some
prescribed pair $D'\subseteq D$ satisfies
$|w_z|\ge e^{-\epsilon T}/4$ on $D'$. Discard the net points
which admit no such pair. For each remaining point fix just one
such pair, using the comparison realization and that point alone.
By hypothesis the comparison realization protects every prescribed
pair.

On the coordinate subspace of $D'$ there are at least $d_1 k_l$
real directions in $\mathcal W_D$ satisfying \eqref{re:protected}.
Complexification preserves their Gram lower bound since
$\Im G^{\rm a}$ is real symmetric. Pull back this complex space
by $[w]$ restricted to $D'$, which is invertible there. This gives
at least $d_1 k_l$ singular values of $U$ of size
$e^{-5\epsilon T/4}/4$ or larger.
Since $\Re(U^*U)=(U^*U+\overline{U^*U})/2\succeq U^*U/2$,
the map on real inputs has at least as many singular values
above $e^{-2\epsilon T}$. In real orthogonal coordinates each
such direction in \eqref{re:smallball} restricts an independent
Gaussian to an interval of probability at most
\[
 C\sqrt K\,e^{-(\tau/4-2\epsilon)T}\le e^{-\tau T/6}
\]
by the choice of $C_1$. The type and extra site have at most
$C(1+|F|e^{6T})$ choices. Together with the net their logarithmic
cost is $O(T(1+r_l)+\Lambda)=o(Tk_l)$ by \eqref{re:rank}.
Thus the union for one component has probability at most
$\exp(-b_1Tk_l)$, for instance with $b_1=d_1\tau/12$ for large
$M$. Each union depends only on its own block vector,
with the same fixed comparison realization throughout. Their
measures under the unrestricted product law therefore multiply.
This bounds every section of the original event by the right
side of \eqref{re:failure}. Fubini applies to that measurable
event and requires no measurable selection of the comparison
realization across sections.
\end{proof}

\section{Initial estimates for the short paths}\label{ts:sec}

A long characteristic segment gives many directions for testing
a local inverse in Section~\ref{re:sec}. As $|E|$ increases, the
energy term in the difference equation can become too large to
control on that segment. We use shorter paths throughout the rest
of the bulk. To see how the required rank bound changes, let $k$
be the number of sites and $B$ the squared standardized Gaussian
displacement on the tiles under test. For the rank to be small
compared with $k$, the following bounds suffice at the reference
powers of Section~\ref{intro:sec}.
\[
\begin{array}{lccc}
\toprule
 & k\ \text{at time }T &\text{rank bound}&\text{eligibility}\\
\midrule
\text{Central window} & \asymp T M^{.001}& M^{.00005}B & B\lesssim M^{-.00025}k\\
\text{Short paths}& \asymp T       & M^{-.00002}B & B\le M^{.00001}k\\
\bottomrule
\end{array}
\]
In both rows the threshold for $B$ exceeds $T$ by a power of $M$.
In the second row the saving comes from the smaller fourth moment
of a column and a bound on the restriction of the passive resolvent
to arbitrary sets. After the last restoration the transmission
argument is common to both ranges.

Fix the bulk margin $\kappa$ of Theorem~\ref{thm:bulk}. For the
transition range in Sections~\ref{ts:sec}--\ref{tp:sec} we take
\begin{equation}\label{ts:range}
 M^{-.003}\le |E|\le 4-\kappa/2 .
\end{equation}
For large enough $M$ this includes any given compact regular
subinterval of $I_{\kappa/2}$.
Constants may depend on the bulk margin throughout. Use an even
comparison square of side $M^7\le L\le M^{C_L}$ and the notation of
Sections~\ref{fr:sec} and~\ref{cl:sec}. The separation from zero
makes a single fourth moment test sufficient up to $s_0=d_0\Lambda$.
The time $s$ is elapsed time, starting at zero. The corresponding
initial value $t=-\log Y$ in \eqref{intro:units} can be positive.
Only the central estimates use the split at $3\log Y$.

We write $\kappa_{\rm w}=10^{-7}/32$ for the local exponent
of Section~\ref{co:sec}, reserving $\kappa$
here for the bulk margin.

\begin{proposition}\label{ts:clean}
Let $\gamma=M^{-1}+\eta_f$, where $\eta_f\ge0$ is smaller than
every fixed inverse power of $M$, allowing $\eta_f=0$. The unique
positive free root satisfies
\begin{equation}\label{ts:root}
 \begin{gathered}
 |\Re m|\lesssim1,\qquad c_\kappa\le Y\asymp h(E)\lesssim\Lambda,
 \qquad |m|/Y\lesssim1,\\
 \alpha=E+O(\gamma),\qquad |\alpha|\asymp|E|,\qquad
 \eta=\gamma Y=1/K .
 \end{gathered}
\end{equation}
For $v_\xi=|\xi|/\eta$ and a symmetric shortest lift $X$ of a
$P_0$ step we have
\begin{equation}\label{ts:freq}
\begin{aligned}
 1-\Re\widehat Q_0(\xi)&\gtrsim1,\qquad
 1+\widehat P_0(\xi)\gtrsim1,\qquad
 a_0(\xi)\gtrsim1\quad (|\xi|\ge M^{-3/4}),\\
 Y^{-1}\min(1,v_\xi^2)&\lesssim a_0(\xi)\lesssim Y^{-1}v_\xi^2,
 \qquad \E|X|^2\lesssim (Y\eta^2)^{-1}.
\end{aligned}
\end{equation}
The first two bounds hold at every frequency. These two bounds
and \eqref{ts:root} hold also for every auxiliary total variance
$M^{-1}\le\gamma\le M^{-1/3}$ with its own $m,Y,K$. We use the
high-frequency bound on $a_0$ only at the original variance.

With high probability the positive solution on the first proposal
continues through $s_0$ and satisfies, for $0\le s\le s_0$,
\begin{equation}\label{ts:flow}
\begin{gathered}
 J(s)\le M^{.0032}e^{7s}\le M^{.0033},\qquad
 \epsilon(s)=J(s)/K\le M^{-.99},\\
 b(s)+\int_0^s b(u)\,\dd u+\|\nu_s-m/Y\|_\infty\le M^{-.45},
 \qquad b=\sqrt\epsilon+\|\mathcal V\|+\|v\|_\infty,\\
 \|(I-Q_s)^{-1}\|\lesssim 1,\qquad
 \|Q_s-\overline Q_s\|\le M^{-.29},\\
 (1-M^{-.19})\overline{\mathcal L}_s\preceq\mathcal L_s
 \preceq(1+M^{-.19})\overline{\mathcal L}_s .
\end{gathered}
\end{equation}
On $[s_0/2,s_0]$ we have \eqref{cl:smooth}, \eqref{cl:cells},
the second bound of \eqref{cl:inj} and the primitive tests used in
Section~\ref{wa:sec}. At $s_0$, before the first correction,
\begin{equation}\label{ts:width}
\begin{aligned}
 \|\mathcal Q\mathbf1\|_\infty&=o(1),\qquad
 \|C\|_{\mix}\le M^{.334},\qquad
 \sup_{\omega\ge1}\|N_\omega\|_{\mix}\le M^{.445},\\
 \sup_{\omega\ge1,x}p_{\omega,x}&\lesssim1,\qquad
 (|C|^{1.02})_{xx}\lesssim Kc_x .
\end{aligned}
\end{equation}
The first line of \eqref{wa:spatial} holds there with
$R_{s_0}^{\rm len}=M^{d_0}$.
\end{proposition}

\subsection{The free root, the spatial form and the fourth moment}\label{ts:free}

Keep $M,E,L,s_0$ fixed and use $\mathfrak m=1/\gamma$ separately
for each total variance $M^{-1}\le\gamma\le M^{-1/3}$. The
probability estimates are for one deterministic variance at a time.
We will use a finite list on the same physical sample to compare
passive widths. At elapsed time zero, putting
$F=(A-\alpha-\ii\eta)^{-1}$ in physical units, \eqref{intro:units}
gives
\begin{equation}\label{ts:convert}
 \begin{aligned}
 G&=F/Y,\quad y_x=1,\quad \beta=Y^2\gamma,\quad
 c_x=\gamma^2Y^3,\quad C=\eta F,\\
 Q_{xz}&=\gamma F_{xz}^2,\quad (P_0)_{xz}=\gamma|F_{xz}|^2,\quad
 J(0)=Y^{-3}\sum_z|F_{0z}|^4 .
 \end{aligned}
\end{equation}
Indeed the density $D_{xz}$ equals $|F_{xz}|^2/(\gamma Y^3)$.
Thus, on a fixed regular buffer we may use the two multipliers
of Section~\ref{ch-A3} without any change of normalization.

Fix a small absolute $e_0>0$ for the local expansion at the
singularity. We check the free estimates on two overlapping
regions. The subsequent evolution is the same on both.

\paragraph{The regular part, $e_0/2\le |E|\le 4-\kappa/2$.}
Put $M'=1/\gamma$. We have $M^{1/3}\le M'\le M$ and
$L\ge (M')^4$, so Section~\ref{sc-A3-2} applies on each of
the two compact regular intervals. It gives
\[
 m=F_+(E)+O_\kappa(\gamma),\qquad
 Y=\pi\mathfrak d(E)+O_\kappa(\gamma),\qquad
 0<c_\kappa\le Y\le C_\kappa .
\]
Here $F_+$ denotes the boundary value of the scalar free integral.
The derivative estimate and uniqueness argument in
Sections~\ref{sc-A3-2}--\ref{sc-A3-3} give the unique positive root.
Since $h(E)\asymp1$ here, this proves \eqref{ts:root}.

The multiplier $\widehat Q_0$ tends uniformly to zero by
Section~\ref{sc-A3-3}. For $\widehat P_0$ the limit is zero
along sequences with $|\xi|/\gamma\to\infty$. If instead
$E\to E_*$ and $\xi/\gamma\to q$, it is
\[
 \frac1{\mathfrak d(E_*)}\int_{\Sigma_{E_*}}
 \frac{4y_*^2}{(\nabla h(p)\cdot q)^2+4y_*^2}\,\dd\mu_{E_*}(p)
 \ge0,\qquad y_*=\pi\mathfrak d(E_*).
\]
Here $h(p)$ denotes the dispersion of Section~\ref{fr:sec}.
Every sequence admits a subsequence of one of these types, proving
the uniform bound $1+\widehat P_0\gtrsim1$. By \eqref{eq-A3-3-22}
and the second step moment in \eqref{eq-A3-3-24},
\[
 a_0(\xi)\asymp\min(1,|\xi|^2/\gamma^2),\qquad
 \E|X|^2\lesssim\gamma^{-2}.
\]
As $Y\asymp1$ and $\eta=\gamma Y$, these give the second line
of \eqref{ts:freq}. At the original variance $M^{-3/4}\gg\gamma$,
giving the remaining spatial gap. Finally \eqref{eq-A3-3-23}
and \eqref{ts:convert} give on every trial
\begin{equation}\label{ts:reg-fourth}
 J(0)\lesssim_\kappa
 \sum_{j\ge0}(1+j)^{-1}e^{-4b_0\gamma j}
 \lesssim_\kappa 1+\log M' .
\end{equation}
We used the bound $O(1+j)$ for the number of sites at graph
distance $j$.

\paragraph{The fourth moment at zero.}
At $E=0$ and the original variance the initial estimate in \eqref{ts:flow} fails. In fact
\begin{equation}\label{ts:flat}
 J(0)/K\asymp Y^{-2}.
\end{equation}
The upper bound is \eqref{fr:mom}. By symmetry of the even square,
$\alpha=0$. Write $g(p)=\eta/(h(p)^2+\eta^2)$ and denote normalized
grid averages by angle brackets. Near $(\pi,0)$ use coordinates
$a=(p_1+p_2-\pi)/2$, $b=(p_1-p_2-\pi)/2$, so $|h(p)|\le4|ab|$.
For dyadic $\sqrt\eta\le r\le1/16$ one has $g\gtrsim\eta^{-1}$
on $|a|\le r$, $|b|\le\eta/r$. If the increments of the two
coordinates under a shift $\xi$ satisfy
$r/2\le\Delta a<r$, $|\Delta b|\le\eta/(2r)$, the overlap of this
rectangle with its translate has grid mass $\gtrsim\eta$. The same
lower bound holds for each of the disjoint shift sets. Indeed the
rotated grid contains a square subgrid of spacing $2\pi/L$ and
$L\eta\gg1$.
There are $\asymp Y$ such sets. By evenness and Parseval,
\[
 Y^3 J(0)\ge\sum_x|\Im F_{0x}|^4
 =\big\langle\langle g(p)g(p+\xi)\rangle_p^2\big\rangle_\xi
 \gtrsim Y/\eta .
\]
Since $\eta=1/K$, this gives \eqref{ts:flat}.

\paragraph{The part near zero, $M^{-.003}\le |E|\le e_0$.}
Write $h_*=\log(16/|E|)$. On the rectangle
\[
 |\alpha-E|\le\gamma,\qquad
 \gamma h_* /(4\pi)\le\eta\le\gamma h_*/\pi
\]
we have $z/E=1+o(1)$ uniformly. The integral calculation in
Lemma~\ref{fr:root} gives
\[
 \langle(h-z)^{-1}\rangle_L
 =\frac{\ii}{2\pi}\log\frac{16}{-\ii z}
       +O(|z|)+O(L^{-1}\eta^{-2}).
\]
The grid error is $o(1)$. The real part of the leading term is at
most $1/4$ in modulus and its imaginary part is $h_* /(2\pi)+o(1)$.
Taking $e_0$ small makes the rectangle invariant under the
map for $z$. The fixed point and strict Cauchy--Schwarz arguments
of Lemma~\ref{fr:root} give existence and uniqueness. Since
$Y\asymp h_*\asymp h(E)$, this proves \eqref{ts:root}.

For the shell in Lemma~\ref{fr:gap} take $\sigma=h(p)$ of the sign
of $\alpha$ with $|\alpha|+\eta\le|\sigma|\le|\alpha|+2\eta$.
Use $p=(u+v,u-v)$ and restrict to
\[
 |\sigma|/2\le b'=\cos v\le1/2,\qquad
 \cos u=\sigma/(4b').
\]
Both sines have modulus bounded below. The four sign choices have
measures comparable to $\dd\sigma\,\dd b'/b'$ and the logarithmic
length in $b'$ is $\log(1/|\sigma|)\asymp Y$. Thus on mass
$\gtrsim\eta Y$ the imaginary part of $(h-z)^{-1}$ is
$\gtrsim\eta^{-1}$. Positivity of the translated imaginary part
gives both uniform gaps by the squared differences and sum in
Lemma~\ref{fr:gap}. Rounding to the nearest grid site costs
$O(L^{-1})=o(\eta)$ in dispersion, so these gaps hold on the grid
for all the auxiliary variances as well.

For the spatial estimates take the original $\gamma\sim M^{-1}$.
With $U=(\xi_1+\xi_2)/2$, $V=(\xi_1-\xi_2)/2$, the sign calculation
of Lemma~\ref{fr:gap} gives, on at least a quarter of the choices,
\[
 |h(p+\xi)-h(p)|\gtrsim
 \max\{|\sigma|(1-\cos U\cos V),\,b'|\sin U|\}.
\]
Exchanging the coordinates on the cover permits use of the larger
sine. For $|\xi|\ge M^{-3/4}$, a sine of size at least
$c'M^{-3/4}$ gives a difference $\gtrsim M^{-.753}\gg\eta$ on
the full range of $b'$. Otherwise $U,V$ are near multiples of $\pi$
of opposite parity, since equal parity would give a shift smaller
than $M^{-3/4}$ for small fixed $c'$. The constant term then suffices.
For smaller shifts restrict to $1/4\le b'\le1/2$, getting a difference
$\gtrsim|\xi|$ on mass $\gtrsim\eta$. Rounding to the grid changes
the dispersion by $O(L^{-1})$ and its translated difference by
$O(|\xi|/L)$. Thus the shell bounds transfer even at the first
nonzero frequency, by counting the rounding cells. On this shell
the squared resolvent difference is bounded below by a constant times
$\eta^{-2}\min(1,|h(p+\xi)-h(p)|^2/\eta^2)$. This proves the lower
bounds. For the upper bound the weighted density and translated grid
estimate of Lemma~\ref{fr:gap} use only $L^{-1}\eta^{-5}\lesssim\eta^{-3}$.
Its first-frequency test gives the lifted moment in \eqref{ts:freq},
splitting ties symmetrically.

To control the initial fourth moment for all the trial variances,
put $\mathcal R=(|\alpha|+\eta)/\eta$. The pointwise estimate
\eqref{fr:point} still holds. Indeed $|\alpha|+\eta\le2e_0$ and
$|\alpha|/(|\alpha|+\eta)\to1$ uniformly, so in the central
rectangles of Lemma~\ref{fr:kernel} the level stays away from zero
in the rescaled variables and $\sin^2u+\sin^2v$ is bounded below.
These are the two lower bounds used for \eqref{fr:chart}. The outer
rectangles have the same smooth bounds after rescaling, and
$\eta L\gtrsim M^6$ pays for all periodic images. In the summation
of fourth powers the mass of $\rho_0\asymp t$ in $\mu$ is now bounded
by $O_{C_L}(\Lambda t)$, by summing over the $O(\log L)$ dyadic
sizes of the first coordinate. Below $1/\mathcal R$ the logarithmic
factor in \eqref{fr:point} is summable against $t$. Each middle
shell costs $O_{C_L}(\Lambda/\mathcal R)$ and the upper tail is
geometric. Since $|\alpha|\asymp|E|$ and $|E|\ge M^{-.003}$, this gives
\begin{equation}\label{ts:initial}
 J(0)=Y^{-3}\sum_x|F_{0x}|^4
 \lesssim_{C_L}\frac{\Lambda(1+\log\mathcal R)}
                       {Y^3(|\alpha|+\eta)}
 =o(M^{.0031}).
\end{equation}
The last estimate also follows from \eqref{ts:reg-fourth} on
the regular part, with $\mathcal R=(|\alpha|+\eta)/\eta$ there
as well. Thus all trials start with $J(0)=o(M^{.0031})$ uniformly.

\subsection{One stopped comparison}

For each trial $M^{1/3}\lesssim \mathfrak m\le M$ and
$\mathfrak m/\Lambda\lesssim K\lesssim\mathfrak m$. In particular
$K\asymp K_E$ at the original variance. Use
$B(s)=M^{.0032}e^{7s}$ and $b_0=B/K$.
Up to $s_0$, $b_0\le M^{-.329}$, improving to $M^{-.9966}$ for
the original variance. Stop jointly at $J=B$, loss of
$1/2\le y\le2$ or $\|Q-\overline Q\|=c_1$ for small fixed $c_1$.
For the original variance include the inverse bounds
$U_s/2\preceq\mathcal L^{-1}\preceq2U_s$ of Section~\ref{cl:sec}.
All integrands are stopped at first contact.

For a multiplier $q$ of $Q_0$, $|q|\le1$ by Ward and
$1-\Re q\gtrsim1$. The denominator $1-(1-e^{-s})q$ has real part
bounded below, and $1-\overline q_s=(1-q)/(1-(1-e^{-s})q)$,
where $\overline q_s$ denotes the multiplier in \eqref{cl:reference}.
Thus $\|\overline Q_s\|\lesssim e^{-s}$ and $\|(I-Q_s)^{-1}\|\lesssim1$
up to the stop. The estimates \eqref{cl:basic} and \eqref{cl:analytic}
use this inverse, Ward and polynomial norm conversion, valid since
$c_x\asymp Y^3\gamma^2 e^{-s}$. Hence $b\lesssim_*\Lambda\sqrt{b_0}$,
and the bracket rates for the field and the two counting matrices
are $O(b_0)$ and $O(b_0^{2/3})$, respectively. For all trials the
integrated drift errors are $O_*(\Lambda^2 M^{-.329/2})$.
The maximal inequalities of Section~\ref{cl:sec} give primitive
maxima at most $M^{-.09}$ with high probability. The factor in
comparing the counting matrices to their deterministic Riccati
solutions is at most $e^{3s_0}$, by contraction and the Lipschitz
bound for $-X+X^2$. This improves both field and analytic stops.

For the original variance use primitive tolerances $M^{-.48}$ for
the field and $M^{-.31}$ for the matrices, since the integrated
brackets are $O_*(\Lambda M^{-.9966})$ and
$O_*(\Lambda M^{-.6644})$. The integrated drift errors are
$O_*(\Lambda^2 M^{-.4983})$. This gives the field and analytic
errors of \eqref{ts:flow}. For \eqref{cl:inverse}, the frequencies
above $M^{-3/4}$ use the fixed gap in \eqref{ts:freq}, while the
others cost at most
\[
 \frac{C Y}{Kc_0^\circ}(M^{-3/2}+\eta^2\log L)
 \lesssim M^{-1/2}/Y+Y\log L/M\lesssim_* M^{-1/2}.
\]
Thus the bracket of \eqref{cl:primitive} integrated up to each
integer endpoint and $s_0$ is $O_*(\Lambda M^{-1/2})$. Require
maxima $M^{-.21}$ at all these normalizations. In the inverse rule
following \eqref{cl:inverse} the leading mass coefficient differs
from $\dot U_s$ by $o(M^{-.46})\dot U_s$ in either direction.
The remaining integrated drift is bounded in both signs by
$O_*(\Lambda^2 M^{-.4983}+\Lambda M^{-1/2})U_s$ by
\eqref{cl:forms} and monotonicity. Since $U_r\preceq C U_s$ for
$0\le r-s\le1$, inversion gives the form error in \eqref{ts:flow}.

Finally, for every trial apply \eqref{cl:fourth} to
$X=B^{-1}\int D_{jx}^2\,\dd c_j$. Its hypotheses hold since
$\Lambda b_0^{1/3}=o(1)$ and the Hilbert inverse is bounded.
Contraction gives $\langle D_{\cdot x},\mathcal P D_{\cdot x}\rangle_c
\le BX$. Thus the drift is at most $-2X+o(1)$ and the integrated
bracket is $O_*(\Lambda M^{-.329/3})$. With high probability all
primitive maxima are below $1/16$. Damping costs at most twice
this maximum, so \eqref{ts:initial} gives $X<1/2$ throughout.
This excludes joint contact. Positivity and the bounded inverse
give continuation as in Section~\ref{cl:sec}. In particular every
auxiliary trial has $\|\nu-m/Y\|_\infty=o(1)$ in its own units
on its successful event.

\subsection{Smoothing and the analytic row}

Return to the original variance. For $s\ge s_0/4$,
$e^s/Y\to\infty$ uniformly. By \eqref{ts:freq},
\[
 \widehat{\overline{\mathcal L}}_s/c_s^\circ
 =\frac{a_0}{e^{-s}+(1-e^{-s})a_0}
 \asymp\min(1,\ell_s^2|\xi|^2).
\]
Indeed below $\eta$ use $e^s a_0\asymp\ell_s^2|\xi|^2$, and
above it use $e^s a_0\gtrsim e^s/Y$. The free transition has second
moment $O(\ell_s^2)$ by summing independent symmetric lifts over
a geometric number of steps of mean $e^s$. The squared differences
on shifts of length $O(\ell_s)$ with coefficient $\ell_s^{-4}$
are dominated by this form, giving \eqref{cl:cells}. The multiplier
\eqref{cl:symbol} is at most $\theta/4$ outside $A_\theta/\ell_s$
for large fixed $A_\theta$. The retained frequencies cost
$O(A_\theta^2+\ell_s^2/L^2)$ on the squared first norm, giving
\eqref{cl:inj} with a fixed coefficient by \eqref{ts:flow}.

For $s_0/2\le s\le s_0$ start the Riccati comparison at
$r=s-d_0\Lambda/2000$ and set $\delta=e^{r-s}$. Subtracting two
primitive values gives error $O(M^{-.31}\delta^{-3})$ simultaneously
on these intervals. The lower form just proved gives \eqref{cl:heat}
by splitting at $u/\ell_r$. Its iteration in Section~\ref{cl:sec}
uses only $\ell_r\le L$, polynomial $\ell_r$, and Markov contraction.
Thus in the lazy expansion there the first $O(\Lambda)$ terms and
the identity cost $O(\delta\Lambda)$ in Hilbert norm, and the
positive remainder costs $O(\sqrt\delta+\ell_r/L)$ from second to
supremum norm. Transport to $c_s$ costs $O(\delta^{-1/2})$ on
the output. This proves \eqref{cl:smooth}, since
$\ell_r/\sqrt\delta=\ell_s\le L$ and $\|Q_s\|\lesssim e^{-s}+M^{-.29}$.
Iteration and duality give \eqref{wa:power}.

The preceding primitive tests allow tolerance $M^{-d_0/100}$ also
on the last half by subtraction. For $u_j=\mathcal Q^j\mathbf1$
take fixed $q$ with $qd_0/4000>C_L+2$. Then $\|u_q\|_\infty\le M^{-1}$
by \eqref{cl:smooth} and norm conversion. For $1\le j<q$ the
product calculation of \eqref{wa:triangular} applies since
\eqref{cl:row} before centering and \eqref{cl:analytic} hold up to
our stop. The bracket rates $O_{*,q}(\epsilon^{2/3})$ allow the
same tolerance. Integrating that triangular system gives initial
contribution $O_q((1+s_0)^q e^{-s_0/2})$ and errors
$O_{*,q}(M^{-d_0/100}+\Lambda M^{-.9966/3}+M^{-1})$ at $s_0$,
proving the row estimate.

\subsection{All widths at the first correction}

Let $\rho=\gamma e^{-s_0}$ and $\sigma^2=\gamma-\rho$ for the
original proposal. For $\rho_j=2^j\rho\le M^{-.35}$, $j\ge0$, run
the trials of total variance $\gamma_j=\sigma^2+\rho_j$ to time
$\log(\gamma_j/\rho_j)\le s_0$. Each $\gamma_j$ lies between
$M^{-1}$ and $M^{-1/3}$. On the same Brownian path the terminal
physical matrix $H=A+[B(\sigma^2)]$ is identical for all trials.
With $s_j'=\log(\gamma_j/\rho_j)$, the equality
$\gamma_j(1-e^{-s_j'})=\sigma^2$ holds exactly. By
\eqref{ts:root}, the free heights satisfy $Y_j\asymp Y$ uniformly.
The union over these
$O(\Lambda)$ trials gives, before any selection, physical diagonals
\[
 \widetilde\nu^{(j)}=Y_j\nu^{(j)}_{s_j'},\qquad
 |\widetilde\nu^{(j)}_x|\lesssim Y,\qquad
 \Im\widetilde\nu^{(j)}_x\asymp Y .
\]

For $u=\omega\rho Y$ consider the physical passive inverse
\[
 V_\omega=(H-E-\rho[\Re\widetilde\nu+
                    \ii\omega\Im\widetilde\nu])^{-1},
 \qquad \widetilde\nu=Y\nu_{s_0}.
\]
If $\rho_j\le\omega\rho\le2\rho_j$, its shift differs from
$\rho_j[\widetilde\nu^{(j)}]$ by $O(u)$ and both absorptions are
comparable to $u$. The column comparison in Section~\ref{cl:sec}
thus gives $\Im(V_\omega)_{xx}\lesssim Y$ directly from the
trial diagonal. For $\omega\rho>M^{-.35}$ we have
$u\ge c_\kappa M^{-.35}$. The same comparison uses
$(A-E-\ii u)^{-1}$ since the physical potential is at most
$M^{-.4}=o(u)$ with high probability. For $u\ge e_0$ the norm bound gives
$O(1)=O_\kappa(Y)$. For $u<e_0$ the grid error in the free
diagonal is $O(L^{-1}u^{-2})=o(1)$. When $|E|\le e_0$ the
integral formula in Lemma~\ref{fr:root} bounds the integral by
$O(1+\log(16/|E+\ii u|))=O(Y)$. For $|E|\ge e_0/2$ the bounded
Cauchy integral in Section~\ref{sc-A3-2} gives $O_\kappa(1)$
at small widths, and the norm bound covers the remaining widths.
For the real part of the trial field we used only $|m|/Y=O(1)$.

It follows that $p_{\omega,x}=\Im(V_\omega)_{xx}/\Im\widetilde\nu_x
\lesssim1$. The dyadic positive sum and interpolation in the proof
of \eqref{cl:passive} give the bound for $|C|^{1.02}$ and the
mixed bound $O(\sqrt{K/\omega})$. By \eqref{cl:mixed},
$\|C\|_{\mix}\lesssim K^{1/3}J^{1/6}\le M^{.334}$ for large $M$.
As $0\preceq N_\omega\preceq\omega N_1$ and $N_1=\Im C$, testing
positive forms and applying Cauchy--Schwarz gives
\[
 \|N_\omega\|_{\mix}\lesssim
 \min(\omega M^{.334},\sqrt{K/\omega})\lesssim M^{.44475}
\]
by splitting at $M^{.1105}$. This proves \eqref{ts:width}.

Finally put $\mathscr R=\ell_{s_0}M^{d_0}$. Then
$\mathscr R\beta/Y=M^{d_0/2}/\sqrt Y\to\infty$.
Conjugating the scaled inverse matrix by the exponential of
$c'\beta d(x,\cdot)/Y$ changes only the hopping, by $O(c'\beta)$.
For small $c'$ the absorption gives
$|G_{xz}|\lesssim\beta^{-1}\exp(-c'\beta d(x,z)/Y)$.
Outside $d(x,z)/\mathscr R\le M^{-d_0/4}$ this absorbs every fixed
polynomial and stretched exponential in $d(x,z)/\mathscr R$ of
order at most one. Inside, the exponential weights equal $1+o(1)$.
By Markov contraction and the triangle inequality this initializes
the weighted row tests also for each fixed transition power.
For a nonnegative $1$-Lipschitz $F$ use the exponent
$\pm a_*((1+F/\mathscr R)^b-1)$, $0<b\le1$.
It changes $C_\omega^{-1}$ by $O(a_*Y/(\mathscr R\beta))=o(1)$
uniformly in $\omega$. Since $\|C_\omega\|\le1/\omega$ and
removing the regularization costs at most $e^{2a_*}$, this gives
the conjugated bound of \eqref{wa:spatial}, completing the proof.

\section{Stronger bounds at the joins}\label{tw:sec}

On the full range \eqref{ts:range}, the small initial fourth moment
in Proposition~\ref{ts:clean} permits smaller mixed norms throughout
the successive proposals. We need the improvement even on the first
few stages, where the estimates of Section~\ref{tr:sec} will use it
to control compressions to sets of small mass.

Keep \(s_0=d\Lambda\), \(s_w=60\Lambda\), \(a,b_j,b_f\) and
\(R_s^{\rm len}\) of Section~\ref{wa:sec}. Replace the first two
allowances of \eqref{wa:caps} by
\begin{equation}\label{tw:caps}
 A(s)=M^{.23}e^{-(s-s_0)/100}+M^a,\qquad
 B_\flat(s)=B_*+M^{-b_j}A(s)^4 .
\end{equation}
We also record the coarser estimate with
\(B(s)=B_\flat(s)+M^{.93}e^{-(s-s_0)/4}\).
The distinction matters in \eqref{co:unweighted}, where the old
fourth column norm must be \(O(A)\). At \(s_0\) the ratio \(B/A^4\)
is of order \(M^{.01}\).

\begin{proposition}\label{tw:warm}
Fix \(D_*>0\). Use the stages and fresh proposals of
Proposition~\ref{wa:prop}, starting with the successful proposal of
Proposition~\ref{ts:clean}. Take the even side \(n=L\) with
\(M^{31}=o(n)\) and \(n\le M^{B_0+1}\). Uniformly for every
deterministic \(E\) in \eqref{ts:range}, there are Borel tests with rejection
probability at most \(M^{-D_*}\) on each fresh proposal conditional
on any successful incoming history. The conclusions
\eqref{wa:ordinary}, \eqref{wa:spatial} and \eqref{wa:terminal}
hold with \(A,B_\flat\) from \eqref{tw:caps} in place of \(A,B\),
including the independence of the constants in \eqref{wa:terminal}
from \(B_0,D_*\). In particular \(J(s_0-)\le M^{.0033}\), and on the
whole successful prefix from \(s_0\), including both sides of joins,
\begin{equation}\label{tw:bounds}
 \begin{aligned}
 &y=1+o(1),\qquad \|Q\|\le M^{-d/10000},\qquad
 J\le B_\flat\le B,\qquad B/K\le M^{-.069},\\
 &\|C\|_{\mix}+\sup_{\omega\ge1}\|N_\omega\|_{\mix}\le M^{.461},
 \qquad \sup_{\omega\ge1,x}p_{\omega,x}\lesssim1,\\
 &\|\mathcal P f\|_{L^2(c)}
 \le C_0\|f\|_{L^1(c)}+M^{-d/10000}\|f\|_{L^2(c)} .
 \end{aligned}
\end{equation}
At every reached join Proposition~\ref{co:jump} and
Lemma~\ref{co:source} apply with these allowances.
\end{proposition}

\begin{proof}
We give the changes to the proof of Proposition~\ref{wa:prop}.
All differential estimates are on the common stopped prefix and may
be stopped earlier for the tests of Section~\ref{tr:sec}. The
correction estimates use only the state reached before the correction.
In particular, we can establish the estimates here without using the
improved rank bound in Proposition~\ref{tr:rank}.

\paragraph{Initial margins and deterministic comparisons.}
By \eqref{ts:root}, \(c_\kappa\le Y\lesssim\Lambda\),
\(|\Re m|\lesssim1\) and \(M/\Lambda\lesssim K\lesssim M\).
On the original variance clock,
\[
 \ell_s=\mathfrak m e^{s/2}/Y^{3/2},\qquad
 \ell_{s_w}\lesssim_\kappa M^{31}=o(n),\qquad
 \beta_{s_w}^{-1}=\mathfrak m M^{60}/Y^2\lesssim_\kappa M^{61}.
\]
Thus the square accommodates the whole evolution. We also have
\begin{equation}\label{tw:margin}
 \begin{gathered}
 0\le -2A'/A\le .02,\qquad
 0\le -B_\flat'/B_\flat\le .04,\qquad
 M^{-b_j}\le B_\flat/A^4\le B_*M^{-4a}+M^{-b_j}=o(1),\\
 B/K\lesssim \Lambda M^{-.07}\le M^{-.069},\qquad
 A=O(M^a),\quad B=O(1)\quad(s\ge30\Lambda).
 \end{gathered}
\end{equation}
The last two assertions follow from \(.23-(30-d)/100<0\),
\(.93-(30-d)/4<0\) and \(4a<b_j\). By \eqref{ts:flow} the
initial ratio \(J/B_\flat\) is at most \(M^{.0033-.92+b_j}\).
By \eqref{ts:width} the initial active and passive mixed norms
are at most \(M^{.334}\) and \(M^{.445}\), respectively. Both
incoming ratios therefore vanish since \(A(s_0)^2\ge M^{.46}\).

We specify the Fourier estimates used from now on. For
\(s\ge s_0/2\) one has \(e^s/Y\to\infty\) uniformly. By
\eqref{ts:freq} and \(\ell_s^2=e^s/(Y\eta^2)\),
\begin{equation}\label{tw:form}
 \frac{\widehat{\overline{\mathcal L}}_s(\zeta)}{c_s^\circ}
 =\frac{a_0(\zeta)}{e^{-s}+(1-e^{-s})a_0(\zeta)}
 \asymp \min(1,\ell_s^2|\zeta|^2).
\end{equation}
Indeed below \(\eta\) the product \(e^s a_0\) is comparable
to \(\ell_s^2|\zeta|^2\), and above \(\eta\) it is at least
\(c e^s/Y\). Thus \eqref{cl:symbol} is bounded above by any
fixed \(\theta/4>0\) outside a ball of radius \(C_\theta/\ell_s\)
for large \(M\). The ball costs \(O_\theta(1)\) on the squared
first norm as \(\ell_s\le n\). Under the relative form comparison
and \(y=1+o(1)\) this gives \eqref{cl:inj} with constant coefficient,
as well as \eqref{cl:heat} and \eqref{co:grid}. The symmetric lift
of the deterministic transition has second moment bounded by
\(C e^s/(Y\eta^2)=C\ell_s^2\), using \eqref{ts:freq} and the
geometric mixture in \eqref{cl:symbol}.

\paragraph{Corrections with the smaller allowances.}
Take the same \(\kappa_{\rm w},\delta,\xi\) as in Section~\ref{co:sec}.
At a pre-correction endpoint impose the incoming hypotheses there
with \(B_\flat\). These hold initially by the preceding estimates
and the nearest-neighbor conjugation in that section, since
\(\ell_{s_0} M^d\beta_{s_0}/Y=M^{d/2}/\sqrt Y\).
At later endpoints they will follow from the continuous tests.
Include the physical increment bound \(M^{-.4}\) as in
Section~\ref{wa:sec}. The scaled free norm is \(O(Y)\), and
the installed norm in \eqref{co:rank} summed over \(O_*(\Lambda)\)
stages is \(o(1)\). Inductively \(\|H_t^{\rm ref}\|=O(Y)\), with
range \(O(\ell_s)\), giving the same lower bound
\(\beta^{.735}M^{-o(1)}\) for \(Z_i\) at the next join.

The proof of \eqref{co:diag} uses \(M^a A^2\le M^{\kappa_{\rm w}} A^2\),
and \eqref{co:dom} and \eqref{co:block} use only the incoming
Hilbert conjugations and \(R_s^{\rm len}\le M^d\). In
\eqref{co:unweighted} the old normalized column has fourth norm
at most \(B_\flat^{1/4}\le A\) by \eqref{tw:margin}. The powers in
the fixed point and the two passive comparisons are consequently
unchanged. Interpolation from \eqref{co:conj} uses
\(\ell_s\le M^{31+o(1)}\), \(\beta^{-1}\le M^{61+o(1)}\) as before.
With \eqref{tw:form} supplying the grid bound, the relative form
error is \(O_*(\delta M^{90\kappa_{\rm w}+4d})=o(\xi)\). This proves all
the required changes \eqref{co:active}--\eqref{co:weighted}.
The source estimate uses \eqref{co:diag} and \eqref{co:sand}
with the same factors, so \eqref{co:sourceout} also follows.

\paragraph{Propagation through the scalar and form tests.}
On \(J\le B_\flat\), \(\|Q\|\le1/4\), the cost of the drift
insertion and of \(v\) is \(O_*((1+\Lambda)\sqrt\epsilon)\)
by \eqref{cl:basic}. In \eqref{cl:inverse} the low-frequency
contribution using \eqref{ts:freq} is
\[
 O\!\left(\frac{Y}{Kc_0^\circ}(M^{-3/2}+\eta^2\log n)\right)
 =O_*(M^{-1/2}/Y+Y\Lambda/M)=O_*(M^{-1/2}).
\]
Thus the brackets for the field, counting matrices and
\eqref{cl:primitive} have rates
\(O_*(\epsilon^{2/3}+\epsilon+M^{-1/2})\). Require primitive
maxima \(M^{-d/100}\) on each proposal, with deterministic unit
endpoints for the inverse, also including the stage end.
The martingale inequality of Section~\ref{cl:sec} allows every fixed
polynomial union. Adding the field changes and the relative changes
of the inverse at earlier joins costs \(O_*(\Lambda M^{-b_j})\)
in their respective normalizations, since \(U_s\) increases.
As in Section~\ref{wa:sec}, the field error is \(o(1)\), and the
resulting mass error integrates against \(\dot U_s\) with relative
coefficient \(o(1)\). This propagates the relative form comparison.
The damped equation \eqref{cl:analytic} for \(Q\) absorbs its
quadratic term at cost at most a quarter of the running maximum.
The initial bound \(M^{-d/4000}\) and the summed errors give
\(\|Q\|=o(M^{-d/10000})\). The triangular system
\eqref{wa:triangular} from \(s_0/2\) now gives the analytic row
bound. Indeed the same primitive tolerance applies to its finitely
many coordinates per site, and the changes in absolute row sums
are \(O(M^{-b_j})\) by \eqref{co:weighted}.

For smoothing take the last \(2d\Lambda/10000\) units, using the
clean primitives from Proposition~\ref{ts:clean} if necessary.
The Riccati comparison for \(\mathcal P^\natural\) costs
\[
 O_*\big(M^{6d/10000}\Lambda(M^{-d/100}+M^{-b_f})\big)
       =o(M^{-d/10000}).
\]
In the expansion following \eqref{cl:heat}, with
\(\gamma'=M^{-2d/10000}\), the short part costs
\(O_*(\gamma'\Lambda)\). The remaining \(2\to\infty\) bound
in the starting measure is \(O(\sqrt{\gamma'}+\ell_{\rm start}/n)\)
by \eqref{tw:form}. Transport to the current measure costs
\(O((\gamma')^{-1/2})\), so duality gives the last estimate of
\eqref{tw:bounds} and iteration gives \eqref{wa:power} with the
same choice of \(q\).
In particular, for \(f\ge0\) of mass at most \(2\mu\) with
\(\mu=O(M^{-.01}\Lambda)\), \eqref{cl:inj} gives
\[
 \langle f,\mathcal P f\rangle_c
 \le \tfrac18\|f\|_{L^2(c)}^2+M^{-.005}\mu .
\]

For \(X_x=\|Y_x\|_{4,c}^4/B_\flat\) use \eqref{cl:fourth}
and \eqref{cl:inj} with \(6\theta<1/20\). By \eqref{tw:margin}
and a sufficiently large fixed \(B_*\), the upper drift is
\(-.7X_x+1/16\) and the standard deviation is
\(O_*((B_\flat/K)^{1/6})\). By \eqref{co:weighted}, including
the change of measure, the jump in \(X_x^{1/4}\) is at most
\[
 C_*\xi(1+A/B_\flat^{1/4})\le C_* M^{-3b_j/4}.
\]
These jumps and the primitive maxima \(M^{-d/100}\) sum to
\(o(1)\), closing the fourth test with strict slack.

\paragraph{Passive diagonals and mixed norms.}
Use the same grid of fixed shifts as in Section~\ref{wa:sec}.
For the diagonal test the moving absorption is \(\ii v'[y]\).
The provisional diagonal bound and \eqref{wa:scalar} give the
same normalized fourth column estimate
\(O_*(K^{1/4}\epsilon^{1/60})\) at every width by dyadic summation.
The bracket rate for the logarithmic test there is therefore
\(O_*(M^{-.069/15})\), permitting tolerance \(M^{-d/1000}\).
At the first \(\omega\ge2\) the initial maximum of
\(p_{\omega,x}+.01\) is bounded by \eqref{ts:width} or by
\(\omega=2\), and its ratio to \(\omega\) is at most \(.86\)
by the analytic row bound. Thus the negative half-power comparison
of Section~\ref{wa:sec} applies with the same constants, including
the \(O_*(\xi)\) logarithmic changes from \eqref{co:passive}.
It requires no decay of \(\Re m/Y\).

For the mixed tests starting at \(i\) freeze the extra absorption
as \(\ii v\Id\) and use \(U=A(i)^2\) for \(v=0\),
\(U=M^a A(i)^2\) for \(v>0\). In the latter case
\(\omega(i)<M^{a/2}\) is covered by \(N_\omega\preceq\omega N_1\)
on the whole stage. In every tested case
\[
 R_*'=K/U^2\ge c M^{.08-2a}/\Lambda\ge M^{.079}
\]
for large \(M\). The comparison
\eqref{wa:fixed}, the drift and \eqref{wa:hs} use just the
provisional mixed ratios, \(y=1+o(1)\), the passive diagonal
bound and the estimate on \(\mathcal V\). In particular the
insertion divided by \(\omega\) costs
\(O_*((1+\Lambda)\sqrt\epsilon+\ind_{v>0}M^{-a/4})=o(1)\).
The stochastic insertion uses the active covariance since the
additional shift is constant.

To check the sampling step, use \(m'=\lfloor R_*'M^{-\xi_0}\rfloor\)
draws on each side, \(\xi_0=\min(a,d/10000)/100\).
The relative mean square error from \eqref{wa:hs} is
\(O_*((m')^{-1}+R_*'/(m')^2)=o(1)\). In the mean bracket
calculation the covariance term divided by \(U^2\) in second norm
is bounded by
\[
 C_* M^{\xi_0}
 \begin{cases}
 U^{-1}+M^{-d/10000}, & v=0,\\
 M^{-a/2}, & v>0 .
 \end{cases}
\]
These bounds follow respectively from the smoothing just proved
and the reversible row bound \(O_*(1/\omega)\) for
\(\mathcal P^v\). Both vanish since \(U\ge M^{2a}\).
Consequently the sampling argument following \eqref{wa:hs} bounds
the probability of crossing the martingale threshold \(U/40\) by
\[
 C_*\exp(C_*m'\Lambda-c_*R_*'(1+\Lambda)^{-4}),
\]
smaller than every inverse power since
\(M^{-\xi_0}(1+\Lambda)^5=o(1)\). With incoming ratio
at most \(1/2\), the conversion to current legs and
\eqref{tw:margin} give ratio at most
\((1+o(1))e^{-.48(s-i)}(1/2+1/40+o(1))\).
This restores strict slack below \(1/2\) after a unit of time,
allowing the next correction. The fixed factor for widths between
grid points still gives \(O_*(M^{.46+a})\) for the sum of the
mixed norms, as required in \eqref{tw:bounds}.

\paragraph{Spatial and terminal estimates.}
We finish by checking the uniformity of the remaining tests in
Section~\ref{wa:sec}. The cutoff energies for the displacement
argument use the upper bound in \eqref{tw:form}, and the restriction
to long jumps uses the second displacement moment proved above.
Together with \eqref{wa:power} these give the same choice of
\(n_0,K_0\) independent of \(B_0,D_*\). For each fixed power
in \eqref{wa:displacement}, a single drift insertion costs
\(O_*((1+\Lambda)\sqrt\epsilon)\). The directional noise has
standard deviation \(O_*(\epsilon^{1/3})\). In a contraction of
two noises from the product rule, apply this directional estimate
to the inner one and sum the weighted entry standard deviations of
the outer one, which costs \(O_*(1)\). The intervening transitions
preserve the polynomial bound by the stopped displacement moments.
The full drift error is therefore
\(O_*((1+\Lambda)\sqrt\epsilon+\epsilon^{1/3})=o(1)\).
In \eqref{wa:shells} the exponent loss can still be taken below
\(d/10000\), since the crude powers \(C',C''\) depend only on the
polynomial bounds for \(n,\ell_s,\beta^{-1}\) and the allowance in
\eqref{wa:high}. The interpolation with \(2\tau(C''+1)<d/50000\)
therefore gives the same row errors. The fourth test
\eqref{wa:decline} starts with \(J\le C_J\) by \eqref{tw:margin}.
The constant \(C_J\) depends only on the Fourier bounds used to
choose \(B_*\).

For \eqref{wa:active} the unweighted saving from \eqref{wa:scalar}
is at least \(M^{-.069/12}\) relative to \(K^{1/4}\), and for the
normalized fourth column it is \(M^{-.069/4}\).
Thus one can retain \(M^{-d/50000}\) at a fixed positive rate.
The passive decay \((t')^{-.45}\) in \eqref{wa:tworates} uses
the uniform diagonal bound. Hence \eqref{wa:pass4} and the trace
test \eqref{wa:trace} apply with their original powers and frozen
absorption \(\ii v[y_i]\). This proves the required endpoint
conjugations. For \(s\ge30\Lambda\) the weighted fourth and mixed
changes in \eqref{co:weighted} are \(O_*(M^{-b_j+2a})=o(M^{-b_f})\).
Earlier spatial restarts require only the Hilbert and Euclidean
changes. We can therefore choose the reduced rates, the starting
factor \(\zeta_-\) and then the fixed stage length \(L_0\) in
the order of Section~\ref{wa:sec}.

Finally \eqref{wa:pair} starts after \(31\Lambda\) with the same
costs \(O(K^{1/3})\) and \(O_*(K^{.35})\) from the bounded fourth
rows. Its proof through \eqref{wa:sum} uses \(K\) as mass parameter.
Uniformly \(A_u^{2.2}/\sqrt K=o(1)\), the sample size is
\(\gtrsim_* K^{.303}\), and \((1+\Lambda)^2 A_u^{4.2}/K=o(1)\)
since \(A_u=O_*(K^{.17})\). At \(s_w\) the decaying term in
\(A_0\) vanishes since \(.17-.009(60-31)<0\).
The polynomial fourth and pair tests use only \(C_J,K_0\), the
geometry and the prescribed orders in choosing their limiting
constants. As in Section~\ref{wa:sec}, the other fixed parameters
enter errors tending to zero. This gives \eqref{wa:spatial} and
\eqref{wa:terminal} through the last correction. The tests use the
same Borel operations, and increasing the failure power for the
individual tests gives the stated conditional probability.
\end{proof}

\section{A rank saving for the short paths}\label{tr:sec}

For \(E\) in \eqref{ts:range} we compare a primary square
with a separate copy for each path. The Gaussian cost of this
comparison can exceed the length of the path. We show that the
rank charged per unit cost tends to zero as a power of \(M\).
The gain comes from testing the resolvent on the sites where the
discrepancy is large. Such sites may be selected after seeing the
proposal.

\begin{proposition}\label{tr:rank}
In Proposition~\ref{tw:warm} one can include additional tests with
conditional rejection probability smaller than every fixed inverse
power of \(M\) on each fresh stage. At every join \(s_j\), including
\(s_0\) and \(s_w\), use exactly the correction of
Proposition~\ref{co:jump}. Let \(s_{-1}=0\) and let
\[
 v_j=(e^{-s_{j-1}}-e^{-s_j})/\mathfrak m,\qquad
 b_{j,I}=\|\Delta_{j,I}\|_2^2/v_j,\qquad
 \mathcal A_{j,I}=Y^2\|\Delta_{j,I}\|_2^2/\beta_{s_j}
\]
for a physical endpoint discrepancy on a cell \(I\). At each reached
successful incoming state, simultaneously for all current discrepancies
with \(\mathcal A_{j,I}\le M^{.9905}\),
\begin{equation}\label{tr:cost}
 \rank T_{j,I}\lesssim M^{-.00018644}\mathcal A_{j,I},
 \qquad \rank T_{j,I}\le M^{-.00018} b_{j,I}.
\end{equation}
The second estimate also holds at \(j=0\) with
\(\mathfrak m\|\Delta_{0,I}\|_2^2\) in place of \(b_{0,I}\).
The bounds sum over any collection of cells and stages.
\end{proposition}

\subsection{Tests on one set}

Write \(\Omega\) for a comparison square and \(h=c(S)=\sum_{x\in S}c_x\)
for the mass of \(S\subset\Omega\). Define
\[
 \rho(h)=\min\{1,\max\{M^{.0035}h,M^{-.003}\}\},\qquad
 \theta=.14,\quad \sigma=\theta/2,\quad b=.08 .
\]
Here \(b\) is a width exponent. For a matrix \(W\) put
\[
 \Gamma_c(W)_{xz}=\frac{|W_{xz}|^2}{K\sqrt{c_xc_z}},\qquad
 \mathcal N_{F,S}(W)=\|1_F\Gamma_c(W)1_S\|^{1/2},
 \qquad \mathcal N_S=\mathcal N_{S,S}.
\]
Our main estimate is
\begin{equation}\label{tr:sets}
 \mathcal N_S(N_\omega)^2\lesssim_*
          \omega^{-b}\rho(c(S))^\theta
       \qquad(S\subset\Omega,\ \omega\ge1).
\end{equation}
We prove it from the first incoming endpoint through the last
outgoing endpoint. The lower cutoff in \(\rho\) makes a single
operator estimate at each tested width sufficient for all sets.

Indeed \(\mathcal N_{F,S}(W)\) is the supremum of
\(K^{-1/2}\|[\sqrt f]W[\sqrt g]\|_{\HS}\) over nonnegative
\(L^2(c)\) unit fields supported on \(F,S\), respectively.
This follows by testing on counting vectors \(\sqrt c\,f,\sqrt c\,g\).
An empty test is zero. These seminorms obey
\begin{equation}\label{tr:sand}
 \mathcal N_{F,S}(D^{1/2}T D^{1/2})^2
 \le \|T\|^2\mathcal N_F(D)\mathcal N_S(D)\qquad(D\succeq0)
\end{equation}
by Schatten H\"older with exponents \(4,\infty,4\). Indeed the
fourth power of the Schatten \(4\)-norm of the left factor is
\[
 \|[\sqrt f]D^{1/2}\|_{\mathfrak S_4}^4
 =\|[\sqrt f]D[\sqrt f]\|_{\HS}^2\le K\mathcal N_F(D)^2 ,
\]
and the right factor has the analogous bound with \(g,S\).
When \(\Gamma_c(W)\) is symmetric and \(F=S\),
one may take \(g=f\) by entrywise nonnegativity and the Rayleigh
quotient. Thus \(\mathcal N_S\) is monotone in positive order on
positive matrices, by eigenvalue monotonicity after the diagonal
compression.

Use \(C_\omega,N_\omega,p_{\omega,x}\) of Section~\ref{wa:sec}.
We use the following consequences of \eqref{tw:bounds},
\begin{equation}\label{tr:inputs}
 \begin{gathered}
 y=1+o(1),\qquad \epsilon=J/K\le M^{-.069},\qquad
 \sup_{\omega,x}p_{\omega,x}\lesssim_*1,\qquad
 \sup_\omega\|N_\omega\|_{\mix}\le M^{.461},\\
 \|\mathcal P f\|_{L^2(c)}
 \le C_*\|f\|_{L^1(c)}+\tfrac18\|f\|_{L^2(c)}
 \end{gathered}
\end{equation}
as well as the analytic inverse bound and \eqref{cl:basic}.
These hold up to the joint stop, with fixed factors in the
polynomial bounds harmless. We have \(c_\kappa\le Y\lesssim\Lambda\),
so \(M/\Lambda\lesssim K\lesssim M\).

Test fixed extra widths \(v'=0\) and dyadic \(v'>0\) from just
below \(\beta_{s_w}\) to \(1\), using \(\omega=1+v'/\beta\).
Set
\[
 \mathcal K_\omega=\Gamma_c(C_\omega),\qquad
 X_\omega(S)=\|\mathcal K_\omega1_S\|,\qquad
 Y_\omega(S)=\|1_S\mathcal K_\omega1_S\| .
\]
The field operator \([1/\sqrt c]\mathcal K_\omega[\sqrt c]\)
has row sums \(p_{\omega,x}/\omega\) by Ward.
It is self-adjoint in \(L^2(c)\), so its first and second norm
bounds are \(C_*/\omega\). At \(\omega=1\) it equals \(\mathcal P\).
At each stage start require
\begin{equation}\label{tr:caps}
 X_1(S)\le H_0\rho(h)^\sigma,\qquad
 Y_1(S)\le H_1\rho(h)^\theta,\qquad
 Y_\omega(S)\le H_2\omega^{-b}\rho(h)^\theta\quad(v'>0)
\end{equation}
for fixed large \(H_0,H_1,H_2\) chosen in this order. We allow twice
these bounds on a continuous stage.

At \(s_0\) before correction, \(J\le M^{.0033}\) by \eqref{ts:flow}.
The squared length of column \(x\) of \(\mathcal K_1\) is at most
\(c_x J\). Hence \(X_1(S)\le\min(1,\sqrt{Jh})\le\rho(h)^{1/2}\).
At any time,
\begin{equation}\label{tr:width}
 Y_\omega(S)\le\omega^2Y_1(S).
\end{equation}
In fact \(C_\omega=C+\ii(\omega-1)C(\Id-\ii(\omega-1)C)^{-1}C\).
The middle inverse is contractive and the two \(C\)'s have
modulus \(N_1^{1/2}\) with commuting polar factors. Apply
\eqref{tr:sand} and \(\mathcal N_S(N_1)\le\mathcal N_S(C)\),
which follows entrywise by complex symmetry. Interpolating
\eqref{tr:width} with \(C_*/\omega\), putting weight \((1-b)/3\)
on \eqref{tr:width}, gives at \(s_0\)
\[
 Y_\omega(S)\lesssim_*\omega^{-b}\rho(h)^{(1-b)/6}.
\]
Since \((1-b)/6>\theta\), all three bounds start with arbitrary
fixed slack.

\subsection{One operator estimate on each fresh stage}

We control \(\mathcal K_\omega\) by a differential with leading
drift \(-\mathcal K_\omega+\mathcal K_\omega^2\). It suffices to
work until \(\omega=M^{.002}\). Above this width \(C_*/\omega\)
is \(o(\omega^{-b}\rho(h)^\theta)\) since \(.002(1-b)>.003\theta\).
Below it the smallest scale in \eqref{tr:caps} is at least
\(M^{-.00058}\).

Use \(Z,u,v\) from \eqref{cl:coeff} and let
\[
 G_{v'}=(G^{-1}-\ii v'[y])^{-1},\quad
 U=u+\ii(\omega-1)\Im u,\qquad A_D=C_\omega[D]C_\omega .
\]
Then \(RG_{v'}R=C_\omega\) and
\(\mathcal K_\omega=\beta|G_{v'}|^{\circ2}\) exactly.
Differentiate the inverse pencil at fixed \(v'\). Since
\(\dd\beta=-\beta\,\dd s\) and \(\dd y/y=\Im u+\Im v\,\dd s\),
\[
 R^{-1}\dd(G_{v'}^{-1})R^{-1}=[Z-U]
    +[\nu/y-v-\ii(\omega-1)\Im v]\,\dd s .
\]
Applying the inverse rule, with the exterior \(R\)'s multiplied
after differentiation, gives
\[
 \begin{aligned}
 R\,\dd G_{v'}\,R&=-A_Z+A_U+C_\omega V_\omega C_\omega\,\dd s,\\
 V_\omega&=[v+\ii(\omega-1)\Im v-\nu/y]
             +\E_s [Z-U]C_\omega[Z-U].
 \end{aligned}
\]
Here the extra absorption uses the current \(y\). We have
\begin{equation}\label{tr:insert}
 \|V_\omega\|/\omega\lesssim_*
      (1+\Lambda)\sqrt\epsilon+\ind_{\{v'>0\}}\omega^{-1/2}.
\end{equation}
Indeed the bare contraction minus \([\nu/y]\) has diagonal
\((C_\omega-C)_{xx}/(Kc_x)\), bounded by
\(C_*(\omega-1)/\sqrt\omega\) by the resolvent identity and Ward.
The density of \(\mathcal Q\mathcal S\) in \(c\) has row and
column second norms \(O_*(\sqrt J)\) by the Hilbert inverse and
symmetry. The covariance of \(Z_x,U_z\) is bounded by
\(C\omega/K\) times the modulus of that density at \(z,x\).
Schur's test with weights \(\sqrt c\) and
\(\|C_\omega e_x\|^2\lesssim_* Kc_x/\omega\) thus costs
\(O_*(\sqrt{\omega\epsilon})\) per crossed contraction.
The \(U,U\) term costs \(O_*(\omega\epsilon)\) by
\(\sup_x\E_s|U_x|^2\lesssim_*\omega^2\epsilon\) and
\(\|C_\omega\|\le1/\omega\). This proves \eqref{tr:insert}.

Applying It\^o's formula in the entries of \(G_{v'}\) gives
\begin{equation}\label{tr:drift}
 \begin{aligned}
 \dd\mathcal K_\omega
 &=(-\mathcal K_\omega+\mathcal K_\omega^2+\mathcal E_\omega)
         \,\dd s+\dd\mathcal M_\omega,\\
 \|1_S\mathcal E_\omega1_S\|
 &\le 2(\|V_\omega\|/\omega)Y_\omega(S)+C_*\sqrt\epsilon .
 \end{aligned}
\end{equation}
Indeed differentiation of the factor \(\beta\) gives
\(-\mathcal K_\omega\). For the other terms the normalization
is \(\beta/(R_{xx}^2R_{zz}^2)=1/(K\sqrt{c_xc_z})\). Independence
of the bare noises gives
\[
 \frac{\E_s|(A_Z)_{xz}|^2}{K\sqrt{c_xc_z}}
 =\sum_w\frac{|(C_\omega)_{xw}|^2|(C_\omega)_{wz}|^2}
                    {K^2 c_w\sqrt{c_xc_z}}
 =(\mathcal K_\omega^2)_{xz}.
\]
Pairing the drift with \(C_\omega\) on \(S\) costs at most
\[
 2\mathcal N_S(C_\omega)\mathcal N_S(C_\omega V_\omega C_\omega)
 \le 2(\|V_\omega\|/\omega)Y_\omega(S).
\]
The first bound is Cauchy--Schwarz in the weighted entry sum for
each pair of unit test vectors, taking absolute values of the test
vectors. The second follows from \eqref{tr:sand}, since
\(|C_\omega|=\omega^{-1/2}N_\omega^{1/2}\) commutes with the
polar factor and \(\Gamma_c(N_\omega)\le\mathcal K_\omega\)
entrywise. For the remaining pairings use
\[
 \frac1{Kc_x}\sum_z\E_s|(A_U)_{xz}|^2
 \le \frac{\|C_\omega\|^2}{Kc_x}
       \sum_z |(C_\omega)_{xz}|^2\E_s|U_z|^2
 \lesssim_*\epsilon/\omega .
\]
Schur's test with weights \(\sqrt c\), using this bound and its
transpose, gives \(\|\E_s\Gamma_c(A_U)\|\lesssim_*\epsilon/\omega\).
The two cross terms together have norm at most
\(2\|\E_s\Gamma_c(A_U)\|^{1/2}\|\mathcal K_\omega^2\|^{1/2}\)
by Cauchy--Schwarz in the noise directions and the entries.
Since \(\|\mathcal K_\omega\|\lesssim_*1/\omega\), this proves
\eqref{tr:drift}.

To control the bracket, recall that the martingale pairs
\(-A_Z+A_U\) entrywise with \(\overline C_\omega\), taking twice
the real part with the normalization in \(\Gamma_c\).
For a real counting unit vector \(f\), the feedback contribution
to \(\E_s\|(\dd\mathcal M_\omega)f\|_2^2\) is \(O_*(\epsilon)\).
Indeed row Cauchy--Schwarz multiplies the preceding display by
\(4\sum_z|(C_\omega)_{xz}|^2 f_z^2/(Kc_z)\), whose sum over \(x\)
is bounded. For the bare part put
\(D^\omega_{zx}=|(C_\omega)_{zx}|^2/(Kc_zc_x)\). Ward and duality,
then \(C_\omega=C+\ii(\omega-1)C_\omega C\), give
\[
 \|C_\omega\|_{2\to4,c}^2\lesssim_* M^{.461}/\omega,\qquad
 \left\|C_\omega e_z/\sqrt{Kc_z}\right\|_{4,c}^2
 \lesssim_* J^{1/2}+\omega M^{.461}\lesssim_* M^{.467}.
\]
In fact \(C_\omega C_\omega^*=N_\omega/\omega\) gives the
first bound from \eqref{tr:inputs}. For the second, the identity
above applies \(C_\omega\) to the normalized column of \(C\),
which has second norm one. H\"older now gives
\[
 \|[\sqrt{D^\omega_{z\cdot}}]\overline C_\omega\|^2
 \le \|C_\omega e_z/\sqrt{Kc_z}\|_{4,c}^2
     \|\overline C_\omega\|_{2\to4,c}^2
 \lesssim_* M^{.928}.
\]
Expanding the independent
bare noises and applying this bound in \(x\) at fixed \(z\)
bounds their contribution by
\[
 \frac4{K^2}\sum_{x,z}D^\omega_{zx}
       |(C_\omega[f/\sqrt c]\overline C_\omega)_{zx}|^2
 \lesssim_*\frac{M^{.928}}{K^2}
           \|C_\omega[f/\sqrt c]\|_{\HS}^2
 \lesssim_*\frac{M^{.928}}K .
\]
The last inequality uses
\(\|C_\omega[f/\sqrt c]\|_{\HS}^2=
 K\sum_x f_x^2 p_{\omega,x}/\omega\lesssim_*K\).
Since \(\epsilon\le M^{-.069}\) and \(K\gtrsim M/\Lambda\),
the real symmetric bracket rate is therefore at most
\(M^{-.067}\Id\) for large \(M\). On each stage of bounded length
the stopped matrix exponential inequality of
Section~\ref{sc-A5-4} gives primitive maximum at most \(M^{-.01}\)
except with probability at most a polynomial times
\(\exp(-c_*M^{.047})\), including all grid shifts.
Convolution against \(e^{-(t-s)}\) costs at most twice this maximum
by integration by parts. The primitive test has no set index.
It can be taken Borel by using the difference of
\(\mathcal K_\omega\) and its integrated drift on the stopped
stage, with the initial value subtracted, and testing at rational
times by continuity.

\subsection{Recovering the three bounds before correction}

Let \(i\le s\le t\) be elapsed times in a stage of length at most
\(L_1\), with \(i\) its start. Write \(h_s=c_s(S)\). Since
\(h_s\le(1+o(1))e^{t-s}h_t\), \(\omega'=\omega-1\) and
\(\rho(qh)\le q\rho(h)\) for \(q\ge1\),
\begin{equation}\label{tr:ratios}
 \omega_s^{-b}\rho(h_s)^\theta\le
 (1+o(1))e^{(b+\theta)(t-s)}\omega_t^{-b}\rho(h_t)^\theta .
\end{equation}
This also holds with \(b=0\) or \(\theta\) replaced by \(\sigma\).
We show that the ratios to \eqref{tr:caps} stay below two and
are at most \(.55\) at endpoints of length at least one.

For the first ratio use
\[
 \|\mathcal K_1^2 1_S\|\le X_1(S)/8+C_*\sqrt h .
\]
Indeed one application of \(\mathcal P\) to a unit \(L^2(c)\)
input supported in \(S\) gives first norm at most \(\sqrt h\),
so the second application satisfies \eqref{tr:inputs}.
If \(\rho(h_t)=1\) use contraction and \(H_0\ge10\).
Otherwise \(\sqrt{h_s}\lesssim_* M^{-.00175}\rho(h_t)^\sigma\)
throughout the stage up to \(t\). The unrestricted error in
\eqref{tr:drift} at width one is \(O_*((1+\Lambda)\sqrt\epsilon)\).
Keeping \(1_S\) on the right and resolving the scalar convolution
with kernel \(e^{-r}/8\) gives
\[
 X_1(S,t)\le e^{-7(t-i)/8}X_1(S,i)
               +o(\rho(h_t)^\sigma).
\]
The error is uniform since the stage length is bounded and the
smallest scale dominates the primitive error. By \eqref{tr:ratios}
the first ratio is at most
\((1+o(1))e^{-(7/8-\sigma)(t-i)}+o(1)\) in this case.

For the second ratio the square in \eqref{tr:drift} compresses to
norm \(X_1(S)^2\le4H_0^2\rho(h)^\theta\) by symmetry and the
doubled bound. Integration using \eqref{tr:ratios} gives ratio
at most
\[
 e^{-(1-\theta)(t-i)}+\frac{4H_0^2}{(1-\theta)H_1}+o(1).
\]
Choose \(H_1\) so the second term is below \(.05\).

For \(v'>0\) put \(D=H_2\omega^{-b}\rho(h)^\theta\) at the current
time. The essential estimate, with constant independent of \(H_2\),
is
\begin{equation}\label{tr:square}
 \|1_S\mathcal K_\omega^2 1_S\|=X_\omega(S)^2\lesssim_* D/\omega .
\end{equation}
If \(D\ge1/\omega\) use the unrestricted bound. Otherwise take
\(h>0\), \(q=(\omega D)^{-1}>1\). In field coordinates let \(g\)
be the absolute value of the output on a unit second norm input
supported in \(S\). Its first norm is at most \(C_*\sqrt h/\omega\).
The set \(F=\{g>C_*/(\omega q\sqrt h)\}\) has mass at most \(qh\).
Compressing to \(F\cup S\) and using the doubled third bound gives
\[
 \|1_Fg\|_{L^2(c)}^2\le 4D^2(1+q)^{2\theta}\lesssim D/\omega,
 \qquad
 \|1_{F^c}g\|_{L^2(c)}^2\le C_*^2/(\omega^2 q).
\]
Here \(2\theta<1\), and the last bound follows by multiplying the
threshold by the first norm. This proves \eqref{tr:square}.
Using \(F\) chosen from the output is legitimate up to first
contact since the doubled bounds hold for every set.

Take a large fixed \(L_2\). If \(\omega_i\ge L_2\), the square and
drift error in \eqref{tr:drift} after compression cost at most
\((C_*L_2^{-1/2}+o(1))D\) by \eqref{tr:insert} and
\eqref{tr:square}. Up to the width cutoff the ratio is at most
\[
 e^{-(1-b-\theta)(t-i)}
        +\frac{C_*L_2^{-1/2}}{1-b-\theta}+o(1).
\]
Fix \(L_2\) to make the second term below \(.05\).
If \(\omega_i<L_2\), \eqref{tr:width} gives ratio at most
\(2H_1(e^{L_1}L_2)^{2+b}/H_2\), made below \(.05\) by fixing
\(H_2\) last. Since \(1-b-\theta=.78\), these estimates prove
both assertions on the ratios, including when the width crosses
the cutoff. There are finitely many sets on the square and a
first contact would contradict the strict bounds.

At a tested width, \(\Gamma_c(N_\omega)\le\mathcal K_\omega\)
entrywise. Comparable widths give comparable \(N_\omega\) in
positive order by the scalar multiplier \(\omega/(l^2+\omega^2)\).
The gaps of the grid in relative width are at most a factor two.
Above it the unrestricted estimate suffices. Thus positivity and
\eqref{tr:caps} with the permitted factor two give \eqref{tr:sets}
at every reached time before intervention.

\subsection{Rank at an incoming endpoint}

Use \(\mathfrak D=|C|^{.98}\),
\(\mathfrak D_I=\pi_I\mathfrak D\pi_I^*\) and
\(Z_I=\mathfrak D_I^{3/4}\) from Section~\ref{co:sec}. For \(S\subset I\)
use the original weights on that cell. By \eqref{co:dyad} and
\eqref{tr:sets},
\[
 \mathcal N_S(\mathfrak D_I)
 \lesssim_* \rho(h)^{\theta/2}
         \sum_{\mu=1,2,4,\ldots}\mu^{.02-b/2}
 \lesssim_*\rho(h)^{\theta/2},\qquad
 (\mathfrak D_I^{1.05})_{xx}\lesssim_* Kc_x .
\]
For the diagonal use
\(\mathfrak D_I^{1.05}\preceq\pi_I\mathfrak D^{1.05}\pi_I^*\)
and sum \(\mu^{1-.98\cdot1.05}p_{\mu,x}\). The compression
inequality follows as for \eqref{co:diag}, integrating
\(t^2/(t+v)\) against a positive constant times \(v^{-.95}\dd v\).

Split \(Z_I\) at spectral value \(u\in(0,1]\) of \(\mathfrak D_I\).
The upper part satisfies \(Z_{\rm hi}\preceq u^{-1/4}\mathfrak D_I\).
The lower part satisfies \(Z_{\rm lo}^2\preceq u^{.45}\mathfrak D_I^{1.05}\).
For each nonnegative \(L^2(c)\) unit field on \(S\), symmetry gives
\[
 \|[\sqrt f]Z_{\rm lo}[\sqrt f]\|_{\HS}^2
 \le\Tr([f^2]Z_{\rm lo}^2)\lesssim_* K u^{.45}
\]
by the arithmetic mean inequality. Choosing \(u=\rho(h)^{\theta/.95}\)
therefore gives
\begin{equation}\label{tr:compress}
 \mathcal N_S(Z_I)^2
 \lesssim_* u^{-1/2}\rho(h)^\theta+u^{.45}
 \lesssim_*\rho(h)^\gamma,\qquad
 \gamma=\frac{.45}{.95}\theta=\frac{63}{950}.
\end{equation}

Drop the stage index. The rank in \eqref{co:rank} counts the
eigenvalues of \(S_I=V_I^{1/2}[Y\Delta_I]V_I^{1/2}\) outside
\([-\delta,\delta]\), where \(\delta=M^{-.0002/32}\).
For either sign first dominate \(\pm S_I\) by its analogue with
absolute discrepancy, then interchange the factors in the positive
product. This gives the count above \(\delta\) for
\([\sqrt{Y|\Delta_I|}]V_I[\sqrt{Y|\Delta_I|}]\) as an upper bound.
If at most \(n_0\) copies are incident, it suffices to sum the
counts above \(\delta/n_0\) for the individual summands, by
intersecting their low spectral subspaces.

On each such copy the summand is \([\sqrt f]Z_I[\sqrt f]\), with
\[
 f=Y|\Delta_I|/(\beta y),\qquad
 \sum_{x\in I} c_x f_x^2=\mathcal A_I/K .
\]
Interchange factors again to obtain \(Z_I^{1/2}[f]Z_I^{1/2}\).
Outside \(S=\{f>\delta/(2n_0)\}\) the contribution has norm at
most \(\delta/(2n_0)\) since \(Z_I\preceq\Id\). On this set
\[
 M^{.0035}c(S)\le 4n_0^2 M^{.0035}\delta^{-2}\mathcal A_I/K
 \le M^{-.0059875+o(1)}<M^{-.003}.
\]
Thus the floor is active. The remaining positive part has squared
Hilbert--Schmidt norm at most
\(\mathcal A_I\mathcal N_S(Z_I)^2\) by interchanging factors
and normalizing the restricted field. Dividing by
\((\delta/(2n_0))^2\) and summing over signs and copies gives
\[
 \rank T_I\lesssim_* M^{-.003\gamma+.0004/32}\mathcal A_I
 \le M^{-.00018644}\mathcal A_I
\]
for sufficiently large \(M\), by \eqref{tr:compress}.

\subsection{Starting the next proposal}

We verify \eqref{tr:caps} in the new solution using the very same
grid. This step uses only deterministic estimates of
Section~\ref{co:sec}. Put \(\xi=M^{-.0001/32}\) and
\(\kappa_{\rm w}=10^{-7}/32\). In \eqref{co:wood} take
\(u=(\nu^+-\nu)/y\), with \(\|u\|_\infty\le\xi\) by
\eqref{co:active}. The two blocks of \(\mathcal J_\omega\) give
\[
 \mathcal J_\omega\mathcal J_\omega^\top
 \preceq M^{5\kappa_{\rm w}}\mathfrak D^{-1}+\omega\Id,\qquad
 U_\omega U_\omega^*\preceq M^{5\kappa_{\rm w}}\mathfrak H_\omega+N_\omega,
 \quad \mathfrak H_\omega=C_\omega\mathfrak D^{-1}C_\omega^* .
\]
The first inequality is \eqref{co:legs}. Since
\(|C_\omega|\preceq |C|\) and \(\omega|C_\omega|\preceq\Id\),
the polar decomposition gives
\(\|S_\omega^{\rm inv}\|\le\||C_\omega|^{1/2}\mathcal J_\omega\|^2
\le M^{5\kappa_{\rm w}}+1\). Hence \(\|\Theta_\omega\|\le2\xi\)
suffices for the Neumann series at every width. The matrix
\(\mathfrak B_\omega=\mathfrak H_\omega+N_\omega\) is real and positive.
Factoring its square root from both sides in \eqref{co:wood} gives
\[
 L_\omega(u)-C_\omega=\mathfrak B_\omega^{1/2}F_\omega\mathfrak B_\omega^{1/2},
 \qquad \|F_\omega\|\lesssim M^{5\kappa_{\rm w}}\xi=o(1).
\]
By \eqref{co:dyadwidth}, taking the dyadic
\(\mu\asymp\sqrt{1+l^2}\) at spectral value \(l\) of
\(C^{-1}+\ii\Id\) controls the multiplier
\((1+l^2)^{.49}/(l^2+\omega^2)\). Thus
\[
 \mathfrak H_\omega\lesssim
  \sum_{\mu=1,2,4,\ldots}\mu^{-.02}\min(1,(\mu/\omega)^2)N_\mu
 \quad\text{in positive order}.
\]
Consequently \eqref{tr:sets} and the triangle inequality give
\(\mathcal N_S(\mathfrak B_\omega)\lesssim_*\omega^{-b/2}\rho(h)^{\theta/2}\).
Applying \eqref{tr:sand} to the difference gives
\[
 \mathcal N_S(L_\omega(u)-C_\omega)^2
       =o(\omega^{-b}\rho(h)^\theta),\qquad
 \mathcal N_{\Omega,S}(L_1(u)-C)^2=o(\rho(h)^\sigma).
\]
In the second estimate use the whole square for one factor.
The old normalization satisfies
\(\Gamma_c(L_\omega(u))=\Gamma_{c^+}(C_\omega^+)\) exactly,
since \(C_\omega^+=rL_\omega(u)r\) and \(c^+=r^4c\)
entrywise with \(r=[\sqrt{y^+/y}]\).
Also \(\rho(c^+(S))/\rho(c(S))=1+O(\xi)\).
Adding in the square-root seminorms restores \eqref{tr:caps}
with room to spare, including at the first correction. This proves
\eqref{tr:sets} on outgoing traces as well. Each induction step
uses the incoming set bounds to estimate the current rank. The
ordinary estimates and the correction used to restart the tests
are independent of that improvement.

\subsection{Accounting for endpoint discrepancies}

Finally \(\mathcal A_{j,I}=(e^{s_j-s_{j-1}}-1)b_{j,I}\).
The multiplier is at most \(M^{10^{-10}}\) at the first join and
at most \(e^{L_1}\) thereafter. Relative to
\(\mathfrak m\|\Delta_{0,I}\|_2^2\) it is \(M^{10^{-10}}\) exactly.
All are eventually below \(M^{.0001/32}\), proving \eqref{tr:cost}
and Proposition~\ref{tr:rank}. If the endpoint arises from a
Cameron--Martin path in the physical variance clock, its squared
derivative integral on that stage bounds \(b_{j,I}\) by
Cauchy--Schwarz.

\section{Source spaces on short-step paths}\label{tp:sec}

The rank saving in Proposition~\ref{tr:rank} allows us to use
paths of length comparable to the test time and retain only a
fixed fraction of their directions. A path $D$ of length $k$
has $k$ sites and, in a single lift after a possible horizontal
reflection, consecutive increments in
\[
                 \{(1,0),(2,0),(1,1),(1,-1)\}.
\]

\begin{proposition}\label{tp:path}
For $E$ in \eqref{ts:range} and any prescribed such path
with $k\le M^{.99}$, the conclusion of Proposition~\ref{pa:prop}
holds with dimension at least $d_{\rm path} k$ in place of $k-o(k)$.
Here $d_{\rm path}>0$ depends only on the bulk margin.
We use the proposals of
Propositions~\ref{ts:clean} and~\ref{tw:warm} and the corrections
of Section~\ref{tr:sec}.
\end{proposition}

\begin{proof}
Write $a=x_1+x_2$, $b=x_1-x_2$. Both are nondecreasing and
each step increases at least one. Interchange the two if necessary
so that at least $(k-1)/2$ steps increase $a$. Retaining one site
per distinct $a$ gives at least $(k+1)/2$ sites with total variation
of $b$ at most $2k$. The maximal interval argument in
Section~\ref{pa:sec} with threshold $100$ removes at most $.06k$
more sites. On the remaining $m_1\ge .44k$ sites,
$|\Delta b|\le100|\Delta a|$ for every pair.

We give the free Gram argument for $k\le M$, the larger range
needed in Section~\ref{low:M:s5}. Use the Haar cover
$p=(u+v,u-v)$ of Lemma~\ref{fr:root}, exchanging $u,v$ if we
exchanged $a,b$. For $|\theta|\le1$ put
$\sigma_\theta=\alpha+\theta\eta$. By \eqref{ts:root},
$|\sigma_\theta|\le4-\kappa/4$ for large $M$. Thus on a fixed
sufficiently small interval $|u|\le\delta_\kappa$ the level
$4\cos u\cos v=\sigma_\theta$ has a branch
\[
 v_\theta(u)=\arccos\!\left(\frac{\sigma_\theta}{4\cos u}\right),
 \qquad \sin v_\theta\ge c_\kappa,\qquad
 \|v_\theta\|_{C^3}\le C_\kappa .
\]
Indeed we may first take $4\cos u\ge4-\kappa/8$ there. Since
\begin{equation}\label{tp:chart}
 |v_\theta'(u)|=
 \frac{|\sigma_\theta\sin u|}{4\cos^2 u\sin v_\theta(u)}
 \le C_\kappa|u| ,
\end{equation}
shrinking $\delta_\kappa$ gives $100\sup|v_\theta'|\le1/4$
uniformly over the full range. Fix a nonzero smooth cutoff
$0\le\chi\le1$ supported in the interior of this interval.
Writing $G_*=(A-\alpha-\ii\eta)^{-1}$ in physical units, the
continuous integral for the imaginary Gram on the retained sites
dominates the positive matrix with entries
\[
 c\int_{-1}^1\int\chi(u)
          e^{\ii(\Delta a\,u+\Delta b\,v_\theta(u))}
            \frac{\dd u}{2\pi}\,\dd\theta .
\]
Indeed the Poisson density after substitution contains the factor
$1/(4|\cos u|\sin v_\theta(1+\theta^2))\ge1/8$.
This matrix has constant diagonal $d_\kappa>0$. At
$j=|\Delta a|>0$ the phase derivative has modulus at least
$3j/4$ by \eqref{tp:chart}, and the next two derivatives are
$O_\kappa(j)$. Two integrations by parts give an entry bound
$C_\kappa/j^2$. There are at most two entries per row at each
separation, so the operator norm is at most $C_\kappa$. The trace
is $d_\kappa m_1$. At least $d_\kappa m_1/(2C_\kappa)$ eigenvalues
must therefore be at least $d_\kappa/2$. The variational principle
gives the same lower bounds for the continuous full Gram on the
$k$ sites.

The integrands in the full Gram have gradient bounded by
$O(\eta^{-2}+k/\eta)$ since the diameter is at most $2k$.
Quadrature thus costs $O(k L^{-1}(\eta^{-2}+k/\eta))=o(1)$ in
norm, uniformly for $k\le M$, $L\ge M^7$ and $K\lesssim M$.
The torus Gram is real symmetric. It admits a real spectral space
of dimension at least $c_1 k$ with lower bound $d_\kappa/4$,
where we may take $c_1=.44d_\kappa/(2C_\kappa)$.

In the scaled variables take a real orthonormal frame of this space
and normalize in the scaled Gram $\iota_D^\top(\Im G)\iota_D$.
Since initially $G=G_*/Y$, the resulting source matrix $S$ has
norm $O(\sqrt Y)$. Keep the original $k$ in \eqref{pa:tests}.
Through $s_0$, delete directions at Gram barriers $1/2$ and $2$
as in Section~\ref{pa:sec}. Until the last normalization the
restrictions preserve $SS^\top\preceq CY\iota_D\iota_D^\top$.
By symmetry of $D_{xj}$, for each site $j$,
\[
 \sum_x c_x^{-1}|(RG)_{xj}|^4
       =y_j^2\sum_x c_x D_{xj}^2\le y_j^2 J_0 .
\]
The triangle inequality for the weighted second norm of row
squares and Proposition~\ref{ts:clean} now give
\[
 F=\frac{1}{Kk}\sum_x c_x^{-1}\|U_{x\cdot}\|^4
 \le C(k/K)Y^2 J_0
 \le C M^{-.0067}\Lambda^3=o(M^{-.006}) .
\]
The second line of \eqref{pa:ito} and the bound
$\|\mathcal V\|\le M^{-.45}$ up to the stop show that the expected
number deleted, divided by $k$, is at most
$C\int_0^{s_0}(M^{-.45}+M^{-.006})\,\dd s=o(M^{-.0058})$.
We may therefore require loss at most $kM^{-.002}$ with
failure $o(1)$. At $s_0$ normalize again, increasing the source
norm by at most $\sqrt2$ and $F$ by at most four.

On subsequent proposals, $\mu=k/K\lesssim M^{-.01}\Lambda$
and $\varepsilon\le M^{-.069}$, so
$\varepsilon+\|\mathcal V\|^2+\mu\le M^{-.005}$.
The smoothing bound of Proposition~\ref{tw:warm} gives
$\langle\varphi,\mathcal P\varphi\rangle_c
\le I/8+C\mu^2$ by the mass bound $\sum c_x\varphi_x\le2\mu$.
Consequently \eqref{pa:stage} holds with $b_M=M^{-.005}$.
Lemma~\ref{co:source} uses the passive diagonals and the same
two-sided perturbation estimates at these joins. Its trace bound
is $O(Yk)$ including the first correction. The thresholds $f_j$
and $\theta_j$ in Section~\ref{pa:sec} apply without change, since
each drift and trace estimate there uses $k$ only as an upper
bound for the number of columns and as a fixed normalization.
Thus each conditional success probability exceeds $1/2$, the
additional loss is $o(k)$, and the source norm remains $O(\sqrt Y)$.
The identity Gram gives \eqref{pa:goal} on the image with, for
example, $d_{\rm path}=c_1/2$.
\end{proof}

\clearpage
\addtocontents{toc}{\protect\newpage}
\phantomsection\addcontentsline{toc}{part}{III. Return to the native matrix throughout the bulk}
{\small\sffamily\bfseries\color{green}\MakeUppercase{III. Return to the native matrix throughout the bulk}\par}
\section{Two volumes and one return estimate}\label{sec:sharp}
Let $\Lambda=\log M$, $q_*=10^{-4}$ and $D=M^{q_*}$.
Write $L=L_*$ and $V=V_*$ for the auxiliary side and volume
defined before \eqref{intro:units}. We separate the test energy
$u$ in \eqref{intro:units} from the window center $E$.

\begin{proposition}[Return to the native matrix]\label{prop:sharp}\label{re:native}
Fix $a>0$ and $0<\kappa<4$. For a deterministic test energy
$u\in I_{\kappa/2}$ use either of the following choices, with
$b>0$ fixed sufficiently small.
\begin{equation}\label{sharp:volumes}
 \begin{array}{lll}
 P=bK_E, & |u-E|\le 2(a+1)/K_E & \text{for the spectral estimate},\\
 P=MD^{-.00005}, & E=u & \text{for transmission}.
 \end{array}
\end{equation}
First fix $L_*=P_*\lceil M^4e^{64P}/P_*\rceil$, $V_*=L_*^2$
and $p=1+\log V_*$. Use \eqref{intro:units} with
\begin{equation}\label{sharp:reserve}
 \mathfrak m^{-1}=M^{-1}+\eta_f,\qquad
 \eta_f=\begin{cases}
 V_*^{-3/4}&\text{for the spectral estimate},\\
 e^{-128P}&\text{for transmission}.
 \end{cases}
\end{equation}
Thus the side is always fixed by $P$ before the trial variance
is chosen. In the first case only, this replaces the reference
relation between the side and $\eta_f$ used before \eqref{intro:units}.
There is a deterministic last return time $j$ in the translated
clock with
\begin{equation}\label{sharp:times}
 \begin{gathered}
 c_\kappa\le Y\asymp h(u),\qquad K\asymp K_E,\qquad
 \Lambda\ll j=o(P/\Lambda),\\
 j=MD^{-.00010}\quad (|u|\le 3D^{-.003}),\\
 j\asymp MD^{-.01}\quad (D^{-.003}/2\le |u|\le 4-\kappa/2).
 \end{gathered}
\end{equation}
The two times refer to separate constructions. In the overlap
one may choose either construction and its corresponding time.
On an enlargement of the Gaussian history, with probability at
least $1-V_*^{-60}$, we have $H^{\rm ref}_{j+}=H^0_j$ with a
positive root satisfying
\begin{equation}\label{re:data}
 \begin{gathered}
 \|Q\|\le q_{\rm gap}<1,\qquad
 \log\max_x(2,|\nu_x|+1/y_x)\le C(1+j),\qquad J_0+J_{60}\le C,\\
 b_0 d_U\le\|1_U y\|_2\le B d_U \quad(d_U\ge\rho_0\ell_j),\qquad
 [c](\Id-\mathcal P)\asymp\mathcal D_c .
 \end{gathered}
\end{equation}
Here $U$ ranges over lattice squares of side $d_U$, $\rho_0>0$ is
fixed sufficiently small, and the last comparison is of real forms.

More precisely, the complex empirical error satisfies
\begin{equation}\label{sharp:mass}
 \sup_{d_U\ge\rho_0\ell_j}d_U^{-1}
 \|1_U(\nu_{j+}-m/Y)\|_2
 \le o(1)+C_*(\sqrt{p/K}+p/K).
\end{equation}
After the constants in \eqref{re:data} have been fixed, one may prescribe
any sufficiently large fixed integer $m'$ and have also
\begin{equation}\label{re:weighted}
 J_{2m'}\le C_{m'},\qquad
 \|[(1+\rho_{\cdot I})^{m'}]S1_Iv\|_{4,c}
 \le C_{m'}\|1_Iv\|_{4/3,c}
 \quad(S=C,C^*)
\end{equation}
on every input cell $I$. The event is measurable through $j$, with
the subsequent native increments independent of this history.
\end{proposition}

The lower mass constant in \eqref{re:data} is independent of
the small coefficient in \eqref{sharp:volumes}. The latter is chosen
after the required failure powers and orders. The event is
for each deterministic energy separately.

\paragraph{Matching the physical variance.}
The warm evolution starts at $s=0$ and ends at $s_w=60\Lambda$.
In the translated clock this interval is
$[-\log Y,i_w]$ with $i_w=s_w-\log Y$. In particular $i_w=
60\Lambda+O_\kappa(1+\log\Lambda)$ and the subsequent legs use
$\beta=K^{-1}e^{-t}$ for $t\ge i_w$. Even for $Y<1$ no value of
the process at translated time zero is required. At any such $t$
the remaining physical variance is $\beta/Y^2=e^{-t}/(Y\mathfrak m)$.
The preparation uses only two properties of the added variance.
It is smaller than every inverse power of $M$ in the comparison
on polynomial squares, and the variance exposed at a return is
at most $M^{-1}$. In fact $-\log\eta_f$ is either $96P+O(\Lambda)$
or $128P$, whereas for every return $T\le j$,
\[
 -\log\left(\frac{e^{-T}}{Y\mathfrak m}\right)
 =T+\log(Y\mathfrak m)=o(P).
\]
Thus $\gamma(1-e^{-T}/Y)\le M^{-1}$ with $\gamma=1/\mathfrak m$,
as required for the Gaussian bounds on the native potential.
At the eventual spectral observation the remaining variance is
exactly the excess in \eqref{sharp:reserve}. This gives the physical
law simultaneously at all sites of the periodic square.

\paragraph{Why the two choices suffice.}
If $|E|>4(a+1)/K_E$, then $|u|+M^{-1}\asymp |E|+M^{-1}$.
Otherwise $|u|+|E|=O_a(\Lambda/M)$, so both $h(u)$ and $h(E)$
are asymptotic to $\Lambda$.
Thus $h(u)\asymp h(E)$, and Section~\ref{rg:free} gives the first
two comparisons of \eqref{sharp:times}. For either stated endpoint
$j\le C_* MD^{-.00010}$, whence
\[
 \frac{j\Lambda}{P}\lesssim_b
 \begin{cases}
  \Lambda^2 D^{-.00010} & (P=bK_E),\\
  \Lambda D^{-.00005} & (P=MD^{-.00005}).
 \end{cases}
\]
Both bounds vanish. With $p=128P+O(\Lambda)$ we have $p/K=O(b)$
in the first case and $p/K=O(\Lambda D^{-.00005})=o(1)$ in the
second. We also have $p/M\le p/(c_\kappa K)$ for large $M$.
Thus in both cases we can impose any prescribed small upper
bounds on $p/K$ and $p/M$, choosing $b$ last in the first case.
This absorbs the volume factors in the errors of orders
$e^{-cK}$ and $e^{-M/2}$. The second choice leaves room for the
independent sampling step at time asymptotic to $P/\Lambda$.

We prove the proposition in Sections~\ref{startI} and~\ref{startK}.
The intervening sections supply the local estimates, the assignment
of discrepancies to cells, the cost of a sequence of failed tests
and the bounds on exterior powers needed at later tests.

\section{Uniformity of the entrance estimates}\label{sec:regrade}

We need the estimates on a polynomial comparison square through the
last correction at \(s_w=60\Lambda\), where \(\Lambda=\log M\).
Fix \(q=10^{-4}\) and \(D=M^q\). The two ranges of the deterministic
test energy \(u\) are
\begin{equation}\label{rg:ranges}
 |u|\le 3D^{-.003}
 \quad\text{and}\quad
 \tfrac12 D^{-.003}\le |u|\le 4-\kappa/2 .
\end{equation}
We call these the central and transition ranges, respectively.
The second uses short paths all the way to the fixed bulk margin.
Either construction is available on their intersection. We use
\eqref{intro:units} with \(E=u\), \(\gamma=\mathfrak m^{-1}\) equal to
\(M^{-1}\) up to a nonnegative error smaller than every inverse power
of \(M\). Write \(L_{\rm pr}\) for the even side of the square, with
\(M^{31}=o(L_{\rm pr})\) and \(L_{\rm pr}\le M^{C_L}\).
In the application \(L_{\rm pr}=6N_{\rm tile}\asymp M^{30C_1}\)
as in Section~\ref{as:sec}. The bound \(M^7\le L\) used for
the first proposal in Section~\ref{ts:sec} is strengthened here
to accommodate the endpoint length
\(\ell_{s_w}=\mathfrak m M^{30}/Y^{3/2}\lesssim_\kappa M^{31}\).

The small exponents \(d=d_0,a,b_j,b_f\) of \eqref{wa:caps},
\(\kappa_{\rm w},b_c\) of Proposition~\ref{co:jump} and \(b_s\) of
Lemma~\ref{co:source} will be used on base \(D\). In particular
\(s_0=d\log D\), \(d=10^{-10}\). In \eqref{tw:caps} this convention
leaves the initial power \(M^{.23}\) unchanged. We verify the estimates
of Propositions~\ref{cl:out} and~\ref{wa:prop} in the central range and
of Propositions~\ref{ts:clean} and~\ref{tw:warm} in the transition
range with this convention. The failure probability for the ordinary
tests is at most \(M^{-D_*}\) for arbitrary fixed \(D_*>0\), on each
fresh proposal conditional on its successful incoming history. All
constants may depend on \(q\) and the bulk margin. We give estimates for one
prescribed source separately at the end.

\subsection{Free comparison and the auxiliary variances}\label{rg:free}

At the free root put \(z=u+\gamma m=\alpha+\mathrm i\eta\) and
\(r=|\alpha|+\eta\). In the central range
\(\log(16/(|u|+\gamma))\ge .003q\Lambda-O(1)\).
The rectangle in Lemma~\ref{fr:root} thus gives \eqref{fr:exp} with
\(Y\asymp_q\Lambda\). In the shell of Lemma~\ref{fr:gap} restrict
\(\cos v\) to \([b_{\min},1/2]\), where
\(b_{\min}=\max(M^{-.0002},\sqrt r)\). The other cosine is
\(O(\sqrt r)\), and
\[
 \log(1/(2b_{\min}))=
 \min\{.0002\Lambda,\tfrac12\log(1/r)\}-\log 2\asymp Y .
\]
Thus the two gaps in the first line of \eqref{fr:freq} follow from
the same shell mass \(\gtrsim\eta Y\). With \(v_\xi=|\xi|/\eta\),
the four sign choices at \(|\xi|\le M^{-3/4}\) give
\[
 Y a_0(\xi)\gtrsim
 \int_{b_{\min}}^{1/2}\min(1,b^2v_\xi^2)\,\frac{db}{b}
 \gtrsim \min\{Y,\log(1+v_\xi^2)\}.
\]
Indeed one can integrate over \([1/4,1/2]\) and, for \(v_\xi>4\),
from \(\max(b_{\min},1/v_\xi)\) to \(1/2\). The logarithm is
\(O(Y)\) through \(v_\xi=D^{.0001}\), and beyond that point the
lower bound for \(a_0\) is at least \(c q\). For \(|\xi|\ge M^{-3/4}\),
\(b_{\min}M^{-3/4}\gg\eta\) suffices in the sine estimate, and the
opposite-parity case uses \(|h(p)|\ge\eta\). The rounding error
\(O(|\xi|/L_{\rm pr})\) in the dispersion difference remains negligible.

In the transition range allow also \(M^{-1}\le\gamma\le M^{-1/3}\)
for the auxiliary trials. The lower endpoint in \eqref{rg:ranges}
exceeds \(M^{-.003}\) for all sufficiently large \(M\).
Section~\ref{ts:free} thus gives, on every such trial,
\[
 z/u=1+o(1),\qquad c_\kappa\le Y\asymp h(u),\qquad
 1-\Re\widehat Q_0\gtrsim1,\quad 1+\widehat P_0\gtrsim1 .
\]
Indeed \(\gamma\Lambda/|u|=o(1)\). For \(|u|\le e_0\) the shell
used in \eqref{ts:freq} satisfies
\(\cos v\ge |h(p)|/2\gtrsim D^{-.003}\). At the original variance
\(D^{-.003}M^{-3/4}\gg\eta\), so the spatial gap holds above
\(M^{-3/4}\). For \(|u|\ge e_0/2\) the same gap follows directly
from \eqref{eq-A3-3-22} at that variance. We use only the field,
analytic and fourth moment estimates for the auxiliary trials.
For instance, at \(\gamma=M^{-1/3}\) and
\(|\xi|\asymp M^{-3/4}\), the velocity estimate gives
\(a_0(\xi)\lesssim M^{-5/6}Y^{-3}\).

At the original variance in both ranges we have
\[
 c_\kappa\le Y\asymp h(u)\lesssim\Lambda,\qquad
 |m|/Y\lesssim1,\qquad M/\Lambda\lesssim K\lesssim_\kappa M,
 \qquad \log K=\Lambda+O_\kappa(1+\log\Lambda).
\]
In particular \(\log K\le\Lambda+O_\kappa(1)\). For an auxiliary
trial the corresponding mass parameter is \(K'=1/(\gamma'Y')\),
where \(\gamma'\) and \(Y'\) are its total variance and free height.

In both ranges the analytic comparison starts with a bound on the
inverse. For a multiplier \(w\) of \(Q_0\), Ward gives \(|w|\le1\)
and the gap gives \(\Re(1-(1-e^{-s})w)\gtrsim1\).
Consequently \eqref{cl:reference} gives
\(\|\overline Q_s\|\lesssim e^{-s}\) and
\(\|(I-\overline Q_s)^{-1}\|\lesssim1\), even when
\(\|Q_0\|=1\).

\subsection{The comparison up to the first correction}\label{rg:clean}

For the original variance both ranges give
\(a_0(\xi)^{-1}\lesssim Y(1+\eta^2/|\xi|^2)\) below the spatial
cutoff at nonzero frequencies. Thus the extra coefficient in
\eqref{cl:inverse} is bounded by
\[
 \frac{C Y}{Kc_0^\circ}(M^{-3/2}+\eta^2\log L_{\rm pr})
 \lesssim_* M^{-1/2}/Y+Y\Lambda/M=O_*(M^{-1/2}).
\]
In the central range the cost of the ball of radius \(M^{-3/4}\)
in \eqref{cl:inj} is \(O((M^{-3/2}+L_{\rm pr}^{-2})\ell_s^2)\),
below \(M^{.6}\) through \(2\log\Lambda\). For the refined bound put
\(r_s=e^s/Y\), \(R_f=\exp((\log Y)^{22})\). Above \(R_f/\ell_s\)
in the logarithmic range,
\[
 e^s a_0(\xi)\gtrsim r_s\log(1+R_f^2/r_s)
 \gtrsim(\log Y)^2\qquad(r_s\ge(\log Y)^{-20}).
\]
The first expression on the right increases with \(r_s\). Beyond
the logarithmic range one has the fixed gap just proved. Counting
the retained modes gives \(O_*(R_f^2)\) on the squared first norm.

The summation in \eqref{fr:mom} costs \(\log L_{\rm pr}=O_*(Y)\)
in the central range. If \(|u|/\eta\le\Lambda^2\), then
\(|u|=O(\Lambda^3/M)\), so \(Y\sim\Lambda/(2\pi)\).
In particular the rectangle sums in \eqref{fr:squared}, the translated
estimates \eqref{fr:pert}--\eqref{fr:map} and the column tests through
\(s_1=3\log Y\) have their original bounds. For \(|u|/\eta>\Lambda^2\)
the ratio \(\mathcal R=r/\eta\gtrsim\Lambda^2\) gives
\(J(0)/K\lesssim_*(1+\log\Lambda)\Lambda^{-4}\).
The barrier starting at order \(K\Lambda^{-7/2}\) in the application of
\eqref{cl:fourth} still dominates \(M^{.6}\) through \(2\log\Lambda\),
and the integrated bracket \(O_*(\Lambda^{-7/6})\) pays for the
polynomial union. Thus \eqref{cl:envelope} applies up to \(s_0\),
since \(s_0/2\gg s_1>2\log\Lambda\).

For the transition trials with \(|u|\le e_0\) use
\(\log L_{\rm pr}=O_*(\Lambda)\) in the shell sum and
\(|\alpha|\gtrsim D^{-.003}\) in \eqref{ts:initial}. For
\(|u|\ge e_0/2\), \eqref{ts:reg-fourth} gives
\(J(0)\lesssim_\kappa 1+\log(1/\gamma)\). On the whole range
\(J(0)\lesssim_*\Lambda^2D^{.003}=o(D^{.0031})\). With
\(B=D^{.0032}e^{7s}\le D^{.0033}\), the ratio \(B/K\) is at most
\(M^{-.329}\) on every trial and \(M^{-.9966}\) at the original
variance. In \eqref{cl:fourth} contraction therefore gives drift
at most \(-2X+o(1)\) and integrated bracket
\(O_*(\Lambda M^{-.329/3})\). The field and matrix bracket rates
in \eqref{cl:basic} and \eqref{cl:analytic} are at most constant
multiples of \(B/K\) and \((B/K)^{2/3}\), respectively. This permits
primitive maxima \(M^{-.09}\) on the auxiliary trials and
\(M^{-.48},M^{-.31}\) at the original variance. The comparison
factor \(e^{3s_0}=D^{3d}\) preserves the field and analytic errors
in \eqref{ts:flow}. Only the original trial uses \eqref{cl:primitive},
whose integrated bracket is \(O_*(\Lambda M^{-1/2})\). The tolerance
\(M^{-.21}\) therefore gives the stated relative form error \(M^{-.19}\)
by the inverse comparison.

Return to the original variance. In either range
\(e^{s_0/4}/Y\to\infty\). Hence \eqref{tw:form}
holds from \(s_0/4\) on by the quadratic estimate below \(\eta\)
and \(a_0\gtrsim 1/Y\) above it. This gives \eqref{cl:cells} and
\eqref{cl:heat}. From \(3s_0/8\) on, the decaying term in the central
estimate \eqref{cl:envelope} is at most \(4Y^{-13/4}D^{-3d/32}\).
With the transition bound above this gives \(J/K\le D^{-d/12}\)
in both ranges. The integrated drift error and bracket
in \eqref{cl:analytic} are \(O_*(\Lambda^2D^{-d/24})\) and
\(O_*(\Lambda D^{-d/18})\). Subtracting two primitive values gives
error at most \(D^{-d/48}\) on every subinterval with the prescribed
probability. On the last half use comparison intervals of length
\(s_0/2000\). The Riccati error and the discarded terms in the
expansion following \eqref{cl:heat} cost in total
\[
 O_*(D^{3d/2000-d/48}+\Lambda D^{-d/2000})=o(D^{-d/4000}).
\]
This gives \eqref{cl:smooth}. The stricter last-half bound
\(J/K\le D^{-d/9}\) allows tolerance \(D^{-d/100}\) also for the
primitives needed across the join.

For \eqref{cl:passive} and \eqref{ts:width} take
\(\rho_j=2^j\gamma e^{-s_0}\le M^{-.35}\), \(j\ge0\), and total
variance \(\gamma_j=\gamma(1-e^{-s_0})+\rho_j\). At elapsed time
\(\log(\gamma_j/\rho_j)\) each trial has reached the same physical
Brownian time \(\gamma(1-e^{-s_0})\).
In the central range use each trial's own inverse total variance
\(M'=1/\gamma_j\in[M^{1/3},M]\) in the preceding argument, including its spatial
cutoff and its split at \((\log M')^2\). Indeed
\(|u|\le3(M')^{-.003q}\). The case \(j=0\) is the original trial.
For \(j\ge1\) the elapsed time \(s_j'=\log(\gamma_j/\rho_j)\)
is at most \(qd\log M'\). To see this, if \(\gamma_j\ge2/M\),
then \(\gamma(1-e^{-s_0})<1/M\) gives \(s_j'\le\log 2\).
Otherwise \(s_0-qd\log M'\le qd\log2\), whereas
\[
 s_0-s_j'=\log\frac{2^j}{1+(2^j-1)e^{-s_0}}
 \ge\log\frac{2}{1+e^{-s_0}}>qd\log2 .
\]
Thus each trial stays within the interval of the comparison and
envelope. Its spatial length is \(O_*(M^{1+qd/2})\).
Taking side exponent \(3C_L\) and failure power \(3(D_*+2)\)
in \(M'\) covers the dyadic union. In the transition range the
comparison was already proved up to \(s_0\) for every trial with
the original base \(M\).

In both ranges \(Y'\asymp_*Y\) on these trials, by the central
expansion or \eqref{ts:root}. Thus the column comparison at
\(\rho_j\le\omega\gamma e^{-s_0}\le2\rho_j\) uses identical
physical matrices and comparable absorptions. For
\(\omega\gamma e^{-s_0}>M^{-.35}\) put
\(v=\omega\gamma e^{-s_0}Y\). Then
\(v\ge c_\kappa M^{-.35}\), the physical perturbation \(M^{-.4}\)
is \(o(v)\), and the free grid error is
\(O(L_{\rm pr}^{-1}v^{-2})=o(1)\). For \(v\le e_0\), when
\(|u|\le e_0\) the free integral is
\(O(1+\log(16/|u+\ii v|))=O_*(Y)\) by the singular expansion.
On \(|u|\ge e_0/2\) use the uniform bound of
Section~\ref{sc-A3-2} for small \(v\), and the operator norm for
the remaining widths. For \(v>e_0\) the latter suffices everywhere
since \(Y\ge c_\kappa\). The column comparison and positive dyadic
sum proving \eqref{cl:passive} therefore apply at every width.

\subsection{Propagation across corrections}\label{rg:joins}

Use \(A,B,R_s^{\rm len}\) in \eqref{wa:caps} with the small exponents
on base \(D\). In the transition range keep \(R_s^{\rm len}\) and
use \eqref{tw:caps} for \(A,B_\flat\), with
\(B=B_\flat+M^{.93}e^{-(s-s_0)/4}\). We first check the allowances
for the stopped evolution. In the central range, writing \(v=s-s_0\),
\[
 \frac{B}{A^4}\le B_*D^{-4a}
       +D^{-.096d}e^{-.21v}+D^{-b_j},\qquad
 \frac{B}{K}\le D^{-d/12}.
\]
The second inequality follows by expanding the fourth power up to a
fixed factor and using \(4a<b_j\). At \(s_0\) the ratio \(J/K\) is
\(O_*(D^{-d/4})\), so \(J/B=o(1)\). By \eqref{cl:mixed} and
\eqref{cl:passive} the initial ratios of the mixed norms to their
allowances \(A^2,D^a A^2\) are
\(O_*(D^{2d/1000-d/24})\) and \(O_*(D^{2d/1000-a})\).
In the transition range use \(B_\flat\) for the column test. At the
first join \(J/B_\flat\le D^{.0033+b_j}M^{-.92}\), and the mixed
norms in \eqref{ts:width} are \(o(M^{.46})\). The bound
\(B/K\lesssim\Lambda M^{-.07}\le M^{-.069}\) suffices for the
drift and bracket estimates. In both ranges \(A=O(D^a)\) and
\(B=O(1)\) after \(30\Lambda\), by the original decay rates.

At a reached endpoint, the proof of Proposition~\ref{co:jump}
uses the mixed and column bounds just specified and the incoming
spatial estimates. The packing factors in \eqref{co:dom} and
\eqref{co:block} are \(O_*((R_s^{\rm len})^2)=O_*(D^{2d})\).
Since \(a<\kappa_{\rm w}\) and \(2d<5\kappa_{\rm w}\), the bounds in
\eqref{co:diag}--\eqref{co:legs} hold with powers of \(D\).
Set \(\delta=D^{-b_c}\). On the ball of radius \(\delta D^{50\kappa_{\rm w}}\)
the block norm of \(\Theta_\omega S_\omega^{\rm inv}\) in
\eqref{co:wood} is \(O_*(\delta D^{56\kappa_{\rm w}})\).
The bound in \eqref{co:der} multiplied by the
supremum norm cost \(O_*(1+\Lambda)\) of the inverse still tends to
zero. This gives the diagonal continuation and \eqref{co:sand}.
For \eqref{co:weighted} the crude norm conversion after \eqref{co:conj}
costs \(M^{48}\) since \(\ell\le M^{31+o(1)}\) and
\(\beta^{-1}\le M^{61+o(1)}\). Interpolate at fraction \(q\kappa_{\rm w}/100\)
of the available weight. The resulting factor is \(D^{48\kappa_{\rm w}/100}\),
and the new rate is \(a_{\rm end}q\kappa_{\rm w}/1600\). In the relative
form estimate the sum of squared offsets after \eqref{co:grid} costs
\(O_*((R_s^{\rm len})^4)\). Thus the error is at most
\[
 C_*\delta D^{90\kappa_{\rm w}+4d}=o(D^{-b_j}),\qquad
 b_c-90\kappa_{\rm w}-4d>b_j>b_s .
\]
In particular the trace restriction and normalization in
Lemma~\ref{co:source} apply. The rank bound
\(\operatorname{rank}T_i\lesssim D^{2b_c}\mathcal A_i\)
in \eqref{co:rank} uses only \eqref{co:diag} and the number of
incident copies. It holds for arbitrary displacements, with the same
bound up to a constant for cutoff \(\delta/2\).

On each fresh stage the bracket rates for the field, the counting
matrices and \eqref{cl:primitive} are
\(O_*((J/K)^{2/3}+M^{-1/2})\). Thus one can require maxima
\(D^{-d/100}\). Summing the drift errors costs
\(O_*(\Lambda^2D^{-d/24})=o(D^{-d/100})\), and summing the jumps costs
\(O_*(\Lambda D^{-b_j})\), also for the relative inverse by monotonicity
of \(U_s\). This propagates the field and form estimates. Damping in
\eqref{cl:analytic} gives \(\|Q\|\le D^{-d/10000}\). For the smoothing
bound in \eqref{wa:ordinary} compare over the last \(2s_0/10000\)
units, including the clean primitives when this interval crosses the
first join. The Riccati comparison and the short part of the heat
expansion now cost
\[
 O_*\!\left(\Lambda D^{6d/10000}(D^{-d/100}+D^{-b_f})
          +\Lambda D^{-2d/10000}\right)=o(D^{-d/10000}).
\]
The complementary part has bounded \(2\to\infty\) norm by
\eqref{cl:heat} and transport of the field measure.

Two finite powers serve different purposes. In \eqref{wa:power}
choose \(n_{\rm sm}\) with \(n_{\rm sm}qd/10000>32\). Indeed
\(\|f\|_2\lesssim\ell_{s_w}\|f\|_1\) in the field measure, so after
\(n_{\rm sm}\) iterations the error in the \(1\to2\) estimate costs
\(O(\ell_{s_w}D^{-n_{\rm sm}d/10000})=o(1)\). This choice precedes the
displacement constants \(n_0,K_0\) and is independent of \(C_L,D_*\).
For the analytic row choose \(j_*\) with
\(j_*qd/10000>C_L+2\), allowing dependence on the square.
On \([s_0/2,s_w]\) the conversion to supremum norm costs
\(O_*(L_{\rm pr})\) on \(\mathcal Q^{j_*}\mathbf1\), giving a bound
\(M^{-1}\). For the lower powers \eqref{wa:triangular} has bracket
rates \(O_{*,j_*}((J/K)^{2/3})\) and jumps \(O_{*,j_*}(D^{-b_j})\).
The initial contribution for \(s\ge s_0\) is
\(O_{*,j_*}((1+s_w)^{j_*}e^{-s_0/2})=o(1)\). This proves the
analytic row estimate in time for the passive diagonal test.

For the normalized fourth moment \eqref{cl:fourth} and the injection
estimate give drift at most \(-.7X+1/16\). The change of \(X^{1/4}\)
is \(O_*(D^{-3b_j/4})\) since the column allowance is at least
\(D^{-b_j}A^4\) in both ranges. The bracket rate for the logarithmic
passive diagonal test of Section~\ref{wa:sec} is
\(O_*((J/K)^{1/15})=O_*(D^{-d/180})\). Thus tolerance \(D^{-d/1000}\)
covers the width grid and all sites. On first reaching \(\omega\ge2\),
\(\max_x(p_{\omega,x}+.01)/\omega\le.86\) by the analytic
row estimate, monotonicity of \(N_\omega/\omega\) and
\(N_2/2\preceq N_1-\tfrac34N_1^2\). The log changes
from \eqref{co:passive} sum to \(o(1)\), so the same integration of
the diagonal inequality gives the uniform bound.

For the mixed tests at a stage start \(i\) use \(U=A(i)^2\) for the
active test and \(U=D^aA(i)^2\) for positive shifts. For
\(\omega(i)<D^{a/2}\) use \(N_\omega\preceq\omega N_1\) over the
bounded stage. Above that width the diagonal bound gives
\(\|N_\omega\|_{\rm mix}\lesssim_*\sqrt{K/\omega}=o(U)\)
if \(K/U^2<D^{a/4}\). In the remaining tests \(K/U^2\) is at least
a constant times \(\min(D^{d/250},D^{a/4})\) in the central range
and at least \(M^{.079}\) in the transition range. Take
\(\xi_0=\min(a,d/10000)/100\) and use
\(m'=\lfloor (K/U^2)D^{-\xi_0}\rfloor\) draws in \eqref{wa:hs}.
The relative mean square error is
\(O_*((m')^{-1}+K/((m')^2U^2))=o(1)\).
In the mean bracket estimate the extra terms after division by
\(U^2\) are bounded by
\(O_*(D^{\xi_0}(U^{-1}+D^{-d/10000}+D^{-a/2}))=o(1)\),
using \(U\ge D^{2a}\). The logarithm of the number of tests is
\(O_*(m'\Lambda)=o((K/U^2)(1+\Lambda)^{-4})\). Thus the scalar
maximal inequality gives the same margin for the unit restart
following \eqref{wa:hs}.

\subsection{Spatial decay and the order of choices}\label{rg:spatial}

At \(s_0\), the nearest-neighbor conjugation used for
\eqref{wa:spatial} has decay rate
\(\ell_{s_0}D^d\beta_{s_0}/Y=D^{d/2}/\sqrt Y\) in the enlarged
distance units. Even at distance \(D^{-d/4}\) in these units the
exponent dominates \(\Lambda\). This initializes the spatial tests
before the first correction. For \eqref{wa:displacement} the free
step variance \(O(1/(Y\eta^2))\) costs \(O(\ell_s^2)\) after the
geometric mixture of mean \(e^s\). Together with \eqref{tw:form}
and the power \(n_{\rm sm}\) fixed above, this gives the displacement
constants independently of the side and failure exponents.
For the product drift in \eqref{wa:displacement} the single
insertions cost \(O_*((1+\Lambda)D^{-d/24})\) and the double
noise insertions cost \(O_*(D^{-d/36})\), by the directional
estimate in Section~\ref{tw:sec} and \(J/K\le D^{-d/12}\).

Fix those exponents now. Take \(C',C''\) to be the crude polynomial
exponents in the proofs of \eqref{wa:shells} and \eqref{wa:decline},
respectively, in powers of \(M\). First choose the row interpolation
parameter \(\tau>0\), then the stretch exponent \(b>0\), so that
\[
 2\tau(C''+1)<qd/50000,\qquad
 \sigma=3^b-1<\min(.01,\tau/10),\qquad
 3C_L b+2C'\sigma<qd/10000 .
\]
Here the exponent \(3C_L b\) counts triples of shells on the
comparison square. These losses are smaller than the gains
\(qd/24\) and \(qd/36\) from \(\sqrt{J/K}\) and \((J/K)^{1/3}\).
In \eqref{wa:active} the two unweighted bounds divided by \(K^{1/4}\)
are \(O_*(D^{-d/144})\) and \(O_*(D^{-d/48})\), by
\eqref{wa:scalar} and the column bound. Interpolating at a sufficiently
small fixed fraction of the larger rate therefore retains
\(D^{-d/50000}\).

In \eqref{wa:trace} take \(\theta=d/10^6\), \(\chi=d/10^8\),
\(p_0=\lceil D^{\chi/10}\rceil\) and use \(D^{-\chi}\) for the
fourth norm gain. Through width \(D^\theta\) the loss
\(O(D^{\theta/2})\) is allowed since \(d/50000>\theta/2+\chi\).
Above it the factor \((t')^{-.45}\) in \eqref{wa:tworates} at
\(t'\ge D^\theta/2\) gives the gain in \eqref{wa:pass4} by
\(.225\theta>\chi\). The trace comparison holds since
\(p_0\gg(1+\log L_{\rm pr})^3\), and standard deviations
\(O_*(p_0D^{-2\chi})\) allow every fixed polynomial union.

Choose the starting factor \(\zeta_-\) so that \(\zeta_-^b<\tau/2\)
and the largest restarted rate is below a quarter of
\(a_{\rm end}q\kappa_{\rm w}/1600\). This is possible because the incoming
rates in \eqref{wa:active} and \eqref{wa:pass4} were fixed independently
of \(\zeta_-\). In the Euclidean column test the sixth power of
\(\rho_{xz}\) costs a factor \(O_*(D^{6d})\), giving a change of
order \(O_*(D^{-b_j+6d})\). From \(30\Lambda\)
on the mixed changes in \eqref{co:weighted} cost
\(O_*(D^{-b_j+2a})\). Both changes fit the restart error
\(o(D^{-b_f})\) since \(b_j-\max(6d,2a)>b_f\).
Take \(L_0\ge16\log(1/\zeta_-)\), enlarged by a fixed amount as
needed for the terminal tests. Then the rate is recovered at every
endpoint.

The constants in \eqref{wa:terminal} can still be chosen before the
side and failure exponents. Indeed \eqref{wa:decline} starts at the
first stage boundary at or after \(30\Lambda\) with bounded \(J\). The
initial costs \(M^{.005}\) for the exponential weight and \(M^{.004}\)
for a polynomial weight of order \(l\) inside radius \(M^{.001/l}\)
are absorbed by \(M^{.01}\). Outside this radius the fixed exponential
decay absorbs any polynomial. The polynomial test thus uses only the
low displacement and column constants in its limiting bounds.
Starting after \(31\Lambda\), the parameter \(A_0\) of \eqref{wa:pair}
is \(O_*(K^{.17})\). Hence \(A_0^{2.2}/\sqrt K=o(1)\) and
\((1+\Lambda)^2 A_0^{4.2}/K=o(1)\) in the estimates through
\eqref{wa:sum}. The decaying term is already bounded from
\(51\Lambda\) on since \(.17-.009(51-31)<0\). As in the proof of
\eqref{wa:terminal}, the polynomial pair estimates use only the
fixed moment orders and geometry in the limiting constants. This
completes the ordinary tests. All the probability bounds above apply
to stopped primitives on the incoming history. Increasing the
individual failure powers absorbs their polynomial unions.

\subsection{Dependence on the number of source sites}\label{rg:sources}

For the applications in Sections~\ref{startL} and~\ref{startM}
we separate the free Gram estimate, which depends on the geometry
of the sites, from the drift argument, which uses only their number.
Take the normalization \(\mu=k/K\) in \eqref{pa:tests} for one
prescribed list or path of \(k\) sites. Once \eqref{pa:initial}
holds, the refined injection in the central range
contributes \(O_*(R_f^2\mu\Lambda)\) to the expectation following
\eqref{pa:early}. This is \(o(1)\) whenever \(\mu\) is bounded by a
fixed negative power of \(D\), since \((\log Y)^{22}=o(\log D)\).
For paths the column comparison in the proof of Proposition~\ref{tp:path}
gives \(F\lesssim_*\mu Y^2D^{.0033}\) up to \(s_0\). The length condition
\(\mu\lesssim_*\Lambda D^{-.01}\) makes this \(o(D^{-.006})\).
In each case the second line of \eqref{pa:ito} then gives \(o(k)\)
expected deletions through \(s_0\) at the fixed Gram barriers, since
\(\mathbb E\int_0^{s_0}(\|\mathcal V\|+F)\,ds=o(1)\) with the
integrands stopped at ordinary failure.

On later stages the error parameter in \eqref{pa:stage} need only
dominate
\[
 \mu+J/K+\|\mathcal V\|^2
 \lesssim_* \mu+(1+\Lambda)^2 J/K
\]
and be \(o(\Lambda^{-4})\). Indeed the smoothing inequality in
\eqref{wa:ordinary} and \(\|\varphi\|_1\le2\mu\) give
\(\langle\varphi,\mathcal P\varphi\rangle_c\le I/8+C\mu^2\).
This yields the same drift in \eqref{pa:ito} with the displayed
error. In \eqref{co:sourceout} the additive fourth norm error
\(D^{-3b_s/4}\) is \(o(\Lambda^{-1})\), and all trace restrictions
together cost \(O_*(kY\Lambda D^{-b_s/2})=o(k)\) dimensions.
Thus the iteration following \eqref{pa:stage} retains its conditional
success probability above \(1/2\) for a single prescribed source.
The original \(k\) is used in \eqref{pa:tests} after every restriction.

Finally, the deterministic comparisons \eqref{as:local}--\eqref{as:overlap}
are uniform in the volume of the receiving torus. The range and
absolute row sums are bounded by \(Z=M^{100}\) when the squared
standardized displacements on a comparison square are \(O_*(K)\).
Indeed the scaled displacement norm in a cell is then
\(O_*(Y\sqrt{\gamma K})=O_*(\sqrt Y)\), its side is \(O(M^{32})\),
and the installed norm is bounded by \eqref{co:rank}. With a buffer
of width a fixed multiple of \(Z^{40}\), the slower rate \(Z^{-34}\)
in \eqref{as:inverse} gives a tail bounded by a polynomial times
\(e^{-cZ^6}\), since each shell at integer distance \(r\) has
\(O(1+r)\) sites uniformly in the torus. On a list of
\(k\le M\) sites the Gram error costs at most \(k\) times the maximum
entry error, so a negligible error remains negligible. The probability
of obtaining the required displacements simultaneously is accounted
for in the assignment argument for each range.

\section{Characteristic lists and their propagation}\label{startA}

\subsection{Scales and protected spaces}\label{low:A:s1}

Fix a test energy $|u|\le 3D^{-.003}$, with $D=M^q$, $q=10^{-4}$ and
$\Lambda=\log M$. We use the scales of Section~\ref{startI}. For
$P=bK_E$ or $P=MD^{-.00005}$ we have
\[
 \mathfrak m^{-1}=M^{-1}+\eta_f,\qquad
 Y=\Im m\asymp_*\Lambda,\qquad K=\mathfrak m/Y,\qquad
 p=1+\log V=128P+O(\Lambda).
\]
In the first case $K_E=M/h(E)\asymp_* K$ by \eqref{bulk:scale} for the centers in
Section~\ref{inner:scale} and $b>0$ is chosen sufficiently small. In the second case
$p/K=O_*(\Lambda D^{-.00005})=o(1)$. In particular we may impose
any fixed small upper bound on $p/K$. Use $s=t+\log Y$,
$\beta=K^{-1}e^{-t}$, $s_0=d\log D$ with $d=10^{-10}$,
$s_w=60\Lambda$ and $i_w=s_w-\log Y$. After $s_0$ the lengths
of the warm stages belong to $[L_0,2L_0]$, with $L_0$ sufficiently
large and fixed. Use $\epsilon=\tau/200$, $C_1$ and $R_*$ as in
Section~\ref{startI}. Recall the schedule
\begin{equation}\label{low:A:1}
\viewport{\begin{aligned}
 T_j&=C_1\Lambda R_*^{j-1}\quad(1\le j\le J),&
 J&=\min\{j:T_j\ge MD^{-.00136}\},\\
 T&=T_{J+1}=T_*=MD^{-.00010},&
 R&=\tau_*T/1000,\qquad \tau_*=c_3D^{-.00008},\\
 H&=\lfloor D^{.00135}\rfloor,& h_0&=\lfloor H\Lambda\rfloor,\\
 n_j&=\lfloor\epsilon T_j/10\rfloor,&
 n_*&=\lfloor MD^{-.0002}/H\rfloor,\\
 k_a&=n_aH\quad(a=1,\ldots,J,*),&
 k_0&=\lfloor k_*/10000\rfloor .
\end{aligned}}
\end{equation}
Here $R$ is a scalar, while $R_t=[\sqrt{\beta_t y_t}]$ is the
diagonal multiplier. We have $T=o(p)$ in both cases.

At every root take the lists in Definition~\ref{pa:lists} with $n=n_a$
and $h=h_0$. Write $\mathcal P$ for a list and $\iota_{\mathcal P}$ for
its coordinate inclusion. On each comparison square let $\mathcal D_a$
be the family with roots in its central fine tile. Thus every root on
the host is included and, by the diameter estimate below, its lists
lie deep inside the shared window. Each horizontal step advances by a distance between
$h_0/2$ and $2h_0+1$. The forward squares therefore have multiplicity
at most seven. Selecting the common ray and the subintervals gives
\begin{equation}\label{low:A:2}
\viewport{\begin{gathered}
 k_a/1000\le k=|\mathcal P|\le k_a,\qquad
 \operatorname{diam}(\{\mathrm{root}\}\cup\mathcal P)
 \lesssim n_a h_0\lesssim k\Lambda,\\
 \log|\mathcal D_a|\le C_{B_0}(1+n_a)\Lambda .
\end{gathered}}
\end{equation}
Indeed each step has $O((1+h_0)^2)$ possible endpoints and at most
polynomially many choices of interval. The count includes every root
in the central tile and is independent of the set of large values inside a
retained interval. In particular it uses $n_*\asymp MD^{-.00155}$
for the last family. Since $k_J\asymp_* MD^{-.00001}$,
$k/K\lesssim_*\Lambda D^{-.00001}$ and $k\Lambda=o(M)$ uniformly.

On the budget event of Section~\ref{low:C:s1}, for a list eligible
under Section~\ref{low:A:s4}, the warm history
specifies a real subspace $W_{\mathcal P}\subset\mathbb R^k$ of
dimension at least $(1-1/100)k$. Set
$X_t=R_tG_t\iota_{\mathcal P}$, $Y_{\mathcal P}=X_t^*X_t$ and
$c_x=\beta_t y_x^2/K$. On the common stops of Section~\ref{inner:closing}
we will prove, for every $v\in W_{\mathcal P}$,
\begin{equation}\label{low:A:3}
\viewport{\|X_t v\|_{4,c}^4\le H_0(v^\top Y_{\mathcal P}v)^2,\qquad
 v^\top Y_{\mathcal P}v\ge \exp[-o(R/\Lambda)]\|v\|^2.}
\end{equation}
Here $H_0$ is fixed. We keep a list while its vertex is outstanding,
from $i_w$ through its own pre-test time, including both sides of
earlier remote jumps. The floor immediately before an ordinary test
at $T_j$ is at least $e^{-\epsilon T_j/2}$. The terminal lists are
kept through all ordinary legs and the final leg. The exceptional
probability from propagation is at most $V^{-D_0}$ for any prescribed
fixed $D_0$, after choosing the upper bound on $p/K$.

\subsection{Preparation through the first late warm correction}\label{low:A:s2}

Apply Propositions~\ref{cl:out}, \ref{wa:prop} and \ref{co:jump}
with the parameters of Section~\ref{sec:regrade}, in particular
Section~\ref{rg:sources}. We give the changes in the proof of
Proposition~\ref{pa:prop} needed on one auxiliary
square. For a correction use $\delta=D^{-b_c}$, $b_c=.0002/32$,
and write $b_{\rm j}=.0001/32$ for the fixed join exponent. The two
installations in Section~\ref{low:C:s2} obey the same bound
$\|\Phi_I\|\le\delta$ in the incoming metric, including the small
diagonal of norm at most $\beta K^{-.02}$. By \eqref{co:rank} the
rank per unit squared standardized discrepancy is at most
\begin{equation}\label{low:A:4}
\viewport{C_* D^{2b_c}(e^{s_i-s_{i-1}}-1)
 \le C_*D^{2b_c+b_{\rm j}}\le D^{.000016}.}
\end{equation}
The multiplier $e^{s_i-s_{i-1}}-1$ is $D^d-1$ at $i=0$ and later
multipliers are bounded by $e^{2L_0}-1$. Only the incoming metric
bound is needed to propagate the source through the correction.

For the free estimate \eqref{pa:initial} the two monotone
characteristic coordinates have total variation $O(k\Lambda)$,
of which $O(k)$ occurs inside the retained intervals. The maximal
interval deletion at slope $D^{.0002}$ thus costs
$O(k\Lambda D^{-.0002})=o(k)$ indices. Set $D_0'=\log Y$ and
write $u+\mathfrak m^{-1}m=\alpha+i\eta$ at the free root.
The phase derivative bounds through order three for the deviation
from $\pi/2$ are $O_*(D^{-.003}(D_0')^4)$. At separation $m'$ in
the strictly increasing coordinate the entry error is at most
$C_*m'D^{-.0028}(D_0')^4$, and two integrations by parts also give
$O_*((D_0')^2/(m')^2)$. Splitting at $D^{.0001}$ costs
$O_*((D_0')^4D^{-.0026}+(D_0')^2D^{-.0001})=o(1)$ in operator norm.
The constant-phase trace loss is $O(k/D_0')$.
With $\eta=Y/\mathfrak m$ the quadrature error on a square of side
$L_{\rm pr}\gg M^{31}$ is
\[
 O_*\big(kL_{\rm pr}^{-1}(\eta^{-2}+M\eta^{-1})\big)
     =O_*(M^3/L_{\rm pr})=o(1).
\]
The row construction in \eqref{pa:edges} needs
$O(k/D_0'+k/H)=o(k)$ parts. In \eqref{pa:slice} the real spectral
parameter satisfies
$|\alpha|\log(1+|\alpha|/\eta)=O_*(D^{-.003}\Lambda)$.
The diameter bound in \eqref{low:A:2} permits the same lift and
periodization. This proves the initial estimate with the new lengths.

In \eqref{pa:early} and \eqref{pa:stage} use
\[
 e^{2(\log Y)^{22}}(k/K)\Lambda\lesssim_*D^{-.00001+o(1)},
 \qquad k/K+\Lambda^2 D^{-d/12}=o(D^{-d/13}).
\]
Thus the first stage gives a vanishing tolerance $f_{\rm in}$ for
the row average \eqref{pa:tests} after correction, with $o(k)$
deletions. On subsequent stages put
$f_i=\Lambda^{-4}+.995^i f_{\rm in}$ and $\theta_i=f_i^{1/3}$.
Choose $L_0$ with $e^{-.74 L_0}/.985<.01$.
By \eqref{pa:stage} and Markov's inequality the probability of
violating the bound $.985 f_i$ on the terminal row average on
ordinary success is at most $.02$. The deletion cap
$C_* k f_i^{1/3}$ costs at most $.005$ for large fixed $C_*$.
Ordinary failure costs $o(1)$ on this one proposal.

At each join first make the real orthogonal restriction of
Lemma~\ref{co:source}, then install the correction and normalize the
Gram by its positive inverse square root. By \eqref{co:sourceout}
the norm factor is $1+O_*(\theta_i+\zeta)$, where
$\zeta=D^{-3b_s/4}$ and $b_s=.00009/32$. Since $\zeta=o(\Lambda^{-1})$,
the new row average is at most $(.985+o(1))f_i\le f_{i+1}$.
The total fraction lost after the clean stage is
\[
 O_*(\Lambda^{-1/3}+f_{\rm in}^{1/3}+Y\Lambda D^{-b_s/2})=o(1).
\]
At the first corrected boundary $i_*\ge51\Lambda$ in the $s$ clock we
therefore have a real source $S$ supported on $\mathcal P$ with
$k-o(k)$ columns, $\|S\|\lesssim_*\sqrt Y$ and $S^\top(\Im G)S=I$.

\subsection{From a row average to a uniform fourth bound}\label{low:A:s3}

To pass from the auxiliary square to the full torus we need one
fourth-moment constant for the entire real unit sphere. On the last
$9\Lambda+O_*(1)$ units of warm time, Section~\ref{startB} makes a
single spectral restriction using
\begin{equation}\label{low:A:5}
\viewport{\operatorname{Tr}H_S^\top |C|H_S\lesssim_* k\Lambda Y,\qquad
 \||C|^{1/2}\|_{2\to4,c}^2\lesssim_* \Lambda D^{3a_0},
 \qquad H_S=R_{i_*}^{-1}S,\quad C=R_{i_*}G_{i_*}R_{i_*}.}
\end{equation}
Here subscripts at warm stage boundaries indicate the $s$ clock.
The restriction costs $O_*(k/\Lambda^2)$ columns. The following
stages use scalar martingale estimates for every direction of a
finite net and deterministic restrictions at joins. This gives
\eqref{low:B:1} after the last correction. The joint conditional
probability of all ordinary and single-list tests on each fresh
proposal is at least $1/2$. Section~\ref{startC} uses this lower
bound separately on each auxiliary copy.

\subsection{Eligibility and the geometry of the comparison window}\label{low:A:s4}

Take the common assignment of Section~\ref{startC} for every root
and every level. For a prescribed list $\mathcal P\in\mathcal D_a$,
the cumulative squared standardized distance to successful proposals
through each reached warm prefix $i$ satisfies
\begin{equation}\label{low:A:6}
\viewport{F_{i,\mathcal P}\lesssim_*(1+n_a)\Lambda+\Lambda^2
       \lesssim_* n_a\Lambda.}
\end{equation}
This follows from \eqref{low:C:7} since $n_a\gtrsim_*\Lambda$.
For a root in supertile $A$, let $B_{\rm u}$ be the sum of the
costs of all unmarked supertiles at grid distance at most one from
$A$. This includes the full shared window of the primary square.
The common target in Section~\ref{low:C:s2} is the assigned primary
increment plus the small diagonal in marked cells. Hence only
unmarked costs and the auxiliary distance enter the rank difference
between the primary and auxiliary square. By \eqref{low:C:12} this
difference is at most
\begin{equation}\label{low:A:7}
\viewport{C_*D^{.000016}(B_{\rm u}+F_{i,\mathcal P}).}
\end{equation}
The same proof applies at a prefix by truncating the stage sum.

Call a list eligible if $B_{\rm u}\le U_j$ at an ordinary level $j$
or $B_{\rm u}\le MD^{-.00035}$ at the terminal level. Here
$U_j=k_jD^{-.00060}$ for $T_j\le M^{.4}$ and $U_j=k_jD^{-.00006}$
otherwise. Even with $D^{.00005}$ in \eqref{low:A:7} the fractional
loss is bounded by
\[
 C_*\big(D^{.00005}B_{\rm u}/k_a+D^{-.00130}\Lambda\big)=o(1).
\]
The first term is $O_*(D^{-.00001})$ at ordinary levels and
$O_*(D^{-.00010})$ at the terminal level. The real kernel
intersection and the transfer in Section~\ref{low:C:s6} therefore
give \eqref{eq-B21-21-794} with floor $c_*/Y$ and fixed fourth norm
on a space $W_{\mathcal P}$ of dimension at least $(1-1/100)k$.

To see why these tests suffice, consider the graphs of
Section~\ref{startD}. Every active supertile enters the first graph,
including one whose realized residual vanishes. All pairs at grid
distance at most five are joined. Components may merge or retire in
full. Thus for any outstanding vertex every active supertile within
grid distance two has survived with it. If a root lies within
physical distance $M^2$ of that vertex, its supertile is at most
one index away since the fine tile side is much larger than $M^2$.
Its whole window is covered by the distance-two observation.
Inactive neighbors have zero cost. The unmarked cost at an ordinary
test is therefore at most $U_j$, and at the last test it is bounded
by the unmarked cost of the final component from Section~\ref{startD}.
All eligible spaces are fixed at warm time, before the future
component containing a root is known.

\subsection{Propagation along continuous legs and across remote jumps}\label{low:A:s5}

Apply \eqref{eq-B21-21-794}--\eqref{eq-B21-21-798} with mass $K$,
fresh diagonal Brownian increments and the common stops
\eqref{eq-B21-21-1678}. Take the fixed metric tolerance there with
exponent $\epsilon/4$. The conditional cost on a reached leg of
length $g$, including all unit resets, is at most
$C_*(1+g)\exp(C_* k-c_*K)$. After a full unit the fourth coefficient
improves to $2H_0/5$, where $H_0$ is chosen large enough for the
incoming and transient bounds.

At the first return, distinct components are separated by at least
a supertile side, much larger than $e^{10T_1}$. Subsequently their
physical separation exceeds $e^{10T_j}$. A list within
$M^2+O(k_a\Lambda)$ of an outstanding vertex thus has the margin
$e^{8T_j}$ from every returned support required by
\eqref{eq-B20-20-781}. The proof there uses only separation from the
changed support, so the protected set may include whole outstanding
supertiles. Since $e^{T_1}\gg p+T$, the error $e^{-\delta e^{T_j}}$
is negligible even relative to $e^{-O(T)}$. On the same real space
one can halve the Gram floor and restart with fourth coefficient
$H_0/2$, for every accepted subcollection on the common stops.
By \eqref{eq-B21-21-797}, the logarithmic loss at $T_j^-$ is at
most $\log(C_* Y)+O(j)+\epsilon T_j/4\le\epsilon T_j/2$ after
enlarging $C_1$. This also gives a loss $O_*(T_J)$ through the
last ordinary jump for the terminal lists.

\paragraph{A bound uniform over all directions.}
Divide a leg into units and a possible shorter final piece.
At each reached start normalize by the current positive Gram on
$W_{\mathcal P}$. Let $Z_i'$ be the maximum operator norm of the
change of this normalized Gram on the piece, stopped at metric or
fourth contact and at all common stops. Use zero on a missed start.
In any real unit direction the normalized drift is $O_*(K^{-1/2})$
and the bracket rate is $O_*(K^{-1})$ by the calculation following
\eqref{eq-B21-21-798}, up to the stops. With $d'=\dim W_{\mathcal P}$,
the scalar maximal inequality on a fixed-radius net in the
starting metric gives
\[
 \Pr(Z_i'>x\mid\mathcal F_i)
 \le\min(1,2e^{C_*d'-c_*Kx^2}),\qquad x\ge C_*/\sqrt K.
\]
The excess above $C_*'\sqrt{(d'+1)/K}$ therefore has tail at most
$2e^{-c_*'Kx^2}$ at excess $x\ge0$. Integrating this tail and
absorbing the linear term for small $\lambda'/\sqrt K$ gives
\[
 \mathbf E(e^{\lambda' Z_i'}\mid\mathcal F_i)
 \le\exp\{C_*\lambda'\sqrt{(d'+1)/K}+C_*(\lambda')^2/K\},
 \qquad\lambda'\ge0.
\]
All starts and stops here are those in the proof of
\eqref{eq-B21-21-796}. The estimate uses the fresh law at the start
without conditioning on subsequent success. On metric success the
logarithmic loss through any prefix is at most twice the sum of the
nonnegative $Z_i'$. Iterating the conditional estimate for
$\lambda'\asymp K/\sqrt g$ bounds this loss, for $g\ge1$, by
\begin{equation}\label{low:A:8}
\viewport{C_*\big(\sqrt g+g\sqrt{(d'+1)/K}\big).}
\end{equation}
Increasing $C_*$ gives exceptional probability at most $e^{-c_*K}$
on the guards. With $d'\le k_*$ this gives the total terminal loss
\[
 C_*\big(\Lambda+T_J+\sqrt T+T\sqrt{k_*/K}\big)
   =O_*(MD^{-.00020}\sqrt\Lambda)=o(R/\Lambda).
\]
This proves \eqref{low:A:3}. The logarithm of the total number of
tests, including roots, lists, stages, unit resets and fixed-radius
nets, is bounded by
$p+O_*(\Lambda)+C_*\max_a(n_a\Lambda+k_a)=p+o(K)$.
Taking $p/K$ sufficiently small pays for all these tests. No union
over return histories is needed.

\paragraph{Improved floor after a terminal restriction.}
Use the endpoint entry bound \eqref{low:A:9} below and write
$\mathcal Y(t)$ for the Gram in a fixed real orthonormal basis of
the terminal $W_{\mathcal P}$. On the continuous leg $[T_J,T]$
put $\mathrm dA=\mathcal Y^{-1/2}(\mathrm d\mathcal Y)\mathcal Y^{-1/2}$,
normalizing the differential pointwise. By the same relative
scalar estimates and polarization, each entry of $\mathrm dA$
has drift of absolute value at most $C_*/\sqrt K$ and bracket rate
at most $C_*/K$. It\^o's formula gives
\[
 \begin{aligned}
 \mathrm d\log\det\mathcal Y
   &=\operatorname{Tr}\mathrm dA-\tfrac12\operatorname{Tr}((\mathrm dA)^2),\\
 \operatorname{drift}(\log\det\mathcal Y)
   &\ge-C_*(d'/\sqrt K+(d')^2/K),\\
 \frac{\mathrm d}{\mathrm dt}\langle\log\det\mathcal Y\rangle
   &\le C_*(d')^2/K .
 \end{aligned}
\]
One may first localize at positive lower floors and then use the
reached estimates. The lower loss per dimension at entry is
$O_*(T_J)$ and the integrated drift loss per dimension is
$O_*(T/\sqrt K+Tk_*/K)=O_*(MD^{-.00030}\Lambda)$.
A downward martingale deviation $d'MD^{-.00025}$ costs at most
$\exp(-c_*KMD^{-.00040})$, sufficient for all lists. At the endpoint
\[
 \log^+\|\mathcal Y(T)\|\le\log k+\max_x\log^+ y_x(T)
 \le O_*(\Lambda+T_J+\sqrt T+T/\sqrt K).
\]
Consequently the sum of the negative parts of the eigenvalue
logarithms is $O_*(d'MD^{-.00025})$. Discarding eigenvalues below
$e^{-MD^{-.00022}}$ loses $O_*(d'D^{-.00003})=o(d')$ directions.
This last restriction can be made in the fixed comparison realization.
The estimate \eqref{low:A:3} continues to hold on the entire original
space.

\subsection{Entry bounds and extraction of a list from an inverse failure}\label{low:A:s6}

At ordinary times use the pre-jump entry, field and reciprocal
imaginary part bound $Z_j=e^{\alpha_{\rm ret}T_j}$ of
Section~\ref{re:uniform}. The inverse support $F_0$ is the union
of cells with nonzero individual residual, before cancellation.
There are at most $D^{.00005}U_j=o(k_j)$ such cells at an eligible
ordinary test. Each contains $O(M^{64})$ sites. Thus the polynomial
exponents for $|F_0|$, its $10n_jh_0$-neighborhood, row sums and
ranges are independent of $C_1$. This allows the choice of $C_1$
before fixing the fine tile side of order $M^{30C_1}$.

At $T$ the supports and buffers may have any fixed polynomial size.
The sharper entry bound from the last restart is
\begin{equation}\label{low:A:9}
\viewport{\log Z_0=O_*(T_J+\Lambda+\sqrt T+T/\sqrt K)
        =O_*(MD^{-.00136})=o(R/\Lambda).}
\end{equation}
Indeed in the order-zero site-pair calculation in
Section~\ref{re:uniform} take the restart at $i'=T_J$.
The envelopes for $\log y,\log(1/y)$ increase by
$O_*(\sqrt g+g/\sqrt K)$ over length $g$. The pair drift and
bracket have integrals at most $C_*g U'/\sqrt K$ and
$C_*g(U')^2/K$, where
$U'=\exp(32(1+i')+C_*(\sqrt g+g/\sqrt K))$. The threshold
$C_*\sqrt g\,U'$ costs $e^{-c_*K}$ per pair. This gives
\eqref{low:A:9} with room for any fixed polynomial factors,
and in particular $\log Z_0=o(\tau_* T)$.

\paragraph{The physical potential on chains.}
An ordinary chain rooted in $F_0$ stays within $O(n_jh_0)<M^2$
of its starting vertex. The assigned physical warm increments
have absolute sum $O_*(\Lambda M^{-.4})$ at each site. On the
union of the chain squares the difference of the warm native
diagonal from this sum of assigned increments has squared Euclidean
norm at most
\[
 \Big(\sum_i v_i\Big)
 \Big(\sum_{i,\text{ touched tiles }a} b_{i,a}^{\mathcal M}\Big)
 \le C U_j/M ,
\]
where $v_i$ is the physical variance on the warm stage $i$ and
$b_{i,a}^{\mathcal M}$ is the standardized squared discrepancy
before installation, as in \eqref{low:C:8}. This is Cauchy--Schwarz
in the stage index. By Section~\ref{low:A:s4} every touched active
tile belongs to the same entirely unmarked component. The
remaining physical variance is at most $e^{-60\Lambda}/\mathfrak m$.
The scalar Brownian maximal inequality bounds all subsequent
native increments from warm time through $T$ by $M^{-10}$
outside probability $O(Ve^{-cM^{41}})$. We charge this cost
unconditionally. At each ordinary test use only the restriction
of this event through the current time $T_j$.

For a forward square $Q_b$ put
$D_b'=\sum_{z\in Q_b}|u-V^{\rm nat}(z)+\beta_{T_j}\nu_z/Y|$,
as in \eqref{re:diagonal}. Multiplicity at most seven gives
\begin{equation}\label{low:A:10}
\viewport{\frac1{n_j}\sum_bD_b'\lesssim_*
 h_0^2\big(\Lambda M^{-.4}+M^{-10}+|u|+\beta_{T_j}Z_j/Y\big)
       +h_0\sqrt{U_j/(n_jM)}=o(1).}
\end{equation}
Indeed $h_0^2|u|=O(D^{-.00030}\Lambda^2)$ and the last term
is $O_*(M^{-1/2}D^{.001995}\Lambda)$.
For a partial chain the bound on the sum follows by extension.

At the last time use the unconditional Gaussian law of the native
potential. Coordinates have variance at most $2/M$ and are
independent. There are at most $2V(C(1+h_0)^2)^{n_*}$ oriented
chains. The Gaussian squared-norm estimate of \eqref{re:diagonal}
over their at most $C n_*h_0^2$ sites bounds the sum of squares
by $C_*(p+n_*h_0^2)/M$ outside any prescribed inverse power of $V$.
With $T$ replacing $T_j$ in $D_b'$ this yields
\[
 \frac1{n_*}\sum_b D_b'\lesssim_*
 h_0^2/\sqrt M+h_0\sqrt{p/(n_*M)}
       +h_0^2(|u|+\beta_T Z_0/Y)=o(1).
\]
The middle term is $O_*(M^{-1/2}D^{.002125}\sqrt\Lambda)$.
This probability calculation precedes any conditioning on return
decisions.

\paragraph{The choice of root.}
Suppose a test \eqref{re:tests} fails, with $\tau_*$ replacing
$\tau$ at $T$. Adding the change of this whole component restores
the native nearest-neighbor equation in its buffer, of radius
$10n_jh_0$ for an ordinary test and $M^2$ at the last test.
Distinct components have disjoint buffers. The proof of
\eqref{re:witness} applies at $T$ by \eqref{low:A:9}. Indeed the
cost of conjugation at rate $e^{-3T/2}$ is a polynomial times that
rate, smaller than $\beta_T/Z_0$, and the off-block bound beyond
$e^{3T}$ absorbs the volume. The compressed inverse and trace bounds
use only polynomial cardinalities and the entry estimates.
Normalize the witness at a maximizer on $F_0$. Its modulus there
is one and its modulus in the buffer is at most $Z_0^7$. For a
norm failure the total forcing on any forward square is at most
$e^{-4\tau_* T}$. For a singleton forcing choose a horizontal
orientation avoiding its column in the next $2M^2$ strictly forward
columns. Such an orientation exists by the host side length and is
kept for all later steps. The same assertions hold at ordinary
times with $Z_j,\tau,T_j$ and the ordinary buffer.

At an ordinary test use \eqref{low:A:10} in the rectangle argument
\eqref{re:rectangle}. This gives at least $k/6$ sites of modulus
$\ge e^{-\epsilon T_j}$ on a list of size $k$. Indeed
$\alpha_{\rm ret}\le\tau/10^5$ ensures that
$7\log Z_j<(.79\log8-.21\log4-10^{-5})n_j$ for large $M$.

At the last time $7\log Z_0$ may exceed $n_*$. Run successive blocks
of $n_*$ steps, retaining only the first block with at least $n_*/5$
recorded prefixes. Each block starts at modulus at least one.
Use \eqref{re:rectangle} within that block. Since
$\sum_bD_b'\le10^{-5}n_*$ and $n_*=o(R)$, the forcing is absorbed
throughout. Each modulus retained along the chain is at least
$4^{-n_*}e^{-10^{-5}n_*}$, with at most one further factor $1/4$
for an intermediate recorded value. Fewer than $n_*/100$ squares
have $D_b'>1/256$. Hence if fewer than $n_*/5$ prefixes are recorded,
the log modulus increases by at least
\[
 (.79\log8-.21\log4-10^{-5})n_*>n_*.
\]
Start the next block at this endpoint. Within $O(n_*+\log Z_0)$
steps there must be a block with enough recorded prefixes, by the
upper bound $Z_0^7$. All squares up to that deterministic limit are
within distance
\[
 O_*((n_*+\log Z_0)h_0)=O_*(MD^{-.00001}\Lambda)=o(M)
\]
of $F_0$, so the orientation, the buffer bound and the protection
of the new root apply throughout. Select a common ray type on at
least $n_*/15$ steps in this block and divide each recorded prefix
of length $q_*$ into $\lceil q_*/H\rceil$ balanced pieces. One piece
on each of these steps has at least a sixth of its sites large.
The resulting list has at least $k/6$ sites of modulus
$\ge e^{-O(n_*)}\ge 2e^{-R}$. Earlier blocks contribute nothing
to the list count.

\subsection{Conditional comparisons and terminal frames}\label{low:A:s7}

At an ordinary level $j$ prescribe $z$ eligible components at the
previous endpoint, before $\tau T_j$. Apply Lemma~\ref{re:joint}
to the $10n_jh_0$-neighborhoods $A$ of their actual supports $F_0$.
The buffers have polynomial cardinality by Section~\ref{low:A:s6},
are separated by at least $e^{10T_j}/2$, and $e^{T_1}\gg p$.
Include \eqref{low:A:10} and its physical tail event through
$T_j$ in the common estimates, together with the cutoff
$\max_x|X_x^{\rm inc}|\le K e^{-\tau T_j/2}$. The latter costs
at most $2V e^{-K^3/2}$ per level. The entry and witness estimates
of Section~\ref{low:A:s6} give \eqref{re:witness} on these buffers.

For each $A$ prescribe all level-$j$ lists $\mathcal P$ rooted in
$F_0$. For every such list take all $\mathcal P'\subseteq\mathcal P$
with $|\mathcal P'|\ge k/6$, where $k=|\mathcal P|$.
These lists lie in $A$ and are
eligible by Section~\ref{low:A:s4}. On the common estimates,
intersect $W_{\mathcal P}$ with the coordinate space of
$\mathcal P'$. The dimension is at least
\[
 |\mathcal P'|-k/100\ge k/8\ge k_j/8000
\]
by \eqref{low:A:2}. Section~\ref{low:A:s5} gives the Gram floor
$e^{-\epsilon T_j/2}$ and the fourth moment coefficient $2H_0/5$
at $T_j^-$, as required in \eqref{re:protected}.
Every failure yields one such pair
with witness modulus at least $e^{-\epsilon T_j}$ on
$\mathcal P'$ by Section~\ref{low:A:s6}. The rank is at most
$r_j=D^{.00005}U_j\le D^{-.00001}k_j$. The geometric schedule
gives $\sum_j r_j\lesssim_* D^{-.00001}k_J=o(K)$, verifying
\eqref{re:rank} with the polynomial bounds of Section~\ref{low:A:s6}.
The logarithmic cost of the source net, type and extra site per
component is
\[
 O_*\big(T_j(1+D^{.00005}U_j)+\Lambda\big)=o(T_j k_j).
\]
The choice of $C_1$ gives
$C\sqrt K e^{-(\tau/4-2\epsilon)T_j}\le e^{-\tau T_j/6}$.
Thus \eqref{re:failure}, with dimension fraction $1/8000$, bounds
the conditional probability of all $z$ failures intersected with
the common estimates by $\exp(-c_1 z T_j k_j)$ for fixed $c_1>0$.
This is the ordinary estimate used in Section~\ref{startD}.

At $T$ fix a comparison realization and write $P_F$ for inclusion
of the buffered support and any extra site. For each subset $A$
of at least $k/6$ sites of a protected terminal list inside the
buffer, intersect its coordinate space with the terminal restriction
of Section~\ref{low:A:s5}. At least $k/8$ dimensions remain. Taking
real orthonormal frames of common size $k_0$ and complexifying gives
\begin{equation}\label{low:A:frames}
 B_G^F=(\Im G_T)^{1/2}P_F,\qquad
 s_{k_0}(B_G^F U_A)\ge e^{-MD^{-.00022}/2}.
\end{equation}
The log cardinality including all subsets is
$O_*(p+\Lambda+n_*\Lambda+k_*)=o(k_0R)$, since
$k_0R\asymp_* M^2D^{-.00038}$. This subset count occurs only at
the last comparison. For weights of polynomial norm and inverse norm,
and $\log^+(1/\sigma)=O_*(\Lambda)$, the loss from the frame and
the entries in Section~\ref{startH} is controlled by
$(MD^{-.00022}+\log Z_0)\Lambda=o(R)$.

\section{A uniform fourth moment at the warm endpoint}\label{startB}

\subsection{The incoming source and the terminal interval}\label{low:B:s1}

For a prescribed list $\mathcal P$ on an auxiliary square we show
that one can impose Borel tests with conditional success probability
at least $1/2$ on each fresh proposal, including its ordinary tests.
In the central range use Section~\ref{low:A:s2} up to the first
corrected stage endpoint $i_*\ge 51\Lambda$. Thus
$i_*=51\Lambda+O_*(1)$, $s_w-i_*=9\Lambda+O_*(1)$, and the real
supported source $S$ has $k-o(k)$ columns, norm at most $C_0\sqrt Y$
and Gram $S^\top(\Im G)S=I$. At $s_w$, after the last correction,
we obtain $S=\iota_{\mathcal P}P_{\mathcal P}$ with
$d_{\mathcal P}=k-o(k)$ columns and
\begin{equation}\label{low:B:1}
\viewport{W=RGS,\qquad W^*W=I_{d_{\mathcal P}},\qquad
 \|P_{\mathcal P}\|\le C_*\sqrt Y,\qquad
 \sup_{v\in\mathbb R^{d_{\mathcal P}},\ \|v\|=1}\|Wv\|_{4,c}^4\le C_* .}
\end{equation}
This gives the Gram floor $1/(C_*^2Y)$ on
$\operatorname{ran}P_{\mathcal P}$. Splitting into real and imaginary
parts extends the fourth bound to complex coefficients with a fixed
factor. The net below is used on a single proposal. Section~\ref{startC}
then gives simultaneous control.

For use also in Section~\ref{startM}, the proof from $i_*$ onwards only
requires $c_\kappa\le Y\lesssim_*\Lambda$, $K=\mathfrak m/Y$,
$k\lesssim_*MD^{-.00001}$, the incoming source norm and Gram,
the bounds below and the deterministic correction estimates. If
the incoming dimension is only $d_{\rm in}$, the same conclusion
holds with $d_{\mathcal P}=d_{\rm in}-o(k)$.

In this section $R$ denotes the diagonal multiplier. Write
\[\viewport{G=(\mathcal H-\beta[\nu])^{-1},\quad \nu=\operatorname{diag}G,
 \quad y=\Im\nu,\quad R=[\sqrt{\beta y}],\quad
 C=RGR,\quad c_x=\beta y_x^2/K .}\]
Thus $\|z\|_{r,c}=\|z/\sqrt c\|_{L^r(c)}$ for counting vectors,
and the mixed norm maps $4/3,c$ into $4,c$. Put
$C_\omega=(C^{-1}-i(\omega-1)I)^{-1}$ and $N_\omega=\Im C_\omega$.

On $[i_*,s_w]$, on reached ordinary prefixes, we use
\begin{equation}\label{low:B:2}
\viewport{y\asymp1,\qquad \|Q\|\le1/2,\qquad J_0+\|C\|_{\rm mix}\le C_*,
 \qquad \|\mathcal V\|\le C_*\Lambda/\sqrt K,}
\end{equation}
where $Q_{xz}=\beta G_{xz}^2$, $\mathcal V$ is the drift insertion in \eqref{cl:coeff} and
\[\viewport{D_{xz}=|C_{xz}|^2/(Kc_xc_z),\qquad J_0=\sup_x\sum_z c_z D_{xz}^2 .}\]
The only input in \eqref{low:B:2} that needs a check before the terminal
endpoint is the bounded active mixed norm. In the proof of \eqref{wa:pair},
$j=31\Lambda+O_*(1)$ and the transient coefficient satisfies
\[\viewport{K^{.17}e^{-.009(s-j)}\le M^{.17-.009(51-31)+o(1)}=o(1).}\]
The stage multiplier is at most 16. This gives \eqref{low:B:2} throughout,
including after the next admission of cells. Also by \eqref{wa:ordinary} and
\eqref{wa:caps} with the scales of Section~\ref{sec:regrade}, for
$a_0=10^{-8}/32$,
\begin{equation}\label{low:B:3}
\viewport{(N_\omega)_{xx}\le C_* K c_x,\qquad
 \sup_{\omega\ge1}\|N_\omega\|_{\rm mix}\le C_* D^{3a_0}.}
\end{equation}
Indeed $A(s)\le 2D^{a_0}$ here. The decaying term in $A(s)$
has the factor $e^{-(s-s_0)/100}$ in both ranges, with prefactor
$K^{1/4}D^{-d/1000}$ in the central range and $M^{.23}$ for
the short paths. Both terms are $o(1)$ since $s\ge51\Lambda$
and $K\lesssim_\kappa M$.

\subsection{One spectral restriction}\label{low:B:s2}

Write $H_S=R^{-1}S$ at $i_*$. Since $C^{-1}=L_c-iI$ with $L_c$ real symmetric,
$|C|$ and $N_\omega$ are real symmetric. The ordinary pencil bound gives
$\|C^{-1}\|\le M^{61+o(1)}$ at all these times. By the spectral comparison in
\eqref{co:dyad}, at power one it suffices to sum up to $M^{64}$. We have
\[\viewport{|C|\preceq C_*\sum_{0\le j\le\lceil64\log_2 M\rceil} N_{2^j}.}\]
Indeed for each real spectral value $l$ of $L_c$ retain just the term with
$2^j\asymp\sqrt{1+l^2}$. The multiplier is $2^j/(l^2+2^{2j})$. By
\eqref{low:B:3}, positivity and the support of the source,
\begin{equation}\label{low:B:4}
\viewport{\begin{aligned}
 \operatorname{Tr} H_S^\top |C|H_S
 &\le \|S\|^2\sum_{x\in\mathcal P}\frac{|C|_{xx}}{\beta y_x}
   \le C_*Y\Lambda k,\\
 \||C|^{1/2}\|_{2\to4,c}^2
 &=\||C|\|_{\rm mix}\le C_*\Lambda D^{3a_0}.
 \end{aligned}}
\end{equation}
The identity uses duality. In the first inequality $Kc_x/(\beta y_x)=y_x$.
Delete the real eigenspace of $H_S^\top |C|H_S$ above $\Lambda^4$. This costs
$O_*(k/\Lambda^2)=o(k)$ directions. On the restriction the Gram is still
identity and $\||C|^{1/2}H_S\|\le\Lambda^2$. Since $C$ is normal, the unitary
phase between the two half powers has norm one on the middle Hilbert space.
Consequently, writing $W=CH_S$,
\begin{equation}\label{low:B:5}
\viewport{\sup_{\|v\|=1}\|Wv\|_{4,c}^4\le C_*\Lambda^{10} D^{6a_0}.}
\end{equation}
The restriction is needed only once. Set $\alpha=10^{-6}$ and $B=D^\alpha$. As
$6a_0<\alpha$, the right side of \eqref{low:B:5} is $o(B)$.

\subsection{Scalar tests on a fresh proposal}\label{low:B:s3}

At a stage start $i\ge i_*$ use a real supported source $S$ with identity Gram, $\|S\|\le 2C_0\sqrt Y$ and
\[\viewport{F_i^*:=\sup_{v\in\mathbb R^{d_i},\ \|v\|=1}\|R_iG_iSv\|_{4,c_i}^4\le B/2 .}\]
Hold it fixed on this proposal $[i,e]$. For a fixed real unit direction write
\[\viewport{\xi=Sv,\quad z=RG\xi,\quad A_v=\|z\|^2=\xi^\top\Im G\,\xi,
 \quad F_v=\|z\|_{4,c}^4=K\beta\sum_x|(G\xi)_x|^4 .}\]
Up to the common ordinary stops we have
\begin{equation}\label{low:B:6}
\viewport{\begin{aligned}
 |\operatorname{drift} A_v|&\le C_*\Lambda A_v/\sqrt K,
 &\frac{d\langle A_v\rangle}{ds}&\le C_* F_v/K,\\
 \operatorname{drift}F_v
 &\le -F_v+C_*\sqrt{F_v} A_v+
       C_*\Lambda K^{-1/2} F_v^{3/4}\sqrt{A_v},
 &\frac{d\langle F_v\rangle}{ds}&\le C_* F_v^2/K .
 \end{aligned}}
\end{equation}
Let $\Xi$ denote the noise differential called $\xi$ in
\eqref{cl:coeff}. That identity with the left multiplier frozen gives
\[\viewport{R\,d(G\xi)=-C[\Xi]z+C\mathcal V z\,ds,\qquad
 \mathbf E_s\Xi\Xi^*\preceq C_* [Kc]^{-1}}\]
in rate notation. The second estimate follows from the inverse gap and applies
to complex tests. Pair the increment of $G$ with the real $\xi$ on each side to
get the first line of \eqref{low:B:6}, using $\sum_x |z_x|^4/c_x=F_v$. In $F_v$
the derivative of $K\beta$ gives $-F_v$ and no derivative of $y$ occurs. The
variance rate of the frozen noise at $x$ is at most $C_* c_x\sum_j
D_{xj}|z_j|^2$. Thus the Hessian term costs at most
\[\viewport{C_*\sum_{x,j}|z_x|^2 D_{xj}|z_j|^2
 \le C_*\sqrt{J_0 F_v}\, A_v}\]
by symmetry and Cauchy--Schwarz. For the derivative use the dual vector
$b_x=|z_x|^2z_x/c_x$, of $4/3,c$ norm $F_v^{3/4}$. The insertion drift is
bounded by $C_*\|b\|_{4/3,c}\|C\|_{2\to4,c}\|\mathcal V\|\sqrt{A_v}$, with
$\|C\|_{2\to4,c}^2=\|\Im C\|_{\rm mix}\le\|C\|_{\rm mix}$. The bracket rate is
at most $C_* K^{-1}\|C^*b\|_{4,c}^2\|z\|_{4,c}^2\le C_* F_v^2/K$. This proves
\eqref{low:B:6} directly, allowing the factor $\Lambda$ in \eqref{low:B:2}.

Stop at the first ordinary failure or the first full real sphere contact with
\[\viewport{\sup_v |A_v-1|=1/2\quad\text{or}\quad \sup_v F_v=B .}\]
Here and below the suprema are over the current real unit sphere. Up to
contact, \eqref{low:B:6} gives $\operatorname{drift} F_v\le-F_v/2+C_*$ by
Young's inequality, with a constant independent of $B,L_0$. On this fixed
stage, use a deterministic net in the incoming coordinates of mesh
$D^{-4\alpha}$, with at most $\exp(C_* k\Lambda)$ points. The stopped scalar
maximal inequalities give simultaneous primitive bounds $D^{-\alpha}$ on the
two martingales outside conditional probability at most
\begin{equation}\label{low:B:7}
\viewport{4\exp\{C_* k\Lambda-c_* K D^{-4\alpha}\}.}
\end{equation}
The constant may depend on $L_0$, fixed independently of $M$. The two bracket
bounds used here are $C_* B/K$ and $C_* B^2/K$. The exponent is strictly
favorable since
\[\viewport{\frac{k\Lambda}{K D^{-4\alpha}}\lesssim \Lambda^2 D^{-.00001+4\alpha}=o(1).}\]
The bracket argument is under the original fresh proposal law conditional on
the incoming history, with stopped integrands. It does not condition on the
success of the ordinary tests.

The integrated drift error for $A_v$ is $O_*(\Lambda/\sqrt K)=o(D^{-\alpha})$.
For $F_v$, integrate the drift against $e^{-(s-r)/2}$, bounding the stochastic
convolution by twice the martingale primitive via integration by parts. On the
full sphere before contact, changing a direction by the mesh size costs
$O(D^{-4\alpha})$ in $A_v$ and $O(B D^{-4\alpha})$ in $F_v$ by the two operator
norms and the difference of powers. Hence throughout the prefix
\begin{equation}\label{low:B:8}
\viewport{\sup_v |A_v-1|\le 3D^{-\alpha},\qquad
 F_s^*\le e^{-(s-i)/2}F_i^*+C_{\rm dir} .}
\end{equation}
This excludes both contacts before ordinary failure, including the first
possible equality. Test \eqref{low:B:8} on the actual proposal, together with
the ordinary bounds. The failure in \eqref{low:B:7} is smaller than every
prescribed inverse power for large $M$.

\subsection{Corrections on the retained sphere}\label{low:B:s4}

At each stage end use the real restriction of Lemma~\ref{co:source} before
installing the correction. In detail put $H_S=R^{-1}S$ at the incoming
endpoint. Keep the real eigenspace of $H_S^\top |C|^{1.02}H_S$ below or at
$D^{b_s/2}$ with $b_s=.00009/32$. The loss by \eqref{co:diag} is $O_*(Y k
D^{-b_s/2})$. This only decreases the full-sphere fourth bound and the Gram
deviation from identity. In particular,
\[\viewport{\||C|^{.51}H_S\|\le D^{b_s/4}}\]
on the restriction. Write $r=[\sqrt{y^+/y}]$, $\xi_J=D^{-b_{\rm j}}$, $b_{\rm j}=.0001/32$.
By \eqref{co:active}, before whitening
\[\viewport{R^+G^+ S=r(RGS+E_*),\qquad
 E_*=|C|^{.51}F|C|^{.51}H_S,\qquad \|F\|+\|r-I\|\le\xi_J .}\]
Positive order $|C|^{1.02}\preceq |C|$ and \eqref{low:B:4} give
\begin{equation}\label{low:B:9}
\viewport{\|E_*\|\le D^{-b_{\rm j}+b_s/4},\qquad
 \|E_*\|_{2\to4,c}\lesssim_*\Lambda^{1/2}D^{-b_{\rm j}+b_s/4+3a_0/2}
       =o(D^{-\alpha}).}
\end{equation}
Indeed $b_{\rm j}-b_s/4-3a_0/2>2.4\cdot10^{-6}>\alpha$. The second line of
\eqref{low:B:4} holds on the entire terminal interval, since \eqref{low:B:3}
and the polynomial inverse bound do. In particular the bound is uniform in the
retained direction.

The factor $r$ cancels exactly from the new fourth norm because
$c_x^+=r_x^4c_x$. In the Gram it changes the norm by $1+O(\xi_J)$. Using
\eqref{low:B:8} and \eqref{low:B:9}, the new real Gram is within
$O(D^{-\alpha})$ of identity, so its positive inverse square root has norm
$1+O(D^{-\alpha})$. Right multiply by this matrix. The resulting source has
identity Gram and
\[\viewport{\|S^+\|\le(1+C_*D^{-\alpha})\|S\|,\qquad
 (F_{e+}^*)^{1/4}\le(1+C_* D^{-\alpha})\big((F_e^*)^{1/4}+o(D^{-\alpha})\big).}\]
Using $(x+u)^4\le1.05x^4+C u^4$ for $x,u\ge0$, for all sufficiently large $M$
the recurrence through the whole stage and its correction is
\begin{equation}\label{low:B:10}
\viewport{F_{e+}^*\le1.1e^{-(e-i)/2}F_i^*+C_2
        \le e^{-(e-i)/3} F_i^*+C_2 .}
\end{equation}
The last step uses $e-i\ge1$. This sends the start bound $B/2$ strictly into
itself. Over $O_*(\Lambda)$ stages the product of the source norm factors is
$1+o(1)$, proving the provisional cap $2C_0\sqrt Y$. The additional lost
fraction is $O_*(\Lambda Y D^{-b_s/2})=o(1)$ besides the one-time loss in
Section~\ref{low:B:s2}.

Finally, iterate \eqref{low:B:10} and sum the geometric series. The initial contribution is at most
\[\viewport{e^{-(s_w-i_*)/3} B/2\le C_* M^{-3}D^\alpha=o(1),}\]
and the series is bounded by $C_2/(1-e^{-1/3})$. This proves \eqref{low:B:1}
after the last correction, with loss $o(k)$ from the incoming dimension. In the
central range at least $(1-1/300)k$ directions remain for large $M$. The
constants are fixed before choosing the late volume coefficient. Each fresh
proposal in this terminal portion needs only the ordinary tests and
\eqref{low:B:8}, of joint success probability $1-o(1)$ on the incoming history.
The spectral choices and inverse square roots can use the real coordinate pivot
rule of Section~\ref{pa:sec}. The stopped path estimates are continuous tests
on each fixed stage. The choice of the imposed correction may depend on the
assigned endpoints and the surrounding copies, since \eqref{low:B:9} is
deterministic for every admissible installation. This preserves the single-list
conditional assertion used in the assignment.

\section{Simultaneous assignment for the two correction rules}\label{startC}

\subsection{Costs and common data}\label{low:C:s1}

Use the scales of Section~\ref{low:A:s1}, the polynomial comparison
squares of Section~\ref{as:sec} and the estimates in
Section~\ref{sec:regrade}. We take $s_{-1}=0$, $s_0=d\log D$,
$s_n=s_w=60\Lambda$ and $n=O_*(\Lambda)$ stages after $s_0$.
Each fine tile has side $N_{\rm tile}$ or $N_{\rm tile}+1$ in each
coordinate, where $N_{\rm tile}\sim M^{B_0}$ and $B_0=30C_1>25000$.
Its primary square contains the shared $3$-by-$3$ window centered
at that tile and otherwise private sites. Divide each cyclic axis of
the fine grid into consecutive intervals of lengths between
$m_{\rm tile}=\lceil\Lambda^2\rceil$ and $2m_{\rm tile}$ by balanced
division. The products of these intervals are called supertiles.
Distances between supertile indices are periodic maximum distances.
A mask $\mathcal M$ is a set of supertiles. Marked supertiles in
$\mathcal M$ use a diagonal correction. The others use the signed
spectral correction.

For each prescribed $D_1>0$ we construct an enlargement through $s_w$
with nonnegative costs $B_A$ independent of the eventual mask. Put
$B(S)=\sum_{A\in S}B_A$ and call $A$ active if $B_A>0$. For some
fixed $a_1>0$ and every deterministic set $S$ we have
\begin{equation}\label{low:C:1}
\viewport{\mathbb E\!\left[e^{a_1B(S)}\mathbf1_{\{B_A>0\ \forall A\in S\}}\right]
             \le M^{-D_1 |S|}.}
\end{equation}
The following assertions hold simultaneously for every mask,
which may be selected measurably from the enlarged warm history.
Subsequent native increments are independent of this history.

\begin{itemize}
\item Every primary and auxiliary square satisfies the ordinary
warm estimates. For fixed $a_{\rm cap}>0$, on
$\max_A B_A\le a_{\rm cap} K$ the host has \eqref{as:spatial},
\eqref{as:form}, $\|\nu-m/Y\|_\infty+\|Q\|=o(1)$ and the passive
diagonal bound \eqref{low:C:11}. By \eqref{low:C:1} the exception
costs at most $VM^{-D_1}e^{-a_1 a_{\rm cap} K}$, below any prescribed
inverse power of $V$ for sufficiently small $p/K$.

\item The scaled native matrix minus the reference at the warm
endpoint is a sum of residuals supported on individual cells.
Inactive supertiles contribute zero. On a collection $S$, the
signed residuals $T_{j,I}$ on unmarked cells and the diagonal
residuals $[d_{j,I}]$ on marked cells satisfy
\begin{equation}\label{low:C:2}
\viewport{\begin{aligned}
 \sum_{j,I}\operatorname{rank}T_{j,I}
 &\le D^{.000016}B(S\setminus\mathcal M)
 \le D^{.00005}B(S\setminus\mathcal M),\\
 \sum_{j,I}\|d_{j,I}\|_1 &\le K^{.02}D^{b_{\rm j}}B(S\cap\mathcal M).
\end{aligned}}
\end{equation}
The sums are over cells in $S$, before any cancellation between
stages. Here $b_{\rm j}=.0001/32$ is a fixed exponent. On the budget
event all partial restorations have range and absolute row sums
bounded by $M^{100}$.

\item For a list $\mathcal P\in\mathcal D_l$ rooted in supertile $A$
put
\[
 B_{\rm u}(A;\mathcal M)=
 \sum_{\operatorname{dist}_{\rm grid}(A,A')\le1,\ A'\notin\mathcal M} B_{A'}.
\]
On the budget event the source transfers to the host at a loss
of $o(k)$ real dimensions whenever
\begin{equation}\label{low:C:3}
\viewport{D^{.00005}\big(B_{\rm u}(A;\mathcal M)+n_l\Lambda\big)=o(k).}
\end{equation}
This holds uniformly for the eligible lists of
Section~\ref{low:A:s4}, including $l=*$. The surrounding unmarked
supertiles account for the full comparison window of a root near a
boundary.
\end{itemize}

On a separate auxiliary copy of the entire square for each list, use
the single-list tests of Sections~\ref{low:A:s2} and~\ref{startB}.
On every admissible prefix they have conditional success probability
at least $p_0=1/2$ under the fresh law, including the ordinary tests.
The source estimate survives any installation satisfying
\eqref{low:C:6}. The resulting terminal frame obeys
\begin{equation}\label{low:C:4}
\viewport{W=RG\iota_{\mathcal P} P_{\mathcal P},\qquad W^*W=I,\qquad
 \|P_{\mathcal P}\|\lesssim_*\sqrt Y,\qquad \|W\|_{2\to4,c}\le C_* .}
\end{equation}
Here $R=[\sqrt{\beta y}]$ and $\|w\|_{4,c}^4=\sum_x|w_x|^4/c_x$.
The construction uses the lower bound $p_0$ individually, together
with the cardinalities in \eqref{low:A:2}. Its local assignment and
host comparison also apply to the path families of Section~\ref{startM}
with the cost threshold and estimates given there.

\subsection{Two installations and a common target}\label{low:C:s2}

At stage $j$ let $v$ be the scaled native endpoint increment minus the scaled
assigned primary increment on a shared cell $I$, with $v=0$ on private primary
cells. On a marked cell put
\[\viewport{h_x=v_x\mathbf1_{\{|v_x|\le K^{-.02}\beta_j\}},\qquad
    \beta_j=\beta(s_j).}\]
Write $w$ for the scaled assigned primary endpoint minus the scaled auxiliary
endpoint on the cell, including private cells. Use $E_{\delta'}^V(z)$ for the
signed installation from Section~\ref{co:sec},
\[\viewport{S(z)=V^{1/2}[z]V^{1/2},\qquad
  E_{\delta'}^V(z)=V^{-1/2}\big(S(z)\mathbf1_{[-\delta',\delta']}(S(z))\big)V^{-1/2}.}\]
Here $V=V_I$ is the metric of that cell, summing the incident primary metrics
for a shared primary operation and using a single metric on an auxiliary copy.
Let $\delta=D^{-b_c}$ with $b_c=.0002/32$. Superscripts on $E$ below are
implicit.

\begin{center}\small
\begin{adjustbox}{max width=\linewidth}
\begin{tabular}{@{}llll@{}}\toprule
Cell & Primary & Auxiliary & Target\\\midrule
Shared unmarked &$E_\delta(v)$&$E_{\delta/2}(w+v)$& Native\\
Shared marked &$[h]$&$E_{\delta/2}(w)+[h]$&Assigned primary plus $[h]$\\
Private &$0$&$E_{\delta/2}(w)$&Assigned primary\\\bottomrule
\end{tabular}
\end{adjustbox}\end{center}

For comparison of the two copies, the primary residual relative to this
target vanishes on marked cells. The native residual on those cells is $[v-h]$.
It is kept on the host for later restoration. The auxiliary residual on marked
cells relative to the common target is precisely $[w]-E_{\delta/2}(w)$. The
norms of $v$ on marked cells do not affect either rank comparison.

For any scaled diagonal $z$, \eqref{co:diag} and the trace argument preceding \eqref{co:legs} give
\begin{equation}\label{low:C:5}
\viewport{\operatorname{rank}([z]-E_{\delta'}(z))
   \le C(\delta')^{-2}\|z\|_2^2/\beta_j .}
\end{equation}
No action ceiling is used. For each incident copy $Z_I\preceq I$, so
$\|V_I\|\le C/\beta_j$ by $y\asymp1$ and bounded incidence. Hence
$\|V_I^{1/2}[h]V_I^{1/2}\|\le C K^{-.02}\le\delta/2$. All entries in both
installation columns therefore satisfy
\begin{equation}\label{low:C:6}
\viewport{\mathcal E_I=V_I^{-1/2}\Phi_I V_I^{-1/2},\qquad
 \Phi_I^\top=\Phi_I\ \text{real},\qquad \|\Phi_I\|\le\delta .}
\end{equation}
This is one installation in the incoming metric, including the sum on a marked
auxiliary cell. In particular no intermediate root or second set of jump
estimates is required.

From \eqref{co:legs} onward the proof of \eqref{co:active}, \eqref{co:passive}
and \eqref{co:weighted} uses only \eqref{low:C:6}, metric domination, the
incoming estimates, and the support of the blocks. The norm bound follows from
$V_I\succeq\beta_j^{-.265}M^{-o(1)}I$. The source factorization and the source
restriction at \eqref{co:sourceout} are unchanged. The optional bound in terms
of the total displacement in Section~\ref{co:sec} is unnecessary for these
conclusions. Each proposal includes the ordinary $M^{-.4}$ maximum bound on its
own physical increments. These bounds and the installed operator bounds summed
over $O_*(\Lambda)$ stages keep every comparison Hamiltonian bounded by
$M^{o(1)}$, with range $O(\ell_s)$, regardless of the residual size. Thus
Sections~\ref{cl:sec}--\ref{co:sec} permit every primary history to be run
without a global stopping rule on cost. The same argument applies to each
auxiliary history under the specified single-list input. This point is
important for locality. The budget event in Section~\ref{low:C:s1} is tested
only after assignment.

\subsection{Local assignment with a prescribed rejection probability}\label{low:C:s3}

Set $D_{\rm rej}=2D_1+30$ and $H_{\rm rej}=2^{19}(D_{\rm rej}+4)\Lambda$.
Require conditional failure at most $e^{-H_{\rm rej}}/2$ on the ordinary fresh
primary test. Proposition~\ref{cl:out} and Proposition~\ref{wa:prop} give this
by using a sufficiently large fixed failure power on a polynomial
square. In particular the first-moment bound on $Z_h$ in Section~\ref{wa:sec}
is sufficient. The power is chosen before fixing the proposal constants and
stage length, as allowed there. The low terminal bounds can still be fixed
before the tile exponent and these powers. All conditional probability
statements in this section concern one prescribed history in the fresh product
law.

Use all lists on the square from the beginning. For each auxiliary copy project
its successful fresh submeasure to the standardized endpoint coordinates of the
entire square, obtaining $\sigma_{\mathcal P}$ of mass at least $p_0$.
The standardization divides a scaled increment by
$\sqrt{\beta_{j-1}-\beta_j}$, so this submeasure is dominated by
standard Gaussian measure. Set
\[\viewport{b_{j,\mathcal P}(z)=(1+\operatorname{dist}(z,\operatorname{supp}\sigma_{\mathcal P}))^2,
 \qquad F_{j,\mathcal P}=\sum_{i\le j} b_{i,\mathcal P}(Z_i)}\]
where $Z_i$ is the assigned standardized primary endpoint. Writing $\gamma_0$
for standard Gaussian measure in the relevant dimension, Gaussian concentration
as in \eqref{as:dist} gives $\mathbb E_{\gamma_0}e^{c_0 b_{j,\mathcal P}}\le
C_0$ on a fresh full endpoint, with constants depending at most on $p_0$.
Indeed the distance is 1-Lipschitz and vanishes on Gaussian mass at least
$p_0$, giving mean at most $\sqrt{2\log(1/p_0)}$. Use the single test
\[\viewport{\Psi_j(z)=\sum_{l:\mathcal D_l\ne\varnothing}
 \frac{1}{|\mathcal D_l|}\sum_{\mathcal P\in\mathcal D_l}
        e^{c_0(F_{j-1,\mathcal P}+b_{j,\mathcal P}(z))}
 \ \le\ C_2\Psi_{j-1}(Z_{j-1}),\qquad C_2=2C_0e^{H_{\rm rej}}.}\]
Start with $F_{-1,\mathcal P}=0$ and $\Psi_{-1}$ equal to the number of
nonempty levels. Since the fresh expectation of $\Psi_j$ is bounded
by $C_0$ times the preceding value, Markov's inequality gives extra
failure probability at most $e^{-H_{\rm rej}}/2$. On success
a single summand gives
\begin{equation}\label{low:C:7}
\viewport{c_0 F_{j,\mathcal P}\le\log|\mathcal D_l|+\log\Psi_{-1}+(j+1)\log C_2
       \le C_*\big((n_l+1)\Lambda+\Lambda^2\big)
       \le C_*'(n_l+1)\Lambda .}
\end{equation}
The $\Lambda^2$ term comes from the prescribed rejection probability.
For the transition paths one may instead fix $H_{\rm rej}$ with
$9e^{-H_{\rm rej}/2^{19}}<1/2$. Then $\log C_2=O_*(1)$ and the
first inequality in \eqref{low:C:7} gives a cost
$O_*(\log|\mathcal D_l|+\Lambda)$, with the same individual
auxiliary success probability. Section~\ref{startM} obtains its
static cost estimate by charging only the large displacements.

Use independent input streams indexed by stage, fine tile or primary square,
variable type and retry index. Reuse the same streams in every mask scenario,
including the auxiliary retries indexed also by list. At each stage assign all
native endpoint vectors first, then shared Brownian bridges, then private path
groups. A primary test uses at most $9+9+1=19$ variables and a variable enters
at most nine tests. Color the fine tile grid deterministically with at most 25
colors by greedy coloring of its distance-two graph, which has degree at most
24 even across periodic seams. Use a fixed color order within each type. No
test meets two variables of one color and type. Within a color the assignments
can be simultaneous or in an arbitrary fixed order.

For each incident test with $i$ of its variables assigned, require that its
conditional failure under fresh product integration over the rest is at most
$e^{-H_{\rm rej}/2^i}$. The preassignment bound holds at $i=0$. For the next
variable, Markov's inequality and intersection over incident tests exclude a
set of mass at most $9e^{-H_{\rm rej}/2^{19}}$. In the central
construction this is at most $M^{-D_{\rm rej}}$, and in the
transition construction it is below $1/2$. Call the
acceptable set $\mathcal A$. Keep the native draw if acceptable. For a rejected
endpoint $X$ take the first independent retry in $\mathcal A\cap B(X,r)$, with
$r$ the smallest positive integer giving positive Gaussian mass. For a bridge
or private group take the first acceptable retry. The bridge replacement leaves
endpoints unchanged. At the end every failure indicator is strictly below one.
These are integration tests on the unconditioned fresh laws. They do not assume
the remaining variables will actually be assigned with those laws.

For each list retry fresh independent auxiliary paths until the proposal
succeeds with endpoint $Z_{j,\mathcal P}$ satisfying $\|Z_{j,\mathcal
P}-Z_j\|^2\le b_{j,\mathcal P}(Z_j)$. The extra unit in the radius ensures
positive probability. Install the blocks of Section~\ref{low:C:s2} after
selecting all proposals. All acceptance sets are measurable by integration over
standard Borel spaces, with distance to a support tested by positive mass of
rational-radius open balls. Use common deterministic tie rules and local
versions of the single-list tests. At fixed parameters there are finitely many
scenarios, stages, positions and lists, so all retries terminate jointly almost
surely. Throughout this construction no data from later native increments are
used.

\subsection{Local dependence and the static exponential estimate}\label{low:C:s4}

The distance-two coloring has a second purpose. Each assigned variable depends
on the previously fixed variables of incident tests in this stage and on their
initial histories, besides its own stream. The incident centers are at most one
fine tile away, and any other variable of the same test is at distance at most
two from the variable being assigned. There is no dependence on an earlier
variable of the same color and type. By induction over at most $3\cdot25$
rounds the radius of dependence grows by at most $150+O(1)$ fine tiles within
one stage. Forming the auxiliary tests and selecting auxiliary retries are
local to their primary square. A shared installation sums the metrics of the
incident primaries, adding at most two more fine tiles to the radius. The
updated histories, including the new auxiliary fields and certificates, can
then be computed separately within their squares. For instance 200 fine tiles
per full stage suffice. Global budgets, global maxima or a host root are never
computed in this recursion. Thus the dependence on the mask through all stages
is contained in a deterministic neighborhood of radius $200(n+1)=O_*(\Lambda)$
in fine tile indices.

For sufficiently large $M$ this radius is less than $m_{\rm tile}$. At any
single position the outputs over all masks therefore depend on at most nine
mask bits. For a fine tile $a\subset A$ and stage $j$ let $X_{j,a}$ be the
standardized native endpoint and $\widetilde X_{j,a}^{\mathcal M}$ its assigned
value for that mask. Put
\begin{equation}\label{low:C:8}
\viewport{b_{j,a}^{\mathcal M}=\|X_{j,a}-\widetilde X_{j,a}^{\mathcal M}\|_2^2,
 \qquad b^*_{j,a}=\max_{\mathcal M} b_{j,a}^{\mathcal M},\qquad
 B_A=\sum_{a\subset A}\sum_{j=0}^n b^*_{j,a}.}
\end{equation}
The maximum is over at most $2^9$ values, obtained by completing each local
mask with zeros elsewhere. Costs are maximized before summing, so the same
bound applies even if different positions attain the maximum for incompatible
masks. An inactive supertile has every shared endpoint unchanged in every mask.
Its bridge or private group can have been retried.

For the central construction, at a single position condition on
the full past of all scenarios in the common
deterministic variable order. Reveal the input streams only when their variable
is assigned, including all its retries at that point. The current native
endpoint and retries remain independent and fresh. All current acceptable sets
are already determined. For one fixed local scenario the current rejection
probability is at most $M^{-D_{\rm rej}}$, and
\[\viewport{\mathbb E\big[e^{c_{\rm G} b_{j,a}^{\mathcal M}}\mid\mathcal F_-\big]\le C_{\rm G} .}\]
Indeed $r\le1+\operatorname{dist}(X,\operatorname{supp}(\gamma_0|_{\mathcal
A}))$ and $\gamma_0(\mathcal A)\ge1/2$. Gaussian concentration gives numerical
$c_{\rm G},C_{\rm G}$. This is a conditional statement using the whole
simultaneous past, even though the local scenario's data alone determine its
acceptance set. With $a_1=c_{\rm G}/2$, Cauchy--Schwarz and the bounded count
of local masks give
\begin{equation}\label{low:C:9}
\viewport{\begin{aligned}
 \mathbb E[e^{a_1 b^*_{j,a}}\mathbf1_{\{b^*_{j,a}>0\}}\mid\mathcal F_-]
      &\le 2^9\sqrt{C_{\rm G}} M^{-D_{\rm rej}/2}=:\epsilon_M,\\
 \mathbb E[e^{a_1 b^*_{j,a}}\mid\mathcal F_-]&\le1+\epsilon_M .
 \end{aligned}}
\end{equation}
There are at most $N_*=4m_{\rm tile}^2(n+1)=O_*(\Lambda^5)$ endpoint positions
per supertile. On the event in \eqref{low:C:1} choose one position with
positive cost in each supertile of $S$. For a specified tuple of positions
iterate \eqref{low:C:9} backwards, using the first estimate at those positions
and the second at all other charged positions. All uncharged variables
integrate out in the same order. Summing over witness tuples gives
\[\viewport{\mathbb E[e^{a_1B(S)}\mathbf1_{\{B_A>0,\ A\in S\}}]
       \le \big(N_*\epsilon_M (1+\epsilon_M)^{N_*}\big)^{|S|}
       \le M^{-D_1|S|}.}\]
This proves \eqref{low:C:1}. It also gives
$\mathbb P(B(S)\ge u,\ B_A>0\ \forall A\in S)\le e^{-a_1u}M^{-D_1|S|}$
by Markov's inequality. In particular a graph built from the active supertiles
and fixed weights \eqref{low:C:8} does not require any further union over
masks. An edge rule joining every pair at supertile distance at most five puts
all active neighbors used in $B_{\rm u}$ into the same initial component as its
active root. For a root within distance one of such a component its active
distance-one neighbors also belong to that component. This uses the original
active set, including tiles with no residual under the selected mask.

\subsection{Residual estimates and the host}\label{low:C:s5}

The physical increments have variance $(\beta_{j-1}-\beta_j)/Y^2$. Therefore on a shared fine tile,
\begin{equation}\label{low:C:10}
\viewport{\frac{\|v\|_2^2}{\beta_j}
      =(e^{s_j-s_{j-1}}-1)b^{\mathcal M}_{j,a}
      \le D^{b_{\rm j}} b^*_{j,a},\qquad b_{\rm j}=.0001/32 .}
\end{equation}
The first multiplier is $D^d-1$ and the later multipliers are bounded by a
fixed constant. On marked cells sum $|v_x-h_x|\le K^{.02}|v_x|^2/\beta_j$ to
prove \eqref{low:C:2}. On unmarked cells sum \eqref{low:C:5} and
\eqref{low:C:10}. The power is $2b_c+b_{\rm j}=.0005/32=.000015625$, where
$b_c=.0002/32$. Thus one can use $D^{.000016}$, and in particular $D^{.00005}$,
after absorbing fixed constants. The identity for the full matrix follows by
summing the target discrepancies at all stages. There is no change to the
native trajectory.

On $\max_A B_A\le a_{\rm cap}K$ the action bound on each shared cell is at most
$a_{\rm cap}KD^{.0001/32}\le M^{1.001}$ for large $M$. Its displacement has
Euclidean norm at most $\sqrt{\beta_j M^{1.001}}$. The installation norm from
\eqref{low:C:6}, cell sides at most $M^{32}$, Cauchy--Schwarz on each row and
one cell per site per stage give the asserted $M^{100}$ bounds.
For an auxiliary copy, the squared standardized cost to the common
targets is at most twice $F_{n,\mathcal P}$ plus twice the total cost
of the touched tiles, since clipping decreases the Euclidean norm of
the marked discrepancy. By \eqref{low:C:7} and the budget this is
$O_*(K)$ on a comparison square. For a physical increment of variance
$v_j$ we have $Y^2v_j\le Y/K$, so a scaled discrepancy of this cost
has norm $O_*(\sqrt Y)$. The deterministic jump argument itself
requires only \eqref{low:C:6}.

The host reference consists of the assigned shared increments and the common
installations. Every primary window agrees exactly with it on the shared
submatrix. For each scenario apply the deterministic part of
Section~\ref{as:sec} from \eqref{as:local} through \eqref{as:clip}, with
$Z=M^{100}$, $Z^{40}\ll N_{\rm tile}$, and the ordinary terminal estimates on
the primary squares. Its proof uses precisely the range and row bounds above,
the common scalar $\nu=m/Y+o(1)$, $y=1+o(1)$, the analytic norm $o(1)$, the
moment and mixed tests and the spatial comparison. The lower form comparison
uses clipping on bounded cell neighborhoods. It never charges the volume for a
local entry error. The fixed-point iteration and local comparisons are
deterministic in those data, so the resulting conclusions and all prescribed
fixed orders hold jointly for all masks on this budget event. A mask chosen
from the static data does not change the marginal law of the native past or the
independence of its future.

For the additional passive diagonal estimate, use the actual terminal root in each domain and put
\[\viewport{G_\mu=(\mathcal H-\beta[\Re\nu+i\mu y])^{-1},\qquad
   C_\mu=R G_\mu R=(C^{-1}-i(\mu-1)I)^{-1},\qquad N_\mu=\Im C_\mu .}\]
For $1\le\mu\le K^{80}$ the estimate \eqref{as:local} for $G_\mu$ is uniform,
since the absorption has only increased and diagonal conjugation does not
change the extra diagonal. In \eqref{as:overlap} the difference of the fields
on a common interior neighborhood costs at most $1+\mu$ times the old
negligible supremum error. This is still smaller than any inverse polynomial.
Outside this neighborhood the exponential tails at rate $Z^{-8}$ absorb that
factor, summing by lattice distance. Thus for each site $x$ the diagonal of
$G_\mu$ agrees with that of its primary copy up to a negligible error,
uniformly over the stated widths. The primary bound $(N_\mu)_{xx}\le C K c_x$
implies the same bound on the host. For larger $\mu$, $\|N_\mu\|\le1/\mu$ and
$\beta(s_w)=M^{-61+o(1)}$, so the bound persists. Summing the dyadic formula
\eqref{co:dyad} at power one gives
\begin{equation}\label{low:C:11}
\viewport{(|RGR|)_{xx}\lesssim
     \sum_{\mu=1,2,4,\ldots}(N_\mu)_{xx}
     \lesssim (\log K)\beta(s_w)y_x^2+K^{-80}
     \lesssim (\log K)\beta(s_w)y_x .}
\end{equation}
This supplies the warm diagonal estimate for Section~\ref{startG}.

\subsection{Transfer of a list}\label{low:C:s6}

Use primes on the primary copy and no primes on the auxiliary copy. The
target table implies that $\mathcal H'-\mathcal H$ is the difference of the
residual sums relative to the common targets. On marked shared cells the
auxiliary residual charges only $w$. On private cells it also charges only $w$.
On the other cells use $\|w+v\|_2^2\le2\|w\|_2^2+2\|v\|_2^2$. At each stage
$\|w\|_2^2/\beta_j$ on the entire square is at most $D^{b_{\rm j}}b_{j,\mathcal
P}(Z_j)$. Using \eqref{low:C:5}, \eqref{low:C:7} and \eqref{low:C:10} therefore
yields
\begin{equation}\label{low:C:12}
\viewport{\begin{aligned}
 r_{\mathcal P}=\operatorname{rank}(\mathcal H'-\mathcal H)
   &\le C D^{2b_c+b_{\rm j}}\big(3 B_{\rm u}(A;\mathcal M)+2 F_{n,\mathcal P}\big)\\
   &\le C_* D^{.000016}\big(B_{\rm u}(A;\mathcal M)+(n_l+1)\Lambda\big).
 \end{aligned}}
\end{equation}
This bound also holds for a list rooted in an inactive supertile. One can
replace $B_{\rm u}$ by the sum of the primitive bounds \eqref{low:C:8} over the
actual unmarked fine tiles in that primary window.

On the real coefficient space in \eqref{low:C:4} intersect with
$\ker((\mathcal H'-\mathcal H)G\iota_{\mathcal P} P_{\mathcal P})$. Splitting
real and imaginary parts costs at most $2r_{\mathcal P}$ dimensions. Compose
the source with a real isometric inclusion of the retained space. On this space
the resolvent identity gives exactly
\begin{equation}\label{low:C:13}
\viewport{W'=R'G'\iota_{\mathcal P} P_{\mathcal P}
       =[\sqrt{y'/y}]W+C'\left[(\nu'-\nu)/\sqrt{yy'}\right]W .}
\end{equation}
The input fields are uniformly close to the same scalar and $y,y'=1+o(1)$.
Hence $W'-W=o(1)$ in operator norm to counting $2$. For the fourth norm the
first term is an isometry from the old weighted fourth norm to the new one,
since $c'/c=(y'/y)^2$. The second term is $o(1)$ in $2\to4,c'$ by the terminal
mixed bound and
\[\viewport{\|C'\|_{2\to4,c'}^2=\|C'(C')^*\|_{4/3,c'\to4,c'}
                    =\|\Im C'\|_{4/3,c'\to4,c'}\lesssim 1 .}\]
The last estimate uses both orientations, or complex conjugation and symmetry.
The new Gram is real by Ward and equals $I+o(1)$. Multiplication by its
positive inverse square root preserves the estimates and changes the source
norm by a factor $1+o(1)$.

For the transfer to the host use the bound on $\|P_{\mathcal P}\|$ in \eqref{low:C:4}.
Each primary column and its host counterpart agree with negligible error inside
the window, with negligible exterior tails by \eqref{as:local}. Compare on this
common interior and extend the two exteriors separately by zero. The
square-root weights and the weighted fourth norm conversions cost at most fixed
polynomial factors. Thus for a polynomial list length and polynomial source
norm the weighted fourth norm and Gram estimates transfer with negligible
errors before a last real whitening. The procedure is uniform in all lists and
masks. In particular a bound $\|P_{\mathcal P}\|\lesssim\sqrt Y$ persists. On the central
lists
$d_{\mathcal P}\ge(1-1/300)k$ by Section~\ref{startB}, and
\eqref{low:C:3} leaves at least $(1-1/200)k$ real directions
for all sufficiently large $M$. Taking the range of the final real
source in list coordinates gives the space $W_{\mathcal P}$ used
in Section~\ref{low:A:s4}. All choices can be made simultaneously
at the warm endpoint.

\section{Two support cutoffs for the short paths}\label{startM}

We prepare the paths for the inverse tests of Section~\ref{startK}.
Two costs enter at different stages. On each fine tile of small stage cost
we install the primary discrepancy exactly. This gives a lower bound on the cost of each active
supertile. For the larger discrepancies encountered on an eligible path
we need a bound on the rank per unit cost. We obtain both estimates by
testing the same proposals with two different lower cutoffs on the mass
of a set.

\subsection{The warm estimates on the host}\label{low:M:s1}

Fix $q=10^{-4}$, $D=M^q$, $\Lambda=\log M$ and a deterministic energy
$\tfrac12 D^{-.003}\le |u|\le 4-\kappa/2$. Use either volume
parameter $P$ in Proposition~\ref{prop:sharp}. In \eqref{intro:units} take
\[
 \mathfrak m^{-1}=M^{-1}+\eta_f,\qquad
 Y=\Im m,\quad K=\mathfrak m/Y,\quad t=s-\log Y,\quad
 \beta=K^{-1}e^{-t},\quad \ell^2=K/\beta .
\]
Here $m$ is the free root at $u$ on the polynomial comparison square.
By Section~\ref{rg:free},
$c_\kappa\le Y\lesssim\Lambda$ and $M/\Lambda\lesssim K\lesssim M$.
All tests before $s_w$ use elapsed time. The later evolution
starts at translated time $i_w=60\Lambda-\log Y$.
On the host of volume $V$ we use $p=1+\log V\le c_{\rm vol}K$,
with $c_{\rm vol}$ sufficiently small. Use the windows, private sites
and supertiles of Section~\ref{startC}. A fine tile has side
$N_{\rm tile}$ or $N_{\rm tile}+1$ in each coordinate, where
$N_{\rm tile}\sim M^{B_0}$ and $B_0=30C_1>250\cdot100$.
A supertile contains between $\lceil\Lambda^2\rceil$ and
$2\lceil\Lambda^2\rceil$ fine tiles along each axis. A mask
$\mathcal M$ specifies which supertiles are marked.

For fixed $C_1,c_{\rm path}>0$ and $R_*>1$ put
\begin{equation}\label{low:M:1}
 \begin{gathered}
 T_l=C_1\Lambda R_*^{l-1},\qquad H=\min\{l:T_l\ge MD^{-.04}\},\\
 k_l=\lfloor c_{\rm path}T_l\rfloor,\quad U_l=D^{.00012}k_l
       \quad(1\le l\le H),\\
 k_*=\lfloor MD^{-.05}\rfloor,\quad U_*=MD^{-1.2}.
 \end{gathered}
\end{equation}
Include every path $\pi$ of $k_l$ or $k_*$ sites, from every root,
with successive steps in $\{(1,0),(2,0),(1,1),(1,-1)\}$ up to a
common horizontal reflection. We call the paths of length $k_*$
terminal paths. Their source spaces will be used at several test times.

\begin{proposition}\label{low:M:warm}
On an enlargement of the history through $s_w=60\Lambda$ there are
nonnegative supertile costs $B_A$, fixed before the mask is chosen.
Each $B_A$ is zero or greater than $H_{\rm act}=M^{.00014}=D^{1.4}$.
For absolute $a_*,a_1>0$ and every deterministic set $S$ of supertiles,
\begin{equation}\label{low:M:2}
 \mathbb E\!\left[e^{a_*B(S)}
       \mathbf1_{\{B_A>0\ \forall A\in S\}}\right]
     \le e^{-a_1H_{\rm act}|S|},\qquad B(S)=\sum_{A\in S}B_A .
\end{equation}
Fix $a_{\rm cap}>0$. The event $\max_A B_A\le a_{\rm cap}K$ has exceptional probability
at most $V\exp(-a_*a_{\rm cap}K-a_1H_{\rm act})$. On this event the following
conclusions hold simultaneously for every mask.

\begin{enumerate}
\item The scaled native matrix minus the reference is a sum of
residuals on individual cells. Inactive supertiles have zero residual.
On a set $S$ of marked supertiles the sum of the absolute values of the
diagonal residuals, counting stages separately, is at most
$K^{.02}D^{.0001/32}B(S)$. On a set $S$ of unmarked supertiles the
sum of individual ranks is at most $D^{.000016}B(S)$. It is at most
$D^{-.00018}B(S)$ if each charged squared standardized discrepancy is
at most $MD^{-.0105}$, in particular if $B(S)\le MD^{-.0105}$.

\item The reference on the host has a positive root satisfying
$\|\nu-m/Y\|_\infty+\|Q\|=o(1)$, \eqref{as:spatial},
\eqref{as:form} and the passive estimate \eqref{low:M:10} below.
The range and absolute row sums stay below $M^{100}$ under arbitrary
partial restoration of the residual blocks.

\item At a root in supertile $A$ let
\[
 B_{\rm u}(A;\mathcal M)=
 \sum_{\substack{\operatorname{dist}_{\rm grid}(A,A')\le1\\
                  A'\notin\mathcal M}} B_{A'} .
\]
For a path $\pi$ of length $k=k_l$ assume $B_{\rm u}\le U_l$,
and for $k=k_*$ assume $B_{\rm u}\le U_*$. There is a real
$k$-by-$d_\pi$ matrix $P_\pi$ with $d_\pi\ge d_1 k$ for a fixed
$d_1>0$ such that
\begin{equation}\label{low:M:3}
 W=RG\iota_\pi P_\pi,\qquad W^*W=I,\qquad
 \|P_\pi\|\le C_*\sqrt Y,\qquad \|W\|_{2\to4,c}\le C_* .
\end{equation}
Here $\iota_\pi$ is coordinate inclusion. Thus the Gram of
$RG\iota_\pi$ on $\operatorname{ran}P_\pi$ has lower bound $c_*/Y$.
It suffices to use the contributions in \eqref{low:M:8} from the
unmarked fine tiles of the actual primary window.
\end{enumerate}
The native law is unchanged and later native increments are independent
of the enlarged history through $s_w$.
\end{proposition}

We prove the proposition in the remainder of this section. The
exceptional probability follows from \eqref{low:M:2} for singletons
and is below any prescribed fixed inverse power of $V$ for sufficiently
small $c_{\rm vol}$.

\subsection{Two simultaneous families of support estimates}\label{low:M:s2}

On polynomial squares set $s_{-1}=0$, $s_0=d\log D$ and $s_n=s_w$,
with the remaining stage lengths in $[L_0,2L_0]$. Use the exponents
of Section~\ref{sec:regrade} on base $D$,
\[
 \begin{gathered}
 d=10^{-10},\qquad a=10^{-8}/32,\qquad
 b_j=.0001/32,\qquad b_f=.00005/32,\\
 b_c=.0002/32,\qquad b_s=.00009/32,\qquad \kappa_{\rm w}=10^{-7}/32 .
 \end{gathered}
\]
The join exponent $b_j$ is constant. The signed cutoff is
$\delta=D^{-b_c}$. The correction $\eta_f$ of \eqref{sharp:reserve} to the variance
is smaller than every fixed inverse power of $M$.

By Sections~\ref{rg:free} and~\ref{rg:clean} the initial fourth
bound is $O_*(\Lambda^2 D^{.003})=o(D^{.0031})$. Through $s_0$
we use $J\le D^{.0032}e^{7s}\le D^{.0033}$, and at $s_0$ the
mixed bounds $M^{.334},M^{.445}$ of \eqref{ts:width}.
Both $e^{s_0/4}/Y$ and $D^{d/2}/\sqrt Y$ tend to infinity.
In \eqref{tw:caps} the allowances become
\[
 A_s=M^{.23}e^{-(s-s_0)/100}+D^a,\qquad
 B_\flat=B_*+D^{-b_j}A_s^4,\qquad
 B=B_\flat+M^{.93}e^{-(s-s_0)/4}.
\]
The column and jump tests use $B_\flat$, with
$B_\flat/A_s^4\le B_*D^{-4a}+D^{-b_j}=o(1)$. The crude bounds
$B/K\le M^{-.069}$ and
$\|C\|_{\rm mix}+\sup_\omega\|N_\omega\|_{\rm mix}\le M^{.461}$
follow from Section~\ref{rg:joins}. Here
$C_\omega=(C^{-1}-\mathrm i(\omega-1)I)^{-1}$ and
$N_\omega=\Im C_\omega$. The margins used there are
\[
 4a<b_j,\quad 2a+b_f<b_j,\quad 90\kappa_{\rm w}+4d<b_c-b_j,\quad
 a<\kappa_{\rm w},\quad 7d/10000<\min(d/100,b_f).
\]
The sampling bounds use $K/U^2\ge M^{.079}$ and
$D^{-d/10^6}(1+\Lambda)^5=o(1)$. Choose the finite powers for the
analytic row and smoothing, the spatial interpolation and $L_0$ as in
Sections~\ref{rg:joins} and~\ref{rg:spatial}. The recovery times
$30\Lambda,31\Lambda$ and all later recovery powers stay on base $M$.

For each $\Xi\in\{M,D\}$ put
\[
 \rho_{\Xi}(h)=\min(1,\max(\Xi^{.0035}h,\Xi^{-.003})),\qquad
 \theta=.14,\quad \sigma=.07,\quad b_{\rm wid}=.08 .
\]
For a set $S$ on the comparison square write $h=c(S)$ and
\[
 \Gamma_c(W)_{xz}=\frac{|W_{xz}|^2}{K\sqrt{c_xc_z}},\qquad
 \mathcal N_S(W)^2=\|1_S\Gamma_c(W)1_S\|,\qquad
 X_1(S)=\|\Gamma_c(C)1_S\|.
\]
Impose \eqref{tr:caps} with each $\rho_{\Xi}$ on the same proposals.
The three quantities are $X_1(S)$, $\mathcal N_S(C)^2$ and
$\mathcal N_S(C_\omega)^2$ at positive extra widths. We check the
steps of Section~\ref{tr:sec} that involve the two floors.

At the first incoming endpoint $J_0\le D^{.0033}\le \Xi^{.0033}$
gives $X_1(S)\le\min(1,\sqrt{J_0h})\le\rho_{\Xi}(h)^{1/2}$.
The interpolation from \eqref{tr:width} uses
$(1-b_{\rm wid})/6>\theta$. It suffices to test widths through
$\Xi^{.002}$, since $.002(1-b_{\rm wid})>.003\theta$.
Use a common stop, grid and matrix primitive through $M^{.002}$.
The column estimate in the proof of \eqref{tr:drift} costs at most
$C_*M^{.467}$ and $M^{.467+.461}/K\lesssim\Lambda M^{-.072}$.
Thus the bracket bound $M^{-.067}$ and tolerance $M^{-.01}$ still
give a tail bounded by a polynomial times $\exp(-c_*M^{.047})$.
The operator test has no set index.

Each allowance in its tested range is at least $M^{-.00058}$.
The unrestricted drift error at width one is
$O_*((1+\Lambda)M^{-.069/2})$. In \eqref{tr:insert} the additional
$O_*(\omega^{-1/2})$ multiplies the compressed allowance. For large
initial width it is absorbed directly, and for bounded initial width
we use \eqref{tr:width}, fixing the third constant last.
For the first convolution the Ward transition satisfies
$\|\mathcal P f\|_{L^2(c)}\le C_*\|f\|_{L^1(c)}+
\|f\|_{L^2(c)}/8$ since $D^{-d/10000}=o(1)$. When
$\rho_{\Xi}(h)<1$, $\sqrt h\le \Xi^{-.00175}\rho_{\Xi}(h)^\sigma$.
The time ratios in \eqref{tr:ratios} and compression to the union of
input and output sets in \eqref{tr:square} thus give the same endpoint
ratio $.55$ for both families.

At a correction the positive majorant in the proof of
\eqref{tr:sets} is summed against
$\rho_{\Xi}(h)^{\theta/2}\omega^{-b_{\rm wid}/2}$ for each family.
By \eqref{tr:sand} the factor $O_*(D^{5\kappa_{\rm w}-b_j})=o(1)$ in the
resolvent difference multiplies the corresponding support seminorms.
Also $\rho_{\Xi}(c^+(S))/\rho_{\Xi}(c(S))=1+O(D^{-b_j})$.
This multiplicative error permits both families to restart even at
the smaller floor $M^{-.003}$.

For $Z_I=(\pi_I |C|^{.98}\pi_I^*)^{3/4}$, the dyadic sum of
\eqref{co:dyad} uses $.02-b_{\rm wid}/2=-.02$ and the diagonal
estimate uses $.98\cdot1.05>1$. Splitting at
$\rho_{\Xi}(h)^{\theta/.95}$ as in \eqref{tr:compress} gives
\begin{equation}\label{low:M:4}
 \mathcal N_S(Z_I)^2\le C_* \rho_{\Xi}(h)^{\gamma_*},\qquad
 \gamma_*=\frac{.45}{.95}\theta=\frac{63}{950},\qquad
 S\subset I,\quad \Xi\in\{M,D\}.
\end{equation}
The additional rejection probability is smaller than every fixed
inverse power of $M$.

\subsection{Exact installation and the rank estimate}\label{low:M:s3}

Put $\beta_j=\beta(s_j)$ and $\sigma_j^2=\beta_{j-1}-\beta_j$.
For a discrepancy $z$ in scaled units put
\[
 b(z)=\|z\|_2^2/\sigma_j^2,\qquad
 \mathcal A(z)=\|z\|_2^2/\beta_j
       =(e^{s_j-s_{j-1}}-1)b(z)\le D^{b_j}b(z).
\]
The first multiplier is $D^d-1$, and the others are at most
$e^{2L_0}$. In the metric of Section~\ref{low:C:s2} let
\[
 S_I(z)=V_I^{1/2}[z]V_I^{1/2},\qquad
 E_{\delta'}(z)=V_I^{-1/2}
     S_I(z)\mathbf1_{[-\delta',\delta']}(S_I(z))V_I^{-1/2}.
\]
For $\delta'$ a fixed positive fraction of $\delta$ we obtain
\begin{equation}\label{low:M:5}
 \#\{|\lambda(S_I(z))|>\delta'\}
 \le C_* \delta^{-2}\mathcal A(z)\,
 \rho_{\Xi}\!\left(C_*\delta^{-2}\mathcal A(z)/K\right)^{\gamma_*}.
\end{equation}
Indeed, dominate each sign by the positive discrepancy and apply
the min--max argument following \eqref{tr:compress} to the $n_0\le9$
incident copies. In each copy truncate $f=|z|/(\beta_j y)$ below
$\delta'/(2n_0)$. The discarded multiplier between the two factors
$Z_I^{1/2}$ has norm at most this threshold. Since
$\sum_x c_x f_x^2=\mathcal A(z)/K$, the remaining support has mass
at most $C_*\delta^{-2}\mathcal A(z)/K$. Its squared
Hilbert--Schmidt cost is at most $\mathcal A(z)\mathcal N_S(Z_I)^2$.
Now use \eqref{low:M:4} and sum over both signs and the copies.

If $b(z)\le10H_{\rm act}$, choose $\Xi=M$. The argument of $\rho_M$
times $M^{.0035}$ is at most
\[
 C_*\Lambda M^{-1+.0035+.00014+q(2b_c+b_j)}=o(M^{-.003}).
\]
At $\delta'=\delta/4$ the count is bounded by
$C_*M^{.00014+q(2b_c+b_j)-.003\gamma_*}=o(1)$, since
$.003\gamma_*=.00019894736\ldots$ and
$q(2b_c+b_j)=.0000000015625$. Integrality gives
$\|S_I(z)\|\le\delta/4$, hence exact installation even at cutoff
$\delta/2$.

If $b(z)\le MD^{-.0105}$, choose $\Xi=D$. The corresponding mass
bound after multiplication by $D^{.0035}$ is
$C_*\Lambda D^{.0035-.0105+2b_c+b_j}
=C_*\Lambda D^{-.006984375}=o(D^{-.003})$.
At either cutoff $\delta'=\delta,\delta/2$ we obtain
\begin{equation}\label{low:M:6}
 \operatorname{rank}([z]-E_{\delta'}(z))
 \le C_* D^{-.003\gamma_*+2b_c+b_j}b(z)
 \le D^{-.00018}b(z).
\end{equation}
The saving before absorbing constants is $.00018332236\ldots$.
For unrestricted $b(z)$ the trace estimate \eqref{co:rank} gives
at most $C_*D^{2b_c+b_j}\le D^{.000016}$ per unit cost.
The estimates hold for all signed discrepancies, including restrictions
to individual cells, subject to the respective cost bounds.

\paragraph{Why the rank estimate needs a separate argument at zero.}
The uniform statement \eqref{low:M:6} would fail at $u=0$ even
after the first interval of unmodified evolution. We give the
calculation to explain the use of characteristic lists. Work on a
single polynomial comparison square just before the first change,
at $s_0=d\log D$. Write $\beta=\beta(s_0)$,
$w=\beta/Y=\gamma Y D^{-d}$ and $H=A+[B]$ in physical units,
where the independent centered Gaussian entries of $B$ have variance
at most $2/M$. By \eqref{cl:comparison}, with high probability
$\|\nu\|_\infty\lesssim1$ and $y\asymp1$. Hence
\[
 G=Y^{-1}F,\qquad F=(H-w[\nu])^{-1}.
\]

Put $\zeta=D^d/M$, $n=\lfloor\zeta^{-1}\rfloor$. A cell $I$ as
in Section~\ref{as:sec} contains a diagonal segment $S$ of $n$
sites since $n=o(\ell_{s_0})$. On that segment take the unit vector
$f_j=(-1)^j\sqrt{2/(n+1)}\sin(\pi j/(n+1))$, $1\le j\le n$.
The action of $A$ takes adjacent sums on the two neighboring
diagonals, so $\|Af\|\lesssim\zeta$.

We claim $\|(H-\ii\zeta)^{-1}f\|\gtrsim\zeta^{-1}$ with high
probability. Put $T=|A-\ii\zeta|^{-1}$. The density calculation
following \eqref{fr:exp} gives $T_{xx}\lesssim\Lambda^2$ by integrating
$(v^2+\zeta^2)^{-1/2}$, with grid error $O(L^{-1}\zeta^{-2})$.
The Gaussian matrix $X=T^{1/2}[B]T^{1/2}$ satisfies
\[
 \|\E X^2\|\le 2\max_x T_{xx}\|T\|/M\lesssim\Lambda^2D^{-d},
 \qquad \|X\|=o(1)
\]
with the last bound holding with high probability. Indeed, writing
$X=\sum g_i A_i$ for independent standard Gaussians, integration
by parts gives
$\E\tr X^{2p}\le(2p-1)\|\sum A_i^2\|\E\tr X^{2p-2}$.
In an eigenbasis of $X$ each trace
$\tr A_i X^k A_i X^{2p-2-k}$ is bounded by
$\tr A_i^2 X^{2p-2}$ by weighted arithmetic--geometric mean and
symmetry. Iterate with $p=\lceil\Lambda\rceil$ and use the polynomial
dimension. For instance, the probability of $\|X\|>D^{-d/4}$
is at most $L^2(C\Lambda^3 D^{-d/2})^{\lceil\Lambda\rceil}$.
Since $T^{1/2}(A-\ii\zeta)T^{1/2}$ is unitary, the change
of inverse has norm $o(\zeta^{-1})$. The free inverse on $f$ has
norm at least $1/\|(A+\ii\zeta)f\|$, proving the claim.

As $w=o(\zeta)$, the resolvent identity gives
$\|(H-\ii\zeta)^{-1}f\|\le(2+o(1))\|Ff\|$. Since
$0\preceq\pi_I|C|^{.98}\pi_I^*\preceq\Id$, we have
$Z_I\succeq\pi_I|C|^2\pi_I^*$ and thus
$V_I\succeq\pi_I\Im G\,\pi_I^*$ from this copy alone. Now set
$z=\beta\one_S$. Then $b(z)=n\beta/(D^d-1)\asymp Y^2D^{-3d}=o(1)$.
Interchanging the factors gives
$\|S_I(z)\|=\beta\|\one_S V_I\one_S\|$, whence
\[
 \|S_I(z)\|\ge\beta\langle f,\Im G f\rangle
 =w^2\|[\sqrt y]Ff\|^2\gtrsim Y^2D^{-4d}\gg\delta
\]
since $b_c>4d$. The residual has rank at least one. This rules
out a uniform extension of this installation estimate with the
same metric and exponents. The inner argument permits a larger
rank and compensates for it by longer lists.

\subsection{Installation and the static costs}\label{low:M:s4}

Let $v$ be the scaled native increment minus the assigned primary
increment on a shared fine tile at stage $j$. Let $w$ be the scaled
assigned primary increment minus the auxiliary increment on the
whole comparison square, including the private sites. On a marked
tile with $b(v)>H_{\rm act}$ put
\[
 h_x=v_x\mathbf1_{\{|v_x|\le K^{-.02}\beta_j\}} .
\]
In the first column of the table the test is on the full fine tile
at stage $j$. In all other columns restrict the vectors to the cell.
Use the sum of the incident metrics for the primary installation
and one metric for the auxiliary installation.

\begin{center}\small
\begin{adjustbox}{max width=\linewidth}
\begin{tabular}{@{}llll@{}}\toprule
Case & Primary & Auxiliary & Common target\\\midrule
Shared, $b(v)\le H_{\rm act}$, either mask
 &$[v]$&$E_{\delta/2}(w+v)$&Native\\
Shared, $b(v)>H_{\rm act}$, unmarked
 &$E_\delta(v)$&$E_{\delta/2}(w+v)$&Native\\
Shared, $b(v)>H_{\rm act}$, marked
 &$[h]$&$E_{\delta/2}(w)+[h]$&Assigned primary plus $[h]$\\
Private &$0$&$E_{\delta/2}(w)$&Assigned primary\\\bottomrule
\end{tabular}
\end{adjustbox}
\end{center}

The first row is admissible by \eqref{low:M:5}. In the third row
$\|V_I\|\lesssim 1/\beta_j$ gives an extra metric norm
$O(K^{-.02})=o(\delta)$. Thus all the cells of one incoming square
form a single installation satisfying \eqref{low:C:6}. The continuation,
weighted estimates and source restrictions of Section~\ref{co:sec}
and the two restarts of Section~\ref{low:M:s2} apply uniformly.
The bound on the installed norm is independent of the displacement.
Include the $M^{-.4}$ bound on physical proposal increments, so the
comparison Hamiltonians have norm at most $M^{o(1)}$. We impose no
global cost test during this recursion.

Apply Section~\ref{low:C:s3} with all $H+1=O_*(\Lambda)$ families
present from the start. A family of paths of $k$ sites in one primary
window has cardinality at most $2(6N_{\rm tile})^2 4^{k-1}$, including
the root. All the paths lie deep inside the window as
$2k=O_*(MD^{-.04})=o(M)$. We count the terminal family only once.
On one auxiliary copy for one prescribed path, the conditional
success probability of a fresh proposal is at least $1/2$ by
Section~\ref{low:M:s5} below. Take $H_{\rm rej}$ fixed so that
$9e^{-H_{\rm rej}/2^{19}}<1/2$, and $C_2=2C_0 e^{H_{\rm rej}}$ as
in Section~\ref{low:C:s3}. For large $M$ the combined failure of the
ordinary primary tests and the sum of exponentials there is at most
$e^{-H_{\rm rej}}$. The first inequality in \eqref{low:C:7} gives
\begin{equation}\label{low:M:7}
 \sum_{j=0}^n b(w_j)\le F_{n,\pi}\le C_*(k+\Lambda).
\end{equation}
Indeed the logarithm of the cardinality is $O_*(k+\Lambda)$ and
$(n+1)\log C_2=O_*(\Lambda)$. The first inequality includes the
private sites since the auxiliary retry uses the distance to the
support of the successful endpoint law on the whole square.

Use the shared streams for all masks, ordering first the endpoints,
then the bridges and then the private groups. The local acceptance
tests have mass at least $1/2$ under the fresh law before each draw,
by the conditional integration over at most 19 variables in
Section~\ref{low:C:s3}. The same measurable retries therefore terminate
jointly almost surely. The extra cost test in the table involves just
one fine tile. Thus the coloring and dependence bound of
Section~\ref{low:C:s4} still give a radius of at most $200(n+1)$
fine tiles. At one position at most nine supertile mask bits matter.
Condition on the past of all masks in the joint order, before drawing
the fresh endpoint and its retry stream at fine tile $a'$ and stage $j$.
For each local mask the squared standardized displacement has
conditional exponential moment at most $C_0$ at an absolute $c_0>0$
by \eqref{as:dist}. The maximum $b^*_{j,a'}$ of $b(v_{j,a'})$ over
all masks consequently has conditional moment at most $2^9 C_0$.

Charge only the large displacements, defining
\begin{equation}\label{low:M:8}
 X_{j,a'}=b^*_{j,a'}\mathbf1_{\{b^*_{j,a'}>H_{\rm act}\}},\qquad
 B_A=\sum_{a'\subset A}\sum_{j=0}^n X_{j,a'} .
\end{equation}
For $a_*=c_0/2$ the conditional mean of
$e^{a_* X_{j,a'}}\mathbf1_{\{X_{j,a'}>0\}}$ is at most
$\epsilon_M=2^9C_0 e^{-c_0H_{\rm act}/2}$. The unrestricted mean
is at most $1+\epsilon_M$. Each supertile contains at most
$N_*=O_*(\Lambda^5)$ positions, counting stages. Choose one position
with positive charge per required active supertile. Integrating in
reverse order and summing over the choices bounds the left side of
\eqref{low:M:2} by
\[
 \big[N_*\epsilon_M(1+\epsilon_M)^{N_*}\big]^{|S|}
 \le e^{-c_0H_{\rm act}|S|/4}.
\]
This proves \eqref{low:M:2} even though different masks can attain
different maxima. The eventual mask can now be selected using these
costs.

Zero charge implies exact primary installation in every scenario.
For $b(v)>H_{\rm act}$ on a marked tile the native residual $[v-h]$
has $\sum_x |v_x-h_x|\le K^{.02}\mathcal A(v)$. On an unmarked tile
sum \eqref{low:M:6} or its unrestricted version over the cells, using
additivity of $b$ on disjoint cells. Summing over stages proves the
first assertion of Proposition~\ref{low:M:warm}.

\subsection{A fourth moment bound for one auxiliary path}\label{low:M:s5}

We verify the conditional assertion used in \eqref{low:M:7}. Fix
one path on one auxiliary square. The proposal is tested under the
fresh law before the next installation is selected.

\paragraph{From the free Gram to the terminal interval.}
Apply the free Gram argument of Proposition~\ref{tp:path} up to
its quadrature estimate, which holds for $k\le M$. After a
possible reflection the deletion in the increasing rotated
coordinate leaves at least $.44k$ distinct coordinates with
pairwise slope at most $100$. The fixed chart \eqref{tp:chart}
satisfies $100\sup|v_\theta'|\le1/4$ uniformly for
$|u|\le4-\kappa/2$ at the free root. Two integrations by parts
and the trace estimate give a physical Gram floor $c_\kappa>0$
on at least $d_{\rm path}k$ real directions.
The quadrature error
$O(kL_{\rm pr}^{-1}(\eta^{-2}+k/\eta))$ is $o(1)$ since
$\eta=1/K$, $k\le M$ and $M^{31}=o(L_{\rm pr})$.
Normalization in the scaled Gram costs $O_*(\sqrt Y)$ in source norm.

For the longer paths allowed here we have
\[
 k\lesssim_* MD^{-.04}=o(MD^{-.01}),\qquad
 k/K\lesssim_*\Lambda D^{-.04}.
\]
Keep the original $k$ in the source tests after every restriction.
Through $s_0$ the row average of Section~\ref{rg:sources} satisfies
\[
 F\lesssim_* (k/K)Y^2J_0\lesssim_*\Lambda^3D^{-.0367}
     =o(D^{-.006}).
\]
By \eqref{pa:ito} the expected fraction lost at the Gram barriers is
$O_*(\Lambda(M^{-.45}+D^{-.006}))=o(D^{-.0058})$. Restrict the
loss to $D^{-.002}k$ with failure $o(1)$. Thereafter
$J_0/K+\|\mathcal V\|^2=O_*(\Lambda^2M^{-.069})$, so the error
allowance $D^{-.005}=o(\Lambda^{-4})$ works in \eqref{pa:stage}.
Use the iteration there with $f_i=\Lambda^{-4}+.995^i f_{\rm in}$
and $\theta_i=f_i^{1/3}$. Then $\sum_i\theta_i=o(1)$, and the
join errors satisfy $Y\Lambda D^{-b_s/2}=o(1)$ and
$D^{-3b_s/4}=o(\Lambda^{-1})$. Choose $L_0$ with
$e^{-.74L_0}/.985<.01$. The stage estimate and Markov's inequality
then leave a fixed margin above conditional success $1/2$.
After the installation at the first endpoint $i_*\ge51\Lambda$,
the real supported source $S$ has identity Gram, norm $O_*(\sqrt Y)$
and at least $d_{\rm path}k-o(k)$ columns.

\paragraph{The terminal interval.}
For the remaining $9\Lambda+O_*(1)$ time use the argument of
Sections~\ref{low:B:s2}--\ref{low:B:s4}. We check its inputs and
the powers in the net estimate. In \eqref{wa:pair} the exponent
$.17-.009(51-31)=-.01$ gives bounded active mixed norm. We have
$J_0\lesssim_*1$ and $\|\mathcal V\|\lesssim_*\Lambda/\sqrt K$.
Since $A_s\le2D^a$, \eqref{low:B:3} holds with exponent $3a$.
The bound $\|C^{-1}\|\le M^{61+o(1)}$ allows the dyadic sum
\eqref{co:dyad} up to $M^{64}$ with a negligible tail.
For $H_S=R^{-1}S$, \eqref{low:B:4} gives
\[
 \operatorname{Tr}H_S^\top |C|H_S\lesssim_* Y\Lambda k,\qquad
 \big\||C|^{1/2}\big\|_{2\to4,c}^2\lesssim_*\Lambda D^{3a}.
\]
Cutting the first matrix at $\Lambda^4$ loses $O_*(k/\Lambda^2)$
real dimensions. The incoming fourth power in \eqref{low:B:5} is
$O_*(\Lambda^{10}D^{6a})=o(B_{\rm src})$, where
\[
 \alpha=10^{-6},\qquad B_{\rm src}=D^\alpha=M^{10^{-10}},
 \qquad 6a=1.875\cdot10^{-9}<\alpha .
\]

Hold $S$ fixed during one fresh stage. For real unit $v$ put
$A_v=\|RGSv\|_2^2$, $F_v=\|RGSv\|_{4,c}^4$ and
$F_s^*=\sup_v F_v(s)$. Up to the first contact with
$|A_v-1|=1/2$ or $F_v=B_{\rm src}$, the drift magnitude for $A_v$
is $O_*(\Lambda/\sqrt K)$ and the upper drift for $F_v$ is
$-F_v/2+C_*$. The bracket rates in \eqref{low:B:6} are
$O_*(B_{\rm src}/K)$ and $O_*(B_{\rm src}^2/K)$, with no factor
$Y$ from the source norm. On a net of mesh $D^{-4\alpha}$ the
primitive tolerance $D^{-\alpha}$ therefore has exceptional
probability at most $4\exp(C_*k\Lambda-c_*KD^{-4\alpha})$, where
\begin{equation}\label{low:M:9}
 \frac{k\Lambda}{KD^{-4\alpha}}
   \lesssim_*\Lambda^2 D^{-.04+4\cdot10^{-6}}=o(1).
\end{equation}
The Gram drift is $o(D^{-\alpha})$. Interpolation costs
$O(D^{-4\alpha})$ for the Gram and $O(B_{\rm src}D^{-4\alpha})$
for the fourth power. Integrating as in \eqref{low:B:8} on a stage
starting at $i$ yields
\[
 \sup_v |A_v-1|\le3D^{-\alpha},\qquad
 F_s^*\le e^{-(s-i)/2}F_i^*+C_* .
\]
These bounds exclude both contacts if $F_i^*\le B_{\rm src}/2$.

At each remaining join keep the real spectral space of
$H_S^\top|C|^{1.02}H_S$ up to $D^{b_s/2}$ in the old coordinates.
The passive diagonal sum at power $1.02$ bounds the loss by
$O_*(YkD^{-b_s/2})$. With $r=[\sqrt{y^+/y}]$ the change before
whitening in \eqref{co:active} has the form
\[
 R^+G^+S=r(RGS+E_*),\qquad
 E_*=|C|^{.51}F|C|^{.51}H_S,\qquad
 \|F\|+\|r-I\|\le D^{-b_j}.
\]
Thus $\|E_*\|\le D^{-b_j+b_s/4}$ and, as in \eqref{low:B:9},
\[
 \|E_*\|_{2\to4,c}
 \lesssim_*\Lambda^{1/2}D^{-b_j+b_s/4+3a/2}=o(D^{-\alpha})
\]
since $b_j-b_s/4-3a/2=2.42140625\cdot10^{-6}>\alpha$.
The multiplier $r$ cancels in the new fourth norm since $c^+=r^4c$.
Real Gram whitening costs a factor $1+O_*(D^{-\alpha})$.
By \eqref{low:B:10} a stage of length $e-i\ge1$ including the
installation sends $F_i^*$ to at most $e^{-(e-i)/3}F_i^*+C_*$.
This restores $B_{\rm src}/2$ as an upper bound and gives bounded
terminal fourth power, the transient being $O_*(M^{-3}D^\alpha)$.
The cumulative source norm multiplier is $1+o(1)$ and the fraction
lost at joins is $O_*(\Lambda YD^{-b_s/2})=o(1)$.

All ordinary and support tests have rejection probability $o(1)$
on a fresh proposal, and \eqref{low:M:9} permits every fixed inverse
power of $M$. This proves the claimed conditional probability for
one path with the Borel choices of Section~\ref{startB}. The auxiliary
frame satisfies \eqref{low:M:3} with at least $d_{\rm path}k-o(k)$
columns. Each intervention used only deterministic bounds valid for
every row of the table in Section~\ref{low:M:s4}.

\subsection{Transfer to the host}\label{low:M:s6}

On $\max_A B_A\le a_{\rm cap}K$ every nonzero primary residual is
from a position with $b(v)\le B_A$. Its cell action is at most
$D^{b_j}a_{\rm cap}K\le M^{1.001}$. In a primary window the
uncharged contributions have total cost at most
$9(n+1)H_{\rm act}=o(K)$. The charged cost is $O_*(K)$, since
the window meets at most nine supertiles. By \eqref{low:M:7}
the auxiliary cost to the common targets is also $O_*(K)$.
As in Section~\ref{low:C:s5}, the installed norm bound, cell sides
at most $M^{32}$ and one cell per site per stage give the range
and absolute row bounds $M^{100}$ under partial restoration.

The shared primary submatrices agree exactly because both the
assigned increments and the primary installations are common.
At the terminal time we have $\ell_{s_w}=M^{31+o(1)}$,
$\beta_{s_w}^{-1}=M^{61+o(1)}$ and
$\|\nu-m/Y\|_\infty+\|Q\|=o(1)$, with $\Im(m/Y)=1$.
Apply \eqref{as:local}--\eqref{as:overlap} with $Z=M^{100}$,
$Z^{40}\ll N_{\rm tile}$. As in Section~\ref{rg:sources}, the
interior errors are negligible at every fixed polynomial order,
uniformly in the host volume. This gives the host root with the
same field and analytic bounds. The terminal moments and both
orientations of the weighted mixed estimates of
Proposition~\ref{tw:warm} give \eqref{as:spatial}.

For the primary lower form \eqref{ts:freq} gives
$a_0(\zeta)\gtrsim Y^{-1}\min(1,K^2|\zeta|^2)$, whence
\[
 \frac{a_0(\zeta)}{e^{-s_w}+(1-e^{-s_w})a_0(\zeta)}
 \gtrsim \min(1,\ell_{s_w}^2|\zeta|^2)
\]
as $e^{s_w}\gg Y$ and $\ell_{s_w}^2=e^{s_w}K^2/Y$.
The variance comparison gives \eqref{co:grid}. With
$c_x\asymp\ell^{-2}$, the bounds on $J_0+J_{60}$ and the
interior comparison, the localization in \eqref{as:clip} now
gives \eqref{as:form} on the host.

For $1\le\mu\le K^{80}$ use the same comparison with
$G_\mu=(\mathcal H-\beta[\Re\nu+\mathrm i\mu y])^{-1}$.
The absorption has increased and the field errors acquire at most
a factor $1+\mu$. Thus $(N_\mu)_{xx}\lesssim Kc_x$ on the host,
also for $\mu>K^{80}$ by $1/\mu$ and $\beta(s_w)=M^{-61+o(1)}$.
The dyadic sum of \eqref{low:C:11} gives
\begin{equation}\label{low:M:10}
 (|RGR|)_{xx}\lesssim(\log K)\beta(s_w)y_x .
\end{equation}

It remains to compare the auxiliary matrix $\mathcal H$ to its
primary matrix $\mathcal H'$ relative to the common targets.
On a shared fine tile $a'$ with $b(v)\le H_{\rm act}$ the primary
residual vanishes. If $b(w|_{a'})\le H_{\rm act}$, then
$b((w+v)|_{a'})\le4H_{\rm act}$ and the auxiliary installation is
also exact by \eqref{low:M:5}. Otherwise
$b((w+v)|_{a'})\le4b(w|_{a'})$. Thus no uncharged primary cost
enters the rank comparison.

On a marked tile with $b(v)>H_{\rm act}$ the added diagonal $[h]$
is common. Here and on private cells only $w$ enters the auxiliary
charge, with zero primary charge. On an unmarked tile with
$b(v)>H_{\rm act}$ the auxiliary charge is bounded by
$2b(w|_{a'})+2b(v)$ and the primary charge by $b(v)$.
For an eligible ordinary path we have
$B_{\rm u}\le U_l\lesssim_* MD^{-.03988}$, and for a terminal path
$B_{\rm u}\le MD^{-1.2}$. By \eqref{low:M:7} in both cases
\[
 3B_{\rm u}+4F_{n,\pi}=O_*(MD^{-.03988})=o(MD^{-.0105}).
\]
Thus every remaining signed discrepancy satisfies the second cutoff,
including on restriction to any one cell. The targets agree at each
stage. Rank subadditivity and \eqref{low:M:6} give
\begin{equation}\label{low:M:11}
 r_\pi=\operatorname{rank}(\mathcal H'-\mathcal H)
   \le D^{-.00018}\big(3B_{\rm u}+4F_{n,\pi}\big).
\end{equation}
Only the unmarked fine tiles in the actual window occurred in the
proof. For the primary residual alone on unmarked supertiles of
total cost at most $U_l$, \eqref{low:M:6} gives rank at most
$D^{-.00018}U_l=D^{-.00006}k_l$ with coefficient one.
Since $k_l\gtrsim_*\Lambda$, the ratio $r_\pi/k_l$ is
$O_*(D^{-.00006}+D^{-.00018})=o(1)$. For the terminal paths
$r_\pi/k_*=O_*(D^{-1.15018}+D^{-.00018})=o(1)$.

On the real coefficient space of the auxiliary frame intersect with
$\ker((\mathcal H'-\mathcal H)G\iota_\pi P_\pi)$, losing at most
$2r_\pi$ dimensions. Compose $P_\pi$ with a real isometric inclusion
of this space and retain the same notation. By \eqref{low:C:13},
\[
 R'G'\iota_\pi P_\pi
 =[\sqrt{y'/y}]W+C'[(\nu'-\nu)/\sqrt{yy'}]W .
\]
Both fields are $o(1)$ from the same scalar with unit imaginary part.
The new Gram is real and $I+o(1)$. The first term preserves the
fourth norm in the new weights, and the second has norm $o(1)$
from the source sphere to that space since
$\|C'\|_{2\to4,c'}^2=\|\Im C'\|_{\rm mix}=O_*(1)$.
Real whitening and the interior comparison of
Section~\ref{low:C:s6} transfer the estimates to the host, with
negligible error on the polynomially many path sites before a last
real whitening. This proves \eqref{low:M:3} with
$d_1=d_{\rm path}/2$ for large $M$.

The terminal family and its restriction in \eqref{low:M:11} are
chosen once at warm time. All assignments and the selection of a
mask from the static costs use only the enlarged history through
$s_w$. Hence the native law is preserved with independent future
increments. This completes the proof of Proposition~\ref{low:M:warm}.

\section{Selection and counting of surviving components}\label{startD}

We choose the sites for diagonal corrections using the warm data alone.
The active supertiles are then tested in a succession of larger groups.
The purpose of this section is to count the groups that can survive up
to a given test, while controlling the cost of their unmarked vertices.
We use the same argument for the two schedules in
Sections~\ref{startL} and~\ref{startK}.

\subsection{The two families of graphs}\label{low:D:s1}

Write $\Lambda=\log M$, $M/\Lambda\lesssim K\lesssim M$, $V=L^2$,
and $p=1+\log V$, with $\Lambda\ll p\le c_{\rm vol}K$.
On the periodic product grid of rectangular supertiles the sides are
comparable to $N=M^{30C_1}\Lambda^2$. Write $d_g$ for max distance
between supertile indices and $d$ for minimum max distance between
physical rectangles, both periodic. Thus $d_g\lesssim1+d/N$ and a
walk of index length $v$ stays within $O(N(1+v))$ of its start.

Use the nonnegative weights $B_A$ from the warm construction, fixed
simultaneously for all masks. Write $B(S)=\sum_{A\in S}B_A$ and
$\mathcal X_0=\{A:B_A>0\}$. For fixed $a,\rho>0$ we need
\begin{equation}\label{low:D:1}
 \E\left[\one_{\{S\subset\mathcal X_0\}}e^{aB(S)}\right]
 \le M^{-\rho |S|}
\end{equation}
for every deterministic set $S$, allowing an indicator of warm success
inside the expectation. This is the sparse moment bound of
\eqref{low:C:1} and \eqref{low:M:2}. The factor for the number of
vertices pays for chains of light vertices in the first graph.
Any fixed $\rho>0$ suffices.

There are $J=O(\Lambda)$ ordinary levels with increasing times
$T_h$, list lengths $k_h$ and weight thresholds $U_h$. Here $J$ is
called $H$ in Section~\ref{startK}. Take $T_1=C_1\Lambda$ with
$C_1$ sufficiently large, $e^{10T_2}\gg M^3N$, and follow these
levels by a fixed number $n_{\rm d}\ge1$ of diagonal rounds at
increasing times $t_s=T_{J+s}$, with $10t_1>11T_J$.
At round $s<n_{\rm d}$ a component can survive on a continuing
history only if its weight exceeds $W_s$. We stop the counting
before the test at the last round. Assume
\begin{equation}\label{low:D:2}
 \begin{gathered}
 \delta=\Lambda^{-2},\qquad
 \sum_{h=1}^J\frac{T_{h+1}}{\delta U_h}
   +\sum_{s=1}^{n_{\rm d}-1}\frac{t_{s+1}}{W_s}=o(1),\\
 \max_{1\le h\le J}\frac{T_{h+1}}{T_h k_h}=o(1).
 \end{gathered}
\end{equation}
For a single diagonal test the second sum is empty.

\paragraph{Static selection.}
Starting from $\mathcal X_0$, join vertices with $d_g\le5$ at
level one. At level $h\ge2$ join vertices of $\mathcal X_{h-1}$
with $d\le e^{11T_h}$. In each case let $\mathcal X_h$ be the union
of the components $P$ with $B(P)>\delta U_h$. Call these components
the static parts of level $h$. Mark exactly $\mathcal C=\mathcal X_J$.
Edges between surviving vertices persist, so each static part is
either contained in $\mathcal C$ or disjoint from it. We use the
diagonal correction on $\mathcal C$ and the signed correction elsewhere.

\paragraph{Actual tests.}
Start again with all of $\mathcal X_0$. Use the same first graph.
At successive ordinary levels join the remaining vertices with
$d\le e^{10T_h}$. Include also the static edges of that level between
marked vertices. These extra edges group vertices for the decision
and add no entries to the matrix. Keep each component meeting
$\mathcal C$ and each component with $B(P)>U_h$. Test every other
component, removing it on success and retaining it on failure.
An eligible component with zero change can pass automatically.
At each diagonal round join the outstanding vertices with
$d\le e^{10t_s}$. All decisions keep or remove entire components,
including zero-change vertices. Thus all earlier edges between
surviving vertices persist, and their original weights continue to count.

For $q$ distinct eligible components prescribed before the fresh
increments of ordinary level $h$, assume that on reached admissible
histories
\begin{equation}\label{low:D:3}
 \Pr\big(\text{current common estimates and all $q$ tests fail}
       \mid\text{incoming history}\big)\le e^{-bqT_h k_h}
\end{equation}
with fixed $b>0$. This is the joint estimate of
Section~\ref{low:A:s7} or \eqref{trn:joint}. The common estimates
at the end of the leg are part of the event being bounded.

\subsection{Bounds before each test}\label{low:D:s2}

For any fixed $D_0>0$, outside probability $o(V^{-D_0})$ on the
reached common estimates, every incoming component $S$ satisfies
\begin{equation}\label{low:D:4}
 B(S)\le C p,\qquad |S|\le C p/\Lambda .
\end{equation}
Constants can be taken independently of the volume coefficient when
the input constants are uniform. Write $m_h(S)$ for the number of
earlier actual parts of $S$ at level $h$ and $q_h(S)$ for the number
of these parts eligible for an ordinary test. At every diagonal round,
\begin{equation}\label{low:D:5}
 \begin{aligned}
 B(S\setminus\mathcal C)
 &\le (1-\delta)^{-J}\sum_{h=1}^J q_h(S)U_h\\
 &\le Cp\max_{h:\,q_h(S)>0}\frac{U_h}{T_h k_h},
 \end{aligned}
\end{equation}
with empty maximum zero. Restricting the maximum to contributing
levels is useful when positive weights have a lower bound. For each
ordinary $h$ strictly before the current test,
\begin{equation}\label{low:D:6}
 m_h(S)\le Cp\left(\frac1{\delta U_h}+\frac1{T_h k_h}\right).
\end{equation}
For each earlier diagonal round $s$ the bound is $B(S)/W_s$.

\subsection{Counting a connected survivor}\label{low:D:s3}

Fix a deterministic nonempty $S$ and suppose it is an incoming
component at level $r$. Restrict each earlier graph to $S$.
The parts so obtained must be the true earlier components meeting
$S$. Indeed any outside vertex once joined to one of these vertices
would have survived and still be connected to it at $r$. These
restricted partitions and their ordinary eligibilities are therefore
specified by the warm history, which includes all the static edges.
Put
\[
 F_r=\sum_{\substack{h<r\\h\le J}}q_h(S)T_h k_h .
\]
At each earlier ordinary level check that the actual incoming
components agree with the prescribed parts before exposing the
fresh increments. Every prescribed eligible part must fail.
Integrating \eqref{low:D:3} backwards gives an upper bound $e^{-bF_r}$
conditional on the warm history. An empty tuple costs one.
Incompatible partitions give probability zero. The necessary weight
inequalities at earlier diagonal rounds are warm-measurable, and
their other success indicators can be dropped in this upper bound.

Each earlier ordinary part meeting $\mathcal C$ contains a whole
marked static part at that level, since all its vertices and static
edges have been retained. Its weight exceeds $\delta U_h$.
An unmarked ineligible part has weight greater than $U_h$. Thus
\begin{equation}\label{low:D:7}
 m_h(S)\le \frac{B(S)}{\delta U_h}+q_h(S).
\end{equation}
For $s_0=|S|$ define
\[
 \mathcal D(S)=6\min_{\mathcal T}
  \sum_{\{A,A'\}\in\mathcal T}\log(1+d_g(A,A')),
\]
where the minimum is over spanning trees, with value zero for a
singleton. Start with a spanning tree inside each first-level part,
using edges of index length at most five. At each subsequent level
connect the earlier parts within each new one using at most one
edge per earlier part in total. The logarithmic cost of an edge is
$O(T_{h+1})$ at level $h+1$, including the extra marked edges.
By \eqref{low:D:7} and the diagonal weight inequalities,
\begin{equation}\label{low:D:8}
 \viewport{\begin{aligned}
 \mathcal D(S)
 &\le C_0s_0+C\sum_{h<r}m_h(S)T_{h+1}\\
 &\le C_0s_0+CB(S)\left(
   \sum_{h=1}^J\frac{T_{h+1}}{\delta U_h}
   +\sum_{s=1}^{n_{\rm d}-1}\frac{t_{s+1}}{W_s}\right)
   +CF_r\max_{h\le J}\frac{T_{h+1}}{T_h k_h}.
 \end{aligned}}
\end{equation}
The first term alone suffices at $r=1$. With
$A_r=aB(S)+bF_r+\rho\Lambda s_0$, \eqref{low:D:2} now gives
$\mathcal D(S)\le A_r/4$ simultaneously on these events.

Let $\mathcal G_{<r}$ denote the required earlier successes and common
estimates. Since $e^{-bF_r}=e^{aB(S)+\rho\Lambda s_0-A_r}$,
\eqref{low:D:1} gives for $u>0$
\begin{equation}\label{low:D:9}
 \begin{aligned}
 &\Pr(S\text{ incoming at }r,\ A_r>u,\ \mathcal G_{<r})\\
 &\quad\le \E\left[\one_{\{S\subset\mathcal X_0\}}
 e^{aB(S)+\rho\Lambda s_0-A_r}
 \one_{\{A_r>u,\ \mathcal D(S)\le A_r/4\}}\right]\\
 &\quad\le \exp\{-\mathcal D(S)-u/2-\rho\Lambda s_0/4\}.
 \end{aligned}
\end{equation}
A warm success indicator is understood when needed. All variables in
this expectation are warm-measurable. The last inequality allocates
one quarter of $A_r$ to each of the tree cost and the vertex count.

A doubled traversal of a deterministic minimizing tree recovers $S$
from a walk of $2(s_0-1)$ steps of weights $(1+d_g)^{-3}$. These
weights are summable over the two-dimensional periodic grid with
absolute bound $C_3$. Thus the sum of $e^{-\mathcal D(S)}$ at size
$s_0$ is at most $VC_3^{2(s_0-1)}$. Taking $u=4(D_0+3)p$ in
\eqref{low:D:9} pays all sizes, roots and levels, giving
\begin{equation}\label{low:D:10}
 aB(S)+bF_r+\rho\Lambda |S|\le4(D_0+3)p .
\end{equation}
This proves \eqref{low:D:4} and, by \eqref{low:D:7} and
$q_h(S)\le F_r/(T_h k_h)$, also \eqref{low:D:6}.
If \eqref{low:D:3} requires the incoming bounds, stop before testing
the first component violating \eqref{low:D:10}. This decision uses
only the incoming history. The probability calculation at that
violation uses \eqref{low:D:3} only on earlier admissible prefixes.

In particular $\mathcal D(S)\le(D_0+3)p$. All deterministic sets
with $\mathcal D(S)\le C_{\rm tr}p$ form a family of cardinality at
most $\exp(O_{C_{\rm tr}}(p))$. Indeed
$s_0\le1+C_{\rm tr}p/(6\log 2)$, so we can sum the doubled traversal
bound up to this size and multiply by $e^{C_{\rm tr}p}$.
These are the candidate sets used in Section~\ref{startG}.

\subsection{Weight outside the marked set}\label{low:D:s4}

Take $S$ incoming at a diagonal round, on \eqref{low:D:10}, and put
$E_h=B(S\setminus\mathcal X_h)$, so $E_0=0$. Consider a part $P$ of
the earlier actual partition at ordinary level $h$. If $P$ is unmarked,
all vertices of $P\cap\mathcal X_{h-1}$ lie in one static component
before pruning, when the intersection is nonempty. If $P$ meets
$\mathcal C$, all these vertices survive the pruning.

At level one the graphs agree. At $h\ge2$ a simple path of ordinary
edges in $P$ has physical diameter at most
\[
 C|S|(N+e^{10T_h})<e^{11T_h}
\]
by \eqref{low:D:4}, $|S|\le M$ and the choices of $T_1,T_2$.
Its endpoints, if still present, are joined by a static edge even
if intermediate vertices have been pruned. All edges of an unmarked
part are ordinary. In a marked part, take a path from an unmarked
vertex to the first marked vertex. This initial segment uses only
ordinary edges. If the starting vertex is still present, its static
component therefore contains a marked vertex and survives. The
diameter estimate never has to include a chain of extra marked edges.

A marked part adds no new weight to $E_h$. For an unmarked part with
$B(P)>U_h$, either its remaining vertices survive or their total
weight is at most $\delta U_h<\delta B(P)$. In the latter case
$B(P)\le(1-\delta)^{-1}B(P\setminus\mathcal X_{h-1})$. The same
bound on the contribution to $E_h$ holds when there is no new loss.
An eligible part that survived by failure contributes at most $U_h$.
Consequently
\[
 E_h\le(1-\delta)^{-1}E_{h-1}+q_h(S)U_h .
\]
Iterating, using $(1-\delta)^{-J}=1+o(1)$ and \eqref{low:D:10},
proves \eqref{low:D:5}. At an earlier incoming test $r$ the same
argument controls the cost already lost from $\mathcal X_{r-1}$.
Vertices scheduled for later static deletion may still be present.

\subsection{Geometry and the support of a test}\label{low:D:s5}

A reached component contains at most $CN^2p/\Lambda$ lattice sites.
The earlier parts give nested partitions, with physical diameters
at most $C|S|N$ at level one and
$C|S|(N+e^{11T_h})\le e^{12T_h}$ thereafter. Distinct components
have separation at least a constant times $N$ at the first level,
dominating $e^{10T_1}$, and greater than $e^{10T_h}$ at all later
levels. The count in \eqref{low:D:6} includes the extra marked edges.

Every active supertile at index distance at most two from a surviving
vertex belongs to the same component by persistence of the first
graph. Inactive supertiles have zero cost. Thus the unmarked cost
in the comparison window of a list rooted within one supertile of
$S$ is at most $B(S\setminus\mathcal C)$, even if its root is
inactive. Neighboring costs summed over these windows have bounded
multiplicity for one window per supertile.

For an ordinary test compress to the union of the nonzero individual
residual cells. Their number is bounded by the sum of their ranks
before cancellation. Each cell contains $O(M^{64})$ sites, so the
rank bounds of the two schedules give a polynomial support size of
degree independent of $C_1$, also after a fixed polynomial enlargement
independent of $C_1$. This distinction is needed to absorb the
support factors in $e^{\alpha T_1}$ for small fixed $\alpha$.
Zero-change vertices still prescribe connectivity.

\section{The imaginary response and scattering estimates}\label{startE}

The rank estimate for a signed correction need not extend to a
diagonal correction. Instead we control the singular values of the
resolvent on its support. We first estimate one prescribed frame
and then use an independent Gaussian frame to obtain a bound on
the whole support. The resulting trace norm estimate will replace
the rank in \eqref{eq-B20-20-763}.

\subsection{A bound on the imaginary response}\label{low:E:s2}

Use the variables of \eqref{intro:units} on an uninterrupted interval
$[i,T]$ with fresh independent diagonal Brownian increments. Thus
\[
 \begin{gathered}
 \beta=K^{-1}e^{-t},\quad G=(H-\beta[\nu])^{-1},\quad
 y=\Im\nu,\quad R=[\sqrt{\beta y}],\quad C=RGR,\\
 c_x=\beta y_x^2/K,\qquad Q_{xy}=\beta G_{xy}^2,\qquad
 D_{xy}=|C_{xy}|^2/(Kc_xc_y).
 \end{gathered}
\]
The energy is included in $H$ and $\|z\|_{4,c}^4=\sum_x|z_x|^4/c_x$
for counting vectors. We make the following assumptions.
\begin{itemize}

\item The common stopped bounds of
Sections~\ref{sc-A17-1}--\ref{sc-A17-10} apply, including bounded
$J_0$, the mixed operator bound, scaled ball masses $O(1+r^2)$ and
$\|Q\|\le1/8$ throughout. This stronger numeric gap is an explicit
hypothesis. The entrance in Lemma~\ref{as:entrance} has
$\|Q\|=o(1)$. The numerical stop is available by \eqref{eq-B3-3-77}
when the entrance norm is at most $1/32$ and the total charge of the
jumps at most $1/32$. Indeed using $q=1/8$ as the stop, the
deterministic convex combination in \eqref{eq-B3-3-77} is at most
$1/32+O(K^{-1/2})$, and the other continuous error $C_{*,D}\sqrt{p/K}$
is at most $1/32$ by choosing the volume coefficient last.
\item The time satisfies $T/\log K\to\infty$, $i=o(T)$, $T\le p\le
c_{\rm vol}K$, with $\ell_T=K e^{T/2}$ at most the side length. In
conclusions involving fixed exponents the first two requirements may be
replaced by sufficiently large and sufficiently small fixed ratios,
respectively. The set $S$ is fixed at $i$, $|S|\le K^A$,
$\operatorname{diam} S\le e^{o(T)}$. For the diameter estimate it also
suffices to have $\log(1+\operatorname{diam}S)/T$ bounded by a
sufficiently small fixed constant. The trajectory may have other,
distant residuals. No jumps occur in this interval.
\end{itemize}
The field and entry bounds used below are measured with the entrance
data of Section~\ref{re:uniform}. In particular the starting logarithms
are $O_*(1+i+\log K)$.
Let $P_S$ include the coordinates on $S$. For every sufficiently small
fixed $a>0$, let $d=\lfloor aK\rfloor$. For some $b=b(a)>0$ one has on
the common stopped estimates
\begin{equation}\label{low:E:1}
 \viewport{s_d(R_TG_TP_S)\le e^{-bT}}
\end{equation}
except with conditional probability at most $V^{-D_0}$ for any
prescribed fixed $D_0$, choosing the volume coefficient sufficiently
small. Singular values are in decreasing order. The probability refers
to the intersection of a violation with the common good evolution,
conditional on the incoming history. All constants are uniform in the
patch rank. The proof uses the restricted-source bounds
\eqref{eq-A17-17-651} on one random $d$-frame in the patch, with the
frame failures included in this probability. In particular the family
of prescribed patches may have cardinality $V^{O(1)}$ with a larger
failure power.

\subsubsection*{Normalization and a bilinear trace}

First take any real orthonormal frame $U$ of $d$ sources supported in
$S$, specified before the interval. Set
\[
 \viewport{A=U^\top\Im G\,U,\qquad B=A+\kappa I,\qquad
 \kappa=K^{-1}e^{C_\kappa(1+i)-\lambda(t-i)},\qquad
 W=RGU B^{-1/2}.}
\]
Here $0<\lambda\le1/100$ is fixed below. This regularizer dominates the
one in \eqref{eq-A17-17-651}, so the constants do not depend on
$\lambda$. Then $W^*W=I-\kappa B^{-1}$ is real. In particular
$\|W\|\le1$. With $G'=KG$ and $R_0=R/\sqrt K$, \eqref{eq-A17-17-651} in
unprimed units gives, up to its stop,
\begin{equation}\label{low:E:2}
 \viewport{\|W\|_{2\to4,c}\le C_0,
 \qquad \|R\partial G U B^{-1/2}\|\le C_1.}
\end{equation}
Here $\partial$ is the commutator with any of the four scaled chord
coordinates. Stop also at the field and entry bounds
\eqref{eq-A17-17-634}, \eqref{eq-A17-17-652}. For $T/2\le t\le T$, the
logarithms of those latter bounds are $o(T)$ in the limiting ratio
regime. For fixed ratios we can make their coefficients of $T$
arbitrarily small by the choices of $T/\log K$ and $i/T$. The estimates
below use constants independent of $a$ once it is small enough for
\eqref{eq-A17-17-651}.

For row vectors $w_x=W_{x\cdot}$ set
\[
 \viewport{l_x=\|w_x\|^2,\qquad u_x=w_xw_x^\top,\qquad
 D_2=\sum_x l_x^2/c_x,\qquad F=\sum_x |u_x|^2/c_x .}
\]
The transpose in $u_x$ is unconjugated. By \eqref{low:E:2}, $F\le
D_2\le C d^2$. We show that with high probability $F$ is small compared
with $d^2$ in the last quarter of the interval. This step excludes
cancellation of the real-noise bracket of the Gram matrix.

Use the notation $\mathbf E_0$ for the contraction per unit time of two
martingale differentials. At the current point freeze all outside
factors in normalized differentials. By \eqref{eq-A4-4-70},
\eqref{eq-A4-4-72}, \eqref{eq-A4-4-80}, put
\[
 \viewport{Z_x=dW_x^{\rm Br}/\sqrt{Kc_x},\quad
 \xi=(I-\mathcal Q)^{-1}Z,\quad
 L=-C[\xi]W,\quad H_1=C\mathcal V W,
 \qquad \|\mathcal V\|\le C K^{-1/2},}
\]
where $\mathcal Q_{xy}=C_{xy}^2/(Kc_x)$ is $Q$ acting on densities in
$L^2(c)$. Thus $R\,dG U B^{-1/2}=L+H_1dt$. The normalized noise of $A$
is
\[
 \viewport{E=-\Im(W^\top[\xi]W).}
\]
The normalized drift of $B$ is $J=\Im(W^\top\mathcal V W)-\lambda\kappa
B^{-1}$. In the inverse $B^{-1}$, normalized by multiplication by
$B^{1/2}$ on both sides, the noise is $-E$ and the drift is
\begin{equation}\label{low:E:3}
 \viewport{J'=-J+\mathbf E_0 E^2,\qquad
 \|J'\|\le \lambda+C(K^{-1/2}+d/K).}
\end{equation}
Indeed the variance of each bilinear pairing $v^\top E z$ is at most
$C\|v\|^2\|z\|^2/K$ by \eqref{low:E:2}, \eqref{eq-A4-4-72} and
H\"older, first on real vectors and then on their complexifications.
Summing over an output basis proves \eqref{low:E:3}.

To compute $F$, write $g_x=(GU)_{x\cdot}$. Then
\[
 \viewport{F=K\beta\sum_x|g_x B^{-1}g_x^\top|^2 .}
\]
Consequently there are no derivatives of $y$. The explicit drift from
$K\beta$ is $-F$. In the differential of $g_x B^{-1}g_x^\top$ multiply
both noise and drift by the frozen $R_{xx}^2$. The resulting noise and
drift are respectively
\begin{equation}\label{low:E:4}
 \viewport{N_x=2L_xw_x^\top-w_x E w_x^\top,
 \quad
 D_x'=2(H_1)_x w_x^\top+w_x J'w_x^\top
 +\mathbf E_0 L_xL_x^\top-2\mathbf E_0 L_x E w_x^\top .}
\end{equation}
Thus the other drift terms are $2\Re\sum\bar u_x D'_x/c_x+\sum\mathbf
E_0 |N_x|^2/c_x$.

Here are details of the estimates on \eqref{low:E:4}. In each case the
vector norm of a scalar indexed by $x$ is
$|f|_*=(\sum|f_x|^2/c_x)^{1/2}$.

\begin{enumerate}
\item The bare term with $L^0=-C[Z]W$ gives
\[
 \viewport{\mathbf E_0 L_x^0 (L_x^0)^\top
   =\sum_y C_{xy}^2u_y/(Kc_y)= c_x\big(\mathcal Q(u/c)\big)_x .}
\]
Its norm is at most $F^{1/2}/8$. The norm of $(\mathbf
E_0\|L_x^0\|^2)_x$ is at most $\sqrt{D_2}$, by the analogous identity
with the reversible absolute-square transition. For $L-L^0$ the
corresponding norm is at most $Cd/K$. Indeed $\mathbf
E_0|\xi_y-Z_y|^2\le C/K$, and the $2\to4,c$ bound for $C$ gives
$\mathbf E_0\|(L-L^0)_{\cdot j}\|_{4,c}^2\le C/K$ for each column, in
the sense of a Gaussian differential of unit variance time. Minkowski
and Cauchy--Schwarz therefore cost $Cd/\sqrt K$ for the replacement in
the bilinear square.
\item The $H_1$ term costs $Cd/\sqrt K$ by the same mixed bound. The
mixed term with $E$ costs $Cd\sqrt{d/K}$, since $\mathbf E_0\|E
w_x^\top\|^2\le C(d/K)l_x$ and the vector of $\mathbf E_0\|L_x\|^2$ has
norm $O(d)$. For $J'$ one must keep the regularizer separate. Its
contribution $\lambda w_x\kappa B^{-1}w_x^\top$ has norm at most
$\lambda\sqrt{D_2}$. This is why we allow a slower deterministic decay
than the one in \eqref{eq-A17-17-651}.
\item The square of the noise has a gain from orthogonality. By \eqref{eq-A4-4-72},
\[
 \viewport{\sum_x\mathbf E_0|L_xw_x^\top|^2/c_x
 \le C\sum_{x,y} D_{xy}|w_y w_x^\top|^2
 \le C\sqrt{J_0}\sum_x\|W w_x^\top\|_{4,c}^2\le Cd .}
\]
The other noise square costs $C D_2/K$ by the bilinear variance bound
for $E$. Thus $\sum_x\mathbf E_0|N_x|^2/c_x\le Cd$.
\end{enumerate}
It follows from \eqref{low:E:3}--\eqref{low:E:4} and Young's inequality
that $f=F/d^2$ satisfies
\begin{equation}\label{low:E:5}
 \viewport{\operatorname{drift} f\le-f/2+C(\lambda^2+a+1/d),\qquad
 d\langle f\rangle/dt\le C/d.}
\end{equation}
Indeed the bracket is bounded by $4F\sum_x\mathbf E_0|N_x|^2/(d^4c_x)$.
For any small fixed $\varepsilon>0$ choose $a,\lambda$ sufficiently
small, then $K$ sufficiently large. Starting at $T/2$, where $f\le C$,
integrate \eqref{low:E:5} on unit intervals. The martingale oscillation
on each such interval is $\le c\varepsilon$ except with probability
$2e^{-c'\varepsilon^2 d}$, and the damped stochastic convolution is
bounded by twice the oscillation by integration by parts. Iteration
gives
\begin{equation}\label{low:E:6}
 \viewport{F\le\varepsilon d^2\quad (3T/4\le t\le T)}
\end{equation}
with additional conditional error $O((1+T)e^{-c_\varepsilon d})$. All
martingales here and below are stopped on the first common contact,
including the probe contact. The result on reaching the end uses no
conditioning on the future good event.

\subsubsection*{Drift of the logarithmic determinant}

If $\operatorname{Tr}(W^*W)\ge d/2$, then $D_2\ge c_0 d^2$ for a fixed
$c_0>0$ independent of $a,\lambda$ and $K$. To see this, center the
four scaled chord coordinates at any anchor in $S$. For any unit input
$v$, the norms of their products with $Wv$ are bounded by
\eqref{low:E:2} and the commutator identity. In the latter the input
correction has norm bounded by
\[
 \viewport{\|RGP_S\|\,O(\operatorname{diam}(S)/\ell_t)\,\kappa^{-1/2}=o(1),
 \qquad \ell_t=Ke^{t/2}.}
\]
Indeed $\|RGP_S\|^2\le\sum_{x\in S} y_x$, and $t\ge T/2$. Thus outside
a sufficiently large fixed scaled ball the sum of the column masses is
at most $d/4$. The bounded mass of this ball and Cauchy--Schwarz prove
the assertion. Choose $\varepsilon<c_0/4$ in \eqref{low:E:6} before
choosing $a,\lambda$.

The real noise gives exactly
\[
 \viewport{\mathbf E_0\|\Im(W^\top[Z]W)\|_{\rm HS}^2
  =\frac1{2K}\sum_x(l_x^2-\Re u_x^2)/c_x .}
\]
For the replacement $Z\mapsto\xi$, the square root of the error
variance in Hilbert--Schmidt norm is at most $\sqrt{D_2/K}/7$, since
$\|(I-\mathcal Q)^{-1}-I\|\le1/7$. Apply the covariance bound to the
products of two columns and sum both column indices. Consequently on
\eqref{low:E:6}, when the trace is at least $d/2$, one has $\mathbf
E_0\operatorname{Tr} E^2\ge c_1 d^2/K$. In the complementary case
$\kappa\operatorname{Tr} B^{-1}\ge d/2$.

The drift of $\log\det B$ is
\[
 \viewport{\operatorname{Tr}J-\tfrac12\mathbf E_0\operatorname{Tr}E^2
 \le C d/\sqrt K-\lambda\kappa\operatorname{Tr}B^{-1}
                    -\tfrac12\mathbf E_0\operatorname{Tr} E^2 .}
\]
Its bracket rate is at most $C d^2/K$ by summing the bilinear estimates
in mean square. Hence during the last quarter the drift is at most
$-c_2 d\min(a,\lambda)$ for large $K$. At $3T/4$, the arithmetic
and geometric mean inequality gives
\[
 d^{-1}\log\det B
 \le \log\big(\kappa+d^{-1}\operatorname{Tr} A\big)
 \le \log\Big(\kappa+d^{-1}\sum_{x\in S} y_x\Big).
\]
This upper bound is at most $o(T)$ by the polynomial support size,
the field bound and the expression for $\kappa$. For fixed ratios
we choose them to make the bound at most $c_2 T\min(a,\lambda)/16$.
The martingale maximal inequality now gives
\begin{equation}\label{low:E:7}
 \viewport{\log\det B_T\le -c_3 dT\min(a,\lambda)}
\end{equation}
with further error $\exp(-c_4KT\min(a,\lambda)^2)$. This calculation
proves that the smallest singular value of $R_TG_TU$ is at most
$e^{-b_0T}$ for some fixed $b_0>0$.

\subsubsection*{From one frame to the whole patch}

When $n=|S|\ge d$, generate $U=P_S Z_0(Z_0^\top Z_0)^{-1/2}$ from an
independent real $n\times d$ standard Gaussian matrix. Use a common
evolution and common matrix guards independent of this test frame, with
the frame bounds charged as additional failures. For every fixed
endpoint matrix choose its top $d$ right singular vectors on the patch
as a real orthonormal frame $V_d$, possible since its Gram is real.
Then
\[
 \viewport{s_d(R_TG_T U)\ge s_d(R_TG_TP_S)\,
       s_d(V_d^\top Z_0)/\|Z_0\|.}
\]
The last ratio is bounded below by an inverse polynomial with
probability at least $1/2$. Indeed the denominator is polynomial with
probability at least $9/10$ by its squared Frobenius norm, and the
numerator is at least $d^{-1/2}$ times the least distance of a column
of a square Gaussian matrix to the span of the others. Those distances
each have law $|N(0,1)|$, and a union bound suffices. Integrate the
estimate for the random frame to deduce \eqref{low:E:1}, with $b=b_0/2$
and a factor two in failure probability. If $n<d$ the result holds with
singular value zero. Polynomial losses are absorbed by $T\gg\log K$.
This avoids paying the entropy of all coordinate subspaces in the
patch.

\subsection{Restricted sources on the entire patch}\label{low:E:s3}

With the same hypotheses and a further decrease of the volume
coefficient, the bounds \eqref{eq-B20-20-747} hold on
\begin{equation}\label{low:E:8}
 \viewport{\mathcal V_x=\operatorname{ran}P_S+\mathbb C e_x
 \quad\text{for every }x,
 \qquad \|v\|_{\mathscr B}^2=v^*\Im G_T v+e^{-b'T}\|v\|^2,}
\end{equation}
where $b'>0$ can be sufficiently small depending on $a$. The constants
for \eqref{eq-B20-20-747} can be taken at most three times those in
\eqref{eq-A17-17-651} in the corresponding units, independent of
$a,b'$. One may also impose $s_d(R_TG_TP_S)\le e^{-10b'T}$ by
decreasing $b'$. The error probability is again at most $V^{-D_0}$,
choosing the volume coefficient last.

Take $t_0=\delta T$ with $\delta>0$ fixed small enough for the
regularizer in \eqref{eq-A17-17-651} after a restart there to be at
most $e^{-T/200}$ at $T$. Apply \eqref{low:E:1} ending at $t_0$. At
this time choose a real orthonormal eigenbasis of the compressed
imaginary part on $S$, in decreasing eigenvalue order. Let $L$ denote
the first $d-1$ directions (or all if fewer), and write $v_j$ for the
remaining directions, identified with their inclusions. These are
measurable at $t_0$ by spectral calculus and a fixed Gram--Schmidt
rule. For a remaining vector $v$, set
\[
 \viewport{r_s=\|R_sG_sv\|^2,\qquad f_s=\|R_sG_sv\|_{4,c(s)}^4.}
\]
Then $r_{t_0}\le e^{-2bt_0}$, and
\begin{equation}\label{low:E:9}
 \viewport{f_{t_0}=e^{-t_0}\sum_z|(G_{t_0}v)_z|^4
 \le K\max_z y_z^{-1}\,\|G_{t_0}v\|_\infty^2\, r_{t_0}
 \le e^{o(t_0)}r_{t_0}}
\end{equation}
by \eqref{eq-A17-17-634}, \eqref{eq-A17-17-652} and the support size.
This is exactly where a polynomial support helps.

We claim $r_T\le e^{-bt_0/2}$ on every such vector with the same
probability convention. Use the order-zero argument of
Section~\ref{sc-A17-9}, equivalently \eqref{re:dynamics}, setting
$B_s'=r_s+e^{-3bt_0/4}$ with a constant regularizer. For clarity the
stopped estimates are
\[
 \viewport{|\operatorname{drift}r|\le C r/\sqrt K,\quad
 d\langle r\rangle/ds\le C f/K,\qquad
 \operatorname{drift} f\le-f+C\sqrt f\,r+ C K^{-1/2} f^{3/4}\sqrt r,
 \quad d\langle f\rangle/ds\le C f^2/K.}
\]
They use the common operator and row bounds only. For $f/(B')^2$ the
initial value is $o(1)$ by \eqref{low:E:9}, and up to any fixed large
ceiling $H$ the bracket rate is $O_H(1/K)$. By It\^o division its drift
is bounded by $-f/(2(B')^2)+H/16$ for large enough $H,K$. As in
\eqref{low:E:5} the unit-interval argument excludes contact except with
probability $O((1+T)e^{-c_H K})$. Up to this stop, $\log B'$ has upper
drift $C/\sqrt K$ and bracket rate $C_H/K$. Thus an increase exceeding
$bt_0/8$ has probability $\le\exp(-c_{b,\delta} KT)$ for large $K$.
This proves the claim after a polynomial union.

At $t_0$ prescribe all spaces
\[
 \viewport{L+\mathbb C e_x+\mathbb C v_j+\mathbb C v_k}
\]
for \eqref{eq-A17-17-651}, allowing empty additions. The dimension fits
by taking $a$ smaller than half the permitted coefficient. Their number
is polynomial times $V$. Write
$\|v\|_0^2=\|R_TG_Tv\|^2+e^{-T/200}\|v\|^2$. The \eqref{eq-A17-17-651}
bounds hold on each of these spaces with this norm. For any
$v\in\mathcal V_x$, decompose
\[
 \viewport{v=v_*+\sum_j u_j v_j,\qquad v_*\in L+\mathbb C e_x,
 \qquad \sum_j|u_j|^2\le\|v\|^2.}
\]
When $x\in S$ take $v_*\in L$, so the decomposition is orthogonal in
either case. If $b'<\min(b\delta/8,1/1000)$, then
\[
 \viewport{\sum_j |u_j|\,\|v_j\|_0
 \le \sqrt{|S|}\big(e^{-bt_0/4}+e^{-T/400}\big)\|v\|
 =o(1)\|v\|_{\mathscr B},
 \qquad \|v_*\|_0\le(1+o(1))\|v\|_{\mathscr B}.}
\]
Expand the output estimate linearly and the pairing estimate in both
variables. Each resulting term is covered by one of the prescribed
spaces. This proves \eqref{low:E:8} on the full space for the required
orders and both orientations. Choose $a$ small after fixing the source
constants, then $\delta$ small after fixing the restart coefficient in
\eqref{eq-A17-17-651}, and then $b'$ small after both. In particular
increasing the regularizer does not increase the constants.

\subsection{Trace norm in the scattering estimate}\label{low:E:s4}

We apply Section~\ref{ch-B20} when both frozen inverse tests hold.
Assume all of that section's geometric and stopped hypotheses except
the dimension bound on the patch. Suppose \eqref{low:E:1},
\eqref{low:E:8} hold on the full support $S$ of the proposed change
$\Delta$. Use $b'$ in place of $1/200$, and take $0<\tau\le b'/200$,
with the remaining restrictions of Section~\ref{sc-B20-1}, and
$0<\alpha\le\tau/100$. Take the time to absorb polynomial factors as in
that section. Then \eqref{eq-B20-20-749}--\eqref{eq-B20-20-752} follow
with the small parameter $d/K$ in place of
$\operatorname{rank}(\Delta)/K$, up to a fixed constant. All constants
in this substitution can be fixed independently of $a,b'$. In
particular \eqref{low:E:1} need only be used for large patches. Where a
smaller actual rank is available, the original estimate with that rank
still applies.

In fact, on the whole support use
\[
 \viewport{B_0=(P_S^*\Im G P_S)^{1/2},\qquad
 B_e=(B_0^2+e^{-b'T}I)^{1/2},\qquad
 S_b=\Delta-\Delta G^b\Delta,}
\]
restricting $S_b$ to that support. The hypotheses and the identity
preceding \eqref{eq-B20-20-755} give
\[
 \viewport{\|B_0S_bB_0\|\le1,\quad
 \|S_b\|\le e^{6\tau T},\quad
 \|B_e\|\le 2e^{\alpha T},\quad
 \|B_eS_bB_e\|\le 2 .}
\]
Let $P$ select the first $d-1$ eigenvectors of $B_0$ or the whole space
when smaller. Equation \eqref{low:E:1} gives
$\|(I-P)B_e\|\le2e^{-b'T/2}$. Splitting on the left of the scattering
product thus yields
\begin{equation}\label{low:E:10}
 \viewport{\|B_e S_b B_e\|_1
 \le 2d+4|S|e^{(-b'/2+6\tau+\alpha)T}\le 2d+o(1).}
\end{equation}
The norm on the left is the trace norm. The identity
\eqref{eq-B20-20-755} still holds since $14\tau<b'$. All products
without a differentiated change in the commutator of $C^b-C$ have
middle operator given by a product of factors $B_eS_bB_e$ and bounded
derivative pairings from \eqref{low:E:8}, including at least one
scattering factor. Use \eqref{low:E:10} once and ordinary operator
bounds on every other factor. Products with a differentiated change
instead have polynomial-dimensional middle factor and its operator
bound $e^{-T/8}$ from \eqref{eq-B20-20-758}, after normalization of the
two outside maps. Hence their middle trace norm is $o(1)$. The cellwise
expansion for \eqref{eq-B20-20-762} retains the same spatial factor in
both estimates. Cycling a trace in the proof of \eqref{eq-B20-20-763}
now costs $O(d)$ by trace duality. This is the sole step using the rank
charge there. Subsequent contractions and the energy comparison use the
result of \eqref{eq-B20-20-763}. The column argument
\eqref{eq-B20-20-761} and restart estimates use the norm bounds only.
This proves the substitution.

If a support has large diameter but is a union of $m$ small-diameter
sets, applying \eqref{low:E:1} separately to their coordinate
inclusions gives a trace estimate of order $md$ in \eqref{low:E:10} by
projecting onto the sum of the retained \textbf{input} subspaces. The
error in $\|B_0(I-P)\|$ increases by at most $\sqrt m$. This does not
provide a bound independent of $m$. The proof of \eqref{low:E:8} as
written for the entire support requires the retained dimension to fit
the limit in Section~\ref{sc-A17-7}. It works for bounded $m$ by
choosing $a$ correspondingly smaller.

\subsection{Smaller charges and multiple clusters}\label{low:E:s5}

The parameter $a$ in \eqref{low:E:1} can decrease to zero, for instance
$a=K^{-\sigma}$ with fixed $0<\sigma<1/2$, under the additional scale
conditions
\begin{equation}\label{low:E:11}
 \viewport{a^2T\longrightarrow\infty,\qquad i+\log K=o(aT).}
\end{equation}
Keep $\lambda$ small and fixed. Then $b=c_*a$, $b'=c_{**}a$ work with
fixed positive constants, and all the failure powers hold at $p\le
c_{\rm vol}K$, choosing $c_{\rm vol}$ small independently of $a$. Here
we keep the diameter condition of Section~\ref{low:E:s2}. In the
application of Section~\ref{low:E:s4} one must also scale $\tau$ and
$\alpha$ with $a$, keeping the strict inequalities there and absorbing
polynomials in the exponential margins.

The only short-time probability in need of an improvement is \eqref{low:E:5}. In fact
\begin{equation}\label{low:E:12}
 \viewport{d\langle F/d^2\rangle/dt\le C/K.}
\end{equation}
For the contribution of $2L_xw_x^\top$ to $\sum_x\bar u_xN_x/c_x$, sum
first over columns $j$ and let $v_{xj}=\bar u_x W_{xj}/c_x$. H\"older
in the density coordinates gives
$\|v_{\cdot j}\|_{4/3,c}\le F^{1/2}\|W_{\cdot j}\|_{4,c}$.
By \eqref{eq-A4-4-72} and the mixed norm bound,
\[
 \viewport{\mathbf E_0\big|v_{\cdot j}^\top C[\xi]W_{\cdot j}\big|^2
 \le (C/K)\|C^\top v_{\cdot j}\|_{4,c}^2\|W_{\cdot j}\|_{4,c}^2
 \le C F/K.}
\]
The triangle inequality in mean square bounds the sum by $C
d\sqrt{F/K}$ in root mean square. For the term with $E$ the same
triangle inequality gives $C\sum_x |u_x|l_x/(c_x\sqrt K)\le C\sqrt{F
D_2/K}$. This proves \eqref{low:E:12}. Hence the cost in
\eqref{low:E:6} improves to $O((1+T)e^{-c_\varepsilon K})$. The log
field and entry ceilings in \eqref{eq-A17-17-634},
\eqref{eq-A17-17-652} are $o(aT)$ on the final fixed fraction of the
interval by \eqref{low:E:11}, since the additional terms are bounded by
$C(\sqrt T+T/\sqrt K)$. The remaining drift and endpoint errors in
\eqref{low:E:7} are then absorbed as before. The exponents in the
martingale errors in \eqref{low:E:7} and after \eqref{low:E:9} are both
at least $c a^2KT$, greater than every fixed multiple of $K$ for large
$K$. The regularized initial ratio in \eqref{low:E:9} is exponentially
small in $aT$, enough for the entire proof of Section~\ref{low:E:s3}.

In particular, allow a patch to be a disjoint union of $m$
small-diameter sets of polynomial total cardinality, all specified at
$i$. If $m a$ is sufficiently small then \eqref{low:E:8} holds on the
whole patch and \eqref{low:E:10} holds with $md$ in place of $d$.
Indeed the top spaces selected on the separate pieces at $t_0$ have
direct sum of dimension at most $md$. Use this direct sum as $L$ in
Section~\ref{low:E:s3}. Every discarded basis vector is supported on an
individual piece and satisfies \eqref{low:E:9}. At the end use the
projection argument of Section~\ref{low:E:s4} with $\sqrt m$ absorbed
into the exponential margin. The diameter of the entire union is
irrelevant for this estimate. The hypotheses on the range of the actual
change in Section~\ref{ch-B20} still apply to differentiated changes.

The condition $i+\log K=o(aT)$ in \eqref{low:E:11} suffices for the central
schedule. For the later diagonal rounds in the transition range,
Section~\ref{trn:entries} verifies the two estimates on the scale
$aT$ directly, using the improved entry bounds after the previous
successful test.

\section{Two independent diagonal perturbations}\label{startH}

We prove the finite-dimensional probability estimate used for a
diagonal test in Sections~\ref{inner:compare} and~\ref{trn:comparison}.
We first state it with an elementary sufficient bound on singular
values. Both applications use the more general hypothesis \eqref{low:H:8}
on exterior products, supplied by \eqref{growth:required}.
The first perturbation preserves many directions on every list.
The second tests the equation on those directions.

\subsection{The frozen comparison}\label{low:H:s1}

Write $C$ for the compression of the reference resolvent $G^{\rm a}$ to
a set of $n$ sites, including a buffer for the lists, and $B$ for the
restriction of $(\Im G^{\rm a})^{1/2}$ to the same input sites. Thus
$B^*B=\Im C>0$. We use this notation locally. The large correction in
this comparison must be diagonal. A separate low-rank correction is
allowed. Both can be added in the same test.

Let $R\to\infty$, $\log n=o(R)$, $k\to\infty$, $k\le n$. Assume
$\log^+(\|C\|+\|B\|)=o(R)$. Let $\mathscr D$ be a deterministic family
of sets of sites, with $\log|\mathscr D|=o(kR)$. For every
$D\in\mathscr D$ suppose there is an orthonormal $n\times k$ frame
$U_D$ supported on $D$ such that
\begin{equation}\label{low:H:1}
 \viewport{s_k(BU_D)\ge e^{-o(R)}.}
\end{equation}
Here and below $s_j$ are decreasing singular values and the little-oh
bounds are uniform. Fix an offset $d\in\mathbb R^n$. Take independent
centered real Gaussian vectors $X,Z$ with independent coordinates of
respective standard deviations $\sigma$ and $e^{-20R}$, with
$|\log\sigma|=o(R)$. Assume there is a diagonal $W=[w]$, with $w_i\ge
|d_i|+\sigma Rn$, such that
\begin{equation}\label{low:H:2}
 \viewport{\begin{aligned}
 &\log^+(\|W\|+\|W^{-1}\|)=o(R),\\
 &\left(\mathcal H+1\right)
       \big(1+\log n+\log^+(\|W\|/\sigma)\big)=o(kR),\\
 &\mathcal H=\sum_{i=1}^n \log(1+4s_i(W^{1/2}CW^{1/2})).
 \end{aligned}}
\end{equation}
We will also use the extra margin in the first test
\begin{equation}\label{low:H:3}
 \viewport{k\,\mathcal L\big(1+\log n+\log^+(\|W\|/\sigma)\big)=o(kR),
 \qquad
 \mathcal L=1+\log^+\!\left(\|B\|\sqrt{\|W\|\|W^{-1}\|}\right)
               +\max_D\log^+(1/s_k(BU_D)).}
\end{equation}
For the version used below, keep the first two lines of \eqref{low:H:2} and
the entire condition \eqref{low:H:3}, taking $\mathcal H$ from \eqref{low:H:8}.

Put $L=I+[d+X]C$. Let $\mathcal U$ be a fixed complex space of
dimension at most $k/300$. Except with probability $e^{-c kR}$, for an
absolute $c>0$, there is no pair $\eta\in\mathbb C^n$, $f\in\mathcal U$
satisfying
\begin{equation}\label{low:H:4}
 \viewport{\begin{aligned}
 &\|\eta\|+\|f\|\le e^{o(R)},\qquad
   \|B\eta\|+\|L\eta+[Z]C\eta-f\|\le e^{-90R},\\
 &\min_{i\in D}|(C\eta)_i|\ge e^{-R}\quad\text{for some }D\in\mathscr D .
 \end{aligned}}
\end{equation}
The deterministic $o(R)$ bound in \eqref{low:H:4} may be replaced by $R/100$.
All constants in this statement are independent of the rank of $[d]$.
The estimate is valid for any fixed choices of the data after
conditioning, provided $X,Z$ remain independent with the specified laws
in the ambient conditional space. In particular the good part of a
section can be bounded using the entire Gaussian measure of
\eqref{low:H:4}.

\subsection{Preserving directions under the first perturbation}\label{low:H:s2}

Fix $D$ and write $U=U_D$. Choose an orthonormal frame $V$ of the image
of $BU$. The polynomial
\[
 \viewport{F(x)=\det\begin{pmatrix} I+[d+x]C&U\\-V^*B&0\end{pmatrix}}
\]
is affine in each real coordinate separately. At $x=-d$ its absolute
value is at least $s_k(BU)^k$. This value is used only as an algebraic
interpolation point. No event involving a Gaussian draw near $-d$ is
required.

Let $A=W^{1/2}CW^{1/2}$. For arbitrary complex diagonal shifts $v$ with
$|v_i|\le 4 w_i$, conjugating the first $n$ rows and columns by
$W^{-1/2},W^{1/2}$ turns $I+[v]C$ into $I+[v/w]A$. A bordered
determinant of order $j$ with any orthonormal frames replacing $U,V$
has modulus at most
\begin{equation}\label{low:H:5}
 \viewport{e^{\mathcal H}\big(\|BW^{1/2}\|\|W^{-1/2}\|\big)^j.}
\end{equation}
Indeed take the exterior product of the $j$ right columns and of the
$j$ bottom rows. After unitary changes of basis the remaining minor is
bounded by the product of the first $n-j$ singular values of
$I+[v/w]A$. Each is at most $1+4s_i(A)$.

We give the needed extrapolation estimate explicitly. Except with
probability $2n\exp(-R^2n^2/2)$ we have $|X_i|\le\sigma Rn$. For one
ordered set $S$ of distinct indices, successively differentiate $F$ in
those indices. For any affine function $a+bX_i$, even with complex
coefficients, the conditional expectation of
\[
 \viewport{\left|\frac{b}{a+bX_i}\right|^{1/2}}
\]
is at most $C_0\sigma^{-1/2}$. This follows by projecting $-a/b$ to the
real axis and integrating the inverse square root against a
one-dimensional Gaussian. If $b=0$ take the ratio zero. The product of
the consecutive ratios telescopes. All later derivatives in the chain
are independent of the first variable, so induction gives
\begin{equation}\label{low:H:6}
 \viewport{\E\left|\frac{\partial_S F(X)}{F(X)}\right|^{1/2}
        \le (C_0/\sqrt{\sigma})^{|S|}.}
\end{equation}
A zero derivative contributes zero, and a nonzero polynomial vanishes
on a set of measure zero. Markov's inequality and a union over subsets
show, except with probability $2e^{-kR/1000}$, that simultaneously
\[
 \viewport{|\partial_S F(X)|\le |F(X)|e^{kR/500}(C_1 n^4/\sigma)^{|S|}.}
\]
For example the sum of the failure probabilities is bounded by
$e^{-kR/1000}\sum_{j\ge1}\binom nj(C_0/(\sqrt{C_1} n^2))^j$.

Expand $g(t)=F(X-t(X+d))$ about zero. On $|t|\le2$ the shift is
$(1-t)(X+d)$, so \eqref{low:H:5} gives $|g|\le e^{\mathcal H+k\mathcal
L}$. Take
\[
 \viewport{N=\left\lceil 10(1+\mathcal H+k\mathcal L)\right\rceil .}
\]
Cauchy's estimate shows that at $t=1$ the tail past $N$ is bounded by
half of $s_k(BU)^k$. The sum through $N$, using multiaffinity and the
derivative bounds, is bounded by
\[
 \viewport{|F(X)|\exp(kR/500)\left(2+C_1 n^5\|W\|/\sigma\right)^{N+1}.}
\]
By \eqref{low:H:2} and \eqref{low:H:3}, the logarithm of the last power
is $o(kR)$. Consequently $|F(X)|\ge e^{-kR/100}$, simultaneously for
every specified list after a union bound. This is where control of the
growth on the complex disk replaces a degree cost proportional to $n$.

Almost surely $L$ is invertible since its determinant equals one at
$-d$. The Schur determinant formula yields
\[
 \viewport{|F(X)|=|\det L|\ |\det(V^*BL^{-1}U)|.}
\]
Write $s_i=s_i(BL^{-1}U)$, and put $j=\lfloor k/2\rfloor$.
By choosing the right and left frames for its first $j$ singular values
in \eqref{low:H:5},
\[
 \viewport{|\det L|\prod_{i\le j}s_i\le e^{\mathcal H+j\mathcal L}.}
\]
On the other hand $|\det L|\prod_{i\le k}s_i\ge |F(X)|$. Dividing
cancels $|\det L|$ and gives
\[
 s_{j+1}^{k-j}\ge\prod_{j<i\le k}s_i
 \ge\exp\{-kR/100-\mathcal H-j\mathcal L\}.
\]
Since $\mathcal H+k\mathcal L=o(kR)$ and $k-j\ge k/2$, we have
$s_{j+1}\ge e^{-R}$ for large parameters.

\subsection{Removing the ill-conditioned directions}\label{low:H:s3}

Apply the extrapolation in Section~\ref{low:H:s2} once more to
$F_0(x)=\det(I+[d+x]C)$ with the same deviation parameter $kR$.
Here $F_0(-d)=1$ and the bound on the disk is $e^{\mathcal H}$,
by \eqref{low:H:5} with border size zero. Truncating at
$\lceil10(1+\mathcal H)\rceil$ makes the tail at most $1/2$.
By \eqref{low:H:6} and the second line of \eqref{low:H:2} we obtain,
except with probability $e^{-c kR}$,
\[
 1/2\le |\det L|\,\exp(kR/500+o(kR)),\qquad
 |\det L|\ge \exp(-kR/400).
\]
Put $m=\lceil k/300\rceil$. On the same coordinate cutoff,
$W^{-1/2}LW^{1/2}=I+[(d+X)/w]A$. Taking the exterior power
of order $n-m$ in this similarity gives
\[
 \prod_{i=1}^{n-m}s_i(L)
 \le e^{\mathcal H}\big(\|W\|\|W^{-1}\|\big)^{m/2}
 =e^{o(kR)} .
\]
Indeed the product for the conjugated matrix is bounded by
\eqref{low:H:8}, which also follows from the original definition
of $\mathcal H$. In the two diagonal factors the products of all
$n$ singular values cancel, leaving only $m$ ratios. If $m$ singular
values were below $e^{-R}$, the determinant would be at most
$e^{-mR+o(kR)}$, a contradiction. Thus the truncated
inverse $J$ which keeps singular values of $L$ at least $e^{-R}$
satisfies
\begin{equation}\label{low:H:7}
 \viewport{\|J\|\le e^R,\qquad \dim\ker(JL)< k/300,\qquad
 s_{\lfloor .48k\rfloor}(B J 1_D)\ge e^{-R}.}
\end{equation}
In the last inequality $1_D$ denotes coordinate inclusion. It follows
from Section~\ref{low:H:s2} since truncating the inverse changes it by
a map of rank less than $k/300$.

\subsection{The second perturbation and the witness}\label{low:H:s4}

Condition on $X$ satisfying \eqref{low:H:7}. We may assume
$\|Z\|_\infty\le Rn e^{-20R}$ by the same Gaussian tail. If
\eqref{low:H:4} holds, set
$v=(I-JL)\eta\in\ker(JL)$ and $\omega=C(Jf+v)$. Then, for large
parameters,
\[
 \viewport{\|\eta-Jf-v\|\le e^{-18R},\quad
 \|\omega-C\eta\|\le e^{-17R},\quad
 \|B(Jf+v)-BJ[\omega]Z\|\le e^{-35R}.}
\]
For the last estimate multiply the equation in \eqref{low:H:4} by $J$,
use the bound on $B\eta$, and replace $C\eta$ by $\omega$ in the term
containing $Z$. Cover the two balls for $f$ and $v$ of radius
$e^{R/100}$ in their complex spaces by nets of mesh $e^{-40R}$. Their
total log cardinality is at most $2(2k/300)(41R)<.55kR$. On the cutoff
all the maps in the last display have Lipschitz constant at most
$e^{2R}$ as functions of the net parameters. The chosen net point
therefore satisfies
\[
 \viewport{\min_{i\in D}|\omega_i|\ge \tfrac12 e^{-R},\qquad
 \|B(Jf+v)-BJ[\omega]Z\|\le e^{-34R}.}
\]
By \eqref{low:H:7}, $BJ[\omega]$ has at least $\lfloor .48k\rfloor$ singular
values above $e^{-3R}$. As a map of \emph{real} inputs into a real
Euclidean space of twice the output dimension, at least $\lfloor
.48k\rfloor$ singular values exceed $e^{-3R}/\sqrt2$. Indeed its real
Gram is the average of the complex Gram and its conjugate, and both are
positive semidefinite. Orthogonally diagonalize the real Gram and use
the maximum one-dimensional Gaussian density on each retained input.
The probability for one net point is at most
\[
 \viewport{(C_3 e^{-34R+20R+3R})^{\lfloor .48k\rfloor}\le e^{-4kR}.}
\]
This pays both the parameter nets and all lists, proving \eqref{low:H:4}.

\subsection{The exterior product hypothesis}\label{low:H:s5}

In the proof of \eqref{low:H:5}, only minors of orders $n-j$ for $0\le j\le k$
are used. Thus we may replace the last line of \eqref{low:H:2} by the following
condition on some $\mathcal H\ge0$. For $A=W^{1/2}CW^{1/2}$ and
every complex diagonal $D_0$ of norm at most four, require
\begin{equation}\label{low:H:8}
 \viewport{\max_{0\le j\le k}\ \prod_{i=1}^{n-j}s_i(I+D_0 A)\le \exp(\mathcal H).}
\end{equation}
Indeed \eqref{low:H:8} bounds the minor after the unitary changes of basis in
\eqref{low:H:5}. The same product estimate with $j=\lceil k/300\rceil$ controls the truncation in Section~\ref{low:H:s3}. In particular
one need not estimate the sum of logarithms in the last line of \eqref{low:H:2}
when applying \eqref{growth:required}.

For the Anderson model the reference realization is fixed once for
the entire section of Gaussian coordinates under consideration.
The offset includes the diagonal residual and the two fixed reference
increments. The range of the remaining signed change and a possible
singleton forcing give $\mathcal U$. The identity
\eqref{low:I:12} for the exact source at the comparison realization,
together with Ward's identity, gives the two small residuals in
\eqref{low:H:4}. The two perturbations come from disjoint time intervals.
Their joint law before restriction to the section gives the
probability bound even when their values influenced earlier
test outcomes.

\section{Exterior products through successive mergers}\label{startG}\label{startF}\label{startN}

A diagonal perturbation can involve many more than $K$ sites. To bound
the bordered determinants in Section~\ref{startH}, we first control a
smooth trace of the weighted resolvent up to the second return. For each
later increment we use the cover available one step before its starting
time. On each member of that cover, \eqref{low:E:1} selects a small
space of inputs. The increment between two discarded inputs is negligible
even when the inputs belong to different members. This allows us to pay
for the other blocks by their rank, using the entry bounds at the end
of that particular increment.

\subsection{Schedules, candidates and the growth estimate}

Use the scaled variables of Section~\ref{startE}, with
$\Lambda=\log M$, $M/\Lambda\lesssim K\lesssim M$,
$p=1+\log V\le c_{\rm vol}K$ and warm endpoint $i_w=60\Lambda-\log Y$.
Take $D=M^{.0001}$. The central calculation also holds with $D=M$.
In both schedules the ordinary times are
$T_j=C_1\Lambda R_*^{j-1}$, with $C_1,R_*$ large fixed constants.
Write $T_\ell^-$ for the observation immediately before the proposed
diagonal test. The two choices are as follows.
\begin{itemize}
\item In the central region $K\asymp M/\Lambda$. End the ordinary
times at the first $T_J\ge M D^{-.00136}$ and take
$\ell=J+1$, $T_\ell=M D^{-.00010}$.
\item In the transition region end the ordinary times at the first
$T_H\ge M D^{-.04}$. Put $T_{H+l}=t_l=T_H D^{.00006l}$ for
$1\le l\le500$ and allow any $H<\ell\le H+500$.
\end{itemize}
Assume the last time of the schedule is $o(p)$. This holds for
$p\asymp bK$ with sufficiently small fixed $b>0$, and also for
$p\asymp M D^{-.00005}=o(K)$.

Work on the common stopped evolution of Section~\ref{startE}.
We use its low row and mixed operator bounds, $\|Q\|\le1/8$,
recovery of the high bounds on a terminal portion of each continuous
interval, fresh Brownian increments after each restart and the transfer
bounds at earlier accepted returns. At $i_w$ we use $y\asymp1$ and
the passive diagonal estimate \eqref{low:C:11}.
All probability estimates below bound intersections with the stated
conditions through the time under consideration. They use no test
outcome at $T_\ell$.

Given the warm history, take a candidate component $S$ with
$B(S)\lesssim_*p$. Let $F$ consist of its residual support and
the $M^2$ buffer, and extend the marked diagonal $d_S$ by zero
to this set. Write $P$ for
coordinate inclusion on $F$. For now set $n=|F|\le M^A$. Prescribe
diagonal weights $W=[w]\ge0$ at the warm endpoint, with
$\sum_{x\in F}w_x\le K^{1.1}$. In particular, for
$w_x=2|d_{S,x}|+M^{-D_3}$, $D_3>A+10$, the marked diagonal bound
gives
\[
 \sum_{x\in F}w_x
 \lesssim_* K^{.02}D^{.0001/32}p+M^{A-D_3}\le K^{1.1}.
\]
For each $1\le j\le\ell-2$ require a cover by $m_j$ sets of diameter
at most $M^{A_{\rm diam}}e^{12 T_j}$, with
\begin{equation}\label{growth:covers}
 m_j\lesssim_*
 \begin{cases}
    M D^{-.00074}/T_j & \text{in the central region},\\
    p\min\{D^{-1.4},\Lambda^2/T_j\} & \text{in the transition region}.
 \end{cases}
\end{equation}
Here $A,A_{\rm diam}=O(1+C_1)$ are fixed before $R_*$. At $j=1$
the weaker bounds $O_*(M D^{-.00074})$ and $O_*(pD^{-1.4})$,
respectively, suffice. Require also that each restoration at $T_j$,
$j<\ell$, is at distance at least $e^{9.9T_j}$ from $F$.

Start with the at most $\exp(C_Fp)$ possible sets of bounded tree
cost from Section~\ref{startD}. At warm time discard those violating
the bounds on $B(S)$, the weights or the size, and those having no
qualifying covers. Choose the first qualifying cover in a fixed order
at each level and partition $F$ by assigning overlaps to the first
covering set. The earlier components
of any reached $S$ on the counting estimates supply such covers.
Their diameters include the buffer since the number of tiles is
polynomial and the earlier edges have length at most $e^{11T_j}$
apart from the first index rule. Distinct components have at least a
supertile side between them at the first return and more than
$e^{10T_j}$ thereafter. For the separation condition, stop a candidate
just before applying the first nonremote restoration. Set subsequent
test integrands to zero. This procedure needs no union over histories
of return decisions.

Write $Z_t=W^{1/2}P^*G_tP W^{1/2}$ and
$\Pi_q(A')=\prod_{\alpha=1}^q s_\alpha(A')$, where the singular values
decrease and $\Pi_0=1$. The budgets we shall use are
\begin{equation}\label{growth:budgets}
 \mathcal H=
 \begin{cases}
    M^2D^{-.00060} & \text{in the central region},\\
    M^2D^{-.3}     & \text{in the transition region}.
 \end{cases}
\end{equation}
For any prescribed $D_0>0$, take $c_{\rm vol}$ sufficiently small.
Except for additional probability at most $V^{-D_0}$, simultaneously
for all surviving candidates and observation times on the common stops,
\begin{equation}\label{growth:required}
 \sup_{\substack{D'\ {\rm complex\ diagonal}\\ \|D'\|\le4}}
 \ \max_{0\le r\le\min(n,K)}
       \Pi_{n-r}(I+D'Z_{T_\ell^-})\le e^{\mathcal H}.
\end{equation}
One may include a further site $x\notin F$ at observation, using the
enlarged $P,W,n$ in this formula. Its weight can be arbitrary in
$[0,K^{1.1}]$ and no earlier separation is required for $x$.

\subsection{Entries along a surviving patch}

\noindent\textbf{Proof of \eqref{growth:required}.}
The goal of this step is to obtain \eqref{growth:local} by following
the same sites across all the intervening jumps. For $s=T_j$, the
column estimate preceding \eqref{eq-B20-20-781} gives
\begin{equation}\label{growth:jump}
 \|(G_{s^+}-G_{s^-})P\|\le \exp(-\delta e^s)
\end{equation}
for a fixed $\delta>0$. We recall why this applies also after a previous
diagonal test. The trace bound in Section~\ref{startE} preserves the
segment derivative estimate \eqref{eq-B20-20-768}, hence
$\|\bar Q\|\le (1+1/8)/2<1$ for the averaged derivative. The exponential
conjugation of Section~\ref{sc-B20-5} at rate $\sigma=e^{-3s/2}$
uses the polynomial range and row sums and the two endpoint field bounds.
Conjugating $I-\bar Q$ by the weight $e^{-e^{-7s}\operatorname{dist}(x,\cdot)}$
changes each Schur sum by at most $C e^{3s/2}e^{-7s}\sigma^{-3}=O(e^{-s})$.
For $x$ within $e^{8s}/4$ of $F$ the forcing within $e^{8s}/4$ of $x$
is bounded by $\exp(O(p+s)-\sigma e^{8s}/2)$ by the inverse identity.
Farther away the weight gains $e^{-e^s/4}$. Since $e^{T_1}\gg p$,
the field difference is doubly exponentially small on this neighborhood.
Applying the inverse identity to columns supported on $F$ gives
\eqref{growth:jump} for the full restored sum.

For $x,z\in F$ this bounds the jump in $G_t(x,z)$. By
\eqref{eq-B20-20-745} and \eqref{eq-B20-20-749} the reciprocal
imaginary parts at the two endpoints are at most $e^{Cs}$, so
the absolute jump in $\log y_t(x)$ is at most $e^{Cs-\delta e^s}$.
All these errors sum to $o(1)$ over the $O_*(\Lambda)$ returns.

On a continuous interval put $u_x=R_tG_t e_x$.
In the present units \eqref{eq-A4-4-70}, \eqref{eq-A4-4-72} and
\eqref{eq-A4-4-80} give, with $\E_0$ denoting contraction per unit
time,
\begin{equation}\label{growth:noise}
 \begin{aligned}
 \dd G_t(x,z)&=-u_x^\top[\xi]u_z
          +u_x^\top\mathcal V u_z\,\dd t,\qquad
                \|\mathcal V\|\lesssim_* K^{-1/2},\\
 \E_0|v^\top[\xi]v'|^2
 &\le \frac{C_*}K\sum_a\frac{|v(a)v'(a)|^2}{c_t(a)}
 \le \frac{C_*}K\|v\|_{4,c_t}^2\|v'\|_{4,c_t}^2 .
 \end{aligned}
\end{equation}
Ward gives $\|u_x\|^2=y_t(x)$ and the row estimate gives
$\|u_x\|_{4,c_t}^4=K\beta_t\sum_a|G_t(a,x)|^4\le J_0 y_t(x)^2$.
Thus the absolute drift and bracket rate of $G_t(x,z)$ are bounded by
$C_*\sqrt{y_t(x)y_t(z)/K}$ and $C_*y_t(x)y_t(z)/K$ respectively.
Taking $z=x$ and applying It\^o's formula to the log imaginary part
bounds its absolute drift by $C_*/\sqrt K$ and bracket rate by $C_*/K$.

The continuous martingale parts concatenate across the adapted
restarts and their brackets add. For each endpoint $v\le T_\ell$ of
the schedule, a maximal inequality at threshold $C\sqrt v$ for
$\log y_t(x)$ costs $2e^{-c_*K}$ per site. Its drift integral is
$O_*(v/\sqrt K)=O_*(\sqrt v)$ since $v\le K$. Use
$Y_v=\exp(C_0(1+\sqrt v))$ as an extra upper stop for $y$ on $F$.
The integrated drift and bracket bounds for each entry on $F$ are
then $C_*vY_v/\sqrt K$ and $C_*vY_v^2/K$. A threshold
$CY_v\sqrt v$ for the real and imaginary martingales costs
$4e^{-c_*K}$ per pair. At $i_w$ the inverse norm is at most
$(\beta_{i_w}\min y_{i_w})^{-1}=M^{O(1)}$. Together with the jump
bounds this proves, including both sides of all earlier returns,
\begin{equation}\label{growth:local}
 \begin{aligned}
 \sup_{i_w\le t\le v^-}\ \max_{x\in F}|\log y_t(x)|
       &\le C_0(1+\sqrt v),\\
 \sup_{i_w\le t\le v^-}\ \log(2+\max_{x,z\in F}|G_t(x,z)|)
       &\le C_*(\Lambda+\sqrt v).
 \end{aligned}
\end{equation}
The second estimate uses survival of both endpoints. For arbitrary
output sites we will also need the global bounds on a single interval.

\subsection{A smooth trace at the second return}

The goal of this step is to obtain the two bounds
\begin{equation}\label{growth:trace}
 \Phi(Z^{(0)})\le K^{1.3},\qquad
 \sum_{x\in F}|Z^{(0)}_{xx}|\le K^{1.1+o(1)},\qquad
 Z^{(0)}=Z_{T_2^-},\quad
 \Phi(Z)=\tr\big((I+Z^*Z)^{1/2}-I\big).
\end{equation}
At $i_w$, write $C_w=RGR$. Since $\Im C_w^{-1}=-I$,
$C_w$ is normal and factors as
$|C_w|^{1/2}U_0|C_w|^{1/2}$ with $U_0$ unitary.
By the product inequality for Hilbert--Schmidt norms and
\eqref{low:C:11},
\[
 \|Z_{i_w}\|_1
 \le\big\||C_w|^{1/2}R^{-1}PW^{1/2}\big\|_{\HS}^2
 =\sum_{x\in F}w_x\frac{(|C_w|)_{xx}}{\beta y_x}
 \lesssim_*(\log K)\sum_{x\in F}w_x ,
\]
where $\|\cdot\|_1$ denotes trace norm. This also gives
$|\nu_{i_w}(x)|\lesssim_*\log K$ by taking unit weight at a single
site. The entry estimate in the proof of \eqref{growth:local}, now
starting from this bound and using $T_2=O_*(\Lambda)$, gives
$\sup_{i_w\le t\le T_2^-}\max_{x\in F}|\nu_t(x)|\le K^{o(1)}$.
This proves the second bound in \eqref{growth:trace}.

For the first bound, the gradient of $\Phi$ in the real
Hilbert--Schmidt pairing has operator norm at most one and its
Hessian satisfies $0\le\dd^2\Phi(Z)[L,L]\le\|L\|_{\HS}^2$.
Indeed $\Phi$ is half the trace of $f(x)=\sqrt{1+x^2}-1$ on the
Hermitian dilation with off-diagonal blocks $Z,Z^*$. The first
derivative pairs against $f'$ and in an eigenbasis the second derivative
of $\tr f$ on a Hermitian increment $B$ is
$\sum_{a,b}f'[\lambda_a,\lambda_b]|B_{ab}|^2$, using $f''$
at equal eigenvalues. This follows by differentiating polynomials,
then approximating $f''$ uniformly on compact intervals and integrating
twice. Now $|f'|\le1$, $0\le f''\le1$ and dilation doubles the squared
Hilbert--Schmidt norm.

Put $U=R_tG_tPW^{1/2}$ and $a_t=\|U\|_{\HS}^2=\sum w_xy_t(x)$.
By \eqref{growth:local}, $a_t\le K^{1.1+o(1)}$ through $T_2^-$.
On either continuous interval \eqref{growth:noise} gives
\[
 \dd Z_t=N+U^\top\mathcal V U\,\dd t,\qquad N=-U^\top[\xi]U.
\]
For the adjoint $B$ of the gradient we have
\[
 \E_0\|N\|_{\HS}^2+\E_0|\tr(BN)|^2\le C_*a_t^2/K .
\]
For the first term sum \eqref{growth:noise} over pairs of columns of
$U$, whose fourth norms squared are bounded by $C_*w_xy_t(x)$.
For the second, $|(UBU^\top)_{zz}|\le\sum_x|U_{zx}|^2$.
The covariance bound applied to this diagonal and the triangle
inequality in $\ell^2(c_t^{-1})$ give the same estimate.
The drift of $\Phi$ is therefore bounded in absolute value by
$C_*(a_t/\sqrt K+a_t^2/K)$ since
$\|U^\top\mathcal V U\|_1\le a_t\|\mathcal V\|$.
Its bracket rate is at most $C_*a_t^2/K$. The integrated bounds
are $K^{1.2+o(1)}$. At $T_1$ the change in $\Phi$ is at most the
trace norm of the jump, bounded by $nK^{1.1}\exp(-\delta e^{T_1})$
by \eqref{growth:jump}. Since $\Phi(Z_{i_w})\le\|Z_{i_w}\|_1$,
the scalar martingale inequality at threshold $K^{1.3}/2$ proves
\eqref{growth:trace} with additional error $O(e^{-K^{1.3}})$.

\subsection{A rank approximation for each increment}

The goal of this step is to obtain \eqref{growth:increments} for the
change from $s^-$ to $u^-$, where
\[
    i=T_{h-1},\qquad s=T_h,\qquad u=T_{h+1},\qquad 2\le h<\ell .
\]
For example, to control the first change from $T_2^-$ to $T_3^-$,
we use the level-one partition and run \eqref{low:E:1} between the
first and second returns. For general $h$ use the level $h-1$
partition of $F$. With $P_{F'}$ the inclusion on one part $F'$, we claim
\begin{equation}\label{growth:discard}
 s_d(R_{s^-}G_{s^-}P_{F'})\le e^{-b_0s},\qquad
 d=\lfloor a'K\rfloor ,
\end{equation}
where the singular value is zero for $|F'|<d$.
Here $a'>0$ is fixed and small and $b_0>0$ is fixed after $a'$.
This choice is independent of the decreasing fractions used for the
scattering estimate at the diagonal tests.

To check the fixed-ratio hypotheses of \eqref{low:E:1}, restart its
proof at $s_r=\theta s$ on the uninterrupted interval $[i^+,s^-]$.
The partition is already specified. Section~\ref{sc-A17-7} permits
the independent auxiliary frame used there. By
\eqref{eq-B19-19-738}--\eqref{eq-B19-19-739} and
Section~\ref{re:uniform}, the terminal bounds have recovered once
$s_r\ge203i$ in the present normalization and the fixed transient
times have elapsed. In \eqref{eq-A17-17-651} use the larger
unprimed regularizer
\[
 K^{-1}\exp\{C_\kappa(1+s_r)-\lambda(t-s_r)\},
 \qquad 0<\lambda\le1/100 .
\]
The low source constants fix $\lambda$ and $a'$ as in
Section~\ref{startE}. Decrease $a'$ also so that
$C_*d-c_*K\le-c_*K/2$ in the source probability estimate.
Let $\gamma_0>0$ be the resulting lower bound on the magnitude of
the negative drift per dimension of the log determinant on the last
quarter of the interval. Choose $\theta<1/8$ with
$(C_\kappa+1)\theta<\lambda/8$, and then $R_*$ large enough that
$\theta R_*\ge203$. The ratios $D^{.00006}$ between later
transition times eventually exceed $R_*$.

On $[i^+,s^-]$ the global entry, field and reciprocal imaginary part
have logarithms bounded by
\[
 C_*(1+i+\Lambda+\sqrt s+s/\sqrt K)
\]
by \eqref{eq-A17-17-634}, \eqref{eq-A17-17-652} and the restart
estimate in Section~\ref{re:uniform}. In particular the coefficient
of $1+i$ is fixed before $R_*$. Already at $s=T_2$, we may make
$i/s$, $(1+A)\Lambda/s$ and $(A_{\rm diam}\Lambda+12i)/s$
arbitrarily small by increasing $R_*$. For $t\ge s/2$ the regularizer
is exponentially small and the input error in the first commutator
is at most
\[
 (n\max_x y_t(x))^{1/2}
 \frac{M^{A_{\rm diam}}e^{12i}}{K e^{t/2}}\sqrt K e^{\lambda s/2}
 =o(1).
\]
The trace bound on the polynomial support makes the initial log
determinant at $3s/4$ at most $\gamma_0 ds/32$. Thus the argument of
\eqref{low:E:6}--\eqref{low:E:7} gives \eqref{growth:discard},
absorbing the polynomial loss from the random frame into the
exponential decay. Its extra failure probability per part is
$O_*(\operatorname{poly}(M)e^{-c_*K})$ for these fixed parameters.

Choose a measurable real orthonormal eigenbasis of
$P_{F'}^*\Im G_{s^-}P_{F'}$ in decreasing order. Retain its first
$\min(d-1,|F'|)$ vectors and discard the remaining basis vectors.
For any discarded $v$, identified with its inclusion, put
\[
 r_t=\|R_tG_tv\|^2,\qquad f_t=\|R_tG_tv\|_{4,c_t}^4 .
\]
By Ward and \eqref{growth:discard}, $r_{s^-}\le e^{-2b_0s}$.
As in \eqref{low:E:9},
\[
 f_{s^-}\le K\max_z y_{s^-}(z)^{-1}\,n
           \max_{x,z}|G_{s^-}(z,x)|^2 r_{s^-}\le e^{-1.8b_0s}.
\]
The maxima are over the entire host. The global bound just proved
absorbs the prefactor into $e^{b_0s/5}$ after increasing $R_*$.
By \eqref{growth:jump} both estimates hold at $s^+$ with an
additional factor two. Indeed $r$ is a quadratic form of $\Im G$
and $f^{1/4}=e^{-s/4}\|Gv\|_4$ on both sides of the jump.

We propagate these same basis vectors only until $u^-$. The needed
ratios are
\begin{equation}\label{growth:ratios}
 \frac{u}{s\sqrt K}=o(1),\qquad \frac{u}{s^2}=o(1).
\end{equation}
For $u=R_*s$ this follows from $s\ge T_2\to\infty$. On the last
central interval the ratios are $O_*(D^{.00126}/\sqrt K)$ and
$O_*(M^{-1}D^{.00262})$. From $h=H$ onwards in the transition
region they are at most $D^{.00006}/\sqrt K$ and
$M^{-1}D^{.04006}$ respectively. All tend to zero.

Take $B_t=r_t+e^{-3b_0s/4}$ with constant regularizer and
$X_t=f_t/B_t^2$. Initially $X_{s^+}=o(1)$. By \eqref{re:dynamics},
up to a large fixed ceiling $H_0$, It\^o division gives
\[
 \operatorname{drift} X_t\le -X_t/2+H_0/16,\qquad
 \dd\langle X\rangle_t/\dd t\le C_{H_0}/K .
\]
Indeed division of the leading terms costs at most
$-X_t+C_*\sqrt{X_t}$, and the remaining drift terms are
$O_{H_0}(K^{-1/2})$ using $r_t/B_t\le1$ and Cauchy--Schwarz
for the cross variation. On each unit interval a martingale
oscillation at most $H_0/100$ contributes at most $H_0/50$ after
damping, by integration by parts. Iteration from $X_{s^+}$ excludes
contact except with probability $O_*((1+u)e^{-c_*K})$.
On this stop $\log B_t$ has upper drift $C_*/\sqrt K$ and bracket
rate at most $C_{H_0}/K$. By \eqref{growth:ratios}, an increase
exceeding $b_0s/8$ costs at most $\exp(-c_*Ks^2/u)$.
Since $\log B_{s^+}=-3b_0s/4+o(1)$, throughout the interval
$r_t\le e^{-b_0s/2}$ and $f_t\le C_*e^{-b_0s}$.

For any two discarded vectors $v,v'$, including vectors from
different parts, \eqref{growth:noise} bounds the absolute drift of
$v^\top G_t v'$ by $C_*e^{-b_0s/2}/\sqrt K$ and its bracket rate
by $C_*e^{-b_0s}/K$. The drift integral is $o(e^{-b_0s/5})$ by
\eqref{growth:ratios}. The continuous change is $O(e^{-b_0s/5})$
except with probability $4\exp(-c_*K e^{3b_0s/5}/u)$.
The jump satisfies \eqref{growth:jump}. After a polynomial union
over pairs, the compression of $G_{u^-}-G_{s^-}$ to the discarded
space on both sides has norm at most $C_*n e^{-b_0s/5}$. All other
blocks together have rank at most twice the retained dimension,
by taking first the retained rows and then the remaining rows in
the retained columns.

Multiplying on both sides by $W^{1/2}$ preserves the rank bound
and costs at most $K^{1.1}$ in the error. Thus for fixed $A_1>A+3$
we obtain
\begin{equation}\label{growth:increments}
 \begin{aligned}
 Z_{T_{h+1}^-}-Z_{T_h^-}&=L_h+E_h,\qquad
 \rank L_h\le r'_h:=2d\,m_{h-1},\\
 \sum_{h=2}^{\ell-1}\|E_h\|&\le M^{-A_1},\qquad
 \log(2+\|Z_{T_{h+1}^-}\|)\le C_*(\Lambda+\sqrt{T_{h+1}}).
 \end{aligned}
\end{equation}
For the sum take $R_*$ so large that
$b_0T_2/5>(A+A_1+4)\Lambda$. The last inequality uses
\eqref{growth:local} with the polynomial dimension and weight bounds.
The next increment uses a new partition and basis.

\subsection{Exterior products at every order}

The goal of this step is to obtain \eqref{growth:final}, keeping
the norm cost of each increment at its own endpoint. For
a complex diagonal $D'$ with $\|D'\|\le4$, put all the errors in the
initial matrix and add the low-rank terms in time order,
\[
 E=\sum_{h=2}^{\ell-1}E_h,\qquad
 A_1'=I+D'(Z^{(0)}+E),\qquad A_h'=A_{h-1}'+D'L_h
 \quad(2\le h<\ell).
\]
We first prove
\begin{equation}\label{growth:initial}
 \Pi_{n-l}(A_1')\le 2^l\exp(C_* K^{1.3}),\qquad 0\le l\le n .
\end{equation}
Split $Z^{(0)}=Z_{\rm hi}+Z_{\rm lo}$ at singular value $1/16$.
Since $\sqrt{1+x^2}-1$ dominates a fixed multiple of $\min(x,x^2)$
for $x\ge0$, \eqref{growth:trace} gives
$\|Z_{\rm hi}\|_1+\|Z_{\rm lo}\|_{\HS}^2\lesssim_* K^{1.3}$.
For $B=D'(Z_{\rm lo}+E)$ we have $\|B\|\le1/2$.
Applying $\log x\le x-1$ to the squared singular values gives
\[
 \begin{aligned}
 \log|\det(I+B)|
 &\le\Re\tr B+\tfrac12\|B\|_{\HS}^2\\
 &\le 4\Big(\sum_x|Z^{(0)}_{xx}|+\|Z_{\rm hi}\|_1+n\|E\|\Big)
      +\tfrac12\|B\|_{\HS}^2
 \lesssim_* K^{1.3}.
 \end{aligned}
\]
Here diagonality of $D'$ controls the linear trace. Omitting $l$
singular values of $I+B$ costs at most $2^l$ since its least singular
value is at least $1/2$. Factor
\[
 A_1'=(I+B)\big(I+(I+B)^{-1}D'Z_{\rm hi}\big).
\]
For any $q$, $\Pi_q(I+L)\le\exp(\|L\|_1)$ by
$s_j(I+L)\le1+s_j(L)$. The perturbation in the second factor has
trace norm at most $8\|Z_{\rm hi}\|_1$. Submultiplicativity of the
exterior norm proves \eqref{growth:initial}.

By construction $A_h'=I+D'Z_{T_{h+1}^-}+D'\sum_{j>h}E_j$.
Thus \eqref{growth:increments} bounds its log norm from above at
each step. Since $\rank(A_h'-A_{h-1}')\le r'_h$, the singular value
inequality $s_{j+r'_h}(A_h')\le s_j(A_{h-1}')$ gives
\[
 \Pi_q(A_h')\le
 \exp\big(C_*r'_h(\Lambda+\sqrt{T_{h+1}})\big)\,
 \Pi_{(q-r'_h)_+}(A_{h-1}').
\]
Iterate backwards from $q=n-r$. In \eqref{growth:initial} the loss
of order is $l=\min(n,r+\sum_h r'_h)$. Hence, with
\[
 \mathcal R=\sum_{h=2}^{\ell-1}r'_h(\Lambda+\sqrt{T_{h+1}}),
\]
the product on $F$ is bounded by
$2^r\exp(C_*(K^{1.3}+\mathcal R))$. The term $\mathcal R$ absorbs
the factor $2^{\sum_h r'_h}$. All these bounds are deterministic
on the same estimates, uniformly in $D'$.

Add the optional site only now. The new matrix differs from
$(I+D'Z_{T_\ell^-})\oplus 1$ by rank at most two, where the old
matrix uses the restriction of the new diagonal to $F$. The log norm
of the enlarged matrix
is at most $C_*(T_{\ell-1}+\Lambda+\sqrt{T_\ell}+T_\ell/\sqrt K)
=O_*(T_\ell)$ by the global entry bound, uniformly in the site and
its weight. For old dimension $n$ the rank inequality leaves order
$q=(n+1-r-2)_+$ on the direct sum. For $q>0$ this product is the
larger of the old products of orders $q$ and $q-1$, with loss of
order at most $r+2$. At $q=0$ it is one. With $n$ now denoting the
actual dimension, with or without the extra site, we have proved
\begin{equation}\label{growth:final}
 \sup_{\substack{D'\ {\rm complex\ diagonal}\\ \|D'\|\le4}}
 \Pi_{n-r}(I+D'Z_{T_\ell^-})
 \le 2^r\exp\!\left(C_*(K^{1.3}+\mathcal R+T_\ell)\right),
 \qquad 0\le r\le n .
\end{equation}
One may also restrict the surviving patch or decrease its weights at
observation. Indeed compress $Z^{(0)}$ and each term of
\eqref{growth:increments} and multiply on both sides by the diagonal
contraction of square roots of weight ratios, with ratio zero at
zero old weight. This decreases every singular value and the absolute
diagonal sum in \eqref{growth:trace}, and preserves the rank, error
and norm bounds. The same argument applies in the new dimension.

\subsection{Summing the rank costs}

The goal of this step is to deduce \eqref{growth:required} from
\eqref{growth:final} with the two budgets in \eqref{growth:budgets}.

\textbf{Central region.}
By \eqref{growth:ratios} we have
$\Lambda+\sqrt{T_{h+1}}=O_*(T_h)$ even at $h=J$.
Using \eqref{growth:covers}, allowing its weaker first-level version,
we get
\begin{equation}\label{growth:central}
 \mathcal R\lesssim_* K M D^{-.00074}(T_2+JR_*)
          \lesssim_* M^2D^{-.00074}
\end{equation}
since $K\asymp M/\Lambda$ and $T_2+J R_*=O_*(\Lambda)$.
This calculation also gives $O_*(M^{1.99926})$ when $D=M$.

\textbf{Transition region.}
For $h<H$ put $v=T_{h-1}$. Then $\sqrt{T_{h+1}}=R_*\sqrt v$
and the geometric mean bound gives
\[
 \sqrt v\min\{D^{-1.4},\Lambda^2/v\}\le \Lambda D^{-.7}.
\]
The term with $\Lambda$ costs at most $\Lambda D^{-1.4}$ in
the same units. For the weaker first-level bound use
$T_3=O_*(\Lambda)$ directly. There are $O_*(\Lambda)$ of these
increments. For $H\le h<\ell$ we have
$T_{h-1}\gtrsim_* M D^{-.04}$ and $T_{h+1}\lesssim_* MD^{-.01}$.
There are at most $500$ remaining increments. Combining the two
bounds yields
\begin{equation}\label{growth:transition}
 \mathcal R\lesssim_* Kp\Lambda^2
      \left(D^{-.7}+500 M^{-1/2} D^{.035}\right)
 \lesssim_* M^2\Lambda^2 D^{-.7}.
\end{equation}
The estimates hold for every prefix, including the first diagonal test.

In both cases $K^{1.3}+\mathcal R+T_\ell+K=o(\mathcal H)$,
which gives \eqref{growth:required}. For the application with
$k_0\le\min(n,K)$, the central parameters satisfy
$k_0R\gtrsim_* M^2D^{-.00038}$. The transition parameters satisfy
$k_0R_l^{\rm test}\gtrsim_* M^2D^{-.09}$ at every diagonal test.
Consequently $(1+\mathcal H)\Lambda$ divided by these products is
$O_*(\Lambda D^{-.00022})$ and $O_*(\Lambda D^{-.21})$ respectively.
Both ratios tend to zero.

Finally, each candidate requires only polynomially many parts, pairs,
and intervals. By \eqref{growth:ratios} the additional martingale
costs are $O_*(\operatorname{poly}(M)e^{-c_*K})$ or smaller.
All probes are prescribed by their restart times and the comparison
process is independent of their auxiliary frames. For the
$\exp(C_Fp)$ candidates per observation time, request inverse volume
powers greater than $D_0+C_F+3$ in the stopped estimates and then
reduce $c_{\rm vol}$. This pays also for all $500$ possible
observations and gives the asserted additional failure probability.
\hfill$\square$

\section{Restoration in the inner window}\label{startI}\label{startL}

\noindent\textbf{Proof of Proposition~\ref{prop:sharp} in the inner window.}
We use two estimates at the last return. A bound on the
effective dimension of the imaginary response controls the change of the
spatial form once the inverse tests have passed. The tests themselves
involve the full complex resolvent. To prove them we keep the large
residual on selected cells diagonal and bound the exterior powers of an
affine function of the compressed resolvent. This permits two independent
Gaussian perturbations to be used in the same comparison.

\subsection{The two volumes and the Gaussian clock}\label{inner:scale}

Set $\Lambda=\log M$, $q=.0001$ and $D=M^q$. Fix a test energy
$|u|\le 3D^{-.003}$. We use either
\begin{equation}\label{low:I:1}
 P=bK_E,\qquad K_E=\frac{M}{1+\log_+(1/(|E|+M^{-1}))},
 \qquad\text{or}\qquad P=MD^{-.00005}.
\end{equation}
In the first case the center $E$ determining the volume is fixed
throughout the tests. We use only $K_E\asymp_q M/\Lambda$, which holds
for $|E|\le 2D^{-.003}$ and also whenever
$|u-E|\le 2(a+1)/K_E$ here. Indeed $K_E^{-1}=O(\Lambda/M)$.
Take $b>0$ sufficiently small after fixing the comparison constants.
At both volumes use \eqref{sharp:reserve} and put
\[
 \begin{gathered}
 \gamma=\mathfrak m^{-1}=M^{-1}+\eta_f,
 \qquad P_0=100\lceil M^{1/5}\rceil,\\
 L=P_0\lceil M^4e^{64P}/P_0\rceil,\qquad
 V=L^2,\qquad p=1+\log V=128P+O(\Lambda).
 \end{gathered}
\]
On the polynomial comparison square let $m$ be the free root at $u$
and variance $\gamma$. By \eqref{fr:exp} with the estimates of
Section~\ref{sec:regrade},
\[
 Y=\Im m\sim\frac1{2\pi}\log\frac{16}{|u|+\gamma}\asymp_q\Lambda,
 \qquad K=\mathfrak m/Y\asymp_q M/\Lambda.
\]
Indeed the logarithm lies between $.003q\Lambda-O(1)$ and
$\Lambda+\log16$. Thus $p/K\asymp_q b$ at the first volume, whereas
$p/K\asymp_q\Lambda D^{-.00005}=o(1)$ at the second. Throughout,
starred constants can depend on $q$ and the other fixed comparison
parameters. Every fixed power of $\Lambda$ and $\exp(C(\log Y)^{22})$
are $D^{o(1)}$.

Write $A$ for adjacency, brackets for diagonal multiplication and
$B_x$ for independent standard Brownian motions. Use the scaled native
matrix and clock
\[
 \begin{gathered}
 H_t^0=Y\big(A+[B_x(\gamma(1-e^{-s}))]-uI\big),\qquad s=t+\log Y,\\
 \beta_t=Y^2\gamma e^{-s}=K^{-1}e^{-t},\qquad
 \ell_t^2=K/\beta_t .
 \end{gathered}
\]
For the reference matrix $H_t=H_t^{\rm ref}$ put
\[
 G_t=(H_t-\beta_t[\nu_t])^{-1},\qquad
 \nu_t=\operatorname{diag}G_t,\qquad y_t=\Im\nu_t,\qquad
 R_t=[\sqrt{\beta_t y_t}],\qquad c_x=\beta_t y_t(x)^2/K.
\]
In particular $(R_tG_t)^*R_tG_t=\Im G_t$. After the warm construction
and between returns the reference receives precisely the native
increments, with scaled variance rate $\beta_t$. The primed operators
in Section~\ref{ch-A17} are $KG_t$ and $R_t/\sqrt K$, and the
comparison scalar is $m/Y$ with imaginary part one.
All probabilities below are for the fixed test energy.

\subsection{Choice of the warm parameters}\label{inner:warm}

In applying Section~\ref{sec:regrade} use the following exponents on
base $D$. We denote the fixed join exponent by $b_{\rm j}$ to
distinguish it from a level index.
\[
 \begin{gathered}
 d=10^{-10},\qquad a_0=10^{-8}/32,\qquad
 b_{\rm j}=.0001/32,\qquad b_f=.00005/32,\\
 \kappa_{\rm w}=10^{-7}/32,\qquad b_c=.0002/32,\qquad b_s=.00009/32,\\
 s_0=d\log D,\qquad s_w=60\Lambda,\qquad i_w=s_w-\log Y.
 \end{gathered}
\]
Keep the physical cutoffs, the powers of $K$, the passive widths and
the rates in elapsed time. In particular the comparison side is a
fixed large power of $M$. Sections~\ref{rg:free} and~\ref{rg:clean}
apply with the factor three in the energy bound, since
$|\Re(u+\gamma m)|+\gamma Y=O_*(D^{-.003})$.
At the joins of lengths in $[L_0,2L_0]$ after $s_0$ take
\[
 \begin{aligned}
 A(s)&=K^{1/4}D^{-d/1000}e^{-(s-s_0)/100}+D^{a_0},\\
 B(s)&=B_*+KD^{-d/10}e^{-(s-s_0)/4}+D^{-b_{\rm j}}A(s)^4,\\
 R_s^{\rm len}&=\max(1,D^d e^{-(s-s_0)/4}).
 \end{aligned}
\]
They give $B(s)/K\le D^{-d/12}$, $B(s)/A(s)^4=o(1)$ and $B(s)=O(1)$
for $s\ge30\Lambda$. Use Sections~\ref{rg:joins} and~\ref{rg:spatial}
with $L_0$ sufficiently large and fixed. In particular the orders $j$
for \eqref{wa:power} and \eqref{wa:triangular} must satisfy
$jqd/10000>32$ and $jqd/10000>B_0+3$, respectively, since dimensions
are polynomial in $M$. The low terminal constants precede the choice
of the tile exponent $B_0$ and the rejection powers.

The margins for the signed correction and its source estimates are
\[
 a_0<\kappa_{\rm w},\quad 2d<5\kappa_{\rm w},\quad
 b_c-90\kappa_{\rm w}-4d>b_{\rm j}>b_s,\quad
 b_{\rm j}-\max(6d,2a_0)>b_f .
\]
On a marked cell install only the coordinates of the scaled discrepancy
of modulus at most $\beta K^{-.02}$ at that join. The same small diagonal
is installed on the primary and the auxiliary copies.
In the metric of \eqref{co:legs}, $\|V_i\|\lesssim_*\beta^{-1}$, so
the extra diagonal costs $O_*(K^{-.02})=o(D^{-b_c})$.
Use half the signed cutoff $D^{-b_c}$ when adding this diagonal.
Only boundedly many primary copies enter a shared metric, and each
auxiliary has its own metric. For the signed residual the rank bound
\eqref{low:C:5} holds at every displacement. The ratio of scaled
increment variance to the endpoint $\beta$ is $D^d-1$ initially and
at most $e^{2L_0}-1$ later, hence at most $D^{b_{\rm j}}$. Per unit
of squared standardized discrepancy we thus pay rank at most
\[
 C_*D^{2b_c+b_{\rm j}}=C_*D^{.000015625}\le D^{.000016}\le D^{.00005}.
\]
The installed norm bound is independent of displacement. At squared
standardized discrepancy $O_*(K)$ the scaled displacement norm is
$O_*(\sqrt Y)$, since each physical increment variance $v_i$ has
$Y^2v_i\le Y/K$. The cell sides are $O(M^{32})$ and the range and
absolute row sums under all partial restorations are bounded by
$M^{100}$.

\subsection{Lists and simultaneous assignment}\label{inner:lists}

Use $\epsilon=\tau/200$ and the fixed $\tau,C_1,R_*$ chosen in
Section~\ref{inner:closing}. The ordinary times, the separate last
time and the list lengths are
\[
 \begin{aligned}
 T_j&=C_1\Lambda R_*^{j-1}\quad(1\le j\le J),&
 J&=\min\{j:T_j\ge MD^{-.00136}\},\\
 T&=T_{J+1}=T_*=MD^{-.00010},&
 H&=\lfloor D^{.00135}\rfloor,\qquad h_0=\lfloor H\Lambda\rfloor,\\
 n_j&=\lfloor\epsilon T_j/10\rfloor,&
 n_*&=\lfloor MD^{-.0002}/H\rfloor,\\
 k_j&=n_j H,\qquad k_*=n_*H,&
 k_0&=\lfloor k_*/10000\rfloor .
 \end{aligned}
\]
The ordinary weight thresholds are
\begin{equation}\label{low:I:2}
 U_j=k_j\begin{cases}
 D^{-.00060}& T_j\le M^{.4},\\
 D^{-.00006}& T_j>M^{.4}.
 \end{cases}
\end{equation}
Thus
\[
 \begin{gathered}
 k_J\asymp_* MD^{-.00001},\qquad U_J\asymp_* MD^{-.00007},
 \qquad n_*\asymp MD^{-.00155},\qquad T_J/T\asymp_*D^{-.00126},\\
 \frac{T\Lambda}{P}=
 \begin{cases}
 O_q(b^{-1}\Lambda^2D^{-.00010})& (P=bK_E),\\
 \Lambda D^{-.00005}& (P=MD^{-.00005}).
 \end{cases}
 \end{gathered}
\]
In particular $T=o(P/\Lambda)$, $\ell_T=Ke^{T/2}=o(L)$ and
$e^{11T}=o(L)$ in both cases. Also $T\le p/100$ and
$e^{T_1}\gg p$ for our choice of $C_1$. The maximal list size can exceed $p$
at the smaller volume. In the probability bounds on these lists
the relevant dimension parameter will be $K$.

Use the characteristic lists of Definition~\ref{pa:lists} at every
root, with $h=h_0$. As in Section~\ref{startA}, their sizes $k$
satisfy $k_j/1000\le k\le k_j$ and their reach is $O(k\Lambda)=o(M)$.
The log count per comparison square, including the root, is
$O_*((1+n_j)\Lambda)$, also for $j=*$. The maximal fraction
$k/K\lesssim_*\Lambda D^{-.00001}$ vanishes.
The maximal-interval deletion, phase split and Gram construction
in Section~\ref{low:A:s2} give $k-o(k)$ dimensions with source norm
$O_*(\sqrt Y)$ and identity Gram at the first corrected boundary
$i_*\ge51\Lambda$ in the $s$ clock. In particular the terms of
Section~\ref{rg:sources} obey
\[
 e^{2(\log Y)^{22}}(k/K)\Lambda\lesssim_*D^{-.00001+o(1)},
 \qquad k/K+\Lambda^2D^{-d/12}=o(D^{-d/13}).
\]
Section~\ref{startB} now gives \eqref{low:B:1} after the final
correction. With the fourth power stopped at $D^\alpha$,
$\alpha=10^{-6}$, the net of mesh $D^{-4\alpha}$ in
\eqref{low:B:7} costs $O_*(k\Lambda)$ in the logarithm, and
\[
 \frac{k\Lambda}{KD^{-4\alpha}}\lesssim_*
 \Lambda^2 D^{-.000006}=o(1).
\]
The fourth norm error in \eqref{low:B:9} is $o(D^{-\alpha})$,
since $b_{\rm j}-b_s/4-3a_0/2>2.4\cdot10^{-6}$. Damping for
$9\Lambda+O_*(1)$ gives a fixed fourth constant. This is a test
on a single auxiliary proposal, with conditional success at least
$1/2$. Its net cost is paid before assignment.

Take fine tiles of side comparable to $M^{B_0}$, $B_0=30C_1$, grouped
into supertiles of side comparable to $M^{B_0}\Lambda^2$. Use the
physical rejection powers in Section~\ref{startC}. The $O_*(\Lambda)$
stages give dependence radius $O_*(\Lambda)$ in fine tiles, eventually
less than $\lceil\Lambda^2\rceil$. At most nine mask bits occur at a
position. The conditional Gaussian exponential moment and the primary
rejection power are uniform over these boundedly many choices. The
$O_*(\Lambda^5)$ positions per supertile cost less than any fixed
positive power of $M$. Thus on the enlarged space through $i_w$ there
are mask-independent costs $B_A\ge0$ with $B(S)=\sum_{A\in S}B_A$ and
\begin{equation}\label{low:I:3}
 \mathbf E\!\left[e^{a_1B(S)}
 \mathbf1_{\{B_A>0\ \forall A\in S\}}\right]\le M^{-D_1|S|}
\end{equation}
for every deterministic supertile set $S$, with $a_1>0$ fixed and
$D_1>0$ prescribed. The probability of exceeding $a_{\rm cap}K$ at any
supertile is at most $VM^{-D_1}e^{-a_1a_{\rm cap}K}$ for a fixed
$a_{\rm cap}>0$. In \eqref{low:C:7} take $n_j$ as the list count
parameter, including $n_*$ for the last family. The squared standardized
distance to a successful auxiliary proposal for a list is then
$O_*((1+n_j)\Lambda+\Lambda^2)=O_*(n_j\Lambda)=o(K)$.

Mark the set $\mathcal C$ chosen below from these costs. The discrepancy
between the native and reference matrices on the cells belonging to
$S$ has the form
\begin{equation}\label{low:I:4}
 \begin{gathered}
 \Delta_S=D_S+[d_S],\qquad
 \operatorname{rank}D_S\le\sum_{i,I}\operatorname{rank}T_{i,I}
     \le D^{.00005} B(S\setminus\mathcal C),\\
 \|d_S\|_1\le K^{.02}D^{b_{\rm j}}B(S\cap\mathcal C).
 \end{gathered}
\end{equation}
Here the sum counts individual signed residuals before cancellation.
On a marked cell the common target of the two copies is the assigned
primary increment plus the small diagonal. Hence only the unmarked
cost $B_{\rm u}$ in the entire comparison window enters the relative
rank loss, which by Section~\ref{startC} is at most
\begin{equation}\label{inner:loss}
 C_* D^{.00005}\frac{B_{\rm u}+n_j\Lambda}{k_j}
 \lesssim_* D^{.00005}B_{\rm u}/k_j+D^{-.00130}\Lambda .
\end{equation}
Whenever this vanishes the real kernel intersection, whitening and host
comparison preserve the fixed fourth bound and the $O_*(\sqrt Y)$
source norm. The host has a positive root with
$\|\nu_{i_w}-m/Y\|_\infty+\|Q_{i_w}\|=o(1)$, the bounds
\eqref{as:spatial} and \eqref{as:form}, and the passive diagonal
estimate \eqref{low:C:11} with the original cutoffs $M^{100},K^{80}$.
Prescribe all lists meeting the indicated local cost conditions at
warm time. Their frames are fixed before any post-warm noise is
exposed.

\subsection{Ordinary tests and surviving components}\label{inner:forest}

Use the two graphs of Section~\ref{startD}. For the static selection
start with $B_A>0$ and join at supertile index distances at most five.
At subsequent levels use physical distances at most $e^{11T_j}$.
At each level keep components of weight greater than
$\delta U_j$, $\delta=\Lambda^{-2}$, and mark exactly the survivors
$\mathcal C$ after level $J$. The actual graph starts with the same
active set and first edges. At later ordinary levels use physical
distances at most $e^{10T_j}$, adding the static edges between marked
vertices. Retain a whole component without testing if it meets
$\mathcal C$ or has weight greater than $U_j$. Apply the two frozen
tests of \eqref{re:tests} to every other component, restoring the
successful ones and retaining the failures. A zero change passes
automatically when tested. Keep all vertices of retained components,
even those with zero displacement. At $T$ join the outstanding
vertices at distances at most $e^{10T}$.

All active neighbors within two supertile indices of an outstanding
vertex have survived with it. This covers the comparison windows about
all roots within distance $M^2$ of that vertex, even inactive roots.
Thus $B_{\rm u}\le U_j$ at an ordinary test and
\eqref{inner:loss} vanishes there. Use as support the union of
individual nonzero signed cells. By \eqref{low:I:4} their number and
the total rank are each bounded by
\begin{equation}\label{inner:rank}
 r_j=D^{.00005}U_j\le D^{-.00001}k_j,\qquad
 \sum_{j=1}^J r_j/K=O_*(\Lambda D^{-.00002})=o(1)
\end{equation}
by geometric summation. The cells and their $10n_jh_0$ buffers have
polynomial cardinalities with degrees independent of $C_1$. This is
essential at $T_1=C_1\Lambda$, when a whole supertile could be too
large.

All continuous estimates are stopped at the first contact with their
provisional bounds as detailed in Section~\ref{inner:closing}. Use
\eqref{eq-B21-21-794}--\eqref{eq-B21-21-798} with the fixed contact
tolerance of Section~\ref{startA}. By the uniform fourth bound one
such tolerance works at every start. The total cost for lists, sites
and resets is at most
\[
 \exp\{O_*(p+\Lambda)+C_*\max_{j=1,\ldots,J,*}(k_j+n_j\Lambda)-c_*K\}
 =\exp\{O_*(p)+o(K)-c_*K\}.
\]
The ordinary restricted sources obey the same bound with dimension
$r_j+1$. Distinct components are separated by at least a supertile
side at level one and by more than $e^{10T_j}$ thereafter. At outstanding
lists and on their $M^2$ buffers the errors of \eqref{eq-B20-20-781}
are at most $\exp(-c_*e^{T_j})$, negligible even relative to
$e^{-O(T)}$ since $e^{T_1}\gg p$. The ordinary Gram floors
$e^{-\epsilon T_j/2}$ therefore persist, and each terminal list has
logarithmic loss $O_*(T_J)$ through the last ordinary jump.

On an ordinary chain the assigned warm increments have absolute sum
$O_*(\Lambda M^{-.4})$ at each site. Cauchy--Schwarz in the warm
variances gives squared physical discrepancy at most $C_*U_j/M$
on the chain, using the full unmarked cost there. The post-warm
variance is $O(M^{-61})$. At each ordinary return $T_j$ impose
the bound $M^{-10}$ on the absolute native displacement at every
site from warm time up to the current time $T_j$. Doob's maximal
inequality applied to the exponential martingales of both signs
bounds the probability of any crossing, even up to the last return,
by $O(Ve^{-cM^{41}})$. Using multiplicity at
most seven, the average in \eqref{re:diagonal} is at most
\[
 C_*\!\left[h_0^2\big(\Lambda M^{-.4}+M^{-10}+|u|+
 \beta_{T_j}Z_j/Y\big)+ h_0\sqrt{U_j/(n_jM)}\right]=o(1).
\]
Indeed $h_0^2|u|=O(D^{-.00030}\Lambda^2)$, the square-root term is
$O(M^{-1/2}D^{.001995}\Lambda)$ and
$Z_j=e^{\alpha_{\rm ret}T_j}$ with $\alpha_{\rm ret}$ fixed small.
For each failed test the large-site fraction thus gives at least
$k_j/8000$ directions in the comparison of Section~\ref{startA}.
The log cost $O_*(T_j(1+r_j)+\Lambda)=o(T_jk_j)$ of the net,
type and extra site fits the Gaussian interval estimate. The
increment cutoff costs at most $2JV e^{-K^3/2}$.
For any $z$ prescribed eligible components, conditionally on the
incoming history, the probability that all $z$ fail and the
current bounds hold is at most $e^{-c_1 zT_jk_j}$. This estimate
uses unrestricted product measure in the disjoint buffers, with
one common comparison realization per section. The physical tail
bound is intersected only through $T_j$, so all restrictions from
earlier tests are measurable in the incoming history.

In the tree estimate \eqref{low:D:8} the two coefficients obey
\[
 \begin{aligned}
 \sum_{j\le J}\frac{T_{j+1}}{\delta U_j}
 &\lesssim_*\Lambda^3D^{-.00075}+\Lambda^2D^{-.00003}=o(1),\\
 \max_{j\le J}\frac{T_{j+1}}{T_j k_j}
 &\lesssim_*D^{-.00135}/\Lambda+M^{-1}D^{.00127}=o(1).
 \end{aligned}
\]
The final terms use $T_J k_J\asymp_*M^2D^{-.00137}$. For a candidate
incoming set, its restricted earlier partitions are prescribed by the
warm data. The ordinary joint bound, iterated backwards, charges
$F_r=\sum_{j<r}z_jT_jk_j$ for the $z_j$ eligible failures required at
each earlier level. With \eqref{low:I:3} the doubled-tree sum of
Section~\ref{startD} now gives \eqref{low:D:10} on every reached prefix.
At failure power 80 this gives tree cost $\mathcal D(S)\le83p$,
$B(S)+F_r\lesssim_*p$ and $|S|\lesssim_*p/\Lambda$. Stop at the first
violation before testing that component. Only earlier tests are needed
to estimate the probability of a violation. There are at most
$\exp(C_Fp)$ possible sets of this tree cost for a fixed $C_F$.

For a last component the pruning recursion uses
$(1-\delta)^{-J}=1+o(1)$ and
\[
 \max_{j\le J}\frac{U_j}{T_j k_j}
 \le\max\{D^{-.00060}/T_1,\ M^{-.4}D^{-.00006}\}.
\]
It gives $B(S\setminus\mathcal C)\lesssim_*pD^{-.00060}/\Lambda$.
Writing $m_j(S)$ for the number of earlier actual components in $S$,
\eqref{low:D:7} gives
$m_j(S)\lesssim_*p(\Lambda^2/U_j+1/(T_jk_j))$. Since
$p\lesssim_* M/\Lambda$ at both volumes, we have proved
\begin{equation}\label{low:I:5}
 \begin{aligned}
 B(S)+\mathcal D(S)+F_{J+1}&\le C_*p,& |S|&\le C_*p/\Lambda,\\
 B(S\setminus\mathcal C)&\le MD^{-.00035},&
 \operatorname{rank}D_S&\le MD^{-.00030},\\
 m_j(S)&\le C_*MD^{-.00074}/T_j,& m_J(S)&\le D^{.000073}.
 \end{aligned}
\end{equation}
The last inequality uses $m_J\lesssim_*\Lambda D^{.00007}
+p/(T_Jk_J)$. In the general estimate the slack $D^{.00001}$
absorbs the logarithm. Each part including its buffer has diameter at
most $M^{B_0+O(1)}e^{12T_j}$ since $|S|\le M$ and
$e^{10T_2}\gg M^3 M^{B_0}\Lambda^2$. Restorations at $T_j$ are
farther than $e^{9.9T_j}$ from the surviving cells and their buffers.
In particular \eqref{inner:loss} for the terminal family is
$O_*(D^{-.00010}+D^{-.00130}\Lambda)=o(1)$.

\subsection{Estimates before the last return}\label{inner:det}

At the last return set
\begin{equation}\label{inner:terminal}
 \begin{gathered}
 a_*=D^{-.00008},\qquad b'=c_2a_*,\qquad \tau_*=c_3a_*,\\
 R=\tau_*T/1000\asymp_*MD^{-.00018},\qquad
 k_0 R\asymp_* M^2D^{-.00038}.
 \end{gathered}
\end{equation}
Choose $c_2$ as in Section~\ref{startE}, then $c_3$ sufficiently small
that $\tau_*\le b'/200$ and the restrictions for the high orders hold.
By the restart at $T_J$ in Section~\ref{inner:closing}, the envelope
$Z_0$ of the entries, field and reciprocal imaginary part satisfies
\begin{equation}\label{inner:entry}
 \log Z_0=O_*(T_J+\sqrt T+T/\sqrt K+\Lambda)
          =O_*(MD^{-.00136})=o(R/\Lambda).
\end{equation}
We include any needed fixed polynomial factors in $Z_0$. In particular
we may use entry exponent $\tau_*/100$ at the last transfer.

Fix a possible last component $S$ from the tree count. Retain only
candidates meeting the warm-measurable cost and cover requirements
of \eqref{low:I:5}. Take $F_0$ to be the union of the nonzero
residual cells and $F$ its $M^2$ neighborhood. Omit zero changes.
Once the warm history and candidate are fixed, these sets are fixed
as well. For an optional extra site $x$ write $P_F$ for coordinate
inclusion of $F\cup\{x\}$, of dimension $n_F\le M^{D_2}$, and put
\[
 \begin{gathered}
 C=P_F^*G_TP_F,\qquad B_G^F=(\Im G_T)^{1/2}P_F,\qquad
 W=[w^0],\qquad w_i^0=2|d_{S,i}|+M^{-D_3},\\
 D_3>D_2+10,\qquad
 \sum_i w_i^0\lesssim_* K^{.02}D^{b_{\rm j}}p+M^{D_2-D_3}\le K^{1.1}.
 \end{gathered}
\]
Here $G_T$ denotes the pre-return inverse and $d_S$ is extended by
zero. Both $\|W\|$ and $\|W^{-1}\|$ are polynomially bounded.

\paragraph{Imaginary response.}
The $m_J$ parts in \eqref{low:I:5} are available at $T_J$, with
diameter logarithms $O_*(T_J+\Lambda)$. There are no intervening
jumps on $[T_J,T]$. To apply Section~\ref{startE} on this interval
and up to a small fixed fraction of its endpoint, observe that
\[
 \begin{gathered}
 a_*\sqrt K\longrightarrow\infty,\qquad a_*^2T=MD^{-.00026}\longrightarrow\infty,\\
 (T_J+\Lambda)/(a_*T)=O_*(D^{-.00118}),\qquad
 m_Ja_*\le D^{-.000007}.
 \end{gathered}
\]
The entry logarithm is $o(a_*T)$ on the final fixed fraction by
\eqref{inner:entry} and its prefix bound. Use $d_*=\lfloor a_*K\rfloor$
directions per part. The improved bracket \eqref{low:E:12} gives
conditional cost $O_*((1+T)e^{-c_*K})$ for the bilinear trace test,
and the long-interval deviations cost $\exp(-c_*K a_*^2T)$.
A cost with exponent proportional only to $d_*$ would be inadequate
at the larger volume. Here $d_*\to\infty$ and the total retained
dimension is at most $m_Jd_*=o(K)$. Thus \eqref{low:E:8} supplies
\eqref{eq-B20-20-747} on the whole support together with an arbitrary
singleton, with regularizer $e^{-b'T}$ and uniform constants.
The resulting trace estimate will be used only after the tests pass.

\paragraph{Exterior products.}
First omit the extra site. Section~\ref{startG} applies to the
prescribed candidate, stopping if an earlier restoration fails the
remoteness condition. The smooth trace starts from \eqref{low:C:11},
uses the weight sum above and ends at $T_2^-=O_*(\Lambda)$.
For $s=T_h$, $u'=T_{h+1}$, $2\le h\le J$, the two ratios
$u'/(s\sqrt K)$ and $u'/s^2$ tend to zero. On ordinary legs this
follows from $u'/s=R_*$ and $s\to\infty$. On the last leg the
respective bounds are $O_*(D^{.00126}/\sqrt K)$ and
$O_*(D^{.00262}/M)$. Thus $\Lambda+\sqrt{u'}=O_*(s)$ even for this
last increment. For the fixed small fraction $a'$ chosen in
Section~\ref{inner:closing}, the changes from $s^-$ to $(u')^-$
have rank at most $r'_h=2\lfloor a'K\rfloor m_{h-1}$ up to the
negligible errors of Section~\ref{startG}. By \eqref{low:I:5},
\[
 \sum_{h=2}^J r'_hT_h
 \lesssim_* KM D^{-.00074}(T_2+JR_*)=O_*(M^2 D^{-.00074}).
\]
Add the extra site now by a change of rank at most two. It may have
been close to earlier restorations. For $n_F\ge k_0$, since
$k_0=o(K)$, \eqref{growth:final} and \eqref{growth:required} yield
\begin{equation}\label{low:I:6}
 \begin{aligned}
 &\sup_{\substack{D'\ {\rm diagonal}\\ \|D'\|\le4}}
 \max_{0\le r\le k_0}
 \log\prod_{\alpha=1}^{n_F-r}s_\alpha(I+D'W^{1/2}CW^{1/2})\\
 &\hspace{2em}\le C_*(K^{1.3}+k_0+T+M^2D^{-.00074})
       \le M^2D^{-.00060}.
 \end{aligned}
\end{equation}
The singular values are in decreasing order. The $k_0$ term
includes the loss $r\log 2$ at order $n_F-r$.

\paragraph{Protected sources.}
Summing \eqref{low:A:8} for each eligible terminal list gives
logarithmic loss on the original space at most
\[
 C_*(T_J+\sqrt T+T\sqrt{k_*/K}+\Lambda)
 =O_*(MD^{-.00020}\sqrt\Lambda)=o(R/\Lambda).
\]
The extra cost is $O_*(Je^{-c_*K})$ per list. To sharpen this
floor on most directions, apply the log Gram determinant estimate
of Section~\ref{startA} to the retained $d'$-dimensional space on
the last leg. The lower drift loss per dimension is
$O_*(T/\sqrt K+Tk_*/K)=O_*(MD^{-.00030}\Lambda)$.
The log determinant divided by $d'$ has bracket rate $O_*(1/K)$,
so a downward deviation $MD^{-.00025}$ costs at most
$\exp(-c_*KM D^{-.00040})$. The initial lower log loss and final
upper log eigenvalue are $O_*(T_J+\sqrt T+T/\sqrt K+\Lambda)$
by the ordinary floors and \eqref{inner:entry}. The sum of negative
parts of the log eigenvalues is then $O_*(d'MD^{-.00025})$.
Deleting eigenvalues below $e^{-MD^{-.00022}}$ costs
$O_*(d'D^{-.00003})=o(d')$ dimensions.

For each protected list in the buffer and each subset $I'$ of at
least a sixth of its sites, intersect the retained space with the
coordinate subspace of $I'$. This leaves at least $k/8$ directions
for a list of size $k$. The Gram is real symmetric, so we may take
real orthonormal frames $U_{I'}$ of size $k_0$, supported on $I'$,
and complexify. They satisfy
\begin{equation}\label{low:I:7}
 s_{k_0}(B_G^F U_{I'})\ge e^{-MD^{-.00022}/2}.
\end{equation}
The logarithm of their number is $O_*(p+\Lambda+n_*\Lambda+k_*)=
o(k_0R)$. We pay for subsets only at the final test.

\subsection{A comparison across different return histories}\label{inner:compare}

For every remaining component $S$ we prove the following two
tests, with $\iota_U$ denoting coordinate inclusion on $U$.
\begin{equation}\label{low:I:8}
 \begin{gathered}
 G^b=(G_T^{-1}+\Delta_S)^{-1},\\
 \|\iota_{F_0\cup\{x\}}^*G^b \iota_{F_0\cup\{x\}}\|\le e^{5\tau_*T},
 \qquad \Im G^b_{xx}\ge e^{-2\tau_*T}\qquad\text{for every }x .
 \end{gathered}
\end{equation}
Here the absorption is frozen. Temporarily write $G=G_T$, $\nu=\nu_T$.

\paragraph{A vector witnessing failure.}
The unconditional native potential at $T$ has independent Gaussian
coordinates of variance at most $2/M$. For all oriented chains of
length $n_*$ from all roots, the Gaussian squared-norm bound of
Section~\ref{startA} gives average error at most
\[
 C_*\left(h_0^2/\sqrt M+h_0\sqrt{p/(n_*M)}
                   +h_0^2(|u|+\beta_T Z_0/Y)\right)=o(1)
\]
outside any prescribed inverse power of $V$. Indeed the count is at
most $2V(C(1+h_0)^2)^{n_*}$, and the square-root term is
$O_*(M^{-1/2}D^{.002125}\sqrt\Lambda)$ since
$p\lesssim_*M/\Lambda$. We intersect this event with the other
pre-test bounds.

A failure yields a unit vector $\chi$ and a normalized vector $v$
satisfying
\begin{equation}\label{low:I:9}
 \begin{gathered}
 v=G^b\chi/A,\qquad A=\max_{z\in F_0}|(G^b\chi)_z|,\\
 A^{-1}\le Z_0^3,\qquad
 \|R_Tv\|\le Z_0^6 e^{-\tau_*T},\qquad \|P_F^*v\|\le Z_0^7.
 \end{gathered}
\end{equation}
In the norm case $\chi$ is supported in $F_0\cup\{x\}$ and
$A^{-1}\le Z_0^4e^{-5\tau_*T}$. In the small imaginary part case
$\chi=e_x$. To see this, use the exponential conjugation in the
proof of \eqref{re:witness}. Its rate $e^{-3T/2}$ times a fixed
polynomial is smaller than the absorption gap $\beta_T/Z_0$.
Thus only $d(x,F_0)\le e^{3T}$ is needed, allowing a factor two in
the norm threshold. Put $v'=G^b\chi$. The identity
$v'=G(\chi-\Delta_S v')$ gives
$\|P_F^*v'\|\le Z_0^3(1+A)$ and
$\|(\Im G)^{1/2}\Delta_Sv'\|\le Z_0^2 A$ by the compressed entry and
trace bounds, absorbing fixed powers of $M$ in $Z_0$.
In the norm case the first estimate forces
$A\ge e^{5\tau_*T}Z_0^{-4}$, and
$\|R_Tv'\|^2=\Im\langle\chi,v'\rangle\le Z_0^3(1+A)$.
In the other case $\|R_Tv'\|<e^{-\tau_*T}$ and
$\|(\Im G)^{1/2}e_x\|\ge Z_0^{-1/2}$. The triangle inequality
applied to $(\Im G)^{1/2}(\chi-\Delta_Sv')$ then gives $A^{-1}\le
Z_0^3$. These estimates imply \eqref{low:I:9}.

After this single restoration the equation is native throughout
the buffer. Start at a maximizing site in $F_0$. In the singleton
case choose an orientation avoiding the forcing column in all
strictly forward columns through distance $2M^2$. In the norm case
the total forcing there inside $F$ is at most $e^{-4\tau_*T}$.
Run successive blocks of $n_*$ steps as in Section~\ref{startA}.
Each unproductive block increases the log modulus by more than
$n_*$. Since the modulus is bounded by $Z_0^7$, the total reach is
\[
 O_*((n_*+\log Z_0)h_0)=O_*(MD^{-.00001}\Lambda)=o(M).
\]
Thus all blocks stay in $F$ and the orientation works throughout.
Keep only the productive block, which starts with modulus at least
one. On a subset $I'$ of at least one sixth of its list we obtain
\begin{equation}\label{low:I:10}
 \min_{i\in I'}|v_i|\ge e^{-O(n_*)}\ge 2e^{-R},
\end{equation}
since $n_*=O(MD^{-.00155})=o(R)$. The new root is within $M^2$ of
the outstanding support, so \eqref{inner:loss} and \eqref{low:I:5}
ensure its protection. A candidate admitting such a list necessarily
has $n_F\ge k_0$.

\paragraph{Freezing the other increments.}
Fix the warm history, candidate $S$, site $x$ and failure type.
On $F\cup\{x\}$ leave free two independent centered scaled diagonal
increments $X,Z_2$, with coordinate standard deviations
$\sigma=M^{-D_4}$ and $e^{-20R}$, respectively, where
$D_4>D_3+D_2+100$. Use deterministic disjoint intervals immediately after
$i_w$ and before $T_1$. The available scaled variance there is
comparable to $Y^2M^{-61}$. Freeze any independent auxiliary
randomness, all other increments and the independent Brownian
bridges in variance time on these intervals,
continuing the driving paths even on stopped histories. The ambient
conditional law of $(X,Z_2)$ is product Gaussian. No ordinary return
decision is included in the conditioning. Impose the cutoffs
\[
 \|X\|_\infty\le \sigma R n_F,\qquad
 \|Z_2\|_\infty\le e^{-20R}R n_F.
\]
Their complement costs at most $4n_F e^{-R^2n_F^2/2}$, and
$\sigma Rn_F\ll M^{-D_3}$.

Consider the section on which $S$ actually is a last component and
all preceding bounds and the cutoffs hold. If nonempty, fix one
realization $\mathrm a$ in this section. In what follows $C$ and
$B=B_G^F$ are evaluated only at $\mathrm a$. At any other point of
the section the reference matrices satisfy
\begin{equation}\label{low:I:11}
 H_T-H_T^{\mathrm a}
 =P_F[X-X^{\mathrm a}+Z_2-Z_2^{\mathrm a}]P_F^*+D_{\rm far}.
\end{equation}
Indeed, by induction over the returns the reference equals the native
matrix minus the outstanding warm residuals. Both matrices receive
the same increments between returns and restoring a component removes
its entire residual from the difference. The residual on $S$ is fixed
by the warm history. All other outstanding components in either sample
are at distance greater than $e^{10T}$ from $S$, and their contributions
form $D_{\rm far}$. This proves \eqref{low:I:11} even if the two
samples made different intermediate decisions.

\paragraph{The exact equation at the comparison point.}
Set $w=P_F^*v$ and use the compression of $D_S$ in \eqref{low:I:4}.
For a failure in the section put
\[
 \begin{aligned}
 f&=-D_S w+\mathbf1_{\rm small}P_F^*\chi/A,&
 d&=d_S-X^{\mathrm a}-Z_2^{\mathrm a},\\
 \eta&=f-[d+X+Z_2]w,&
 \mathcal U&=\operatorname{ran}_{\mathbb C}D_S+\mathbb C P_F^*e_x .
 \end{aligned}
\]
The indicator selects the small imaginary part case. Then
$f\in\mathcal U$, $\dim_{\mathbb C}\mathcal U\le MD^{-.00030}+1<
k_0/300$ and $\|\eta\|+\|f\|\le e^{o(R)}$.
Substituting \eqref{low:I:11} into
$(G^{-1}+\Delta_S)v=\chi/A$ gives
\begin{equation}\label{low:I:12}
 \begin{aligned}
 (G^{\mathrm a})^{-1}v&=P_F\eta+e,\\
 e&=\mathbf1_{\rm norm}\chi/A-D_{\rm far}v
               +\beta_T[\nu-\nu^{\mathrm a}]v .
 \end{aligned}
\end{equation}
After applying either $(\Im G^{\mathrm a})^{1/2}$ or $P_F^*G^{\mathrm a}$,
the norm of $e$ is at most $e^{-\tau_*T+o(R)}$. For the first term
use the compressed trace and entry bounds on the forcing sites.
For the second, the exponential conjugation for the real symmetric
change with frozen absorption has the same rate $e^{-3T/2}$ by the
polynomial range and row bounds. The gap between the forcing and
the support of $D_{\rm far}$ is at least $e^{10T}/2$.
The resulting decay of $v$ there absorbs even $e^{O(p+T)}$.
For the last term, Ward's identity and the inverse norm bound give
operator norms at most $e^{T/2}Z_0^{O(1)}$ for the two maps.
Also $\|v\|\le e^{T/2}Z_0^{O(1)}e^{-\tau_*T}$ by
\eqref{low:I:9}. The coefficient $\beta_T=e^{-T}/K$ cancels both
factors $e^{T/2}$.

The exact Ward identity gives
\[
 \|(\Im G^{\mathrm a})^{1/2}(G^{\mathrm a})^{-1}v\|
     =\|R_T^{\mathrm a}v\|.
\]
Comparing $R_T^{\mathrm a}$ to $R_T$ in \eqref{low:I:9}, and applying
both maps to \eqref{low:I:12}, yields
\[
 \|B\eta\|+\|w-C\eta\|\le e^{-\tau_*T+o(R)} .
\]
Since $\tau_*T=1000R$, \eqref{low:I:10} implies
\begin{equation}\label{low:I:13}
 \begin{gathered}
 \|B\eta\|+\|(I+[d+X]C)\eta+[Z_2]C\eta-f\|\le e^{-90R},\\
 \min_{i\in I'}|(C\eta)_i|\ge e^{-R}.
 \end{gathered}
\end{equation}
Indeed the second residual is exactly $[d+X+Z_2](C\eta-w)$.

\paragraph{Measure of the failure section.}
Every possible productive list is protected at the comparison point.
Its admissibility follows from the common warm data, the first graph
and $S$. Thus all frames in \eqref{low:I:7} are chosen once at
$\mathrm a$. The cutoffs ensure $w_i^0\ge|d_i|+\sigma Rn_F$.
For \eqref{low:H:2}, \eqref{low:H:3} and the bordered determinant
version \eqref{low:H:8}, the required bounds are
\[
 \begin{aligned}
 1+\log n_F+\log^+(\|W\|/\sigma)&=O_*(\Lambda),\\
 (1+\mathcal H)\Lambda/(k_0R)
 &\lesssim_* \Lambda D^{-.00022}=o(1),
 &\mathcal H&=M^2D^{-.00060},\\
 \mathcal L\Lambda/R
 &\lesssim_* \Lambda D^{-.00004}=o(1),
 &\mathcal L&=O_*(MD^{-.00022}+\log Z_0+\Lambda).
 \end{aligned}
\]
These follow from \eqref{inner:terminal}, \eqref{inner:entry},
\eqref{low:I:6} and \eqref{low:I:7}. The unrestricted Gaussian
measure of the event in \eqref{low:I:13} is at most
$e^{-c_4 k_0R}$ by Section~\ref{startH}. The failure section is
contained in that event. This bound is uniform over the choice of
$\mathrm a$, so it bounds each measurable failure section without
requiring a measurable selection of $\mathrm a$ across sections.
Integrating and summing over candidates, sites and types, including
the cutoff errors, costs less than any fixed inverse power of $V$,
since $k_0R\gg p$ and $R^2\gg p$. In this way the earlier noise
can be used even though it influenced the ordinary test outcomes.

\subsection{Closing the stopped estimates}\label{inner:closing}

We now justify the order of the bounds used on the reached part of
the evolution. We stop at the first contact as in
Sections~\ref{sc-A17-3} and~\ref{re:uniform}. Conditional on the
history at the beginning of each reached continuous leg, the
increments are independent in the enlarged filtration. Inverse tests
use the pre-jump bounds only, and an accepted change is made at that
endpoint. The stochastic comparisons, with stopped integrands, are
therefore applicable to the resulting adapted process.

\paragraph{Constants and recovery.}
Use the order in Sections~\ref{sc-B19-12} and~\ref{sc-B20-6}.
The terminal low ceilings for $J_0,J_{60},J_{120}$ determine the
source bounds through order 30. Include the threefold allowance of
Section~\ref{startE} in $S_0,S_{30}$ of \eqref{eq-B20-20-751}.
This fixes the next starting $J_0,J_{60}$, including those for the
fresh continuation after the last restoration. Include the warm
bounds at these orders, then choose any sufficiently large fixed
$m'\ge600$ for the continuation. Put $n'=4m'$, $m_0=m'+10$ and take
\[
 0<\tau\le\min\{1/40000,1/(1000(m_0+5))\},\qquad
 \epsilon=\tau/200,\qquad 0<\alpha_{\rm ret}\le\tau/10^5 .
\]
The terminal weight at $n'$ fixes the remaining source bounds and
the next starting $J_{120},J_{2m'}$ before choosing the weight at
$m'$. After the last return $J_{120}$ can be high data, since no
further source estimates are needed. The recovered operator bound
\eqref{eq-B19-19-739} fixes the incoming bound through
\eqref{eq-B20-20-751} before the initial excess of the operator
ceiling is chosen. At order $n'$ use the scale
$\min(\delta_{n'},e^{-2i+(t-i)/100})$ on a leg starting at $i$.
Its initial estimate follows from the warm bounds at the first
start and \eqref{eq-B20-20-752} thereafter. At order $m'$ use a
fixed small scale. This gives recovery on a terminal interval of
each leg with the same constants.

For the entries use the site-pair restart of
Sections~\ref{sc-A17-11} and~\ref{re:uniform} at $i$. At the end
of a leg $[i,t]$ the log entry, field and reciprocal bounds are
at most
\[
 35(1+i)+O_*(1+\sqrt t+t/\sqrt K+\log(2+t)).
\]
The coefficient of $i$ precedes the choice of tile exponent.
Fix $0<31\eta_{\rm src}<1/400$. Take $C_1$ large enough for
$\eta_{\rm src}T_1\ge203i_w$, for all polynomial factors in the ordinary
support, inverse and list estimates and for
\[
 35(1+i_w)<\alpha_{\rm ret}T_1/2,\qquad
 i_w<\tau T_1/2,\qquad 30C_1>25000 .
\]
Set $B_0=30C_1$. The independence of the required polynomial degrees
from $B_0$ follows from the individual cell count in
\eqref{inner:rank}. For the ordinary restricted sources restart
at $\eta_{\rm src}T_j\ge203i$. The regularizer
$\exp(30(1+\eta_{\rm src}T_j)-(t-\eta_{\rm src}T_j)/100)$
at $T_j$, divided by $K$, is at most $e^{-T_j/200}$.
Thus \eqref{eq-B20-20-747} holds on
$\operatorname{ran}_{\mathbb C}\Delta+\mathbb C e_x$ for every
prescribed ordinary patch and singleton, with the cost already
estimated in Section~\ref{inner:forest}.

For the fixed-fraction determinant estimates of Section~\ref{startG}
choose $a'>0$ small using the recovered row and operator constants,
so that $C_*\lfloor a'K\rfloor-c_*K\le-c_*K/2$ in the frame
estimate. Let $\gamma_0>0$ be a lower bound for the magnitude of
the negative determinant drift per dimension on the last quarter
and $b_0>0$ the resulting singular-value rate. Choose $\theta>0$
small enough for the regularizer from $\theta T_j$ to decay and
for $35\theta<\gamma_0/128$. Take $R_*$ large enough that
$\theta R_*\ge203$, $\eta_{\rm src}R_*\ge203$ and
$R_*^{-1}<\tau/2$, including the entry restrictions at every
subsequent start. At $j\ge2$ the log support size, previous log
diameter and log polynomial losses divided by $T_j$ can all be
made smaller than any fixed small multiple of
$\min(\gamma_0,b_0)$. This gives the log determinant upper bound
$\gamma_0 d'T_j/32$ in dimension $d'$ at the start of the last
quarter and absorbs the losses from passing from a random frame to
the patch. Increase $R_*$ to make
$b_0T_2/5>(D_2+D'+4)\Lambda$ for any required fixed error exponent
$D'>D_2+3$ in \eqref{growth:increments}. At the last time the
corresponding ratios even vanish by Section~\ref{inner:det}, in
particular $T_J=o(\tau_*T)$. These choices are fixed before
letting $M$ tend to infinity.

\paragraph{Induction through the tests.}
The warm estimates start the first leg. At each reached ordinary
time the prescribed components and their eligible supports were
known at the preceding endpoint. The continuous bounds just
described give \eqref{eq-B20-20-745} and \eqref{eq-B20-20-747}
on the pre-test guards. The accepted subcollection then satisfies
\eqref{eq-B20-20-749}--\eqref{eq-B20-20-752} with local charge
$C_*r_j/K$, since a cell enlarged by $e^{4T_j}$ meets at most one
component. The estimate \eqref{eq-B20-20-781} preserves outstanding
lists across this jump. Thus the next leg starts with the required
data, subject to the common comparisons below. The ordinary failure
estimate is used only for counting survivors. The estimates for a
prescribed candidate in Section~\ref{inner:det} are made on these
same reached legs, stopping when their hypotheses fail.

At $T$, on \eqref{low:I:8}, use \eqref{low:E:10} with the sum of
the retained input projections. The sum of their dimensions is at
most $m_Jd_*$. Off these inputs the exponential
$e^{-b'T/2+6\tau_*T+o(\tau_*T)}$ absorbs the polynomial dimensions
and the factor $\sqrt{m_J}$. Thus for the normalized imaginary
weight $B_e$ and frozen scattering matrix $S_b$,
\[
 \|B_e S_b B_e\|_1\le 2m_J d_*+o(1).
\]
Use this trace norm once in each cyclic trace in the proof of
\eqref{eq-B20-20-763}. Differentiated changes have polynomial
dimension and range and exponentially small operator contribution
by \eqref{eq-B20-20-758}. The extra edges joining marked vertices
have no matrix entries to differentiate. The operator estimates
for the restart use \eqref{eq-B20-20-747} and the scattering
operator norm. This proves the same transfer with charge
$C_*m_Ja_*+o(1)$ at the final jump.

\paragraph{One comparison on the whole prefix.}
Use \eqref{eq-B3-3-36}, \eqref{eq-B3-3-77} and
\eqref{eq-A16-16-587}--\eqref{eq-A16-16-591} once from $i_w$
through all reached continuous pieces, adding the actual accepted
jumps. On the analytic stop $\|Q\|\le 1/8$ the deterministic
convolution is at most $1/32+O_*(K^{-1/2})$, since the incoming
norm is below $1/32$ and the quadratic term is at most $1/64$.
The stochastic contribution and the sum of the jump costs may
each be made smaller than $1/32$, strictly improving the stop.

More generally the errors in the empirical, analytic and spatial
comparisons on every reached prefix are bounded by
\begin{equation}\label{low:I:14}
 o(1)+C_*\left(\sqrt{p/K}+p/K+
             \Lambda D^{-.00002}+D^{-.000007}\right).
\end{equation}
Indeed \eqref{inner:rank} and $m_Ja_*\le D^{-.000007}$ bound the
jump terms. The first two terms inside the parentheses have no
factor counting legs. For instance, subtract the completed jumps
from the field before estimating its continuous increment. For a
square $U$ of side $d_U$ the integral of $\ell_t^2$ over its eligible
times is at most $d_U^2/\rho_0^2$. A square eligible at $t$ was
eligible at every earlier jump. Adding those jumps back, using the
warm supremum error and \eqref{eq-B20-20-749}, gives
\[
 \sup_{d_U\ge\rho_0\ell_t}d_U^{-1}
 \|1_U(\nu_t-m/Y)\|_{2,\mathrm{count}}
 \le o(1)+C_*(\sqrt{p/K}+p/K).
\]
Since $\Im(m/Y)=1$, this gives the required two-sided cell masses.
The form comparison and the spatial bounds improve their provisional
constants by the same choice of small error. This closes the
first-contact argument, including the two sides of each reached
jump.

\paragraph{Probability and the restored data.}
Fix the ordinary failure constant and \eqref{low:I:3}, then request
failure power 80 for the forest. This fixes the tree cutoff $83p$
and hence $C_F$, independently of subsequent probability powers.
Request per-candidate powers above $90+C_F$. The fixed-contact tests,
the pointwise and trace estimates, and the estimates at each merger
give after unions either the prescribed inverse-volume powers or
errors at most $\exp(O_*(p)+o(K)-c_*K)$. For the decreasing dimension
fraction this uses $Ka_*^2T\gg K$ and \eqref{low:E:12}.
The budget error $VM^{-D_1}e^{-a_1a_{\rm cap}K}$ fits the same
choice. All stochastic frames and covers are prescribed at the
incoming history or for a fixed candidate on a stopped interval.
The comparison in Section~\ref{inner:compare} bounds the intersection
of failure with the pre-test conditions, without a union over return
histories.

At $P=bK_E$ choose $b$ last so these bounds suffice and
\eqref{low:I:14} gives the desired small fixed accuracy. At
$P=MD^{-.00005}$ the same choices work for large $M$, and the
empirical error tends to zero. The low and high data are uniform
in the accuracy request. Off an event of probability at most
$V^{-60}$ all last tests pass. At $j=T=o(P/\log M)$ all residuals
have therefore been restored and $H_{j+}=H_j^0$. Its positive root
satisfies the entrance conditions of Section~\ref{sc-A17-2},
including the weighted estimate \eqref{eq-A17-17-633} by
\eqref{eq-B20-20-751} and
\[
 \log\max_x\big(2,|\nu_{j+}(x)|+1/y_{j+}(x)\big)=O_*(1+j)
\]
by \eqref{eq-B20-20-749}. The successful event is measurable
through this deterministic time. The subsequent native Brownian
increments are independent of the enlarged history.

\section{Short paths from the transition range to regular energies}\label{startK}

\noindent\textbf{Proof of Proposition~\ref{prop:sharp} by short paths.}
Fix $\Lambda=\log M$, $D=M^{.0001}$ and a deterministic test energy
\[
 \tfrac12 D^{-.003}\le |u|\le 4-\kappa/2,\qquad
 |u-E|\le 2(a+1)/K_E,\qquad
 K_E=\frac{M}{1+\log_+(1/(|E|+M^{-1}))}.
\]
Use either $P=bK_E$, with $b>0$ fixed sufficiently small, or
$P=MD^{-.00005}$. In the second case one may simply take $E=u$.
In both cases use \eqref{sharp:reserve} and take
\[
 \begin{gathered}
 \gamma=\mathfrak m^{-1}=M^{-1}+\eta_f,\qquad
 P_0=100\lceil M^{1/5}\rceil,\\
 L=P_0\lceil M^4e^{64P}/P_0\rceil,\qquad V=L^2,\qquad p=1+\log V.
 \end{gathered}
\]
The torus is fixed by $E$. Use the root $m$ at $u$ and the clock
$t=s-\log Y$ of Section~\ref{startI}, with
$Y=\Im m$, $K=\mathfrak m/Y$, $\beta_t=K^{-1}e^{-t}$ and
$\ell_t=K e^{t/2}$. Since $|u|\gg\Lambda/M$, we have $|E|\sim|u|$.
Section~\ref{rg:free} yields
\[
 c_\kappa\le Y\asymp_\kappa M/K_E,\qquad
 M/\Lambda\lesssim_\kappa K\asymp_{\kappa,a} K_E\lesssim M,
 \qquad p=128P+O(\Lambda).
\]
In particular $p/K\asymp b$ in the first case and
$p/K=O(\Lambda D^{-.00005})=o(1)$ in the second.

Write $H^{\rm ref}$ for the reference matrix of Section~\ref{inner:scale}.
We will recover the native matrix at a deterministic time
$j\asymp MD^{-.01}$ with \eqref{re:data}, \eqref{re:weighted} and
\begin{equation}\label{trn:prepared}
 H^{\rm ref}_{j+}=H^0_j,\qquad
 \sup_{d_U\ge\rho_0\ell_j}
 \frac{\|\one_U(\nu_{j+}-m/Y)\|_2}{d_U}
 \le C_*\big(\sqrt{p/K}+p/K\big)+o(1)
\end{equation}
except on an event of probability at most $V^{-60}$. Here $U$ ranges
over lattice squares of side $d_U$. A component of weight comparable
to $K$ may require a large diagonal correction. We first restore the
small unmarked components. We then raise the weight threshold in
successive rounds. At a given round, the previous threshold limits
the number of pieces whose responses have to be estimated separately.

\subsection{The two parts of the schedule}\label{trn:schedule}

Use Proposition~\ref{low:M:warm} with the exponents
of Section~\ref{sec:regrade}. The perturbation $\eta_f$ of the trial
variance is smaller than every inverse power of $M$ for either choice
of $P$. The warm estimates use this accuracy and $p\le c_{\rm vol}K$.
At $i_w=60\Lambda-\log Y$ the costs $B_A$ of the supertiles are fixed
simultaneously for all masks. A vertex is active if $B_A>0$, in which
case $B_A>D^{1.4}$ by construction. Write $B(S)=\sum_{A\in S}B_A$.
Discard $\max_A B_A>a_{\rm cap}K$ for fixed small $a_{\rm cap}>0$.
The loss is at most $V\exp(-a_*a_{\rm cap}K-a_1D^{1.4})$ by
\eqref{low:M:2}.

Take the ordinary transfer parameters of Sections~\ref{re:uniform}
and~\ref{inner:closing}, with $\epsilon=\tau/200$ and
$c_{\rm path}\log20<\epsilon$. Recall the ordinary schedule
of \eqref{low:M:1},
\begin{equation}\label{trn:ordinary}
 \begin{gathered}
 T_h=C_1\Lambda R_*^{h-1},\qquad
 H=\min\{h:T_h\ge MD^{-.04}\},\\
 k_h=\lfloor c_{\rm path}T_h\rfloor,\qquad U_h=D^{.00012}k_h
 \qquad (1\le h\le H).
 \end{gathered}
\end{equation}
Choose $C_1$ and then $R_*$ large as in Section~\ref{inner:closing},
including $i_w<\tau T_1/2$, $R_*^{-1}<\tau/2$ and the ratios for
Section~\ref{startG}. A fine tile has side comparable to $M^{30C_1}$.

Use the static selection of Section~\ref{startD} through $H$.
Starting with the active vertices, join grid distances at most five
at level one and physical distances at most $e^{11T_h}$ thereafter.
At each level retain only the components of weight greater than
$U_h/\Lambda^2$. Mark the final survivors $\mathcal C=\mathcal X_H$
and use this mask throughout. Write $\Delta_S=D_S+[d_S]$ for the
outstanding warm change on $S$, where $D_S$ comes from unmarked
vertices and $[d_S]$ from marked vertices.

In the actual process start again with all active vertices. Use the
same first graph, then physical distances at most $e^{10T_h}$,
keeping also the static edges between marked vertices at each level.
A component meeting $\mathcal C$ or of weight greater than $U_h$
survives without a test. Test every other component by \eqref{re:tests},
restoring it on success and keeping it on failure. Restore successful
components simultaneously. A zero change passes automatically.
All decisions concern whole components, including their vertices
of zero realized change. Between tests add just the native increments.
Thus at every time the reference equals the native matrix minus the
sum of the outstanding warm changes.

By \eqref{trn:ordinary}, $U_h\lesssim_* MD^{-.03988}=o(MD^{-.0105})$.
The second cutoff in Section~\ref{startM} bounds the sum of the
individual ranks for any eligible component by
\begin{equation}\label{trn:rank}
 r_h=D^{-.00018}U_h=D^{-.00006}k_h,\qquad
 \sum_{h=1}^H r_h/K\lesssim_*\Lambda D^{-.04006}=o(1).
\end{equation}
Take the union of all cells with nonzero individual residual as
support. Each such cell contributes at least one to the rank sum and contains
$O(M^{64})$ sites. This gives a polynomial bound on the support size
with degree independent of $C_1$. At each ordinary test the source
spaces of Section~\ref{re:uniform} have dimension at most $r_h+1=o(K)$
including the singleton. Thus their reset bound
$\exp(C_*(r_h+1)-c_*K)$ pays for the at most $V^2$ choices per level.

After $t_0=T_H$ use $N=500$ further rounds. Put
\begin{equation}\label{trn:rounds}
 \begin{gathered}
 t_s=T_HD^{.00006s},\qquad W_s=t_sD^{.00008},\qquad
 a_s=D^{-.00004s},\qquad k_*=\lfloor MD^{-.05}\rfloor,\\
 b'_s=c_2a_s,\qquad \tau_s=c_3a_s,\qquad
 R_s^{\rm test}=\tau_s t_s/1000\qquad(1\le s\le N).
 \end{gathered}
\end{equation}
Here $c_2$ is the small regularization constant for
Section~\ref{startE}, and $c_3$ is sufficiently small for
$\tau_s\le b'_s/200$ and the restrictions in Section~\ref{sc-B20-1}.
Use entry exponent $\alpha_s=\tau_s/10^5$.
At $t_s$ join all outstanding vertices at physical distance at most
$e^{10t_s}$. Test every component of weight at most $W_s$, including
marked components, and at $t_N$ test all components irrespective of
weight. Use \eqref{low:I:8} at $T=t_s$ with parameter $\tau_s$.
A failure now stops the construction. On success restore all tested
components. Previous connections persist among survivors, and graph
edges never enter the Hamiltonian.

The relevant scales are
\begin{equation}\label{trn:margins}
 \begin{gathered}
 j=t_N\asymp_* MD^{-.01}=o(P/\Lambda),\qquad
 \min_s a_s^2t_s\asymp_* MD^{-.05},\\
 R_s^{\rm test}\asymp_* MD^{-.04+.00002s},\qquad
 \min_s R_s^{\rm test}/k_*\asymp_*D^{.01002}.
 \end{gathered}
\end{equation}
Indeed $j\Lambda/P$ is $O_*(\Lambda^2D^{-.01}/b)$ or
$O_*(\Lambda D^{-.00995})$, respectively. Thus $e^{10j}\ll L$ and
$\ell_j=o(L)$ in both cases. The number $N$ is fixed throughout.

\subsection{Ordinary failures and the surviving components}\label{trn:forest}

The goal of this step is to obtain \eqref{trn:prefix} and
\eqref{trn:unmarked} below before each diagonal test. We work up to
the first violation of the common estimates of
Section~\ref{inner:closing}. At every return impose the physical
bound $\max_x |V^{\rm nat}(x)|\le1$. Its total unconditional cost is
at most $2(H+N)V e^{-M/2}$ since
$\gamma e^{-T}/Y\ge\eta_f$ for $T\le j$ by \eqref{sharp:reserve} and $j=o(P)$. At an ordinary return $T=T_h$
also bound the absolute scaled increments from $\tau T$ to $T$ by
$K e^{-\tau T/2}$ at all sites, at total cost at most $2HV e^{-K^3/2}$.

\paragraph{A path from a failed test.}
This argument works in both parts of the schedule. Write $\theta=\tau$
or $\tau_s$ and $k=k_h$ or $k_*$, respectively. Let $Z$ bound entries,
fields, reciprocal imaginary parts and the polynomial factors in
\eqref{re:witness}, with $\log Z\le\theta T/10^5$.
For the ordinary legs this follows from Section~\ref{re:uniform}
and \eqref{trn:rank}. For the later legs we prove the bound below
before applying the test. At a failure take the unit forcing $\chi$
of \eqref{re:witness} and put
$v=G^b\chi/A$ with $A=\max_{F_0}|G^b\chi|$, where $F_0$ is the support
of the tested change. Any extra site needed is within $e^{3T}$ of
$F_0$, by the localization argument for \eqref{re:witness}.

Start at a maximizer in $F_0$. For a singleton forcing in the small
imaginary part test, choose a horizontal unit vector $e$ so that
the next $2k+1$ forward columns avoid the source column. This is
possible since $4k+2<L$. In the norm test either orientation works.
After adding the change the rows in the $M^2$ neighborhood of $F_0$
are native by separation. At a current site $z$ the equation at $z+e$,
divided by $Y$, gives
\[
 |v(z)|\le \frac{|\chi(z+e)|}{AY}
 +10\max_{w\in\{z+e,z+2e,z+e+e_2,z+e-e_2\}}|v(w)|.
\]
Here $e_2$ is vertical. Since $Y\ge c_\kappa$, we have
$\beta_T Z/Y\le C_\kappa K^{-1}e^{-(1-\theta/10^5)T}$ and hence
$|u|+1+\beta_T Z/Y\le6$. The forcing term vanishes in the singleton
case. In the norm case it is at most
$Z^4e^{-5\theta T}/Y\le C_\kappa e^{-(5-4/10^5)\theta T}
\le e^{-4\theta T}$, since $\theta T\to\infty$ uniformly.
Taking a maximizer at each step preserves at least $1/20$ of the
current modulus by \eqref{trn:ordinary} and \eqref{trn:margins}.
All $k$ sites are distinct by strict horizontal advance. The entire
path $\mathcal P$ in the $2k$ neighborhood therefore satisfies
\begin{equation}\label{trn:path}
 \min_{z\in\mathcal P}|v(z)|\ge20^{-k}\ge
 \begin{cases}
 e^{-\epsilon T_h}&\text{at }T_h,\\
 2e^{-R_s^{\rm test}}&\text{at }t_s .
 \end{cases}
\end{equation}

\paragraph{The ordinary conditional bound.}
For a root within $M^2$ of a support site, all the supertiles in
its comparison window lie within two indices of the supertile of that
site. All active ones have belonged to its component since the first
graph. Thus the local unmarked cost for each ordinary test is at
most $U_h$. Prescribe the paths
satisfying this cost condition at warm time and protect them while
the corresponding vertices are outstanding. By \eqref{low:M:3} their
real spaces have dimension at least $d_1k_h$, initial Gram floor
$c_*/Y$ and a fixed fourth moment bound. Apply
\eqref{eq-B21-21-796}--\eqref{eq-B21-21-798} with exponent
$\epsilon/4$ and use \eqref{eq-B20-20-781} at remote restorations,
as in Section~\ref{startA}. The ordinary Gram floor is at least
$e^{-\epsilon T_h/2}$, absorbing $O_\kappa(1+\log_+Y)$ initially and a
constant per earlier return. The fixed tolerance costs
$\exp(C_* k_h-c_*K)$ per reset. There are at most $2V4^{k_h-1}$ paths
per length. Including levels and unit resets, the logarithmic cost
is $O_*(p)+o(K)$ since $\max_h k_h/K\lesssim_*\Lambda D^{-.04}$.

Let $\mathcal G_h$ denote all the prescribed bounds through $T_h^-$,
including the two cutoffs above. For $m_1$ distinct eligible components
specified from the incoming history $\mathcal F_i$, we claim
\begin{equation}\label{trn:joint}
 \Pr\big(\mathcal G_h,\ \text{all $m_1$ fail}\mid\mathcal F_i\big)
 \le e^{-c_1m_1 T_h k_h}.
\end{equation}
Apply Lemma~\ref{re:joint} with $T=T_h$, $k_l=k_h$ and $A$
the $2k_h$-neighborhood of each support $F_0$. These blocks have
polynomial cardinality by \eqref{trn:rank} and the cell size bound.
Their separation is at least $e^{10T_h}/2$, $i<\tau T_h$ and
$e^{T_1}\gg p$. Prescribe all allowable paths from $F_0$ and take
$D'=D$ for each path $D$. The preceding propagation gives
\eqref{re:protected} on $d_1 k_h$ real directions, and
\eqref{trn:path} gives the required modulus at every site of a
witness path. Since $r_h=o(k_h)$ by \eqref{trn:rank},
\eqref{re:failure} yields \eqref{trn:joint} with a fixed $c_1>0$.

\paragraph{Counting the earlier parts.}
For a prescribed set $S$ incoming at level $r$ in the combined schedule,
restrict all earlier graphs to $S$. These restrictions give the true
earlier partitions on the event in question. Indeed any outside vertex
connected to a surviving one would still belong to $S$. Thus conditional
on the warm history the required partitions and the earlier ordinary
eligibilities are specified. Write $q_h(S)$ for the number of eligible
parts in that partition at ordinary level $h$, and put
\[
 F_r=\sum_{\substack{h<r\\h\le H}} q_h(S)T_h k_h.
\]
Each of these parts must have failed. As in the proof of
\eqref{low:D:7}, check membership of the specified parts before the
fresh leg and integrate \eqref{trn:joint} backwards. This bounds the
conditional probability of the required ordinary failures on the
reached estimates by $e^{-c_1F_r}$. At later rounds retain the necessary
weight inequalities and drop all further success indicators in this
bound.

An earlier ordinary partition has at most
$B(S)\Lambda^2/U_h+q_h(S)$ parts by \eqref{low:D:7}. At an earlier
diagonal round $s$ it has at most $B(S)/W_s$, since a tested part
cannot survive on a continuing history. Thus in the spanning tree
estimate \eqref{low:D:8}, apart from $O(|S|)$ for the first graph,
the coefficient of $B(S)$ is at most a constant times
\[
 \begin{aligned}
 &\sum_{h<H}\frac{T_{h+1}\Lambda^2}{U_h}
  +\frac{t_1\Lambda^2}{U_H}
  +\sum_{1\le s<N}\frac{t_{s+1}}{W_s}\\
 &\hspace{2em}\lesssim_*
  \Lambda^3D^{-.00012}+\Lambda^2D^{-.00006}+ND^{-.00002}=o(1).
 \end{aligned}
\]
The coefficient of $F_r$ is
$O_*(\max\{\max_{h<H} T_{h+1}/(T_hk_h),t_1/(T_Hk_H)\})=o(1)$.
Writing $\mathcal D(S)$ for six times the minimum tree sum of
$\log(1+d_g)$ in supertile index distance, we obtain
$\mathcal D(S)\le A_r/4$ with
$A_r=a_* B(S)+c_1 F_r+\Lambda |S|$. Indeed \eqref{low:M:2}
supplies the factor $e^{-\Lambda|S|}$ in the warm moment estimate.
The doubled tree sum in \eqref{low:D:9}--\eqref{low:D:10}, with
failure power $80$, now gives simultaneously
\begin{equation}\label{trn:prefix}
 A_r\le 4\cdot83p,\qquad \mathcal D(S)\le83p,\qquad
 |S|\le C_*pD^{-1.4}
\end{equation}
except with probability $o(V^{-80})$ on the reached estimates. The last
bound uses the minimum positive weight. We may stop before testing the
first incoming component violating this bound, since the probability
calculation uses only earlier legs. The tree cutoff fixes a constant
$C_F$ with at most $e^{C_Fp}$ candidate sets.

Now take $S$ incoming at a diagonal round. The recursion for the
unmarked cost in Section~\ref{startD} stops at $H$. Its geometric
hypothesis holds because for $h\ge2$ a simple path of ordinary edges
in $S$ has diameter at most
$C|S|(M^{30C_1}\Lambda^2+e^{10T_h})<e^{11T_h}$. In a marked component
the path to the first marked vertex uses only ordinary edges.
Whenever $q_h(S)>0$ we have $U_h>D^{1.4}$ and hence
$T_h\gtrsim D^{1.4-.00012}$. Since $H=O_*(\Lambda)$,
\begin{equation}\label{trn:unmarked}
 \begin{aligned}
 B(S\setminus\mathcal C)
 &\le(1-\Lambda^{-2})^{-H}\sum_{h\le H}q_h(S)U_h\\
 &\lesssim_* F_r D^{-1.4+.00024}
 \lesssim_* pD^{-1.4+.00024}\le MD^{-1.2}.
 \end{aligned}
\end{equation}
Here we used $U_h/(T_hk_h)=D^{.00012}/T_h$ on the contributing levels.
The bound applies to the unmarked cost in every required path window
by the first graph. It also gives $\rank D_S=o(k_*)$ even with the
unrestricted rank multiplier $D^{.000016}$.

At any previous test time $v$, the number $m(v,S)$ of earlier parts
is consequently bounded by
\begin{equation}\label{trn:covers}
 m(v,S)\lesssim_*\min\{p D^{-1.4},p\Lambda^2/v\}.
\end{equation}
Indeed use $|S|$ for the first bound and the two partition bounds
above with $q_h(S)\le F_r/(T_h k_h)$ for the second. The parts have
diameter at most $M^{30C_1+O(1)}e^{12v}$, and every restoration at
$v$ is at distance greater than $e^{9.9v}$ from the surviving
supports and their $M^2$ buffers. At the first level the supertile
side suffices for this separation.

For $S$ actually tested at $t_s$ we need a sharper bound on
$m_{\rm prev}=m(t_{s-1},S)$. Since $T_H k_H\gg p$,
\eqref{trn:prefix} excludes a charged failure at $H$. Hence
\begin{equation}\label{trn:prev}
 m_{\rm prev}\lesssim_*
 \begin{cases}
 W_1\Lambda^2/U_H\lesssim_*\Lambda^2D^{.00002}&s=1,\\
 W_s/W_{s-1}=D^{.00006}&2\le s<N,\\
 p/W_{N-1}\lesssim_*D^{.00998}&s=N .
 \end{cases}
\end{equation}
The last line uses only $B(S)\lesssim_*p$ at the unrestricted test.
After multiplication by $a_s$ the three bounds are respectively
$O_*(\Lambda^2D^{-.00002})$, $O_*(D^{.00006-.00004s})$ and
$O_*(D^{-.01002})$. Thus the sum over the fixed $N$ rounds of the
maxima of $m_{\rm prev}a_s$ is $o(1)$, taking a maximum over an
empty family to be zero.

\subsection{Entry estimates and restricted sources before a test}\label{trn:entries}

Fix a reached leg from $i=t_{s-1}^+$ to $T=t_s^-$, and write
$R=R_s^{\rm test}$ for the scalar in \eqref{trn:rounds}. The goal of
this step is to obtain \eqref{trn:logs} and \eqref{trn:source}
before the restoration at $T$. The timing needs some care. In fact
\begin{equation}\label{trn:timing}
 \frac{i}{T}=D^{-.00006},\qquad
 \frac{i}{a_sT}=D^{.00004s-.00006}.
\end{equation}
Starting at $s=2$ the latter ratio diverges. Thus the sufficient
hypothesis on $i$ in \eqref{low:E:11} and the timing condition
$i<\tau_s T/2$ of Section~\ref{sc-B20-6} both fail. We control
entries by the preceding successful test and give a separate
Gaussian comparison below.

Put $L_0=T_H$ and $L_r=\tau_r t_r$ for $1\le r\le N$. We claim that
on the stopped leg, outside the exceptions estimated below,
\begin{equation}\label{trn:logs}
 \begin{aligned}
 \sup_{i\le v\le T}\log\max_{x,z}
  \big(2+|G_{xz}(v)|+|\nu_x(v)|+y_x(v)^{-1}\big)
 &\le C_*(1+\Lambda+L_{s-1}+\sqrt T+T/\sqrt K)\\
 &=o(R/\Lambda).
 \end{aligned}
\end{equation}
At $T_H^+$ the ordinary estimates suffice, even using the full
inverse norm from the absorption. For the inductive step suppose
round $r=s-1\ge1$ has succeeded. For a single patch its inverse
with the old field satisfies
\[
 G^b=G-GS_bG,\qquad S_b=\Delta-\Delta G^b\Delta,\qquad
 \|S_b\|\le e^{6L_r}.
\]
This follows from the norm test on the support and polynomial bounds
on $\Delta$. The support size is polynomial by \eqref{trn:prefix}.
By \eqref{trn:logs} on the preceding leg the entry logarithms of
$G^b$ are $O_*(1+\Lambda+L_r)$. The same holds for the joint frozen
inverse. For a first endpoint $x$, use the single patch meeting its
$e^{4t_r}$ neighborhood, or zero if there is none. In comparing to
the sum, one inverse crosses distance $e^{4t_r}$ in the resolvent
identity. Exponential conjugation at rate $e^{-5t_r/4}$ as in
Section~\ref{sc-B20-3} makes the error negligible even with the
volume factor, since $e^{t_r}\gg p$. In particular the joint frozen
diagonal satisfies $y_x^b\ge e^{-2L_r}/2$ everywhere.

The positive root after the preceding return satisfies
$\max_x(|\nu_x^\#|+1/y_x^\#)\le e^{7L_r}$ by
\eqref{eq-B20-20-749}. To correct the entries, use the resolvent
identity between this root and the joint frozen inverse. Cauchy--Schwarz
and the Ward identities with absorptions $\beta[y]$ and $\beta[y^\#]$
give
\[
 |(G^\#-G^b)_{xz}|
 \le\sqrt{y_x^b y_z^\#}
     \left\|\frac{\nu^\#-\nu}{\sqrt{y y^\#}}\right\|_\infty
 \le e^{O_*(1+\Lambda+L_r)} .
\]
Thus the initial logarithm for this leg costs $O_*(1+\Lambda+L_r)$,
including near a restored patch.

On the continuous leg use the scalar estimates \eqref{growth:noise}.
First stop $\log y_x$ at the envelope from the preceding initial
bound, drift $C_*T/\sqrt K$ and martingale oscillation $C_*\sqrt T$.
The bracket rate is $O_*(1/K)$, so the probability of an excess is
$O_*(e^{-c_*K})$ per site. With $Y'$ the resulting deterministic
upper bound on $y$, the entry drift and bracket rate are at most
$C_*Y'/\sqrt K$ and $C_*(Y')^2/K$. Threshold $C_*Y'\sqrt T$
therefore costs $O_*(e^{-c_*K})$ per pair. This proves the first
line of \eqref{trn:logs}. The second follows from
$L_{s-1}/R=O_*(D^{-.00002})$ even for $s=1$, and
\eqref{trn:margins}. These bounds use only the data through the
previous jump and the continuous estimates up to the current stops.

\paragraph{Compression on the preceding parts.}
At time $i$ the incoming component and its $m_{\rm prev}$ parts
are determined. Let $S_\alpha$ be the disjoint portions of its
support on those parts, and let $P_\alpha$ include their coordinates.
Put $d_s=\lfloor a_sK\rfloor$. We obtain
\begin{equation}\label{trn:source}
 s_{d_s}(R_TG_TP_\alpha)\le e^{-10b'_s T},\qquad
 \|\xi\|_{\mathscr B}^2=\xi^*\Im G_T\xi+e^{-b'_s T}\|\xi\|^2 ,
\end{equation}
together with \eqref{eq-B20-20-747} in this norm on the full support
plus any singleton. Here $R_T=[\sqrt{\beta_T y_T}]$ and a singular
value beyond the input dimension is zero.

We verify the change to \eqref{low:E:11} in the proof of
\eqref{low:E:1} and \eqref{low:E:8}. The regularizer
$\kappa(v)=K^{-1}\exp(C_\kappa(1+i)-\lambda(v-i))$ has fixed
decay rate $\lambda$ in the local notation of Section~\ref{startE}.
At every fixed positive fraction of $T$ its exponent is bounded
above by $-cT$ for large $M$, by $i=o(T)$. This also holds at a
fixed fraction of the auxiliary endpoint $\delta T$ in the proof
of \eqref{low:E:8}. The correction from the input coordinate in
the commutator estimate costs $\log(1+\operatorname{diam}S_\alpha)
=O_*(i+\Lambda)=o(T)$ in the logarithm. It is absorbed by
$\ell_v^{-1}\kappa(v)^{-1/2}$ on the last half, since $\lambda<1$.

The smaller scale $a_sT$ enters in two other estimates. For a real
orthonormal frame $U$ of $d_s$ inputs on $S_\alpha$ and
$v=3T/4$ or $3\delta T/4$, we have
\[
 \frac1{d_s}\log\det\big(U^\top\Im G_v U+\kappa(v)\Id\big)
 \le \log\Big(1+\kappa(v)+\sum_{z\in S_\alpha}y_z(v)\Big)
 =o(a_sT)
\]
by \eqref{trn:logs} and the polynomial support size. At $\delta T$
the multiplicative factor
$K\max_x y_x(\delta T)^{-1}\|G_{\delta T}\xi\|_\infty^2$ for a
discarded unit direction $\xi$ in \eqref{low:E:9} is at most $\exp(o(a_sT))$ for
the same reason. These bounds leave the negative drift and the
discarded-direction estimates unchanged. Use the bracket
$C_*/K$ of \eqref{low:E:12} for the unit intervals. Their total
cost per frame is $O_*((1+T)e^{-c_*K})$. The determinant and
discarded-direction deviations have cost $O_*(e^{-c_*a_s^2KT})$
by \eqref{trn:margins}. A bound with exponent only $c_*a_sK$
on the unit intervals would be insufficient when $p/K$ stays positive.

Finally the direct sum of the retained input spaces at $\delta T$
has dimension at most $m_{\rm prev}d_s=o(K)$ by \eqref{trn:prev}.
All added singleton and discarded directions in the proof of
\eqref{low:E:8} are specified before their subsequent innovations.
Thus the full source estimates hold with the threefold constants
there, uniformly in $s$.

\subsection{The inverse tests at a diagonal round}\label{trn:comparison}

Fix the current $s$, a candidate $S$, a site $x$ and one of the two
failure types. With $T=t_s$ and $R=R_s^{\rm test}$, the goal of this
step is to obtain
\begin{equation}\label{trn:section}
 \Pr\big(S\text{ reached and tested},\
      \text{pre-test estimates},\ \text{failure at }x
      \mid\mathcal F_{i_w}\big)
 \le e^{-c_*k_0R},\qquad k_0=\lfloor d_1k_*/2\rfloor .
\end{equation}
All earlier successes required to reach this test are included
on the left. We first check the deterministic comparisons that will
hold at any point satisfying the pre-test estimates.

\paragraph{Paths and exterior products.}
Use the same warm spaces from \eqref{low:M:3} for paths of $k_*$ sites at
every diagonal round. Their local costs fit by \eqref{trn:unmarked}.
The log loss in the Gram floor through $T_H^+$ is $O_*(T_H+\Lambda)$
by the ordinary protection argument. Thereafter sum the unit-interval
estimate \eqref{low:A:8} on each reached leg, with the same real
space of dimension at most $k_*$, and use \eqref{eq-B20-20-781} at
each remote jump. Since successive times grow geometrically or faster,
the total loss is at most
\begin{equation}\label{trn:gram}
 C_*\big(T_H+\Lambda+\sqrt T+T\sqrt{k_*/K}\big)=o(R/\Lambda).
\end{equation}
Indeed $T_H/R\lesssim_*D^{-.00002}$ and
$\sqrt{k_*/K}/a_s\lesssim_*\sqrt\Lambda D^{-.025+.02}$.
The additional path and net costs are $\exp(O_*(p)+o(K))$ as
$k_*=o(K)$. Every site of the forced path satisfies
\eqref{trn:path}, so any $k_0$ orthonormal inputs in the retained
space give the frame in \eqref{low:H:1}.

Use the support $F_0$, its $M^2$ neighborhood $F$ and the inclusion
$P_F$ of $F\cup\{x\}$ as in Section~\ref{inner:compare}. Write
$n_F=|F\cup\{x\}|\le M^{D_2}$. If there is a failure, the path
it forces ensures $n_F\ge k_0$. Take $D_3>D_2+10$ and
$D_4>D_3+D_2+100$, and set
\[
 w_z^0=2|d_{S,z}|+M^{-D_3},\qquad W=[w^0],\qquad
 \sigma=M^{-D_4}.
\]
The marked rule and \eqref{trn:prefix} give
$\sum_z w_z^0\lesssim_* K^{.02}D^{.0001/32}p+M^{D_2-D_3}\le K^{1.1}$.
The size, weight and cover conditions of Section~\ref{startG} can all
be checked on the warm candidates, using \eqref{trn:covers} for the
covers. Restrict the tree family to sets satisfying those conditions.
Stop their estimates on loss of separation from a restoration.
For every candidate that reaches the present test these estimates
therefore extend through $T^-$, adding the singleton only at observation.

In particular, \eqref{growth:final} and \eqref{growth:transition}
bound the logarithms of the exterior products in \eqref{low:H:8}
through lost order $k_0$ by
\[
 O_*\big(k_0+K^{1.3}+M^2\Lambda^2D^{-.7}+T\big)
 \le \mathcal H,\qquad \mathcal H=M^2D^{-.3}.
\]
Here the improved entry estimate on surviving sites in
Section~\ref{startG} is used for the earlier rank approximations.
This bound concerns the full compressed resolvent before the test.
For the extrapolation in \eqref{low:H:2}--\eqref{low:H:3} we have
\[
 k_0R\gtrsim_*M^2D^{-.08998},\qquad
 \frac{(1+\mathcal H)\Lambda}{k_0R}
    \lesssim_*\Lambda D^{-.21002}=o(1).
\]
All logarithms of polynomial factors are $O_*(\Lambda)$, and the
remaining logarithms in \eqref{low:H:3} are $o(R/\Lambda)$ by
\eqref{trn:logs} and \eqref{trn:gram}. The paths cost
$O_*(p+\Lambda+k_*)=o(k_0R)$ in the logarithm.

\paragraph{Comparison across histories.}
By \eqref{trn:timing} the interval starting at $\tau_sT$ need not
be fresh given the preceding return. Use the comparison of
Section~\ref{inner:compare} conditional on the warm history.
On $F\cup\{x\}$ leave free the scaled Gaussian increments $X,Z_2$
on two disjoint deterministic intervals between $i_w$ and $T_1$,
with respective coordinate standard deviations $\sigma,e^{-20R}$.
There is variance comparable to $Y^2M^{-61}$ available there.
Fix the independent Brownian bridges in variance time and the rest
of the noise, continuing the driving paths also on stopped histories.
Restrict attention to the section where the earlier requirements,
the current pre-test bounds and the cutoffs
\[
 \|X\|_\infty\le\sigma Rn_F,\qquad
 \|Z_2\|_\infty\le e^{-20R}Rn_F
\]
hold and $S$ is tested. The cutoffs alone cost at most
$4n_F e^{-R^2 n_F^2/2}$.

If this section is nonempty choose one comparison point $\mathrm a$
in it. The reference matrix identity at every return gives
\eqref{low:I:11} exactly. The residual on $S$ cancels between any
two points. All other outstanding changes in either realization
are at distance greater than $e^{10T}$ from $S$, even if earlier
decisions differed. Thus their difference contributes just the
remote term in \eqref{low:I:11}. With the offset
$d=d_S-X^{\mathrm a}-Z_2^{\mathrm a}$ the cutoffs give
$w_z^0\ge |d_z|+\sigma Rn_F$. The source space
$\operatorname{ran}_{\mathbb C}D_S+\mathbb C P_F^*e_x$ in compressed
coordinates has dimension at most $\rank D_S+1=o(k_*)<k_0/300$.

For a witness to failure as in \eqref{low:I:9}, use the entire path
of \eqref{trn:path} for $I'$ in \eqref{low:I:10}, with $k_*$ in
place of $n_*$. Subtract the two pencils
as in \eqref{low:I:12}. The remote term is negligible by exponential
conjugation, since any extra forcing site lies within $e^{3T}$ of
$F_0$. For the field term the two factors $\beta_T^{-1/2}$ from
the maps in the Ward estimate and from the witness norm cancel
$\beta_T$. By \eqref{trn:logs} the error is at most
$e^{-\tau_s T+o(R)}=e^{-1000R+o(R)}$. Hence \eqref{low:I:13} holds
with the compressed matrices and all path frames taken at the
single point $\mathrm a$. The family of possible paths is common
to the section because the warm data and $S$ fix their local budgets.

By \eqref{low:H:4} with the variant \eqref{low:H:8}, the unrestricted
product Gaussian measure of this covering event is at most
$e^{-c_*k_0R}$. The earlier outcomes can depend on both increments.
They restrict the section being bounded, while its measure is
computed under the original product law. The bound is uniform in the
choice of $\mathrm a$. Integrating, including the cutoff loss, proves
\eqref{trn:section} with a possible decrease of $c_*$. We sum these
bounds over the $N$ rounds, the $e^{C_Fp}$ candidates, sites and types.
Since $k_0R\gg p$, the sum is below any prescribed inverse power of $V$.

\subsection{Transfer after success and conclusion}\label{trn:closing}

We close the induction and prove \eqref{trn:prepared}. After both
tests have passed, use \eqref{trn:source} for each part of the
tested support. In the notation of \eqref{low:E:10}, let $\Pi$
project onto the direct sum of the retained input spaces at $T$.
Then $\rank\Pi\le m_{\rm prev}d_s$ and
$\|B_e(\Id-\Pi)\|\le \sqrt{m_{\rm prev}}e^{-10b'_s T}
+e^{-b'_s T/2}$. The polynomial dimension and $\|S_b\|\le e^{6\tau_sT}$
are absorbed in the last exponential margin, by \eqref{trn:logs}
and $\tau_s\le b'_s/200$. Splitting on one side as in
\eqref{low:E:10} yields
\[
 \|B_e S_b B_e\|_1\le 2m_{\rm prev}d_s+o(1).
\]
In the cyclic trace leading to \eqref{eq-B20-20-763} use this
trace norm once and operator norms on the other factors. Terms
with a differentiated change have the factor $e^{-T/8}$ from
\eqref{eq-B20-20-758} and polynomial dimension. Only actual matrix
entries are differentiated. The range and absolute row sums are
polynomial by the warm construction. Thus the locality argument in
Section~\ref{sc-B20-3} transfers the estimates to simultaneous
restorations, since each $e^{4T}$ neighborhood of a cell meets at
most one patch. The cost of the round is bounded by
$C_*\max_S m_{\rm prev}a_s+o(1)$, with the maximum over tested
components. The other transfer bounds
\eqref{eq-B20-20-749}--\eqref{eq-B20-20-752} follow with the same
substitution as in Section~\ref{startE}. In particular this justifies
the post-jump estimates used for the next leg in \eqref{trn:logs}.

For clarity, apply the order of choices of Sections~\ref{sc-B19-12},
\ref{sc-B20-6} and~\ref{inner:closing} with the threefold source
constants at every diagonal round. The recovered terminal ceilings
on $J_0,J_{60},J_{120}$ determine the bounds through order $30$.
Use $3S_0,3S_{30}$ in \eqref{eq-B20-20-751} to fix the next starting
$J_0,J_{60}$ before choosing the large order $m'$. The recovered
bound at $n'=4m'$ then determines $3S_{60},3S_{m'}$, hence the
starting $J_{120},J_{2m'}$, before choosing the weight at $m'$.
The terminal mixed bound similarly precedes the starting mixed
bound. The higher weight is restarted by \eqref{eq-B20-20-752}
and recovers by a fixed multiple of the starting time. This is
earlier than any required fixed fraction of $t_s$ by
\eqref{trn:timing}. The ordinary ratios were chosen large for these
same recoveries. The entry and Gaussian arguments above cover the
two uses of the stronger timing restriction on the later legs.

Finally use the continuous comparisons of Section~\ref{inner:closing}
once from $i_w$, subtracting the actual adapted jumps in
\eqref{eq-B3-3-77} before estimating the continuous increments.
Add back each deterministic jump bound on every currently eligible
square, which was eligible also at all previous jumps. By
\eqref{trn:rank} and \eqref{trn:prev} the total empirical, analytic
and spatial errors on every reached prefix are bounded by
\[
 o(1)+C_*\left(\sqrt{p/K}+p/K+\Lambda D^{-.04006}
                 +\sum_{s=1}^N\max_S m(t_{s-1},S)a_s\right)
 =o(1)+O_*(\sqrt{p/K}+p/K).
\]
The continuous cost has no factor counting the legs. A sufficiently
small fixed bound improves the common stops, including $\|Q\|\le1/8$,
and gives the two cell mass bounds since $\Im(m/Y)=1$.

The power $80$ in \eqref{trn:prefix} fixes $C_F$ first. Request
failure powers above $90+C_F$ in the estimates for individual
candidates, and choose the volume coefficient last. The remaining
bounds of the form $\exp(O_*(p)+o(K)-c_*K)$ then pay the required
unions. This gives total exceptional probability at most $V^{-60}$.
At $j=t_N$ all changes have been restored. The positive root has
$\log\max_x(2,|\nu_x|+1/y_x)\le C_*(1+j)$ by \eqref{eq-B20-20-749},
and the last transfer gives \eqref{re:data} and \eqref{re:weighted}.
The estimate \eqref{trn:prepared} is as small as required for fixed
small $b$ and tends to zero for $P=MD^{-.00005}$. The construction
and its success event are measurable through $j$, so the subsequent
native increments are independent of this history. This completes
the short-path case of Proposition~\ref{prop:sharp}.

\clearpage
\section{A range of volumes at regular energies}\label{sec:volumerange}

Fix a compact interval $I$ in $(-4,0)$ or $(0,4)$. The time of the
last test in Section~\ref{startK} can exceed the observation time on
a smaller square. We adjust the schedule to $p=1+\log V$, where
$V=L^2$, keeping the same estimates on the polynomial squares.
The observation time can then be chosen independently of $E\in I$.

\subsection{Preparation on a prescribed square}

\begin{theorem}[Gaussian preparation]\label{thm:preparation}
Fix $0<\eta_0,u_f<1$ and $D_0>0$. Use the elapsed time and the
physical normalization of \eqref{eq:native}--\eqref{eq:field}. Put
$S=u_f\log V-\log\mf$, so $\beta_S=V^{-u_f}$, and suppose
\begin{equation}\label{eq:range}
 \mf^{\eta_0}\le p\le\bar c\,\mf,\qquad c=p/\mf .
\end{equation}
For sufficiently small fixed $\bar c>0$ and all large $\mf$ there is
a deterministic time $j$, independent of the energy, with
\begin{equation}\label{eq:time}
 p^{3/4}\le j\le p c^\omega<S,\qquad \omega=10^{-9}\eta_0 .
\end{equation}
For each fixed $E\in I$ the following hold together with probability
at least $1-V^{-D_0-5}$.

At $j$ the comparison matrix has returned to $H_j^{\rm nat}$. The
field is regular to order $k$ with accuracy $e$ in the sense of
Section~\ref{sec:preparation}, including \eqref{eq:form} and
\eqref{eq:orders}, and
$\log\max_x(2,|\nu_x(j)|+1/y_x(j))\le C(1+j)$.
This first assertion uses only the enlarged history through $j$.
Subsequent native increments are independent of that history.

Continuing with the native increments to $S$ gives
\begin{equation}\label{eq:terminal}
 \begin{gathered}
 J_0(S)+J_{2k}(S)\le C_k,\\
 \frac{\log\max_x(2,|\nu_x(S)|+1/y_x(S))}{\log V}
 \le C_*\left(c^\omega+\frac{\log\mf}{p}+p^{-1/2}+\mf^{-1/2}\right).
 \end{gathered}
\end{equation}
The gap, form and low moment constants can be fixed first. One may
then prescribe any sufficiently large fixed integer $k$ and, after
fixing the bounds at that order, any small fixed $e>0$. The volume
coefficient and size threshold are chosen last, uniformly in $E$.
\end{theorem}

\begin{proof}
Only in this proof take $M=\mf$, $\Lambda=\log M$, $D=M^{.0001}$.
Use \eqref{intro:units} at $E$ with total variance $M^{-1}$, so
the added variance in the warm estimates is zero. Choose the edge
margin to contain $I$ in the short path range for all large $M$.
Section~\ref{rg:free} gives
$|m|\lesssim_I1$, $Y=\Im m\asymp_I1$, $K=M/Y\asymp_I M$.
In particular $p/K$ can be made as small as required. We first work
in translated time $t=s-\log Y$, up to a time $t_\dagger$ specified
below. At every return the exposed physical variance is at most
$M^{-1}$. Since $\Lambda=o(p)$ the balanced partition in
Section~\ref{as:sec} works on the prescribed square, with the same
even comparison side $6N_{\rm tile}\asymp M^{30C_1}$, regardless of
divisibility of $L$.

\paragraph{Common estimates.}
Use the constants and ordinary levels in \eqref{trn:ordinary},
changing only the stopping index $H$. In both schedules $T_H\lesssim_*
MD^{-.04}$ and $\Lambda\ll t_\dagger=o(p)$, so $e^{10t_\dagger}\ll L$.
We use Proposition~\ref{low:M:warm} with this prefix of the ordinary
paths and, when needed, one terminal family of length
$MD^{-.09}\lesssim k_*\le MD^{-.05}$. Indeed the assignment still
uses $O_*(\Lambda)$ families with at most $2(6N_{\rm tile})^2 4^{k-1}$
paths of length $k$ per window. Thus \eqref{low:M:7} and the net
estimate \eqref{low:M:9} hold with the same bounds. All ordinary
thresholds are $O_*(MD^{-.03988})$. For the terminal family keep
$U_*=MD^{-1.2}$, so the second support cutoff still applies and
\eqref{low:M:11} gives
$r_\pi/k_*\lesssim_*D^{-.00018}(1+D^{-1.11})=o(1)$.
The cost estimate \eqref{low:M:2} precedes the choice of mask.

In particular \eqref{trn:rank} holds for every ordinary test. Since
the first graph keeps all active vertices of a required comparison
window in the component of its support site, their unmarked cost
for an eligible component is at most $U_h$. Thus \eqref{trn:joint}
applies on the reached common estimates. Indeed the separation and
the ratios of successive ordinary times are unchanged, and the
logarithm of the number of path tests and resets is
$O_*(p+\Lambda+\max_h k_h)=O_*(p)+o(K)$.

\paragraph{Ordinary tests alone.}
For $p\le MD^{-.04}$ take the empty mask, omit the terminal family
and set
\[
 H=\min\{h:T_h\ge p^{1-6\cdot10^{-9}}\},\qquad t_\dagger=T_H .
\]
Here $T_H^2\gg p$ and $U_H/p\gtrsim_* D^{.00012}p^{-6\cdot10^{-9}}
\ge M^{6\cdot10^{-9}}$. Use the ordinary graphs and test every
component of weight at most $U_h$. For a set $S'$ incoming at
$r\le H$, its earlier parts must have survived as whole components.
With $q_h$ the number of eligible earlier parts and
$F_r=\sum_{h<r}q_h T_h k_h$, backwards conditioning gives the
factor $e^{-c_1 F_r}$ by \eqref{trn:joint}. Now
$m_h\le B(S')/U_h+q_h$, since every ineligible part weighs more
than $U_h$.
In \eqref{low:D:8} sum only over $h<r$. The coefficients of
$B(S')$ and $F_r$ are bounded respectively by constants times
\[
 \sum_{h<H}\frac{T_{h+1}}{U_h}\lesssim_*\Lambda D^{-.00012},
 \qquad \max_{h<H}\frac{T_{h+1}}{T_h k_h}\lesssim_*\Lambda^{-1}.
\]
Both vanish. Thus \eqref{low:M:2} and the tree summation
\eqref{low:D:9}--\eqref{low:D:10} give $B(S')\le C_*p$ before
every test, with any prescribed failure power. In particular every
final component is eligible. Conditionally on the incoming history
the probability of a failure together with the common estimates is
at most $V e^{-c_1 T_H k_H}$, below every fixed inverse power of $V$.
The transfer in Section~\ref{re:uniform} requires only the ordinary
charges $\sum_{h\le H}r_h/K=o(1)$.

\paragraph{Diagonal tests on larger squares.}
For $p>MD^{-.04}$ take
\[
 H=\min\{h:T_h\ge pD^{-.04}\},\qquad
 k_*=\lfloor pD^{-.05}\rfloor,\qquad t_\dagger=t_{500}.
\]
Keep the mask selection and all other definitions in
\eqref{trn:rounds}. Then $T_H k_H\gg p$ and
\[
 \begin{gathered}
 t_{500}\asymp_* pD^{-.01},\qquad
 \min_s a_s^2 t_s\asymp_* pD^{-.05}\longrightarrow\infty,\\
 R_s^{\rm test}\asymp_* pD^{-.04+.00002s},\qquad
 \min_s R_s^{\rm test}/k_*\asymp_* D^{.01002}.
 \end{gathered}
\]
The tree coefficients in Section~\ref{trn:forest} are unchanged
up to constants, since $t_1/T_H$ and all later ratios are unchanged.
In particular \eqref{trn:prefix}--\eqref{trn:covers} hold with the
chosen failure power. The unmarked rank is at most
$D^{.000016}MD^{-1.2}=o(k_*)$. The bounds in \eqref{trn:prev}
still hold, including $p/W_{499}\lesssim_*D^{.00998}$, so
$\sum_s\max m_{\rm prev}a_s=o(1)$.

For $T=t_s$ and $R=R_s^{\rm test}$ the preceding logarithmic scale
in \eqref{trn:logs} divided by $R$ is $O_*(D^{-.00002})$.
Moreover $\Lambda(\sqrt T+T/\sqrt K)=o(R)$ by the lower bound on
$a_s^2T$ and $a_s\ge D^{-.02}$. In particular for
$\tau_s=c_3a_s$ the minimum of $\tau_s t_s$ is bounded below by
a fixed multiple of $MD^{-.07998}\gg\Lambda$ and that of $a_s^2 t_s$
by a fixed multiple of $MD^{-.09}$. Thus the entry and source argument
of Section~\ref{trn:entries} applies, with the same recovery ratios
and deviation exponents $c_*K$ and $c_*a_s^2KT$.
The Gram loss in \eqref{trn:gram} is $o(R/\Lambda)$ since
$T_H/R\lesssim_*D^{-.00002}$ and
$\sqrt{k_*/K}/a_s\lesssim_*D^{-.005}$.

For the exterior products the first two returns are unchanged.
Starting at $h=H$, the two ratios in \eqref{growth:ratios} are at
most $D^{.00006}/\sqrt K$ and $M^{-1}D^{.08006}$. For these last
increments $T_{h-1}\gtrsim_*MD^{-.08}$ and
$T_{h+1}\lesssim_* MD^{-.01}$. Hence the last term in parentheses
in \eqref{growth:transition} is now bounded by
$O_*(M^{-1/2}D^{.075})=o(D^{-.7})$. This proves the same
\eqref{growth:required} with $\mathcal H=M^2D^{-.3}$. For
$k_0=\lfloor d_1 k_*/2\rfloor$ we have
\[
 k_0R\gtrsim_*p^2D^{-.08998}\ge M^2D^{-.16998}
 \gg (1+\mathcal H)\Lambda+p .
\]
These bounds verify the margins in Section~\ref{trn:comparison}.
The two Gaussian increments still fit between $i_w$ and $T_1$,
where the available scaled variance is comparable to $Y^2M^{-61}$.
The comparison uses their unrestricted law conditional on the warm
history and the other noise, with the earlier outcomes imposed only
inside the event being bounded. Thus the sum of \eqref{trn:section}
over all candidates, sites and rounds is below every fixed inverse
power of $V$. The transfer charges in Section~\ref{trn:closing}
sum to $o(1)$ by the bounds on $\sum_s\max m_{\rm prev}a_s$.

\paragraph{Probability and return to physical units.}
In either case request power $D_0+20$ in the tree summation, then
powers above $D_0+30+C_F$ for individual candidates if the tree
cutoff gives $e^{C_Fp}$ candidates. As in Section~\ref{trn:closing},
use one continuous comparison from $i_w$ with the adapted jumps
subtracted, adding back the charges just estimated. The other
exceptions, including the cost cap and the physical potential cutoff,
are bounded after unions by the requested inverse powers or by
$\exp(O_*(p)+o(K)-c_*K)$, since $K\asymp_I M$.
Reducing $\bar c$ last gives total failure at most $V^{-D_0-6}$
through $t_\dagger$. All changes have then been restored, with
\eqref{re:data}, \eqref{re:weighted} and empirical error
$o(1)+O_*(\sqrt{p/K}+p/K)$ as in \eqref{trn:prepared}.
The event uses only the enlarged history through the deterministic
elapsed time $i=t_\dagger+\log Y$.

Denote the scaled quantities by tildes and use graph distance on
both sides, at a fixed factor per order. At $i$ the physical field
is $G=Y\widetilde G$, $\nu=Y\widetilde\nu$. Directly from
\eqref{eq:field} and \eqref{intro:units},
\[
 \begin{gathered}
 \widetilde C=C,\quad \widetilde Q=Q,\quad
 \widetilde c_x=Yc_x,\quad \widetilde{\mathcal P}=P,\quad
 \widetilde\ell=Y^{-3/2}\ell,\qquad
 \widetilde J_b=Y^{3b-1}J_b,\\
 \|w\|_{q,(\widetilde c_x)}=Y^{1/q-1/2}\|w\|_{q,(c_x)}.
 \end{gathered}
\]
The grid remains comparable to the physical length, the means are
unchanged and the form bounds transfer with fixed factors. Choose
the scaled square cutoff $\rho_0$ small enough that
$\rho_0\widetilde\ell\le\ell/16$. Thus the entrance conditions of
Section~\ref{sc-A17-2} hold with scalar $m$ and arbitrarily small
fixed error. The order of choices in Section~\ref{trn:closing}
fixes the low bounds before the high order needed for continuation.

Set $j=2t_\dagger$ in elapsed time, allowing a zero change at this
last observation. Then $\log\mf\ll i<j=o(p)$ and $j\ge p^{3/4}$.
Indeed $j/p\lesssim_*p^{-6\cdot10^{-9}}$ in the first case and
$j/p\lesssim_*D^{-.01}$ in the second. Both are $o(c^\omega)$
since $c\ge M^{\eta_0-1}$. Take $\bar c^\omega<u_f/2$.
Now $S\sim u_f p$ and $\ell_S/L=\sqrt{\mf}\,L^{u_f-1}=o(1)$.
Condition on the successful history at $i$ and apply the
\hyperref[flow:continue]{continuation theorem} on $[i,S]$ with
failure power $D_0+6$. The future native increments are independent
of this history. The estimates through $j$ alone give the first
assertion, leaving the increments after $j$ independent of the
enlarged history there. In fact \eqref{eq-A17-17-634} bounds the
field logarithm at either $v=j$ or $v=S$ by
\[
 C_*\big(1+i+\sqrt{(1+v-i)p/\mf}+(1+v-i)/\sqrt{\mf}\big).
\]
This is $O_*(1+j)$ at $j$ and gives \eqref{eq:terminal} at $S$
after division by $\log V$. The two failure probabilities sum to
at most $V^{-D_0-5}$.
\end{proof}

\subsection{Stopping at the spectral resolution}\label{sec:projection}

\begin{proposition}[Local spectral mass]\label{prop:good}
Fix $0<u'<u<u_f<1$, $D_0>0$ and $0<\eta_0<1$. There is $c_*>0$
such that for all large $M$ and $M^{\eta_0}\le p=1+\log V\le c_*M$,
the following holds on the plane and on every torus with $l\ge L$.
There is a measurable translation-covariant set $\cB$ of sites with
\begin{equation}\label{eq:good}
 \Pr(x\in\cB)\le q_L=C_I(1+V^{u_f})V^{-D_0-5},\qquad
 \sup_{\substack{J\subset I\\\operatorname{diam}J\le V^{-u_f}}}
 \mu_{xx}(J)\le V^{-u}\quad (x\notin\cB).
\end{equation}
The supremum is over Borel sets. On $\T_L$ the bound holds at all
sites with probability at least $1-V^{-D_0}$. In particular all unit
eigenvectors in $I$ then have $\rad>L^{u'}$. If $p=o(M)$ the
projection bound improves to $V^{-u_f+o(1)}$ with deterministic loss.
\end{proposition}

\begin{proof}
On a periodic square of side $L$ set
\begin{equation}\label{pr:time}
 \beta_f=V^{-u_f},\qquad \gamma=\mf^{-1}=M^{-1}+\beta_f,\qquad
 S=u_f\log V-\log\mf,\qquad \ell_f=\sqrt{\mf}\,L^{u_f}.
\end{equation}
Then $\gamma-\beta_S=M^{-1}$, $\mf\sim M$ and
$\mf^{\eta_0}\le p\le2c_*\mf$. Choose $k$ large enough that
$d_k=(2k-1)(1-u_f)/2-2u_f>0$, and take
$0<\epsilon<\min\{d_k,(u_f-u)/8\}$. Let $Z$ be $V$ to the power
on the right of \eqref{eq:terminal}. For $c_*$ small enough
$Z\le V^\epsilon$, with $Z=V^{o(1)}$ if $p=o(M)$.
By Theorem~\ref{thm:preparation}, for each fixed $E\in I$ the
physical periodic matrix admits, except with probability $V^{-D_0-5}$
or less, a field satisfying
\begin{equation}\label{pr:row}
 \begin{gathered}
 G=(H_{\rm per}-E-\beta_f[\nu])^{-1},\quad
 \nu_a=G_{aa},\quad |\nu_a|\le Z,\quad y_a=\Im\nu_a\ge Z^{-1},\\
 \sum_z \rho_{az}^{4k}|G_{az}|^4\le C_k\gamma y_a^2/\beta_f,
 \qquad \rho_{az}=d_{\rm g}(a,z)/\ell_f .
 \end{gathered}
\end{equation}
Indeed $P_{az}^2/c_z=\beta_f|G_{az}|^4/(\gamma y_a^2)$.
Existence in \eqref{pr:row} is closed in the potential since the
fields range over a compact set and the absorption is at least
$\beta_f/Z$. Periodize the side-$L$ square centered at each $x$
using fixed offsets. Its sites are distinct even for $l=L$. Put
$x\in\cB$ if a test fails on a fixed $\beta_f$-net of $I$ of size
at most $C_I(1+V^{u_f})$. This gives measurability, covariance and
the first bound in \eqref{eq:good} by a union bound on the physical law.

For $x\notin\cB$ let $\varphi$ be a unit vector in the range of
$\one_J(H)$ and choose a net point $E$ with
$J\subset[E-2\beta_f,E+2\beta_f]$. For restriction $T$ to the
square, $R=H_{\rm per}T-TH$ has output supported on the inner
boundary $\partial$ and $\|R\|\le8$ by cancellation of the diagonal.
Thus
\[
 T\varphi=G\big(T(H-E)\varphi-\beta_f[\nu]T\varphi+R\varphi\big).
\]
By $\Im G=\beta_f G[y]G^*$ the central row has norm at most
$Z/\sqrt{\beta_f}$. On $\partial$ even the periodic distance gives
$\rho_{xz}\ge r_*=L/(4\ell_f)$. Cauchy--Schwarz and \eqref{pr:row}
give
\[
 \beta_f\sum_{z\in\partial}|G_{xz}|^2
 \le C_k Z L\sqrt{\gamma\beta_f}\,r_*^{-2k}
 \le C_k Z r_*^{1-2k}
 =\beta_f^2 Z V^{-d_k+o(1)}=o(\beta_f^2).
\]
Since $\|(H-E)\varphi\|\le2\beta_f$, we obtain
$|\varphi(x)|\le(Z(2+Z)+o(1))\sqrt{\beta_f}$. Taking the squared
supremum yields $\mu_{xx}(J)\le16Z^4\beta_f\le V^{-u}$ and the
claimed improvement for $p=o(M)$. On $\T_L$ the translated tests
are identical. With probability at least $1-q_L\ge1-V^{-D_0}$
every ball of radius $L^{u'}$ therefore carries at most
$C V^{u'-u}<1/2$ of the mass of any unit eigenvector in $I$.
\end{proof}

\clearpage
\phantomsection\addcontentsline{toc}{part}{IV. Scattering and transmission}
{\small\sffamily\bfseries\color{green}\MakeUppercase{IV. Scattering and transmission}\par}

\section{Transmission at the intrinsic scale}\label{bulk:upper}
Return to the normalized units of \eqref{intro:units} at energy $E$
with $\Lambda=\log M$. Throughout the transmission argument take
$P=M(M^{.0001})^{-.00005}$. The letter $D$ below may again
denote an absorption matrix.

\begin{proposition}\label{intro:thm}
For $E\in I_{\kappa/2}$ and all physical tori, uniformly in $E$
and for all sufficiently large $M$,
\begin{equation}\label{intro:main}
 \E |(H_l-E)^{-1}_{yx}|^{1/2}
 \le CM^{1/4}\exp\{-c\,d(x,y)e^{-C_0 K_E}\}.
\end{equation}
\end{proposition}

By \eqref{sharp:times} the initial imaginary part satisfies
$c_\kappa\le Y\asymp_\kappa h(E)$ and $K=\mathfrak m/Y\asymp_\kappa K_E$.
In particular $\log K\le\Lambda+O_\kappa(1)$, $M^{.985}=o(P)$ and
$P=o(K)$ uniformly. The absorption in the physical matrix is
measured before multiplying the matrix by $Y$.
\subsection{Transmission energy}
The experiment of Lemma~\ref{ph:law} opens sparse absorbing contacts
and subsequently closes them at independent random times. At the start
let $d_x(0)$ be the sum of transmission probabilities from $x$ weighted
by squared chord distance as in Section~\ref{ct:sec}. The energy and
its local positive excess must obey
\begin{equation}\label{intro:budget}
 \begin{aligned}
 \overline f(0):=N^{-2}\E\sum_x d_x(0)&\le C_{\rm in} K,\\
 \E_z\left(l_0^{-2}\!\sum_{x\in B(z,l_0)}d_x(0)
                -C_{\rm box}K\right)_+&\le e^{-A_0\Lambda^4}.
 \end{aligned}
\end{equation}
Here $N$ is the reference side, $B(z,l_0)$ a square of side $l_0$,
and $\E_z$ includes a uniform independent center and all randomness.
We take $\log l_0\asymp K$ and $A_0$ arbitrarily large but fixed.
Proposition~\ref{ct:budget} proves \eqref{intro:budget} by introducing
the contacts in the remaining Gaussian variance. The equality
$\beta\ell^2=K$ is needed at this point. Section~\ref{ph:sec}
bounds the time required for the energy to become small by $O(K)$.
Section~\ref{sec:comparisonfinal} transfers this bound to the
physical operator and proves \eqref{intro:main}.

\section{Resonant cells and independent contact clocks}\label{sec:channels}

We work at a fixed deterministic energy $|E|\le4-\kappa/2$ in physical
units, with unit hopping and diagonal variance $M^{-1}$. A contact
is an imaginary absorption at the center of a marked cell. We shall
replace its absorption by real shifts, one piece at a time. Our choice
of the marked law serves two purposes. It makes the angular error in
each replacement small relative to the incident power, and it gives
the original Gaussian product law upon completion.

\subsection{The physical experiment}\label{mk:sec}
Use the transmission choice of $P$ in \eqref{sharp:volumes}, with
$K=\mathfrak m/Y$, $\Lambda=\log M$ and $\eta_f=e^{-128P}$ as in
\eqref{sharp:reserve}. The cell parameters are
\begin{equation}\label{ph:scales}
\begin{gathered}
 L_{\rm c}=\lceil M^{1/5}\rceil,\qquad P_*=100L_{\rm c},\qquad
 B_{\rm core}=M^{3/20},\qquad d_*=M^{-1/20},\\
 p_{\rm mark}=\sigma=e^{-P},\qquad A_*=M^{-620},\qquad
 r=e^{-P/\Lambda}.
\end{gathered}
\end{equation}
Here $p_{\rm mark}$ is the mark probability, $\sigma$ the initial
absorption, $A_*$ the cutoff for each shift and $d_*$ the cutoff for
the total displacement at completion. We reserve variance $r$ for the
last Gaussian increment on the auxiliary torus. Its side and area are
$L_*=P_*\lceil M^4 e^{64P}/P_*\rceil$ and $V_*=L_*^2$.
For the clock and the reference torus set
\begin{equation}\label{ph:clock}
 \begin{gathered}
 T=C_T K,\qquad N=P_*\lceil e^{C_N K}/P_*\rceil,\qquad V=N^2,
 \qquad C_N\ge100(4+C_T),\\
 B=100,\qquad s_*=1000B(T+\log(10V)),\qquad \tau=e^{-s_*}.
 \end{gathered}
\end{equation}
The constant $C_T\ge1$ will be fixed first and $C_N$ second.
Since $c_\kappa\le Y\le C_\kappa\Lambda$, we have $P=o(K)$,
$s_*=O_\kappa(K)$, $\tau\le e^{-2T}$ and
$\log L_*,\log N\le M^2$ for large $M$.

On each torus use a fixed translate of $(P_*\mathbb Z)^2$ as
candidate sites. The cell at a candidate consists of the square of
max radius $10L_{\rm c}$ about it with the four corners removed,
together with the layer of exterior neighbors of this clipped square.
All cells are disjoint. On each torus use independent draws from
the same cell law, with independent $N(0,M^{-1})$ potentials on the
remaining sites, called the streets. This specifies each marginal
and leaves us free to couple the two tori. Each mark opens one contact
at the candidate, also called the root.

\subsection{Scattering and scalar closures}\label{sec:SC}
\subsubsection{The independent clock}\label{step:SC1}
We use the scattering matrix and Dirichlet energy of
\cite[\S\S3.1--3.2]{OpenAI}. Independent thinning with retention
probability $\theta$ as in \cite[\S7.2]{OpenAI} can be realized
at $\theta=e^{-s}$ by rate-one exponential clocks. We apply these
clocks to ordinary copies while keeping a residual absorption at
each marked site. The chord coordinates below are twice the
coordinates in \cite[(8.20)--(8.21)]{OpenAI}.

Let $\widehat H$ be the real symmetric matrix including any shifts
already made. Write $U$ for the matrix of real channel columns
$\sqrt{a_i}\,\delta_i$, where $a_i$ is the remaining physical
strength at $i$, combining parallel channels. We allow zero columns
at absent sites. A probe is an additional prescribed column of
this form. Put $D=UU^\top$ and, for $\xi\ge0$,
\[
 G_\xi=(\widehat H-E-\ii D-\ii\xi\Id)^{-1},\qquad
 S_\xi=\Id+2\ii U^\top G_\xi U,\qquad G=G_0,\quad S=S_0 .
\]
The identity $\Im G_\xi=G_\xi^*(D+\xi\Id)G_\xi$ makes $S_\xi$ a
contraction, unitary at zero. It is symmetric by transposition.
On side $N$ with $V=N^2$ take the doubled chords
\[
 X_i=x_i=(N/\pi)\big(\cos(2\pi i_\nu/N),\sin(2\pi i_\nu/N)\big)_{\nu=1,2},
 \qquad r_{ij}=|x_i-x_j|.
\]
Use the analogous chords on any other side. The distance $r_{ij}$ is
comparable to the torus distance and is at least one at distinct
sites. For the aggregate scattering matrix put
\[
\begin{gathered}
 B=S-I,\quad W_{ij}=|B_{ij}|^2,\quad
 \alpha_i=\sum_j W_{ij}=-2\Re B_{ii},\qquad P_{ij}=W_{ij}/\alpha_i,\\
 d_i=\sum_j W_{ij}r_{ij}^2,\qquad d=\sum_i d_i,\qquad
 F=\sum_{ij} W_{ij}r_{ij}^4,\qquad f(s)=\mathbf E d(s).
 \end{gathered}
\]

Include the diagonal, with zero for absent rows and for ratios with
zero denominator. Until further notice, $f(s)$ denotes the expected
energy. The algebra below works for any symmetric unitary initial
matrix on a possibly random set of contacts with initial strengths
$0<\sigma_i\le A_*$. In our application all $\sigma_i=\sigma$.

Split the strength at $i$ into $n_{\rm cp}$ ordinary copies of relative
strength $\beta=(1-\tau)/n_{\rm cp}$ and one residual copy of relative
strength $\tau$. The ordinary copies close at independent exponential
times of rate one. The residual stays open through $T$. Choose the finite
$n_{\rm cp}$ last at fixed $M,E,N,T$. With $n_i$ ordinary copies still
open let
\[
 t_i=\tau+\beta n_i,\qquad a_i=\sigma_i t_i,\qquad
 p_i=\beta/t_i,\qquad \omega_i=n_i p_i .
\]
Here $\omega_i$ is the fraction of the remaining strength carried by the ordinary copies. In the isometry $J$ from sites to copies each surviving ordinary copy has coefficient $\sqrt{p_i}$ and the residual has coefficient $\sqrt{\tau/t_i}$. The copy matrix is $\widehat S=I+JBJ^*$. This notation also specifies the abstract splitting for arbitrary $S$.

At closure remove the absorption of the piece and add a real shift
at its root. For physical strength $b_0$ the shift $y_0$ has law
\begin{equation}\label{ph:shift}
 \nu_{b_0}(dy_0)=Z_{b_0}^{-1}\chi(y_0/A_*)\,
             \frac{b_0\,dy_0}{\pi(y_0^2+b_0^2)} .
\end{equation}
Here $\chi$ is even, Lipschitz, nonincreasing on the positive ray,
one on $[-1/2,1/2]$ and zero outside $[-1,1]$. All shifts and clocks
are independent of one another and of the exposed system. The
independent clock never conditions on a sum of shifts.
In units of $\sigma_i$, an ordinary shift $y=y_0/\sigma_i$ has
Cauchy scale $\beta$ and cutoff $\Lambda_i=A_*/\sigma_i\ge1$.
The same formulas allow $\Lambda_i=\infty$ for the full Cauchy law.

For a closing ordinary copy $a$ at $i$ let
\[
 z=\frac{y+\ii\beta}{y-\ii\beta},\qquad
 b=\widehat S_{aa}=1+p_i B_{ii},\qquad
 \gamma=\frac{z}{1-bz},\qquad \mu_i=\mathsf E_a\gamma .
\]
Here $\mathsf E_a$ averages only the fresh shift at the current state.
Set $\mu_i=0$ if $n_i=0$ or if the copy is decoupled, i.e.,
$|b|=1$. On the surviving copies and in aggregate coordinates
the update is
\begin{equation}\label{eq:SC1}
 \begin{aligned}
 \widehat S'_{kl}&=\widehat S_{kl}+\gamma\widehat S_{ka}\widehat S_{al},\\
 B'_{kl}&=E_kE_l(B_{kl}+p_i\gamma B_{ki}B_{il}),\qquad
 E_k=\sqrt{1-p_i\mathbf1_{\{k=i\}}}.
 \end{aligned}
\end{equation}
Indeed $b_0=\sigma_i\beta$ and removal adds
$(y_0+\ii b_0)\delta_i\delta_i^\top$ to the inverse argument. The
rank-one inverse formula gives the first identity since
\[
 1-(1+2\ii b_0G_{ii})z
   =-2\ii b_0(1+(y_0+\ii b_0)G_{ii})/(y_0-\ii b_0).
\]
Renormalizing the surviving fractions gives the second identity.
For a general unitary the first update amounts to imposing that the
incoming amplitude at $a$ equals $z$ times the outgoing amplitude.
It preserves the norm on the survivors because $|z|=1$, and preserves
symmetry. At a fixed finite copy count all eliminations commute
almost surely, being Schur eliminations with a feedback determinant
of constant term one in the phases. In the physical system joint
densities on the real coordinates give almost sure invertibility by
the nonzero top diagonal monomial, also after any fixed closures.

For the scalar energy drift we shall use, at deterministic times
$s\in[0,T]$, the bound
\begin{equation}
\mathbf E\sum_i\omega_i|\mu_i|d_i\le\epsilon f(s).
\label{eq:SC3}\end{equation}
The variations in
Section~\ref{sec:variation} require the stronger estimate
\eqref{eq:SB2}, including its small-response term. We will obtain
both estimates by conditioning on the exterior of a cell.

\subsubsection{Angular moments and surviving counts}\label{step:SC2}

For a copy of positive aperture $\varpi=1-|b|^2$, use $U$ locally
for the scalar $\varpi\gamma$. With $\zeta=(z-\bar b)/(1-bz)$
we have $U=\bar b+\zeta$. Under the full Cauchy law $z$ is Haar
uniform. Its density relative to Haar after truncation is
$h(z)=Z_{b_0}^{-1}\chi(y/\Lambda_i)$, where
\[
1-Z_{b_0}\le C\beta/\Lambda_i,\qquad
        0\le h\le1+C\beta/\Lambda_i .
\]

These estimates require only that $\beta/\Lambda_i$ be sufficiently
small. For the physical law this ratio is at most $\sigma/A_*$,
uniformly in the splitting. For finite cutoff the deletion
$1-\chi(y/\Lambda_i)$ is supported in an arc of radius $C\beta/\Lambda_i$
at $1$ and has Lipschitz constant at most $C\Lambda_i/\beta$ in angle.
For $v>0$ we obtain
\begin{equation}
\mathsf P_a(|U|>v)\le C\varpi/v,\quad
 \mathsf E_a[|U|^2\mathbf{1}_{\{|U|\le v\}}]\le C\varpi v,\quad
 \left|\mathsf E_a[U\mathbf{1}_{\{|U|\le v\}}]\right|\le C\varpi .
\label{eq:SC6}\end{equation}

Indeed the density in normalized $\zeta$ angle is $h(z(\zeta))\varpi/|U|^2$. The bounds for the first two terms follow by summing over dyadic ranges of $|U|$ and using the $O(v)$ length of $\{|U|\le v\}$. For the third rotate to the pole direction of $bz$ in the original phase. The truncation is even, and the rotated real part of $\gamma$ has bounded absolute integral by the Poisson kernel formula. Its imaginary part is odd, of size at most $C/|\theta|$ in centered angle $\theta$. For deletion width $w=\beta/\Lambda_i$, if the deleted support meets $|\theta|\le w$, subtract the deletion's value at the pole on a symmetric interval of radius $C'w$ containing the support, and use its Lipschitz bound $C/w$. Otherwise absolute integration over the support is bounded. The full circle requires only oddness. Taking $v=2$ gives $|\mu_i|\le C$ uniformly.
We also have $\mathsf E_a|\gamma|^2\le2/\varpi$ by domination
by twice Haar measure and the geometric series. Since
$|\gamma|\le2/\varpi$, also
$\mathsf E_a|\gamma|^4\le8/\varpi^3$.

All $o_{n_{\rm cp}}(1)$ errors below tend to zero at fixed
$M,N,T,\tau$ and other fixed inputs, uniformly in deterministic
prefixes. Conditional on an initial mark,
$n_i(s)\sim\mathrm{Bin}(n_{\rm cp},e^{-s})$. By monotonicity and
the binomial tail bound, except on an event of probability at most
$V\exp(-n_{\rm cp}e^{-T}/8)$, every such count is at least
$n_{\rm cp}e^{-T}/2$ throughout $[0,T]$. On this event
$\omega_i\ge1-Ce^{-T}$, since $\tau\le e^{-2T}$.
Always $p_i\le1/(n_{\rm cp}\tau)$. Unitarity gives
$d\le V\operatorname{diam}(X)^2\le CV^2$ for the physical chords.
Consequently \eqref{eq:SC3} and the uniform bound on $|\mu_i|$
give, on each deterministic prefix with brackets denoting its
time-integrated expectation,
\begin{equation}
 \left[\sum_i(1-\omega_i+p_i+|\mu_i|)d_i\right]
        \le C(e^{-T}+\epsilon)[d]+o_{n_{\rm cp}}(1).
\label{eq:SC9}\end{equation}

The copy generator estimates use the actual pre-closure law. The count event is used only to estimate nonnegative errors subsequently.

\subsubsection{Upper energy drift}\label{step:SC3}
The one-contact calculation is the trace identity in the proof of
\cite[Lemma~3.3]{OpenAI}. The negative square that it produces will
also enter the spatial variation estimates.

For any deterministic vector data constant on copies, subtract the datum of the closing copy $a$ at $i$. We give the trace identity used below. In this paragraph use copy indices
and write $s_{ij}=\widehat S_{ij}$. For one real coordinate, translate to
$x_a=0$. Then
\[
  d/2=\sum_i x_i^2-\sum_{i,j}x_i x_j|s_{ij}|^2 .
\]
In the second sum insert $s'_{ij}=s_{ij}+\gamma s_{ia}s_{aj}$ for $i,j\ne a$.
The linear term in $\Delta(d/2)$ is
$-2\Re(\gamma\sum_{ij}x_i x_j\overline{s_{ij}}s_{ia}s_{aj})$,
with the sum bounded in modulus by $\sum_i x_i^2|s_{ia}|^2$ by unitarity.
The quadratic term equals $-|\gamma|^2(\sum_i x_i |s_{ia}|^2)^2$ by symmetry.
Summing over coordinates and averaging over the next phase gives
\[
\mathsf E_a\Delta_a(d/2)\le 2|\mu_i|\widehat d_a,\qquad
              \widehat d_a=p_i d_i .
\]

Summing over the $n_i$ live copies at each site gives
$f'(s)\le4\epsilon f(s)$ for the physical chords by \eqref{eq:SC3}.

\subsection{The law of a marked cell}

The law is specified separately for each energy and finite splitting.
In the rest of the construction $f$ without a time argument denotes
a cell density. Write $\varphi_M$ for the Gaussian product density
on a cell.

\begin{lemma}[Exposure and completion]\label{ph:law}
There are probability densities $f,f_c$ on a cell such that the
marked and unmarked branches have respective subdensities
\begin{equation}\label{ph:density}
 p_{\rm mark}f,\qquad \varphi_M-p_{\rm mark}f_c,\qquad
 (f+f_c)/\varphi_M\le e^{o(P)} .
\end{equation}
The density $f_c$ is obtained from $f$ by adding the shifts of
\eqref{ph:shift} at the root, including that of the residual,
conditioned on their total having modulus at most $d_*$. Completing
each marked cell this way with the marks held fixed recovers the
Gaussian product law after averaging the marks. The estimates below
hold uniformly in the copy count.
\begin{enumerate}
\item At physical variance $M^{-1}-r$ on the auxiliary torus, the
native variables and independent coins determine marks, an initial
absorption $0\le D\le\sigma\Id$ and a real diagonal correction
$\|\Delta\|\le\sigma e^{-P+o(P)}$. After a fresh Gaussian increment
of variance $r$, the corrected potential and marks couple to the
exposed law \eqref{ph:density} with unconditional mismatch probability
at most $V_*e^{-10000P}$.

\item For the independent clock, with zero regularization and no extra
probes, \eqref{eq:SB2} and hence \eqref{eq:SC3} hold with
$\epsilon\le e^{-cL_{\rm c}^{.1}}$. The local bound
\eqref{eq:AC10} applies to each incident source from a fixed
symmetric passive exterior. In this local estimate the clipped
square under test and its exterior neighbor layer must be free
of probes.

\item At any deterministic clock time on either side $L=L_*,N$,
allowing complete closures with independent shifts on a prescribed
subset and arbitrary prescribed probes, for $\xi\ge0$, $\delta>0$,
\begin{equation}\label{ph:average}
 \E(\Im G_\xi)_{xx}\le C\sqrt M,\qquad
 \E\|S_\delta-S_0\|_{\HS}^2\le 4\delta\,\E\Tr\Im G_0
                                  \le C\sqrt M L^2\delta .
\end{equation}
These bounds also hold with the prospective clocks fixed, averaging
over both branches at every candidate.

\item Initially, on either torus without probes,
\begin{equation}\label{ph:fourth}
 L^{-2}\E\sum_{i,j}r_{ij}^4|S_{ij}(0)|^2\le e^{8P+o(P)} .
\end{equation}
\end{enumerate}
\end{lemma}

We prove Lemma~\ref{ph:law} in stages. We first build the deterministic
profile and a path through its free shell. Section~\ref{sec:boundary}
constructs the marked law and proves the incident estimate by comparing
two averages with the same exterior weight. Section~\ref{sec:sampling}
establishes the density comparison, samples the marks and proves
\eqref{ph:average} and \eqref{ph:fourth}.

\subsection{A resonant cell at small Gaussian cost}\label{sec:Q}
To control the angular error we need a cell resonant at the prescribed energy $E$ whose potential has small squared norm. We modulate a sine wave along the lattice diagonals by an envelope that varies more slowly near the zeros of the sine. A single deformation then controls the inverses on both the cell and its core with the root removed. Comparing the two solutions gives upper and lower bounds on the norm of the response in the shell. Its square sets the width of the distribution of the real potential at the root.

\subsubsection{Statement}\label{step:Q1}
We follow \cite[\S4.2, Lemma~4.2]{OpenAI} in calibrating the root
and deforming the profile so that the derivative of the signed
Dirichlet form has positive edge weights. Here the same deformation
must control the punctured core and the punctured cell simultaneously.

Take $L_{\rm c}$ and $B_{\rm core}$ from \eqref{ph:scales} and put
$\beta=1/10$. We use local coordinates about a candidate. Let $C=\{|x|_\infty\le L_{\rm c}\}$ be the core,
$\Omega$ the square of radius $10L_{\rm c}$ with its four corners removed,
$J=\Omega\setminus\{0\}$ and $\Sigma=\Omega\setminus C$. In root and nonroot
coordinates the Dirichlet matrix at energy $E$ is
\[
\begin{pmatrix} v_0-E & p^{\mathsf t}\\ p&A\end{pmatrix},
 \qquad A=\operatorname{Adj}_{J}+[v_J]-E .
\]

Here $p$ is the adjacency column at the root and $[v_J]$ is the
diagonal matrix with entries $v_x$ for $x\in J$.

\begin{lemma}[Resonance]\label{ph:resonance}
There is a real potential $v^0$ on $J$, constant of modulus at most
$L_{\rm c}^{-6}$ on $\Sigma$, for which, with
$A^0=\operatorname{Adj}_J+[v^0]-E$ and
$c^0=E+p^\top(A^0)^{-1}p$, we have
\begin{equation}\label{ph:cost}
 \begin{gathered}
 \|(A^0)^{-1}\|\le L_{\rm c}^{C},\qquad
 (c^0)^2+\sum_{x\in J}(v_x^0)^2\le C M^{-3/200},\\
 e^{-C L_{\rm c}^{.1}}\le
 \epsilon_{\rm c}:=\|\ind_\Sigma(A^0)^{-1}p\|
 \le e^{-c L_{\rm c}^{.1}} .
 \end{gathered}
\end{equation}
\end{lemma}

Choosing $v_0=c^0$ makes the Schur complement at the root zero.
In bounds $C$ denotes a constant. We prove Lemma~\ref{ph:resonance}
in the next three steps.

\subsubsection{Profile on diagonal layers}\label{step:Q2}
The longitudinal and transverse scales are those of the
Ionescu--Jerison example \cite{IJ}, in the form given by Frank and
Simon \cite[Theorem~2.1]{FrankSimon}. The factor $s_t^2s_{t+1}^2$
that controls division near a zero of the carrier also occurs in the
discrete construction of \cite[Eq.~(11)]{MMK} and its separable
square-lattice version \cite[Eq.~(10)]{Molina}.

Write $t=x_1+x_2$, $u=x_1-x_2$ and $k=\arccos(E/4)$.
The four neighbors have coordinates $(t\pm1,u\pm1)$ with the signs
chosen independently. Put $\Delta=k-\pi/2$, $s_j=\sin(kj+\alpha)$.
Choose $|\alpha-\pi/4|\le\pi/32$ such that
\[
 |s_j|\ge c/L_{\rm c}\quad (|j|\le2L_{\rm c}+2),\qquad
 |s_{-1}|,|s_1|\ge c_0 .
\]
The excluded arcs have total length $O(c+c_0)$, so fixed small
$c,c_0$ suffice, and $s_0>1/2$. Let $g(0)=0$ and
\[
 g(j+1)-g(j)=\sgn(j+1/2)s_j^2s_{j+1}^2 .
\]
We claim uniformly in $k$ that
\begin{equation}\label{ph:g}
 c|j|\le g(j)\le |j|.
\end{equation}
The point is that only sums starting at the origin are needed.
On either ray take $J_n=\{0,\ldots,n-1\}$ or $\{-n,\ldots,-1\}$,
respectively, and $\psi_j=2\alpha+(2j+1)k$. A geometric sum gives
\[
 4g(\pm n)=\sum_{j\in J_n}(\cos k-\cos\psi_j)^2
       \ge \sum_{j\in J_n}\cos^2\psi_j-2|\cot k|,
\]
since $|\sum_{J_n}e^{\ii\psi_j}|\le1/\sin k$.
If $n|\sin 2k|\ge2$, the second harmonic gives
$\sum_{J_n}\cos^2\psi_j\ge n/2-1/(2|\sin 2k|)\ge n/4$.
Otherwise $|\Delta|\le C_\kappa/n$, as
$|\sin 2k|/|k-\pi/2|$ extends to a strictly positive continuous
function on the compact interval of allowed $k$. On the first
$\lfloor c_\kappa n\rfloor$ edges of either ray choose $c_\kappa$
small enough that $|(2j+1)\Delta|\le\pi/8$. Then
\[
 \cos^2\psi_j=\sin^2(2\alpha+(2j+1)\Delta)\ge1/2 .
\]
Both cases give $g(\pm n)\ge c_\kappa n-C_\kappa$.
The first edge contributes at least $c_0^2/4$ on each ray,
which handles the remaining bounded lengths in \eqref{ph:g}.
At $k=\pi/2$ one may take $\alpha=\pi/4$, giving $g(j)=|j|/4$.

With this carrier use the profile
\[
F(t,u)=\exp\big(-(B+g(t)+u^2)^\beta\big),\qquad
 \phi_{t,u}=s_t F(t,u)/(s_0 F(0,0)).
\]

Here $B=B_{\rm core}=M^{3/20}=o(L_{\rm c})$. Neighboring values of
$r=B+g(t)+u^2$ differ by $O(1+|u|)=O(\sqrt r)$, so their $\beta$ powers
differ by $O(1)$. Thus $\phi_0=1$ and the absolute ratios of adjacent
profile values lie in $[1/(CL_{\rm c}),CL_{\rm c}]$ on the core
and its first exterior layer.

Set $v_x=E-\sum_{y\sim x}\phi_y/\phi_x$ on $C$, using all four
neighbors, including those outside $C$. Then
\begin{equation}
|v_x|\le C r^{2\beta-1}.
\label{eq:Q2}\end{equation}

To see this, first replace $F(t\pm1,u\pm1)$ by $F(t,u\pm1)$. At each neighbor the relative error before division by the carrier is bounded by $C r^{\beta-1}s_t^2$, since $|g(t\pm1)-g(t)|\le s_t^2$ and the derivative of $r^\beta$ is $\beta r^{\beta-1}$. The factor $s_t^{-1}$ therefore costs nothing. The remaining carrier sum satisfies $s_{t+1}+s_{t-1}=2\cos k\,s_t$. The error in replacing $F(t,u+1)+F(t,u-1)$ by $2F(t,u)$ is at most $C r^{2\beta-1}F(t,u)$ by differentiating twice in the real variable $u$. This proves \eqref{eq:Q2}, including at the root. The dyadic sets $r\le R$ have at most $C R^{3/2}$ sites, so
\begin{equation}
\sum_{x\in C}|v_x|^2\le C\sum_{\ell\ge0}(2^\ell B)^{3/2+4\beta-2}
     \le C B^{-1/10}=C M^{-3/200}.
\label{eq:SV3}\end{equation}
On the boundary of $C$ and one step beyond, $g(t)+u^2\ge cL_{\rm c}$.
Since $B=o(L_{\rm c})$, normalization at zero leaves
$|\phi_x|\le e^{-c L_{\rm c}^{\beta}}$ there. At $(L_{\rm c},L_{\rm c})$
we also have $|\phi_x|\ge c L_{\rm c}^{-1}e^{-C L_{\rm c}^{\beta}}$
by the choice of phase and $g(2L_{\rm c})\le2L_{\rm c}$.

\subsubsection{A common parameter for two inverse bounds}\label{step:Q3}

Preserving the profile to high accuracy while asking for inverse bounds requires a separate argument. Let $f_0=0$ and solve
\[
f_j+f_{j+1}=\operatorname{sgn}(s_j s_{j+1})
\]
recursively in both directions, so $|f_j|\le 2L_{\rm c}+3$. For
$|z|\le L_{\rm c}^{-12}$ replace $\phi_x$ by $\phi_x(z)=\phi_x e^{zf_t}$
in the potential formula and set $v_y=-L_{\rm c}^6z$ on $\Sigma$.
The change per core site is at most $CL_{\rm c}^2|z|$ by the ratio
bound. The total squared cost of the changes and the shell is
$O(L_{\rm c}^{14}z^2)=O(L_{\rm c}^{-10})$, preserving \eqref{eq:SV3}
up to constants.

We require inverse bounds on the full root-deleted $A(z)$ and on a second matrix $A_0(z)$ on $C\setminus\{0\}$ with the same definition but with zero profile values outside $C$ in the potential formula. The second matrix is for comparison only. Write $D_\phi$ for diagonal multiplication by the signed profile on core sites and by one on the shell. In either matrix use the corresponding restriction of this diagonal. Let $Q(z)=-D_\phi A(z)D_\phi$ and similarly $Q_0$. For a real vector $\alpha$ take $\alpha_0=0$. The quadratic form of $Q_0$ is
\[
\sum_{\{x,y\}\subset C:\, x\sim y}
                    \phi_x(z)\phi_y(z)(\alpha_x-\alpha_y)^2.
\]

Its derivative is exactly the positive form with weights $|\phi_x(z)\phi_y(z)|$, by the recurrence for $f$. For $Q$ each crossing from $x\in C$ to $y\in \Sigma$ contributes to its derivative
\[
|\phi_x(z)\phi_y(z)|\alpha_x^2-2 f_{t(x)}\phi_x(z)\alpha_x\alpha_y .
\]

Here $\phi_y(z)$ in the first term denotes the continued profile used in the core potential, not a diagonal entry of $D_\phi$. The second term costs at most half the first plus $C {L_{\rm c}}^3\alpha_y^2$ by the neighboring ratio bound. The shell diagonal derivative ${L_{\rm c}}^6$ absorbs all these costs.

The positive in-core form with value zero at the root dominates ${L_{\rm c}}^{-C}\sum_{x\in C}\phi_x(z)^2\alpha_x^2$. To see this, join each $x$ to zero by a path decreasing $|t|$ and $|u|$ simultaneously while both are positive. When one reaches zero, alternate between zero and one in that coordinate while decreasing the other. The identity $2|x|_\infty=|t|+|u|$ keeps these paths inside the core. The value of $g(t)+u^2$ never exceeds its starting value by more than two. Along a path from $x$, every absolute profile value is therefore at least $c|\phi_x(z)|/{L_{\rm c}}$. Cauchy--Schwarz on the path of length $O({L_{\rm c}})$ and summation over $O({L_{\rm c}}^2)$ starting sites prove the claim. For the two matrices we have established
\begin{equation}
Q'(z)\succeq {L_{\rm c}}^{-C}D_\phi^2,\qquad
             Q_0'(z)\succeq {L_{\rm c}}^{-C}D_\phi^2.
\label{eq:Q3}\end{equation}

Conjugate $Q(z)$ and $Q_0(z)$ by the fixed diagonal $D_\phi(0)^{-1}$.
By \eqref{eq:Q3} and $D_\phi(z)^2\succeq D_\phi(0)^2/2$, the min--max
principle gives every ordered eigenvalue a lower slope bound
$L_{\rm c}^{-C}/2$. For both matrices together, the set where some
eigenvalue has modulus below $L_{\rm c}^{-C_3}$ has length
$O(L_{\rm c}^{2+C-C_3})=o(L_{\rm c}^{-12})$ for large fixed $C_3$.
Choose $z$ outside this set. As $D_\phi(z)D_\phi(0)^{-1}$ and its
inverse have norm at most two, $A(z)^{-1}$ and $A_0(z)^{-1}$ have
polynomial norms. We fix this $z$ and suppress it.

\subsubsection{Size of the transmitted profile}\label{step:Q4}

Put $w=-A^{-1}p$, adjoining $w_0=1$. The vector equal to the profile on $C$ and zero on $\Sigma$ satisfies the nonroot equations up to a residual of norm $\le e^{-c{L_{\rm c}}^\beta}$ supported on the two sides of the core boundary. Thus $w$ differs from this vector in norm by at most $e^{-c' {L_{\rm c}}^\beta}$, and $E+p^{\mathsf t} A^{-1}p$ differs from the assigned root value by the same order. This proves the upper estimate and the squared cost.

For the lower estimate let $Z$ be the inner boundary of the square $C$. Each $x\in Z$ has a neighbor $y$ just outside with $x$ its only neighbor in $C$. The equation at $y$ gives $\|w_Z\|\le C\|w_{\Sigma}\|$. On the core the two equations are
\[
A_0\phi_{C\setminus0}=-p,\qquad
 A_0w_{C\setminus0}=-p-(A_{CC}-A_0) w_{C\setminus0}-A_{C\Sigma} w_{\Sigma}
\]
where $A_{CC}$ and $A_{C\Sigma}$ omit the root. The difference $A_{CC}-A_0$ is diagonal, supported on $Z$, and has norm at most $C{L_{\rm c}}$ by the ratio bound. Hence
\[
e^{-C {L_{\rm c}}^\beta}\le|\phi_{({L_{\rm c}},{L_{\rm c}})}|\le\|\phi_Z\|
       \le {L_{\rm c}}^C\big(\|w_Z\|+\|w_{\Sigma}\|\big)\le {L_{\rm c}}^{C'}\|w_{\Sigma}\|.
\]

This proves \eqref{ph:cost} with $A^0=A(z)$, $v^0=v_J(z)$
and $c^0=E+p^\top(A^0)^{-1}p$. The constant shell potential
may be absorbed into the energy, giving
$e=E+O(L_{\rm c}^{-6})\in[-4+\kappa/4,4-\kappa/4]$.
\qed

\subsection{Propagation through the free shell}\label{sec:W}
The root response and the response to an exterior source may be large at different sites of the shell. We join these sites by a short path along which each entry of the inverse has modulus at least an inverse power of $L_{\rm c}$. Two conjugate solutions of the free lattice equation carry a nonzero flux along a narrow tube, forcing an entry of the required size between its ends by symmetry of the inverse. Iterating this argument on shorter tubes limits the number of independent diagonal perturbations needed to obtain transmission.

\subsubsection{Hypotheses and claim}\label{step:W1}

Keep $C,\Omega,J,\Sigma$ from \S\ref{step:Q1}. Put $D=10L_{\rm c}$,
$Z=\{x\in \Omega:|x|_\infty=D\}$ and let $Z^+$ consist of $Z$ and its
lattice neighbors in $\Omega$. Consider an invertible matrix $\mathcal A$ on $J$
with inverse $\Gamma$. Suppose
\[
\mathcal A=\mathcal A^{\mathsf t},\qquad \|\mathcal A\|+\|\Gamma\|\le {L_{\rm c}}^{C_0}.
\]

On the shell, away from $Z$, the rows of $\mathcal A$ are lattice adjacency plus a real bounded diagonal. On $\Sigma\setminus Z^+$ this diagonal is the constant $-e$ for $e$ in a fixed compact subset of $(-4,4)$. The only exception to the nearest-neighbor rule allowed at $Z$ is an arbitrary symmetric matrix on $Z\times Z$. In particular the rows from $Z$ to $J\setminus Z$ are the ordinary inward adjacency. No estimate on the inverse restricted to a subdomain is assumed.

For any fixed $\delta>0$ there is a constant $C_1$ depending only on $\delta,C_0$ and the stated compact and diagonal bounds such that for large ${L_{\rm c}}$ any two points of
\[
\Sigma'=\{x\in \Sigma:|x|_\infty\ge {L_{\rm c}}+2\}
\]
can be joined by a path of at most $C_1 {L_{\rm c}}^\delta$ edges with both ends in $\Sigma$ and $|\Gamma_{ij}|\ge {L_{\rm c}}^{-C_1}$ on each edge. Use $\delta=.01$ for the scalar contact application. This hypothesis on $\mathcal A$ holds at zero jitter on the event in \S\ref{step:AC4} of the contact calculation, since the common shift is on $Z^+$ and the eliminated boundary matrix has range in $Z$. The shell in the core construction has only a constant background shift.

\subsubsection{Bounded-length paths between adjacent vertices}\label{step:W2}
We use the inverse commutator argument of \cite[\S6.4]{OpenAI}.
Let $i,j\in \Sigma'$ be adjacent with $j\notin Z$. Thus $\mathcal A_{ij}=1$,
and $i$ may belong to $Z$. Write $b_x=\mathcal A e_x$, $T_x=\operatorname{supp} b_x$
for $x=i,j$. Both supports lie in $\Sigma$, with $|T_j|\le5$. On
$T_i\cup T_j$ join $p\in T_i$ and $q\in T_j$ by an undirected
edge if $|\Gamma_{pq}|\ge\tau=L_{\rm c}^{-C_1}$.

If the component $R$ of $i$ missed $j$, symmetry and $\Gamma b_x=e_x$
would give
\[
  1=|b_i^\top[\mathbf 1_R,\Gamma]b_j|
    \le \tau\|b_i\|_1\|b_j\|_1
    \le C\tau L_{\rm c}^{2+2C_0},
\]
since every contributing pair crosses components. This is impossible
for large $C_1$. A simple path has at most ten edges, as each edge
meets $T_j$. In particular each $i\in Z$ connects to its inward
neighbor by such a path.

\subsubsection{One long edge between two small boxes}\label{step:W3}

Use max distance. Fix $0<\rho<1/100$ and consider a diagonal segment
with endpoints $a,b$ at distance
$r\ge C_\rho(1+C_0)\log L_{\rm c}$, whose $2\rho r$ neighborhood
lies in $\Sigma\setminus Z^+$. We claim there are $i\in B(a,\rho r)$,
$j\in B(b,\rho r)$ with $|\Gamma_{ij}|\ge c_\rho r^{-2}$.
After translation and reflection let $a=(0,0)$, $b=(r,m)$,
$m=\pm r$. Put $k_e=\arccos(e/4)$ and $s_0=(m/r)k_e$.

Near $(k_e,s_0)$ the curve $2\cos k_1+2\cos k_2=e$ admits a
holomorphic chart $(k(s),s)$, with $k'(s_0)=-m/r$.
Indeed $\sin k_e$ is bounded below on the enlarged compact band.
The implicit function theorem gives a uniform neighborhood of
$[s_0-h,s_0+h]$ for some fixed $h>0$, uniformly bounded derivatives
through order two, and $\sin k(s)\ge c>0$ on the real interval.
These two charts suffice even at zero curvature. Take the solutions
$w,\bar w$ of $(\operatorname{Adj}-e)w=0$ on the entire lattice with
\begin{equation}
w(n,l)=\frac{\sqrt r}{2\pi}\int_{s_0-h}^{s_0+h}
       e^{-r(s-s_0)^2} e^{i(n k(s)+l s)}\,ds .
\label{eq:W1}\end{equation}

The integral is uniformly bounded. For $-2\le n\le r+2$ and
$D_l:=|l-(m/r)n|\ge\rho r/8$, we claim
\begin{equation}
|w(n,l)|\le C_\rho e^{-c_\rho r}/(1+D_l).
\label{eq:W2a}\end{equation}
Squaring and summing gives
\begin{equation}
\sum_{l:\ |l-(m/r)n|\ge\rho r/8} |w(n,l)|^2\le C_\rho e^{-c_\rho r}.
\label{eq:W2}\end{equation}

Indeed translate the contour vertically a small amount $i v$, with the sign of $l-(m/r)n$. On the translated line the exponent has real part at most
\[
-r(s-s_0)^2+rv^2-|v||l-(m/r)n|+
        Cr(|v||s-s_0|+v^2).
\]

Absorb the mixed term into half the negative square and fix $|v|$
small enough in terms of $\rho,h$. This gives an upper bound
$-c_\rho(r+D_l)$ on the translated line. On either joining segment
at imaginary height $w'$ the bound is $-rh^2/2-|w'|D_l$. Integration
there costs at most $C\sqrt r\,e^{-rh^2/2}/(1+D_l)$, proving
\eqref{eq:W2a}.

For a vertical cut between $n$ and $n+1$, Parseval gives the nonzero flux
\begin{equation}
\left|\sum_l\{\bar w(n,l)w(n+1,l)-\bar w(n+1,l)w(n,l)\}\right|
    =\left|\frac{2ir}{2\pi}\int_{s_0-h}^{s_0+h}
             e^{-2r(s-s_0)^2}\sin k(s)\,ds\right|\ge c\sqrt r .
\label{eq:W3}\end{equation}

The interval has length less than $2\pi$, so the Fourier series may be taken on any period containing it, extending by zero.

Let $\mathcal T$ be the lattice points $0\le n\le r$ with $|l-(m/r)n|\le\rho r/4$. Put $u=w$ on $\mathcal T$ and zero elsewhere. Put $v=\bar w$ on the same tube restricted to $4\le n\le r-4$, zero elsewhere. Both are supported away from nonfree rows and their neighbors. Write
\[
\mathcal A u=a_1+b_1+e_1',\qquad \mathcal A v=a_2+b_2+e_2'
\]
where $a_1,a_2$ are the respective left end commutators at the vertical cuts, supported in the ball about $a$, and $b_1,b_2$ are the right end commutators in the ball about $b$. More explicitly, for the left cuts with first included slice $s=0,4$, put the wave value at $(s,l)$ into $(s-1,l)$ and minus the value at $(s-1,l)$ into $(s,l)$, retaining $|l-(m/r)s|\le\rho r/5$. The right ends use the reflected rule. The removed ends, lateral commutators and corners cost $\|e_1'\|+\|e_2'\|\le C_\rho e^{-c_\rho r}$ by \eqref{eq:W2}. All end vectors have norm at most $C\sqrt r$ and support of size at most $Cr$. Then
\[
a_1^{\mathsf t}v=0,\qquad
              |a_2^{\mathsf t}u|\ge c\sqrt r
\]
by \eqref{eq:W3} and \eqref{eq:W2} at the cut preceding slice four. Subtract the two pairings after substituting $v=\Gamma \mathcal A v,u=\Gamma \mathcal A u$. The terms involving only $a_1,a_2$ cancel by \textbf{transposition}. We get
\[
c\sqrt r\le |a_2^{\mathsf t}\Gamma b_1|+|a_1^{\mathsf t}\Gamma b_2|
                   +C_\rho\sqrt r\,{L_{\rm c}}^{C_0}e^{-c_\rho r}.
\]

The last term is absorbed by the logarithmic lower threshold on $r$. Each cross term is at most $C r^2$ times the largest entry between the balls. This proves the claimed lower bound, with slack in the exponent.

\subsubsection{Concatenation}\label{step:W4}

Write $\mathcal U=\{x:L_{\rm c}+2\le|x|_\infty\le D-1\}$.
First consider a pair in $\mathcal U$ at distance $l$ with the
$4l$ neighborhood of its start in the free region
$L_{\rm c}+1\le|x|_\infty\le D-2$. After symmetries write the
displacement as $(l,m)$ with $|m|\le l$. Put
$b=(l-m)\bmod 2\in\{0,1\}$. Take
$(l-b+m)/2$ steps along $(1,1)$, then $(l-b-m)/2$ along
$(1,-1)$, then $b$ horizontal steps. These lengths are
nonnegative integers, since $|m|=l$ forces $b=0$.
The path stays within distance $l$ of its start.

For a diagonal leg above the threshold in \S\ref{step:W3}, its
required tube is free, so we obtain a single inverse edge between
the endpoint balls. A shorter leg and the possible last step cost
$O_\rho(1+\log L_{\rm c})$ inverse edges by \S\ref{step:W2},
resolving each unit diagonal step into two lattice edges.
This leaves at most four new pairs, each of distance at most
$\rho l$. Their $4\rho l$ neighborhoods fit in the original free
neighborhood since $1+5\rho<4$. Recursing until all legs lie
below the threshold costs at most
\[
 C_\rho(1+\log L_{\rm c})\,L_{\rm c}^{\log 4/\log(1/\rho)}
\]
edges. Choose $\rho$ so the exponent is below $\delta/2$.

Finally every point of $\mathcal U$ can be joined to a fixed middle square, say $|x|_\infty=5{L_{\rm c}}$, by at most $C(1+\log {L_{\rm c}})$ of these pairs and $O(1)$ ordinary lattice steps. Here are details. A point within 32 layers of a boundary can first be moved a bounded number of steps into a layer at least 32 away from both, reducing both coordinates at an outer corner if necessary. At depth $h$ from the nearer free boundary, move towards radius $5{L_{\rm c}}$ by $\lfloor h/8\rfloor$ or the remaining distance, whichever is smaller. On increasing the radius change a maximal coordinate, and on decreasing it clamp both coordinates to the new radius. These moves have max distance at most $h/8$ and satisfy the neighborhood condition at both ends. The depth grows by a fixed factor until it is comparable with ${L_{\rm c}}$, after which only a bounded number of moves are needed. The middle square itself is joined by a bounded number of such pairs along its boundary. The two logarithmic factors are absorbed into ${L_{\rm c}}^\delta$, after increasing the constant. Combine with the outer-layer argument of \S\ref{step:W2}.
\clearpage
\section{From the boundary to the absorbing site}\label{sec:boundary}

\subsection{The projected boundary estimate}\label{sec:I}
Eliminating the exterior gives a boundary matrix and a source, both of which may be large. The source response can concentrate on a small set of boundary potentials, so we must retain a fixed fraction of its mean squared norm when imposing a bound on the projected inverse. At each clipped corner we vary the coupling to the direction annihilated by the boundary adjacency, then average a common shift along the sides. This gives the weighted estimate \eqref{eq:I1} for use both at a resonant cell and at the larger Gaussian boundary surrounding it.

\subsubsection{Statement and geometry}\label{step:I1}
We adapt the weighted estimate of \cite[Proposition~5.1]{OpenAI},
using the eight corner tests and the common side shift of
\cite[\S\S5.2--5.6]{OpenAI}. With the dissipative part fixed we
can bound the diameter of an exceptional slice directly and keep
the dependence on the common half-width $h$ explicit.

For an integer radius $R\ge 3$ take the lattice square of radius $R$ in the maximum norm, remove its four corners, and let $B$ be the layer of exterior nearest neighbors. Let $N_b$ be adjacency from the layer to the clipped square, and $\Pi$ the real orthogonal projection onto $(\ker N_b)^\perp$, also acting on complex vectors. We use the same letter for a projection
and its range. The northeast corner triple in order
\[
(R+1,R-1),\qquad(R-1,R+1),\qquad(R,R)
\]
has two rows of adjacency given by
\[
\begin{pmatrix}1&0&1\\0&1&1\end{pmatrix}.
\]

The other three triples are reflections. Each remaining boundary coordinate is the sole entry of a distinct row. Hence the nonzero singular values lie in $[1,\sqrt3]$, and
\[
\Pi=\Pi_0+Q,\qquad Q=\sum_{\nu=1}^4 Q_\nu .
\]

Here $\Pi_0$ is the projection onto the $m=8R-12$ single coordinates and each $Q_\nu$ is the plane perpendicular to $n=(-1,-1,1)^\top/\sqrt3$ in its triple. References to $n$ in a specific triple mean its extension by zero. Choose any real orthonormal basis $r_1,r_2$ in each plane. On that triple define
\[
D_j=\operatorname{diag}((r_j)_i/n_i),\qquad j=1,2 .
\]

Then $D_j n=r_j$, $n^\top D_j n=0$, and $\|D_j\|\le\sqrt3$. The three columns of diagonal entries of $I,D_1,D_2$ are orthogonal of length $\sqrt3$. In particular the volume Jacobian is constant and nonzero.

Use $\Im A=(A-A^*)/(2i)$ and Euclidean operator norms.
Fix $0<h\le1$, a complex symmetric boundary matrix $T$ with
$-\Im T\succeq0$ and a vector $k$. Absorb fixed real translations
and fixed passive terms into $T$. On each triple take three independent
uniforms $s,t_1,t_2$ on $[-h,h]$, independently across triples.
Write $H$ for $T$ plus the four real triple diagonals
\[
s I+t_1D_1+t_2D_2 .
\]

Independently take $x$ uniform on $[-h,h]$ and set
\[
H_x=H+x\Pi_0,\qquad \rho_x=\|\Pi(H_x-i\Pi)^{-1}k\|^2 .
\]

\textbf{Weighted estimate.} For absolute constants $C,c>0$,
\begin{equation}
\mathbf E\!\left[\rho_x\,
        \mathbf{1}_{\{\|\Pi H_x^{-1}\Pi\|\le C(1+m)h^{-5}\}}\right]
                      \ge c\,\mathbf E\rho_x .
\label{eq:I1}\end{equation}

This estimate holds for each fixed $T,k$ before averaging any additional randomness independent of these draws. There is no lower bound on the coupling to a missing direction, no strict absorption assumption, and no bound on the size of $T$ or $k$. The constants also work for all choices of the real plane bases. \S\ref{step:I5} gives the identification with $\widehat T,\widehat k$ in \S\ref{step:AC2} and \S\ref{step:SI2}.

\subsubsection{Elementary estimates}\label{step:I2}

If $G=A^{-1}$ and $-\Im A\succeq0$, then
\[
\Im G=G^*(-\Im A)G .
\]

In particular $-\Im A\succeq a\Pi$ with $a>0$ implies $\|\Pi G\Pi\|\le1/a$, since $a\|\Pi Gv\|^2\le \Im(v^*Gv)\le\|v\|\|\Pi Gv\|$ for $\Pi v=v$. If both $A_1,A_2$ have absorption at least $\Pi$ and $A_2-A_1=\Pi\Delta \Pi$, then
\begin{equation}
(1+\|\Delta\|)^{-1}\|\Pi A_1^{-1}k\|
   \le \|\Pi A_2^{-1}k\|
   \le (1+\|\Delta\|)\|\Pi A_1^{-1}k\| .
\label{eq:I2}\end{equation}

This follows by taking the inverse difference and interchanging the indices. For instance $\rho_x$ and $\rho_0$ are comparable by factors at most four. Schur elimination preserves symmetry and passivity. For a vector on the retained space, extend it so the eliminated output is zero and evaluate the quadratic form on the extended vector. This also shows that an absorption lower bound by $\delta I$ survives on the retained space.

We record a real shift estimate. For any fixed passive complex matrix $A$ of size $d$,
\begin{equation}
\int_{\mathbb R}\operatorname{Tr}\Im(A+yI)^{-1}\,dy\le\pi d.
\label{eq:I3}\end{equation}

Indeed the trace of the inverse is the sum of $(\lambda+y)^{-1}$ over eigenvalues with algebraic multiplicity. Every eigenvalue has nonpositive imaginary part. Each term of strictly negative imaginary part in the spectrum contributes $\pi$ to the integral of the imaginary part of the inverse, and a real eigenvalue contributes zero away from its pole. If the shift acts only on one block and the complementary block is invertible, the same argument applies to the compressed inverse by first taking the Schur complement.

All inverses in the proof are taken off null sets. The determinant of $H_x$ has a nonzero term $x^m\prod_\nu s_\nu^3$ of top degree in the common shifts. The same leading monomial applies with fixed additional absorption. The determinant of the full twelve-dimensional corner compression of $H$ has leading monomial $\prod_\nu s_\nu^3$. For the compression to the missing directions $I-\Pi$ the determinant has leading monomial $\prod_\nu s_\nu$. The latter observation applies also with a subset of missing directions deleted, using the product of the remaining shifts. All these polynomials therefore vanish only on null sets.

A null vector of a matrix with absorption at least $a\Pi$ must lie in $\ker \Pi$, hence is excluded whenever the missing compression is invertible. With absorption only on $\Pi_0$, invertibility of the full corner compression suffices. These arguments apply also after removing a whole triple, and after changing plane blocks while keeping absorption at least $a\Pi$. In particular, after fixing the other triples off a null set, the missing compression has determinant affine in the remaining $s$ with nonzero leading coefficient, independently of the two transverse shifts. This justifies the conditional inversions below.

For each fixed $T,k$ the inverse identity bounds $\rho_x$ by $\|k\|^2\operatorname{Tr}\Im(H_x-i\Pi)^{-1}$. Change the four common corner shifts and $x$ to the common translation $x$ and four differences $s_\nu-x$. The densities are bounded on a compact set for fixed widths. Use \eqref{eq:I3} on the common translation and integrate the remaining bounded ranges. This proves integrability, which transfers to $\rho_0$ by \eqref{eq:I2}.

We also need a polynomial estimate. For a polynomial $U$ of bounded degree on a box in at most three real variables, with values in a finite-dimensional complex Hilbert space,
\begin{equation}
\sup\|U\|^2\le C\,\operatorname{avg}\|U\|^2.
\label{eq:I4}\end{equation}

Rescale to a unit box, then compose with a unit linear functional attaining the maximum at a maximizing point. On scalar polynomials of bounded degree the two norms are equivalent by finite dimensionality. The constant is independent of the side lengths and the Hilbert space dimension. A consequence for a scalar $e$ independent of $s$ with $\Im e\ge a>0$ on an interval $I_s$ of length at least $2h$ is
\begin{equation}
\sup_{I_s}\frac{\|U(s)\|^2}{|s-e|^2}
        \le \frac{C}{\min(h,a)}
             \int_{I_s}\frac{\|U(s)\|^2}{|s-e|^2}\,ds .
\label{eq:I5}\end{equation}

Choose a subinterval of length $\min(h,a)$ containing a maximizing point. The denominator in modulus there is at most twice its value at that point. Apply \eqref{eq:I4} on the subinterval. This works also at an endpoint.

\subsubsection{Eight tests with a common weight}\label{step:I3}

For $0<\eta\le1$ put $G_\eta=(H-i\Pi_0-i\eta Q)^{-1}$. For each of the eight real plane basis vectors $b$ define
\[
E_b=\{\eta\Im(b^\top G_\eta b)\ge 1/40\}.
\]

On the complement $\mathcal G$ of their union,
\begin{equation}
\|Q(H-i\Pi_0)^{-1}Q\|\le\eta^{-1}.
\label{eq:I6}\end{equation}

Indeed $\eta^2\|QG_\eta Q\|_{\mathrm{HS}}^2\le\eta\operatorname{Tr}(Q\Im G_\eta Q)<8/40<1/4$. The compressed inverse after removing the absorption is $(I_Q+i\eta QG_\eta Q)^{-1}QG_\eta Q$, of norm at most $\eta^{-1}$ by a Neumann series.

We will choose $\eta=c_1 h^4$ with an absolute $c_1>0$ so that
\begin{equation}
\mathbf E[\rho_0\mathbf{1}_{\mathcal G}]
                           \ge \tfrac34\,\mathbf E\rho_0 .
\label{eq:I7}\end{equation}

The expectations in \eqref{eq:I7} are over the corners. Fix a test $b=r_j$ in triple $\nu$, and condition on all other triples. At fixed $t=(t_1,t_2)$, \eqref{eq:I3} on the tested triple implies
\begin{equation}
|\{s:(s,t)\in E_b\}|\le 120\pi\,\eta .
\label{eq:I8}\end{equation}

The complementary matrix is invertible for almost every conditioning by \S\ref{step:I2}. A bound on length alone does not suffice because $\rho_0$ can concentrate on very short intervals.

To estimate the weight, freeze just the plane-to-plane variation $Q_\nu(s I+t_1D_1+t_2D_2)Q_\nu$ at zero in $H-i\Pi$. Keep the other entries unchanged, including the couplings to $n$. Call the resulting matrix $\widetilde H$ and write $W=\|\Pi\widetilde H^{-1}k\|^2$. By \eqref{eq:I2} this is comparable to $\rho_0$ by fixed factors. In the decomposition into the complement of $n$ and then $n$, write
\[
\widetilde H=\begin{pmatrix} A&p(t)\\ p(t)^\top&d_0+s\end{pmatrix},
       \qquad p(t)=p_0+t_1 r_1+t_2 r_2,\qquad G=A^{-1}.
\]

Here $A,p_0,d_0$ are independent of $s,t$. We use $\Pi,Q$ also on the complement of $n$. With $k=(k',k_n)$ put
\[
\begin{aligned}
 a&=\Pi Gk',& d(t)&=\Pi Gp(t),& \beta(t)&=p(t)^\top Gk'-k_n,\\
 e(t)&=p(t)^\top Gp(t)-d_0,&
 U(s,t)&=a(s-e(t))+d(t)\beta(t).
\end{aligned}
\]

The Schur inverse gives
\begin{equation}
W=\left\|a+\frac{d(t)\beta(t)}{s-e(t)}\right\|^2
        =\frac{\|U(s,t)\|^2}{|s-e(t)|^2}.
\label{eq:I9}\end{equation}

The numerator vector is a polynomial of degree at most two. Applying absorption to $(-Gp(t),1)$, using $G^\top=G$ and differentiating, gives
\begin{equation}
\Im e(t)\ge\|d(t)\|^2,\quad
 \partial_{t_l}d=\Pi Gr_l,\quad \|\Pi Gr_l\|\le1,\quad
 \partial_{t_l}e=2r_l^\top d,\quad
 \partial_{t_l}\beta=r_l^\top a .
\label{eq:I10}\end{equation}

In particular all large fixed entries of the exterior are allowed.

Choose $0<\vartheta,\theta\le1$ to be made small in that order. Put
\[
\delta_0=\vartheta h^2,\qquad
                         \eta=\theta\delta_0^2 .
\]

On the slices with $\|d(t)\|\ge\delta_0$, \eqref{eq:I5}, \eqref{eq:I8} and \eqref{eq:I10} directly give
\begin{equation}
\int W\mathbf{1}_{E_b}\,ds\le C\theta\int W\,ds
\label{eq:I11}\end{equation}
because $\min(h,\|d(t)\|^2)\ge\delta_0^2$. It remains to handle slices with $\|d(t)\|<\delta_0$. We distinguish whether the slope $\|\Pi Gb\|$ of $d$ in direction $t_j$ is small. This slope does not depend on $s,t$.

\subhead{Small slope}

Suppose $\|\Pi Gb\|\le c_*$ for a sufficiently small absolute $c_*>0$.
Fix $t$ with $\|d(t)\|<\delta_0$. Delete $n$ in $G_\eta^{-1}$ and
denote the inverse on the remaining coordinates by $G'(s,t)$.
Primes distinguish the actual system from the frozen one. The two
remaining matrices differ by a bounded operator supported on $Q$. Thus
\[
G'=G+G\Delta G',\qquad \Delta=Q\Delta Q,\qquad
 \|\Delta\|\le C,\qquad \|QG'Q\|\le\eta^{-1}.
\]

Set $d'=\Pi G'p(t)$ and $e'=p(t)^\top G'p(t)-d_0$. Transpose symmetry of $G$ and the preceding identity yield
\[
\eta|b^\top G'b|\le C c_*,\qquad
 |b^\top d'|\le\|d(t)\|+C c_*\|Qd'\| .
\]

The actual Schur extension has absorption at least $\eta Q$, hence $\Im e'\ge\eta\|Qd'\|^2$. The column from $n$ is still $p(t)$, so
\[
b^\top G_\eta b=b^\top G'b+\frac{(b^\top d')^2}{s-e'}.
\]

On $E_b$ the first term contributes at most $1/80$ in modulus after multiplying by $\eta$, once $c_*$ is small enough. Therefore
\[
\eta\|Qd'\|^2\le |s-e'|\le 80\eta |b^\top d'|^2 .
\]

Use $\|Qd'\|\le\sqrt{80}|b^\top d'|$ and choose $c_*$ with $\sqrt{80} C c_*\le 1/2$. Absorbing the term containing $\|Qd'\|$ then yields
\begin{equation}
\|Qd'\|\le C\|d(t)\|,\qquad
     |s-e'(s,t)|\le C\eta\|d(t)\|^2\qquad\text{on }E_b .
\label{eq:I12}\end{equation}

For two exceptional shifts $s,s'$ at the same $t$, the inverse difference on the remaining block gives exactly
\[
e'(s,t)-e'(s',t)
       =-(s-s')\, d'(s,t)^\top Q_\nu d'(s',t).
\]

The only dependence there on the common shift is its real plane block $sQ_\nu$. It follows from \eqref{eq:I12} that
\[
(1-C\|d(t)\|^2)|s-s'|\le C\eta\|d(t)\|^2.
\]

Choose $\vartheta$ small enough for the coefficient on the left to be at least $1/2$. The whole exceptional slice thus has diameter at most $C\eta\|d(t)\|^2$, without counting any components. If $d(t)=0$ the exception is null. Otherwise $\|d(t)\|^2\le h$, and \eqref{eq:I5} with $a=\|d(t)\|^2$ bounds the exceptional integral of $W$ by $C\eta\int W\,ds$. This proves the needed estimate even for arbitrarily small nonzero coupling.

\subhead{Slope bounded below}

Suppose $\|\Pi Gb\|>c_*$. Let $\mathcal A_0=\{t:\|d(t)\|<\delta_0\}$. Two values of $t_j$ in the same slice of $\mathcal A_0$ differ by at most $2\delta_0/c_*$ since $d$ is affine with slope $\Pi Gb$. Consequently
\begin{equation}
\mathbf P_t(\mathcal A_0)\le C\delta_0/h .
\label{eq:I13}\end{equation}

We may assume $\mathcal A_0$ nonempty. By \eqref{eq:I10}, $\sup_t\|d(t)\|\le C h$, so the oscillation of $s-e(t)$ is at most $Ch$. If $\min|s-e|\ge h$, the maximum and minimum of $|s-e|$ are comparable. Equation \eqref{eq:I4} then gives $\sup W\le C\mathbf E_{s,t}W$, and \eqref{eq:I13} suffices.

In the remaining case $\sup|s-e|\le Ch$. Put $U_*=\sup_{s,t}\|U(s,t)\|$. Then
\begin{equation}
\mathbf E_{s,t} W\ge c h^{-2}U_*^2,\qquad
  \|a\|\le h^{-1}U_*,\qquad
  \sup_t\|d(t)\beta(t)\|\le C U_* .
\label{eq:I14}\end{equation}

The first inequality uses \eqref{eq:I4}, the second uses the difference of the values of $U$ at the two ends of the $s$ interval, and the third follows from the definition of $U$. There exists a $t$ with $\|d(t)\|\ge c_*h$ by taking the two ends in $t_j$. Bound $|\beta|$ at that point by $C U_*/h$, then use $\partial_{t_l}\beta=r_l^\top a$ to obtain the same bound everywhere. From \eqref{eq:I10},
\[
\int_{I_s}\frac{\|d(t)\|^2}{|s-e(t)|^2}\,ds\le\pi .
\]

For $d(t)=0$ the integrand is zero off a null set. Together with \eqref{eq:I9} and \eqref{eq:I14}, this proves
\[
\sup_t\mathbf E_s W\le C h^{-3}U_*^2
                         \le C h^{-1}\mathbf E_{s,t}W .
\]

Multiplying by \eqref{eq:I13} bounds the entire weight over $\mathcal A_0$ by $C\delta_0 h^{-2}\mathbf E_{s,t} W=C\vartheta\mathbf E_{s,t}W$. The same bound covers the comparable-denominator case, since $h\le1$.

In either slope regime, \eqref{eq:I11} and the estimates on the remaining slices prove
\[
\mathbf E_{s,t}[W\mathbf{1}_{E_b}]
                          \le C(\theta+\vartheta)\mathbf E_{s,t}W .
\]

This is an inequality between integrals even when the weight vanishes. Transfer it by \eqref{eq:I2} to $\rho_0$, integrate over the other triples, and sum the eight bounds. Fix $\vartheta$ and then $\theta$ sufficiently small to obtain \eqref{eq:I7} with $c_1=\theta\vartheta^2$. No choice depends on the conditioned matrix, the source or the number of singles.

\subsubsection{Restoring the common side shift}\label{step:I4}

Fix a corner setting in $\mathcal G$ off the null sets from \S\ref{step:I2} and set $G_*=(H-i\Pi_0)^{-1}$. By \eqref{eq:I6}, $\|QG_*Q\|\le\eta^{-1}$. The absorption inequality implies
\[
\|\Pi_0G_*\Pi_0\|\le1,\qquad
   \|\Pi_0G_*Q\|^2\le\|Q\Im G_*Q\|\le\eta^{-1}.
\]

Transpose symmetry gives the same mixed bound in the reverse direction. In particular
\begin{equation}
\|\Pi G_*\Pi\|\le C\eta^{-1},\qquad
   \|\Pi G_*\Pi_0\|+\|\Pi_0G_*\Pi\|\le C\eta^{-1/2}.
\label{eq:I15}\end{equation}

Eliminate all twelve corner coordinates in $H$. The resulting matrix
$A_0$ on the singles is passive, and $\Pi_0H_x^{-1}\Pi_0=(A_0+xI)^{-1}$
there. Put $\alpha=h/(8\pi(1+m))$. If $\|(A_0+xI)^{-1}\|>\alpha^{-1}$,
then $\|(A_0+xI-i\alpha I)^{-1}\|\ge(2\alpha)^{-1}$ by the least
singular value inequality. Thus
\[
\alpha\operatorname{Tr}\Im(A_0+xI-i\alpha I)^{-1}
                 \ge \alpha^2\|(A_0+xI-i\alpha I)^{-1}\|^2
                 \ge\tfrac14 .
\]

By \eqref{eq:I3} the failed length is at most $4\pi m\alpha\le h/2$.
In particular $\|\Pi_0H_x^{-1}\Pi_0\|\le\alpha^{-1}$ on at least half
of $[-h,h]$.

Use the inverse difference twice, once from each side, to get
\[
H_x^{-1}=G_*-(x+i)G_*\Pi_0G_*+
               (x+i)^2G_*\Pi_0H_x^{-1}\Pi_0G_* .
\]

Together with \eqref{eq:I15}, this bounds the $\Pi$ compression on the successful shifts by
$C\eta^{-1}(1+\alpha^{-1})\le C(1+m)h^{-5}$. By \eqref{eq:I2},
$\rho_0/4\le\rho_x\le4\rho_0$. The successful shifts therefore
contribute at least $\rho_0/8$ to the conditional expectation.
Integrating over $\mathcal G$ and applying \eqref{eq:I7} proves
\eqref{eq:I1} with $c=3/128$.

\subsubsection{Schur form and the Gaussian boundary layer}\label{step:I5}

Let $U=I-\Pi$ denote the missing projection here. The compression $U H_x U$ is invertible on its range almost surely by \S\ref{step:I2}. Set
\[
\begin{aligned}
 \widehat T&=\Pi H_x \Pi-\Pi H_x U(U H_x U)^{-1}U H_x \Pi,\\
 \widehat k&=\Pi k-\Pi H_x U(U H_x U)^{-1}Uk .
\end{aligned}
\]

Schur elimination, with inverses of compressed operators taken on their ranges, yields
\begin{equation}
\widehat T^{-1}=\Pi H_x^{-1}\Pi,\qquad
      (\widehat T-iI_\Pi)^{-1}\widehat k=\Pi(H_x-i\Pi)^{-1}k.
\label{eq:I16}\end{equation}

In particular the input weight includes the source coming from the missing directions, even if $\Pi k=0$. Both the matrix and the transformed source can depend on all the corner variables. No part of the proof conditions on their transformed values.

\subhead{The exterior Gaussian layer}

Barez \cite[Lemma~5 and \S4.1]{Barez} compares the conditional
Gaussian-smoothed law on corner boxes with the uniform law. For a
layer of independent $N(0,1/M)$ variables at $R=80L_{\rm c}$ we
need only thirteen independent coordinates. Let $x$ be the mean of the potentials
on the $m$ singles and condition on their deviations from $x$.
By orthogonality, $x$ is independent of these deviations with
variance $1/(mM)$. By \S\ref{step:I1} the twelve corner coefficients in
the basis $I,D_1,D_2$ are independent $N(0,1/(3M))$ variables,
also independent of all singles.

Suppose $\log L\le M^A$ for the torus side $L$. Fix $B_0>3A+30$,
put $\xi=M^{-B_0}$ and partition these thirteen coordinates into cubes
of half-width $\xi$. Let $\mathcal A$ be the union of the cubes meeting
$[-M^{B_0/3},M^{B_0/3}]^{13}$. On each retained cube the oscillation
of the log density is at most
$CM(m+12)\xi(1+M^{B_0/3})=o(1)$. Absorb the centered differences and
the cube center into the real part of $T$. Under uniform measure on
this cube \eqref{eq:I1} applies with $h=\xi$ and threshold
\begin{equation}
 C(1+m)\xi^{-5}\le M^{5B_0+1}.
\label{eq:I18}\end{equation}
The conditional Gaussian density relative to uniform lies between
$1/2$ and $2$ for large $M$. Comparing both weighted integrals,
summing over the cubes and averaging the differences gives
\begin{equation}
\mathbf E_{\mathcal B}\!\left[
   \rho\,\mathbf{1}_{\mathcal A}\,
   \mathbf{1}_{\{\|\widehat T^{-1}\|\le M^{5B_0+1}\}}\right]
    \ge c_3\,\mathbf E_{\mathcal B}[\rho\,\mathbf{1}_{\mathcal A}]
\label{eq:I19}\end{equation}
with $c_3>0$ absolute. Here $\mathcal B$ denotes the Gaussian boundary
of \S\ref{step:SI2}. Only an absolute error estimate is needed off
$\mathcal A$. The thirteen variances are at most $1/M$, so for
$\delta=L^{-C_\delta}$ and arbitrary fixed $C_\delta,D>0$,
\[
\delta^{-2}\Pr(\mathcal A^c)
 \le 26 L^{2C_\delta}\exp(-M^{1+2B_0/3}/2)
 \le L^{-D}
\]
for all sufficiently large $M$.

\subsection{Response, transmission and completion}\label{sec:AC}
We now estimate the fraction of the transmitted power carried by configurations with a small diagonal Green function at the root. Varying a common shift near the boundary controls this contribution through the phase of a determinant. For a lower bound on the total transmission we vary the diagonal entries along the shell path constructed in Section~\ref{sec:W}. Both estimates contain the same factor proportional to the remaining absorption, so the relative angular error in \eqref{eq:AC10} stays uniform even when almost all copies have closed.

\subsubsection{Geometry and spatial hypotheses}\label{step:AC1}
The sampling and transmission arguments follow
\cite[Propositions~4.3 and~6.1]{OpenAI}. We track the factor
$a/\kappa_{\rm c}$ in both the small-response estimate and the lower bound
on transmission so that the comparison survives partial closure.

Use $\Omega,J,\Sigma,Z,Z^+,\Sigma'$ from \S\ref{step:W1}. On the exterior neighbor
layer $B$ of $\Omega$ use $N_b,\Pi,n,r_1,r_2$ from \S\ref{step:I1} at
$R=10L_{\rm c}$. The restriction $N_b:\Pi\to\mathbb R^Z$ of the boundary
adjacency has singular values in $[1,\sqrt3]$. Denote the potential, punctured
matrix and calibrated root of \eqref{ph:cost} by $v^0,A^0,c^0$.
Fix $C_0$ such that $\|(A^0)^{-1}\|\le L_{\rm c}^{C_0}$ and put
\[
 \epsilon_{\rm c}=\|P_{\Sigma}(A^0)^{-1}p\|,\qquad \kappa_{\rm c}=\epsilon_{\rm c}^2,
\]
where $P_{\Sigma}$ denotes coordinate projection. We apply \S\ref{step:W1}
with exponent $.01$ to the inverse $\Gamma$ of \S\ref{step:AC4}
at zero jitter, before fixing the jitter width.

\subsubsection{Local branch and the boundary estimate}\label{step:AC2}

All artificial probes are omitted on $\Omega\cup B$. Use the following mutually independent random choices, except for the explicitly stated dependences. Choose the fixed exponent $D_1>C_0+5$ and fix $D_b\ge4$. The common interior shift $\upsilon$ is uniform on $[-{L_{\rm c}}^{-D_1},{L_{\rm c}}^{-D_1}]$. At every site of $J$ add an independent centered jitter $\zeta_x$ of half-width $w={L_{\rm c}}^{-D_2}$ on $\Sigma$, and $\epsilon_{\rm c} w$ elsewhere. The jitter density at each width is the rescaling of the probability bump $F_*(s)=C\exp[-1/(1-s^2)]$ for $|s|<1$, zero elsewhere. We choose $D_2$ sufficiently large at the end. Write
\[
A=A^0+\upsilon P_{Z^+}+[\zeta],\qquad
  c=E+p^\top A^{-1}p,\qquad v_0^{\rm ref}=c+\kappa_{\rm c} b_0 ,
\]
where $b_0$ is an independent real variable with density $F_*$. All transmission estimates below are uniform in its value.

The inverse identity gives $\|A^{-1}\|\le2 {L_{\rm c}}^{C_0}$. For $w^0=(A^0)^{-1}p$, the vector $(A-A^0)w^0$ has norm at most ${L_{\rm c}}^{-D_1}\epsilon_{\rm c}+C {L_{\rm c}}^{C_0-D_2}\epsilon_{\rm c}$. Thus for all sufficiently large ${L_{\rm c}}$
\begin{equation}
\tfrac12\epsilon_{\rm c}\le\|P_{\Sigma} A^{-1}p\|\le2\epsilon_{\rm c},\qquad
 |c-c^0|\le C\epsilon_{\rm c},\qquad
       c'=-\|P_{Z^+} A^{-1}p\|^2,\qquad |c'|\le4\kappa_{\rm c} .
\label{eq:AC1}\end{equation}

Here the derivative is in $\upsilon$. The normalization $\kappa_{\rm c}$ is fixed before any of these shifts. No jitter on $\Sigma$ needs an exponentially small interval.

On $B$ take $h=L_{\rm c}^{-D_b}$. Start with
the uniforms of \S\ref{step:I1} and add independent bumps of density
$h^{-1}F_*(\cdot/h)$ to each single site and to each of the three
coefficients per corner. Conditioning on the bumps leaves the
uniforms for \eqref{eq:I1}. Conditioning on the uniforms leaves
a smooth density in all physical coordinates. These draws on
$\Omega\cup B$ define the marked density $f$.

With the exterior fixed, let $T=T^\top$, $-\Im T\succeq0$ and $k$
be the boundary matrix and source. Include the energy in $T$ and
write $\mathcal T$ for $T$ plus the sampled boundary diagonal.
Use \eqref{eq:I16} to eliminate $\ker N_b$ and set
\[
 k_*=(\widehat T-iI)^{-1}\widehat k,\qquad
 \rho=\|k_*\|^2=\|\Pi(\mathcal T-i\Pi)^{-1}k\|^2.
\]
Apply \eqref{eq:I1} conditionally on the boundary bumps, then average
over them. Since $m=O(L_{\rm c})$ this gives
\begin{equation}
\mathbf E_B\big[\rho\,\mathbf{1}_{\{\|\widehat T^{-1}\|\le {L_{\rm c}}^C\}}\big]
                           \ge c\,\mathbf E_B\rho .
\label{eq:AC2}\end{equation}

\subsubsection{The small-response estimate}\label{step:AC3}

For a marked root write $a$ for its current strength and $d$ for
any real displacement already made. We have
$0<a\le\sigma\le\kappa_{\rm c}$ by \eqref{ph:scales} and
\eqref{ph:cost}. Fix $d,a$ independently of $\upsilon$ and
keep the exterior fixed. Put
\begin{equation}\label{eq:AC3}
 \begin{gathered}
 G=\begin{pmatrix}
    c+\kappa_{\rm c} b_0+d-E-\ii a &p^\top&0\\
    p&A&N_b\\0&N_b^\top&\widehat T
   \end{pmatrix}^{-1},\\
 u=\sqrt{\kappa_{\rm c}}G e_0,\qquad g=\kappa_{\rm c}G_{00},
 \qquad t=\sqrt{a/\kappa_{\rm c}}\,\widehat k^\top u_{\Pi}.
 \end{gathered}
\end{equation}

The scattering weight to the source is $4|t|^2$. For $0<q\le1$,
\begin{equation}
\mathbf E_{\upsilon}\big[\mathbf{1}_{\{|g|\le q\}} |t|^2\big]
                 \le {L_{\rm c}}^C q\,(a/\kappa_{\rm c})\rho .
\label{eq:AC4}\end{equation}

The exponent here is independent of $a$, $d$ and the exterior norm. In particular it need not contain any power of $\kappa_{\rm c}/a$.
First we control any poles at fixed jitters. With $P_+=P_{Z^+}$
set $\mathcal B=\widehat T-N_b^\top A^{-1}N_b$. Differentiating
in $\upsilon$ gives
\[
 \mathcal B'=N_b^\top A^{-1}P_+ A^{-1}N_b\succeq c I .
\]
Indeed the $Z$ rows of $A(A^{-1}N_b x)=N_b x$ imply
$\|P_+ A^{-1}N_b x\|\ge c\|x\|$. For $\xi>0$ take
$R_\xi=(\mathcal B-\ii\xi I)^{-1}$. Wherever the least singular
value of $\mathcal B$ is below $\xi$ we have $\|R_\xi\|\ge1/(2\xi)$
and $\xi\Tr\Im R_\xi\ge1/4$. The phase derivative of
$\det(\mathcal B-\ii\xi I)$ is at least $c\Tr\Im R_\xi$.
The phase has a continuous determination of range at most
$\pi\rank\Pi$ by adding the eigenvalue arguments in the lower
half-plane. The exceptional length is thus $O(\xi\rank\Pi)$.
In particular the punctured matrix is invertible for almost every
$\upsilon$. Any kernel vector of the full matrix must vanish at the
absorbed root, so the same conclusion holds for \eqref{eq:AC3}.

For \eqref{eq:AC4} add $-\ii\delta I$ to the full inverse argument
first, leaving the calibration unchanged. With the other variables fixed we have
\[
g'=-u^\top P_+u-(c'/\kappa_{\rm c}) g^2,\qquad
  \Phi'=\operatorname{Tr}(P_+\Im G P_+)+(c'/\kappa_{\rm c})\Im g
\]
for a continuous determinant phase $\Phi$ of $G^{-1}$. The phase can be chosen of range at most $\pi\dim G$ by adding the arguments of the eigenvalues in the lower half-plane. The set $\mathcal I=\{|g|\le q\}$ has polynomially many intervals, since both $A$ and the rest of the matrix before calibration are affine in $\upsilon$, and $c$ is rational of polynomial degree. Clear squared absolute denominators. The count does not depend on the size of any coefficient. Integrating only on these intervals and using \eqref{eq:AC1} gives
\[
\int_{\mathcal I}\operatorname{Tr}(P_+\Im G P_+)\,d\upsilon\le {L_{\rm c}}^C .
\]

There is no need for a bound on $\Im g$ off $\mathcal I$. For $D'=-\Im G^{-1}$ the relations
$u-\bar u=2iG^*D'u$, $u^*D'u=\Im g$ and $G^*D'G=\Im G$ give
\[
\|P_+\Im u\|^2\le (\Im g)\operatorname{Tr}(P_+\Im G P_+).
\]

Integration of the real part of the $g'$ identity costs at most $2q$ per interval at the endpoints and $4q^2$ per unit length in the last term. Using $\|P_+u\|^2=\Re(u^\top P_+u)+2\|P_+\Im u\|^2$ now gives $\int_{\mathcal I}\|P_+u\|^2\,d\upsilon\le {L_{\rm c}}^C q$.

The $Z$ rows give $\|u_{\Pi}\|\le C\|P_+u\|$ since $N_b$ is bounded below on $\Pi$ and those rows have bounded coefficients. The $\Pi$ rows give $\|\widehat T u_{\Pi}\|\le C\|P_+u\|$ for $0\le\delta\le1$. Therefore $|\widehat k^\top u_{\Pi}|\le C\sqrt\rho\|P_+u\|$. Normalized uniform integration proves \eqref{eq:AC4}. To pass to zero regularization one can use threshold $2q$ in the regularized computation and apply Fatou.
The total integral is finite as well. Indeed
$\Im g\ge(a/\kappa_{\rm c})|g|^2$ bounds $|g|$ by
$\kappa_{\rm c}/a$. Repeating the interval estimates at this
larger threshold gives a finite multiple of $\rho$ for fixed $a>0$,
and the boundary mean of $\rho$ is finite by \S\ref{step:I2}.

\subsubsection{Lower transmission}\label{step:AC4}

Suppose $|d|\le C\kappa_{\rm c}$. With $D_2$ large enough and the propagation input in \S\ref{step:AC1}, there is a uniform estimate
\begin{equation}
\mathbf E_{B,\upsilon,\zeta}|t|^2
            \ge e^{-{L_{\rm c}}^{.02}}(a/\kappa_{\rm c})\,\mathbf E_B \rho .
\label{eq:AC5}\end{equation}

First restrict to the event in \eqref{eq:AC2}. Set all jitters
to zero. Choose $\xi=L_{\rm c}^{-C'}$ with $C'$ large after $D_1$.
The exceptional length bound above leaves at least half the
$\upsilon$ interval with $\|\mathcal B^{-1}\|\le1/\xi$.
On this event write
\[
R_0=\begin{pmatrix} A&N_b\\N_b^\top&\widehat T\end{pmatrix}^{-1},\quad
 \Gamma=(R_0)_{JJ},\quad z=(R_0)_{J\Pi}\widehat k,\quad
 U=\Gamma p/\epsilon_{\rm c} .
\]

The same notation is used with jitters present. Inverse formulas give polynomial norm bounds on $R_0,\Gamma,\Gamma^{-1}=A-N_b\widehat T^{-1}N_b^\top$. They persist under all jitters if $D_2$ is large. Write $b=\mathcal B^{-1}\widehat k$ and $\Delta=iI-N_b^\top A^{-1}N_b$. Then
\[
b=(I-\mathcal B^{-1}\Delta) k_*,\qquad
 k_*=(I+(\widehat T-iI)^{-1}\Delta)b .
\]

In particular $\|b\|$ lies between ${L_{\rm c}}^{-C}\sqrt\rho$ and ${L_{\rm c}}^C\sqrt\rho$, and $\|z\|\le {L_{\rm c}}^C\sqrt\rho$. The $Z$ rows of $Az=-N_b b$ imply $\|P_+ z\|\ge c\|b\|$.

For the other endpoint one has the two identities
\[
\Gamma p=A^{-1}p+A^{-1}N_b\mathcal B^{-1}N_b^\top A^{-1}p,
 \qquad
 A^{-1}p=\Gamma p-A^{-1}N_b\widehat T^{-1}N_b^\top\Gamma p .
\]

Since $N_b$ has image in $\Sigma$, \eqref{eq:AC1} yields
\begin{equation}
{L_{\rm c}}^{-C}\le\|P_{\Sigma} U\|\le {L_{\rm c}}^C .
\label{eq:AC6}\end{equation}

This avoids any pointwise assumption that a preselected mode remains large in the free shell. The lower bound holds also on $\Sigma'$ up to a constant. Indeed the rows of $(A-N_b\widehat T^{-1}N_b^\top)U=p/\epsilon_{\rm c}$ on radius ${L_{\rm c}}+2$ with tangential coordinate of modulus at most ${L_{\rm c}}+1$ have zero right hand side, bounded nearest-neighbor coefficients, and a single inward neighbor. They recover every entry at radius ${L_{\rm c}}+1$ from $\Sigma'$, with bounded multiplicities. Choose a site of $Z^+$ with $|z_j|\ge {L_{\rm c}}^{-C}\sqrt\rho$ and a site of $\Sigma'$ with $|U_i|\ge {L_{\rm c}}^{-C}$ at zero jitters. Their bounds remain true up to a factor two after all jitters. Indeed the change in $z$ is $-\Gamma^{\rm new}[\zeta]z^{\rm old}$. The corresponding change in $U$ is bounded by ${L_{\rm c}}^C w$, since on $\Sigma$ one uses \eqref{eq:AC6} and off $\Sigma$ the width $\epsilon_{\rm c} w$ absorbs the possible factor $1/\epsilon_{\rm c}$. These estimates are fixed before choosing the final jitter exponent.

At zero jitter $\Gamma^{-1}$ has the constant shell diagonal
away from $Z^+$ and a symmetric boundary correction supported on
$Z\times Z$. Thus \S\ref{step:W1} supplies a path of
$O(L_{\rm c}^{.01})$ inverse edges from $j$ to $i$ with the
stated polynomial lower bound. Select a simple such path using only
the zero-jitter data, breaking ties deterministically. Its edges remain above ${L_{\rm c}}^{-C}/2$ by the inverse identity. Condition on nonpath jitters. Starting at $j$ reveal the path jitters in order, with those ahead set to zero in the calculation. For a step from $x$ to $y$ the updated value is
\[
z_y^{\rm new}=z_y-
                \frac{\Gamma_{yx} z_x\zeta_x}{1+\Gamma_{xx}\zeta_x}.
\]

The denominator is between $1/2$ and $3/2$ in modulus. Values from the left and right outer quarters of the interval differ by at least $c w |\Gamma_{yx}z_x|$. At least one whole quarter, of fixed positive $F_*$-probability, thus produces modulus at least $c' w {L_{\rm c}}^{-C}|z_x|$. Iteration reaches $i$ with the corresponding product of gains, at probability at least $c^s$ for path length $s$. For the last jitter at $i$, the identical formula for $F=p^\top z/\epsilon_{\rm c}$ has $U_i z_i$ in place of $\Gamma_{yx}z_x$. Thus $|F|\ge e^{-C(1+s)\log {L_{\rm c}}}\sqrt\rho$ on conditional probability at least $c^{1+s}$.

Finally
\[
t= -\sqrt{a/\kappa_{\rm c}}\;
       \frac{F}{(c+\kappa_{\rm c} b_0+d-E-ia-p^\top \Gamma p)/\kappa_{\rm c}}.
\]

In the denominator,
\[
 c-E-p^\top\Gamma p
   =-(N_b^\top A^{-1}p)^\top\mathcal B^{-1}(N_b^\top A^{-1}p).
\]
Each vector costs at most $C\epsilon_{\rm c}$ by \eqref{eq:AC1}.
The denominator is therefore polynomially bounded, since
$a\le\kappa_{\rm c}$ and $|d|\le C\kappa_{\rm c}$. This proves
\eqref{eq:AC5} after averaging the path event, the retained
$\upsilon$ interval and the boundary event, since
$(1+s)\log L_{\rm c}=O(L_{\rm c}^{.01}\log L_{\rm c})
=o(L_{\rm c}^{.02})$.

\subsubsection{Parallel copies and the angular estimate}\label{step:AC5}
The physical shifts \eqref{ph:shift} have positive scales summing
to $\sigma$, including the residual. We may condition on the removed
subset at a deterministic time, since the clocks are independent of
the cell variables and shifts.

For the next copy of strength $b$, write $z=(y+i b)/(y-i b)$, $s=1+2i b G_{00}$, $\gamma=z/(1-sz)$, $\mu=\mathsf E\gamma$. Take zero for $\mu$ if $|s|=1$. We refine the deleted-arc estimate of \cite[Lemma~3.4]{OpenAI}
for these weights. We claim
\begin{equation}
|\mu|\le C,\qquad |\mu|\le C\frac{\kappa_{\rm c}}{A_* q}
                         \quad\text{if }|g|>q .
\label{eq:AC8}\end{equation}

The uniform bound follows from \eqref{eq:SC6} with $v=2$, since
$|(1-|s|^2)\gamma|\le2$. Its proof uses only the ratio $b/A_*$
and applies to every copy, including the residual. For $|s|<1$
the Haar mean vanishes, so only the deleted arc of length $O(b/A_*)$
contributes. On it
\[
 |1-sz|\ge 2b|G_{00}|-Cb/A_*.
\]
If $A_*|G_{00}|$ is large this gives $|\mu|\le C/(A_*|G_{00}|)$,
proving \eqref{eq:AC8} since $g=\kappa_{\rm c} G_{00}$. Otherwise the
uniform bound suffices. In the first case the integral of
$(1-|s|^2)|\gamma|^2(1-\chi)$ against Haar measure is bounded by
the same $C/(A_*|G_{00}|)$ since $1-|s|^2\le4b|G_{00}|$.

The closed sum $d$ of any subset of the shifts satisfies
\begin{equation}
\Pr(|d|>h)\le C\min(1,\sigma/h) \qquad(h>0).
\label{eq:AC9}\end{equation}

Indeed the probability of any summand exceeding $h$ in modulus is
at most $C\sigma/h$, and truncation at $h$ leaves centered summands
of total variance at most $C\sigma h$. This proves \eqref{eq:AC9}
and gives $\Pr(|d|\le C_1\kappa_{\rm c})\ge1/2$ for fixed large $C_1$.
Taking $h=A_*$ also gives $\mathbf E d^2\le C\sigma A_*$.

Keep all exterior data fixed, and condition only on the copy selection at the site, leaving its real shifts and the marked branch variables independent. Put $\mathcal E=\mathbf E|t|^2$ under this measure. For $0<q\le1$ averaging \eqref{eq:AC4} at all displacements and \eqref{eq:AC5} on the event just obtained gives
\begin{equation}
\begin{aligned}
    \mathcal E&\ge\tfrac12 e^{-{L_{\rm c}}^{.02}}(a/\kappa_{\rm c})\,\mathbf E_B\rho,\\
    \mathbf E\big[(|\mu|+\mathbf{1}_{\{|g|\le q\}})|t|^2\big]
       &\le C\left(\frac{\kappa_{\rm c}}{A_* q}+{L_{\rm c}}^C q e^{{L_{\rm c}}^{.02}}\right)
                         \mathcal E .
 \end{aligned}
\label{eq:AC10}\end{equation}

Both estimates are uniform in the remaining strength and copy count.
They apply at zero regularization, with all probes outside $\Omega\cup B$.
For each exterior incident port, $4|t|^2$ is its scattering power to
the root. We may sum with nonnegative weights fixed by the exterior
and surviving statuses. This averaging includes the shifts already
made at the tested root and precedes any selection using these or
the other local variables. At zero surviving ordinary count the
residual keeps $a>0$, and we use $\mu=0$ for the ordinary clock.

Use the common calibration $\kappa_i=\kappa_{\rm c}$ and take
$q=\sqrt{\kappa_{\rm c}}$ at every mark. By \eqref{ph:cost} and
\eqref{ph:scales} the relative error in \eqref{eq:AC10} and the
deterministic term $\kappa_i/(A_*q)$ in \eqref{eq:SB2} are bounded by
\begin{equation}\label{ph:angular}
 C\big(\sqrt{\kappa_{\rm c}}/A_*
      +L_{\rm c}^C\sqrt{\kappa_{\rm c}}\,e^{L_{\rm c}^{.02}}\big)
 \le e^{-cL_{\rm c}^{.1}} .
\end{equation}
Summing against squared chord distances, which vanish on the
diagonal, proves \eqref{eq:SB2} for the independent clock.
Since $\omega_i\le1$, this also gives \eqref{eq:SC3}.

\subsubsection{Completion on the comparison torus}\label{step:AC6}
For the splitting of the product law into ordinary and resonant
cells, see \cite[Proposition~7.1 and Lemma~7.2]{OpenAI} and its
Gaussian extension \cite[\S\S4.1 and~4.3]{Barez}. Here we specify
the unmarked density by subtracting the completed marked density
with its prescribed weight.

Only at physical completion do we condition the total displacement
$d_{\rm tot}$, including the residual, on $|d_{\rm tot}|\le d_*$.
We have
\begin{equation}
\Pr(|d_{\rm tot}|>d_*)\le
          3\exp\big[-(d_*/(2A_*))\log(A_*/\sigma)\big].
\label{ph:total}\end{equation}

Take $\theta=\log(A_*/\sigma)/(2A_*)$. By symmetry, independence,
the support cutoff and the variance bound after \eqref{eq:AC9},
\[
 \log\mathbf E e^{\pm\theta d_{\rm tot}}\le
 C\sigma A_*\theta^2 e^{\theta A_*}
 =\exp\{-P/2+O(\log M)\}=o(1).
\]
This proves \eqref{ph:total}. Since $d_*/A_*\gg M+\log N$, the
failure probability remains $o(N^{-D})$ after union over the host
for each fixed $D$. The conditioned displacement is symmetric with
second moment at most $C\sigma A_*$.

Let $f_c$ be the completion of $f$ with this conditioned displacement.
Use $(\varphi_M-p_{\rm mark} f_c)/(1-p_{\rm mark})$ on the unmarked
branch, nonnegative by the bound proved below. This gives initial
density $\varphi_M+p_{\rm mark}(f-f_c)$.
At completion keep the Bernoulli marks fixed when conditioning the
shift law separately in each marked cell. On averaging the marks the
two subdensities sum to $\varphi_M$ exactly, and independence of the
cells gives the full Gaussian product.

\clearpage
\section{Sampling and screening on the lattice}\label{sec:sampling}

\subsection{Sampling a sparse set of contacts}\label{sec:Law}
We now bound the marked density relative to the Gaussian product
law and select the marks before the last independent Gaussian
increment. We invert a short Ornstein--Uhlenbeck evolution to order
proportional to $\log M$ and transport only the root coordinate.
This approximation is used on the auxiliary volume $V_*$ alone.

\subsubsection{Cost and smoothness of the two branches}\label{step:Law3}

By \eqref{ph:cost} the full marked support, including the boundary
layer and any root displacement of modulus at most $d_*$,
has squared norm $O(M^{-3/200})$. Indeed \eqref{eq:AC1} bounds
the additional squared cost at the root by
$C(\epsilon_{\rm c}^2+d_*^2)$, and the other changes cost at most
$CL_{\rm c}^2(L_{\rm c}^{-2D_1}+L_{\rm c}^{-2D_2}+L_{\rm c}^{-2D_b})$.
On this support the quadratic term in
$-\log\varphi_M$ is $O(M^{.985})=o(P)$. There are
$d=O(L_{\rm c}^2)=O(M^{.4})$ real coordinates. By \eqref{ph:cost} and
\S\ref{step:AC2} the logarithmic losses from normalizations, Jacobians
and inverse widths total
\begin{equation}
O({L_{\rm c}}^2(\log M+{L_{\rm c}}^{.1}))=O(M^{.42}+M^{.4}\log M)=o(P).
\label{eq:SV6}\end{equation}

To construct the coupling in Lemma~\ref{ph:law}, we need to
approximate the two subdensities in \eqref{ph:density} to error
$e^{-10000P}$ per cell. The first available variance is $1/M-r$.
Since $r=e^{-P/\Lambda}$, we invert the remaining evolution to
order proportional to $\Lambda$.

Let
\[
F_1=p_{\rm mark} f/\varphi_M,\qquad F_c=p_{\rm mark} f_c/\varphi_M,\qquad
 J_*=\lceil30000\log M\rceil,\quad k_*=2J_*+4,\quad
 \theta=(50000\log M)^{-1}.
\]

Uniformly for $l=1,c$ and $|\alpha|\le k_*$,
\begin{equation}
\begin{aligned}
 \|\partial^\alpha F_l\|_\infty&\le e^{-P+o(P)},\\
 \|\partial^\alpha(F_1-F_c)\|_\infty&\le\sigma e^{-P+o(P)},\\
 |\partial^\alpha F_l(y)|&\le e^{o(P/\log M)}F_l(y)^{1-\theta}.
\end{aligned}
\label{eq:SV9}\end{equation}

Here are details of the uniformity. Freeze the common shifts, the boundary uniforms and, when present, the displacement. In each component the nonroot bump arguments are affine functions of the physical coordinates. The root argument is $(y_0-c(y|_J)-d_{\rm shift})/\kappa_{\rm c}$. The absolute Jacobian $\mathcal J$ is constant, with $\log^+\mathcal J=O(d(\log M+{L_{\rm c}}^{.1}))$. The calibration on the entire support has derivatives of order $a$ bounded by $a! {L_{\rm c}}^{C(a+1)}$ by differentiating the inverse, using \eqref{eq:AC1}. Thus all derivatives of the arguments up to order $k_*+2$ are bounded by $a!{L_{\rm c}}^{C(a+1)} e^{C{L_{\rm c}}^{.1}}$. The supports lie in regular coordinate charts of the calibration. Zero extension across a bump endpoint is smooth.

For $|s|<1$ use a complex circle of radius $c\theta(1-s^2)$ about $s$ with $c$ a small absolute constant. There $\Re(1-z^2)^{-1}\ge (1-\theta/2)/(1-s^2)$. Cauchy's estimate followed by maximization of $u^a e^{-\theta u/2}$ for $u\ge1$ gives
\[
|F_*^{(a)}(s)|\le
 \exp\{C(a+1)\log((a+2)/\theta)\}\, F_*(s)^{1-\theta}.
\]

Apply the product and chain rules to the bump product. There are at most $(C(d+k_*+2)^2)^{C(k_*+2)}$ differentiated terms including multiplicities, as follows by adding one derivative at a time. The undifferentiated factors cost at most $C^d$ beyond the stated power. Derivatives of $1/\varphi_M$ leave $1/\varphi_M$ times a polynomial bounded by $(CM(k_*+2))^{C(k_*+2)}$ on the support. Including $\max(1,\mathcal J)$, the logarithm of all these losses is bounded by
\[
C(d+(k_*+2)^2)\big(\log M+{L_{\rm c}}^{.1}+\log(1/\theta)\big)=o(P/\log M).
\]

For absolute bounds omit the bump powers and use
$p_{\rm mark}/\varphi_M\le e^{-P+o(P)}$ on the support by
\eqref{ph:cost} and \eqref{eq:SV6}. For the relative bound its
$\theta$ power is at most one. Jensen's inequality for the concave
power $1-\theta$ gives the same estimate after mixing. For the
difference, expand the shifted bump product to second order in the
displacement, keeping $\varphi_M(y)$ fixed. The same absolute estimates
cover two extra derivatives throughout the segment. Symmetry cancels
the linear term and the second moment is at most $C\sigma A_*$ by
\S\ref{step:AC6}. This proves \eqref{eq:SV9} uniformly in the copy
count. Its order-zero bounds divided by $p_{\rm mark}$ give
\eqref{ph:density} and
$|f-f_c|/\varphi_M\le\sigma e^{o(P)}$. In particular
$p_{\rm mark} f_c\le\varphi_M/2$, proving positivity on the
unmarked branch.

\subsubsection{Sampling before the last Gaussian increment}\label{step:Law4}
We use a truncated inverse of the Ornstein--Uhlenbeck evolution.
This is the reverse heat flow construction of
\cite[Proposition~2.1]{EPRSY} and \cite[Proposition~6.1]{ESYY}.
The approximation here acts on a pair of cell densities with a
growing number of variables. Its order also grows with $M$, and
we must control the negative part before drawing a mark.

Set $a=\sqrt{1-Mr}$, $t=-\log a\le Mr$, and let $P_s$ be the Ornstein--Uhlenbeck semigroup with generator
$\mathscr L=M^{-1}\sum_j\partial_j^2-\sum_j y_j\partial_j$ and invariant density $\varphi_M$. Define
\[
Q_*=\sum_{j=0}^{J_*}\frac{(-t\mathscr L)^j}{j!},\qquad
 g_l=Q_*F_l,\qquad W=1+g_1-g_c .
\]

Expanding one more generator costs at most $Cd(1+J_*)^2$ in the sum of absolute coefficients of monomials times derivatives, with support in a fixed bounded coordinate box. Hence \eqref{eq:SV9} holds with $\partial^\alpha$ replaced by $\mathscr L^j$, $0\le j\le J_*+1$. In particular
\[
\|W-1\|_\infty\le \sigma e^{-P+o(P)},\qquad
 \|g_l\|_\infty\le e^{-P+o(P)},\qquad
 |g_1-F_1|\le H F_1^{1-\theta},\quad H=t e^{o(P/\log M)} .
\]

Here $\log t=-(1+o(1))P/\Lambda$.
On the negative set of $g_1$ we have $F_1\le H^{1/\theta}$ and $|g_1|\le H^{1/\theta}\le e^{-40000P}$. Differentiation of $P_s\sum_{j=0}^{J_*}(-s\mathscr L)^jF_l/j!$ and sup-norm contraction give
\[
\|P_tg_l-F_l\|_\infty\le
 \frac{t^{J_*+1}}{(J_*+1)!}\|\mathscr L^{J_*+1}F_l\|_\infty\le e^{-20000P}.
\]

The nonnegative ratios $(g_1)_+$ and $W-(g_1)_+$ smoothed to time $t$ therefore meet the requested error.

To realize these ratios let $v$ have independent native Gaussian
coordinates of variance $M^{-1}-r$. Then $v/a$ has density
$\varphi_M$. For every fixed nonroot vector, $F_1-F_c$ integrates
to zero against the root Gaussian by equality of the nonroot
marginals. So does every $\mathscr L^j(F_1-F_c)$, since integration
annihilates the root part of the generator by Gaussian integration
by parts and commutes with its other terms. Thus $W\varphi_M$
has the original nonroot marginal. Transport only the root of $v/a$
by increasing quantiles on each such line to obtain $v'$ of
density $W\varphi_M$.
If $\delta=\|W-1\|_\infty$, both Gaussian tails change relatively
by at most $\delta$. The log odds of the centered Gaussian of
variance $M^{-1}$ have derivative bounded below by $c\sqrt M$,
since its density divided by the smaller tail has this lower bound
by the normal tail integral. It follows that the physical
correction satisfies
\begin{equation}\label{eq:SV10}
 \Delta=av'-v,\qquad \|\Delta\|_\infty\le CM^{-1/2}\delta
                                  \le\sigma e^{-P+o(P)}.
\end{equation}
Mark with probability $(g_1(v'))_+/W(v')$ using an independent
uniform variable. Given the history through $v$ and the coins, add
independent centered Gaussian entries $Z$ of variance $r$. Since
$(1-a^2)/M=r$, reversibility of the Gaussian evolution gives the
smoothed ratios above for $(v+\Delta+Z,\text{mark})$.
On the streets take $\Delta=0$ and no mark. Coupling the independent
cell pairs gives mismatch probability at most
$V_*e^{-10000P}=o(\eta_f^{15})$ on the auxiliary torus. The coupling
uses unconditional laws, without restricting to successful histories
of the Gaussian evolution. We use the exact exposed law on the
reference torus.

\subsubsection{Spectral averaging before, during and after closures}

We need one density comparison for three uses. We remove a regularizer
in the screening estimate, compare two heights on the auxiliary square,
and close different sets of contacts on the reference torus.

For \eqref{ph:average} take $G_\xi,S_\xi$ as in \S\ref{step:SC1},
including any fixed additional probe columns in $U$. Probes are
unrestricted in this averaging estimate. The incident estimate
\eqref{eq:AC10} requires their support to avoid the tested cell,
including the boundary draws on $B$.

Assign independent
clocks and prospective shifts to all candidates, ignoring them on unmarked
cells. At the deterministic time and for the prescribed completion pattern
fix the exterior of the cell in question and its clocks. Leave its mark
unsampled. On each branch fix the shifts already used, integrating against
their law for that branch at the end. These shifts are independent of the
unshifted potential given the branch. Its probability must be included in
the integration over the potential.
The two subdensities on the unshifted coordinates satisfy
\begin{equation}\label{eq:jointdensity}
 0\le\varphi_M-p_{\rm mark} f_c\le\varphi_M,\qquad
 p_{\rm mark} f\le \exp\{-P+o(P)\}\varphi_M\le\varphi_M
\end{equation}
by \eqref{ph:density}. The bound is used before dividing by
any branch probability. For a site in the cell, integrate in its unshifted
coordinate $t$ first. The diagonal Schur complement is $(t-z)^{-1}$ with
$\Im z\ge\xi$ for $\xi>0$. Its parameter absorbs the already fixed translation and is
independent of $t$. The imaginary part integrates against the Gaussian
density $\rho_\lambda$ of variance $M^{-1}$ to at most $\pi\|\rho_\lambda\|_\infty\le C\sqrt M$ by the
Poisson integral. For fixed statuses and shifts the determinant at zero
regularization has a nonzero full diagonal monomial. The unshifted law
is absolutely continuous, so $G_\xi\to G_0$ almost surely and Fatou's
lemma gives the same bound at zero.
The other coordinates of the dominating cell density have integral one.
Summing the two branch contributions and then integrating the shifts
therefore gives the asserted bound. At a site in the streets only the
single Gaussian integral is needed. No event selecting a large
transmission is imposed in this calculation.
For the second estimate use $S_\delta-S_0=-2\delta U^\top G_\delta G_0U$,
$\|U^\top G_\delta\|\le\delta^{-1/2}$ and
$\|G_0U\|_{\rm HS}^2=\tr\Im G_0$.

\subsection{Insertion at a marked site}\label{sec:SI}
We add unit absorption near a tile boundary and compare the mean power it absorbs with the mean power absorbed at the candidate root before this addition. Both quantities can be estimated in terms of the same exterior source after projection onto the boundary directions coupled to the lattice. For the lower bound at the root, a nearest-neighbor path isolates a coefficient in Cramer's numerator that survives every boundary correction. Averaging over the marked cell then costs just one inverse power of the mean contact strength per candidate in \eqref{eq:SI1}, apart from a factor $e^{o(P)}$.

\subsubsection{Statement}\label{step:SI1}

Use a torus of side $L$ divisible by $P_*$ with
$\log L\le M^A$ for fixed $A>0$ and $L\ge1000L_{\rm c}$. Both
$L=L_*$ and $L=N$ satisfy these inequalities with $A=2$.
Translate the candidate grid to $(P_*\mathbb Z)^2$. Use the exposed
product of Lemma~\ref{ph:law} at a fixed observation time before
conditioning any total displacement. Deterministic probe dampings
in $[0,1]$ may be prescribed outside the candidate squares of radius
$10L_{\rm c}+1$. At a specified candidate $o$ let $a_o$ denote
its remaining physical strength, zero on the unmarked branch. Write
\[
q=\mathbf E a_o=p_{\rm mark}\,\mathbf E[a_o\mid o\text{ marked}]>0 .
\]

The statuses on a mark are independent of the branch variables. Conditional on them the already made displacement $d$ is independent of these variables and satisfies $\Pr(|d|\le1)\ge1/2$ by \eqref{eq:AC9}. All assertions include the initial choice $d=0$.

Let $\mathcal D$ be the square of max radius $80{L_{\rm c}}$ about $o$, with its four corners removed, $\mathcal B$ its exterior neighbor layer, and $\mathcal Z$ its four outer sides. No other candidate cell meets $\mathcal D\cup\mathcal B$, since
$80L_{\rm c}+1+10L_{\rm c}+1<P_*$. Let $X$ be a subset of the square of radius $60{L_{\rm c}}$ about $o$. For a fixed source column $U_j$ outside $\mathcal D\cup\mathcal B$, let $v$ solve the scattering equation at $E$ with all current absorptions and a regularizer $-i\delta I$, $0<\delta\le1$. Denote by $u$ the solution with the extra term $-i1_X$ and the same real variables. The source is fixed when conditioning on the exterior. Its norm is at most one. For $\delta=L^{-C_\delta}$ with any fixed $C_\delta>0$,
\begin{equation}
\boxed{\quad
       \mathbf E\|1_X u\|^2
       \le \frac{e^{o(P)}}q\,\mathbf E\, a_o |v_o|^2+L^{-100}.
       \quad}
\label{eq:SI1}\end{equation}

The expectation may be conditional on all data beyond $\mathcal D\cup\mathcal B$. The exponent $o(P)$ is uniform in the exterior, the source, the independent copy count, and the strengths. Its threshold may depend on all fixed choices in the sampling. We will apply this to a bond on a cut between squares of side $100{L_{\rm c}}$, with $X$ its endpoints and their other neighbors.

\subsubsection{A Gaussian boundary layer}\label{step:SI2}

Eliminating the exterior leaves $\mathcal T=T+[x_{\mathcal B}]$
and a source $k$ on $\mathcal B$. Here $T=T^\top$ includes all
fixed dampings, $-\Im T\succeq\delta I$, and the boundary coordinates
are independent Gaussians of variance $1/M$. Write $N_b$ for adjacency
from $\mathcal B$ to $\mathcal D$, $\Pi=(\ker N_b)^\perp$. Use
\eqref{eq:I16} on $\Pi$ and set
\[
 z=(\widehat T-iI)^{-1}\widehat k,\qquad
 \rho=\|z\|^2=\|\Pi(\mathcal T-i\Pi)^{-1}k\|^2 .
\]
Then $-\Im\widehat T\succeq\delta I$ and the singular values of
$N_b:\Pi\to\mathbb R^{\mathcal Z}$ lie in $[1,\sqrt3]$.
Fix the box exponent $B_0>3A+30$ in \S\ref{step:I5}. For the
retained union $\mathcal A$, \eqref{eq:I19} yields
\begin{equation}
\mathbf E_{\mathcal B}\left[\rho\,1_{\mathcal A}
                 1_{\{\|\widehat T^{-1}\|\le M^C\}}\right]
         \ge c_3\mathbf E_{\mathcal B}[\rho\,1_{\mathcal A}].
\label{eq:SI2}\end{equation}

\subsubsection{Upper comparison under unit damping}\label{step:SI3}
The upper comparison uses the normalization of the exterior
source and the unit absorption estimate of
\cite[Proposition~6.2]{OpenAI}. For the treatment of unbounded
site potentials see also \cite[\S4.2]{Barez}. Here we need the
cost under the cell law to be $e^{o(P)}$.

Fix the boundary values. On $\mathcal D\oplus \Pi$ write
\[
\mathcal K=\begin{pmatrix}
       H_{\mathcal D}-E-iD_{\mathcal D}-i1_X&N_b\\
       N_b^\top &\widehat T
    \end{pmatrix}^{-1},
\]
where $D_{\mathcal D}$ includes the regularizer and current absorptions. The solution equals
\[
\mathcal K(0,\widehat k)=(0,z)-\mathcal K(N_b z,iz).
\]

The identity $\Im \mathcal K=\mathcal K^*(-\Im \mathcal K^{-1})\mathcal K$ controls $\|\mathcal K_{X,\mathcal D}\|_{\rm HS}^2$ by $\operatorname{Tr}_{\mathcal D}\Im \mathcal K$. To control $\mathcal K_{X,\Pi}$, apply the $\mathcal Z$ rows to each column of $\mathcal K$ issued from $X$. The right hand side is zero there, so the lower singular value of $N_b$ and symmetry give
\[
\|\mathcal K_{X,\Pi}\|_{\rm HS}\le C(1+\max_{\mathcal Z}|x_i|)
                              \|\mathcal K_{X,\mathcal D}\|_{\rm HS}.
\]

Thus $\|1_Xu\|^2\le C\rho(1+\max_{\mathcal Z}|x_i|)^2\operatorname{Tr}_{\mathcal D}\Im \mathcal K$.

Average over $\mathcal D$ with the boundary and exterior fixed,
including the mark probability as in the proof of \eqref{ph:average}.
On each branch fix the clocks and used shifts. By \eqref{eq:jointdensity}
the subdensity in the unshifted coordinates is bounded by the Gaussian
product. The root translation leaves $\mathcal Z$ unchanged.
Bound $(1+\max_{\mathcal Z}|x_i|)^2$ by $2(1+\sum_{\mathcal Z}x_i^2)$.
For each diagonal term of the trace, integrate its own variable first.
The scalar Schur complement gives the Poisson integral from
the proof of \eqref{ph:average}, with density $\rho_\lambda(t)$ or
$t^2\rho_\lambda(t)$, both bounded by $C\sqrt M$. All remaining
squares have Gaussian mean $1/M$. Summing and restoring the shifts
gives
\begin{equation}
\mathbf E_{\mathcal D}\|1_X u\|^2
 \le C|\mathcal D|\sqrt M(1+|\mathcal Z|/M)\rho
 \le e^{o(P)}\rho.
\label{eq:SI3}\end{equation}

\subsubsection{A coefficient visible from the center}\label{step:SI4}

Keep the good boundary event of \eqref{eq:SI2}. Condition on a mark and its statuses and on a displacement $|d|\le1$. For the solution $v$, eliminate $\Pi$ to leave on $\mathcal D$ the equation
\[
(A+[x])v_{\mathcal D}=b,\qquad
       b=-N_b\widehat T^{-1}\widehat k.
\]

Here $A$ includes all the dissipative terms and the correction $-N_b\widehat T^{-1}N_b^\top$ on $\mathcal Z$. We have $\|A\|\le M^C$ and
\[
\sqrt\rho\le 2\|\widehat T^{-1}\widehat k\|\le 2\|b\|.
\]

The first inequality follows by writing $z=(I+i(\widehat T-iI)^{-1})\widehat T^{-1}\widehat k$. Choose $j\in\mathcal Z$ maximizing $|b_j|$. The case $\rho=0$ is immediate. Take an induced nearest-neighbor path from the center to $j$ with every vertex except $j$ off $\mathcal Z$. Such a path exists because the corners were deleted. For example move first in the tangential direction to the coordinate of $j$, then in the normal direction to $j$.

Let $P_o(x)$ be the Cramer numerator for $v_o$. In this multiaffine polynomial, the coefficient of the monomial on all sites off the path and no sites on it is exactly $\pm b_j$. Indeed selecting those diagonal entries deletes their rows and columns. The remaining numerator is that for a tridiagonal path, with source only at the last site. The endpoint cofactor is the product of the path hoppings up to sign. None of the boundary correction can change it.

Write $m=|\mathcal D|=O(L_{\rm c}^2)$. Conditional also on the common
shifts and boundary uniforms of \S\ref{step:AC2}, center the remaining
bumps at zero in their sampling coordinates. In physical coordinates
take a cube of side $\exp(-C'L_{\rm c}^{.1})$ around the resulting
potential, including the fixed displacement at the root and centered
at zero on the independent Gaussian sites. For large fixed $C'$ this
keeps every bump in the middle half of its support. Indeed all inverse
widths are at most $\exp(CL_{\rm c}^{.1})$ by \eqref{ph:cost}, the
corner change of basis has bounded inverse, and the derivative of the
calibrated root in the nonroot variables is polynomially bounded by
\eqref{eq:AC1} and the inverse identity. On this cube the conditional
law dominates uniform probability times
$\exp(-O(m(\log M+L_{\rm c}^{.1})))=e^{-o(P)}$ by the bump
lower bounds, the constant corner Jacobians and the Gaussian density
near zero.

On an interval centered at a bounded real value with this side, the $2\times2$ Gram matrix of $1,x$ for the uniform probability has least eigenvalue at least $\exp(-C''{L_{\rm c}}^{.1})$ by its determinant. Tensoring gives a lower bound $\exp(-C''m {L_{\rm c}}^{.1})$ on the squared norm per squared coefficient of every multiaffine polynomial. On the same cube $|\det(A+[x])|\le M^{Cm}$. It follows that
\[
\mathbf E_{\mathcal D}\big[|v_o|^2\mid
            \text{mark, statuses},d\big]\ge e^{-o(P)}\rho
            \qquad (|d|\le1).
\]

Multiply by the strength and average the statuses and displacements.
The event $|d|\le1$ has conditional probability at least $1/2$ at
each status, giving a factor at least $q/2$ with the mark included.
Use \eqref{eq:SI2} to retain a fixed fraction of the mean of $\rho$
on $\mathcal A$ and compare with \eqref{eq:SI3}. Off $\mathcal A$,
$\|u\|\le\delta^{-1}$, so the left side of \eqref{eq:SI1} costs
at most $\delta^{-2}\Pr(\mathcal A^c)\le L^{-100}$ there by
\S\ref{step:I5}. This proves \eqref{eq:SI1}, with $100$ replaceable
by any fixed exponent.

\subsection{Screening by a two-site current}\label{sec:SS}
For a cut enclosing the source tile, the net outward current equals the power absorbed beyond the cut. For each crossing bond we average over its two endpoints and their six other neighbors, using the unit hopping on the bond to control the contribution from small transmission amplitudes. The comparison in \eqref{eq:SI1} then bounds the mean current across the cut in terms of the mean absorption in the boundary layer. Iteration over successive cuts gives the spatial tail in \eqref{eq:SS7} and the initial fourth moment needed to transfer the mean energy from the auxiliary torus to the host.

\subsubsection{A two-phase inequality}\label{step:SS1}
In \cite[\S8]{OpenAI} a local observation estimate and exponential
conjugation give screening at each fixed stage. To control the
dependence on the mean contact strength, we estimate the current
across each bond by averaging over eight sites.

Let \(S=\begin{pmatrix}a&b\\b&d\end{pmatrix}\) be complex symmetric with
\(\Delta=I-S^*S\succeq\vartheta I\), \(0<\vartheta\le1/2\), and put \(\mathfrak l=1+\log(1/\vartheta)\).
For independent uniform phases \(z,w\), set \(\mathcal U=\operatorname{diag}(z,w)\). For any fixed \(u\in\mathbb C^2\), put
\[
r=(I-S\mathcal U)^{-1}u,\qquad v=(I-\mathcal U)r .
\]

We claim
\begin{equation}
\mathbf E_{z,w}|\Im(\overline{v_1}v_2)|
 \le C\|u\|^2\min\big\{\vartheta^{-2},\,\mathfrak l^2/|b|\big\}.
\label{eq:SS1}\end{equation}

The first bound follows from \(1-\|S\|\ge\vartheta/2\). For the second take \(b\ne0\), \(\|u\|=1\). Condition on \(w\), and write
\[
D=|1-dw|,\quad t=\frac b{1-dw},\quad
 h=\frac{u_2}{1-dw},\quad g=u_1+wt u_2,\quad A=a+bwt .
\]

Then
\[
r_1=\frac{g}{1-Az},\qquad r_2=h+tzr_1,\qquad
 S\binom{1}{wt}=\binom A t,\qquad
 1-|A|^2=\left\langle \binom{1}{wt},\Delta\binom{1}{wt}\right\rangle
       \ge\vartheta .
\]

We have \(\mathbf E_z|1-Az|^{-1}\le C\mathfrak l\) and \(\mathbf E_z|1-Az|^{-2}=(1-|A|^2)^{-1}\). The first follows by integrating the reciprocal of \(1-|A|+|\theta|\) up to constants after centering the angle, and the second by the geometric series. In the term proportional to \(|r_1|^2\) the coefficient before taking the imaginary part is \((z-1)(1-w)t\). Substitute \(z-1=(\bar A-1)+(z-\bar A)\) and use \(|z-\bar A|=|1-Az|\). Thus
\begin{equation}
\mathbf E_z |\Im(\overline{v_1}v_2)|
 \le C\mathfrak l\big(|h g|+|t|\,|g|^2\big)+ |g|^2\,H(w),
 \qquad H(w)=\frac{|\Im((\bar A-1)(1-w)t)|}{1-|A|^2}.
\label{eq:SS2}\end{equation}

The cancellation in \(H\) is essential. Write \(e=\Delta_{21}+\Delta_{22}wt\). The second row of the defect equation gives \(e=wt-\bar b A-\bar d t\), so
\[
(\bar A-1)(1-w)t
    =(1-w)(\bar w\bar t-t)-\frac{1-w}{1-dw}\bar e .
\]

The first term is real. Cauchy--Schwarz for \(\Delta\) gives
\(|e|^2\le\Delta_{22}(1-|A|^2)\). Hence, with \(c=\Delta_{21}/\Delta_{22}\),
\begin{equation}
H(w)\le C\min\left\{\vartheta^{-2},\frac1{|c(1-dw)+bw|}\right\}.
\label{eq:SS3}\end{equation}

Indeed the second bound follows from \(2\Delta_{22}/(D|e|)\) and the first from the original expression and \(D\ge\vartheta/2\). A zero denominator in a reciprocal bound is interpreted as \(+\infty\).

For the remaining averages let \(\gamma=1-|d|\ge(\vartheta+|b|^2)/2\). Split into dyadic bands \(s\le D<2s\), starting at \(s=\gamma\). The measure of each band is at most \(Cs\), since for \(|d|\ge1/2\) the chord distance controls the angle, and otherwise \(s\ge1/2\). Thus \(\int D^{-1}\le C\mathfrak l\) and \(\int D^{-j}\le C_j\gamma^{1-j}\) for \(j=2,3\). Since \(|g|\le1+|b|/D\), the integral of \(|hg|+|t|\,|g|^2\) is at most
\[
C\big(\mathfrak l+|b|/\gamma+|b|^3/\gamma^2\big)
 \le C\mathfrak l/|b| .
\]

On a band with \(|c|\le |b|/(4s)\), the second denominator of \eqref{eq:SS3} is at least \(|b|/2\). On any other band the larger coefficient of the linear polynomial \(c+(b-cd)w\) has modulus at least \(|b|/(4s)\). In general, for a linear polynomial of largest coefficient \(m>0\), the measure where its modulus is below \(v\) is at most \(C\min(1,v/m)\). Indeed, for \(v<m/2\) the two coefficients must be comparable for the set to be nonempty, and the chord distance between any two points of this set is at most \(4v/m\). Integrating this bound for the reciprocal truncated at \(\vartheta^{-2}\) gives
\[
\int_{s\le D<2s}H(w)\,dw_{\rm Haar}\le C\mathfrak l\, s/|b|.
\]

Here one may use \(|b|/(4s)\le C/\vartheta\) as the lower bound for \(m\) in the distribution estimate. Multiplying by \(2(1+|b|^2/s^2)\) and summing costs at most \(C\mathfrak l/|b|\), since \(\sum_s s=O(1)\) and \(|b|^2\sum_s s^{-1}=O(1)\). This proves \eqref{eq:SS1}.

\subsubsection{The six neighboring diagonals}\label{step:SS2}

The loss \(1/|b|\) in \eqref{eq:SS1} cannot simply be dropped. To integrate it we use the following elementary estimate. If a complex polynomial \(P\) in six real variables is affine in each separately and at least one coefficient has modulus at least a fixed \(c_*>0\), then for independent \(\xi_i\sim N(0,M^{-1})\), \(M\ge1\), \(H\ge 2\),
\begin{equation}
\mathbf E_\xi (1+\|\xi\|)^9\min(H,|P(\xi)|^{-1})
 \le C(c_*) M^3(1+\log H)^6 .
\label{eq:SS4}\end{equation}

Indeed let \(\theta=1-(1+\log H)^{-1}\). The truncated reciprocal is at most \(e|P|^{-\theta}\). Dominate the joint weighted Gaussian density by \(CM^3\prod_j (1+|\xi_j|)^9e^{-\xi_j^2/2}\). For complex coefficients \(\alpha,\beta\) we have
\[
\int (1+|x|)^9e^{-x^2/2}|\alpha+\beta x|^{-\theta}\,dx
 \le \frac{C}{1-\theta}\max(|\alpha|,|\beta|)^{-\theta}.
\]

When \(|\alpha|\le2|\beta|\), use the real part of the possible pole and integrate \(|x-x_0|^{-\theta}\) on a unit neighborhood. Otherwise \(|x|\le|\alpha|/(2|\beta|)\) is immediate, and on the complement the Gaussian tail absorbs \((|\alpha|/|\beta|)^\theta\) before the same pole estimate. The constant case is direct. In each integration keep the constant or the linear coefficient containing the chosen monomial of \(P\). Iteration proves \eqref{eq:SS4}.

Let \(P_2=\{x,y\}\) be the endpoints of one lattice bond and \(Z\) the other six neighbors of these endpoints. We work on a torus large enough that these eight sites are distinct. Suppose that, conditional on the exterior, their real potentials are independent \(N(0,M^{-1})\). There is no source on these sites. Damping in \([0,1]\) at each of them may be prescribed. Include the additional regularizer \(-i\delta I\) throughout the system, \(0<\delta\le1\). Let \(v\) be the response to a fixed exterior source and \(\tilde u\) the response to the same source with \textbf{additional} unit absorption at all eight sites. Then conditionally on the exterior,
\begin{equation}
\boxed{\quad
 \mathbf E_{P_2\cup Z}|\Im(\bar v_xv_y)|
 \le CM^4(1+\log(1/\delta))^8\,
               \mathbf E_{P_2\cup Z}\|\tilde u_{P_2\cup Z}\|^2 .
 \quad}
\label{eq:SS5}\end{equation}

The bound is uniform over arbitrary symmetric passive exterior data and source.

To prove it, eliminate the exterior. As every neighbor of the pair is retained, the resulting matrix and source have the form
\[
\begin{pmatrix} A_0+[X]&J_2^\top\\ J_2&T+[\xi]\end{pmatrix},
 \qquad \binom0k ,
\]
where \(X\) consists of the two pair potentials and \(\xi\) of the other six. Here \(J_2=(u_1',u_2')\) is the incidence matrix, whose columns have squared norms three. The symmetric pair block \(A_0\) has off-diagonal entry one, bounded norm, and \(-\Im A_0\succeq\delta I\). The exterior block \(T=T^\top\) satisfies \(-\Im T\succeq\delta I\) by extending a test vector to solve the homogeneous eliminated rows. We require no upper bound on \(T,k\).

Keep \(\xi\) fixed and set
\[
\mathcal K=\begin{pmatrix}A_0-iI&J_2^\top\\ J_2&T+[\xi]\end{pmatrix},
 \quad F=(\mathcal K^{-1})_{P_2 P_2},\quad
 u=\left(\mathcal K^{-1}\binom0k\right)_{P_2},\quad S=I+2iF.
\]

Then \(I-S^*S=4(\Im F-F^*F)\succeq4\delta F^*F\). The Schur formula gives \(\|F^{-1}\|\le C/\delta\), so we may use \(\vartheta=c\delta^3\) in \eqref{eq:SS1}. In fact
\[
v_{P_2}=(I+F([X]+iI))^{-1}u
       =(I-\mathcal U)(I-S\mathcal U)^{-1}u,\qquad
 \mathcal U_{jj}=(X_j+i)/(X_j-i)
\]
with \(\mathcal U\) diagonal. The joint Gaussian density of \(X\) is bounded by \(CM\) times the product of two standard Cauchy densities. Under the latter measure the phases are independent uniform. Hence \eqref{eq:SS1} applies with \(b=2i F_{12}\), at cost \(CM\).

Set
\[
z=(T-iI)^{-1}k,\quad \rho=\|z\|^2,\quad
 D_0=\frac{\det \mathcal K}{\det(T-iI)},\quad
 P_0=\frac{\operatorname{cof}_{21} \mathcal K}{\det(T-iI)},\quad B=1+\|\xi\|.
\]

Multiplication on the left of \(\mathcal K\) by \(\operatorname{diag}(I,(T-iI)^{-1})\) gives a matrix of norm at most \(CB\) and determinant \(D_0\). Thus
\[
\|\mathcal K^{-1}\|\le \min(\delta^{-1}, C B^7/|D_0|).
\]

The trial vector \((0,z)^\top\) vanishes on the pair. Its residual in the equation with source \((0,k)^\top\) is \((J_2^\top z,([\xi]+iI)z)^\top\), of norm at most \(CB\sqrt\rho\). The Ward bound \(\|\mathbf{1}_{P_2} \mathcal K^{-1}\|^2\le\|\Im \mathcal K^{-1}\|\le\|\mathcal K^{-1}\|\) follows from the unit pair absorption. Therefore
\[
\|u\|^2\le CB^2\rho\min(\delta^{-1},CB^7/|D_0|),
 \qquad |b|=2|P_0|/|D_0|.
\]

This is where one power of the full determinant cancels. After integrating the pair we have at most
\[
CM(1+\log(1/\delta))^2 \rho\,B^9
                \min(C\delta^{-7}, |P_0|^{-1}).
\]

The numerator \(P_0\) is affine in each neighboring potential separately. At \(\xi_j=-8i\) for all \(j\), its modulus is
\[
\left|\frac{\det(T-8iI)}{\det(T-iI)}\right|
 \left|1-(u_1')^\top(T-8iI)^{-1}u_2'\right|\ge 1-3/8 .
\]

Indeed, the minor has top left entry one from the direct bond. Each lower-half-plane eigenvalue of \(T\) contributes a factor at least one to the determinant ratio, and \(\|(T-8iI)^{-1}\|\le1/8\). Consequently some coefficient of \(P_0\) has modulus at least \((5/8)9^{-6}\). Applying \eqref{eq:SS4} gives the bound in \eqref{eq:SS5} with \(\rho\) on the right.

Finally, the \(Z\) rows with the added unit absorption on all eight sites give
\[
z=\tilde u_Z+(T-iI)^{-1}([\xi]\tilde u_Z+J_2\tilde u_{P_2}).
\]

When \(\|\xi\|_\infty\le1\), of probability bounded below, the squared norm on the right is at most \(C\|\tilde u_{P_2\cup Z}\|^2\). This concludes \eqref{eq:SS5}.

\subsubsection{Geometry, laws and the mean strength}\label{step:SS3}

Use the torus, clock law and optional probes of \S\ref{step:SI1},
with $\log L\le M^{A_{\rm vol}}$ for fixed $A_{\rm vol}>0$ and
at most one probe per site.
Assign the tile $o+[-50L_{\rm c},50L_{\rm c}-1]^2$ to each
$o\in(P_*\mathbb Z)^2$. Aggregate the surviving copies at $o$ into
one column $\sqrt{a_o}e_o$, zero in the absence of a mark. The
physical strength $a_o$ equals $\sigma t_o$ on a mark, with
$t_o$ the relative strength of \S\ref{step:SC1}.
At deterministic time $s$ the binomial count gives
\[
 q=\mathbf E a_o=p_{\rm mark}\sigma(\tau+(1-\tau)e^{-s}).
\]
Take $G_\delta,S_\delta$ of \S\ref{step:SC1} with $\delta=L^{-300}$
and $v=G_\delta U_j$ for a fixed potential input $j$.

Consider a bond \(\{x,y\}\) between adjacent tiles. Take \(o\) to be the center of either incident tile at distance at least two in the \textbf{max} metric of the tile torus from the source tile. Then the input lies outside the square of radius \(80{L_{\rm c}}+1\) about \(o\). The pair and its six other neighbors form a set \(X\) of eight independent Gaussian sites contained within radius \(50{L_{\rm c}}+2\le60{L_{\rm c}}\) about \(o\) and outside every candidate square. The distance assumption excludes any dependence on the input. Conditional on their exterior the prescribed damping on \(X\) is deterministic. Apply \eqref{eq:SS5}, then integrate the exterior and apply \eqref{eq:SI1} with this \(X\). This yields
\begin{equation}
\mathbf E |\Im(\bar v_x v_y)|
 \le \frac{e^{o(P)}}q\,\mathbf E a_o |v_o|^2
        + CM^4(1+\log(1/\delta))^8 L^{-130}.
\label{eq:SS6}\end{equation}

Here we have used \eqref{eq:SI1} with error $L^{-130}$. Since
$M=O(L^5)$, the last term is at most $L^{-98}$. The factor polynomial
in $M,\log L$ in the first term costs $e^{o(P)}$ uniformly
over input labels, strengths, deterministic masks and copy counts.

\subsubsection{A cut estimate on the tile torus}\label{step:SS4}

Let \(d\) denote the physical max distance. There is a deterministic \(B_M\ge 1\), \(\log B_M=o(P)\), uniform as in \eqref{eq:SS6}, such that for every \(r\ge1\),
\begin{equation}
\boxed{\qquad
 \mathbf E\sum_{i:\,d(i,j)\ge r}|(S_\xi)_{ij}|^2
 \le C\exp(-c r q/B_M)+L^{-80},
 \qquad \xi\in\{0,\delta\}.
 \qquad}
\label{eq:SS7}\end{equation}

Distances between labels refer to their physical sites. The assertion concerns each potential input, without conditioning it to be present.

For the proof first take \(\xi=\delta\). Test the equation against \(v\) and take imaginary parts. The total absorption \(\delta\|v\|^2+\|U^\top v\|^2=\Im(U_j^\top v)\) is at most one since \(|U_j^\top v|\le\|U^\top v\|\). Write \(D_m\) for the union of tiles at max distance at least \(m\) from the input tile in the tile torus, and \(F(m)\) for the expectation of the total absorption restricted to \(D_m\). If \(m\ge2\), the restricted equation has no source in \(D_m\). Testing the rows there against \(\bar v_x\) gives
\[
F(m)=\mathbf E\sum_{x\in D_m,\ y\notin D_m:\,x\sim y}
                    \Im(\bar v_x v_y).
\]

All internal currents cancel by symmetry and the hopping is one. Every crossing uses a tile on the \(D_m\) side whose distance is exactly \(m\). Choose its center for \eqref{eq:SS6}. Each such tile has at most \(4P_*\) incident crossing bonds and there are at most \(2L^2\) bonds in total. Thus for some \(A_M=e^{o(P)}/q\ge 2\),
\[
F(m)\le A_M\{F(m)-F(m+1)\}+L^{-94}.
\]

This includes all cuts up to the largest tile distance. Iteration gives \(F(m)\le\exp(-(m-2)/A_M)+L^{-94}\), using \(F(2)\le1\). Physical distances on tiles of separation \(m\) are at most \(P_*(m+1)\). Off the source the outgoing power is four times the port absorption. This proves \eqref{eq:SS7} at \(\delta\), absorbing the factor \(P_*\) into \(B_M\). The same proof covers a wrap around the periodic boundary.

Finally \eqref{ph:average} gives
$\mathbf E\|S_\delta-S_0\|_{\rm HS}^2
 \le C\sqrt M L^{-298}=o(L^{-80})$.
The squared triangle inequality proves \eqref{eq:SS7} at zero
with a larger absolute prefactor.
\subsubsection{Fourth moment at the initial time}\label{step:SS5}

At time zero $q=p_{\rm mark}\sigma=e^{-2P}$ and $\log B_M=o(P)$.
Sum \eqref{eq:SS7} against increments of the fourth power up to
the diameter. Since $r_{ij}\le C d(i,j)$, this gives
\begin{equation}
 L^{-2}\mathbf E\sum_{ij}r_{ij}^4 |S_{ij}(0)|^2
 \le C (B_M/q)^4+C L^{-76}\le e^{8P+o(P)} .
 \label{eq:SV8}\end{equation}

Taking $L=N$ and $L=L_*$ proves \eqref{ph:fourth} on both tori
and completes the proof of Lemma~\ref{ph:law}.
\qed

\clearpage

\section{From the native field to the initial transmission energy}\label{ct:sec}

Fix a deterministic $E\in I_{\kappa/2}$ and take the transmission
choice in \eqref{sharp:volumes} and \eqref{sharp:reserve}. We introduce
the physical contacts before exhausting the Gaussian variance. At
that time $\beta\ell^2=K$ gives an initial energy bound of $O(K)$
per site. During the remaining Gaussian evolution we bound the
drift of the energy plus a mixed moment by a constant per site
per unit time, up to a stopping time.

Write $d_{\rm g}$ for graph distance and $X_x^{(L)}$ for the doubled
chords on side $L$. Thus $|X_x^{(L)}-X_y^{(L)}|\asymp d_{\rm g}(x,y)$.
Let $H_{\rm exp}$ be the real hopping matrix with the potential of
Lemma~\ref{ph:law} before any contacts close. With $D$ the physical
diagonal absorption at this time, set
\begin{equation}\label{ct:exposed}
 G^{\rm exp}_a=(H_{\rm exp}-E-\ii D-\ii a\Id)^{-1},\qquad
 S^{\rm exp}_a=\Id+2\ii\sqrt D\,G^{\rm exp}_a\sqrt D
 \qquad(a\ge0).
\end{equation}
Here $a$ is a uniform height. The matrix $S^{\rm exp}_0$ is the
aggregate scattering matrix at clock time zero. Put
$d_x(0)=\sum_y|X_y^{(N)}-X_x^{(N)}|^2|(S^{\rm exp}_0)_{yx}|^2$.

\begin{proposition}\label{ct:budget}
In the experiment of Lemma~\ref{ph:law} on the reference torus of
side $N=P_*\lceil e^{C_NK}/P_*\rceil$, let
$l_0=\lceil e^{C'_{\rm box}K}\rceil$ with $0<C'_{\rm box}<C_N$ fixed.
Then \eqref{intro:budget} holds for every fixed $A_0>0$, uniformly
in $E\in I_{\kappa/2}$ and the copy count. The constants
$C_{\rm in},C_{\rm box}$ are independent of $A_0$, the clock and
side multipliers, and $C'_{\rm box}$. The lower bound on $M$ may
depend on these parameters.
\end{proposition}

Throughout the proof the two tori use the same cell law, including
the calibration, the copy count $n_{\rm cp}$, the residual fraction
$\tau$ and the completed density $f_c$ for that splitting. The
candidate translates are fixed. We use the sampling in
Lemma~\ref{ph:law} on the auxiliary torus, \eqref{ph:average}
on both tori and \eqref{ph:fourth} on the reference torus.

\subsection{Two intervals of real evolution}

Use the translated time $t$ and the scaled native matrix
$H_t^0=Y(H_{t+\log Y}^{\rm nat}-E\Id)$ in \eqref{intro:units}.
Here $\beta_t=K^{-1}e^{-t}$, $K=\mathfrak m/Y$ and
$0<c_\kappa\le Y\le C_\kappa\Lambda$. Write $h=\beta/K=\ell^{-2}$
locally. With $r=e^{-P/\Lambda}$ and $\sigma=e^{-P}$ put
\begin{equation}\label{ct:times}
 i=\log\frac1{\mathfrak m Y(r+\eta_f)},\qquad
 T_{\rm g}=\log\frac1{\mathfrak m Y\eta_f},\qquad
 \beta_i=Y^2(r+\eta_f),\qquad \beta_{T_{\rm g}}=Y^2\eta_f .
\end{equation}
The variance of a physical native diagonal entry at $t$ is
$\mathfrak m^{-1}-\beta_t/Y^2$. Thus its variance at $i$ is
$M^{-1}-r$ and the independent increment up to $T_{\rm g}$ has
variance $r$.
In scaled units $\dd H_t^0=\sqrt{\beta_t}[\dd W_t]$ with standard
independent real Brownian coordinates. At $i$ sample the physical
shift $\Delta$ and $D$ according to Lemma~\ref{ph:law}, on every
history, using independent coins. Thus
$\|\Delta\|\le \sigma e^{-P+o(P)}$ and $0\le D\le\sigma\Id$.
On $[i,T_{\rm g}]$ put $H_t=H_t^0+Y\Delta$. The Brownian
increments after $i$ are independent of this enlarged history.

Let $j$ be the last return of Proposition~\ref{prop:sharp} for
transmission. The event there has probability at least $1-V_*^{-60}$
and is measurable through $j$. By \eqref{sharp:times} and
\eqref{ct:times}, for $p=1+\log V_*=128P+8\Lambda+O(1)$,
\[
 \log K=o(j),\quad j=o(i),\quad i\sim P/\Lambda=o(p),
 \quad T_{\rm g}\le p,\quad p/K=o(1).
\]
Moreover $\ell_{T_{\rm g}}/L_*=\sqrt{K/(Y^2\eta_f)}/L_*
\asymp M^{-7/2}Y^{-3/2}=o(1)$. Thus both $[j,i]$ and
$[i,T_{\rm g}]$ meet the size and time conditions of
Section~\ref{sc-A17-1} with $\mf=K$. The
\hyperref[flow:continue]{continuation theorem} starts from an arbitrary
real symmetric matrix satisfying its field estimates. Adding the same
fixed bulk energy to the matrix and the spectral parameter leaves
the inverse unchanged.

For each fixed real $|z|\le e^{P/8}$ we study on $[i,T_{\rm g}]$
the solution
\[
 \begin{gathered}
 G=(H_t+zYD-\beta[\nu])^{-1},\quad
 \nu=\diag G,\quad y=\Im\nu>0,\quad R=[\sqrt{\beta y}],\quad C=RGR,\\
 c_x=hy_x^2,\qquad \Phi_{xa}=C_{xa}/\sqrt{Kc_xc_a},\qquad
 \mathcal P_{xa}=c_a|\Phi_{xa}|^2,\qquad Q_{xa}=\beta G_{xa}^2 .
 \end{gathered}
\]
We use the counting norms $\|v\|_{b,c}=\|v/\sqrt c\|_{L^b(c)}$.
Subscripts on $R$ denote scalar weights
$R_{xa}=1+\rho_{xa}$, $R_{xU}=\min_{a\in U}R_{xa}$, with
$\rho_{xa}=d_{\rm g}(x,a)/\ell$. The change of metric costs a
fixed factor at each specified order since $d\le d_{\rm g}\le2d$.

For some $q_0<1$ and sufficiently large fixed integer $n$ we claim
\begin{equation}\label{ct:real}
\begin{gathered}
 \|Q\|\le q_0,\qquad \max_x(|\nu_x|+1/y_x)\le\eta_f^{-1/100},
 \qquad \max_x y_x(i)^{-1}\le2r^{-1/10},\\
 \sqrt h\,\|1_U\nu\|_{2,\#}\le C_0,\qquad
 \sup_x\sum_a c_aR_{xa}^{4n}|\Phi_{xa}|^4\le C_n,\\
 \|[R_{\cdot U}^{n}]S1_U\|_{4/3,c\to4,c}\le C_n
 \qquad (S=C,C^*).
\end{gathered}
\end{equation}
Here $\#$ denotes counting measure and $U$ runs through a product
grid of cells with sides comparable to $\ell$. Use a fixed grid
on each dyadic length interval and both grids at a change. Covering
by boundedly many comparable rectangles transfers the cell estimates
to these grids. Given a successful history through $i$ as specified
below, the conditional failure probability is at most $V_*^{-60}$
for each $z$.

\paragraph{From the return to the sampling time.}
Use the same scalar $m/Y$ in \eqref{eq-A17-17-632} on both
intervals. It has bounded modulus and imaginary part one. At $j$
the empirical error in \eqref{sharp:mass} is $o(1)$ since $p=o(K)$.
Thus any fixed entrance accuracy is available. The root, entry
bound, gap, form comparison and low moments $J_0,J_{60}$ in
\eqref{re:data}, together with \eqref{re:weighted} at a sufficiently
large order $n'\ge n+10$, give the other hypotheses of
Section~\ref{sc-A17-2}. In particular the logarithmic entry bound
is $O(1+j)$ and the future increments are independent of the
starting history.

Until the shift at $i$, $\nu$ denotes the native field.
Let $\varepsilon_1>0$ be a small fixed accuracy to be specified.
Conditionally on each such history, except for probability at most
$V_*^{-60}$, the continuation theorem on $[j,i]$ gives the gap,
form comparison, mass bounds, $J_0,J_{60},J_{2n'}$ and both weighted
estimates \eqref{eq-A17-17-633} at order $n'$ at time $i$. On every
square $U$ of side $d_U\ge\rho_0\ell_i$ it also gives
\[
 \|1_U(\nu(i)-m/Y)\|_{2,\#}\le\varepsilon_1 d_U .
\]
In particular, by \eqref{eq-A17-17-634},
\[
 \log\max_x(|\nu_x(i)|+1/y_x(i))\le
 C_*\big(1+j+\sqrt{(1+i)p/K}+(1+i)/\sqrt K\big)=o(i).
\]
The maximum is thus at most $r^{-1/10}$.

\paragraph{Transferring the estimates at $i$.}
The scaled shift $U_z=Y(\Delta+zD)$ has norm at most
$2Ye^{-7P/8}\le r^{100}$. We give the perturbation estimates
also for use at a later uniform regularization. Put $b=r$ or
$\eta_f$, let $c_\kappa^2 b\le\beta\le1$, and suppose the field
for an unperturbed real matrix $H$ has a fixed analytic gap and
$\max_x(|\nu_x|+1/y_x)\le b^{-1/10}$. For a complex diagonal
$U$ with $\|U\|\le b^{100}$ the perturbed root satisfies
\begin{equation}\label{ct:shift}
 \|\widehat\nu-\nu\|_\infty\lesssim b^{-5}\|U\|,\qquad
 \|\widehat G-G\|\lesssim b^{-9}\|U\|.
\end{equation}
Indeed $|Q|y=y$ for the entrywise modulus. The first $C_*\log V_*$
powers of $Q$ have row norm at most $\max y/\min y\le b^{-1/5}$.
Use $\sqrt{V_*}\|Q\|^l$ at power $l$ thereafter, with $C_*$ large
depending on the gap. Since $\log V_*=O(P)$ and $P b^{4/5}=o(1)$,
\[
 \|(\Id-Q)^{-1}\|_{\infty\to\infty}\le b^{-1},\qquad
 \|G\|\le(\beta\min y)^{-1}\le c_\kappa^{-2}b^{-11/10}\le b^{-2}.
\]
Put $G_U(v)=(H+U-\beta[v])^{-1}$ and $F_U(v)=v-\diag G_U(v)$.
On $\|v-\nu\|_\infty\le b^{30}$ resolvent subtraction gives
$\|G_U(v)-G\|=O(b^{26})$. Row Cauchy--Schwarz gives
\[
 \|F'_U(v)-(\Id-Q)\|_{\infty\to\infty}
 \le\beta\|G_U(v)-G\|(\|G_U(v)\|+\|G\|)=O(b^{24}).
\]
Since $\|F_U(\nu)\|_\infty\lesssim b^{-4}\|U\|$, the map
$v\mapsto v-(\Id-Q)^{-1}F_U(v)$ contracts this ball into itself.
Iteration from its center gives a measurable root with positive
imaginary parts. The displacement of the center gives the first
inequality in \eqref{ct:shift} and resolvent subtraction the second.
The gap persists by symmetry and the row bound on $\widehat Q-Q$.

Apply \eqref{ct:shift} at $i$ with $b=r$ and perturbation $U_z$.
Then $\widehat y/y,\widehat c/c$ are uniformly $1+o(1)$. On every
eligible square $U$ the empirical estimate becomes
\[
 \|1_U(\widehat\nu(i)-m/Y)\|_{2,\#}
 \le(\varepsilon_1+\|\widehat\nu(i)-\nu(i)\|_\infty)d_U
 \le(\varepsilon_1+o(1))d_U .
\]
Put $B'=U_z-\beta_i[\widehat\nu-\nu]$.
For every real $f$ we have
\[
 [f]\widehat C-\widehat C[f]
     =L([f]C-C[f])L^\top,\qquad
 L=\widehat R(\Id+GB')^{-1}R^{-1}=\Id+o(1).
\]
This follows by commuting through the diagonal $B'$ and using
\eqref{ct:shift} and $\|R\|\|R^{-1}\|\le r^{-1/10}$.
The squared Hilbert--Schmidt norm of the commutator divided by
$2K$ is the spatial energy, so the comparison is relative at
every frequency. In the grid form \eqref{eq-A17-17-631} the cell
variances change relatively by $o(1)$ by minimizing over constants.
The change in each weighted mean is at most $o(1)$ times the
square root of the old cell variance by the lower mass bound.
Bounded grid degree then transfers the form comparison.

To transfer the weighted bounds and later take harmonic measure,
put $A=\beta G$. For an arbitrary scalar weight $W$ we have
\begin{equation}\label{ct:fixednorm}
\begin{aligned}
 \|[W]C1_U\|_{4/3,c\to4,c}&=\|[W]A1_U\|_{4/3,h\to4,h},\\
 \|[W]Ae_x\|_{4,h}^4
  &=(\beta y_x)^2\sum_a c_a|W_a\Phi_{ax}|^4 .
\end{aligned}
\end{equation}
Both follow from $C=[\sqrt y]A[\sqrt y]$ and $c=hy^2$,
also for the perturbed root. A bound of the last type in
\eqref{ct:real} at order $n'$ gives block norms from $U$ to
$U'$ after conjugation by $W_o=[R_{\cdot o}^{\,b'}]$ of order
$O_*((1+\rho_{UU'})^{-n'+|b'|})$ for any site or cell $o$.
Indeed the ratio of the weights costs at most
$C_*(1+\rho_{UU'})^{|b'|}$, with $\rho_{UU'}$ the minimum
scaled distance between the cells. At $|b'|\le n'-3$, Schur summation
on cells gives a counting Hilbert bound and a global mixed bound.
This uses the cell embeddings $L^4\subset L^2\subset L^{4/3}$
for bounded upper masses and
$\ell^{4/3}\subset\ell^2\subset\ell^4$ on cell indices.

Apply this observation to $A$ with mass $h_i$ and $b'=n$,
using $h_i|U|\asymp1$.
Since $\|B'/\beta_i\|\lesssim r^{30}$, the Neumann series for
$\widehat A=(\Id+AB'/\beta_i)^{-1}A$ gives
$\|W_o(\widehat A-A)W_o^{-1}\|\lesssim r^{30}$.
Each passage from $4/3,h$ to counting $\ell^2$ or from there
to $4,h$ costs at most $h^{-1/4}$. As $h_i\ge c_\kappa^2 r/K\gg r^2$, the mixed
error with $o=U$ is $o(1)$ and the column error with $o=x$ is
$O_*(r^{30}h_i^{-1/4})=o(\sqrt{\beta_i y_x})$.
By \eqref{ct:fixednorm} and symmetry this transfers
\eqref{eq-A17-17-633} at order $n$ in both orientations and gives
the bound on $J_{2n}$ from $J_0+J_{2n'}$. With weights
$1,\rho_{\cdot x}^{30}\le R_{\cdot x}^n$ the same column error
shows that the increases in $J_0,J_{60}$ are $o(1)$.

\paragraph{The final real interval.}
Given success through $i$ and the coins, each fixed shifted start
has all the required estimates. In particular the initial reciprocal
is at most $2r^{-1/10}$ and the logarithmic entry bound is $O(1+i)$.
Apply the continuation theorem with a small fixed final accuracy
$\varepsilon_2$ and failure power $60$. By \eqref{eq-A17-17-634}
the logarithmic entry bound on $[i,T_{\rm g}]$ is
\[
 C_*\big(1+i+\sqrt{(1+T_{\rm g})p/K}+(1+T_{\rm g})/\sqrt K\big)
 =o(P).
\]
Enclose each current cell $U$ in an eligible square of side
$d_U\asymp\ell$. By \eqref{eq-A17-17-632},
\[
 \sqrt h\,\|1_U\nu\|_{2,\#}
 \le\sqrt h\,d_U(\varepsilon_2+|m/Y|)\le C_0 .
\]
The gap, $J_0+J_{2n}$ and \eqref{eq-A17-17-633} now give the
remaining assertions of \eqref{ct:real}.

Fix the gap, form, mass and $J_0,J_{60}$ constants in time order with
slack at the shift. They are independent of higher orders by
Section~\ref{sc-A17-2}. Choose $q_0<q<1$ and an even $k\ge12$
with $k/2>4(1-q)^{-2}+4$. Take the order $n\ge k+20$ for the second interval
and then $n'\ge n+10$ sufficiently large as in
Section~\ref{sc-A17-6}, requesting this last order in
Proposition~\ref{prop:sharp}. Once the operator constants have been
fixed, prescribe the accuracies backwards. Given $\varepsilon_2$,
take $\varepsilon_1$ smaller than half the admissible entrance
error for the second interval. The $o(1)$ shift error fits the
remaining margin. For this $\varepsilon_1$ the entrance error on
the first interval is small enough by \eqref{sharp:mass}. All the
required volume restrictions hold since $p/K\to0$.

\subsection{Continuation to the absorbing potential}

We need the bounds of \eqref{ct:real} along a single absorbing
trajectory, with a failure probability small compared with $L_*^{-2}$.
Choose the physical regularizer $\delta=\eta_f^{100(n+100)}$.
For $\Im z\le0$ and $i\le t\le T_{\rm g}$ consider
\[
 G(t,z)=(H_t+zYD-\ii Y\delta\Id-\beta_t[\nu(t,z)])^{-1},
 \qquad \nu(t,z)=\diag G(t,z).
\]
The diagonal map preserves the compact convex set
$\Im\nu_x\ge0$, $|\nu_x|\le(Y\delta)^{-1}$, hence has a fixed
point. For $B_z=Y(\delta\Id-(\Im z)D)$, resolvent subtraction
gives
\begin{equation}\label{ct:ward}
 \Im G=G^*(B_z+\beta[y])G=G(B_z+\beta[y])G^* .
\end{equation}
Thus $y_x>0$ and $\beta\sum_a |G_{xa}|^2 y_a/y_x<1$.
For two fixed points divide the equation for their difference
by $\sqrt{y_x\widetilde y_x}$. Each absolute row sum is bounded
by the geometric mean of the two preceding strict bounds. This
proves uniqueness. The same contraction gives invertibility of
$\Id-Q$, so the root is holomorphic for $\Im z<0$, continuous
at finite real parameters and smooth in the matrix entries.

For a successful real parameter, \eqref{ct:shift} applies at all
times with $b=\eta_f$ and $U=-\ii Y\delta\Id$, since
$\beta\ge Y^2\eta_f\ge c_\kappa^2\eta_f$. The changes of the inverse and field are
$O(\eta_f^{-9}Y\delta)$. In \eqref{ct:fixednorm},
$R_{ax}\le\eta_f^{-1}$ and $h\ge c_\kappa^2\eta_f/K\gg\eta_f^2$.
Hence the errors in
the weighted mixed norm and the $4,h$ column norm are bounded by
$C_*\eta_f^{-n-11}Y\delta$. Division by $\sqrt{\beta y_x}$
costs at most $\eta_f^{-2}$ and the relative change of this
normalization is $O(\eta_f^{-6}Y\delta)$. The resulting errors
are $o(\sqrt\delta)$. For the tests on $Q$, the cell norm
of $\nu$ and the individual entries the same conclusion follows
from \eqref{ct:shift} and \eqref{ct:real}. Allow small fixed
slack in all real tests, keeping the bound on $\|Q\|$ below $q$.

Impose also $\|H_i\|\le\eta_f^{-1}/2$ with cost $o(\eta_f^{60})$
by the unconditional Gaussian tail and the bound on the shift.
On these successful histories through $i$, the Brownian maximal
inequality and a union bound over $V_*$ sites give
$\sup_t\|H_t\|\le\eta_f^{-1}$ outside conditional probability
$\eta_f^{20}$. Use the unique regularized root to impose the
real tests at rational times and at grid endpoints, testing both
grids whenever the partition changes. Continuity
in the matrix and parameter gives joint measurability in the
sample and the real parameter. Continuity in time extends the
bounds to the full interval. By conditional Fubini for
$\dd\omega(z)=\dd z/(\pi(1+z^2))$, the expected measure of
failed points of $[-e^{P/8},e^{P/8}]$ is at most
$V_*^{-60}\le\eta_f^{40}$. Except with conditional probability
$\eta_f^{20}$ the failed measure is at most $\eta_f^{20}$.

The logarithms of the norms in \eqref{ct:real} are subharmonic in
the lower half-plane. The cell test uses the fixed counting norm
of the holomorphic vector $\sqrt h\,1_U\nu(t,z)$. For the
mixed bound use \eqref{ct:fixednorm} on fixed normed spaces,
and symmetry for the adjoint. For the fourth row test the logarithm is
\[
 4\log\|[R_{\cdot x}^n]\beta G e_x\|_{4,h}-2\log(\beta y_x).
\]
Use a norming functional at the evaluation point and positivity
and harmonicity of $y_x$. The same reasoning covers $Q$ and
the separate tests on $|\nu_x|$ and $1/y_x$. On the event controlling
$H_t$ every such logarithm is bounded above by
$C_n(1+P+\log(2+|z|))$. Indeed $\|G\|\le(Y\delta)^{-1}$,
$y_x\ge Y\delta/\|G^{-1}\|^2$ by \eqref{ct:ward}, and
$\|G^{-1}\|\le\eta_f^{-1}+Y(|z|\sigma+\delta)+\beta/(Y\delta)$.

Map the unit disk to this half-plane with $0$ mapped to $-\ii$
and $1$ to infinity. Truncate the logarithms below a fixed
level smaller than all the test thresholds. The subharmonic
mean inequality on concentric circles passes to the boundary by
dominated convergence, with majorant
$C_{n,\eta_f}(1+|\log|\theta||)$ near the angle $0$.
The boundary measure is $\omega$. The failed set and the real
tail together increase the upper bounds by at most
$C_n(1+P)(\eta_f^{20}+e^{-P/8})=o(1)$, uniformly in tests
and times. This yields \eqref{ct:real} at $-\ii$ with enlarged
fixed constants, $\|Q\|$ strictly below $q$, entries bounded by
$\eta_f^{-1/50}$ and initial reciprocal strictly below $r^{-1/5}$.
In particular $\sum_{x\in U}c_x\le h\|1_U\nu\|_{2,\#}^2\lesssim1$.

Stop the trajectory at $-\ii$ on first contact with further
enlarged bounds, using $q$ for the analytic ceiling and
$\eta_f^{-1/40}$ for the entries. At a grid change, failure of any
strict inequality on the newly admitted grid counts as contact,
even if equality is skipped. At that endpoint the old grid still
gives the stopped estimates by continuity. Admission at $i$ requires
success of the return and the first real interval, the bound on
$\|H_i\|$, all initial tests for the absorbing trajectory and
$1/y_x(i)<r^{-1/5}$ for every $x$. Set the stopping time equal
to $i$ on failed starts and cap it at $T_{\rm g}$. The regularized
root is adapted, so this is a stopping time in the enlarged
filtration. Let $\mathcal G$ denote start
success and no contact through the terminal time, including that
endpoint. We have proved
\begin{equation}\label{ct:prob}
 \PP(\mathcal G^c)\le 2V_*^{-60}+O(\eta_f^{20}).
\end{equation}
Only tests measurable through $i$ enter the initial indicator.
The harmonic measure argument estimates the probability of contact
and places no future restriction on the stochastic integrals.

\subsection{Two copies of the lattice and the drift of the field}

Suppress the argument $-\ii$ and put $B=Y(D+\delta\Id)$. At each
lattice point introduce one active site in $\mathcal A$, for the
remaining Gaussian variance, and one permanent site in $\mathcal B$,
for the fixed absorption. Define the symmetric matrix
\[
 \mathcal T=\begin{pmatrix}R\\ \sqrt B\end{pmatrix}G
 \begin{pmatrix}R&\sqrt B\end{pmatrix}
 =\begin{pmatrix}C&U^\top\\U&T_{BB}\end{pmatrix},\qquad
 U=\sqrt B\,G R,\qquad s_x^2=\beta y_x^2=Kc_x .
\]
Here $U$ denotes the off-diagonal block. Multiplying the physical
pencil by $Y$ multiplies the factors on either side of $G$ by
$\sqrt Y$ and the inverse by $Y^{-1}$, leaving the blocks
unchanged. By \eqref{ct:ward},
\begin{equation}\label{ct:full}
 \Im\mathcal T=\mathcal T^*\mathcal T=\mathcal T\mathcal T^*,
 \quad \|\mathcal T\|\le1,\quad
 \sum_{a\in\mathcal A\cup\mathcal B}|\mathcal T_{ax}|^2=s_x^2
 \quad(x\in\mathcal A).
\end{equation}
In particular the active transition $\mathcal P$ is sub-Markov.
Distances on the two copies refer to their lattice sites.

On the stopped interval $\sum_xc_x\lesssim hV_*$ and a scaled ball
of radius $b$ has mass $O((1+b)^2)$ by covering with cells.
Cauchy--Schwarz in the fourth row bound gives
$\sup_x\sum_a c_a R_{xa}^{k+8}|\Phi_{xa}|^2\lesssim1$.
The block summation following \eqref{ct:fixednorm} bounds the
global mixed norm of $C$ and the Hilbert norms of
$[\omega]C[\omega]^{-1}$ for $\omega=1,R_{\cdot o}^{\pm k/2}$.
For any active counting vector $b$ we have
\[
 \|(1_{\mathcal A}\mathcal T)^*b\|_2^2
    =\langle b,\Im C\,b\rangle\lesssim\|b\|_{4/3,c}^2 .
\]
By duality and \eqref{ct:full}, both
$1_{\mathcal A}\mathcal T$ and $1_{\mathcal A}\mathcal T^*$
have bounded $2\to4,c$ norms on unrestricted two-copy inputs.
All these estimates use only upper cell masses.

Write $\dd\nu/y=u+v\,\dd t$ with $u$ the martingale differential,
$Z_x=\dd W_x/s_x$, and use $\E_t$ on products of differentials
for conditional contraction per unit time. On fields define
$\mathcal Q_{xa}=c_a\Phi_{xa}^2$ and
$\mathcal S=(\Id-\mathcal Q)^{-1}$. Conjugation by $[\sqrt c]$
takes $\mathcal Q$ to $Q$, so
$\|\mathcal S\|_{L^2(c)\to L^2(c)}\le(1-q)^{-1}$.
The differential of the pencil is
\[
 \dd(G^{-1})=R[Z-u]R+R[\nu/y-v]R\,\dd t .
\]
It\^o's rule for inversion gives
\begin{equation}\label{ct:response}
\begin{aligned}
 \dd G&=-GR[\xi]RG+GR\mathcal V RG\,\dd t,
       &\xi&=Z-u=\mathcal S Z,\\
 \mathcal V&=[v]+\mathcal F,
       &\mathcal F_{xa}&=K^{-1}C_{xa}\mathcal H_{xa},\\
 v&=\mathcal S g,&g_x&=(C\mathcal F C)_{xx}/s_x^2 .
\end{aligned}
\end{equation}
Here $\mathcal H$ is the density kernel of $\mathcal S^2-\Id$
with respect to $c$. Indeed the diagonal martingale equation is
$u=-\mathcal Q(Z-u)$. The white covariance of $Z$ in $L^2(c)$
is $\Id/K$, so transpose symmetry in this measure gives
$\E_t(\xi_x\xi_a-Z_xZ_a)=\mathcal H_{xa}/K$ without conjugation.
In the quadratic term $\E_t([\xi]C[\xi])$, subtract
$\E_t([Z]C[Z])=[\nu/y]$. The subtracted term cancels the derivative
of $\beta$, since $C_{xx}/s_x^2=\nu_x/y_x$, and the difference
is $\mathcal F$. Taking the diagonal of the remaining drift gives
$v=\mathcal Qv+g$.

We will use the two estimates
\begin{equation}\label{ct:drift}
 \|v\|_\infty+\|[\omega]\mathcal V[\omega]^{-1}\|\lesssim K^{-1/2},
 \qquad \|v\|_{L^2(c)}\lesssim \sqrt{hV_*}/K .
\end{equation}
The Hilbert bound on $\mathcal S$ and the fourth row test imply
\[
 \E_t|u_x|^2\lesssim K^{-1},\qquad
 \E_t\left|\sum_a b_a\xi_a\right|^2
       \le(1-q)^{-2}\sum_a |b_a|^2/s_a^2 .
\]
Moreover $\mathcal H$ and $K\E_t(u_x z_a)$ for
$z=Z,u,\bar u$ have bounded $L^2(c)$ rows and columns.
Indeed the density $\Phi_{xa}^2$ of $\mathcal Q$ has these bounds,
and $\Id-\mathcal S=-\mathcal Q\mathcal S=-\mathcal S\mathcal Q$.
The three contracted kernels are the densities of
$\Id-\mathcal S$, $(\Id-\mathcal S)^2$ and
$(\Id-\mathcal S)(\Id-\mathcal S)^*$, respectively, since
$u=(\Id-\mathcal S)Z$. Multiplication on the appropriate side by
bounded operators preserves the row or column estimate. The same
argument applies to $\mathcal S^2-\Id$.

For $\mathcal F$ the weighted Schur bound with test vector
$\sqrt c$ is at most
$K^{-1/2}\sum_a c_aR_{xa}^{k/2}|\Phi_{xa}\mathcal H_{xa}|
\lesssim K^{-1/2}$ and likewise on columns. Thus
$\|g\|_\infty\le\|\mathcal F\|\lesssim K^{-1/2}$ by
\eqref{ct:full}. For $\mathcal Q^l$, $l\ge1$, the absolute row
integral inside scaled radius $l^2$ is $O(l^2q^{l-1})$ by the
row $L^2(c)$ bound and packing. Outside, the eighth moment of the
dominating sub-Markov walk is $O(l^8)$ by convexity, giving a
summable $O(l^{-8})$ tail. Thus $\mathcal S$ is bounded on
the supremum norm, proving the first estimate in \eqref{ct:drift}.

For the second estimate let $\|a\|_{L^2(c)}=1$ and
$C_{\rm f}=[\sqrt c]^{-1}C[\sqrt c]$. Since
$(C_{\rm f})_{bj}=\sqrt K\,c_j\Phi_{bj}$, the trace pairing is
\begin{align*}
 \sum_x c_x a_xg_x
 &=K^{-1}\Tr(C[a]C\mathcal F)\\
 &=K^{-1}\sum_{x,b}c_xc_b\mathcal H_{xb}\Phi_{xb}
                 \big(C_{\rm f}(a\Phi_{\cdot x})\big)_b .
\end{align*}
The estimate on $1_{\mathcal A}\mathcal T$ gives
$\|C_{\rm f}\|_{L^2(c)\to L^4(c)}\lesssim1$. H\"older in $b$
with exponents $2,4,4$ thus gives an absolute upper bound
$C_*K^{-1}\sum_x c_x\|a\Phi_{\cdot x}\|_{L^2(c)}$.
By symmetry and the sub-Markov bound,
\[
 \sum_x c_x\|a\Phi_{\cdot x}\|_{L^2(c)}^2
 =\sum_b c_b|a_b|^2\sum_x c_x|\Phi_{bx}|^2\le1 .
\]
Cauchy--Schwarz and the Hilbert bound on $\mathcal S$ now
give \eqref{ct:drift}. This additional factor $K^{-1/2}$ in
the averaged drift is needed for the energy estimate.

\subsection{The mixed moment and the sign of the energy drift}

We first obtain a negative drift at large values of the moment
with one permanent endpoint. Define
\[
 J=\frac{\sum_{b\in\mathcal B,\,x\in\mathcal A}
                  \rho_{bx}^k|U_{bx}|^2}{\beta V_*},
 \qquad
 H_x^2=1+s_x^{-2}\sum_{a\in\mathcal A\cup\mathcal B}
                      \rho_{ax}^k|\mathcal T_{ax}|^2 .
\]
Here $J$ denotes the mixed moment and $H_x\ge1$. At an admitted
start $y_x(i)>r^{1/5}$, and $e^{-P}+\delta=o(Yr^{6/5})$ since
$Y\ge c_\kappa>0$. Hence
\begin{equation}\label{ct:initial}
 B\le Y(e^{-P}+\delta)\Id\le Y^2 r^{6/5}\Id\le\beta_i[y(i)] .
\end{equation}
Consequently $U(i)=\sqrt B\,R(i)^{-1}C(i)$ and all four initial
blocks are obtained from $C(i)$ by diagonal contractions. The
active moment bound gives
$J(i)\lesssim1$. Throughout the stopped interval,
\begin{equation}\label{ct:joint}
 \sum_{x\in\mathcal A}s_x^2 H_x^2+
 \|(1+\rho)^{k/2}\circ U\|_{\HS}^2
 \lesssim\beta V_*(1+J)
\end{equation}
by the same moment bound and \eqref{ct:full}. The circle denotes
entrywise multiplication.

With $Z_1=-U[\xi]C$ the noise of $U$ is $Z_1+U[\Im u]/2$ and
its drift is
\[
 -U/2+U\mathcal V C+
 U[\Im v/2-\E_t(\Im u)^2/8]+\tfrac12\E_t(Z_1[\Im u]).
\]
Indeed $\dd R/R$ has noise $\Im u/2$ and drift
$-1/2+\Im v/2-\E_t(\Im u)^2/8$. Write $w_{bx}=\rho_{bx}^{k/2}$.
By the covariance estimate,
\begin{align*}
 \E_t\|w\circ Z_1\|_{\HS}^2
 &\le(1-q)^{-2}\sum_{b,a}|U_{ba}|^2 s_a^{-2}
                        \sum_x\rho_{bx}^k|C_{ax}|^2\\
 &\le2(1-q)^{-2}\beta V_*J+C_*\beta V_* .
\end{align*}
Here $\rho_{bx}^k\le2\rho_{ba}^k+C_k\rho_{ax}^k$ keeps the
coefficient of $J$ independent of $k$. We used
$\sum_x|C_{ax}|^2\le s_a^2$ for the first term, and
$\sum_x\rho_{ax}^k|C_{ax}|^2\lesssim s_a^2$,
$\|U\|_{\HS}^2\le\sum_a s_a^2\lesssim\beta V_*$ for the second.
In the pairing with $U\mathcal V C$
use the conjugations by $[R_{b\cdot}^{-k/2}]$ for each permanent
row. Equations~\eqref{ct:drift} and \eqref{ct:joint} bound this
pairing by $C_*K^{-1/2}\beta V_*(1+J)$. All extra drift and
noise terms apart from $-U/2$ obey the same bound in the drift
of the squared norm by Cauchy--Schwarz, using in particular
\[
 \|w\circ\E_t(Z_1[\Im u])\|_{\HS}^2
      \lesssim K^{-1}\E_t\|w\circ Z_1\|_{\HS}^2 .
\]
Differentiation of $\beta^{-1}$ cancels the contribution of $-U/2$,
while $\partial_t\rho^k=-(k/2)\rho^k$. Denoting drift by
$\mathfrak D$, we obtain
\begin{equation}\label{ct:moment}
 \mathfrak D J\le(-k/2+2(1-q)^{-2})J+C_*+
           C_*K^{-1/2}(1+J)\le-J+C_* .
\end{equation}

\paragraph{The negative square.}
For a real function $f$ that is one-Lipschitz for $d_{\rm g}$
and identical on the two copies set
\[
 \mathcal E=\tfrac12\sum_{a,b}|\mathcal T_{ab}|^2(f_a-f_b)^2,
 \qquad F_x=[f-f_x].
\]
We show that $\mathfrak D\mathcal E\lesssim V_*(1+J)$. For
a complex direction $z$ on the active sites write $D_z$ for
the real directional derivative at zero under
$G^{-1}\mapsto G^{-1}-R[z]R$ and
$R\mapsto R[\sqrt{1+\Im z}]$, holding $B$ fixed. This preserves
the optical identity in \eqref{ct:full}. Extend $z$ by zero on
the permanent sites. Differentiating
$\mathcal E=\Tr([f]^2\Im\mathcal T-[f]\mathcal T[f]\mathcal T^*)$
and subtracting $f_x$ at each insertion by shift invariance gives
\begin{equation}\label{ct:variation}
\begin{aligned}
 D_z\mathcal T&=\mathcal T[z]\mathcal T+
 \tfrac12([\Im z]\mathcal T+\mathcal T[\Im z]),\\
 D_z\mathcal E
 &=\sum_{x\in\mathcal A}\Im\big(z_x(\mathcal T F_x^2\mathcal T)_{xx}\big)\\
 &\quad -2\sum_{x\in\mathcal A}\Re\big(z_x
                (\mathcal T F_x\mathcal T^*F_x\mathcal T)_{xx}\big).
\end{aligned}
\end{equation}
The exterior derivatives at $x$ vanish in the centered trace.
In these coordinates the increment is $-Z+u+(v-\nu/y)\,\dd t$,
whose imaginary part is the relative increment of $R^2$.
For $-Z-(\nu/y)\,\dd t$, the internal drift cancels the bare
square as in \eqref{ct:response}. The matrix noise is
$-\mathcal T[Z]\mathcal T$ and the remaining drift is
\[
 D_{-\nu/y}\mathcal T+\tfrac12\E_t D_Z^2\mathcal T
 =-\tfrac12(1_{\mathcal A}\mathcal T+\mathcal T1_{\mathcal A}).
\]
For a fixed active site $x$ put $p_j=|\mathcal T_{jx}|^2$.
The corresponding energy contribution is
\[
 -\sum_j p_j(f_j-f_x)^2+
 \frac1{2s_x^2}\sum_{j,l}p_jp_l(f_j-f_l)^2
 =-\frac1{s_x^2}\left(\sum_jp_j(f_j-f_x)\right)^2 .
\]
The identity uses the full sum $\sum_jp_j=s_x^2$. Expanding the
It\^o differential leaves the terms
\[
 D_v\mathcal E+\E_t\big(-D_ZD_u\mathcal E+\tfrac12 D_u^2\mathcal E\big).
\]

\paragraph{Estimates of the variations.}
Since $\rho^4\le1+\rho^k$, Cauchy--Schwarz gives
\[
 \|F_x\mathcal T e_x\|_2\lesssim\ell s_xH_x^{1/2},\qquad
 \|F_x^2\mathcal T e_x\|_2\lesssim\ell^2 s_xH_x .
\]
By \eqref{ct:variation}, \eqref{ct:drift} and \eqref{ct:joint},
\[
 \begin{aligned}
 |D_v\mathcal E|&\lesssim\ell^2\sum_x|v_x|s_x^2H_x\\
 &\lesssim\ell^2K\|v\|_{L^2(c)}
        \left(\sum_xc_xH_x^2\right)^{1/2}
      \lesssim V_*\sqrt{1+J},
 \end{aligned}
\]
using $\ell^2h=1$. We give the bounds for the second variations
to track the other occurrence of $K^{-1}$. At a displacement
$b z'$ the direction in \eqref{ct:variation} is $z/(1+b\Im z')$
in the new coordinates. Thus one differentiates the matrix factors
and adds $D_{-z\Im z'}\mathcal E$. For $z'=Z$ this correction and
the exterior normalizations vanish. In the $u,u$ contraction their
coefficients are bounded by $C_*/K$ since
$|\E_t(u_x\Im u_a)|\lesssim K^{-1}$. Such multipliers commute
with the adjacent $F_x$. Splitting $F_x^2$ between the two
factors and using the middle contraction in the three-factor term
bounds their total by $C_*K^{-1}\ell^2\sum_xs_x^2H_x^2$.

The remaining insertions of $\mathcal T[z']\mathcal T$ or its
adjoint have a contracted coefficient $L_{xa}/K$ from the
covariances with $u_x$. The $L^2(c)$ row and column bounds give
\begin{equation}\label{ct:pair}
 \left|\sum_a L_{xa}b_a d_a\right|
       \lesssim\|b\|_{4,c}\|d\|_{4,c}
\end{equation}
by H\"older with exponents $2,4,4$, since
$\|b\|_{4,c}^4=\sum_a|b_a|^4/c_a$. This holds also on restricted
sets and with the indices interchanged. In the two-factor term pair
$Ce_x$ with $1_{\mathcal A}\mathcal T F_x^2\mathcal T e_x$.
Their fourth norms are $O_*(s_x)$ and $O_*(\ell^2 s_xH_x)$
by the row test and the unrestricted $2\to4,c$ bound. For a
middle insertion in the three-factor term both fourth norms
are $O_*(\ell s_xH_x)$.

For the two outer insertions we bound, up to conjugation,
\[
 \sum_{x,a\in\mathcal A} L_{xa}C_{xa}
              (\mathcal T F_x\mathcal T^* F_x\mathcal T)_{ax}.
\]
Group $x$ in cells $I$ with a representative $o$. Expand
$F_x=[f-f_o]+(f_o-f_x)\Id$, absorbing the bounded coefficients
$(f_o-f_x)/\ell$ into $L$. The two multipliers $E_1,E_2$ now
equal $[f-f_o]$ or $\ell\Id$ and are independent of $x\in I$.
Write a subscript $j$ for restriction to
$2^j\le R_{bo}<2^{j+1}$ on both copies. For either multiplier,
\[
 \|E_{l,\le j}\|\lesssim\ell 2^j,\qquad
 \|E_{l,j}\mathcal T e_a\|_2
    \lesssim \ell 2^{-3j}R_{ao}^4s_aH_a \quad(a\in\mathcal A).
\]
Indeed the shell indicator is at most
$2^{-4j}R_{ba}^4R_{ao}^4$ since $R_{bo}\le R_{ba}R_{ao}$, and
$\|[R_{\cdot a}^4]\mathcal T e_a\|_2\lesssim s_aH_a$ for $k\ge8$.
Split the middle product into
$E_{1,\le j}\mathcal T^*E_{2,j}+E_{1,j}\mathcal T^*E_{2,<j}$
summed over $j\ge0$. For the first part fix $x$ and sum over $a$
by \eqref{ct:pair}. Since $R_{xo}=O(1)$, the unrestricted
$2\to4,c$ estimate gives a cost
$O_*(\ell^2 2^{-2j}s_x^2H_x)$. For the second transpose the
product and sum over $x\in I$ at fixed $a$. Now
$\|1_I Ce_a\|_{4,c}\lesssim R_{ao}^{-n}s_a$ by the fourth row
bound, so the cost is $O_*(\ell^2 2^{-2j}R_{ao}^{4-n}s_a^2H_a)$.
This is summable in $j,I$ by planar packing since $n>6$.
Restoring $K^{-1}$, all second variations together are bounded by
$C_*K^{-1}\ell^2\sum_xs_x^2H_x^2$. Thus \eqref{ct:joint} and
$\ell^2\beta=K$ give the desired drift bound.

\paragraph{Stopping.}
The four contractions in \eqref{ct:initial} give
$\mathcal E(i)\lesssim\ell_i^2\beta_i V_*=K V_*$ by the active
second moment. For a sufficiently large fixed $A$,
\[
 \mathfrak D(\mathcal E+A V_*J)\le C_*V_*
\]
by \eqref{ct:moment}. Integrate up to the joint stop with the
indicator of an admitted start, measurable through $i$. The
regularization and the stopped field and Jacobian bounds give
integrability at fixed size. After taking expectation drop the
nonnegative stopped energy on failures and the final moment.
We obtain
\begin{equation}\label{ct:energy}
 V_*^{-1}\E[\ind_{\mathcal G}\mathcal E(T_{\rm g})]
    \lesssim K+1+T_{\rm g}-i\lesssim K ,
\end{equation}
since $P=o(K)$. Apply \eqref{ct:energy} to the four coordinates of
$X_x^{(L_*)}/2$, each one-Lipschitz. As $YD\le B$, the permanent
block controls the off-diagonal entries of
\[
 S_{\rm g}=\Id+2\ii\sqrt{YD}\,G(T_{\rm g},-\ii)\sqrt{YD}.
\]
The matrix $S_{\rm g}$ is contractive even on failure by
\eqref{ct:ward}. Thus the omitted cost per site is at most
$C_*L_*^2\PP(\mathcal G^c)=o(1)$ by \eqref{ct:prob}. We conclude
\begin{equation}\label{ct:aux}
 V_*^{-1}\E\sum_{x,y}|X_x^{(L_*)}-X_y^{(L_*)}|^2
                         |(S_{\rm g})_{yx}|^2\lesssim K .
\end{equation}

\subsection{Comparison with the exposed law and the box estimate}

We finish the proof of Proposition~\ref{ct:budget} in physical
units. First transfer \eqref{ct:aux} at distances up to
$r_0=\eta_f^{-1/12}$ to the exposed auxiliary torus at uniform
height $a=\sqrt{\eta_f}$ in \eqref{ct:exposed}.
Couple the terminal potential and marks
to the exposed law by Lemma~\ref{ph:law}. The coupling is taken
under the unconditional law, extending the joint sample by the
conditional distribution of the exposed variables given the
terminal pair. Its mismatch probability is at most
$V_*e^{-10000P}$. On coincidence and $\mathcal G$, write
$G_{\rm g}^{\rm ph}=Y G(T_{\rm g},-\ii)$ and
$\nu^{\rm ph}=Y\nu(T_{\rm g},-\ii)$. Since
$\beta_{T_{\rm g}}=Y^2\eta_f$,
\[
 G_{\rm g}^{\rm ph}-G_0^{\rm exp}
    =G_{\rm g}^{\rm ph}(\eta_f[\nu^{\rm ph}]+\ii\delta\Id)G_0^{\rm exp}.
\]
By the entry stop and $Y+Y^{-1}\lesssim_\kappa\Lambda$,
\[
 |\nu_x^{\rm ph}|+1/\Im\nu_x^{\rm ph}
 \le (Y+Y^{-1})\eta_f^{-1/40}\le\eta_f^{-1/30}.
\]
Thus $-\Im (G_{\rm g}^{\rm ph})^{-1}\ge\eta_f^{1+1/30}\Id$.
By \eqref{ct:ward},
\[
 \|\sqrt D\,G_{\rm g}^{\rm ph}\|^2\le\eta_f^{-1-1/30},\qquad
 \|\eta_f[\nu^{\rm ph}]+\ii\delta\Id\|\le2\eta_f^{1-1/30}.
\]
Thus $\|S_{\rm g}-S_0^{\rm exp}\|_{\HS}^2$ is bounded on this
event by $16\eta_f^{9/10}\|G_0^{\rm exp}\sqrt D\|_{\HS}^2$.
Drop the indicator on this upper bound and use
\eqref{ph:average} to get
$\E\|G_0^{\rm exp}\sqrt D\|_{\HS}^2
=\E\Tr\Im G_0^{\rm exp}\lesssim V_*\sqrt M$.
Both matrices are contractions on the complement. By
\eqref{ct:prob} and the height comparison in \eqref{ph:average},
\[
 V_*^{-1}\E\|S_{\rm g}-S_a^{\rm exp}\|_{\HS}^2
 \lesssim \sqrt M(\eta_f^{9/10}+a)+\eta_f^{20}+V_*e^{-10000P}.
\]
Multiplication by $O(r_0^2)$ gives $O(\sqrt M\,\eta_f^{1/3})=o(1)$.
Together with
\eqref{ct:aux} this bounds the expected truncated energy at
height $a$ by $C_*K$ per site.

For each reference input $x$ choose a site on an auxiliary torus
with the same residue modulo $P_*$ relative to the respective
candidate translates. Align these sites by translation and copy
all complete tiles meeting the $L_*/4$ neighborhood of $x$,
including the intervening streets. Fill the complement independently,
using private randomness for each input. Since the two tori use the
same splitting and cell densities, each copy has exactly the
exposed auxiliary law. Let $\widetilde d_x$ be the
energy of that copied column of $S_a^{\rm exp}$ through graph
distance $r_0$, weighted by the squared reference chords.
The two chord distances are comparable on this range. Averaging
the expectations with auxiliary weights over a complete period
gives exactly the truncated auxiliary mean since both sides are
multiples of $P_*$. Hence $N^{-2}\sum_x\E\widetilde d_x\lesssim K$.

At height $a$, conjugation by $e^{ca d_{\rm g}(\cdot,x)}$
changes the adjacency by at most $4(e^{ca}-1)\le a/2$ in
operator norm for small $c>0$. The conjugated inverse has norm
at most $2/a$. Cut off $G_a^{\rm exp}\sqrt D e_x$ on the
auxiliary torus at distance $L_*/8$ and extend by zero. Its
residual on the reference torus is the commutator of adjacency
with the cutoff applied to the column. The last inverse bound
controls its $\ell^2$ norm by $C_*a^{-1}e^{-c'aL_*}$.
Inverting on the reference torus and multiplying by $\sqrt D$
at the output gives a scattering column error through $r_0$ at
most $C_*a^{-2}e^{-c'aL_*}\le\eta_f^{12}$, since
$aL_*\asymp M^4$ and $L_*=o(N)$.

For the discarded distances on the reference torus use
\eqref{ph:fourth}. For the remaining sites apply Cauchy--Schwarz
to the differences of squared moduli, using column norms at most
one, the preceding comparison and \eqref{ph:average}. This gives
\begin{align*}
 N^{-2}\sum_x\E|d_x(0)-\widetilde d_x|
 &\lesssim r_0^{-2}e^{8P+o(P)}
       + r_0^2(M^{1/4}a^{1/2}+\eta_f^{12})\\
 &=o(\eta_f^{1/24}).
\end{align*}
Indeed the first term is $\exp(-(40/3)P+o(P))$ and
$r_0^2a^{1/2}=\eta_f^{1/12}$. This proves the mean bound.

Each $\widetilde d_x$ is bounded by $C_*r_0^2$ and has at most
$O(L_*^2)$ possibly dependent partners since distances above
$3L_*$ give disjoint input data. Thus the standard deviation
of its average on a square of side $l_0$ is at most
$C_*L_*r_0^2/l_0$. Its mean is at most $C_*K$ on every such
square by extending to full periods and using nonnegativity.
Choose $C_{\rm box}$ above this constant. For an independent
uniform lattice center $z$, translation invariance of the law of
the center gives
\[
 \E_z\,l_0^{-2}\!\!\sum_{x\in B(z,l_0)}
   |d_x(0)-\widetilde d_x|
 =N^{-2}\sum_x\E|d_x(0)-\widetilde d_x| .
\]
Consequently for every fixed $A_0>0$,
\[
 \E_z\left(l_0^{-2}\!\!\sum_{x\in B(z,l_0)}
      d_x(0)-C_{\rm box}K\right)_+
 \le C_*L_*r_0^2/l_0+o(\eta_f^{1/24})\le e^{-A_0\Lambda^4}.
\]
Here $\log(L_*r_0^2)=O(P)=o(K)$ and $\Lambda^4=o(P)$.
This proves \eqref{intro:budget}.\hfill$\square$

\subsection{Aperture during the independent clock}

At any deterministic clock time $0\le u\le T$, write
$\alpha_x(u)=\sum_y|(S(u)-\Id)_{xy}|^2$. We have
\begin{equation}\label{eq:HG1}
 N^{-2}\E\sum_x\alpha_x(u)\le C_*(e^{-u}+\tau).
\end{equation}
Indeed, assign prospective clocks even at unmarked candidates.
For each candidate $x$ let $n_x(u)$ count the surviving ordinary
copies and set $t_x=\tau+(1-\tau)n_x(u)/n_{\rm cp}$. The physical
absorption $a_x(u)$ is at most $\sigma t_x$ on both branches.
For the current physical inverse $G_0$ at zero uniform height,
the Ward identity gives
$\alpha_x(u)=4a_x(u)(\Im G_0)_{xx}$. At fixed clocks the proof of
\eqref{ph:average} averages the independent shifts on each branch
and sums the two subdensities, giving
$\E((\Im G_0)_{xx}\mid\text{clocks})\le C_*\sqrt M$.
Thus $\E\alpha_x(u)\lesssim\sigma\sqrt M\,\E t_x$.
Now $\E t_x=\tau+(1-\tau)e^{-u}$ and $\sigma\sqrt M\le1$.
Rows outside the candidate set have zero aperture, proving
\eqref{eq:HG1}. In particular the bound at $T$ is $O(e^{-T})$
since $\tau\le e^{-2T}$.

\section{Closing the contacts and varying the transmission energy}\label{sec:variation}\label{ph:sec}

We work on the reference torus of \eqref{ph:clock}, with the
product law of Lemma~\ref{ph:law}, no probes and independent closure
times. The physical Gaussian variance is $M^{-1}$ throughout. Fix the bulk
margin $\kappa>0$ and allow $|E|\le 4-\kappa/2$. Write
\[
 K=\mathfrak m/Y,\qquad \mathcal B=\exp((\log K)^4),\qquad
 \bar f(s)=V^{-1}\mathbf E d(s),\qquad
 d(s)=\sum_{ij}|(S(s)-I)_{ij}|^2r_{ij}^2 .
\]
Here $S(s)$ is the aggregate scattering matrix and $r_{ij}$ is
the doubled chord distance. In particular the initial mean agrees
with \eqref{intro:budget}. Diagonal reflections will enter the
apertures, although they make no contribution to $d$.

\begin{proposition}\label{ph:small}
For every $\varepsilon_0>0$ there are $C_T\ge1$ and then
$C_N\ge100(4+C_T)$ in \eqref{ph:clock} such that, uniformly in the
stated bulk, for all sufficiently large $M$ and then for all
sufficiently large finite $n_{\rm cp}$ at each input,
\begin{equation}\label{ph:terminal}
 \bar f(T)\le\varepsilon_0,\qquad T=C_TK .
\end{equation}
\end{proposition}

We prove the proposition in Sections~\ref{sec:variation}--\ref{sec:iteration}.
The loss in the mean energy is measured by row centroids. A small
centroid can arise from cancellation among long steps. We therefore
vary the centroids themselves when a contact closes and then compare
the resulting estimates on several spatial scales. The comparison
uses the incident power estimate \eqref{eq:SB2} below, in addition
to the scalar drift bound. After establishing the spatial lower bound
in Section~\ref{sec:local}, we will halve a local energy threshold
at a cost of order $\sqrt{KH}(1+\log_+(K/H))$ in scale indices at
height $H$, up to a logarithmic error. The sum of these costs will
determine $C_T$.
\subsection{Angular estimates for the logarithmic weights}\label{sec:SH}

The two entropies in Section~\ref{sec:entropy} use different spatial weights.
We estimate the change of one entry before inserting these weights. The
coefficient of the transferred logarithm must be one so that it can be
compared with the two disappearing logarithms.

\subsubsection{Contact variables}\label{step:SH1}

Use the independent clock of \S\ref{step:SC1} with its positive residual.
For the aggregate matrix $B=S-I$ write
\[
 W_{ik}=|B_{ik}|^2,\quad \alpha_i=\sum_k W_{ik}=-2\Re B_{ii},
 \quad P_{ik}=W_{ik}/\alpha_i,\quad
 q_{ik}=W_{ik}/(\alpha_i\alpha_k),\quad h_{ik}=q_{ik}/(1+q_{ik}).
\]
Include the diagonal and omit zero rows, which remain decoupled.
At $j$ there are $n_j$ ordinary copies of relative strength $p_j$,
with $\omega_j=n_jp_j$. Write $\mathsf E_j$ for expectation over the
fresh shift of one such copy and $\mu_j=\mathsf E_j\gamma$, taken as
zero when none can close. The residual ensures $p_j\le(n_{\rm cp}\tau)^{-1}$.
We always take $n_{\rm cp}$ large enough that $\max_j p_j\le1/32$.
As in \S\ref{step:SC2}, $o_{n_{\rm cp}}(1)$ denotes an error tending
to zero at fixed $M,E,N,T,\tau$ and fixed remaining parameters,
uniformly over deterministic time prefixes.

\subsubsection{Normalization under the cutoff}\label{step:SH2}

For a closure at $j$, use the local row normalization
\[
 p=p_j,\quad b_0=1+p B_{jj},\quad \sigma_{\rm row}=\alpha_j-p W_{jj},
 \quad \varpi=1-|b_0|^2=p\sigma_{\rm row},\quad U=\varpi\gamma .
\]
In the copy isometry each surviving fraction at $j$ is renormalized by
$(1-p)^{-1}$. Hence the rank-one update and $\alpha'_i=-2\Re B'_{ii}$ give
\begin{equation}
\begin{aligned}
 B'_{ik}&=\sqrt{\nu_i\nu_k}(B_{ik}+Uc_{ik}),&
 \nu_i&=1-p\mathbf1_{\{i=j\}},& c_{ik}&=B_{ij}B_{jk}/\sigma_{\rm row},\\
 \alpha'_i&=\nu_i\alpha_i H_i,&
 H_i&=1-2\Re(U v_i),& v_i&=B_{ij}^2/(\alpha_i\sigma_{\rm row}).
\end{aligned}
\label{eq:H4}\end{equation}
In particular $\varpi|v_i|=pP_{ij}\le p$, $|v_i|\asymp q_{ij}$,
and $H_i\ge0$ on the full circle. Here $z$ is the phase and $\gamma=z/(1-b_0z)$. The phase density is bounded by
twice Haar. Since $|U|^2=\varpi+2\Re(b_0 U)$ and $|\mu_j|\le C$ by
\S\ref{step:SC2}, we have
\begin{equation}
 |U|\le2,\qquad \mathsf E_j U=\varpi\mu_j,\qquad
 \mathsf E_j|U|^2=\varpi(1+2\Re(b_0\mu_j))\le2\varpi .
\label{eq:SH5}\end{equation}
We also need
\begin{equation}
\begin{aligned}
 |\mathsf E_j\log H_i|+\mathsf E_j|\log H_i|^2
    &\le C\varpi q_{ij},\\
 \mathsf E_j\left[|U|^2\log_+\frac{1+q_{ij}}{H_i}\right]&\le C\varpi .
\end{aligned}
\label{eq:SH6}\end{equation}

For $|v_i|\le1/8$ the first line follows by Taylor expansion and
\eqref{eq:SH5}. Otherwise first use Haar measure in $z$. The nonnegative
numerator of $H_i$ over $|1-b_0z|^2$ factors as
\[
 1+|b_0|^2+2\varpi\Re(v_i\bar b_0)-2\Re((b_0+\varpi v_i)z)
 =a|1-\xi z|^2,\qquad |\xi|\le1.
\]
Taking the larger root gives $a\ge1-\varpi/2-\varpi|v_i|\ge1-3p$.
The Haar mean of $\log H_i$ is $\log a\le0$ by Jensen since the
Haar mean of $U$ vanishes. Thus
$|\log a|+|\xi-b_0|\le C\varpi |v_i|$, using
$\xi=(b_0+\varpi v_i)/a$ and $|v_i|>1/8$. The Fourier series of
the logarithm gives the variance
\[
 2\sum_{l\ge1}|\xi^l-b_0^l|^2/l^2\le C|\xi-b_0|
\]
by bounding the numerator before squaring by $\min(2,l|\xi-b_0|)$.
Square summability includes $|\xi|=1$. Apply density domination to
$|\log H_i|^2$ and $H_i-1-\log H_i\ge0$, then use
$|\mathsf E_j(H_i-1)|\le C\varpi |v_i|$. This proves the first line
under the cutoff, including its signed mean.

For the second line write $U=\bar b_0+\zeta$ as in \S\ref{step:SC2}.
Multiplication by $|U|^2$ leaves density at most $2\varpi$ in normalized
$\zeta$ angle. Here $H_i=m-2\Re(v_i\zeta)$ with
$m\ge\max(2|v_i|,1-2|v_i|)\ge c(1+q_{ij})$. The integral of
$\log_+(1/(1-t\cos\theta))$ is bounded uniformly for $0\le t\le1$
by comparison with $C+2|\log|\theta||$ near zero.

\subsubsection{A single entry}\label{step:H3}

Let $L(q)=\log(1+Aq/(1+q))$ for $A>0$. Its first two derivatives in
$\log q$ are bounded absolutely, as follows by writing $L$ as the
difference of two logarithms of affine functions. Adding a constant
to $L$ leaves the next inequality unchanged. For $H>0$ put
$F_H(x)=xL(x/H)$. With $x=|w|^2$, $y=|\Delta|^2$ and
$l=2\Re(\bar w\Delta)$ we have
\begin{equation}
F_H(x+l+y)\le F_H(x)+l F_H'(x)+yL((x+y)/H)+Cy .
\label{eq:H6}\end{equation}

For $y\le x/16$ use Taylor's formula with $|F_H''(t)|\le C/t$ on the intervening interval. Otherwise all three arguments $x,x+y,x+l+y$ are at most $C y$. Replacing the logarithms by $L((x+y)/H)$ costs at most $Cy$ since $t(1+|\log t|)$ and $\sqrt t(1+|\log t|)$ are bounded for $0<t\le C$. This also proves the estimate at $x=0$ by continuity.

For $A\ge1$ set $\ell=\log(2+A)$ and
$L^+_{jik}=\log(1+A(h_{ik}+h_{ij}h_{jk}))$. Then
\begin{equation}
\begin{aligned}
 \mathsf E_j\big[W'_{ik}L(q'_{ik})\big]\le\nu_i\nu_k\Big(&
 W_{ik}L(q_{ik})+2\varpi F'_{\alpha_i\alpha_k}(W_{ik})
                  \Re(\overline B_{ik}\mu_j c_{ik})\\
 &+\varpi|c_{ik}|^2(L^+_{jik}+C+C\ell|\mu_j|)\\
 &+C\varpi W_{ik}(q_{ij}+q_{kj})\Big).
\end{aligned}
\label{eq:SH7}\end{equation}
Indeed the factors $\nu_i\nu_k$ cancel in $q'_{ik}$. Apply
\eqref{eq:H6} with $w=B_{ik}$, $\Delta=Uc_{ik}$,
$H=H_0H_iH_k$ and $H_0=\alpha_i\alpha_k$. In the old term restore
$H_0$ by Taylor expansion in $\log H$ and \eqref{eq:SH6}.
This costs the last error in \eqref{eq:SH7}. The change of $F'_H(x)$
is at most $C(|\log H_i|+|\log H_k|)$, so Cauchy--Schwarz with
$|l|\le2\sqrt{xy}$ costs the same error plus $C\varpi|c_{ik}|^2$.
Both assertions extend to $x=0$. Finally
\[
 \frac{x+y}{H_0(1+q_{ij})(1+q_{kj})}
                   \le q_{ik}+C h_{ij}h_{jk}.
\]
Since $h(q+t)\le h(q)+t$ and $h(cq)\le c h(q)$ for $c\ge1$,
$h(q)=q/(1+q)$, the logarithm multiplying $y$ is bounded by
\[
 L^+_{jik}+C+\log_+\frac{1+q_{ij}}{H_i}
                     +\log_+\frac{1+q_{kj}}{H_k}.
\]
Use \eqref{eq:SH6} on the last two terms and the exact second moment
in \eqref{eq:SH5} on the first.

\subsubsection{The excess on a triangle}\label{step:H4}

For any nonnegative array $w_{ik}$,
\begin{equation}
 \sum_{jik}\alpha_jP_{ji}P_{jk}w_{ik}
 \left(\log_+\frac{h_{ik}}{h_{ij}}+\log_+\frac{h_{ik}}{h_{jk}}\right)
 \le C\sum_{ik}W_{ik}w_{ik}.
\label{eq:H-ratio}\end{equation}
Only triples of positive weight are used and $\log_+0=0$. In fact
$q_{ij}\log_+(h_{ik}/h_{ij})\le C h_{ik}$.
For $q_{ij}\le1$ use $q_{ij}\le2h_{ij}$.
Otherwise $\log(1/h_{ij})\le1/q_{ij}$ and a positive logarithm
requires $h_{ik}>1/2$. Sum first over $j$ using
$\alpha_jP_{ji}P_{jk}=\alpha_i\alpha_k\alpha_jq_{ij}q_{jk}$,
$\sum_j\alpha_j q_{jk}=1$ and $\alpha_i\alpha_k h_{ik}\le W_{ik}$.
Interchanging $i,k$ in the coefficient proves the other bound.

\subsubsection{The signed linear term}\label{step:SH3}

For real vector coordinates $X_i$ let $r_{ik}=|X_i-X_k|$ and
$d_j=\sum_k W_{jk}r_{jk}^2$. The mean increments of $B$ before
the factors $\sqrt{\nu_i\nu_k}$ sum over copies to $U_0=B[\omega\mu]B$,
where brackets denote diagonal multiplication. Componentwise,
\[
 [X,U_0]=[X,B][\omega\mu]B+B[\omega\mu][X,B],\qquad
 \sum_{ik}r_{ik}^2|(U_0)_{ik}|^2\le C\sum_j\omega_j|\mu_j|d_j .
\]
Indeed $\|B\|\le2$, $|\omega_j\mu_j|^2\le C\omega_j|\mu_j|$,
and the squared row and column norms at $j$ of $[X,B]$ both equal $d_j$.
\subsection{Variations with endpoint weights}\label{sec:SB}

A row with small mean displacement may still send power to distant
sites. The drift of the squared centroid detects off-diagonal entries of
the conjugated coordinate difference. A second drift tests pairs
connected through a common site. We keep weights at the endpoints in
both calculations so they can later select the rows with large physical
steps.

\subsubsection{Data and angular hypothesis}\label{step:SB1}

At the marks of \S\ref{step:SC1} take $T>2$ and $0<\tau\le e^{-2T}$.
With the physical cutoff $A_*$ in \eqref{ph:shift}, the strength
remaining at $i$ is $a_i=\sigma t_i$ and one ordinary copy has
strength $b_i=\sigma(1-\tau)/n_{\rm cp}=p_i a_i$. Write $G=G_0$ for
the current inverse, including all shifts already made. Throughout
this subsection $y$ denotes the fresh shift in physical units, so
$z=(y+\mathrm i b_i)/(y-\mathrm i b_i)$ at a closure over $i$.
Put
\[
C_{ij}=\sqrt{a_i a_j}G_{ij},\quad S=I+2\mathrm i C,\quad
 A_i=\Im C_{ii}=\sum_k |C_{ik}|^2,\quad
 W_{ij}=4|C_{ij}|^2,\quad \alpha_i=4A_i .
\]

The row identity follows by taking the imaginary part of the inverse, and $\|C\|\le1$ by unitarity. For fixed real vector data $x_i$ put
\[
\begin{gathered}
 r_{ik}=|x_i-x_k|,\quad Y=SXS^*-X,\quad D_i=Y_{ii},\\
 d_i=\sum_k W_{ik} r_{ik}^2=\sum_k|Y_{ik}|^2,\quad d=\sum_i d_i,\quad
 e_i=d_i/\alpha_i,\quad f(s)=\mathbf E d(s),\\
 u_{ik}=\frac{W_{ik}}{\alpha_i\alpha_k},\qquad h_{ik}=\frac{u_{ik}}{1+u_{ik}}.
 \end{gathered}
\]

Here $X$ multiplies by the data componentwise. In the clock
calculations $Y$ with matrix entries denotes the displayed
conjugated difference, and $u_{ik}=q_{ik}$ of \S\ref{step:SH1}. All aggregate indices
may coincide. Zero denominators give zero terms. Put
\begin{equation}
\begin{aligned}
 Z_0&=\sum_i |D_i|^2/\alpha_i,\qquad Z_1=\sum_{ik} h_{ik}|Y_{ik}|^2,\\
 Z_+&=\sum_{ijk}\alpha_j\frac{u_{ij}u_{jk}}{1+u_{ij}+u_{jk}}|Y_{ik}|^2 .
 \end{aligned}
\label{eq:SB1}\end{equation}

All three quantities are at most $d$, since $|D_i|^2\le\alpha_i d_i$,
$h_{ik}\le1$ and $\sum_j\alpha_j u_{ij}\le1$.

For the physical chords, with $V=N^2$, we use the following
unconditional bound at each deterministic time. Set
$\kappa_i=\kappa_{\rm c}$ at every mark and $q=\sqrt{\kappa_{\rm c}}$.
Then
\begin{equation}
\max_i \frac{\kappa_i}{q A_*}\le\epsilon,\qquad
 \mathbf E\sum_i\big(|\mu_i|+\mathbf{1}_{\{\kappa_i|G_{ii}|\le q\}}\big)d_i
                    \le\epsilon f(s)\qquad(s\in[0,T]).
\label{eq:SB2}\end{equation}

This is the consequence of \eqref{eq:AC10} proved at
\eqref{ph:angular}, with $\epsilon\le e^{-cL_{\rm c}^{.1}}$.
On a deterministic interval $I=[s_0,s_1]\subset[0,T]$
write $[U]_I=\int_I\mathbf E U(s)\,ds$. We use \eqref{eq:SB2} only
for these physical data. The pointwise estimates below apply to
arbitrary fixed vector data.
\subsubsection{A weighted transfer estimate}\label{step:SB2}

We first work on the aggregate system. The generator $\mathcal L$ sums over active copies, with expectation over the one fresh shift at the current state. Let $B_0$ be a sufficiently large absolute constant depending on the cutoff regularity. Call a mark regular when $A_*|G_{ii}|\ge B_0$. We use another fixed large constant $H_{\rm ang}=100(1+B_0)$ and choose a positive constant $\xi$ so small that
\[
\xi B_0\le1,\qquad 4\xi H_{\rm ang}\le1/8 .
\]

Set $\ell=\xi A_*$ and define
\begin{equation}
\begin{gathered}
 F_j=(\mathrm i+\ell G_{jj})^{-1},\qquad
 m_j=|F_j|^2,\qquad
 \phi_j=\ell(\Im G_{jj})|F_j|,\qquad
 v_{ij}=|C_{ij}|^2/(A_iA_j)=4u_{ij},\\
 \mathcal H=\sum_j m_j d_j,\qquad
 \mathcal R=\sum_{i,j:\,v_{ij}\phi_j\le1/8}
                     \omega_i m_j W_{ij} e_i .
 \end{gathered}
\label{eq:SB5}\end{equation}

For physical data, $\phi_j\le1$, $m_j\le1$, and $m_j\ge1/4$ at every irregular mark. On $\kappa_j|G_{jj}|>q$, \eqref{eq:SB2} gives $m_j\le(\epsilon/\xi)^2$. In particular $\mathbf E\mathcal H\le C\epsilon f$. In the next display the pointwise inequality holds for arbitrary data and the integrated estimate uses the physical chords.
\begin{equation}
\mathcal L\mathcal H\ge c\mathcal R-C\mathcal H,\qquad
       [\mathcal R]_I\le C\epsilon(f(s_1)+[d]_I).
\label{eq:SB6}\end{equation}

The second inequality follows from the first by integration. In general $e_i$ depends on the local variables at $j$, so using \eqref{eq:SB2} with $W_{ij} e_i$ in place of an incident energy at $j$ would require justification. The drift supplies exactly the needed comparison.

\subhead{Modified diagonal}

Here are the details of the weighted calculation. For each $j$ add absorption $\ell$ at $j$ and keep the original outer factors $\sqrt{a_i}$ in the compression. With superscript $(j)$ denoting this modification, rank-one inversion gives
\begin{equation}
C_{ik}^{(j)}=C_{ik}-H_{ji}C_{jk},\qquad
 H_{ji}=\ell F_j C_{ji}/a_j,\qquad
 |G_{ii}^{(j)}-G_{ii}|=v_{ij}\phi_j\,\Im G_{ii}.
\label{eq:SB7}\end{equation}

In particular $|H_{ji}|=\phi_j |C_{ji}|/A_j$ when $A_j>0$. The identities apply also when $i=j$. A zero $A_i$ gives a zero row of $C$ and can be omitted in ratios. For $A_i>0$ put $z_i=G_{ii}$, $z'_i=G_{ii}^{(j)}$. The imaginary-part identity with the added absorption gives
\begin{equation}
\Im z'_i\ge\ell |G_{ij}^{(j)}|^2
            =|F_j|\,|z'_i-z_i|,\qquad
 |F_j||z_i|\le2|z'_i| .
\label{eq:SB8}\end{equation}

Here $|G_{ij}^{(j)}|=|F_j||G_{ij}|$. In particular $\Im z'_i>0$ since $\Im z'_i=0$ would force $z_i=z'_i$.

Use the same fresh phase at $i$ in $\gamma_i^{(j)}$ with reflection $1+2\mathrm i b_i z'_i$, and write $\mu_i^{(j)}=\mathsf E_i\gamma_i^{(j)}$. Both $z_i$ and $z'_i$ satisfy $\Im z\ge a_i|z|^2$. The cutoff estimates of \eqref{eq:SC6}, together with the deleted-arc bound in \eqref{eq:AC8} give
\[
|\mu_i|\le C\min(1,1/(A_*|z_i|))\le C |F_i|
\]
and the same first inequality at $z'_i$. We will use
\begin{equation}
|F_j|\,|\mu_i^{(j)}-\mu_i|\le C |F_i|\min(1,v_{ij}),\qquad
 \left\|\left(F_j C_{ji}\mu_i^{(j)}/|F_i|\right)_{ji}\right\|\le C .
\label{eq:SB9}\end{equation}

Columns with no active copies may be set to zero. For the first estimate without $v_{ij}$ use \eqref{eq:SB8} and $|F_i|\ge(1+\ell|z_i|)^{-1}$. If $v_{ij}\le1/4$, on the segment from $z_i$ to $z'_i$ one has $\Im z\asymp\Im z_i$, $|z|\asymp|z_i|$ and $\Im z\ge a_i|z|^2$. The derivative of the mean in $z$ is bounded by
\[
2b_i\mathsf E_i|\gamma(z)|^2
 \le \frac{4b_i}{1-|1+2\mathrm i b_i z|^2}\le C/(\Im z_i).
\]

If $A_*|z_i|$ exceeds a large constant, subtract the zero Haar mean before differentiating. On the deleted part $|y|\ge A_*/2$, one has $|\gamma(z)|\le C/(b_i|z_i|)$ and the deleted mass is at most $Cb_i/A_*$. This bounds the derivative by $C/(A_*|z_i|^2)$. Multiplication by the displacement bound in \eqref{eq:SB7} proves the first part of \eqref{eq:SB9}. For the matrix estimate use $\|C\|\le1$ for the term with $\mu_i$. For the difference use $\min(1,v)\le\sqrt v$ and the Schur bound one on the matrix $|C_{ji}|^2/\sqrt{A_j A_i}$ with weights $\sqrt{A_i}$.

\subhead{Keeping the square}

At the closure of a copy at $i$ let $E_k=\sqrt{1-p_i\mathbf{1}_{k=i}}$. The aggregate update of \eqref{eq:SC1} and the corresponding update of $G_{jj}$ give
\begin{equation}
F_j' C_{jk}'= E_j E_k F_j
        \big(C_{jk}+2\mathrm i p_i\gamma_i^{(j)}
                  C_{ji}(C_{ik}-H_{ji} C_{jk})\big).
\label{eq:SB10}\end{equation}

Indeed $G_{jj}'=G_{jj}+2\mathrm i p_i\gamma_i C_{ji}^2/a_j$ and
$\gamma_i^{(j)}=\gamma_i/(1+2\mathrm i p_i\gamma_i C_{ji}H_{ji})$.

Square \eqref{eq:SB10} with weights $4r_{jk}^2$ and sum. The loss on the old square is at most $2\mathcal H$ after summing all rates. The linear term containing $H_{ji} C_{jk}$ costs $C\mathcal H$ since $|\mu_i^{(j)}|\le C$ and $\sum_i |H_{ji} C_{ji}|=\phi_j\le1$ on nonzero rows. For the other linear term set $L_{jk}=C_{jk}(x_j-x_k)$. Its absolute value after summation is bounded by a constant times the modulus of the inner product of $(F_j L_{jk})$ with
\[
\left(F_j\sum_i E_j^2 E_k^2\omega_i\mu_i^{(j)}
              (L_{ji}C_{ik}+C_{ji}L_{ik})\right)_{jk}.
\]

The first matrix has squared Hilbert--Schmidt norm $\mathcal H/4$. In the second, omit $E_j^2 E_k^2$ first. The first summand has norm at most $C\sqrt{\mathcal H}$ by multiplying $(F_j\omega_i\mu_i^{(j)}L_{ji})$ by the contraction $C$. The second has the same bound by \eqref{eq:SB9} applied to $(\omega_i|F_i|L_{ik})$. Restoring the factors subtracts only terms at $i=j$ or $i=k$ for $j\ne k$, each bounded directly by $C|F_j L_{jk}|$. This bounds all linear costs by $C\mathcal H$.

Retain the last square of \eqref{eq:SB10} only for regular $i$ with $v_{ij}\phi_j\le1/8$. Then $|z'_i|\ge(7/8)|z_i|$ by \eqref{eq:SB7}, so $|\mu_i^{(j)}|\le1/4$ for $B_0$ sufficiently large. The modified copy aperture satisfies
\[
0<1-|1+2\mathrm i b_i z'_i|^2
       =4b_i(\Im z'_i-b_i|z'_i|^2)\le C p_i\alpha_i .
\]

The identity $\varpi|\gamma|^2=1+2\Re((1+2\mathrm i b_i z'_i)\gamma)$ for this aperture gives $\mathsf E_i|\gamma_i^{(j)}|^2\ge c/(p_i\alpha_i)$. Since $E_j^2E_k^2\ge(7/8)^2$, the summed positive term for this pair, including the $n_i$ copies, is at least
\[
c\,\omega_i m_j\,\frac{W_{ij}}{\alpha_i}
                    \sum_k 4 r_{jk}^2|C_{ik}-H_{ji}C_{jk}|^2 .
\]

The last sum is at least $d_i/4-\alpha_i r_{ij}^2/2-|H_{ji}|^2 d_j$ by the triangle inequality and $|x-y|^2\ge|x|^2/2-|y|^2$. The distance error sums to $C\mathcal H$. For the other error use
\[
\sum_{i:\,v_{ij}\phi_j\le1/8}
      \frac{W_{ij}}{\alpha_i}|H_{ji}|^2
  =\sum_{i:\,v_{ij}\phi_j\le1/8}
      v_{ij}\phi_j^2\frac{|C_{ij}|^2}{A_j}\le1 .
\]

Finally the terms of $\mathcal R$ with irregular $i$ sum to at most $\sum_{i\ {\rm irregular}}d_i\le4\mathcal H$. This proves \eqref{eq:SB6}. The condition $v_{ij}\phi_j\le1/8$ allows very large $v_{ij}$ when $\Im G_{jj}$ is small.

\subsubsection{The individual copies and the angular arc}\label{step:SB3}

Use hats for quantities on the individual labels. Let $a,b,c$ be distinct live ordinary copies at marks $i,j,k$ respectively, allowing coincidences of the marks. Set
\[
\varpi_a=1-|\widehat S_{aa}|^2,\qquad
 \widehat W_{ab}=|\widehat S_{ab}|^2,\quad
 \widehat u_{ab}=\widehat W_{ab}/(\varpi_a\varpi_b),\quad
 \widehat h_{ab}=\widehat u_{ab}/(1+\widehat u_{ab})
                      \quad(a\ne b).
\]

On copies use $\widehat Y=\widehat S\widehat X\widehat S^*-\widehat X$ and $\widehat D_a=\widehat Y_{aa}$. The entries of $\widehat Y$ and the apertures use the entire matrix including inert columns. From the isometry of \S\ref{step:SC1}, with $\rho_i=1-p_i W_{ii}/\alpha_i\in[7/8,1]$,
\begin{equation}
\begin{gathered}
 \widehat Y_{ac}=\sqrt{p_i p_k}Y_{ik},\qquad
 \widehat D_a=p_i D_i,\qquad \widehat d_a=p_i d_i,\qquad
 \varpi_a=p_i\alpha_i\rho_i,\\
 \widehat W_{ab}=p_i p_j W_{ij},\qquad
 \widehat u_{ab}=u_{ij}/(\rho_i\rho_j).
 \end{gathered}
\label{eq:SB11}\end{equation}

Here $\widehat d_a$ denotes the full copy row energy and $\sum_{b\ne a}\widehat W_{ab}\le\varpi_a$ over active indices. Zero apertures are omitted. In particular, for the ordered pairs in \eqref{eq:SB5},
\begin{equation}
\begin{aligned}
 &\sum_{a,b:\,v_{ij}\phi_j\le1/8,\ a\ne b}
          \varpi_b\,\widehat u_{ab} m_j\,\widehat d_a\\
 &\qquad\le\sum_{i,j:\,v_{ij}\phi_j\le1/8}
           \omega_i\omega_j m_j\,W_{ij}e_i/\rho_i
 \le(8/7)\mathcal R .
 \end{aligned}
\label{eq:SB12}\end{equation}

This inequality needs no lower count bound.

At the closing copy $b$ put
\[
s=\widehat S_{bb}=1+2\mathrm i b_jG_{jj},\qquad
 \varpi=\varpi_b,\qquad
 \gamma=\frac z{1-sz},\qquad U=\varpi\gamma=\bar s+\zeta,\qquad
 \zeta=\frac{z-\bar s}{1-sz}.
\]

The law of $\zeta$ is the Haar angle measure times
$\varpi |U|^{-2}\chi(y/A_*)/Z$, where $1/2\le Z\le1$ is the normalization in \eqref{ph:shift}. For $0<v_0\le2$ we use \eqref{eq:SC6},
\begin{equation}
\mathsf P_b(|U|>v_0)\le C\varpi/v_0,\qquad
 |\mathsf E_b[U\mathbf{1}_{\{|U|\le v_0\}}]|\le C\varpi .
\label{eq:SB13}\end{equation}

The signed estimate uses the even truncation in the angle of $sz$ and the Lipschitz bound on the deleted density of width $O(b_j/A_*)$, as in \S\ref{step:SC2}. On every copy $\mathsf E_b|\gamma|^2\le2/\varpi$ and $\mathsf E_b|\gamma|^4\le8/\varpi^3$. At a regular mark both $\mathsf E_b|\gamma|^2\ge c/\varpi$ and $\mathsf E_b|\Re(\gamma v_0')|^2\ge c|v_0'|^2/\varpi$ hold for any complex vector $v_0'$. Indeed the original Haar moments are $1/\varpi$ and $|v_0'|^2/(2\varpi)$ by the geometric series. The unnormalized deletion costs at most $C/(\varpi A_*|G_{jj}|)$ in the first integral, by the deleted mass $Cb_j/A_*$, the bound $|\gamma|\le C/(b_j|G_{jj}|)$ there and $\varpi\le4b_j |G_{jj}|$. The second loses at most the same bound times $|v_0'|^2$. Increase $B_0$ if needed before fixing $H_{\rm ang},\xi$.

For each triple use
\[
u=\widehat u_{ab},\qquad v=\widehat u_{bc},\qquad
 w=u+v,\qquad R=(1+w)^{-1},\qquad w_0=1/32 .
\]

For fixed $a,c$ we have $\sum_b\varpi_b w\le2$. Use the whole circle as $\mathcal E$ when $w\le w_0$ and $\mathcal E=\{|U|\le R/8\}$ otherwise. Let $\mathcal T=\mathcal E^c$. Then
\[
\mathsf P_b(\mathcal T)\le C\varpi w,\qquad
 |\mathsf E_b[U\mathbf{1}_{\mathcal E}]|
       +|\mathsf E_b[U\mathbf{1}_{\mathcal T}]|\le C\varpi .
\]

For $2\le n\le6$ and any subset $\mathcal I$ of $\{|U|\le5R\}$,
\begin{equation}
\mathsf E_b[|U|^n\mathbf{1}_{\mathcal I}]\le C\varpi R^{n-1}.
\label{eq:SB14}\end{equation}

Indeed the length of the part of the translated circle in this disk is $O(R)$ and its density is at most $2\varpi/|U|^2$. This applies also to the whole circle when $w\le w_0$.

\subhead{Strong links}

When $w>w_0$ and
\begin{equation}
j\ \text{is regular}\qquad\text{or}\qquad
                  w A_*\,\Im G_{jj}\ge H_{\rm ang},
\label{eq:SB15}\end{equation}
there is a subset $\mathcal I_*\subset\mathcal T$ satisfying
\begin{equation}
R/4\le |U|\le5R,\qquad
                 \mathsf P_b(\mathcal I_*)\ge c\varpi/R .
\label{eq:SB16}\end{equation}

To see this, take $\zeta=-e^{-\mathrm i\arg s}e^{\mathrm i\theta}$ with $R\le\theta\le2R$ and arbitrary argument at $s=0$. Then $|U|\ge\sin\theta\ge R/4$, and $|U|\le1-|s|+2R\le5R$ since $\varpi(1+w)\le3$. We prove that at least a fixed fraction of this angular interval has $|y|\le A_*/2$.

Write $g=G_{jj}$, $\eta=\Im g-b_j|g|^2\ge(7/8)\Im g$. The exact relation between the phase and the physical shift is
\[
U=\frac{2\mathrm i\eta(y+\mathrm i b_j)}{1+g(y+\mathrm i b_j)} .
\]

If $A_*|g|\ge B_0$, the portion with $|y|\ge A_*/2$ satisfies
\[
|U-2\mathrm i\eta/g|
       \le 2|U|/(A_*|g|)\le10R/B_0 .
\]

On the unit circle this removes length at most $CR/B_0$, which is at most $R/2$ for our choice of $B_0$. If $A_*|g|<B_0$ and the second condition of \eqref{eq:SB15} holds, then $R\le A_*\Im g/H_{\rm ang}$, so $|2\mathrm i\eta-gU|\ge \Im g$ throughout this arc. It follows that
$|y|\le |y+\mathrm i b_j|\le5R/\Im g\le A_*/2$.
On the retained portion the normalized cutoff is at least one and the density is at least $\varpi/(25R^2)$. This proves \eqref{eq:SB16}.

\subhead{The triples lost to the cutoff}

Declare that a triple is retained for the positive estimate if $w\le w_0$ and $j$ is regular, or if $w>w_0$ and \eqref{eq:SB15} holds. Every omitted triple has irregular $j$ and satisfies $v_{ij}\phi_j\le1/8$. For $w\le w_0$ this is true without any restriction on $j$, because
$v_{ij}=4u_{ij}\le4\widehat u_{ab}\le4w_0$.
For $w>w_0$ and failure of \eqref{eq:SB15} use $v_{ij}\le4w$ and $\phi_j\le\xi A_*\Im G_{jj}$. Since $m_j\ge1/4$ for irregular $j$, \eqref{eq:SB12} gives
\begin{equation}
\sum_{\rm omitted}\varpi_b\,\frac{uv}{1+w}|\widehat Y_{ac}|^2
        \le C\mathcal R .
\label{eq:SB17}\end{equation}

Here $uv/(1+w)\le u$ and $\sum_c|\widehat Y_{ac}|^2\le\widehat d_a$. The same reasoning, with $a,c$ interchanged for the $v$ term and $\sqrt{uv}\le(u+v)/2$, gives
\begin{equation}
\sum_{w\le w_0}\varpi_b\sqrt{uv}\,|\mu_j|^2|\widehat Y_{ac}|^2
             \le C\mathcal R
\label{eq:SB18}\end{equation}
because $|\mu_j|\le C|F_j|$. Both sums are over distinct active copies.

\subsubsection{The generator with frozen scores}\label{step:SB4}

Assign scores $0\le\theta_a\le\theta_a^+\le1$ to the active copies,
constant over each mark. In the following sums the copy indices are
distinct and active. Put $\widehat P_{ba}=\widehat W_{ba}/\varpi_b$ and
\begin{equation}
\begin{aligned}
 V_0(\theta)&=\sum_a\theta_a|\widehat D_a|^2/\varpi_a,\qquad
 V_*(\theta)=V_0(\theta)+\sum_{a,b}\theta_a\widehat P_{ba}
                           |\widehat D_b|^2/\varpi_b,\\
 V_1^\lor(\theta)&=\sum_{a,c}\theta_a\widehat h_{ac}|\widehat Y_{ac}|^2,\qquad
 V_1^\land(\theta)=\sum_{a,c}\theta_a\theta_c\widehat h_{ac}|\widehat Y_{ac}|^2,\\
 V_+(\theta)&=\sum_{a,b,c}\theta_a\theta_c\varpi_b
           \frac{uv}{1+w}|\widehat Y_{ac}|^2,\\
 L_*(\theta,\theta^+)&=\sum_{a,b:\theta_b^+<1}
                         \theta_a\widehat P_{ba}\widehat d_b .
\end{aligned}
\label{eq:SG1}\end{equation}
The single weight in $V_1^\lor$ can be placed at either endpoint by
symmetry. Suppress the argument $\theta$ and write
$V_+^{\rm next}=V_+(\theta^+)$. During a closure keep all surviving scores
fixed. For every $0<\eta<1$ we claim, with $c$ independent of $\eta$,
\begin{equation}
\begin{aligned}
 \mathcal L_{\rm fr}V_0&\ge c V_1^\lor-C(V_*+\mathcal H),\\
 \mathcal L_{\rm fr}V_1^\land&\ge c V_+-\eta V_+^{\rm next}
           -C_\eta(V_*+V_1^\lor+\mathcal H+\mathcal R+L_*).
\end{aligned}
\label{eq:SG2}\end{equation}
These are pointwise estimates. The larger scores are needed only when
interchanging an endpoint with the closing index in a tail integral.

\subhead{The first variation}

For any surviving $a,c$, including $a=c$, put $T_0=\widehat Y_{ac}$.
Subtracting the datum at $b$ and expanding the update gives
\begin{equation}
\Delta T_0=\frac U\varpi\widehat S_{ab}\widehat Y_{bc}
  +\frac{\bar U}\varpi\overline{\widehat S_{cb}}\widehat Y_{ab}
  +\frac{|U|^2}{\varpi^2}\widehat S_{ab}\overline{\widehat S_{cb}}\widehat D_b .
\label{eq:SB20}\end{equation}
For $g_0=\widehat W_{ab}$, $c_a=\widehat D_a/\varpi_a$ and
$\Lambda=\varpi_a+g_0/\varpi$ we have
\[
\begin{aligned}
 \Delta\widehat D_a&=2\Re(\gamma\widehat S_{ab}\widehat Y_{ba})
                       +|\gamma|^2g_0\widehat D_b,\\
 \Delta\varpi_a&=-2\Re(\gamma\widehat S_{ab}^2\overline{\widehat S_{aa}})
                        -|\gamma|^2 g_0^2,\qquad\varpi'_a\le4\Lambda,\\
 \Delta\frac{|\widehat D_a|^2}{\varpi_a}
       &=2c_a\cdot\Delta\widehat D_a-|c_a|^2\Delta\varpi_a
                     +\frac{|\Delta\widehat D_a-c_a\Delta\varpi_a|^2}
                             {\varpi_a'} .
 \end{aligned}
\]
At zero final aperture the last numerator vanishes as well.
Multiply by $\theta_a$. The loss of the closing row is $V_0$ after
summation. In the first two terms use
$\mathsf E_b|\gamma|^2\le2/\varpi$ and $g_0\le\varpi$.
The mean of the term linear in $\gamma$ in the centroid change,
paired with $c_a$, costs at most
$C(g_0|c_a|^2+|\mu_j|^2|\widehat Y_{ba}|^2)$ before weighting.
The remaining terms cost $Cg_0(|c_a|^2+|c_b|^2)$ by $|\mu_j|\le C$.
Summing gives $C(V_*+\mathcal H)$ since
\[
 \sum_{a,b}\theta_a g_0(|c_a|^2+|c_b|^2)\le V_*,
 \qquad \sum_b|\mu_j|^2\widehat d_b\le C\mathcal H .
\]
Retain the last square on regular closing marks. Replace the denominator
by $4\Lambda$ and use the real-part estimate of \S\ref{step:SB3} to gain
$cg_0|\widehat Y_{ba}|^2/(\varpi\Lambda)=c\widehat h_{ab}|\widehat Y_{ba}|^2$.
By the second and fourth moment bounds the squared errors are at most
\[
\frac C\Lambda\left(
   \frac{|c_a|^2 g_0^2}{\varpi}
  +\frac{g_0^2|\widehat D_b|^2+g_0^4|c_a|^2}{\varpi^3}\right)
        \le Cg_0(|c_a|^2+|c_b|^2)
\]
since $g_0\le\varpi$ and $g_0\le\varpi\Lambda$. The missing gains sum to
at most $C\sum_{j\ {\rm irregular}}d_j\le C\mathcal H$. This proves
the first line of \eqref{eq:SG2}.

\subhead{Mixed terms for the second variation}

For $a\ne c$ set
\[
\begin{gathered}
 T_0=\widehat Y_{ac},\quad A=\widehat S_{ac}/\sqrt{\varpi_a\varpi_c},
 \qquad F=\widehat S_{ab}\widehat S_{bc}/(\varpi\sqrt{\varpi_a\varpi_c}),
 \qquad |F|^2=uv,\\
 A'=A+UF,\qquad P=1+|A|^2,\qquad
 P'=\varpi'_a\varpi'_c/(\varpi_a\varpi_c)+|A'|^2,\qquad
 h=|A|^2/P,\qquad h'=|A'|^2/P',\\
 X_{ac}^0=\sqrt h\,|T_0|,\qquad X_{aa}^0=0 .
 \end{gathered}
\]
Here $A'$ keeps the old aperture denominators. For the new aperture
ratio $\varpi'_a/\varpi_a$ the linear and quadratic coefficients in
$U$ have modulus bounded by $2u$ and $u^2$, respectively, by the
preceding aperture formula. The corresponding bounds at $c$ use $v$.
Since $|F|\le w/2$, on $|U|w\le5$ we have
\begin{equation}
\Delta P=\Re(U c_1)+O(|U|^2w^2),\quad
 |c_1|\le C\sqrt P\, w,\quad |\Delta P|\le C\sqrt P\,|U|w,\quad P'\le CP.
\label{eq:SB21}\end{equation}

These estimates hold on both $\mathcal E$ and $\mathcal I_*$.

In sums over triples below let $\sum^\theta$ include the factor
$\theta_a\theta_c$. For any angular sets $\mathcal I$ as in
\eqref{eq:SB14}, possibly depending on the triple,
\begin{equation}
 \sum_{a,b,c}^{\theta}\mathsf E_b\left[
 (X_{ac}^0|UF\Delta T_0|+|UF\Delta T_0|^2)\mathbf1_{\mathcal I}\right]
 \le C(V_1^\lor+V_*).
\label{eq:SB22}\end{equation}
For the first term insert the first summand of \eqref{eq:SB20} and
use $R\sqrt v\le\sqrt{\widehat h_{bc}}$. Its cost is bounded by
\[
 C\sum^\theta X_{ac}^0\sqrt{uv}\,R\sqrt{\widehat W_{ab}}|\widehat Y_{bc}|
 \le C\sum_{a,b,c}\theta_c X_{ac}^0
           \frac{\widehat W_{ab}}{\sqrt{\varpi_a\varpi_b}}X_{bc}^0
 \le C V_1^\lor .
\]
Indeed the normalized off-diagonal power matrix has norm at most one
by Schur's test with weights $\sqrt{\varpi_a}$. For the squared term
the same summand costs at most
\[
 C\sum^\theta uvR^3\widehat P_{ba}|\widehat Y_{bc}|^2\le C V_1^\lor
\]
since $uvR^3\le v/(1+v)$. The second summand interchanges $a,c$.
For the last summand in the mixed term apply Cauchy--Schwarz with
first factor $X_{ac}^0\sqrt{\varpi w}$, of squared sum at most
$2V_1^\land$ by $\sum_b\varpi w\le2$. The complementary squared sum
and the squared term together are bounded by
\[
 C\sum^\theta\left(\frac{uvR^4}{w}+uvR^5\right)
       \frac{\widehat W_{ab}\widehat W_{cb}}{\varpi^3}|\widehat D_b|^2
       \le C V_* .
\]
The parenthesis is bounded, with value zero at $w=0$. Sum over $c$
using $\sum_c\widehat W_{cb}\le\varpi$ and keep the factor $\theta_a$.

\subhead{Signed terms}

On $\mathcal E$ use $C_2=AT_0/P$ and the identity
\begin{equation}
\begin{aligned}
 h'|T'_0|^2-h|T_0|^2
  ={}&2\Re\big(\bar C_2\cdot(A\Delta T_0+UF T_0+UF\Delta T_0)\big)
                         -|C_2|^2\Delta P\\
     &+\frac{|A'T'_0-C_2P'|^2}{P'} .
 \end{aligned}
\label{eq:SB23}\end{equation}
If $P'=0$ then $A'=0$, and the square is taken as zero. The first
line averaged on $\mathcal E$ and summed with the two scores costs at most
\begin{equation}
 C\left(V_1^\lor+V_*+\mathcal H+\mathcal R+
               \sqrt{V_1^\land(V_+^{\rm next}+L_*)}\right).
\label{eq:SB24}\end{equation}

The $UF\Delta T_0$ term follows from \eqref{eq:SB22} and $|C_2|\le X_{ac}^0$.
Equations \eqref{eq:SB13}--\eqref{eq:SB14} and \eqref{eq:SB21} yield
$|\mathsf E_b[\mathbf1_{\mathcal E}\Delta P]|\le C\varpi\sqrt P\,w$
since $Rw\le1$. Use $|C_2|^2=(X_{ac}^0)^2/P$ and sum first over $b$.

For $UF T_0$ on $w>w_0$ the signed mean gives a cost
\[
 C\sum_{w>w_0}^\theta \varpi X_{ac}^0\sqrt{uv}|T_0|
 \le C\sqrt{V_+\sum_{w>w_0}^\theta\varpi(1+w)(X_{ac}^0)^2}
 \le C\sqrt{V_+^{\rm next}V_1^\land}.
\]
On $w\le w_0$ the mean of $U$ is $\varpi\mu_j$. Use
$\sum_b\varpi\sqrt{uv}\le1$ and \eqref{eq:SB18} in Cauchy--Schwarz
to obtain $C\sqrt{V_1^\land\mathcal R}$.

For $A\Delta T_0$ the coefficient is $h\overline{T_0}$.
Sum $\mathsf E_b\Delta T_0$ over the full circle first.
The linear parts of \eqref{eq:SB20} give the off-diagonal entries of
$\widehat S_{\rm off}[\mu]\widehat Y_{\rm off}$ and its adjoint,
using active submatrices with diagonal removed.
Their Hilbert--Schmidt norms are bounded by $C\sqrt{\mathcal H}$
since $\|\widehat S_{\rm off}\|\le2$ and
$\sum_b|\mu_j|^2\widehat d_b\le C\mathcal H$.
For the quadratic part use
\[
 [\sqrt\theta]\,\widehat S_{\rm off}
   \operatorname{diag}_b(\mathsf E_b|\gamma|^2\widehat D_b)
                   \widehat S_{\rm off}^*[\sqrt\theta].
\]
The squared Hilbert--Schmidt norm up to the diagonal factor inclusive
is at most $C\sum_{a,b}\theta_a\widehat W_{ab}|c_b|^2\le C V_*$,
and the remaining factors have norm at most two. Pairing with the
weighted coefficient costs $C\sqrt{V_1^\land(\mathcal H+V_*)}$.

Subtract the tails on $w>w_0$. The signed first moment of $U$ there
is bounded by $C\varpi$. In the first linear term apply Cauchy--Schwarz
with first factor $X_{ac}^0\sqrt{\varpi w}$ as above.
Writing $z=\widehat u_{ac}$, the complementary squared sum is at most
\[
 C\sum_{w>w_0}^\theta \frac{h\widehat W_{ab}}{\varpi w}|\widehat Y_{bc}|^2
 \le C\sum^\theta \varpi_a\frac{uz}{1+u+z}|\widehat Y_{bc}|^2 .
\]
Indeed $(1+u+z)/(1+z)\le1+u\le(1+1/w_0)w$ on this tail.
For $\theta_b^+=1$ use $\theta_a\theta_c\le\theta_b^+\theta_c^+$
and permute the middle index to $a$, giving $C V_+^{\rm next}$.
Otherwise $\varpi_a uz/(1+u+z)\le\widehat P_{ba}$, giving $C L_*$
after summing over $c$. The other linear term interchanges $a,c$.
For the quadratic term the complementary squared sum is bounded by
\[
 C\sum_{w>w_0}^\theta \frac{\widehat W_{ab}\widehat W_{cb}}
                   {\varpi^3 w}|\widehat D_b|^2\le C V_* .
\]
This proves \eqref{eq:SB24}.

\subhead{Positive terms}

The tail probabilities cost $C V_1^\land$ on the old values, and pairs
involving the closing copy cost $2V_1^\land$. In $V_+$ the triples with
$h>1/2$ cost at most $2V_1^\land$ since $\sum_b\varpi uv/(1+w)\le1$.
The omitted triples cost $C\mathcal R$ by \eqref{eq:SB17}.
We retain the positive terms on the remaining triples only, with
$\theta_a\theta_c$ throughout. There $P\le2$ and $|AT_0|\le\sqrt2 X_{ac}^0$.

For $w\le w_0$ use \eqref{eq:SB21} on the whole circle. The remainder in \eqref{eq:SB23} is bounded below by a constant times
\[
|UF T_0+A\Delta T_0+(UF\Delta T_0-C_2\Delta P)|^2 .
\]

If $P'=0$ this vector vanishes. Apply
$|X_1+X_2+X_3|^2\ge|X_1|^2/2-|X_1||X_2|-|X_3|^2$
to the three displayed terms. The mixed cost and the squared $UF\Delta T_0$ cost are controlled by \eqref{eq:SB22}. This avoids a squared $|A\Delta T_0|$ loss. The $|C_2\Delta P|^2$ term costs at most $C V_1^\land$ by $\sum_{b:w\le w_0}\varpi w^2\le C$ and \eqref{eq:SB21}. Since $j$ is regular, $\mathsf E_b|U|^2\ge c\varpi$, and the main gain is $c\varpi uv|T_0|^2$.

For $w>w_0$ use the full new value on $\mathcal I_*\subset\mathcal T$ from \eqref{eq:SB16}. Again $P'\le C$ and
\[
h'|T'_0|^2\ge c|A+UF|^2 |T_0+\Delta T_0|^2
       \ge c'|UF T_0|^2-C|AT_0|^2-C|UF\Delta T_0|^2 .
\]

If $|A|\ge |UF|/2$ the middle cost pays the lower bound. Otherwise use $|A+UF|\ge |UF|/2$. The first cost sums to at most $C V_1^\land$ by the tail probability bound, and the second is controlled by \eqref{eq:SB22}. Equation \eqref{eq:SB16} yields the gain $c\varpi R uv|T_0|^2$.

The resulting gain is $cV_+$ up to $C(V_*+V_1^\lor+\mathcal R)$.
Apply Young's inequality to \eqref{eq:SB24}, retaining $\eta V_+^{\rm next}$
as an error. This proves the second line of \eqref{eq:SG2}.

\subsubsection{Passage to aggregate labels}\label{step:SB5}

At any time on the large-count event of \S\ref{step:SC2} we have
$n_i\ge4$ and $\omega_i\ge1/2$. Choose an arbitrary set of marks on
which the scores equal one. Then $V_0,V_1^\lor,V_+$ dominate, up to
absolute factors, the three aggregate variations in \eqref{eq:SB1}
restricted respectively to a selected row, at least one selected
endpoint, and two selected endpoints with unrestricted middle index.
Indeed \eqref{eq:SB11} and monotonicity of $uv/(1+u+v)$ give at least
$(7/8)p_i p_j p_k$ times each selected aggregate triple for each
distinct choice of copies. Even for coincident marks the fraction of
distinct triples in independent draws is at least $(3/4)(1/2)$.
Summing gives the additional factor $\omega_i\omega_j\omega_k\ge1/8$.
The same argument covers pairs and singletons, summing both orientations
for the pair restriction. Each aggregate variation is at most
$d\le V\operatorname{diam}(x)^2$. At fixed inputs the exceptional
probability $V\exp(-n_{\rm cp}e^{-T}/8)$ thus gives integrated error $o_{n_{\rm cp}}(1)$,
uniformly in the choice of selected rows and deterministic terminal time.

\clearpage
\section{Spatial tests and moving thresholds}\label{sec:profiles}

\subsection{Sphere tests at a fixed scale}\label{sec:Y}
A sphere of radius parameter $R$ sees steps comparable to $R$ even
when the physical centroid vanishes. Its radial component controls
the jump variance. Its differential allows the centroid losses of
short steps to cancel when two scales are compared.

\subsubsection{A sphere profile with scalar gradient norm}\label{step:Y1}
The signed trace in \cite[\S9.2]{OpenAI} measures a local first
variation of the energy. To track many radii at once, we use the
row centroids of a family of sphere-valued maps. The chordal identity
in \eqref{eq:Y2} is the stereographic distance formula
\cite[Appendix~A]{FrankLieb} after translation and rescaling.

Use the doubled chord coordinates $X_i$ of \S\ref{step:SC1}, extended to the continuous torus of the same side by the same trigonometric formula, with $r_{ij}=|X_i-X_j|$. Write $N$ for the side and $V=N^2$. For active labels use $B=S-I$, $W_{ij}=|B_{ij}|^2$, $\alpha_j=\sum_i W_{ji}$, $P_{ji}=W_{ji}/\alpha_j$. Include the diagonal, and use zero at a missing site or zero denominator. Write
\[
\begin{aligned}
 d_j(X)&=\sum_i W_{ji}r_{ji}^2,\quad
 D_j(X)=\sum_i W_{ji}(X_i-X_j),\qquad Z_j(X)=|D_j(X)|^2/\alpha_j,\\
 e_j&=d_j(X)/\alpha_j,\quad l_j=\sum_i P_{ji}r_{ji},\quad
 q_j(R)=\sum_i P_{ji}\min(1,r_{ji}^2/R^2).
 \end{aligned}
\]

Use $d=\sum_j d_j(X)$ and $Z_0=\sum_j Z_j(X)$, with arguments for other test data as needed. The fourth moment is $F^{(4)}=\sum_{ij}W_{ij}r_{ij}^4$. All these arguments may be made at a fixed open state.

For $R=2^n$, $0\le n\le n_{\max}$, assume $1\le R\le N$. Put
\begin{equation}
u_{xi}=(X_i-X_x)/R,\qquad f_{R,x}(i)=c_R\,
        \frac{(2u_{xi},\,1-|u_{xi}|^2)}{1+|u_{xi}|^2},
 \qquad
 \lambda_R(x-i)=\frac{4c_R^2}{R^2(1+|u_{xi}|^2)^2}.
\label{eq:Y1}\end{equation}

Centers $x$ range over the continuous torus, with Lebesgue measure of mass $V$. Site indices $i,j$ stay on the lattice. Choose $c_R$ so $\int_x\lambda_R(x-i)=1$. The chord and physical metrics are comparable and invariant under translations, so $c_R$ is bounded above and below by absolute positive constants by a dyadic sum. Convolution on the torus uses Lebesgue measure. A site field used in a convolution stands for the atomic measure with these weights at the lattice sites. Let
\[
P_{-1}=\delta_0,\qquad P_n=\lambda_{2^n}*P_{n-1}.
\]

These kernels are distinct from the two-index transition probabilities $P_{ji}$.

The exact properties we need are
\begin{equation}
\begin{aligned}
 |f_{R,x}(i)-f_{R,x}(j)|^2
     &=r_{ij}^2\sqrt{\lambda_R(x-i)\lambda_R(x-j)},\\
 (d f_{R,x}(X_j))^*\,d f_{R,x}(X_j)&=\lambda_R(x-j) I,\\
 |f_{R,x}(i)-f_{R,x}(j)-d f_{R,x}(X_j)(X_i-X_j)|
        &\le C\sqrt{\lambda_R(x-j)}\, r_{ij}^2/R .
 \end{aligned}
\label{eq:Y2}\end{equation}

The differential here is in the ambient Euclidean coordinate in place of $X_j$. The first line is the sphere distance identity by expansion, and gives the second by taking a limit. For $r_{ij}\le R$ the third follows by the second derivative bound $C/[R^2(1+|u|^2)]$ on the segment from $u_{xj}$ to $u_{xi}$, with derivatives taken in the physical coordinate. The factor $1+|u|^2$ stays comparable to its value at $u_{xj}$ there. For $r_{ij}>R$ use the first line and
$\sqrt{1+|u_{xj}|^2}/\sqrt{1+|u_{xi}|^2}\le1+r_{ij}/R$.

Two consequences for a pair of length $r$ are
\begin{equation}
\begin{aligned}
 \int_x |f_{R,x}(i)-f_{R,x}(j)|^2
           &\le \min\{r^2, C R^2(1+\log_+(r/R))\},\\
 \int_x\left||f_{R,x}(i)-f_{R,x}(j)|^2-r^2\lambda_R(x-j)\right|
           &\le C\min(r^2,r^3/R).
 \end{aligned}
\label{eq:Y3}\end{equation}

For the first bound use Cauchy--Schwarz. If $r>R$, on the union of the two balls of radius $2r$ bound the squared difference by a constant times the sum of squared distances of the images from the common south pole $(0,-c_R)$. The pointwise bounds are $C/(1+|u_{xi}|^2)$ and $C/(1+|u_{xj}|^2)$, which sum to the stated logarithm. On the complement use \eqref{eq:Y2}, which costs at most $C R^2$ after summation. The second estimate follows from the gradient approximation for $r\le R$, and otherwise from the first estimate and normalization.

\subsubsection{Drift and endpoint estimates}\label{step:Y3}

Set
\[
 Q_n=P_{n-1}*\sum_i d_i(f_{R,\cdot}),\qquad
 Z_n=P_{n-1}*\sum_i Z_i(f_{R,\cdot}).
\]
Write $Q_{n,x}=Q_n(x)$, with the time argument implicit.
Here $Z_n$ with a scale index denotes a field of centers, while
$Z_i(f)$ denotes a single row. On the sphere
$f_{R,x}(i)\cdot D_i(f_{R,x})=-d_i(f_{R,x})/2$, so
\begin{equation}
 d_i(f_{R,x})^2/\alpha_i\le 4c_R^2 Z_i(f_{R,x}).
\label{eq:Y7}\end{equation}
Use the clock of \S\ref{step:SC1} with \eqref{eq:SC3}. Write
$\eta_i=|\mu_i|+1-\omega_i+p_i$ and
$E_n=P_{n-1}*\sum_i\eta_i d_i(f_{R,\cdot})$.
With $\Gamma$ the conditional rate of squared jumps,
\begin{equation}
\begin{aligned}
 dQ_n&=(-2 Z_n+\mathcal E_n)\,dt+dM_n,\qquad
 |\mathcal E_n|\le C E_n,\\
 \Gamma(Q_n)&\le C P_{n-1}*\sum_i d_i(f_{R,\cdot})^2/\alpha_i,
 \qquad |\Delta Q_n|\le C .
\end{aligned}
\label{eq:Y9}\end{equation}

Here $M_n$ is a compensated martingale at each center.
For $f=f_{R,x}$ a closing copy at $i$ has centroid $p_iD_i(f)$, row
energy $p_i d_i(f)$ and aperture $\varpi=p_i(\alpha_i-p_i W_{ii})$.
In the trace identity of \S\ref{step:SC3} the conditional linear
term for $d(f)$ has size at most $C|\mu_i|p_i d_i(f)$ and the
conditional quadratic term is
\[
-2\frac{p_i^2}{\varpi}\,(1+2\Re(b\mu_i)) |D_i(f)|^2,\qquad b=1+p_i B_{ii}.
\]
Multiplying by $\omega_i/p_i$ gives the stated drift error since
$\alpha_i-p_i W_{ii}\ge(1-p_i)\alpha_i$ and $Z_i(f)\le d_i(f)$.
The trace identity also gives $|\Delta d(f)|\le C|\gamma|p_i d_i(f)$
using $|\gamma|\varpi\le2$. Use $d_i(f)\le C\alpha_i$ and
$\mathsf E_i|\gamma|^2\le2/\varpi$, sum over closing copies and
apply Jensen under convolution to obtain \eqref{eq:Y9}.

For a center field $u$ write $\|u\|_1=V^{-1}\int_x |u(x)|$. Equations \eqref{eq:Y3} and \eqref{eq:SC9} give
\begin{equation}
\mathbf E\int_0^T\|E_n(t)\|_1\,dt
       \le C(\epsilon+e^{-T})\,V^{-1}\int_0^T\mathbf E d(t)\,dt+o_{n_{\rm cp}}(1).
\label{eq:Y10}\end{equation}

Indeed $\int_x d_i(f_{R,x})\le d_i(X)$ by \eqref{eq:Y3}. Thus one
uses \eqref{eq:SC9} only with the physical data. The terminal bound is
\begin{equation}
\mathbf E\|Q_n(T)\|_1 \le C R^2(1+\log N)e^{-T}
\label{eq:Y11}\end{equation}
for the physical clock. This uses \eqref{eq:Y3} and the separate
terminal aperture bound \eqref{eq:HG1}. For the initial values put $\mathcal B_{n,x}=Q_{n,x}(0)-(P_n*d_\bullet(0))(x)$, where $d_\bullet$ denotes the site field $d_j(X)$, including zeros. Then
\begin{equation}
\mathbf E\|\mathcal B_n\|_1\le
                \frac{C}{RV}\sqrt{\mathbf E F^{(4)}(0)\,\mathbf E d(0)}
\label{eq:Y12}\end{equation}
by \eqref{eq:Y3} and Cauchy--Schwarz. In \S\ref{step:FA2} we
choose $1\le R\le N$ so that the right sides of both estimates are
exponentially small, using the initial mean and fourth moment, the
side bound and the duration of the clock.

\subsection{Order of the tests and jump variance}\label{sec:LL}
To count nearby rows that send appreciable weight across a given radius, we need to discard all other pairs from a difference of sphere energies. Pairing the two Laplace parameters in the torus integral proves the required order \eqref{eq:LL4} separately for each pair. Averaging the larger test over a wider region then makes the martingale cost small even when we retain only centers chosen from the final configuration.

\subsubsection{Notation and conclusions}\label{step:LL1}

Use the chord distance $r$ of \eqref{eq:Y1}. For $R=2^n$, $r_0=2^m$ with $0\le m<n\le n_{\max}$ and $R\le N$ put
\[
K_{n,m}=\lambda_{2^n}*\cdots *\lambda_{2^{m+1}},\qquad
 P_n=K_{n,m}*P_m,\qquad
 B_{n,m}(t,x)=Q_{n,x}(t)-(K_{n,m}*Q_m(t))(x).
\]

The two-index kernels $K_{n,m}$ are distinct from the energy scale $K$. A field with site indices in a convolution is an atomic measure. Write
\[
\mathcal N_j(R;A,\delta)=
     \sum_{i:\,r_{ij}\le AR,\ q_i(R)\ge\delta}\alpha_i,\qquad
 q_i(R)=\sum_k P_{ik}\min(1,r_{ik}^2/R^2).
\]

Here $P_{ik}=W_{ik}/\alpha_i$ includes the diagonal, $W_{ik}=|(S-I)_{ik}|^2$, and the state can depend on $t$. The fixed parameters are $A\ge1$, $0<\delta<1$. One may replace the distance in the ball by the physical max distance at the price of a fixed increase in $A$.

For each ordered pair the contribution to $B_{n,m}$ is nonnegative.
For any fixed $A_1\ge1$ there exists $h=h(A,A_1,\delta)$ such that for $n-m\ge h$ and $r_{xj}\le A_1 R$,
\begin{equation}
\mathcal N_j(R;A,\delta)\le C B_{n,m}(t,x).
\label{eq:LL2}\end{equation}
The comparison is deterministic at every state.

\subsubsection{Pairwise monotonicity on the torus}\label{step:LL2}

For $s>0$ write
\[
k_s(x;i,j)=r_{ij}^2\sqrt{\lambda_s(x-i)\lambda_s(x-j)},\qquad
 \lambda_s(x-i)=\frac{4c_s^2s^2}{(s^2+r_{xi}^2)^2}.
\]

The identity \eqref{eq:Y2} gives $d(f_{s,x})=\sum W_{ij}k_s(x;i,j)$. For $0<a<R$ we have the pointwise inequality
\begin{equation}
\lambda_a*k_R(\,\cdot\,;i,j)
                    \ \ge\ \lambda_R*k_a(\,\cdot\,;i,j) .
\label{eq:LL4}\end{equation}

Indeed the case $r_{ij}=0$ is immediate. Cancel the common positive factor $16c_a^2 c_R^2 a^2R^2 r_{ij}^2$. The left side at $x$ becomes
\[
\int_y
       \frac{1}{(a^2+r_{xy}^2)^2(R^2+r_{iy}^2)(R^2+r_{jy}^2)}
\]
and the right side interchanges $a$ and $R$. Combine the last two factors by
$(BC)^{-1}=\int_0^1(\tau B+(1-\tau)C)^{-2}\,d\tau$.
Use $z^{-2}=\int_0^\infty s e^{-sz}ds$ on each squared inverse and write the two parameters as $pu,p(1-u)$, with $p>0$, $0<u<1$. The measure is $p^3u(1-u)\,du\,dp\,d\tau$. The remaining integrand for the left side is
\[
e^{-p(ua^2+(1-u)R^2)}\,\mathcal C(u),\qquad
 \mathcal C(u)=\int_y
 e^{-p\{u r_{xy}^2+(1-u)(\tau r_{iy}^2+(1-\tau)r_{jy}^2)\}} .
\]

For each $p,\tau$ we claim $\mathcal C(u)\ge\mathcal C(1-u)$ at $u\ge1/2$. To prove this put $z_{i,\nu}=\exp(2\pi\mathrm i i_\nu/N)$ with the analogous notation for every position, and $w_\nu=\tau z_{i,\nu}+(1-\tau)z_{j,\nu}$. For $\beta=2p(N/\pi)^2$, integration in the two angular coordinates gives
\[
\mathcal C(u)=V e^{-2\beta}
   \prod_{\nu=1}^2 I_0\!\left(\beta|u z_{x,\nu}+(1-u) w_\nu|\right),
 \qquad
 I_0(t)=\frac1{2\pi}\int_0^{2\pi}e^{t\cos v}\,dv .
\]

The function $I_0$ is increasing for $t\ge0$ by pairing opposite angles. In each coordinate the difference of the two squared moduli under the interchange is
$(2u-1)(1-|w_\nu|^2)\ge0$, proving the claim. The difference of the exponential factors under $u\mapsto1-u$ is also nonnegative for $u\ge1/2$. Pairing the two halves in the difference of the integrals proves \eqref{eq:LL4}. All integrals before subtraction are finite by positivity of the scales.

To apply \eqref{eq:LL4}, extract from $P_{n-1}$ the factor $\lambda_{r_0}$, leaving the probability kernel
$\lambda_{2^{n-1}}*\cdots *\lambda_{2^{m+1}}*P_{m-1}$ with empty
products allowed. The same kernel remains after extracting $\lambda_R$
from $K_{n,m}*P_{m-1}$. This gives nonnegativity separately for each
pair in $B_{n,m}$.

\subsubsection{Lower bound for the local aperture}\label{step:LL3}

The chord translation metric satisfies the triangle inequality. Uniformly for $1\le s\le N$,
$\int r_{x0}\lambda_s(x)\,dx\le C s$
by the formula for $\lambda_s$ and the two-dimensional volume bound. Under convolution with $P_{n-1}$ the displacement therefore has mean at most $CR$. In particular at least half the mass lies in a fixed multiple of the ball of radius $R$.

Consider a pair $i,k$ with $r_{xi}\le A_2R$ and $r_{ik}\ge\delta_1 R$, for fixed $A_2<\infty$ and $\delta_1>0$. On the preceding ball of integration one has $r_{yi}\le (A_2+C)R$ and $r_{yk}\le (A_2+C)R+r_{ik}$. The explicit kernel shows
\[
(P_{n-1}*k_R(\,\cdot\,;i,k))(x)\ge c(A_2,\delta_1)>0 .
\]

For the other kernel, the triangle inequality gives
\[
k_{r_0}(y;i,k)
       \le C\sum_{l\in\{i,k\}}\frac{r_0^2}{r_0^2+r_{yl}^2}.
\]

The probability kernel $K_{n,m}*P_{m-1}$ contains the $\lambda_R$ factor and has density bounded by $C/R^2$. For each $l$ integrate over $r_{yl}\le R$ using this bound and use the uniform bound on the integrand outside. Thus
\[
(K_{n,m}*P_{m-1}*k_{r_0}(\,\cdot\,;i,k))(x)
        \le C(r_0/R)^2(1+\log(R/r_0)).
\]

The last expression is at most half the previous lower bound for $n-m$ sufficiently large.

Take $A_2=A+A_1$ and $\delta_1=\sqrt{\delta/2}$. If $q_i(R)\ge\delta$, the row probability on lengths at least $\delta_1R$ is at least $\delta/2$. Sum the resulting pairwise lower bounds over these lengths, and then over all $i$ counted by $\mathcal N_j$. Pairwise nonnegativity on the complement proves \eqref{eq:LL2}.

For any subset of rows $\mathcal D$ and fixed $A_3$, we also have
\begin{equation}
 \left(P_{n-1}*\sum_{j\in\mathcal D}Z_j(f_{R,\cdot})\right)(x)
 \ge c(A_3)\sum_{j\in\mathcal D:\ r_{xj}\le A_3R}\alpha_j q_j(R)^2 .
\label{eq:LL5}\end{equation}
Indeed on the ball of integration carrying half the mass of $P_{n-1}$
the same formula gives $k_R(y;j,k)\ge c(A_3)\min(1,r_{jk}^2/R^2)$
for these $j$, simultaneously for all $k$. Now apply \eqref{eq:Y7}.

\subsubsection{An upper comparison}\label{step:LL4}

At every state $0\le Q_n\le P_n*d_\bullet$. In fact
$k_R(y;i,j)\le r_{ij}^2(\lambda_R(y-i)+\lambda_R(y-j))/2$.
Sum using the symmetry of $W$ and convolve with $P_{n-1}$.
In particular the initial error $\mathcal B_n$ of \eqref{eq:Y12}
is nonpositive.

\subsubsection{Variance after spatial averaging}\label{step:LL6}

Fix $1\le R\le L\le N$ and a deterministic probability density $g$ on the continuous torus with $\|g\|_\infty\le C_0 L^{-2}$. Examples are translates of $\lambda_L*P_{n-1}$ and $K_{l,n}*P_{n-1}$ when $2^n=R<2^l=L$. In this section use the Hilbert space data
\[
X_i^g=\big(f_{R,x}(i)-(0,-c_R)\big)_x\in L^2(g(x)\,dx;\mathbb R^5),
  \qquad b_{R,L}=(R/L)^2(1+\log(L/R)).
\]

Only the finite dimensional span of these vectors is needed. Since the squared distance to the south pole is $4c_R^2 R^2/(R^2+r_{xi}^2)$, integration on $r_{xi}\le L$ using the density bound and on its complement using total mass gives $\sup_i\|X_i^g\|^2\le C b_{R,L}$. Quantities quadratic in the data and invariant under translation of all the vectors are exactly their averages against $g$. In particular $d_g=d(X^g)=\int g(x)d(f_{R,x})\,dx$.

Use these data on all surviving copies. For
$A\in\{d_g,V_0(\theta),V_1^\land(\theta)\}$ freeze the scores of
\eqref{eq:SG1} immediately before each jump and omit the closing label
from the new value. Uniformly over predictable scores,
\begin{equation}
 \Gamma_{\rm fr}(A)=\sum_{j\ {\rm active}}\mathsf E_j|\Delta_j^{\rm fr} A|^2
                  \le C b_{R,L}d_g .
\label{eq:LL8}\end{equation}
Only the jumps with frozen scores are compensated. Changes of the scores
on surviving copies are treated separately.

For the proof write $j$ for a closing copy, omit hats on copy quantities
and put $b=C b_{R,L}$. The matrix $S$ here includes the residuals,
$W_{ac}=|S_{ac}|^2$, $\varpi_a=1-W_{aa}$, $Y=SXS^*-X$,
$D_a=Y_{aa}$ and $d_a=\sum_c\|Y_{ac}\|^2$. Put
\[
 H_j^*=\sum_{a\ne j}W_{aj}d_a/\varpi_a,\qquad
 d_j,H_j^*\le4b\varpi_j,\qquad \|D_j\|^2\le\varpi_jd_j .
\]
Summing also over residuals gives $\sum_j H_j^*=\sum_jd_j=d_g$.
A decoupled label makes no change. Otherwise the trace identity gives
$|\Delta_jd_g|\le C|\gamma|d_j$. On survivors put $s_a=S_{aj}$ and
$v_a=Y_{ja}$. In \eqref{eq:SB20} we have
$\|s\|^2=\varpi_j$ and $\|v\|^2\le d_j$, hence
\[
 \sum_{a\ne j}\|\Delta D_a\|\le C|\gamma|\sqrt{\varpi_jd_j},
 \quad \|\Delta Y\|_{\rm HS}^2\le C|\gamma|^2\varpi_jd_j,
 \quad |\Delta\varpi_a|\le4|\gamma|W_{aj}.
\]
The last inequality follows by taking the difference of the squared
diagonal moduli. For $z_a=D_a/\varpi_a$ the change of
$\|D_a\|^2/\varpi_a$ is
$(z'_a+z_a)\cdot\Delta D_a-(z'_a\cdot z_a)\Delta\varpi_a$,
including at zero final aperture. Use
$\|z_a\|,\|z'_a\|\le2\sqrt b$ and
$\sum_{a\ne j}W_{aj}\|z_a\|^2\le H_j^*$. Including the removed row,
\[
 |\Delta_j^{\rm fr}V_0|\le d_j+
         C\sqrt b\,|\gamma|\sqrt{\varpi_j(d_j+H_j^*)}.
\]

For distinct survivors,
\[
 |\Delta h_{ac}|\le C|\gamma|(W_{aj}/\varpi_a+W_{cj}/\varpi_c).
\]
When the right side without $C$ is small it controls both relative
aperture changes and the change of $S_{ac}/\sqrt{\varpi_a\varpi_c}$
before renormalization. Use that $|z|^2/(1+|z|^2)$ is Lipschitz with
bounded derivative in $\log |z|$. Otherwise use $0\le h\le1$.
The sum of $|\Delta h_{ac}|\|Y'_{ac}\|^2$ thus costs
$C|\gamma|H_j^*+2\|\Delta Y\|_{\rm HS}^2$.
For the old weights the symmetric matrix $T_{ac}=h_{ac}\|Y_{ac}\|$
with diagonal zero has norm at most $2\sqrt b$, since
\[
 \sum_c T_{ac}\sqrt{\varpi_c}
 \le\sqrt{d_a}\left(\sum_c h_{ac}^2\varpi_c\right)^{1/2}
 \le 2\sqrt{b\varpi_a}
\]
by $\sum_{c\ne a} W_{ac}/\varpi_a\le1$ and Schur's test.
Pairing $T$ with the absolute products in \eqref{eq:SB20}
costs $C\sqrt b|\gamma|\sqrt{\varpi_jd_j}$, using $|\gamma|\varpi_j\le2$.
The quadratic terms cost at most $\|\Delta Y\|_{\rm HS}^2$ and
the disappearing pairs at most $2d_j$. Since
$d_j,H_j^*\le4b\varpi_j$, we obtain
\[
 |\Delta_j^{\rm fr}V_1^\land|\le 2d_j+
               C\sqrt b\,|\gamma|\sqrt{\varpi_j(d_j+H_j^*)}.
\]
Every estimate used absolute values before dropping the scores.
By $\mathsf E_j|\gamma|^2\le2/\varpi_j$ the three conditional second
moments are at most $Cb(d_j+H_j^*)$. Summing proves \eqref{eq:LL8}.
\subsection{Tests and scores for moving thresholds}\label{sec:SG}

The generator in \eqref{eq:SG2} acts on the sphere data, but the rows
of interest are selected by their physical mean squared steps $e_i$.
Keeping a decaying score after a row drops below the threshold avoids
a negative jump in either observable.

\subsubsection{Spatial averaging before event selection}\label{step:SG1}

Write $\mathfrak f=\sup_{s\le T}\mathbf E d(X)(s)/V$. For
$R=2^n\le L\le N$ let $g$ be a deterministic probability density with
$\|g\|_\infty\le C/L^2$. At a center $y$ use the Hilbert space test
$X'=X'_{n,y}$ of \S\ref{step:LL6} with probability measure
\begin{equation}
G_{n,y}(dx)=(g*P_{n-1})(y-x)\,dx .
\label{eq:SG5}\end{equation}
Primes on energies, centroids and variations will refer to $X'$.
Their values are the corresponding center averages by linearity in
the Gram matrix. In particular $d(X')=(g*Q_n)(y)$ and
$\int_y d_i(X')\,dy\le d_i(X)$ by \eqref{eq:Y3}.
For any events $\mathcal A_y$ measurable in the trajectory and center,
and a deterministic terminal time $t\le T$, set
\[
 \langle H\rangle=V^{-1}\int_y\mathbf E[\mathbf1_{\mathcal A_y}H_y],
 \qquad \langle\!\langle H\rangle\!\rangle=\int_0^t\langle H(s)\rangle\,ds .
\]
Write $\langle\cdot\rangle_{\rm all}$ for the unrestricted average.
For the martingale $M_A$ compensating any of the three frozen-score
increments in \eqref{eq:LL8},
\begin{equation}
 \langle|M_A(t)|\rangle_{\rm all}
 \le C (R/L)\sqrt{(1+\log(L/R))\,T\mathfrak f}.
\label{eq:SG10}\end{equation}
This follows by the isometry and Cauchy--Schwarz since
$\langle d(X')\rangle_{\rm all}\le\mathfrak f$.
Compensation always uses the original law. Event indicators enter
only after the jump identities are integrated.

\subsubsection{Aperture of the selected rows}\label{step:SG2}

Let $r(s)>0$ be a deterministic nondecreasing step function on $[0,t]$
with $r(s)/r(v)\le 2^{C_1(1+s-v)}$ for $v\le s$. A site $i$ has
score $\theta_i(s;r)=1$ when $e_i(s)\ge r(s)^2$. Otherwise the score
decays at rate $C_5$ from its last visit, starting at zero if there
was no visit. In particular an upward step of $r$ never resets a
score downwards. Use the site scores on ordinary copies and their
left limits for the frozen jumps. Subsequent refreshes only increase
$V_0$ and $V_1^\land$. Between jumps each observable has derivative
at least $-2C_5$ times its value, and $r'\le r$ gives
$\theta(r')\ge\theta(r)$.

For $C_5$ sufficiently large depending only on $C_1$ and the cutoff
regularity,
\begin{equation}
 \frac1V\mathbf E\sum_i\theta_i(s;r)\alpha_i(s)
 \le C\mathfrak f/r(s)^2 .
\label{eq:FV2}\end{equation}
At every state
\begin{equation}
\mathcal L\alpha_i\le C\alpha_i,\qquad
               \sum_i(\mathcal L d_i)_+\le C d.
\label{eq:SG4}\end{equation}

For the first bound use \eqref{eq:H4} with $\mathsf E_j U=\varpi\mu_j$.
The increase summed over copies is bounded by $C\sum_j W_{ij}$.
For the second, discard the outer contractions $\sqrt{\nu_i\nu_k}$
in the new squared entries. The means of the linear increments
sum to $B[\omega\mu]B$ on the matrix side. Its squared Hilbert--Schmidt
norm with weights $r_{ik}^2$ is at most $Cd$ by \S\ref{step:SH3}.
Pairing in absolute value against the old entries costs $Cd$.
By \eqref{eq:SH5} the quadratic terms cost at most
$C\sum_{ijk}W_{ij}P_{jk}r_{ik}^2\le Cd$.

On each unit interval starting at an integer $v\le s$ and truncated
at $s$, let $\tau_i$ be the first hit of $e_i\ge r(v)^2$, using
the right endpoint on failure. Compensation up to these bounded
stopping times and \eqref{eq:SG4} give
\[
 r(v)^2\sum_i\mathbf E[\mathbf1_{\rm hit}\alpha_i(\tau_i)]
 \le\sum_i\mathbf E d_i(\tau_i)
 \le f(v)+C\int_v^{\min(v+1,s)}f(w)\,dw.
\]
On a hit the expected aperture at $s$ conditional on the stopped
state is at most $e^{C(s-v)}\alpha_i(\tau_i)$ by \eqref{eq:SG4}.
Each score is bounded by the sum of these hit indicators times
$e^{-C_5(s-v-1)_+}$. Multiply by $r(s)^2$, use the assumed growth
bound and sum with $C_5>C+2C_1\log2+1$. This proves \eqref{eq:FV2}.

\subsubsection{Errors in the two generator bounds}\label{step:SG3}

With physical scores $\theta=\theta(r)$ and $\theta^+=\theta(r')$
at ordered curves $r'\le r$, \eqref{eq:SG2} for $X'$ has errors
\begin{equation}
\begin{aligned}
 \langle\!\langle\mathcal H'+\mathcal R'\rangle\!\rangle
      &\le C\epsilon(1+T)\mathfrak f,\\
 \langle\!\langle L_*(\theta,\theta^+)\rangle\!\rangle
      &\le C T\mathfrak f\sup_{s\le t}(r'(s)/r(s))^2 .
\end{aligned}
\label{eq:SG6}\end{equation}
Drop the indicators. Both angular errors of \eqref{eq:SB5} are
nonnegative linear combinations of the test row energies with
coefficients independent of $y$. Integrating over $y$ bounds them
by the physical errors, so \eqref{eq:SB2} and \eqref{eq:SB6} apply.
For the second bound, a copy $b$ above a site $j$ with
$\theta_b^+<1$ has $e_j<(r')^2$, whence
$\int_y\widehat d'_b\,dy\le p_jd_j\le C(r')^2\varpi_b$.
Use $\sum_b\varpi_b\widehat P_{ba}\le\varpi_a$ and
$\sum_a\theta_a\varpi_a\le\sum_i\theta_i\alpha_i$ in
\eqref{eq:SG1}, then apply \eqref{eq:FV2}.
\subsection{A moving threshold}\label{sec:FV}

The upper scale $R_m$ is fixed. Its terminal energy may still be large.
On the scored rows we can subtract a smaller test at the current lower
scale, whose contribution is controlled by \eqref{eq:FV2}.

\subsubsection{The estimate}\label{step:FV1}

Assume $T,\log N,\mathfrak f\le\mathcal B^{C_0}$, with
$\mathcal B=\exp((\log K)^4)$, and take the accuracy in \eqref{eq:SB2}
sufficiently high for each prescribed power below. Keep $0<\tau\le e^{-2T}$.
Write $R_k=2^k$. Fix $t\le T$, $R_m\le N$ and an integer-valued nondecreasing
curve $b(s)\in[0,m]$ with
\[
b(s)-b(v)\le C_1(1+s-v)\qquad (0\le v\le s\le t).
\]

Take $X'_y$ from \eqref{eq:SG5} at $n=m$, with $\mathcal B^{C_2} R_m\le L\le N$,
and fix $C_3\ge0$, $P_{\rm err}>0$. Write $K_{m,m}=\delta_0$ and
\[
\begin{aligned}
 B_{m,b}(s)&=Q_m(s)-K_{m,b(s)}* Q_{b(s)}(s),\\
 Z_{m,>}(s)&=P_{m-1}*\sum_{i:e_i(s)\ge {\mathcal B}^{C_3}R_{b(s)}^2}
                          Z_i(f_{R_m,\cdot})(s).
 \end{aligned}
\]

Take $h_{\rm v}=\lceil C_4\log^2\mathcal B\rceil$ and
$r_*(s)=2^{h_{\rm v}}R_{b(s)}$. In the aggregate variations of \eqref{eq:SB1}
at $X'_y$, restrict $Z'_{0,\ge}$ to rows with physical $e_i\ge r_*(s)^2$,
$Z'_{1,\ge}$ to pairs with at least one such endpoint, and $Z'_{+,\ge}$
to triples with both outer endpoints satisfying this condition.
For sufficiently large $C_2,C_4$ one has
\begin{equation}
\boxed{\displaystyle
 \left\langle\!\left\langle Z'_{0,\ge}+Z'_{1,\ge}+Z'_{+,\ge}
          \right\rangle\!\right\rangle
 \le C\left\langle g*B_{m,b}(t)\right\rangle
      +C\left\langle\!\left\langle g*Z_{m,>}\right\rangle\!\right\rangle
           +{\mathcal B}^{-P_{\rm err}}+o_{n_{\rm cp}}(1).}
\label{eq:FV1}\end{equation}
The constant on the main terms depends only on the speed bound and
the clock regularity. The estimate is uniform in the deterministic
curve, terminal time and events. It therefore survives averaging over
such parameters with a common sufficiently large $n_{\rm cp}$.

\subsubsection{Terminal terms}\label{step:FV2}

Fix $D_{\rm v}>P_{\rm err}+3C_0+10$, $k_*=\lceil D_{\rm v}\log_2\mathcal B\rceil$ and set
$r_k=r_*\mathcal B^{-D_{\rm v}k}$ for $0\le k\le k_*$. Increase $C_4$
so $r_{k_*}(s)\ge\mathcal B^{D_{\rm v}+C_3}R_{b(s)}$. All curves have the
same speed bound, so they use a common decay rate. Write
$\theta^{(k)}=\theta(r_k)$.

By row summation and \eqref{eq:SB11}, both $V_0$ and $V_1^\land$ at
$t$ are bounded by $C\sum_i\theta_i^{(k)}d_i(X'_y)$. Subtract from
each row its smaller test at $b(t)$ averaged with
$g*K_{m,b(t)}*P_{b(t)-1}$. The difference is nonnegative for each
ordered pair by \eqref{eq:LL4}, hence its scored sum is bounded by
$g*B_{m,b}(t)$. For the smaller test drop the event and integrate
over $y$. The integrated row energy is at most
$C(1+\log N)R_{b(t)}^2\alpha_i$ by \eqref{eq:Y3}, so the remaining
cost by \eqref{eq:FV2} is
\[
 C(1+\log N)\mathfrak f\,R_{b(t)}^2/r_k(t)^2
              \le C(1+\log N)\mathfrak f\mathcal B^{-2D_{\rm v}}.
\]

\subsubsection{Centroids and integration}\label{step:FV3}

In $V_*$ the weight on the centroid of copy $b$ is
$\theta_b^{(k)}+\sum_a\theta_a^{(k)}\widehat P_{ba}\le2$.
For a copy above $j$, its squared test centroid divided by its
aperture is at most $C p_j Z_j(X'_y)$ by \eqref{eq:SB11}.
Rows above the cutoff in $Z_{m,>}$ therefore cost at most
$C(g*Z_{m,>})(y)$. For the remaining ones drop the event. Their
integrated copy energies are bounded by
$C\mathcal B^{C_3}R_{b(s)}^2\varpi_b$. Sum the weights using
$\sum_b\varpi_b\widehat P_{ba}\le\varpi_a$ and \eqref{eq:FV2} to get
\begin{equation}
 \langle\!\langle V_*(\theta^{(k)})\rangle\!\rangle
 \le C\langle\!\langle g*Z_{m,>}\rangle\!\rangle+
        C T\mathfrak f\,\mathcal B^{-2D_{\rm v}}.
\label{eq:FV3}\end{equation}

Let $B_*$ denote the sum of the two averaged terms in \eqref{eq:FV1}
without their constants. Apply the first line of \eqref{eq:SG2} to
$V_0(\theta^{(k)})$ at $X'_y$. Upon integration the initial value and
score refreshes can be dropped by nonnegativity. The continuous score
decay costs at most $2C_5 V_*$ in the integrand. The terminal term was
bounded in \S\ref{step:FV2}, and the absolute martingale cost is at
most $\mathcal B^{-P_{\rm err}-3}$ by \eqref{eq:SG10} for large $C_2$.
Use \eqref{eq:FV3}, \eqref{eq:SG6} and
$\epsilon(1+T)\mathfrak f\le\mathcal B^{-P_{\rm err}-3}$ to conclude that
\[
 \langle\!\langle V_1^\lor(\theta^{(k)})\rangle\!\rangle
                    \le C(B_*+\mathcal B^{-P_{\rm err}-3}).
\]
For $k<k_*$ apply the second line of \eqref{eq:SG2} with these scores
and $\theta^+=\theta^{(k+1)}$. Use $V_1^\land\le V_1^\lor$ for the
decay cost and \eqref{eq:SG6} with ratio $\mathcal B^{-D_{\rm v}}$.
Choosing $\eta$ once gives
\[
 \langle\!\langle V_+(\theta^{(k)})\rangle\!\rangle
 \le C(B_*+\mathcal B^{-P_{\rm err}-3})
     +\tfrac12\langle\!\langle V_+(\theta^{(k+1)})\rangle\!\rangle .
\]
Iterate since $V_+\le d(X'_y)$ and $2^{-k_*}T\mathfrak f\le\mathcal B^{-P_{\rm err}-3}$.
The first variation is covered by $V_0\le V_*$. Apply
\S\ref{step:SB5} at $k=0$ to obtain \eqref{eq:FV1}.

We may also include in \eqref{eq:FV1} all triples with middle row
$e_j\ge\mathcal B^{2D_{\rm v}}r_*^2$ and one outer row below threshold.
Indeed for a low outer index $k$ use
\[
\frac{u_{ij}u_{jk}}{1+u_{ij}+u_{jk}}\le u_{jk},
 \qquad \sum_i|Y'_{ik}|^2=d_k(X'_y).
\]
After integration in $y$ the last sum contributes at most
$r_*^2\alpha_k$. Since $\sum_k\alpha_k u_{jk}\le1$, summing over
high $j$ costs at most $\mathcal B^{-2D_{\rm v}}d(X)$ at each time.
This also controls the product kernel
$\alpha_j h_{ij}h_{jk}\le\alpha_j u_{ij}u_{jk}/(1+u_{ij}+u_{jk})$.

\subsubsection{An initial bound for selected centers}\label{step:FV4}

Keep the event convention and the smoothing density $g$ of
\S\ref{step:SG1}, with $R_m\le L\le N$.
Write $Q_z^{\rm box}(l_0,0)$ for the average of $d_i(X)(0)$ over
the lattice square of side $l_0$ at $z$, and suppose $l_0\le R_m$.
Let $p_{\mathcal A}=V^{-1}\int_y\Pr(\mathcal A_y)\,dy$ and, for
a uniform lattice center $z$, put
$\delta_0^{\rm box}=\mathbf E_z(Q_z^{\rm box}(l_0,0)-C_{\rm box}K)_+$,
including the initial randomness. At any deterministic $t\le T$,
\begin{equation}
\begin{aligned}
 \langle g*Q_m(t)\rangle+2\langle\!\langle g*Z_m\rangle\!\rangle
 \le{}& C C_{\rm box}K p_{\mathcal A}+C\delta_0^{\rm box}
      +C(\epsilon+e^{-T})T\mathfrak f\\
      &+C(R_m/L)\sqrt{(1+\log(L/R_m))T\mathfrak f}+o_{n_{\rm cp}}(1).
\end{aligned}
\label{eq:FV4}\end{equation}
Indeed integrate \eqref{eq:Y9} at scale $m$ and convolve with $g$.
The angular cost follows from \eqref{eq:Y10}, and the martingale is
the one for $d(X'_y)$ in \eqref{eq:SG10}. By \S\ref{step:LL4}
the initial field is bounded by $g*P_m*d_\bullet(0)$.
Translating the factor $\lambda_{R_m}$ by $O(l_0)$ changes its value
by at most a fixed factor, so averaging over the square gives
\[
(g*P_m*d_\bullet(0))(y)
 \le C\sum_{z\in\mathbb Z_N^2}(g*P_m)(y-z) Q_z^{\rm box}(l_0,0).
\]
The lattice sum of the kernel is bounded by comparison with its
integral over unit squares. The constant part of the box average
therefore costs $C C_{\rm box}K p_{\mathcal A}$.
For the positive excess drop the event and integrate over $y$,
which gives $C\delta_0^{\rm box}$ by kernel normalization.

\clearpage
\section{Aperture and entropy of the transmitted power}\label{sec:entropy}

\subsection{Local aperture on a time interval}\label{sec:FC}
At height $H$ the spatial estimate can tolerate active aperture of order $\sqrt{KH}$ near a row carrying a long step. Comparing two scales cancels the leading centroid losses of the small rows and retains the full loss from the large rows with a negative sign in \eqref{eq:FC4}. The same loss controls the martingale fluctuations over the entire time interval, which bounds the energy of rows exceeding this aperture even when the test radius moves.

\subsubsection{Prefix estimate}\label{step:FC1}

Use the independent copy clock of \S\ref{step:Y3}, including
$\tau\le e^{-2T}$ and the unconditional angular bound \eqref{eq:SC3}.
Keep the row notation of \S\ref{step:Y1}, with $d_j=d_j(X)$,
$d=\sum_jd_j$, the fields $Q_l,Z_l$ of \S\ref{step:Y3}
and the kernels $K_{n,k}$ of \S\ref{step:LL1}. Fix $A\ge1$, $0<\delta<1$. Recall that the aperture in
\eqref{eq:LL2} is
\[
 \mathcal N_j(R;A,\delta)=
 \sum_{i:\,r_{ij}\le AR,\ q_i(R)\ge\delta}\alpha_i,\qquad
 q_i(R)=\sum_kP_{ik}\min(1,r_{ik}^2/R^2).
\]
Write $\langle u\rangle=V^{-1}\mathbf E\int u(x)\,dx$,
$\mathscr D=V^{-1}\int_0^T\mathbf E d(s)\,ds$ and
$\mathcal B=\exp((\log K)^4)$. Fix $G\ge500$.
At $R_l=2^l\in[1,N]$ retain the contribution to $Z_l$ from rows
whose physical second moment reaches the indicated threshold,
\[
\begin{gathered}
 F_l^*=P_{l-1}*\sum_{j:\ e_j\ge {\mathcal B}^{-100}R_l^2} Z_j(f_{R_l,\cdot}),
 \qquad J_l^*(s)=\int_0^s F_l^*(v)\,dv .
 \end{gathered}
\]

Fix $n$ with $2^n\le N$ and $k=n-\lceil2G\log_2 {\mathcal B}\rceil\ge0$. Let $s_k\in[0,T]$ be deterministic. Assume for $g_k=\lambda_{R_k {\mathcal B}^G}$, $H>0$, and $\epsilon_H\ge0$ that
\begin{equation}
\left\langle\big(g_k*J_k^*(s_k)-H\big)_+\right\rangle
                                    \le \epsilon_H.
\label{eq:FC1}\end{equation}

For sufficiently large $K$ we have $n-k\ge h(A,1,\delta)$ as
required for \eqref{eq:LL2} at centers within $R_n$ of a tested row.
For $H\le C_H K$ write $D_H=\sqrt{KH}$. There are fixed $K_{\rm ap},c,C>0$ depending only on $A,\delta,C_H$ and the uniform clock constants such that
\begin{equation}
\begin{aligned}
 &\frac1V\mathbf E\int_0^{s_k}\sum_j R_n^2\alpha_j q_j(R_n)^2
       \mathbf{1}_{\{\mathcal N_j(R_n;A,\delta)>K_{\rm ap}D_H\}}\,ds\\
 &\qquad\le C\left(\epsilon_H+e^{-cD_H}
        +\left\langle P_k*d_\bullet(0)-Q_k(0)\right\rangle
        +({\mathcal B}^{-50}+\epsilon+e^{-T})\mathscr D\right)+o_{n_{\rm cp}}(1).
 \end{aligned}
\label{eq:FC2}\end{equation}

The error $o_{n_{\rm cp}}(1)$ tends to zero at fixed finite inputs, uniformly
in the deterministic prefix.

\subsubsection{Subtracting the low-row losses}\label{step:FC2}

Set $\mathcal K=K_{n,k}$. Pairwise positivity \eqref{eq:LL4} gives
\[
B_{n,k}(s)=Q_n(s)-\mathcal K*Q_k(s)\ge0 .
\]

Since $Q_l\le P_l*d_\bullet$ by \S\ref{step:LL4},
\[
B_{n,k}(0)\le\mathcal K*A_k^0,\qquad
                  A_k^0=P_k*d_\bullet(0)-Q_k(0)\ge0 .
\]

For a low row $e_j<{\mathcal B}^{-100}R_l^2$, the differential approximation in \eqref{eq:Y2} yields, pointwise in $x$,
\[
\left|D_j(f_{R_l,x})-d f_{R_l,x}(X_j)D_j(X)\right|
       \le C\sqrt{\lambda_{R_l}(x-j)}\,\alpha_j e_j/R_l .
\]

The linear part has norm at most $\sqrt{\lambda_{R_l}(x-j)}\,\alpha_j\sqrt{e_j}$, since the differential is a scaled isometry. Squaring and dividing by $\alpha_j$ gives
\begin{equation}
\left|Z_j(f_{R_l,x})-\lambda_{R_l}(x-j) Z_j(X)\right|
                 \le C {\mathcal B}^{-50}\lambda_{R_l}(x-j)d_j.
\label{eq:FC3}\end{equation}

The low set at $k$ lies in the low set at $n$. Applying \eqref{eq:FC3} at the two scales, and using $\mathcal K*P_k=P_n$, gives the signed pointwise bound
\begin{equation}
\mathcal K*Z_k-Z_n
          \le\mathcal K*F_k^*-F_n^*+C {\mathcal B}^{-50}P_n*d_\bullet .
\label{eq:FC4}\end{equation}

The extra low rows at $n$ have a nonpositive contribution from their linearized losses. This allows the entire $F_n^*$ to remain on the right with negative sign.

\subsubsection{Martingales with the large-row compensator}\label{step:FC3}

For $l=k,n$ use the drift calculation \eqref{eq:Y9},
\begin{equation}
dQ_l(s)=(-2Z_l(s)+\mathcal E_l(s))\,ds+dM_l(s),\qquad
  \left\langle\int_0^{s_k}|\mathcal E_l(s)|\,ds\right\rangle
              \le C(\epsilon+e^{-T})\mathscr D+o_{n_{\rm cp}}(1).
\label{eq:FC5}\end{equation}

The integrated error is \eqref{eq:Y10}. By \eqref{eq:Y9} the jumps
are absolutely bounded and their conditional squared rate satisfies
\begin{equation}
\Gamma(Q_l)(s,x)
       \le C F_l^*(s,x)+C {\mathcal B}^{-100}(P_l*d_\bullet(s))(x).
\label{eq:FC6}\end{equation}

Indeed, in the bound of \eqref{eq:Y9} before convolution write
$f=f_{R_l,x}$. On retained rows \eqref{eq:Y7} gives
$d_j(f)^2/\alpha_j\le C Z_j(f)$.
On the other rows \eqref{eq:Y2} gives
$d_j(f)\le C d_j/R_l^2\le C\mathcal B^{-100}\alpha_j$.
Convolve with $P_{l-1}$ and use $Q_l\le P_l*d_\bullet$.

Write $D_l^{\rm int}(s)=\int_0^s P_l*d_\bullet(v)\,dv$. For each center put
\[
U_l=\sup_{s\le s_k}
       \left(|M_l(s)|-\tfrac12 J_l^*(s)
                           -\tfrac12 {\mathcal B}^{-100}D_l^{\rm int}(s)\right)_+ .
\]

Then $\Pr(U_l(x)>u)\le2e^{-c u}$ for $u\ge0$, uniformly in $x$. In fact bounded jumps give $e^{\pm a z}-1\mp a z\le C a^2 z^2$ for all possible jumps and $0<a\le1$. By \eqref{eq:FC6} the exponential of
\[
\pm a M_l(s)-\tfrac a2\big(J_l^*(s)+{\mathcal B}^{-100}D_l^{\rm int}(s)\big)
\]
is a nonnegative supermartingale for an absolute sufficiently small $a>0$. Use the left limits of the integrands in the compensators, which leave the time integrals unchanged. The maximal inequality proves the tail. The finite-jump expressions give jointly measurable versions, and one only needs the exponential moment at each deterministic center.

\subsubsection{Comparison on the entire prefix}\label{step:FC4}

Set
\[
\begin{aligned}
 X_*&=U_n+\mathcal K*U_k,\\
 Y_*&=\mathcal K*A_k^0+C {\mathcal B}^{-50}D_n^{\rm int}(s_k)
          +\int_0^{s_k}\big(|\mathcal E_n|+\mathcal K*|\mathcal E_k|\big)\,ds .
 \end{aligned}
\]

Subtract the equations \eqref{eq:FC5} after convolution of the smaller scale by $\mathcal K$. The initial comparison, \eqref{eq:FC4}, the two martingale bounds and $\mathcal K*D_k^{\rm int}=D_n^{\rm int}$ give, simultaneously for $s\le s_k$,
\begin{equation}
B_{n,k}(s)+\tfrac32 J_n^*(s)
         \le \tfrac52\mathcal K*J_k^*(s_k)+X_*+Y_* .
\label{eq:FC7}\end{equation}

The enlargement to the full prefix on the right uses nonnegativity of $F_k^*$. Since $B_{n,k}, J_n^*$ are nonnegative, the sum of $\sup_{s\le s_k}B_{n,k}(s)$ and $J_n^*(s_k)$ is bounded by twice this same right side.

The kernel $\mathcal K$ contains the factor $\lambda_{R_n}$. Its values at arguments a distance at most $C_1R_n$ apart are within a fixed factor by the explicit formula in \eqref{eq:Y1} and the triangle inequality, uniformly in the number of factors of $\mathcal K$. The probability density $g_k=\lambda_{R_k{\mathcal B}^G}$ puts at least half its mass within $C_1R_n$ of zero for a fixed $C_1$, since $R_k{\mathcal B}^G\le R_n$ and $\int r_{x0}\lambda_R(x)\,dx\le C R$. Thus
\[
\mathcal K\le C\mathcal K*g_k,\qquad
 \mathcal K*J_k^*(s_k)\le C H+C\mathcal K*(g_k*J_k^*(s_k)-H)_+ .
\]

Define $Y_{\rm err}=Y_*+\mathcal K*(g_k*J_k^*(s_k)-H)_+$. We obtain
\begin{equation}
\begin{aligned}
 \sup_{s\le s_k}B_{n,k}(s)+J_n^*(s_k)&\le C(H+X_*+Y_{\rm err}),\\
 \sup_x\mathbf E e^{c X_*(x)}&\le C,\\
 \langle Y_{\rm err}\rangle&\le\epsilon_H+\langle A_k^0\rangle
                     +C({\mathcal B}^{-50}+\epsilon+e^{-T})\mathscr D+o_{n_{\rm cp}}(1).
 \end{aligned}
\label{eq:FC8}\end{equation}

The exponential moment uses Jensen under the probability convolution followed by Cauchy--Schwarz. The last line uses \eqref{eq:FC1}, \eqref{eq:FC5} and preservation of the spatial integral. The smoothing in \eqref{eq:FC1} has thus been removed only after convolution up to the larger radius. We used no supremum over the times in \eqref{eq:FC1}.

\subsubsection{Integrating the crowded rows}\label{step:FC5}

At a fixed center $x$, \eqref{eq:LL2} gives
$\mathcal N_j(R_n;A,\delta)\le C B_{n,k}(s,x)$ for
$r_{xj}\le R_n$, since the gap exceeds the fixed requirement for
$A,\delta$. On the retained rows \eqref{eq:LL5} gives
\begin{equation}
F_n^*(s,x)\ge c
    \sum_{\substack{j:\ r_{xj}\le R_n\\ e_j\ge {\mathcal B}^{-100}R_n^2}}
                    \alpha_j q_j(R_n)^2 .
\label{eq:FC9}\end{equation}

If at any time in the prefix there is a crowded row with $r_{xj}\le R_n$, meaning $\mathcal N_j(R_n;A,\delta)>K_{\rm ap}D_H$, then \eqref{eq:FC8} gives
\[
K_{\rm ap}D_H+J_n^*(s_k,x)\le C(H+X_*(x)+Y_{\rm err}(x)).
\]

We have $H\le\sqrt{C_H}\,D_H$. Choose $K_{\rm ap}$ large enough to absorb the term $C H$ and then the contribution of $X_*$ on $\{X_*<c_1D_H\}$ for a suitable constant $c_1>0$. It follows from \eqref{eq:FC9}, also when no such row occurs, that
\[
\int_0^{s_k}
   \sum_{\substack{j:\ r_{xj}\le R_n\\ e_j\ge {\mathcal B}^{-100}R_n^2}}
       \alpha_j q_j(R_n)^2\mathbf{1}_{\{\mathcal N_j>K_{\rm ap}D_H\}}\,ds
       \le C X_*(x)\mathbf{1}_{\{X_*(x)\ge c_1D_H\}}+C Y_{\rm err}(x).
\]

Here $\mathcal N_j=\mathcal N_j(R_n;A,\delta)$. Take expectations and integrate the center. Each row occurs on a set of centers of measure at least $c R_n^2$ since $R_n\le N$. The exponential moment in \eqref{eq:FC8} bounds the first mean by $C e^{-cD_H}$. For the omitted low rows $q_j(R_n)\le e_j/R_n^2$ gives $R_n^2\alpha_j q_j(R_n)^2\le {\mathcal B}^{-100}d_j$. This yields \eqref{eq:FC2}. The argument only uses the unconditional angular error in \eqref{eq:FC5}, and allows further arbitrary restrictions of the exceptional summands.

\subsection{A logarithmic estimate for unequal links}\label{sec:FE}
To compare links on the part of the trajectory carrying long steps, we localize the entropy in space and in the logarithm of the step length. Multiplying each displacement from the middle site by the square root of its profile weight recovers the triangle calculation up to an error proportional to the logarithmic slope in \eqref{eq:FE7}. An absolute bound on the resulting martingale permits selection of the relevant centers after the clock has run.

\subsubsection{Setting and conclusion}\label{step:FE1}

Use the same clock and aggregate row notation as in \S\ref{step:FC1}.
Take $T\ge2$. The estimates apply on every deterministic prefix $[0,t_0]$.
In that case use $t_0$ in place of $T$ in the integrals, the supremum over
the trajectory of $b$ and the entropy endpoint. Keep the full horizon for
the count estimate and allow events on the full trajectory. The spatial
average is $\langle F\rangle_y=V^{-1}\int F(y)\,dy$ on the continuous
torus. Write
\[
 B=S-I,\qquad W_{ik}=|B_{ik}|^2,\qquad
 q_{ik}=\frac{W_{ik}}{\alpha_i\alpha_k},\qquad
 h_{ik}=\frac{q_{ik}}{1+q_{ik}}.
\]
Include the diagonal and take zero at vanishing denominators.

For a closure over $j$, $p_j$ is the fraction of its current strength removed by one copy, $n_j$ the number of surviving ordinary copies, $\omega_j=n_jp_j$ and $\mu_j$ the actual mean feedback coefficient of \S\ref{step:SH1}. Put
\[
\mathcal J=\sum_j \omega_j|\mu_j|d_j,\quad
  \mathscr D=\frac1V\int_0^T\mathbf E d(s)\,ds,\qquad
  \mathscr E=\frac1V\int_0^T\mathbf E\mathcal J(s)\,ds .
\]

In particular \eqref{eq:SC3} implies $\mathscr E\le\epsilon\mathscr D$. No spatial conditioning is allowed in this assumption.

Fix $A\ge1$, $\ell=\log(2+A)$ and $a_{ik}=h_{ik}+A^{-1}$. For any nonnegative array $w_{ik}$ with zero diagonal put
\begin{equation}
\begin{aligned}
 d_i(w)&=\sum_k W_{ik}w_{ik},\qquad d(w)=\sum_i d_i(w),\\
 \mathcal H(w)&=\sum_{ik}W_{ik}w_{ik} L(q_{ik}),\qquad
           L(q)=\log(1+Aq/(1+q)),\\
 \mathcal P(w)&=\sum_{jik}\alpha_j P_{ji}P_{jk}
 \left(w_{ik}\log_+\frac{\min(a_{ij},a_{jk})}{a_{ik}+a_{ij}a_{jk}}
        +w_{ij}\log_+\frac{a_{ij}}{a_{jk}}\right).
 \end{aligned}
\label{eq:FE1}\end{equation}

One may replace $a_{ik}$ by $\max(h_{ik},A^{-1})$ in $\mathcal P$. We retain both orientations. The result for weights attached only to the first endpoint follows below from the symmetric version.

Fix $1\le L_0\le N$ and $G=\lambda_{L_0}*\pi$ with $\pi$ any
deterministic probability measure on the continuous torus.

Let $b(s)$ be absolutely continuous, $|b'|\le\nu$, and suppose $\bar b=\sup_{[0,T]} b\le \log_2 L_0$. Take $0<\beta\le(\log 2)/2$ and a strictly positive profile $\psi$ on the real line with $\psi\le1$ and $\log\psi$ Lipschitz with constant $\beta$. Write
\begin{equation}
\begin{aligned}
  u_s(r)&=r^2\psi(\log_2 r-b(s))\quad(r>0),\qquad u_s(0)=0,\\
  g_i&=G(y-i),\qquad
  w_{ik}=u_s(r_{ik})\,\frac{g_i+g_k}2,\qquad
  \xi=\sup_{\substack{0\le s\le T\\ v\ge\log_2 L_0-b(s)}}\psi(v),\\
  \mathscr B_0&=\frac1V\mathbf E\sum_{ik} W_{ik}(0)u_0(r_{ik}).
 \end{aligned}
\label{eq:FE2}\end{equation}

For any measurable family of events $\mathcal A_y$ on the full trajectory define
\[
[U]=\int_0^T \mathbf E\langle\mathbf{1}_{\mathcal A_y} U(s,y)\rangle_y\,ds .
\]

The main estimate, with absolute constants up to the fixed angular regularity of \S\ref{step:SC1}, is
\begin{equation}
\boxed{\displaystyle
 [\mathcal P(w)]\le C\big(1+\ell\beta(1+\nu)\big)[d(w)]
     +C\ell\left(\mathscr B_0+\xi\mathscr D
              +\sqrt{\mathscr D\mathscr E}+\sqrt{\xi\mathscr D}\right)
     +o_{n_{\rm cp}}(1).}
\label{eq:FE3}\end{equation}

The same conclusion holds for the one-sided weight $w_{ik}=g_i u_s(r_{ik})$. Indeed its energy equals that of the symmetric weight by symmetry of $W$, and its losses are at most twice the symmetric losses by positivity. The large-copy limit is taken at fixed finite inputs as in \eqref{eq:SC9}, uniformly in the events and deterministic choices satisfying the displayed bounds. The proof gives also a variance estimate \eqref{eq:FE13} for the truncated entropy used in \eqref{eq:FE3}.

\subsubsection{Spatial cutoff and the moving triangle}\label{step:FE2}

The full weight in \eqref{eq:FE2} need not have small supremum when one endpoint is very far from the other. For the entropy process use
\[
v_{ik}=w_{ik}\mathbf{1}_{\{r_{ik}\le L_0/2\}},\qquad
     v_*=\sup_{i,k,y,s} v_{ik}.
\]

We claim
\begin{equation}
\begin{gathered}
   v_*\le C\xi,\qquad \int v_{ik}\,dy\le r_{ik}^2,\qquad
   \int(w_{ik}-v_{ik})\,dy\le C\xi r_{ik}^2,\\
   \int|v_{ik}-g_j u_s(r_{ik})|\,dy
                   \le C\xi(r_{ij}^2+r_{jk}^2)
                       \quad\text{for every }i,j,k .                
 \end{gathered}
\label{eq:FE6}\end{equation}

Indeed $\|\lambda_{L_0}\|_\infty\le C L_0^{-2}$ and
\[
\int|g_i-g_k|\,dy\le C\min(1,r_{ik}/L_0)
\]
also after convolution. To see the second bound use the triangle inequality for $r$ and the derivative bound $C/L_0$ on $\log (L_0^2+t^2)^{-2}$ for $t\ge0$. This controls the relative change of $\lambda_{L_0}$ for $r_{ik}\le L_0$, while total mass suffices for larger distances. Put $\delta=\beta/\log 2\le1/2$. Logarithmic Lipschitz continuity gives
\[
u_s(r)\le \xi r^2\max(1,(L_0/r)^\delta).
\]

Also $u_s(r)$ is increasing and $u_s(2r)\le 2^{2+\delta}u_s(r)$. These estimates prove the first line of \eqref{eq:FE6}. For the second let $r_*=\max(r_{ij},r_{jk})$. The left side is bounded by $C u_s(2r_*)\min(1,r_*/L_0)$, since an omitted pair of length above $L_0/2$ has $r_*>L_0/4$. This gives the stated bound, including the zero case.

For a row centered at $j$ put
\[
z_i=\sqrt{\psi(\log_2 r_{ij}-b(s))}\,(X_i-X_j)
\]
with $z_i=0$ when $r_{ij}=0$. We use the uniform two-leg estimate
\begin{equation}
\left| u_s(r_{ik})-|z_i-z_k|^2\right|
       \le C\beta\big(u_s(r_{ij})+u_s(r_{jk})\big).
\label{eq:FE7}\end{equation}

For proof take $r_*>0$ as above and $a=\psi(\log_2 r_*-b(s))$. For $0<x\le2$ the ratio of the profile at $xr_*$ to $a$ has logarithm of absolute value at most $\delta|\log x|$. Hence both
\[
\left|u_s(xr_*)-x^2r_*^2a\right|\le C\delta r_*^2 a,\qquad
 \left|\sqrt{u_s(xr_*)}-x r_*\sqrt a\right|\le C\delta r_*\sqrt a
\]
by $|e^t-1|\le |t|e^{|t|}$ and the boundedness of $x^{1/2}|\log x|$ on $(0,2]$. These inequalities also hold at zero by continuity. Replace each $z$ by $\sqrt a$ times its unweighted displacement, then use the first inequality for the length of the difference. This proves \eqref{eq:FE7} because $r_*^2a$ equals one of the two leg weights.

Define the two-draw moment
\[
T_v=\sum_j\alpha_j T_j,\qquad T_j=\sum_{ik}P_{ji}P_{jk} v_{ik}.
\]

A convenient nonnegative error is
\[
\begin{aligned}
    E_v={}&\sum_{jik}\alpha_jP_{ji}P_{jk}
                  |v_{ik}-g_j u_s(r_{ik})|\\
       &+2\sum_{ji} W_{ji}|v_{ij}-g_j u_s(r_{ij})|.
 \end{aligned}
\]

The second line uses \eqref{eq:FE6} with the comparison center equal to one endpoint. By \eqref{eq:FE6}, \eqref{eq:FE7} and the row sums,
\begin{equation}
\int E_v\,dy\le C\xi d,\qquad
   T_v\le C(d(v)+E_v),\qquad
   \int (T_v+d(v))\,dy\le C d.
\label{eq:FE8}\end{equation}

These are fixed-state inequalities. No lower bound on the selected probability appears.

\subsubsection{The localized generator}\label{step:FE3}

At states with $\max_j p_j\le1/32$ and $\min_j\omega_j\ge1/2$, set
\[
U_0=B\operatorname{diag}(\omega_j\mu_j)B,\qquad
     M_v=\sum_{ik}v_{ik}|(U_0)_{ik}|^2,\qquad
     J_v=\sum_j\omega_j|\mu_j|\big(d_j(v)+\alpha_j T_j\big).
\]

For the generator of the independent clock, with the weights fixed during the jump, we claim
\begin{equation}
\begin{aligned}
  \mathcal L\mathcal H(v)
  \le{}& C(1+\ell\beta)d(v)-\tfrac12\mathcal P(v)
     + C\ell\left(E_v+\sqrt{d(v)M_v}+J_v
                 +\max_j p_j\,d(v)\right),\\
      &\int (M_v+J_v)\,dy\le C\mathcal J .
 \end{aligned}
\label{eq:FE9}\end{equation}

The bound on $J_v$ follows by integrating $v_{ik}$ in $y$ and
using $r_{ik}^2\le2(r_{ij}^2+r_{jk}^2)$. For $M_v$ the integral
is bounded by $\|[X,U_0]\|_{\rm HS}^2\le C\mathcal J$ by
\S\ref{step:SH3}.

Apply the single-entry estimate \eqref{eq:SH7} to the closure over $j$
with $p=p_j$, $\sigma_{\rm row}=\alpha_j-pW_{jj}$, $\varpi=p\sigma_{\rm row}$,
$\nu_i=1-p\mathbf1_{i=j}$ and $c_{ik}=B_{ij}B_{jk}/\sigma_{\rm row}$.
Write $F_H(x)=xL(x/H)$ and
$L^+_{jik}=\log(1+A(h_{ik}+h_{ij}h_{jk}))$.
Multiply the change by $n_jv_{ik}$ and sum. For $i\ne k$ the old
term has factor $\nu_i\nu_k-1=-p(\mathbf1_{i=j}+\mathbf1_{k=j})$.
The error with $W_{ik}(q_{ij}+q_{kj})$ costs $Cd(v)$ since
$n_j\varpi\le\alpha_j$ and $\sum_j\alpha_jq_{ij}\le1$.
In the new positive terms drop $\nu_i\nu_k$ and use
\[
n_j\varpi |c_{ik}|^2
       =\omega_j\frac{\alpha_j}{\sigma_{\rm row}}\alpha_j P_{ji}P_{jk},
                  \qquad 1\le\alpha_j/\sigma_{\rm row}\le(1-p)^{-1}.
\]

Thus their errors, including the excess in the leading coefficient, cost $C(1+\ell\max_j p_j)T_v+C\ell J_v$. In the signed linear term first omit $\nu_i\nu_k$. The resulting sum is bounded by $C\ell\sqrt{d(v)M_v}$ by Cauchy--Schwarz, since $n_j\varpi c_{ik}=\omega_j B_{ij}B_{jk}$ and $|F'_H|\le C\ell$. The correction when $i=j$ or $k=j$ costs at most $C\ell J_v$ by $|B_{jj}|\le2$, with zero cost for $i=k$. Using \eqref{eq:FE8}, the remaining expression is
\begin{equation}
\sum_{jik}\omega_j\alpha_j P_{ji}P_{jk}
      \big(v_{ik}L^+_{jik}-v_{ij} L_i-v_{jk} L_k\big),
      \quad L_i=L(q_{ij}),\quad L_k=L(q_{jk}).
\label{eq:FE11}\end{equation}

This use of symmetry in the disappearing terms is the reason for taking $v$ symmetric.

Compare $L^+_{jik}$ with $\min(L_i,L_k)$. The negative part of
the difference dominates the first logarithmic loss in \eqref{eq:FE1}
since $a_{ik}+a_{ij}a_{jk}\ge A^{-1}+h_{ik}+h_{ij}h_{jk}$.
The positive part is bounded by a constant plus the two logarithms
in \eqref{eq:H-ratio}. Its total cost is at most $C(T_v+d(v))$.

With the replacing minimum, the braces in \eqref{eq:FE11} equal
\[
-v_{ij}(L_i-L_k)_+-v_{jk}(L_k-L_i)_+
             +(v_{ik}-v_{ij}-v_{jk})\min(L_i,L_k).
\]

The first terms give twice the second loss in \eqref{eq:FE1}. In the last term replace each of the three $v$'s by $g_j$ times the corresponding $u_s$, at total cost $\ell E_v$. For the new expression use \eqref{eq:FE7}. Its main part at $j$, after the two draws and before multiplication by $\omega_j\alpha_j$, is
\[
-2g_j\int_0^\infty
       \left|\sum_i P_{ji} z_i \mathbf{1}_{\{L_i\ge t\}}\right|^2dt
           \le0 .
\]

The approximation costs at most $C\ell\beta (d(v)+E_v)$ by \eqref{eq:FE8} and the definition of $E_v$. Since $\omega_j\ge1/2$, this proves \eqref{eq:FE9}. The alternative clipping by maxima changes each logarithm by an absolute constant. Its cost is $C(d(v)+T_v)$, covered by the same estimate.

\subsubsection{Variance for a bounded geometric weight}\label{step:FE4}

We give a squared-jump bound that also applies to the next
logarithm. Let $v$ be any ordered array, with $0\le v_{ik}\le v_*$
and $v_{ii}=0$. In $\mathcal H(v)$ one may use different functions
$L_{ik}(q)$ on the entries, frozen during the jump, provided they
are real-valued and smooth at zero, and the functions and their first two derivatives
in $\log q$ are bounded by $C\ell$. Both $L$ above and
$\Lambda(u,q)$ of \eqref{eq:FF8} at fixed $u\in[0,1]$ satisfy this
condition with their respective $\ell$. With $T_j,T_v$ as above
and $\max p_j\le1/32$, the conditional squared-jump rate satisfies
\begin{equation}
\boxed{\displaystyle
          \Gamma(\mathcal H(v))\le C\ell^2 v_*\big(d(v)+T_v\big).}
\label{eq:FE12}\end{equation}

Put
\[
 I_j=\sum_{i,k:\,j\in\{i,k\}}v_{ik}W_{ik},\qquad
 H_j^*=\sum_{ik}v_{ik}W_{ik}(q_{ij}+q_{kj}).
\]
Then $I_j\le2v_*\alpha_j$, $H_j^*\le2v_*$, $T_j\le v_*$,
$\sum_j I_j=2d(v)$ and $\sum_j\alpha_j H_j^*\le2d(v)$ by the
row and column sums. With $F_H(x)=xL_{ik}(x/H)$ on entry $i,k$,
the signed linear part of the jump is
\[
 2\Re\sum_{ik}\overline{\mathsf L_{ik}}Uc_{ik},\qquad
 \mathsf L_{ik}=v_{ik}B_{ik}F'_{\alpha_i\alpha_k}(W_{ik}).
\]
Omit zero denominators. The remainder is bounded by
\[
 C\ell\left(|U|^2 T_j+|U|H_j^*+p_j I_j\right).
\]

First omit $\nu_i\nu_k$ and freeze the denominators. The real Hessian
of $w\mapsto F_H(|w|^2)$ has norm at most $C\ell$ by the derivative
bounds. Since $\sum_{ik}v_{ik}|c_{ik}|^2=(\alpha_j/\sigma_{\rm row})^2 T_j$,
the quadratic error gives the first term. Restoring the denominator
factors $H_iH_k$ changes each logarithm at a positive new numerator by
at most
\[
C\ell\min\left(1,|U|(q_{ij}+q_{kj})\right),
\]
using $|1-H_i|\le C |U|q_{ij}$ for small relative changes
and the global bound otherwise. In
$|B_{ik}+Uc_{ik}|^2\le2W_{ik}+2|Uc_{ik}|^2$ use the second
bound on the old power and the first on the squared increment.
Restoring $\nu_i\nu_k$ costs at most
$C\ell p_j(I_j+|U|^2 T_j)$.

By $|U|\le2$, $\mathbf E_j|U|^2\le2\varpi$, $n_j\varpi\le\alpha_j$
and $n_jp_j\le1$, the squared rate of the remainders is at most
$C\ell^2v_*(T_v+d(v))$. For example,
$\sum_j n_jp_j^2 I_j^2\le 16v_*d(v)$ since $\alpha_j\le4$.
We record the linear estimate for reuse. For any coefficient matrix
$\mathsf L$ independent of the closing site, Cauchy--Schwarz with
$w=B_{\cdot j}$ and \eqref{eq:SH5} bound the conditional second
moment of $2\Re\sum_{ik}\overline{\mathsf L_{ik}}Uc_{ik}$ by
$C\varpi\alpha_j\|\overline{\mathsf L}w\|^2/\sigma_{\rm row}^2$.
Since $n_j\varpi\le\sigma_{\rm row}$ and
$\alpha_j/\sigma_{\rm row}\le(1-p_j)^{-1}$, we get
\begin{equation}\label{clock:linear}
 \sum_j n_j\,\mathsf E_j
   \left|2\Re\sum_{ik}\overline{\mathsf L_{ik}}Uc_{ik}\right|^2
 \le C\|\overline{\mathsf L}B\|_{\rm HS}^2
 \le C\|\mathsf L\|_{\rm HS}^2 .
\end{equation}
Here $\|\mathsf L\|_{\rm HS}^2\le C\ell^2 v_*d(v)$, proving \eqref{eq:FE12}.
For the truncated moving array, \eqref{eq:FE6} and \eqref{eq:FE8} give
\begin{equation}
\langle\Gamma(\mathcal H(v))\rangle_y
                    \le C\ell^2 \xi\,d/V .
\label{eq:FE13}\end{equation}

The time dependence changes the continuous derivative only.

\subsubsection{Integration before selection}\label{step:FE5}

By the binomial bound preceding \eqref{eq:SC9}, outside an event
of exponentially small probability in $n_{\rm cp}$ all ordinary counts on
marks stay above $n_{\rm cp}e^{-T}/2$. Thus $\omega_j\ge1/2$ and
$\max_jp_j\le2e^T/n_{\rm cp}$ there. At fixed inputs the observables in
\eqref{eq:FE1} are bounded since $\sum_i\alpha_i\le4V$,
$\sum_iP_{ji}\le1$ and $w$ is bounded. The generators and squared-jump
rates are therefore $O(n_{\rm cp}V)$, so the low counts cost $o_{n_{\rm cp}}(1)$ after
taking unconditional expectations.

For each center let $\mathcal M_y$ be the compensated martingale of $\mathcal H(v(s))$. The finite set of lengths gives absolute continuity between jumps and the time derivative is at most $\nu\beta\ell d(v)$ in absolute value almost everywhere. The martingale isometry, Jensen's inequality and \eqref{eq:FE13} give
\[
\mathbf E\langle|\mathcal M_y(T)-\mathcal M_y(0)|\rangle_y
                       \le C\ell\sqrt{\xi\mathscr D}+o_{n_{\rm cp}}(1).
\]

The same bound up to an absolute constant holds for the expected supremum of the absolute increment by the $L^2$ maximal inequality. Integrate the generator inequality \eqref{eq:FE9} pathwise with the actual time derivative, and \textbf{then} multiply by $\mathbf{1}_{\mathcal A_y}$. Use the nonnegative final entropy and bound the initial entropy by $\ell d(v(0))$. By \eqref{eq:FE6}, \eqref{eq:FE8}, \eqref{eq:FE9} and Cauchy--Schwarz,
\[
[E_v]\le C\xi\mathscr D,\qquad
 [J_v]+[M_v]\le C\mathscr E,\qquad
 [\sqrt{d(v)M_v}]\le C\sqrt{\mathscr D\mathscr E}.
\]

The first two estimates use the unconditional integral after bounding the indicator by one. Also $\mathscr E\le C\mathscr D$. This gives \eqref{eq:FE3} for $v$. For the omitted part, each logarithm in \eqref{eq:FE1} is bounded by $C\ell$. By the first line of \eqref{eq:FE6}, the row sums and $r_{ik}^2\le2(r_{ij}^2+r_{jk}^2)$,
\[
\int \mathcal P(w-v)\,dy\le C\ell\xi d .
\]

Since $d(v)\le d(w)$, this proves \eqref{eq:FE3}.
\subsection{Clipping the logarithm on weak links}\label{sec:FF}
The clipped logarithm loses sensitivity when a weak link leads to a row
that rarely moves as far as the link length. Adding a truncated moment
of that row inside the logarithm yields a penalty for these transmissions.
We keep a profile factor in the centroid term of \eqref{eq:FF2} so that
integrating in the offset will cost only one centroid estimate.

\subsubsection{Setting and statement}\label{step:FF1}

Continue with the clock, horizon $T\ge2$, deterministic prefix
$[0,t_0]$, arbitrary events $\mathcal A_y$ and aggregate notation of
\S\ref{step:FE1}. In particular $[F]$ integrates over this prefix
with the event and the spatial average, while $\mathscr D,\mathscr E$
are the unrestricted integrals over the same prefix.
Distinguish the link ratio $q_{ik}$ from the row function $q_i(R)$
of \S\ref{step:FC1}.

Take $1\le R_m=2^m\le L_0\le N$, the sphere kernels $\lambda_R,P_m$ of \S\ref{step:Y1}, and $g=\lambda_{L_0}*\pi$ for any deterministic probability measure $\pi$. Use
\[
g_i=(g*P_m)(y-i),\qquad
 X'=X'_{m,y}.
\]

As in \eqref{eq:SG5}, $X'_i$ is the vector $x\mapsto f_{R_m,x}(i)$ with squared norm integrated against $(g*P_{m-1})(y-x)\,dx$. For a deterministic positive threshold $r_*(s)$ use
\[
Z'_{0,\ge}=\sum_{j:\ e_j\ge r_*(s)^2}
         \alpha_j\left|\sum_kP_{jk}(X'_k-X'_j)\right|^2 .
\]

The tag is imposed on the \textbf{physical} row energy.

Take $b(s)$ absolutely continuous with $|b'|\le\nu$ and $0<\psi\le1$ with $\log\psi$ Lipschitz of constant $\beta\le(\log 2)/4$. Write
\begin{equation}
\begin{gathered}
 \psi_s(r)=\psi(\log_2 r-b(s)),\qquad w(r)=r^2\psi_s(r)\quad (r>0),\qquad w(0)=0,\\
 E_i=\sum_kP_{ik}w(r_{ik}),\qquad D_w=\sum_i g_i\alpha_i E_i,\qquad
 \mathscr B_0=V^{-1}\mathbf E\sum_{ik}W_{ik}(0)w_{s=0}(r_{ik}),\\
 \Delta=\sup_{0\le s\le t_0,\ r>0}
   \psi_s(r)\left(\min(1,r/R_m)+\min(1,r_*(s)/r)\right).
 \end{gathered}
\label{eq:FF1}\end{equation}

Here $w$ denotes the scalar length weight called $u_s$ in \eqref{eq:FE2}. It is increasing, with ratios at $u\ge v>0$ between $(u/v)^{7/4}$ and $(u/v)^{9/4}$. The argument is useful when $\Delta$ is small. Set $\psi_s(0)=0$ when evaluating the further weighted centroid
\[
Z'_{\psi,\ge}=\sum_{j:\ e_j\ge r_*(s)^2}
       \left(\sum_iP_{ji}\psi_s(r_{ij})\right)
       \alpha_j\left|\sum_kP_{jk}(X'_k-X'_j)\right|^2
       \le Z'_{0,\ge}.
\]

Fix $a>0$ and $0<c<C_0<\infty$. At every row choose any positive radius $R_j$, possibly depending on the state, the center and the entire trajectory. For $0<\vartheta\le e^{-1}$ put $\ell=\log(1/\vartheta)$ and define
\[
\mathcal W_\vartheta=
  \sum_{j,i}g_j W_{ji}w(r_{ij})\,
  \mathbf{1}_{\{q_j(R_j)\ge a,\ cR_j\le r_{ij}\le C_0 R_j,\
             q_i(R_j)\le\vartheta,\ h_{ij}\le\vartheta\}} .
\]

Then
\begin{equation}
\boxed{\begin{aligned}
 [\mathcal W_\vartheta]\le C_{a,c,C_0}\big\{&
    (\ell^{-1}+\beta(1+\nu))[D_w]
       +\sqrt{[D_w][Z'_{\psi,\ge}]}+\mathscr B_0\\
  &+(\Delta+e^{-T})\mathscr D+\sqrt{\mathscr D\mathscr E}
       +\vartheta^{-2}\sqrt{\Delta\mathscr D}\big\}+o_{n_{\rm cp}}(1).
 \end{aligned}}
\label{eq:FF2}\end{equation}

The constant does not depend on $\vartheta$. The large-copy limit is at fixed other inputs, uniformly in the events. No data from a selected event are used as a predictable control. Only the set of pairs in the final deterministic estimate uses the radii $R_j$.

\subsubsection{The spatial factors and the tagged centroid}\label{step:FF2}

Here and below geometric comparison constants are absolute. For $0<u\le v\le N$ with $u\ge1$,
\begin{equation}
\lambda_u*\lambda_v\le(1+C u/v)\lambda_v.
\label{eq:FF3}\end{equation}

Indeed fix $x$ at chord distance $r$ from zero. In the convolution integral over $z$ with chord distance $t$ from zero, on $t\le(r+v)/4$ the ratio $\lambda_v(x-z)/\lambda_v(x)$ is at most $1+Ct/(r+v)$ by the formula \eqref{eq:Y1} and the triangle inequality. Use $\int t\lambda_u(z)\,dz\le C u$. On the remaining region $\lambda_u(z)\le C u^2/(r+v)^4\le C(u/v)^2\lambda_v(x)$ and the other kernel has mass one. This proves \eqref{eq:FF3}. In particular $g_i\le C (g*P_{m-1})(y-i)$, by applying \eqref{eq:FF3} to the two factors at $R_m,L_0$ and convolving with the rest.

We need a comparison of the physical centroid $m_j=\sum_k P_{jk}(X_k-X_j)$ with the centroid in $X'$. Restrict the direct integral for $X'$ to centers at chord distance at most $R_m$ from $j$. On this set the density of the center measure is at least $c g_j$, by the preceding comparison and the pointwise bounded ratio under a translation of length at most $L_0$ of the factor $\lambda_{L_0}$. Apply the transpose of the differential in \eqref{eq:Y2} at $X_j$ to each vector in the restricted integral, integrate and divide by
\[
H_j=\int_{r_{xj}\le R_m}\lambda_{R_m}(x-j)(g*P_{m-1})(y-x)\,dx
                     \ge c g_j .
\]

The resulting linear map has norm at most $H_j^{-1/2}$ by Cauchy--Schwarz and sends the differential of an ambient vector to that vector. By \eqref{eq:Y2} it sends $X'_k-X'_j$ to $X_k-X_j$ with error at most $C r_{jk}\min(1,r_{jk}/R_m)$. For $r_{jk}\ge R_m$ use boundedness of the sphere vectors and $\sqrt{\lambda_{R_m}(x-j)}\asymp1/R_m$ on the restricted set. Thus
\[
|m_j|\le C g_j^{-1/2}\left|\sum_kP_{jk}(X'_k-X'_j)\right|
         + C\sum_kP_{jk} r_{jk}\min(1,r_{jk}/R_m).
\]

Consequently
\begin{equation}
\sum_{ji}g_j W_{ji} r_{ij}\psi_s(r_{ij}) |m_j|
 \le C\sqrt{D_w Z'_{\psi,\ge}}+C\Delta\sum_j g_j d_j .
\label{eq:FF4}\end{equation}

On the tagged rows use Cauchy--Schwarz for the first term, retaining a factor $\sqrt{\psi_s(r_{ij})}$ on each side. For the second use $r\psi_s(r)t\min(1,t/R_m)\le C\Delta(r^2+t^2)$. This inequality follows by distinguishing $r\ge t$ and $r<t$ in \eqref{eq:FF1}. On the other rows $|m_j|\le\sqrt{e_j}\le r_*(s)$. For $r\ge r_*(s)$ pay $\Delta r^2$ directly, and below that threshold use $\psi_s(r)\le\Delta$ and the first moment of the row.

For use in the generator set
\[
v_{ik}=g_i w(r_{ik})\mathbf{1}_{\{r_{ik}\le L_0/2\}} .
\]

This is an ordered weight. Its supremum is at most $C\Delta$, and $\int v_{ik}\,dy\le r_{ik}^2$. The displacement estimate of \eqref{eq:FE6} gives
\begin{equation}
\int |v_{ik}-g_j w(r_{ik})|\,dy
              \le C\Delta(r_{ij}^2+r_{jk}^2).
\label{eq:FF5}\end{equation}

In fact $\int|g_i-g_j|\,dy\le C\min(1,r_{ij}/L_0)$ by translating the sphere factor. Multiply by $w(r_{ik})$ and use the monotonicity and doubling bound of $w$ at $\max(r_{ij},r_{jk})$, and \eqref{eq:FF1}. The omitted long pairs have $\psi_s(r_{ik})\le2\Delta$. The same argument gives
\begin{equation}
\int |g_i-g_j|w(t)\,dy\le C\Delta(r_{ij}^2+t^2)
                    \qquad(t\ge0).
\label{eq:FF6}\end{equation}

In particular, after summing with weights $W_{ij}P_{jk}$, one can use $g_j$ on the whole triangle in place of the individual first-endpoint factors, at integrated absolute cost $C\Delta\mathscr D$ per bounded multiplier. This is an unrestricted error, so the same cost is valid on any of the selected events.

\subsubsection{Entropy with a row probability and a link weight}\label{step:FF3}

For $R>0$ put
\[
\phi_R(r)=\min(1,(r/R)^4),\qquad
 u_i(R)=\sum_l P_{il}\phi_R(r_{il}),\qquad
 A_{ij}(R)=\sum_lP_{jl}\phi_R(r_{il}).
\]

In particular $A_{ij}(R)\le8(\phi_R(r_{ij})+u_j(R))$. We will repeatedly use
\begin{equation}
\begin{aligned}
  \sum_{k:r_{ik}>0} P_{ik} w(r_{ik})
       \frac{\phi_{r_{ik}}(v)}{u_i(r_{ik})} &\le C w(v),\\
  \sum_{k:r_{ik}>0} P_{ik} w(r_{ik})
       \frac{A_{ij}(r_{ik})}{u_i(r_{ik})} &\le C(w(r_{ij})+E_j).
 \end{aligned}
\label{eq:FF7}\end{equation}

For $r_{ik}$ in a dyadic bin $[R,2R)$, $u_i(r_{ik})$ is at least $1/16$ times the row probability of that bin. Its contribution to the first sum is at most $C w(R)\phi_R(v)$. The sum of these bounds over all dyadic $R$ is $O(w(v))$ since the exponent four exceeds $9/4$. Integrating in $v=r_{il}$ against $P_{jl}$ proves the second inequality. The first inequality also bounds the sum with $u_j(r_{ik})$ in the numerator by $C E_j$. All three inequalities hold with the length weight replaced by $\min(w(r),w(L_0))$ except that the sum over $r_{ik}$ must then be restricted to $r_{ik}\le L_0$. Indeed in the case $v>L_0$ only bins up to $L_0$ are used.

Define
\begin{equation}
\begin{aligned}
 \Lambda(u,q)&=\log(1+(u+q/(1+q))/\vartheta),\\
 L_{ik}&=\Lambda(u_i(r_{ik}),q_{ik}),\qquad
 \mathcal F=\sum_{ik}v_{ik}W_{ik}L_{ik}.
 \end{aligned}
\label{eq:FF8}\end{equation}

Zero distances in this formula contribute zero. We have $0\le\mathcal F\le C\ell D_w$ and $|\partial_s\mathcal F|\le C\nu\beta\ell D_w$ at fixed matrix. For a triangle ordered $i,j,k$ put $r=r_{ij},\,t=r_{jk},\,z=r_{ik}$. Define
\[
L^+_{jik}=\log\left(1+\frac{u_i(z)+h_{ij}A_{ij}(z)
                                      +h_{ik}+h_{ij}h_{jk}}{\vartheta}\right).
\]

Zero lengths multiplying logarithms can be assigned any value of the logarithm in its bounded range. With $\mathcal L$ the original rate-one copy generator, the claim for its drift is
\begin{equation}
\begin{aligned}
 [\mathcal L\mathcal F]\le&
 \left[\sum_{jik} g_j W_{ij}P_{jk}
         \{w(z)L^+_{jik}-w(r)L_{ij}-w(t)L_{jk}\}\right]+C[D_w]\\
 &+C\ell\big((\Delta+e^{-T})\mathscr D+
                      \sqrt{\mathscr D\mathscr E}\big)+o_{n_{\rm cp}}(1).
 \end{aligned}
\label{eq:FF9}\end{equation}

The coefficient one on the transferred logarithm and the absolute constant on $[D_w]$ will be used in \S\ref{step:FF7}. Below we prove \eqref{eq:FF9} and give a variance bound before applying the terminal event.

\subsubsection{One copy and one entry}\label{step:FF4}

Use the single-copy formulas of \S\ref{step:SH2} at site $j$ with
$p=p_j\le1/32$, $\omega_j=n_jp$, $\sigma_{\rm row}=\alpha_j-pW_{jj}$ and
$\varpi=p\sigma_{\rm row}$. Put $\zeta_{il}=Uc_{il}$, so
\[
 B'_{il}=\sqrt{\nu_i\nu_l}(B_{il}+\zeta_{il}),\qquad
 \alpha'_i=\nu_i\alpha_i H_i,\qquad \nu_i=1-p\mathbf1_{i=j}.
\]
Omit zero rows and ignore zeros of $H_i$ on null sets of angles.
Use $\mathbf E_j$ for integration in the fresh phase only.
We need the bounds of \eqref{eq:SH5}--\eqref{eq:SH6} also for
the mixed terms arising from \eqref{eq:FF8}.

Fix an entry $i,k$ of positive distance $z$. Put $u=u_i(z)$, $A=A_{ij}(z)$, $x=|B_{ik}|^2$, $y_1=|\zeta_{ik}|^2$, $l=2\Re(\overline B_{ik}\zeta_{ik})$, and $D=\alpha_i\alpha_k$. First form the intermediate row $\widetilde b=B_{i\cdot}+\zeta_{i\cdot}$ and let $\widetilde u$ be its ratio of squared norms with and without the weights $\phi_z(r_{il})$. In the link argument of $\Lambda$ use the exact denominator $D H_i H_k$, since the factors $\nu_i\nu_k$ cancel. For the row argument we temporarily use $\widetilde u$. Set
\[
\begin{aligned}
 F_{D,u}(v)&=v\Lambda(u,v/D),\\
 \delta u&=\frac{2}{\alpha_i}\Re\sum_l
           \overline B_{il}\zeta_{il}\,(\phi_z(r_{il})-u).
 \end{aligned}
\]

A prime on $F$ means derivative in $v$. We claim
\begin{equation}
\begin{aligned}
 \mathbf E_j F_{D H_i H_k,\widetilde u}(x+l+y_1)
 \le{}&xL_{ik}+ F'_{D,u}(x)\mathbf E_j l+
          x\Lambda_u(u,q_{ik})\mathbf E_j\delta u\\
 &+\varpi |c_{ik}|^2(L^+_{jik}+C+C\ell|\mu_j|)\\
 &+C\varpi x\{q_{ij}(1+A/u)+q_{kj}\}.
 \end{aligned}
\label{eq:FF11}\end{equation}

If $x=0$, omit all the terms involving $x,l$ or $A/u$. For $x>0$ we have $u\ge P_{ik}>0$.

To verify \eqref{eq:FF11}, observe that the first and second derivatives of $\Lambda$ in $\log u,\log q$ are bounded by absolute constants on the positive quadrant. This follows directly from the formula for $\Lambda$ since $h(q)=q/(1+q)$ has first and second derivatives in $\log q$ bounded by $C h(q)$. In particular $|F'_{D,u}|\le C\ell$ and $|F''_{D,u}(v)|\le C/v$. Inequality \eqref{eq:H6} applies for each fixed $u\in[0,1]$, since $\Lambda(u,q)$ differs from a logarithm of the form in \S\ref{step:H3} only by an additive constant and the clipping parameter. The proof of \eqref{eq:H6} uses only the derivative bounds, so it also holds when $1/(\vartheta+u)<1$. At any chosen row argument $u^+$ and denominator $D^+=D H_i H_k$ this gives the upper bound
\[
x\Lambda(u^+,x/D^+)+l F'_{D^+,u^+}(x)
               +y_1\Lambda(u^+,(x+y_1)/D^+)+C y_1.
\]

For $x>0$ define
\[
a_1=\|\zeta_{i\cdot}\|_2/\sqrt{\alpha_i},\qquad
  a_2=\|\zeta_{i\cdot}\|_{\phi_z}/\sqrt{\alpha_i u},
  \qquad \|\zeta_{i\cdot}\|_{\phi_z}^2=
                 \sum_l|\zeta_{il}|^2\phi_z(r_{il}) .
\]

Then $a_1^2=|U|^2 q_{ij}(\alpha_j/\sigma_{\rm row})^2$ and $a_2^2=a_1^2 A/u$. On $a_1+a_2\le1/4$ take $u^+=\widetilde u$. We have
\[
\log(\widetilde u/u)=\delta u/u+O(a_1^2+a_2^2),
                       \qquad |\delta u|/u\le 2(a_1+a_2).
\]

Taylor expansion of the old-value term in the logarithmic variables gives its linear changes $x\Lambda_u\delta u$ and $-xq_{ik}\Lambda_q(\log H_i+\log H_k)$, with remainder bounded by
\[
C x(a_1^2+a_2^2+|\log H_i|^2+|\log H_k|^2).
\]

Changing the derivative of $F$ back to its original arguments costs this same bound plus $C y_1$ by $|l|\le2\sqrt{x y_1}$ and the derivative bounds.

On $a_1+a_2>1/4$ increase the row argument to $u^+=\max(u,\widetilde u)$ before applying \eqref{eq:H6}. This is an upper bound for the entire new summand. The intermediate squared norm is at least $\alpha_i H_i$ since the right weights $\nu_l$ only reduce it. Thus
\[
0\le\log(u^+/u)\le2\log(1+a_2)+\log_+(1/H_i).
\]

By $a_1+a_2>1/4$ the preceding error estimate again bounds the cost of subtracting the same two linear changes on the old term, and of restoring the old derivative on $l$, using $2\log(1+a_2)\le2a_2$. In particular the signed $\log H$ term can be averaged on the \textbf{whole} circle. By \eqref{eq:SH5}--\eqref{eq:SH6} and the bounds for $a_1,a_2$, these errors and the signed $\log H$ mean are allowed in \eqref{eq:FF11}.

For $x=0$ take $u^+=\widetilde u$. For the remaining $y_1$ term we always have
\[
u^+\le C\max\left(1,\frac{1+q_{ij}}{H_i}\right)(u+h_{ij} A).
\]

Indeed the numerator of $\widetilde u$ is at most $2\alpha_i(u+|U|^2 q_{ij}(\alpha_j/\sigma_{\rm row})^2 A)$ and its denominator is at least $\alpha_i H_i$. The link argument satisfies
\[
\frac{x+y_1}{D(1+q_{ij})(1+q_{kj})}
                         \le q_{ik}+C h_{ij}h_{jk}.
\]

Using $h(q+v)\le h(q)+v$ and $h(cq)\le c h(q)$ for $c\ge1$, the logarithm multiplying $y_1$ is at most
\[
L^+_{jik}+C+\log_+\frac{1+q_{ij}}{H_i}
                          +\log_+\frac{1+q_{kj}}{H_k}.
\]

Apply \eqref{eq:SH5}--\eqref{eq:SH6} with the exact second moment on $L^+_{jik}$. This proves \eqref{eq:FF11}.

\subsubsection{Summing the generator}\label{step:FF5}

Multiply \eqref{eq:FF11} by $n_j\nu_i\nu_k v_{ik}$, subtract $n_j v_{ik}xL_{ik}$, and sum over $j,i,k$. First we justify the omission of right weights in the row argument of \eqref{eq:FF11}. Write $\widetilde P_{ij}=|\widetilde b_j|^2/\|\widetilde b\|^2$ and $\widetilde x=|\widetilde b_k|^2$. The true ratio is
\[
u'=\frac{\widetilde u-p\widetilde P_{ij}\phi_z(r_{ij})}
                       {1-p\widetilde P_{ij}} .
\]

It is at least $(1-p)\widetilde u$. Thus the absolute error before multiplication by $n_j v_{ik}$ is bounded by
\[
C p\widetilde x\widetilde P_{ij}
               \frac{\phi_z(r_{ij})+\widetilde u}{\vartheta+\widetilde u}.
\]

After multiplication we may replace all intermediate variables in this upper bound by the old ones, with total error $o_{n_{\rm cp}}(1)$. Indeed the function after removing $p$ is continuous at fixed $\vartheta>0$ on bounded row sets when extended by zero on a zero row, by the factor $\widetilde x$. The conditional expectation of the squared change of the whole intermediate matrix is at most $C p\alpha_j$ from \eqref{eq:SH5}--\eqref{eq:SH6}. The intermediate matrices have bounded norm, $n_j p\le1$, and all other parameters are fixed in the copy limit. Summing the old terms over $j$ uses $\sum_j P_{ij}\phi_z(r_{ij})=u$ and costs at most $C D_w$.

We detail all other terms of the sum. The old logarithm gives precisely
\[
-\sum_{jik} W_{ij}P_{jk}
                   \{\omega_j v_{ij} L_{ij}+\omega_j v_{jk}L_{jk}\}.
\]

Indeed $i\ne k$ on the support of $v_{ik}$, so the two losses from the factors $\nu_i,\nu_k$ are disjoint. In the new positive terms omit these factors. The coefficient on the transferred logarithm is then
\[
n_j\varpi |c_{ik}|^2
                   =\omega_j\frac{\alpha_j}{\sigma_{\rm row}} W_{ij}P_{jk}.
\]

The quotient $\alpha_j/\sigma_{\rm row}$ differs from one by $O(p_j)$ and $\max p_j\to0$. In both displays replacing $\omega_j$ by one costs at most $C\ell e^{-T}\mathscr D+o_{n_{\rm cp}}(1)$ in the selected integral. This uses \eqref{eq:SC9}, since $\sum_{ik}P_{ji}P_{jk}r_{ik}^2\le4e_j$ and $\int v_{ik}\,dy\le r_{ik}^2$. The term with $\ell|\mu_j|$ costs $C\ell\mathscr E$, absorbed in $C\ell\sqrt{\mathscr D\mathscr E}$ by $|\mu_j|\le C$. By \eqref{eq:FF5} we can replace the spatial factors by $g_j$ in these three main terms at cost $C\ell\Delta\mathscr D$. Also the transferred term without a logarithm costs at most $C[D_w]+C\Delta\mathscr D$ since $w(z)\le C(w(r)+w(t))$.

For the last line of \eqref{eq:FF11}, $n_j\varpi\le\alpha_j$ and $\sum_j\alpha_j q_{ij}=1$ on positive rows. Thus the terms without $A/u$ cost at most $C D_w$. The remaining sum is bounded by
\[
\begin{aligned}
   C\sum_{ij}g_i W_{ij}
               \sum_{k:r_{ik}>0} P_{ik}w(r_{ik})
                        \frac{A_{ij}(r_{ik})}{u_i(r_{ik})}
       &\le C\sum_{ij} g_i W_{ij}(w(r_{ij})+E_j)
 \end{aligned}
\]
by \eqref{eq:FF7}. Replace $g_i$ by $g_j$ in the part with $E_j$ at integrated cost $C\Delta\mathscr D$ by \eqref{eq:FF6}. The rest is bounded by $C D_w$.

It remains to treat the signed first-order terms. We can omit the outer factors $\nu_i\nu_k$ here at cost $o_{n_{\rm cp}}(1)$ since each signed first moment after multiplication by $n_j$ is bounded at fixed inputs and $\max p_j\to0$. For the row-ratio term this follows from $n_j\mathbf E_j\zeta_{il}=\omega_j\mu_j B_{ij}B_{jl}$, boundedness of $\Lambda_u$ at fixed $\vartheta$ and $x\le\alpha_i$. Summing the first moments over $j$ therefore inserts the matrix
\[
U_0=B\operatorname{diag}(\omega_j\mu_j)B,\qquad
       \sum_{il} r_{il}^2 |(U_0)_{il}|^2
             \le C\sum_j\omega_j|\mu_j|d_j .
\]

The inequality follows by commuting each physical coordinate through the product as in \eqref{eq:FE9}, using $\|B\|\le2$. Thus the term with $F'_{D,u}$ costs at most $C\ell\sqrt{\mathscr D\mathscr E}$ in the selected integral, by Cauchy--Schwarz and $\int v_{ik}\,dy\le r_{ik}^2$. In the term containing $\delta u$, the negative part of $\phi_z(r_{il})-u$ coming from $-u$ costs $C D_w$ in absolute value by $u\Lambda_u\le1$ and
\[
\left|\sum_l\overline B_{il}(U_0)_{il}\right|\le C\alpha_i .
\]

For the other part, \eqref{eq:FF7} and $\Lambda_u\le1/u$ give the bound
\[
C\sum_{il}g_i|B_{il}(U_0)_{il}|
      \sum_{k:r_{ik}>0}P_{ik}w(r_{ik})\frac{\phi_{r_{ik}}(r_{il})}{u_i(r_{ik})}
       \le C\sum_{il} g_i w(r_{il}) |B_{il}(U_0)_{il}|.
\]

By the commutator estimate and Cauchy--Schwarz its integral costs at most $C\sqrt{\mathscr D\mathscr E}$. This proves \eqref{eq:FF9}. In particular no inverse power of the clipping parameter multiplies $[D_w]$.

\subsubsection{The variance before event selection}\label{step:FF6}

We claim that the conditional rate of squared jumps of \eqref{eq:FF8}, with its weights frozen, satisfies
\begin{equation}
\frac1V\int_y\Gamma(\mathcal F)\,dy
                          \le C\vartheta^{-4}\Delta\,d/V .
\label{eq:FF12}\end{equation}

Freeze the row arguments $u_i(r_{ik})$ in the links first.
By \eqref{eq:FE12} the squared rate of this part is at most
$C\ell^2v_*(d(v)+T_v)$. Here $v_*\le C\Delta$ and
$\int_y(d(v)+T_v)\,dy\le C d$ by $\int_y v_{ik}\,dy\le r_{ik}^2$
and the triangle inequality. We retain $H_j^*,I_j,T_j$ from
\S\ref{step:FE4}.

For the change in the row argument hold the new link ratio fixed.
First omit the right weights in the ratio and the outer factors
$\nu_i\nu_k$. With the notation of \S\ref{step:FF4},
\[
\begin{aligned}
 |\widetilde u-u|&\le C\min(1,a_1),\qquad
 |\widetilde u-u-\delta u|\le C a_1^2,\\
 \big|\Lambda(\widetilde u,q')-\Lambda(u,q')-\Lambda_u(u,q_{ik})\delta u\big|
 &\le C\vartheta^{-2}\big(a_1^2+
            a_1\min(1,|U|(q_{ij}+q_{kj})+|q'-q_{ik}|_{\rm num})\big).
 \end{aligned}
\]

In the second line $q'=(x+l+y_1)/(D H_iH_k)$, and the quantity $|q'-q_{ik}|_{\rm num}$ denotes $(|l|+y_1)/x$ when $x>0$, with the last line needed only after multiplication by $x$. For the first line expand the ratio when $a_1\le1/4$ and use boundedness of the two ratios and $|\delta u|\le4a_1$ otherwise. For the second line use the bounds on the first two derivatives in $u$, and that the change of $h$ is bounded by a constant times the minimum of one and the sum of the relative numerator and denominator changes. The estimate is valid even for a zero new numerator.

After multiplication by $x$, the second line is bounded by
\[
C\vartheta^{-2}\{x |U|^2 q_{ij}
                        +x |U|(q_{ij}+q_{kj})+y_1\}.
\]

Indeed $x\min(1,(|l|+y_1)/x)^2\le C y_1$ and
$a_1^2\le C|U|^2q_{ij}$. Using the full new power instead of $x$
on the row difference adds at most
$C\vartheta^{-1}(xa_1^2+y_1)$, by the first line above and
$|l|\le2\sqrt{xy_1}$. This bound includes $x=0$. Thus after extracting
$\sum_{ik}v_{ik}x\Lambda_u\delta u$ the absolute error is at most
$C\vartheta^{-2}(|U|^2T_j+|U|H_j^*)$. Restoring the outer factors
costs at most $C\ell p_j(I_j+|U|^2T_j)$. The same squaring argument
as in \S\ref{step:FE4} bounds the resulting rate by
$C\vartheta^{-4}v_*(d(v)+T_v)$.

For the right weights, the formula for $u'$ in \S\ref{step:FF5}
bounds the correction by
$C\vartheta^{-1}p_j\sum_{ik}v_{ik}\widetilde x\widetilde P_{ij}$.
The sum is at most $v_*\sum_i|B_{ij}+\zeta_{ij}|^2\le C v_*$
by the intermediate operator norm. It is also at most
\[
 C\left(\sum_i d_i(v)P_{ij}+|U|^2(H_j^*+T_j)\right)
\]
by $\widetilde x\le2(x+y_1)$ and
$\widetilde P_{ij}\le C(P_{ij}+a_1^2)$, using the lower norm
bound for $a_1\le1/2$ and the trivial bound otherwise. Multiply
the two bounds and sum in the rate, using $n_jp_j\le1$,
$n_j\mathbf E_j|U|^2\le 2\alpha_j$ and $\sum_j P_{ij}\le1$.

Finally the extracted term is the linear form of \eqref{clock:linear}
with coefficients
\[
 \mathsf L_{il}=B_{il}\sum_{k:r_{ik}>0}
 v_{ik}P_{ik}\Lambda_u(u_i(r_{ik}),q_{ik})
            (\phi_{r_{ik}}(r_{il})-u_i(r_{ik})).
\]
By Jensen in $k$ and $\Lambda_u\le1/\vartheta$ its squared rate is
at most $C\|\mathsf L\|_{\rm HS}^2\le C\vartheta^{-2}v_*d(v)$.
Adding the rates up to an absolute factor and integrating in $y$
proves \eqref{eq:FF12}.

\subsubsection{The deterministic transfer on a triangle}\label{step:FF7}

In the leading sum of \eqref{eq:FF9}, replace $L^+_{jik}$ by $\mathcal L_{jik}(z)$, where for $v>0$
\begin{equation}
\mathcal L_{jik}(v)=
 \log\left(1+\frac{u_i(v)+8 h_{ij}(\phi_v(r)+u_j(v))
                            +2\min(h_{ij},h_{jk})}{\vartheta}\right).
\label{eq:FF14}\end{equation}

The cost in an upper bound is at most $C[D_w]+C\ell\Delta\mathscr D$. To see this, use $A_{ij}(z)\le8(\phi_z(r)+u_j(z))$ and $h_{ij}h_{jk}\le\min(h_{ij},h_{jk})$. The positive logarithmic excess is bounded on triples with positive weight by
\[
C+\log_+(h_{ik}/h_{ij})+\log_+(h_{ik}/h_{jk}),
\]
and also by $C\ell$. Replace $g_j$ by $g_i$ against the excess at
cost $C\ell\Delta\mathscr D$ by \eqref{eq:FF6} and $z\le r+t$.
The two ratios with weight $g_iw(z)$ sum to at most $CD_w$ by
\eqref{eq:H-ratio}. The constant term is covered by the triangle
inequality and \eqref{eq:FF6}.

Write $a_i=X_i-X_j$, $a_k=X_k-X_j$. Temporarily abbreviate $\mathcal L_{jik}(v)$ to $L(v)$. On this fixed triangle $0\le L(v)\le C\ell$ and $|L(v)-L(v')|\le4|\log(v/v')|$. The latter assertion holds since all the nonconstant terms in \eqref{eq:FF14} are positive combinations of $\phi_v$ and their ratios are controlled by the fourth power of the scale ratio. It follows that
\begin{equation}
\begin{aligned}
  w(z)L(z)\le{}&w(r)L(r)+w(t)L(t)
           -2(a_i\cdot a_k)\psi_s(r)L(r)\\
    &+ C(1+\beta\ell)(w(r)+w(t)).
 \end{aligned}
\label{eq:FF15}\end{equation}

For a proof put $v_*=\max(r,t)>0$. For $0<v\le2v_*$,
\[
|\psi_s(v)L(v)-\psi_s(v_*)L(v_*)|
 \le C(1+\beta\ell)\psi_s(v_*)\max(1,(v_*/v)^{1/4})
                                        |\log(v/v_*)|.
\]

After multiplication by $v v_*$ this is at most $C(1+\beta\ell)w(v_*)$. Thus one can replace every product $\psi_s L$ in the four terms of \eqref{eq:FF15} by its value at $v_*$, including the product multiplying the scalar product. The remaining equality is $z^2=r^2+t^2-2a_i\cdot a_k$. Terms involving zero distances vanish without any replacement.

For $r>0$ the crucial comparison is
\begin{equation}
L_{ij}\le L(r)\le L_{ij}+C .
\label{eq:FF16}\end{equation}

In fact $\phi_r(r)=1$, so the term with $h_{ij}$ absorbs the full minimum and is comparable with $h_{ij}$ itself. This is why the original logarithm includes $h_{ij}$. In \eqref{eq:FF15} replace $L(r)$ by $L_{ij}$ at cost $C(w(r)+w(t))$, using $rt\psi_s(r)\le C(w(r)+w(t))$. The $w(r)$ term now cancels its old value. The remaining scalar-product term has a logarithm independent of $k$. Averaging over $k$ gives $m_j$ in place of $a_k$ and therefore an upper bound for this term, after integration, of
\begin{equation}
C\ell\sqrt{[D_w][Z'_{\psi,\ge}]}+C\ell\Delta\mathscr D
\label{eq:FF17}\end{equation}
by \eqref{eq:FF4}. This argument does not require either endpoint of a particular pair to satisfy the tag condition.

Consider $t>0$ with $P_{jk}>0$. By \eqref{eq:FF14} and $\min(h_{ij},h_{jk})\le h_{jk}$ we have
\[
L(t)-L_{jk}\le C+C\frac{u_i(t)+\phi_t(r)}{u_j(t)} .
\]

For fixed $i,j$ the average of the quotient against $P_{jk}w(t)$ is at most $C(E_i+w(r))$ by \eqref{eq:FF7} at row $j$. Its sum against $g_j W_{ij}$ has integrated cost at most $C[D_w]+C\Delta\mathscr D$, using \eqref{eq:FF6} on the part involving $E_i$. This estimate holds even when a row obtains most of its energy from rare long jumps.

We can subtract an additional $\ell$ on a useful set of triangles after increasing the constant in this last logarithmic bound. Take a pair $j,i$ counted by $\mathcal W_\vartheta$. We may suppose $0<a\le1$. For a draw $k$ under $P_j$, with probability at least $a/4$ one has
\begin{equation}
t\ge\sqrt{a/2}\,R_j,\qquad u_j(t)\ge a/4 .
\label{eq:FF18}\end{equation}

Indeed the first event has probability at least $a/2$ by $q_j(R_j)\ge a$. Discard all lengths whose upper tail, including the length itself, has mass below $a/4$. This discards at most $a/4$ and the remaining upper tail gives the second inequality. Now $u_i(t)\le (2/a)q_i(R_j)$ since $\phi_t(v)\le\min(1,v^2/t^2)$. Furthermore $h_{ij}\le\vartheta$. Thus $L(t)\le C_a$ while $L_{jk}\ge\ell-C_a$. We have proved the strengthened upper bound
\[
L(t)-L_{jk}\le C_a+C\frac{u_i(t)+\phi_t(r)}{u_j(t)}
               -\ell\,\mathbf{1}_{\{j,i\ \text{counted and \eqref{eq:FF18} holds}\}} .
\]

Since $w(t)\ge c_{a,C_0}w(r)$ on \eqref{eq:FF18}, the gain after averaging is at least $c_{a,C_0}\ell \mathcal W_\vartheta$. This step uses only one draw from the row and applies simultaneously to every choice of the radii.

Combining these estimates with \eqref{eq:FF9} gives
\begin{equation}
\begin{aligned}
 [\mathcal L\mathcal F]\le{}&
    -c_{a,C_0}\ell[\mathcal W_\vartheta]
    +C_a(1+\beta\ell)[D_w]+C\ell\sqrt{[D_w][Z'_{\psi,\ge}]}\\
 &+C\ell\big((\Delta+e^{-T})\mathscr D+
                      \sqrt{\mathscr D\mathscr E}\big)+o_{n_{\rm cp}}(1).
 \end{aligned}
\label{eq:FF19}\end{equation}

\subsubsection{Integrating the clipped entropy}\label{step:FF8}

Let $\mathcal M_y$ be the compensated martingale of the jumps of $\mathcal F$ for the original independent clock. Its isometry and \eqref{eq:FF12} give
\[
V^{-1}\mathbf E\int_y|\mathcal M_y(t_0)|\,dy
                          \le C\vartheta^{-2}\sqrt{\Delta\mathscr D}.
\]

At fixed finite inputs $\mathcal F$ is bounded, the weights are absolutely continuous between jumps, and the total jump intensity is at most $n_{\rm cp}V$. Integrate the pathwise identity through $t_0$ first. Then multiply by the event indicator, use $\mathcal F(t_0)\ge0$, and bound the initial mean by $C\ell\mathscr B_0$. The continuous contribution costs $C\nu\beta\ell[D_w]$. Inserting \eqref{eq:FF19} and dividing by $c_{a,C_0}\ell$ proves \eqref{eq:FF2}.

\clearpage
\section{A lower bound on spatial variation}\label{sec:local}

\subsection{The spatial lower estimate}\label{sec:FS}
Suppose a fixed fraction of the weighted energy lies in rows where the mean and root mean square of the weighted step length are comparable. Testing the commutator $[S,X']$ on separated sets forces this energy to appear either on direct links or through a common neighbor. After excluding exceptional links, the local aperture bound limits the cost of summing over those neighbors and gives the lower bound of order $\mathcal F/D$ in \eqref{eq:FS6}.

\subsubsection{Assumptions and conclusion}\label{step:FS1}

Use the aggregate notation of \S\ref{step:FC1} and \S\ref{step:FE1}
with $u_{ij}=q_{ij}=W_{ij}/(\alpha_i\alpha_j)$ for a symmetric unitary $S$ on the lattice torus. It may depend
measurably on the state and $s\in[0,t]$. For any measurable family
of events $\mathcal A_y$ on this space put
\[
\langle U\rangle=\frac1V\int_0^t\!\mathbf E\int_y
        \mathbf{1}_{\mathcal A_y}U(s,y)\,dy\,ds,\qquad
 [U]=\left\langle\int_0^Z U(s,y,z)\,dz\right\rangle .
\]

The same matrix is tested at every continuous center $y$ and
the same event at every offset $z\in[0,Z]$.

Write $\mathcal B\to\infty$ for a precision parameter, $h=\log\mathcal B$, $\beta=1/h$. The crowding scale $D$ satisfies $1\le D\le\mathcal B$. Assume
\[
Z,\ 1+\log N,\ \frac1V\int_0^t\mathbf E d(s)\,ds\le\mathcal B,\qquad
 h^3\le b_z(s)=b_0(s)+z\le m-h^3,\qquad R_m=2^m\le N
\]
with deterministic $b_0$ and integer $m$. Take the test $X'=X'_{m,y}$ of \eqref{eq:SG5}, namely the direct integral of $f_{R_m,x}$ with measure $(g*P_{m-1})(y-x)\,dx$ for a fixed probability kernel $g$. Use
\[
G_i=(g*P_m)(y-i),\quad Y'=SX'S^*-X',\quad
 C'=[S,X']=Y'+Y'B,\qquad D'_i=Y'_{ii}.
\]

For each offset put
\begin{equation}
\begin{aligned}
 \psi(r)&=\tfrac\beta2\exp(-\beta|\log_2 r-b_z(s)|),&
 Q(r)&=r^2\psi(r),\\
 E_i&=\sum_k P_{ik} Q(r_{ik}),&
 l_i^\psi&=\sum_k P_{ik}\sqrt{Q(r_{ik})},&
 \mathcal F&=\left[\sum_i G_i\alpha_i E_i\right].
 \end{aligned}
\label{eq:FS1}\end{equation}

Use $\psi(0)=Q(0)=0$. On rows of positive $E_i$ choose the largest dyadic $R_i$ with $Q(R_i)\le E_i$. This notation for row radii is used only with site subscripts. Call the row $a$-broad if $l_i^\psi\ge a\sqrt{E_i}>0$. Write $\mathcal J(a)$ for these rows with $|\log_2 R_i-b_z(s)|\le16h^2$.

Assume the following bounds along the sequence.

\noindent\textbf{1.} For fixed $c_0>0$,
\begin{equation}
\mathcal F\ge \mathcal B^{-4},\qquad
 \left[\sum_{j:\ c_0\text{-broad}} G_j\alpha_j E_j\right]\ge c_0\mathcal F.
\label{eq:FS2}\end{equation}

\noindent\textbf{2.} Use $a_{ij}=\max(h_{ij},\epsilon_{\rm f})$ for a clipping floor $0<\epsilon_{\rm f}\to0$. The following form of \eqref{eq:FE1} holds with fixed $C_H$,
\begin{equation}
\left[\sum_{j,i,l}G_l\alpha_jP_{ji}P_{jl}
 \left(Q(r_{il})\log_+\frac{\min(a_{ji},a_{jl})}{a_{il}+a_{ji}a_{jl}}
       +Q(r_{jl})\log_+\frac{a_{jl}}{a_{ji}}\right)\right]
 \le C_H\mathcal F .
\label{eq:FS3}\end{equation}

\noindent\textbf{3.} For every fixed $0<a<1$, $\sigma_0>0$, $A\ge1$, $0<A_{\rm f}<\infty$,
\begin{equation}
\left[\sum_{j\in\mathcal J(a)}G_j Q(R_j)
    \sum_{\substack{\sigma_0 R_j\le r_{ji}\le A R_j\\h_{ji}\le A_{\rm f}\epsilon_{\rm f}}}
               W_{ji}\right]=o(\mathcal F).
\label{eq:FS4}\end{equation}

\noindent\textbf{4.} For each fixed $a,A$ as above and $\delta,\xi>0$, for some fixed $K_{\rm ap}$ one has eventually
\begin{equation}
\begin{aligned}
 \mathcal N_j(A,\delta)&=\sum_{i:\ r_{ji}\le A R_j,\ q_i(R_j)\ge\delta}\alpha_i,\\
 \left[\sum_{j\in\mathcal J(a)}G_j\alpha_j E_j
          \mathbf{1}_{\{\mathcal N_j(A,\delta)>K_{\rm ap}D\}}\right]&\le\xi\mathcal F .
 \end{aligned}
\label{eq:FS5}\end{equation}

Use a single physical threshold at the left endpoint of the offset
interval. Tag the middle label in the product term, as permitted by
\S\ref{step:FV3}. Put $\chi_i=\mathbf1_{\{e_i\ge 2^{2(b_0(s)-40h^2)}\}}$ and
\begin{equation}\label{eq:FS-variation}
 \mathcal Z=\sum_i\chi_i |D'_i|^2/\alpha_i+
 \sum_{ij}\max(\chi_i,\chi_j)h_{ij}|Y'_{ij}|^2+
 \sum_{ijk}\chi_j\alpha_j h_{ij}h_{jk}|Y'_{ik}|^2 .
\end{equation}

Then
\begin{equation}
\boxed{\displaystyle
                 \liminf D\,\frac{\langle\mathcal Z\rangle}{\mathcal F}>0 .}
\label{eq:FS6}\end{equation}

The constants are uniform in $Z,b_0,m,g$ and the event.
They depend on $c_0,C_H$ and the fixed aperture bounds in
\eqref{eq:FS5}. We argue by contradiction, so \eqref{eq:FS4}
need only hold on sequences with $D\langle\mathcal Z\rangle=o(\mathcal F)$.
Only finitely many fixed thresholds and tolerances enter each
application of \eqref{eq:FS4} and \eqref{eq:FS5}.

\subsubsection{Local comparisons and the charge to a tagged row}\label{step:FS2}

For $v\ge1$ we have
\[
v^{2-\gamma}\le Q(vr)/Q(r)\le v^{2+\gamma},\qquad
 \gamma=\beta/\log 2\le 1/8
\]
eventually. Thus $Q(R_i)\le E_i\le 5 Q(R_i)$. In units of $R_i$ the row law has uniformly bounded moment of order $2-\gamma$. In particular its physical first moment on $r>A R_i$ is at most $5R_i A^{-1+\gamma}$, and the corresponding tail of $l_i^\psi$ is at most $5\sqrt{Q(R_i)} A^{-1+\gamma/2}$. At $r<\sigma_0 R_i$ the contribution to $l_i^\psi$ is at most $\sigma_0^{1-\gamma/2}\sqrt{Q(R_i)}$ for $\sigma_0\le1$. Consequently every $a$-broad row has probability at least $p(a)>0$ in some fixed annulus $[\sigma_0 R_i,A R_i]$. Its $q_i(R_i)$ is bounded below. The same statements at radius $R$ hold whenever $E_i\le C Q(R)$ and $q_i(R)\ge c>0$, by first discarding $r<\sigma_0 R$ in $q_i$ and then using the tail bound. In that case $E_i\asymp Q(R)$, $R_i\asymp R$, and the row is broad with a fixed parameter.

If a row has probability at least $p$ in $[\sigma_0 R,A R]$ and $|\log_2 R-b_z(s)|\le 17h^2$, then
\[
e_i\ge p\sigma_0^2 R^2,\qquad
 \psi(R)\le C(p,\sigma_0,A)\sum_k P_{ik}\psi(r_{ik}).
\]

In particular for any such choice of radius, even depending on $z$,
\begin{equation}
\int_0^Z\psi(R)\,\mathbf{1}_{\{\text{row used at }R\}}\,dz
                       \le C\chi_i .
\label{eq:FS7}\end{equation}

Indeed $e_i\ge p\sigma_0^2 R^2$ and the window condition give
$\chi_i=1$ wherever the row is used. The integral of $\psi$ in the
offset at any fixed positive length is at most one. This proof also
allows a bounded number of uses per offset.

The kernel $G$ contains a factor $\lambda_{R_m}$. Hence $G_i\asymp G_j$ at $r_{ij}\lesssim R_m$ by \eqref{eq:Y1}. Write $r'_{ij}=|X'_i-X'_j|$. For $r_{ij}\lesssim R_m$, \eqref{eq:Y2} gives
\[
(r'_{ij})^2\asymp G_i r_{ij}^2 .
\]

For arbitrary distances we use $\int_y (r'_{ij})^2dy\le r_{ij}^2$ by \eqref{eq:Y3}. In particular
\begin{equation}
\int_y\sum_k |Y'_{ik}|^2dy
             =\int_y\sum_k |C'_{ik}|^2dy\le d_i .
\label{eq:FS8}\end{equation}

These identities apply with the full direct integral, including all remote components.

Pass to a sequence with $D\langle\mathcal Z\rangle=o(\mathcal F)$. Introduce the two finite measures
\[
\nu(U)=\mathcal F^{-1}\left[\sum_{j,i}G_j Q(R_j) W_{ji}U(j,i)\right],
 \qquad
 \mu(U)=\mathcal F^{-1}\left[\sum_{j,i,l}G_j Q(R_j)\alpha_j P_{ji}P_{jl}U(j,i,l)\right].
\]

Use zero contributions at $E_j=0$. Their common central marginal $\nu_0$ has mass between $1/5$ and $1$. For any fixed broadness the mass of centers outside $|\log_2R_j-b_z(s)|\le12h^2$ is $o(1)$. Indeed $R_j^2\lesssim e_j$ there by broadness, $\psi(R_j)\le\mathcal B^{-12}$, and dropping the event gives $[\sum G_jd_j]\le\mathcal B^2$. Thus initial centers may be restricted to this smaller window, with room for any fixed number of fixed scale comparisons.

On $\mathcal J(a)$ the following estimates hold, for fixed $\tau>0$ and fixed annuli,
\begin{equation}
\begin{aligned}
 \nu_0\left\{\left|\sum_i P_{ji}(X_i-X_j)\right|>\tau R_j\right\}&=o(1),\\
 \nu\{\sigma_0 R_j\le r_{ji}\le A R_j,\ E_i>C Q(R_j)\}&\lesssim C^{-1}.
 \end{aligned}
\label{eq:FS9}\end{equation}

For the first, discard $e_j>\mathcal B^{20}R_j^2$ at cost at most $\mathcal B^{-18}/\mathcal F$. On the remaining rows \eqref{eq:Y2} in the direct integral gives
\[
\frac{|D'_j|}{\alpha_j\sqrt{G_j}}\ge
     \left|\sum_i P_{ji}(X_i-X_j)\right|-C e_j/R_m .
\]

The error is $o(R_j)$ uniformly by the gap to $m$. Use \eqref{eq:FS7} on the resulting bound by $\psi(R_j)|D'_j|^2/\alpha_j$. The second estimate in \eqref{eq:FS9} follows by symmetry of $W$ and $G_i\asymp G_j$ on the annulus. On the same annulus when $E_i\ge c Q(R_j)$, reversal from $(j,i)$ to $(i,j)$ costs at most a fixed factor for $\nu$, by $Q(R_i)\ge E_i/5$.

\subsubsection{A product estimate for a family of rectangles}\label{step:FS3}

Here and below constants in auxiliary estimates may depend on the fixed geometric tolerances. The following argument applies to each of the two tests used later. At each offset use disjoint sets of columns $J$, grouped by a common dyadic row radius $R$ and a central grid cell of side comparable to $R$. All columns are in $\mathcal J(a)$. Take a bounded number of groups at each cell and scale. Let $o$ be a point of the cell, $G_o$ the kernel value there. For each group use rows $I$ within distance $C R$ of $o$ and numbers $0<\rho_i\le1$ on this row set, satisfying
\begin{equation}
\begin{gathered}
 E_i\le C Q(R),\qquad
 \sum_{i\in I}\rho_i\alpha_i\le CD,\qquad
 \sum_{\rm groups:\,i\in I}\rho_i\le C,\\
 \left[\sum_{\rm groups}\psi(R)G_o R^2\sum_{i\in I}\rho_i\alpha_i\right]
                                                       \le C\mathcal F .
 \end{gathered}
\label{eq:FS10}\end{equation}

All selections so far are independent of $y$. Let $U$ be supported in $I\times J$ with
\begin{equation}
\|[\rho^{-1/2}]U\|_{\rm c}\le C\sqrt{G_o} R .
\label{eq:FS11}\end{equation}

The square brackets in this norm denote the diagonal multiplier on the rows. The norm is the operator norm from scalar inputs to outputs in the direct sum of the coordinate spaces.

Set $L=\mathcal B^{20}$ and $\mathcal K=\{k:r_{ko}\le L R\}$. Then
\begin{equation}
\begin{aligned}
 \left[\sum_{\rm groups}\psi(R)
          \|[\sqrt\rho]Y'_{I,\mathcal K}\|_{\rm HS}^2\right]&\le C\mathcal F,\\
 \left[\sum_{\rm groups}\psi(R)
   \left|\langle U,Y'_{I,\mathcal K^c} B_{\mathcal K^c,J}\rangle_{\rm HS}\right|
                                                      \right]&=o(\mathcal F).
 \end{aligned}
\label{eq:FS12}\end{equation}

In the second bound the product with $U$ is taken before any entrywise absolute values. For that bound apply Cauchy--Schwarz to pair $[\sqrt\rho]Y'$ with $[\rho^{-1/2}]U B_{\mathcal K^c,J}^*$. By \eqref{eq:FS8}, \eqref{eq:FS10} and dropping the event, the integrated first squared factor is $O(\mathcal B^2)$. For the other use \eqref{eq:FS11}, $r_{jk}\ge LR/2$ on the indicated terms, and $\int_y G_o=1$. The second squared factor is bounded by
\[
\left[C L^{-2}\sum_{\rm groups} G_o\sum_{j\in J}d_j\right]
                       \le C L^{-2}\mathcal B^2 .
\]

This proves the second bound.

For the first bound factor $Y'=C'S^*$. On intermediate labels $a$ at $r_{ao}\le L^3R$, keep the norm of the $S^*$ factor at most one. Since $L^3R\ll R_m$, the squared norm of the first factor with row weights is bounded by
\[
C G_o\sum_{i\in I}\rho_i\sum_{a:\ r_{ia}\le 2L^3R} W_{ia} r_{ia}^2 .
\]

For $r_{ia}\le R$ the desired bound follows from the last line of \eqref{eq:FS10}. On $[R,2L^3R]$, $\psi(R)\le C\psi(r_{ia})$ with an absolute constant since $\beta\log(2L^3)$ stays bounded. Use $G_o\asymp G_i$ and the bounded sum of $\rho_i$ in \eqref{eq:FS10}.

For the remaining labels take dyadic bands $H=\{a:vR<r_{ao}\le 2vR\}$, $v=2^n L^3$, $n\ge0$. By \eqref{eq:FS8} for the individual entries of $C'$ and \eqref{eq:FS10},
\[
\begin{aligned}
 \int_y\|[\sqrt\rho]C'_{I,H}\|_{\rm HS}^2\,dy
 &\le\sum_{i\in I}\rho_i\sum_{a\in H}W_{ia}r_{ia}^2
 \le C \frac{v^\gamma}{\psi(R)}
             \sum_{i\in I}\rho_i\alpha_i E_i
 \le C v^\gamma D R^2,\\
 \|S_{\mathcal K,H}\|_{\rm HS}^2&\le C(vR)^{-2}\sum_{k\in\mathcal K} d_k .
 \end{aligned}
\]

The second line uses the separation of the two sets. Multiply the Hilbert--Schmidt bounds and use the triangle inequality in $L^2(dy)$ over bands. Their total squared cost per group is at most $C D L^{-5}\sum_{k\in\mathcal K} d_k$, since $3(2-\gamma)>5$. At one scale the sets $\mathcal K$ overlap at most $C L^2$ times by the two-dimensional physical grid. The number of possible scales is $O(1+\log N)$ by the window assumption. After dropping the event, integration over all groups, states and offsets costs at most $C\mathcal B^4 L^{-3}=o(\mathcal F)$. This finishes \eqref{eq:FS12}. In particular only the remote errors use the ambient bound on $d$. Using $e_i$ in place of $E_i$ to control all products would require more than this bound.

\subsubsection{Excluding strong links on annuli}\label{step:FS4}

For fixed $a,\sigma_0,A,\eta>0$ we claim
\begin{equation}
\nu\{j\in\mathcal J(a),\ \sigma_0 R_j\le r_{ji}\le A R_j,\
                                  h_{ji}\ge\eta\}=o(1).
\label{eq:FS13}\end{equation}

Suppose a positive fraction remains along a subsequence. Use \eqref{eq:FS9} to impose $E_i\le C Q(R_j)$ with negligible fixed loss by choosing $C$ large. Keep centers on which the indicated remaining part has probability at least $p>0$ under $P_j$ for sufficiently small fixed $p$. Since $q_j(R_j)$ is bounded below, \eqref{eq:FS5} permits us to discard centers whose fixed-radius neighborhood contains more than $K_{\rm ap}D$ aperture of other such centers. Use a ball large enough to contain the entire central cell, and a small enough tolerance that a positive fraction remains.

Group the retained centers $J$ by dyadic scale and central grid cell. Let $U$ consist of $C'_{ij}$ on the indicated remaining annular links and zero elsewhere. Take $I$ the rows used and
\[
\rho_i=\sum_{j\in J:\ (i,j)\ {\rm used}}P_{ij}.
\]

Then $\sum_{i\in I}\rho_i\alpha_i\le\sum_{j\in J}\alpha_j\le K_{\rm ap}D$, and $\sum_{\rm groups}\rho_i\le1$ for each $i$ by disjointness of the columns. The final bound in \eqref{eq:FS10} follows from $G_o\asymp G_j$ and $Q(R)\le E_j$. For \eqref{eq:FS11} use
\[
|U_{ij}|\le C\sqrt{G_o} R\, W_{ij}/\sqrt{\eta\alpha_i\alpha_j}
\]
on the support and Schur's test with weights $\sqrt{\rho_i\alpha_i}$ on the rows and $\sqrt{\alpha_j}$ on the columns after the row division in \eqref{eq:FS11}. The left side of the test of $C'=Y'+Y'B$ against $U$, summed with $\psi(R)$ and integrated, is
\[
\left[\sum_{\rm groups}\psi(R)\|U\|_{\rm HS}^2\right]\asymp\mathcal F .
\]

For the direct term, Cauchy--Schwarz with $h_{ij}$ on $|Y'_{ij}|^2$ gives an upper bound $C\sqrt{\mathcal F\langle\mathcal Z\rangle/\eta}$. Here the $Y'$ sum uses \eqref{eq:FS7} on column $j$ and the other sum uses $h_{ij}\ge\eta$. In the product term discard $k\notin\mathcal K$ by \eqref{eq:FS12}.

Fix $0<\eta'<\eta$. For $k\in\mathcal K$ with $h_{jk}\ge\eta'$ use weight $\alpha_j h_{ij}h_{jk}$ on $|Y'_{ik}|^2$. The weighted sum is at most $C\langle\mathcal Z\rangle$ by \eqref{eq:FS7} on $j$. The complementary sum is bounded by
\[
\left[\sum_{\rm groups}\psi(R)\sum_{j\in J}
     \left(\sum_i |U_{ij}|^2/h_{ij}\right)
     \left(\sum_{k:\ h_{jk}\ge\eta'} P_{jk}/h_{jk}\right)\right]
              \le C\mathcal F/(\eta\eta') .
\]

Thus this cost is $o(\mathcal F)$. For the other $k$ take $V_{kj}=B_{kj}\mathbf{1}_{\{h_{jk}<\eta'\}}$ on $\mathcal K\times J$. The second logarithm of \eqref{eq:FS3}, with the annular link $l$ and the other draw $k$, gives
\[
\left[\sum_{\rm groups}\psi(R)G_o R^2\|V\|_{\rm HS}^2\right]
            \le C\mathcal F\,\big(p\log(\eta/\eta')\big)^{-1}.
\]

The floor is below $\eta'$ eventually, and $G_l\asymp G_o$ on the annular links. Pair $[\sqrt\rho]Y'_{I,\mathcal K}$ with $[\rho^{-1/2}]U V^*$. By \eqref{eq:FS11} and \eqref{eq:FS12} this costs at most $C_\eta\mathcal F/\sqrt{p\log(\eta/\eta')}$. All group constants were fixed before $\eta'$. Take the limsup followed by $\eta'\downarrow0$ to contradict the positive left side. This proves \eqref{eq:FS13}.

\subsubsection{Transferring a step to the reverse row}\label{step:FS5}

Throughout this section all annuli and broadness parameters are fixed. We give the three-portion argument. For each $\xi>0$ there are fixed $\theta,\eta>0$ with
\begin{equation}
\limsup\mu\{j\in\mathcal J(a),\ \sigma_0 R_j\le r_{jl}\le A R_j,\
          r_{il}\ge\sigma_0 R_j,\ h_{ji}\le\eta,\ h_{il}<\theta h_{jl}\}
                   \le\xi .
\label{eq:FS14}\end{equation}

Indeed $G_l\asymp G_j$, $Q(r_{il}),Q(r_{jl})\gtrsim Q(R_j)$ there. Thus outside a set of mass $O(1/H)$ both logarithms of \eqref{eq:FS3} are at most $H$. Fix $H$ large and $\eta=e^{-H}/4$. Discard $h_{jl}>\eta$ by \eqref{eq:FS13} and $h_{jl}\le4e^{2H}\epsilon_{\rm f}$ by \eqref{eq:FS4}. Then $a_{ji}\ge e^{-H}a_{jl}$ and
\[
a_{il}\ge e^{-H}\min(a_{ji},a_{jl})-a_{ji}a_{jl}
                         \ge\tfrac12 e^{-2H}h_{jl}>\epsilon_{\rm f}.
\]

This gives \eqref{eq:FS14} with $\theta=e^{-2H}/2$. If $r_{ji}$ too lies in a fixed annulus the condition $h_{ji}\le\eta$ may be dropped by \eqref{eq:FS13}. In general the other draw $i$ may be arbitrarily far from $j$.

For each $\xi>0$ one can fix $c>0$ small and $C_1<\infty$ large so that, writing
\[
\mathcal U(R)=\{i:cQ(R)\le E_i\le C_1 Q(R),\ q_i(R)\ge c\},
\]
we have
\begin{equation}
\limsup\nu\{j\in\mathcal J(a),\ \sigma_0 R_j\le r_{ji}\le A R_j,\
                              i\notin\mathcal U(R_j)\}\le\xi.
\label{eq:FS15}\end{equation}

To prove this, first use \eqref{eq:FS9} for the upper cutoff. For each $j$, partition the annulus into boundedly many cells of chord diameter at most $\sigma_0 R_j/8$. This follows from the comparison of chord distance and physical torus distance. Outside pairs of $\nu$-mass at most $C p_0$ we have $P_j\{k:r_{ki}\le \sigma_0 R_j/8\}\ge p_0$, since each cell where this fails has probability below $p_0$. Take $p_0$ small. With $v=(X_j-X_i)/r_{ij}$, the negative part of $(X_l-X_j)\cdot v/R_j$ under $P_j$ has expectation at least $7p_0\sigma_0/8$. Its signed expectation is small outside an $o(1)$ set by \eqref{eq:FS9}. Hence there are fixed $b_1,p_1>0$, $A_1<\infty$ such that
\begin{equation}
P_j\{l:(X_l-X_j)\cdot v\ge b_1 R_j,\ r_{jl}\le A_1 R_j\}\ge p_1 .
\label{eq:FS16}\end{equation}

For this step use the uniform first-moment tail in \S\ref{step:FS2} to remove $r_{jl}>A_1 R_j$, then the remaining upper bound $A_1$ on the normalized positive part. These $l$ satisfy $r_{il}\ge(\sigma_0+b_1)R_j$. By \eqref{eq:FS14} without the restriction on $h_{ji}$ and by \eqref{eq:FS13}, all but an arbitrarily small $\nu$-mass of pairs retain probability $p_1/2$ in \eqref{eq:FS16} with $h_{il}\ge\theta h_{jl}$ and $h_{jl}\le1/2$. This uses Markov's inequality on the rejected conditional probability with a tolerance chosen after $p_1$. There $P_{il}=\alpha_l u_{il}\ge(\theta/2)P_{jl}$. Consequently $P_i$ assigns probability at least $\theta p_1/4$ to the portion in \eqref{eq:FS16}. This proves the lower bounds for $E_i$ and $q_i(R_j)$, and hence \eqref{eq:FS15}.

We now construct the rectangles for the last test. By \eqref{eq:FS2} and \S\ref{step:FS2} above, take pairs of positive $\nu$-mass with a broad center $j$ in the smaller window $|\log_2R_j-b_z(s)|\le12h^2$ and $i$ in a fixed annulus. Apply the preceding proof with sufficiently small loss, retaining \eqref{eq:FS16} under $P_i$ and $i\in\mathcal U(R_j)$. The new center $i$ is broad and $R_i\asymp R_j$. Reversal costs a fixed factor by \eqref{eq:FS9}. In reverse use the cell argument with diameter at most $\min(\sigma_0,b_1)R_j/8$ to require
\[
P_i\{k:r_{kj}\le\min(\sigma_0,b_1)R_j/8\}\ge p_2
\]
at arbitrarily small fixed loss. One may take the diameter to be a fixed small multiple of $R_i$ uniformly on these pairs. The projection $(X_k-X_i)\cdot v/R_j$ now has two separated positive portions at bounded distances, one near $r_{ij}/R_j$ and another above $r_{ij}/R_j+b_1$. Its mean is small after applying \eqref{eq:FS9} at $i$. By the same tail argument with reversed sign there is a third portion, below a fixed negative number and at bounded distances, with probability bounded below. Thus these three portions and the new center are pairwise separated by fixed multiples of $R_i$. The new centers have positive $\nu_0$-mass by reversal followed by projection to the central marginal. Relabel them $j$.

Use \eqref{eq:FS15} and \eqref{eq:FS13} again on a fixed annulus containing all three portions. By choosing the losses small, a positive mass of centers retain a fixed positive probability in each portion on targets in $\mathcal U(R_j)$ with $h_{ji}\le1/2$. Use new fixed constants $c,C_1$ in $\mathcal U$. At each dyadic $R=R_j$ take a physical grid with cell diameter sufficiently small compared with the separation times $R$. Each portion meets boundedly many cells. Choose one cell per portion capturing probability at least $p>0$ on these targets. Group the centers by their own cell and the ordered triple of chosen cells. Intersect each chosen cell with $\mathcal U(R)$, obtaining sets $I,L_1,L_2$. Along with the center set $J$ these are pairwise separated by at least $c_1R$ and have union of diameter at most $R/c_1$. Make all selections using the physical data and the matrix, with fixed tie breaking independent of $y$. All rows in $I,L_1,L_2$ are broad with fixed parameters by \S\ref{step:FS2}. Each label is in boundedly many of these sets over all groups at a fixed offset. At fixed scale this follows from the grid and bounded number of triples at each central cell, and across scales from $E_i\asymp Q(R)$.

Finally \eqref{eq:FS5} with $A\ge1/c_1,\ \delta=c$ allows discarding a small fixed mass of centers and all empty groups so that
\begin{equation}
\sum_{i\in I}\alpha_i+\sum_{l\in L_1\cup L_2}\alpha_l\le K_{\rm ap}D
\label{eq:FS17}\end{equation}
by taking any surviving central column in the group. The remaining centers still have $\nu_0$-mass bounded below. Thus \eqref{eq:FS10} holds with $\rho_i=1$ on $I$, using $G_i\asymp G_o$ and $E_i\gtrsim Q(R)$ there for the last bound of \eqref{eq:FS10}.

\subsubsection{The common-neighbor test}\label{step:FS6}

On each group of \S\ref{step:FS5} use the full rectangle $U=C'_{I,J}$. Subtract the datum $X'_o$ on both sides of the commutator. On all rows and columns in the rectangle $|X'_i-X'_o|\le C R\sqrt{G_o}$. The submatrix of $S$ is a contraction both on scalars and on the Hilbert direct sum. Thus \eqref{eq:FS11} holds, also on all subrectangles. We have
\begin{equation}
\begin{aligned}
 \left[\sum_{\rm groups}\psi(R)\|U\|_{\rm HS}^2\right]&\ge c_2\mathcal F,\\
 \left[\sum_{\rm groups}\psi(R)\sum_{i\in I,j\in J}|U_{ij}|^2/h_{ij}\right]
                       &\le C(1+K_{\rm ap}D)\mathcal F .
 \end{aligned}
\label{eq:FS18}\end{equation}

The lower bound uses the annular probability $p$. The upper bound uses $W_{ij}/h_{ij}\le W_{ij}+\alpha_i\alpha_j$ and \eqref{eq:FS17}.

Test $C'=Y'+Y'B$ against $U$, summing with $\psi(R)$ and integrating as in \eqref{eq:FS18}. By \eqref{eq:FS7} on $j$, the direct term costs at most $C\sqrt{(1+K_{\rm ap}D)\mathcal F\langle\mathcal Z\rangle}=o(\mathcal F)$. By \eqref{eq:FS12} only $k\in\mathcal K$ remain in the product. Partition $\mathcal K$ into two sets $F_1,F_2$ so every $k\in F_b$ has distance at least $c_1R/3$ from all of $L_b$. This is possible by separation. For a part write $F,L_*$ for the corresponding sets and insert probabilities
\[
\pi_j(l)=P_{jl}\mathbf{1}_{\{l\in L_*,\,0<u_{jl}\le1\}}/m_j,\qquad
             m_j=\sum_{l\in L_*:\,0<u_{jl}\le1}P_{jl}\ge p .
\]

The product for this part before inserting the probabilities is
\[
\sum_{i\in I,j\in J,k\in F}\overline U_{ij}\cdot Y'_{ik} B_{kj}.
\]

For dyadic $0<v\le1$ and fixed small $t_1,t_2>0$ put
\[
J_{lv}=\{j\in J:v/2<u_{jl}\le v\},\quad
 I_{lv}=\{i\in I:h_{il}\ge t_1v\},\quad
 F_{lv}=\{k\in F:h_{kl}\ge t_2v\}.
\]

On $J_{lv}$ we have $v/4<h_{jl}\le v$ and $\pi_j(l)\le\alpha_l v/p\le 2P_{jl}/p$. Write $\sum_*$ for summation over groups, parts, $l\in L_*$ and these $v$ with nonempty $J_{lv}$.

\textbf{First rejection.} Discard $i\notin I_{lv}$ while retaining all $k\in F$. Summing in $l,v$ gives a multiplier $0\le f_{ij}\le1$ on $U_{ij}$ in a part. By \eqref{eq:FS14} without the restriction on $h_{ji}$,
\[
\lim_{t_1\downarrow0}\limsup
 \frac1{\mathcal F}\left[\sum_{\rm parts}\psi(R)
              \sum_{i\in I,j\in J}|U_{ij}|^2 f_{ij}^2\right]=0 .
\]

Indeed $f_{ij}^2\le f_{ij}$, $|U_{ij}|^2\le C G_j R^2W_{ij}$, the two cells are separated and on the rejected terms $h_{il}<4t_1h_{jl}$. The second squared factor in Cauchy--Schwarz is at most
\[
\left[\sum_{\rm parts}\psi(R)\|Y'_{I,F}B_{F,J}\|_{\rm HS}^2\right]
                    \le C\mathcal F
\]
by \eqref{eq:FS12} and $\|B\|_{\rm op}\le2$. Fix $t_1$ so the cost in the limsup is less than $c_2\mathcal F/8$ in relative terms.

\textbf{Second rejection.} For $i\in I_{lv}$ discard $k\notin F_{lv}$ within $F$. On $h_{jk}>\eta$ the coefficients after summation of the probabilities have modulus at most one. Use $\alpha_j h_{ij}h_{jk}$ on $|Y'_{ik}|^2$ as in \S\ref{step:FS4}. By \eqref{eq:FS7} at $j$, \eqref{eq:FS18} and $\sum_{k:\,h_{jk}>\eta}P_{jk}/h_{jk}\le1/\eta$ this costs at most $C\sqrt{(1+K_{\rm ap}D)\mathcal F\langle\mathcal Z\rangle/\eta}=o(\mathcal F)$ for any fixed $\eta>0$.

For the other rejected terms set $V_{kj}=B_{kj}\mathbf{1}_{\{h_{jk}\le\eta\}}$ on $(F\setminus F_{lv})\times J_{lv}$. Given $\xi>0$, choose $\eta,t_2$ small enough in \eqref{eq:FS14} to obtain
\[
\limsup\frac1{\mathcal F}
 \left[\sum_*\psi(R)\alpha_l v\,G_o R^2\|V\|_{\rm HS}^2\right]\le C\xi .
\]

Here $\alpha_l v\le2P_{jl}$, $h_{kl}<4t_2h_{jl}$, $r_{kl}\ge c_1R/3$ and $l$ is in a fixed annulus about $j$. Also
\[
\left[\sum_*\psi(R)\alpha_l v\,\|Y'_{I_{lv},F}\|_{\rm HS}^2\right]
             \le C\mathcal F/t_1 .
\]

Indeed at each $i$ sum $v$ up to $h_{il}/t_1$, use $\sum_l\alpha_l h_{il}\le1$, and apply \eqref{eq:FS12}. Pair this matrix with $U_{I_{lv},J_{lv}}[\pi_j(l)]V^*$. By \eqref{eq:FS11} on the subrectangle the total cost divided by $\mathcal F$ has limsup at most $C\sqrt{\xi/t_1}$. Choose $\xi$ after $t_1$ to make this less than $c_2/8$.

\textbf{Retained terms.} Using $\|B_{F_{lv},J_{lv}}\|_{\rm op}\le2$ and bounding the probabilities as above, the cost is at most
\[
C\left[\sum_*\psi(R)\alpha_l v\,\|Y'_{I_{lv},F_{lv}}\|_{\rm HS}^2\right]^{1/2}
  \left[\sum_*\psi(R)\alpha_l v\,\|U_{I_{lv},J_{lv}}\|_{\rm HS}^2\right]^{1/2}.
\]

The second bracket is $O(\mathcal F)$ by summing $2P_{jl}$ for each $j$. In the first bracket the coefficient, apart from $\psi(R)$, for each $i,k$ in a part is at most
\[
C(t_1,t_2)\sum_{l\in L_*}\alpha_l\min(h_{il},h_{lk})
 \le C(t_1,t_2)\sqrt{K_{\rm ap}D}\left(\sum_{l\in L_*}\alpha_l h_{il}h_{lk}\right)^{1/2}
\]
by the dyadic sum and \eqref{eq:FS17}. Cauchy--Schwarz bounds the first bracket by
\[
C\sqrt{K_{\rm ap}D}
 \left[\sum_{\rm parts}\psi(R)\|Y'_{I,F}\|_{\rm HS}^2\right]^{1/2}
 \left[\sum_{\rm parts}\psi(R)\sum_{i\in I,k\in F,l\in L_*}
                        \alpha_l h_{il}h_{lk}|Y'_{ik}|^2\right]^{1/2}.
\]

The first new bracket is $O(\mathcal F)$ by \eqref{eq:FS12}. The second is $O(\langle\mathcal Z\rangle)$ by \eqref{eq:FS7} at the \textbf{witness $l$}. Indeed $l\in\mathcal U(R)$ has fixed annular probability at this radius and belongs to boundedly many such sets at each offset. Taking the square root of the product of the two original brackets,
the retained terms divided by $\mathcal F$ cost at most
\[
 C(t_1,t_2)
 \left(K_{\rm ap}D\,\frac{\langle\mathcal Z\rangle}{\mathcal F}\right)^{1/4}
 =o(1) .
\]
 Together with the two rejection bounds and the direct and remote terms, this contradicts \eqref{eq:FS18}. The proof of \eqref{eq:FS6} is complete.

\clearpage
\section{Loss of energy across moving scales}\label{sec:iteration}

\subsection{The quantity propagated by the clock}\label{sec:FA}
To make the terminal scattering energy small we track the time integral of the sphere centroid loss on rows with sufficiently large physical displacement. The omitted rows contribute at most the physical centroid loss up to a small error, so the mean of the retained integral at the largest test scale controls the terminal energy in \eqref{eq:FA5}. Propagating a bound on its local positive excess also controls the exceptional regions where the next scale could encounter many active rows.

\subsubsection{Inputs for the halving argument}\label{step:FA1}

We now assemble the estimates for Proposition~\ref{ph:small}.
Fix $C'_{\rm box}>0$ and require $C_N>C'_{\rm box}$. All constants
in the following bounds can be fixed before choosing $C_T,C_N$.
For any sufficiently large fixed accuracy exponent $P_{\rm acc}$,
let $l_0=\lceil e^{C'_{\rm box}K}\rceil$ and take
$A_0>2P_{\rm acc}$ in Proposition~\ref{ct:budget}. We have
\begin{equation}\label{eq:FA1}
 \begin{aligned}
  \bar f(0)&\le C_{\rm in}K,\qquad
   V^{-1}\mathbf E F^{(4)}(0)\le e^K,\\
  \delta_0^{\rm box}
  &=\mathbf E_z\left(l_0^{-2}\sum_{i\in B(z,l_0)}d_i(0)-C_{\rm box}K\right)_+
      \le\mathcal B^{-P_{\rm acc}},\qquad
   \epsilon\le\mathcal B^{-P_{\rm acc}} .
 \end{aligned}
\end{equation}
Indeed $\log K\le\Lambda+O_\kappa(1)$ and $K\gtrsim_\kappa M/\Lambda$,
so $A_0\Lambda^4\ge P_{\rm acc}(\log K)^4$ for large $M$.
This proves the box estimate from \eqref{intro:budget}, with $z$ a
uniform lattice center. The bound for the physical fourth moment follows
from \eqref{ph:fourth}. Indeed $P/K\lesssim_\kappa
\Lambda(M^{.0001})^{-.00005}=o(1)$, so $8P+o(P)\le K$. Finally
$L_{\rm c}^{.1}\gtrsim M^{.02}$ gives the accuracy for
\eqref{eq:SB2} and \eqref{eq:SC3}. The drift in \S\ref{step:SC3}
gives $\bar f(s)\le e^{4T\epsilon}\bar f(0)$, and \eqref{eq:HG1}
at time $T$ gives the aperture bound. Thus
\begin{equation}\label{ph:inputs}
 \mathfrak f=\sup_{s\le T}\bar f(s)\le 2 C_{\rm in}K,\qquad
 \mathscr D=\int_0^T\bar f(s)\,ds\le T\mathfrak f,\qquad
 V^{-1}\mathbf E\sum_i\alpha_i(T)\le C e^{-T}.
\end{equation}
The last estimate uses physical averaging at fixed prospective clocks,
with $\sigma\sqrt M\le1$ and $\tau\le e^{-2T}$. The factors of
$\sqrt M$ there come from the original Gaussian distribution.

In what follows take $P_{\rm acc}\ge100$. For the moving threshold
in \S\ref{step:FV1} use $P_{\rm err}=10$, $C_0=1$ in its polynomial
bounds, $C_1=2$ for the speed and $C_3=102$. Indeed
$T,\log N,\mathfrak f\le\mathcal B$ eventually, and
$\epsilon(1+T)\mathfrak f\le\mathcal B^{-P_{\rm err}-3}$.
Fix $C_2,D_{\rm v},C_4$ as in that estimate, and then a fixed
$G_0\ge\max(500,C_2)$ for the smoothing. The constant $C_0$ in
the interval width below will be chosen separately.

\subsubsection{The quantity to propagate}\label{step:FA2}

Recall from \S\ref{step:FC1} that the retained loss is
\begin{equation}\label{ph:sphere}
 J_n^*(s)=\int_0^s
 P_{n-1}*\sum_{i:\,e_i(v)\ge\mathcal B^{-100}R_n^2}
                Z_i(f_{R_n,\cdot})(v)\,dv .
\end{equation}
Write $h=\log\mathcal B$ and put
\begin{equation}\label{eq:FA2}
 g_n=\lambda_{\mathcal B^{G_0}R_n},\qquad
 A_n(s)=g_n*J_n^*(s),\qquad
 n_{\rm top}=\left\lfloor\frac{T}{3\log2}\right\rfloor .
\end{equation}
Choose $n_{\rm in}=\lceil C_{\rm start}K\rceil$ with
$C_{\rm start}\log 2>1+\max(C'_{\rm box},1)$, so
$R_{n_{\rm in}}\ge e^K\max(l_0,e^K)$ eventually.
For $n_{\rm in}\le n\le n_{\rm top}$ we have
$\mathcal B^{G_0}R_n\le\mathcal B^{G_0}e^{T/3}=o(N)$ by
\eqref{ph:clock}. For any deterministic $0\le s\le T$ and
any event family $\mathcal A_y$ of spatially averaged probability
$p_{\mathcal A}$,
\begin{equation}\label{eq:FA3}
 \left\langle\mathbf1_{\mathcal A_y}
 \left(g_n*Q_n(s)+\int_0^s g_n*Z_n(v)\,dv\right)(y)\right\rangle
 \le C_{\rm pad} K p_{\mathcal A}+\mathcal B^{-10}+o_{n_{\rm cp}}(1).
\end{equation}
Here $\langle\cdot\rangle=V^{-1}\int_y\mathbf E(\cdot)\,dy$.
Indeed apply \eqref{eq:FV4} with $m=n$, $g=g_n$ and
$L=\mathcal B^{G_0}R_n$, using $l_0\le R_n\le L\le N$.
In addition to a copy error, the terms independent of $p_{\mathcal A}$
cost at most
\begin{equation}\label{ph:pad}
 C\delta_0^{\rm box}+C(\epsilon+e^{-T})T\mathfrak f+
 C\mathcal B^{-G_0}\sqrt{(1+G_0h)T\mathfrak f}
 \le\mathcal B^{-10}
\end{equation}
by \eqref{eq:FA1} and \eqref{ph:inputs}. The coefficient $C_{\rm pad}$
is independent of $C_T,C_N$. Put $H_0=2C_{\rm pad}K$ and select
$\mathcal A_y=\{A_n(s,y)>H_0\}$. Since $A_n$ is bounded by the
integral in \eqref{eq:FA3},
\begin{equation}\label{ph:excess}
 \langle\mathbf1_{\mathcal A_y}A_n(s,y)\rangle
 \le (H_0/2)p_{\mathcal A}+\mathcal B^{-10}+o_{n_{\rm cp}}(1) .
\end{equation}
Subtracting $H_0p_{\mathcal A}$ gives
\begin{equation}\label{eq:FA4}
 \langle(A_n(s)-H_0)_+\rangle\le\mathcal B^{-10}+o_{n_{\rm cp}}(1)
 \qquad(0\le s\le T).
\end{equation}

At $n=n_{\rm top}\ge n_{\rm in}$ the reverse bound is
\begin{equation}
2\langle A_n(T)\rangle
                          \ge \bar f(T)-\mathcal B^{-10}-o_{n_{\rm cp}}(1).
\label{eq:FA5}\end{equation}

Indeed, integrating \eqref{eq:Y9} over the center without an event,
the initial energy per site equals $\bar f(0)$ up to
$C\sqrt{Ke^K}/R_n$ by \eqref{eq:Y12}. The terminal energy is
at most $C R_n^2(1+\log N)e^{-T}\le C(1+\log N)e^{-T/3}$ by
\eqref{eq:Y11}. Both errors are exponentially small by the entrance
condition, $T=C_TK$ and $\log N=O(K)$ at fixed multipliers. By
\eqref{eq:FC3} and the unit masses of the kernels, the integrated
loss omitted in $A_n(T)$ is at most
\[
 V^{-1}\int_0^T\mathbf E\sum_j Z_j(X)(s)\,ds
       + C\mathcal B^{-50}\mathscr D .
\]
The drift calculation of \S\ref{step:Y3} applies to $X$ without
using a uniform bound on the jump size. It gives
\begin{equation}\label{ph:reverse}
 \frac{2}{V}\int_0^T\mathbf E\sum_j Z_j(X)(s)\,ds
 =\bar f(0)-\bar f(T)
 +O\big((\epsilon+e^{-T})\mathscr D\big)+o_{n_{\rm cp}}(1).
\end{equation}
The drift error for the sphere test has the same bound by
\eqref{eq:Y10}. Twice its total loss is therefore $\bar f(0)$
up to the endpoint and drift errors. Subtracting twice the omitted
loss gives \eqref{eq:FA5}.

\subsubsection{One reduction in the height}\label{step:FA3}

Fix $H_{\rm fin}>0$, $\nu=1/16$. For an integer $a\ge n_{\rm in}$
measure the excess above $H$ by
\begin{equation}\label{eq:FL2}
 \mathcal R(a,H)=\max_{a\le k\le n_{\rm top}}
 \left\langle\big(A_k(s_k)-H\big)_+\right\rangle,\qquad
 s_k=\min(T,(k-a)/\nu).
\end{equation}
The empty maximum is zero. Since $J_k^*$ increases in time,
this equals the supremum over all deterministic times $0\le s\le T$ and
indices $a+\nu s\le k\le n_{\rm top}$. For
$H_{\rm fin}\le H\le H_0$ write
\begin{equation}\label{ph:halve}
 D=D_H=\sqrt{KH},\qquad
 H\le\sqrt{2C_{\rm pad}}\,D,\qquad
 D\ge\sqrt{KH_{\rm fin}}\gg h^2 .
\end{equation}
Here $D$ is the aperture parameter of \S\ref{step:FS1}. We prove
that for fixed sufficiently large $C_0,U$,
\begin{equation}\label{eq:FA6}
 \begin{gathered}
  a'=a+\left\lceil5h^3+C_0UD(1+\log_+(K/H))\right\rceil,\\
  \boxed{\mathcal R(a',H/2)\le K^{10}\mathcal R(a,H)+\mathcal B^{-1}.}
 \end{gathered}
\end{equation}
Here $\log_+x=\max(0,\log x)$. The constants in the width are
chosen before $C_T,C_N$. The bound holds for sufficiently large
$M$ uniformly in $E$, and then all sufficiently large finite
$n_{\rm cp}$ at each input.
The common speed in \eqref{eq:FL2} costs a single displacement
$\nu T$ over the entire iteration.

\subsection{Loss across a moving interval of scales}\label{sec:FL}
Subtracting smaller sphere tests from a fixed upper test produces
a negative drift as the lower scale moves. This absorbs the cost
of rows where the mean weighted step length is small compared
with its root mean square. The other rows will be tested over a
whole interval of offsets using the variation at one threshold.

\subsubsection{A common event for the moving tests}\label{step:FL1}

Fix an output index $m\le n_{\rm top}$ and a deterministic $t\le T$
with $m\ge a'+\nu t$. Put $n_0=a$, $\varepsilon_H=\mathcal R(a,H)$,
$g=g_m$, $G=g*P_m$, and $R_k=2^k$ also for real $k$.
For this proof only, use the selected averages
\[
 \langle F\rangle=V^{-1}\int_y\mathbf E[\mathbf1_{\mathcal A_y}F_y]\,dy,
 \qquad [F]=\int_0^t\langle F(s)\rangle\,ds,\qquad p=\langle1\rangle
\]
with arbitrary measurable events $\mathcal A_y$ on the trajectory.
Thus \eqref{eq:FA3} reads
$\langle g*Q_m(t)\rangle+[g*Z_m]\le
 C_{\rm pad}Kp+\mathcal B^{-10}+o_{n_{\rm cp}}(1)$.
The physical row variables, $Q_k,Z_k,K_{m,k}$ and $J_k^*$ are
those of \S\ref{step:FC1}, with $K_{m,m}=\delta_0$.
Every $o_{n_{\rm cp}}(1)$ below is uniform over the deterministic indices, times
and events by the unconditional bounds on the errors.
\subsubsection{Moving between two sphere tests}\label{step:FL2}

For an increasing real lower index $b=b(s)$ with $b'=\nu$ and
\[
n_0+2h^3+\nu s\le b(s)\le m-2h^3,\qquad 0\le s\le t,
\]
let
\[
\psi(v)=\tfrac12\beta e^{-\beta |v|},\qquad
   \beta=1/h,\qquad
   \omega_b(k)=\int_{k}^{k+1}\psi(v-b)\,dv.
\]

Collapse the tails outside $0,\ldots,m$ to the respective endpoints to make the weights a probability on these integers. Define the smoothed tests
\begin{equation}
\begin{aligned}
       Q^y_k&=(g*K_{m,k}*Q_k)(y),\qquad
       Z^y_k=(g*K_{m,k}*Z_k)(y),\\
       \mathcal D_b(s,y)&=Q_m^y(s)-\sum_{k=0}^m\omega_b(k)Q_k^y(s),\\
       \mathcal Z_b(s,y)&=
        \left(g*P_{m-1}*\sum_{j:e_j(s)\ge {\mathcal B}^{100} R_b^2}
                           Z_j(f_{R_m,\cdot})(s)\right)(y),\\
       d_b^\psi(s,y)&=\sum_{ji}G(y-j) W_{ji} r_{ji}^2
                                           \psi(\log_2 r_{ji}-b).
 \end{aligned}
\label{eq:FL5}\end{equation}

Always set the edge weight at $r=0$ to zero. The quantity $\mathcal D_b$ is nonnegative by \eqref{eq:LL4}, and
\[
\partial_b\sum_k\omega_b(k)Q_k^y
              =\sum_{k=1}^m \psi(k-b)(Q_k^y-Q_{k-1}^y)\ge0,
\]
where the state is fixed for this derivative. The expectation with any of the indicated events satisfies
\begin{equation}
\left[\partial_b\sum_k\omega_b(k)Q_k^y\right]
                             \ge c[d_b^\psi]-{\mathcal B}^{-10}.
\label{eq:FL6}\end{equation}

Indeed consider a pair of distance $r$ with $a=\lceil\log_2 r\rceil$. For a fixed sufficiently large integer $c_1$ it suffices to take $c_1<a\le m$. All other lengths cost at most $C e^{-c h^2}[d/V]_{\rm all}$ in the target, where the last notation means $V^{-1}\int_0^t\mathbf E d(s)\,ds$. This follows by integrating the normalized kernel $G$ over $y$ and dropping the event. For the indicated pair the contribution to $Q_a^y-Q_{a-c_1}^y$ is nonnegative at every $y$, and after dividing out $W_{ji}$ it is at least $c r^2 G(y-j)$ up to an error with $L^1(dy)$ norm at most ${\mathcal B}^{-20}r^2$. To check this use the first identity of \eqref{eq:Y2} at $a$ and integrate over the ball $r_{xj}\le c R_a$, giving a lower bound $c r^2$ for the bare integral. At $a-c_1$ use \eqref{eq:Y3}, giving at most $C(1+c_1)2^{-2c_1}r^2$. The replacement of both spatial factors by $G(y-j)$ in these integrals is justified in \S\ref{step:FL3} below. Now retain only the indices between $a-c_1+1$ and $a$ in the derivative for this pair. Their weights are at least $c\psi(\log_2 r-b)$. Use pairwise positivity in \eqref{eq:LL4}, sum over the pairs, and integrate.

\subsubsection{Replacement of a spatial factor}\label{step:FL3}

For each $k\le m$ write
\[
G_k=g*K_{m,k}*P_{k-1},\qquad G=G_k*\lambda_{R_k}.
\]

With a fixed pair $(j,i)$ set $\Delta_{k,i}(x)=f_{R_k,x}(i)-f_{R_k,x}(j)$, leaving the row $j$ implicit. Use the unweighted Hilbert space $L^2(dx)$ of this vector function. We claim
\begin{equation}
\int_y\int_x |G_k(y-x)-G(y-j)|\,|\Delta_{k,i}(x)|^2\,dx\,dy
                          \le {\mathcal B}^{-30}r_{ji}^2 .
\label{eq:FL7}\end{equation}

The spatial translation modulus of $g=\lambda_{L}$ in $L^1$ is at most $C\min(1,r/L)$ for displacement $r$, $L={\mathcal B}^{G_0}R_m$. This follows from its formula and the chord triangle inequality, or integration of the gradient along a shortest arc. Use the same estimate after probability convolution and $\int r_{x0}\lambda_{R_k}(x)\,dx\le C R_k$, as in \S\ref{step:LL3}. Consequently the integral of the absolute difference over $y$ is at most $C\min(1,(R_k+r_{xj})/L)$.

When $r_{ji}>{\mathcal B}^{50}R_k$ use \eqref{eq:Y3} directly with this bounded multiplier, since $(1+\log u)/u^2$ decreases for $u\ge1$. Otherwise restrict first to $r_{xj}\le {\mathcal B}^{100}R_k$, where the multiplier is at most $C {\mathcal B}^{100-G_0}$. On the complement the two distances from $x$ are comparable, so \eqref{eq:Y2} bounds $|\Delta_{k,i}|^2$ by $C r_{ji}^2\lambda_{R_k}(x-j)$. The tail of this density beyond ${\mathcal B}^{100}R_k$ costs $C {\mathcal B}^{-200}$. This proves \eqref{eq:FL7}.

Let $U$ be a random outgoing displacement from $j$ under $P_{ji}$, with the zero step included. Use $\mathsf E$ only for this row average at the given state. Then the contribution of $j$ to $Z^y_k$ may be replaced by
\[
G(y-j)\,\alpha_j \|\mathsf E\Delta_{k,i}\|_{L^2(dx)}^2
\]
at cost ${\mathcal B}^{-30}d_j$ in $L^1(dy)$, by Jensen inside the absolute-difference estimate \eqref{eq:FL7}. Similarly for $Q_k^y$ use the row average of the squared length instead of the squared length of the average. All such errors are unconditional, including when an event is later imposed. They can be summed over a polynomial number of indices or over a time or shift interval of polynomial length in $K$.

Write $J_k v$ temporarily for the isometric map of an ambient Euclidean vector $v$ into this Hilbert space by $x\mapsto d f_{R_k,x}(X_j)v$, at fixed $j$. Then \eqref{eq:Y2}--\eqref{eq:Y3} give
\begin{equation}
\begin{aligned}
    \|\Delta_{k,i}\|&\le \min\{r,\, C R_k (1+\log_+(r/R_k))^{1/2}\},\\
    \|\Delta_{k,i}-J_k U\|&\le C r\min(1,r/R_k),\qquad r=|U|.
 \end{aligned}
\label{eq:FL8}\end{equation}

In particular if $e_j\le {\mathcal B}^{100}R_k^2$ and $k\le m-h^3$,
\begin{equation}
\left|\|\mathsf E\Delta_{m,i}\|^2-|\mathsf E U|^2\right|
       \le C\sqrt{e_j}\,e_j/R_m\le {\mathcal B}^{-30}e_j.
\label{eq:FL9}\end{equation}

This follows from the difference of the two norms bounded by $C e_j/R_m$ and the sum bounded by $2\sqrt{e_j}$. In the opposite direction, for any set of rows with $e_j\ge {\mathcal B}^{100}R_k^2$,
\begin{equation}
\int_y\sum_{\text{these }j}
          \left(G_k* Z_j(f_{R_k,\cdot})\right)(y)
         \le C R_k^2(1+\log N)\sum_{\text{these }j}\alpha_j
         \le {\mathcal B}^{-30}d
\label{eq:FL10}\end{equation}
by the first line of \eqref{eq:FL8}. The estimates apply when the row sets depend on the state.

\subsubsection{A bound for the change in the centroid under a moving average}\label{step:FL4}

Use the length weight
\[
w_b(r)=r^2\psi(\log_2 r-b),\qquad
 e_j^\psi=\mathsf E w_b(|U|),\quad
 l_j^\psi=\mathsf E\sqrt{w_b(|U|)},\quad
 \xi_j^\psi=l_j^\psi/\sqrt{e_j^\psi}.
\]

At zero moment put $\xi_j^\psi=0$. The function $w_b$ increases strictly from zero to infinity. At positive moment let $R_*>0$ be determined by $w_b(R_*)=e_j^\psi$. It depends on the state, row and current lower index. For the following estimate we can treat an individual row with positive moment.

\textbf{Comparison of the averaged centroids.} For any subset $\mathcal K$ of the indices $1\le k<m$, even if chosen separately for each row,
\begin{equation}
\sum_{k\in\mathcal K}\omega_b(k)
    \left(\|\mathsf E\Delta_{k,i}\|^2-|\mathsf E U|^2\right)
                  \le C e_j^\psi (\xi_j^\psi)^{1/2}.
\label{eq:FL11}\end{equation}

For details, write $p(r)=\psi(\log_2 r-b)$ and
$A(r)=(r/R_*)^{1/8}+(R_*/r)^{1/8}$ for $r>0$. The following two elementary sums hold, with zero products interpreted by limits.
\begin{equation}
\begin{aligned}
   \sum_{R_k\le R_*}\omega_b(k)
       \min\{r^2, R_k^2(1+\log_+(r/R_k))\}
       &\le C r^2 p(r)A(r)^2,\\
   \sum_{R_k>R_*}\omega_b(k)\min(1,\max(r,t)/R_k)
       &\le C\sqrt{p(r)p(t)}\,A(r)A(t) \qquad (r,t>0).
 \end{aligned}
\label{eq:FL12}\end{equation}

Here only uncollapsed interior indices are used. Indeed $\omega_b(k)\le C p(r)2^{\gamma|k-\log_2 r|}$ with $\gamma=\beta/\log 2$. Up to $\log_2 r$ the first sum is geometric with a linear factor. For any larger indices up to $\log_2 R_*$ use the same ratio estimate, bounding
$(1+\log_2(R_*/r))(R_*/r)^\gamma$ by $C(R_*/r)^{1/4}$. For the second sum put $v=\max(r,t)$. Above $\log_2 v$ the sum costs at most $C p(v)$. Below it and above $\log_2 R_*$ use the bound
$C p(v)(1+\log_+(v/R_*))\max(1,v/R_*)^\gamma$.
To replace $p(v)$ by $\sqrt{p(r)p(t)}$ the extra factor is at most
$\max(r/t,t/r)^{\gamma/2}$. Express both lengths in units of $R_*$. For $\gamma\le1/32$ the powers and logarithm are absorbed by $C A(r)A(t)$.

For $R_k\le R_*$ discard the negative term in \eqref{eq:FL11} and apply Minkowski in the weighted direct sum, then \eqref{eq:FL8} and the first estimate of \eqref{eq:FL12}. This gives an upper bound $C(\mathsf E\sqrt{w_b(r)}A(r))^2$. For $R_k>R_*$ write the squared norms as bilinear forms on two independent copies of $U$, of lengths $r,t$. By \eqref{eq:FL8} and the isometry, the absolute difference of the two integrands is at most $C rt\min(1,\max(r,t)/R_k)$. The second estimate of \eqref{eq:FL12} gives the same bound as for the lower indices. Finally write $v=\sqrt{w_b(r)/e_j^\psi}$. The two-sided bound on its growth relative to $r/R_*$ has exponents $1\pm\gamma/2$. Thus
\[
v A(r)\le C(v^{3/4}+v^{5/4}),\qquad
       \mathsf E v=\xi_j^\psi,\qquad \mathsf E v^2=1 .
\]

Jensen and interpolation give
$\mathsf E v^{3/4}+\mathsf E v^{5/4}\le2(\xi_j^\psi)^{3/4}$,
which yields \eqref{eq:FL11} since $0\le\xi_j^\psi\le1$.

\textbf{Removal of the large physical rows.} As the lower index obeys the separation in \S\ref{step:FL2}, indices $k=0$ or $k>m-h^3$ have total probability at most $C e^{-c h^2}$. Their integrated cost in either direction is negligible by $Z_k\le Q_k$ and \eqref{eq:Y3}. On other indices, when $e_j\ge {\mathcal B}^{100}R_k^2$, use \eqref{eq:FL10} on the positive term in the difference $Z_k^y-Z_m^y$ and retain the negative term. The sum of retained weights is bounded below by a numerical constant on every row with $e_j\ge {\mathcal B}^{100}R_b^2$, since all $k\le\lfloor b\rfloor$ qualify. On the remaining row-index pairs apply \eqref{eq:FL7}, \eqref{eq:FL9}, then \eqref{eq:FL11} for this row's subset of indices. We obtain
\begin{equation}
\left[\sum_k\omega_b(k)(Z_k^y-Z_m^y)\right]
     \le -c[\mathcal Z_b]+C\left[\sum_j G(y-j)\alpha_j
                                   e_j^\psi(\xi_j^\psi)^{1/2}\right]
                                   +{\mathcal B}^{-10}.
\label{eq:FL13}\end{equation}

Here the negative term is the actual spatially smoothed test at $m$. It is not replaced by a physical centroid at high rows. This is essential when a rare long jump affects the physical second moment.

\subsubsection{The moving energy inequality}\label{step:FL5}

For any deterministic $b$ as above and the same event family, integrate \eqref{eq:Y9} with the deterministic mixture in \eqref{eq:FL5} over $[0,t]$. The drift is
\[
2\sum_k\omega_b(k)(Z_k^y-Z_m^y)
                  -\nu\,\partial_b\sum_k\omega_b(k) Q_k^y
                  +\text{angular and copy errors}.
\]

The expected integrated absolute error after the center average is $O({\mathcal B}^{-10})+o_{n_{\rm cp}}(1)$ by \eqref{eq:Y10}, using \eqref{eq:FA1} and \eqref{ph:inputs}. All test mixtures have small amplitude after smoothing. In fact $g*K_{m,k}*P_{k-1}$ has supremum at most $C({\mathcal B}^{G_0}R_m)^{-2}$. Apply \eqref{eq:LL8} to each such test with $L={\mathcal B}^{G_0}R_m$. By Jensen the squared jump rate of the deterministic mixture is
bounded by the mixture of the squared jump rates. For the difference
from the upper test use $|a-b|^2\le2|a|^2+2|b|^2$. Since
$\max_{k\le m}(R_k/L)^2(1+\log(L/R_k))\le C {\mathcal B}^{-2G_0}(1+G_0\log {\mathcal B})$,
the isometry and Cauchy--Schwarz bound the expected absolute
martingale at $t$, averaged in $y$, by
$C\mathcal B^{-G_0}\sqrt{(1+G_0h)T\mathfrak f}\le\mathcal B^{-10}$.
Only now do we insert the arbitrary event.

At time zero, bound the upper test by $G*d_\bullet(0)$ as in
\S\ref{step:LL4}. For each $k\ge n_0$ we have
$g*K_{m,k}*P_k=G$, so \eqref{eq:Y12} gives an initial error at most
$C\sqrt{Ke^K}/R_{n_0}$. For $k<n_0$, the gap of $2h^3$ bounds
the total weight by $e^{-2h^2}$. Thus the selected initial value is
bounded by
\[
 \langle\mathcal D_b(0)\rangle
 \le C\sqrt{Ke^K}/R_{n_0}+CK e^{-2h^2}
 \le \mathcal B^{-10}
\]
for large $K$, uniformly in $b$.

Combining \eqref{eq:FL6} and \eqref{eq:FL13}, choose $c_*>0$ small after the fixed velocity $\nu$, to absorb the rows with $\xi_j^\psi<c_*$. This gives
\begin{equation}
\boxed{\quad
  \langle\mathcal D_b(t)\rangle+[\mathcal Z_b]+[d_b^\psi]
    \le C_\nu \left[\sum_{j:\xi_j^\psi\ge c_*}
                          G(y-j)\alpha_j e_j^\psi\right]
                   +{\mathcal B}^{-8}+o_{n_{\rm cp}}(1).
 \quad}
\label{eq:FL14}\end{equation}

\subsubsection{Selecting one interval of offsets}\label{step:FL6}

To prove \eqref{eq:FA6} take
\[
\mathcal A_y=\{(g*J_m^*(t))(y)>H/2\},\qquad
    \rho=\langle g*J_m^*(t)\rangle\ge Hp/2 .
\]

If the proposed reduction fails, the selected excess, which is
bounded by $\rho$, exceeds $K^{10}\varepsilon_H+\mathcal B^{-1}$.
It therefore suffices to rule out
\begin{equation}
\rho\ge K^{10}\varepsilon_H+{\mathcal B}^{-2}.
\label{eq:FL15}\end{equation}

In all that follows take $n_{\rm cp}$ sufficiently large for fixed parameters, with negligible copy errors. The event is common to every offset, scale, and time below. Set
\[
b(u,s)=n_0+2h^3+\nu s+u,\qquad
   C(u)=\langle\mathcal D_{b(u,t)}(t)\rangle+[\mathcal Z_{b(u,s)}].
\]

For $0\le u\le C_0 U D(1+\log_+(K/H))$ the curve is admissible by
\eqref{eq:FA6}. The function $C$ is nonincreasing by the derivative
in \S\ref{step:FL2} and monotonicity of the upper tag. Since
$\mathcal B^{100}R_{b(u,s)}^2\le\mathcal B^{-100}R_m^2$,
the retained rows include those of $J_m^*$.
Use $\mathcal D_b(t)\le Q_m^y(t)$ and $\mathcal Z_b\le Z_m^y$
in \eqref{eq:FA3}, then \eqref{eq:FL15} and $p\le2\rho/H$, to obtain
\[
\rho\le C(u)\le C K p+{\mathcal B}^{-5}+o_{n_{\rm cp}}(1)
                        \le C'(1+K/H)\rho .
\]

Let $Z=U D$, where $U$ is a sufficiently large fixed number. For $C_0$ sufficiently large depending only on $C'$ there is an interval $[u_0,u_0+2Z]$ in this range with
\[
C(u_0)\le 2 C(u_0+2Z).
\]

Indeed, otherwise partition into consecutive intervals of length $2Z$ and ignore the final remainder. The ratio of the first and last values exceeds $2^{\lfloor C_0(1+\log_+(K/H))/2\rfloor}$, a contradiction. This choice is deterministic, using expected values.

Use the \textbf{second half} of this interval to obtain a lower bound. Set
\[
\begin{aligned}
 b_z(s)&=b(u_0+Z+z,s),\qquad 0\le z\le Z,\\
 \mathcal F&=\int_0^Z [d_{b_z}^\psi]\,dz,\qquad
 \mathcal F_{\rm br}=\int_0^Z
    \left[\sum_{j:\xi_j^\psi\ge c_*}G(y-j)\alpha_j e_j^\psi\right]dz .
 \end{aligned}
\]

The moments and ratios in the last integral are evaluated at $b_z(s)$. Integrating \eqref{eq:FL14} gives
\[
\tfrac12 Z C(u_0)+\mathcal F
          \le C_\nu\mathcal F_{\rm br}+{\mathcal B}^{-7}+o_{n_{\rm cp}}(1).
\]

Since $C(u_0)\ge\rho$, \eqref{eq:FL15} implies, for fixed positive constants $c,c'$,
\begin{equation}
\mathcal F\ge c Z C(u_0)\ge c Z\rho,\qquad
       \mathcal F\ge {\mathcal B}^{-3},\qquad
       \mathcal F_{\rm br}\ge c'\mathcal F .
\label{eq:FL16}\end{equation}

For the upper bound use the \textbf{left endpoint} of the entire
interval. For the test $X'_y$ of \eqref{eq:SG5} at $m$ with density
$g$, use \eqref{eq:FS-variation} with $b_0(s)=b(u_0+Z,s)$.
In the present bracket convention put
\begin{equation}\label{eq:FL17}
 r_*(s)=2^{b_0(s)-40h^2},\qquad
 \mathcal V=\mathcal Z .
\end{equation}
Thus $[\mathcal V]$ integrates over time, centers and the common
event once, independently of the offset $z$.

Apply \S\ref{step:FV1}--\S\ref{step:FV3} with the choices in
\S\ref{step:FA1} and the integer curve $\lfloor b(u_0,s)\rfloor$.
Its increment is bounded by $1+\nu(s-v)$ for $v\le s$.
The ratio of the threshold length in \eqref{eq:FL17} to that of
\eqref{eq:FV1} is at least
\[
 2^{Z-40h^2-\lceil C_4 h^2\rceil}\ge\mathcal B^{D_{\rm v}}
\]
by $Z=UD$ and \eqref{ph:halve}. For triples whose two outer
labels pass the lower threshold, the product kernel is bounded by
that of $Z'_+$. If one fails it, the middle label meets the
stronger requirement at the end of \S\ref{step:FV3}.
The centroid term on the right of \eqref{eq:FV1} is at most
$[\mathcal Z_{b(u_0,s)}]$ by
$\mathcal B^{102}2^{2\lfloor b\rfloor}\ge\mathcal B^{100}2^{2b}$.
The terminal term is at most
$2\langle\mathcal D_{b(u_0,t)}(t)\rangle$, since at least half the
mass of $\omega_{b(u_0,t)}$ is at or below the rounded index and
\eqref{eq:LL4} gives monotonicity. Consequently
\begin{equation}
[\mathcal V]\le C C(u_0)+{\mathcal B}^{-9}+o_{n_{\rm cp}}(1),\qquad
       D\,\frac{[\mathcal V]}{\mathcal F}\le C'/U+o(1).
\label{eq:FL18}\end{equation}

The main constants are independent of $U,C_T,C_N$.

\subsubsection{Inputs of the spatial estimate}\label{step:FL7}

Use \S\ref{step:FS1}--\S\ref{step:FS6} for the curves $b_z$
of \S\ref{step:FL6} and the common event. We argue along a sequence
with $K\to\infty$ satisfying \eqref{eq:FL15} and
\begin{equation}
D[\mathcal V]/\mathcal F\to0 .
\label{eq:FL19}\end{equation}

The choice of sequence is justified in \S\ref{step:FL8}.
Use the full horizon for the aperture estimates and the prefix
$[0,t]$ for both entropy estimates.
We may assume $U,C_0,C_T,C_N\le K$. Then $T,1+\log N=O(K^2)$,
$\mathscr D=O(K^3)$, $D=O(K)$ and $Z=O(K^2)$ by
\eqref{ph:inputs} and \eqref{ph:halve}. Thus the ambient
hypotheses of \S\ref{step:FS1} hold.
Its variation integrates to $[\mathcal V]$, and \eqref{eq:FL16}
gives \eqref{eq:FS2} by taking the smaller of the two broadness
constants. We verify the other hypotheses directly at each offset
and integrate in $z$.

\textbf{Entropy.} Write
$\psi_{z,s}(r)=\psi(\log_2r-b_z(s))$ for $r>0$ and zero at $r=0$,
and $w_z(r)=r^2\psi_{z,s}(r)$. Apply \eqref{eq:FE3} with
$A=\mathcal B^2$, clipping by the maximum with
$\epsilon_{\rm f}=\mathcal B^{-2}$, $L_0=R_m$ and the one-sided
weight $G(y-i)w_z(r_{ik})$. This convolution contains the factor
$\lambda_{R_m}$. In the sum over draws $i,k$ at $j$, rename $i$ as $l$ and
$k$ as $i$. This gives both losses in \eqref{eq:FS3} after integration
in $z$. The coefficient
$1+\log(2+A)\beta(1+\nu)$ is bounded. Uniformly in $z$,
\[
 \xi\le e^{-2h^2},\qquad
 \mathscr B_0\le C K e^{-2h^2}+R_{n_0}^{-2}e^K,\qquad
 \sqrt{\mathscr D\mathscr E}\le\sqrt\epsilon\,\mathscr D .
\]
Indeed the upper gap is at least $2h^3$, and at time zero we split
at $R_{n_0}$ and use \eqref{eq:FA1} on the longer pairs.
The last inequality follows from $\mathscr E\le\epsilon\mathscr D$
on the deterministic prefix. With $\ell=\log(2+\mathcal B^2)$ the
additive errors in \eqref{eq:FE3}, apart from the copy error, are
bounded after integration by
\[
 C Z\ell\bigl(K e^{-2h^2}+R_{n_0}^{-2}e^K+
 (e^{-2h^2}+\sqrt\epsilon)\mathscr D+
 e^{-h^2}\sqrt{\mathscr D}\bigr)=o(\mathcal F).
\]
Here and below we use \eqref{eq:FL16} and the polynomial bounds
above. In particular the factor $\sqrt\epsilon$ is at most
$\mathcal B^{-P_{\rm acc}/2}$.

\textbf{Active aperture.} For a fixed broadness parameter $a_*>0$ and a row in
$\mathcal J(a_*)$ of \S\ref{step:FS1},
write $R_j=2^n$. By \S\ref{step:FS2} we have
$E_j\le5 R_n^2\psi(n-b_z(s))$ and $q_j(R_n)\ge c(a_*)>0$.
Fix $A,\delta$ in \eqref{eq:FS5}, decreasing $\delta$ if needed
to have $\delta<1$. Since $|n-b_z(s)|\le16h^2$,
\[
 n<m,\qquad k=n-\lceil2G_0\log_2\mathcal B\rceil\ge n_0+\nu s .
\]
Indeed the margin $2h^3$ dominates
$16h^2+\lceil2G_0\log_2\mathcal B\rceil$. Thus \eqref{eq:FC1}
holds by \eqref{eq:FL2} with $s_k=\min(T,(k-n_0)/\nu)$ and
$\epsilon_H=\varepsilon_H$. On these rows
$\alpha_j E_j\le C(a_*) R_n^2\alpha_j q_j(R_n)^2$. Drop the
event, integrate $G$ in the center and enlarge the set of times
for each $n$ to $[0,s_k]$. Apply \eqref{eq:FC2} with smoothing
exponent $G_0$. The initial error is at most
$C\sqrt{Ke^K}/R_k$ by \eqref{eq:Y12}. By \eqref{ph:halve},
$e^{-cD}$ is smaller than any fixed inverse power of $\mathcal B$.
Consequently each index costs at most
$C\varepsilon_H+\mathcal B^{-10}+o_{n_{\rm cp}}(1)$.
Summing over $n$ and integrating in $z$, the contribution in
\eqref{eq:FS5} above $K_{\rm ap}D$ is bounded by
\begin{equation}\label{eq:FL21}
 C Z(1+\log N)\varepsilon_H+Z\mathcal B^{-5}+o_{n_{\rm cp}}(1)
   =o(\mathcal F)
\end{equation}
by \eqref{eq:FL15}--\eqref{eq:FL16}. In fact the two explicit
terms divided by $\mathcal F$ cost at most
$C(1+\log N)K^{-10}+C\mathcal B^{-3}$.
The constant $K_{\rm ap}$ may depend on the fixed thresholds
and $H_0/K$.

\textbf{Annular links at the floor.} For the fixed parameters of
\eqref{eq:FS4}, first take $0<\vartheta\le e^{-1}$ fixed.
Targets with $q_i(R_j)\ge\vartheta$ are covered by \eqref{eq:FL21}
with $\delta=\vartheta$. On the exceptional rows use
$w_z(R_j)\le E_j$ and the row sum $\alpha_j$. On every remaining
row the tested targets of this type at the floor have total
probability at most $2A_{\rm f}\epsilon_{\rm f}K_{\rm ap}D=o(1)$ since
$P_{ji}=\alpha_i h_{ji}/(1-h_{ji})$.

For $q_i(R_j)<\vartheta$ apply \eqref{eq:FF2} at each $z$, with
$g=g_m$, $L_0=\mathcal B^{G_0}R_m$, the common cutoff in
\eqref{eq:FL17}, and source threshold $c(a_*)$. Use the actual dyadic
radius $R_j$ at that offset, assigning radius one to zero rows.
The annulus can be widened slightly so its endpoints are distinct.
This dominates the required sum up to a fixed factor since
$w_z(R_j)\le C_{\sigma_0} w_z(r_{ji})$ on the annulus and
$A_{\rm f}\epsilon_{\rm f}\le\vartheta$ eventually. On
$|\log_2 r-b_z(s)|\le20h^2$ the two ratios in \eqref{eq:FF1} satisfy
\[
 \frac r{R_m}\le2^{-2h^3+20h^2},\qquad
 \frac{r_*(s)}r\le2^{-20h^2-z}.
\]
Outside this window $2\psi_{z,s}(r)\le h^{-1}e^{-20h}$.
Hence $\Delta\le C\mathcal B^{-20}$. For fixed $\vartheta$ the
additive errors in \eqref{eq:FF2}, apart from the copy error, cost
at most
\[
 C Z\Big(K e^{-2h^2}+R_{n_0}^{-2}e^K+
 (\mathcal B^{-20}+e^{-T}+\sqrt\epsilon)\mathscr D+
 \vartheta^{-2}\mathcal B^{-10}\sqrt{\mathscr D}\Big)
 =o(\mathcal F).
\]

The offset integral satisfies
\begin{equation}\label{eq:FL20}
 \begin{gathered}
 \int_0^Z [D_{w_z}]\,dz=\mathcal F,\qquad
 \int_0^Z [Z'_{\psi_z,\ge}]\,dz\le[\mathcal V],\\
 \int_0^Z\!\sqrt{[D_{w_z}][Z'_{\psi_z,\ge}]}\,dz
       \le\sqrt{\mathcal F[\mathcal V]} .
 \end{gathered}
\end{equation}
Indeed $\int_0^Z\psi_{z,s}(r)\,dz\le1$ at each length. The weighted
centroid in \eqref{eq:FF2} therefore integrates to at most the
first term of \eqref{eq:FS-variation}, and the last inequality is
Cauchy--Schwarz. By \eqref{eq:FL19} the last bound is $o(\mathcal F)$.
Dividing by $\mathcal F$ leaves a limsup at most
$C_{a_*,\sigma_0,A}/\log(1/\vartheta)$. Let $\vartheta\downarrow0$.
This proves \eqref{eq:FS4}, so \eqref{eq:FS6} contradicts
\eqref{eq:FL19}.

\subsubsection{Uniformity of the reduction}\label{step:FL8}

The leading constants in \eqref{eq:FA3}, \eqref{eq:FV1}, the
aperture bound and the spatial lower bound are independent of
$C_T,C_N$. Choose $C_0$ in the interval selection using
$C_{\rm pad}$. If no sufficiently large fixed $U$ worked in
\eqref{eq:FA6}, we could take $U\to\infty$ and for each $U$ fix
multipliers $C_T,C_N$ with arbitrarily large $M$ admitting some
bulk energy $E$ and arbitrarily large finite $n_{\rm cp}$ for
which the reduction fails. As $K\to\infty$ uniformly, choose
such an $M$ with $K\ge\max(U,C_0,C_T,C_N)$ and large enough for
the preceding deterministic estimates.

At these inputs choose a still failing $n_{\rm cp}$ with all
absolute copy errors below $\mathcal B^{-12}$ before summing
polynomial factors. These bounds hold before locating a failing
index, time or event. Indeed the count estimate uses the full
horizon, and the continuity argument in \S\ref{step:FF5} uses
bounded row sets at fixed $\vartheta$ and weights bounded by
$r^2$ uniformly over the offsets. For the fixed tests in
\eqref{eq:FS4}--\eqref{eq:FS5}, impose the estimates for the
first $j$ tests in a countable list of rational parameters at
the $j$th choice of $M$ and $n_{\rm cp}$. Every fixed test is
covered by widening its annulus, increasing the floor factor
and decreasing the broadness, aperture and error thresholds.
At the failing index and deterministic time the excess is at most
$\rho$, so failure implies \eqref{eq:FL15}. Then \eqref{eq:FL18}
gives \eqref{eq:FL19} on this sequence. This contradicts
\S\ref{step:FL7}, proving \eqref{eq:FA6}.

\subsection{Summation of the stage widths}\label{sec:Sum}

Fix $0<H_{\rm fin}<\varepsilon_0/4$. Starting at
$a=n_{\rm in}$ and $H_0$ in \eqref{ph:excess}, iterate
\eqref{eq:FA6} with $H_j=2^{-j}H_0$ up to the first
$H_J<H_{\rm fin}$. Each input height is at least $H_{\rm fin}$.
In $J=O(\log K)$ stages the total increase of $a$ is bounded by
\[
 O((1+h^3)\log K)+C K\sum_{j\ge0}(1+j)2^{-j/2}\le C_{\rm sum} K .
\]
Indeed $\sqrt{KH_j}=O(K2^{-j/2})$ and
$\log_+(K/H_j)=O(1+j)$. Thus $C_{\rm sum}$ is fixed before choosing
$C_T$ so large that $T/(3\log2)-\nu T>n_{\rm in}+C_{\rm sum} K+2$.
This is possible since $1/(3\log2)>\nu$. Then take
$C_N\ge100(4+C_T)$ sufficiently large for Proposition~\ref{ct:budget}.
The moving index costs $\nu T$ only once, and $n_{\rm top}$ remains
available at time $T$ at every stage.

At fixed $M,E$ the iteration is finite. By \eqref{eq:FA4} and
\eqref{eq:FA6} the accumulated excess is bounded by
$\exp(O((\log K)^2))\mathcal B^{-1}+o_{n_{\rm cp}}(1)$.
In the unselected average, \eqref{eq:FA5} now yields
\begin{equation}\label{eq:FA8}
 \bar f(T)\le 2H_J+
 \exp(O((\log K)^2))\mathcal B^{-1}+o_{n_{\rm cp}}(1).
\end{equation}
This proves \eqref{ph:terminal} for all sufficiently large $M$
and then all sufficiently large finite $n_{\rm cp}$ at each input.
It completes the proof of Proposition~\ref{ph:small}.\hfill$\square$

\clearpage

\section{Annular comparison and the physical operator}\label{sec:comparisonfinal}

We now deduce \eqref{intro:main} from the small mean energy
\eqref{ph:terminal}. We keep two probes open while completing the
marked contacts. Each annulus will reduce the fractional moment of
the transmission from the exterior probe to the entire set of
interior contacts by a fixed factor. The use of the whole transmitted
column allows us to iterate without paying for the number of targets.

Throughout this section fix $|E|\le 4-\kappa/2$. We use the law of
Lemma~\ref{ph:law} and the side and times of \eqref{ph:clock}. In
particular, with $D=M^{.0001}$ in the definition of $P$,
\[
 \begin{gathered}
 K=\mathfrak m/Y\asymp K_E,\qquad P=MD^{-.00005}=o(K),\qquad
 T=C_T K,\qquad N=P_*\lceil e^{C_N K}/P_*\rceil,\qquad V=N^2,\\
 C_N\ge100(4+C_T),\qquad B=100,\qquad
 s_*=1000B(T+\log(10V)),\qquad \tau=e^{-s_*}.
 \end{gathered}
\]
Here $\log M=o(K)$, $\log N=C_NK+o(1)$ and $s_*=O(K)=O_\kappa(M)$.
In particular $\epsilon s_*=o(1)$ for the angular error
$\epsilon\le M^{-6}$ in \eqref{ph:angular}. The physical Gaussian
variance is $M^{-1}$ throughout.

\subsection{A comparison across one annulus}\label{sec:KC}

Fix distinct sites $i,j$ on the reference torus. Choose a translate
$O$ of $(P_*\Z)^2$ so that both sites lie outside every square of
max radius $10L_{\rm c}+1$ about a candidate. The two sites exclude
at most $2(20L_{\rm c}+3)<P_*$ first-coordinate residues. Translation
preserves \eqref{ph:terminal}. Insert probes of strength $\gamma=N^{-2}$
at $i,j$. For a deterministic mask $P'\subset O$, let $S(P')$ retain
the time-$T$ contacts on $P'$ and the two probes. Complete the other
contacts by removing all their remaining pieces and adding their
independent real shifts \eqref{ph:shift}. Use zero columns in the
port matrix $U$ at absent contacts, so the corresponding scattering
labels are decoupled. The order of completion is immaterial since
the real shifts add and the removed imaginary strengths subtract.
We keep the shifts independent until we restore the Gaussian law.
All inverses at fixed energy used below exist almost surely by
absolute continuity and the full diagonal monomial of the determinant.

Write $B_\infty(i,h)$ for the closed ball in max distance and put
\[
 \mathcal T(P')=\E\|S(P')_{\{i\}\cup P',j}\|^{1/2}.
\]
The following comparison uses the radial test and spatial resampling
of \cite[Lemma~10.4 and \S10.4]{OpenAI}.

\begin{lemma}\label{ph:annulus}
Suppose $N^{1/3}\le h\le N/10^4$, $d(i,j)\ge10h$ and
$P'\subset O\cap B_\infty(i,h)$. Put
$Z=\{o\in O:2h\le d(i,o)\le4h\}$. For each fixed $\delta_*>0$,
choosing $\varepsilon_0$ in \eqref{ph:terminal} sufficiently small
gives, uniformly in the finite splitting,
\begin{equation}\label{ph:contract}
 \mathcal T(P')\le\delta_*\mathcal T(P'\cup Z)+CN^{-B-1}.
\end{equation}
\end{lemma}

\begin{proof}
Start with $S^+=S(P'\cup Z)$ and write
\[
 X=\{i\}\cup P',\qquad Z_i=\{o\in Z:d(i,o)<3h\},
 \qquad Z_o=Z\setminus Z_i .
\]
Complete $Z_o$ first, then $Z_i$. In each pass give all remaining
ordinary pieces of the chosen set fresh independent rate-one clocks
for time $s_*$. Then close the survivors and the residuals there.
The result has the law of $S(P')$. We first bound the transmission
from $X$ across the annulus. We then use two independent copies to
select the event on which this bound is needed in the second pass.

\subsubsection{Energy across the inner boundary}\label{step:KC2}

We claim that
\begin{equation}\label{ph:cut}
 \E\mathcal U^2\le C\varepsilon_0+C\gamma\sqrt M+CN^{-100B},
 \qquad \mathcal U=\|S^+_{X,Z\cup\{j\}}\|_{\HS}.
\end{equation}
For deterministic real data $f$ of diameter at most one, set
\[
 Q_S(f)=\tfrac12\sum_{u,v}|S_{uv}|^2|f(u)-f(v)|^2 .
\]
Denote the unprobed matrix at time $T$ by $S(T)$. For any
deterministic mask $R\subset O$ we have
\begin{equation}\label{eq:KC5}
 \E Q_{S(R)}(f)\le C\E Q_{S(T)}(f|_O)+C\gamma\sqrt M+CN^{-100B}.
\end{equation}

First insert the two probes. Write $U$ for the old port matrix,
$Z_{\rm p}$ for the two new columns, and $G,G^+$ for the inverses
before and after insertion. The squared Hilbert--Schmidt change on
the old block is bounded, using $G^+-G=\ii G^+Z_{\rm p}Z_{\rm p}^\top G$,
by
\[
 4\|U^\top G^+Z_{\rm p}\|^2\|Z_{\rm p}^\top GU\|_{\HS}^2
 \le 4\gamma\sum_{x\in\{i,j\}}\Im G_{xx}.
\]
Here $2\|U^\top G^+Z_{\rm p}\|\le1$ by unitarity and the second
factor is controlled by the imaginary part identity. Padding the old
matrix by two identity entries, the sum of squared changes on the
new columns equals $4\gamma\sum_{x\in\{i,j\}}\Im G^+_{xx}$.
Symmetry covers the remaining block. By \eqref{ph:average} the
expected squared change is $O(\gamma\sqrt M)$, giving the first
two terms of \eqref{eq:KC5} by the squared triangle inequality.

Next run a clock for time $s_*$ on $O\setminus R$ as in a single
pass. At each deterministic time fix the prospective clocks,
including those on the unmarked branch. For a tested marked cell,
hold its exterior and surviving subset fixed and integrate over its
marked variables and the real shifts already used there. The probes
are outside the cell and its neighbor layer. Thus the incident
estimate \eqref{eq:AC10} with error \eqref{ph:angular} applies
to each exterior source, weighted by the deterministic squared
drop. If $d_u(f)$ denotes the
row contribution at label $u$ to $2Q_S(f)$, then
\[
 \E\sum_{o\ {\rm active}}\omega_o|\mu_o|d_o(f)
 \le \epsilon\,\E\sum_{u\in O\cup\{i,j\}} d_u(f)
 =2\epsilon\,\E Q_S(f),
\]
since the ordinary copy fractions sum to $\omega_o\le1$.
The trace identity of Section~\ref{step:SC3} therefore bounds the
growth factor by $\exp(4\epsilon s_*)=1+o(1)$.

At the end of any such pass, compare the remaining shifts in that
set with full Cauchy shifts of the same strengths. For a piece of
strength $b$, deleting the cutoff costs at most $Cb/A_*$ in total
variation by \eqref{ph:shift}. Conditional on the starting subset,
the expected total cost is bounded by
\[
 CV(\sigma/A_*)(e^{-s_*}+\tau)\le CVe^{-s_*}
\]
by binomial survival and \eqref{ph:scales}. Full Cauchy shifts give
Haar phases. For a coupled copy with reflection $w$, the update
coefficient $\zeta/(1-w\zeta)$ has Haar mean zero by its power
series, and a decoupled copy has zero effect. Consequently the
trace identity gives nonpositive mean energy drift under these
closures. As $Q_S(f)\le2V$ after aggregation, terminal completion
costs at most $CV^2e^{-s_*}\le CN^{-100B}$. This proves
\eqref{eq:KC5}. The comparison with Haar phases bounds only the
terminal expectation. Every subsequent pass starts with the actual
truncated shifts.

Take $R=P'\cup Z$ and $f(v)=\min\{1,(2-d(i,v)/h)_+\}$. Then
$f=1$ on $X$ and $f=0$ on $Z\cup\{j\}$, so
$Q_{S^+}(f)=\mathcal U^2$. On the unprobed grid a nonzero drop has
at least one endpoint among $O((h/P_*)^2)$ candidates, and its
square is at most $Cr_{uv}^2/h^2$. Periodicity gives expected
row energy $P_*^2\bar f(T)$ per candidate, including the absent
branch. Thus \eqref{ph:terminal} and \eqref{eq:KC5} imply
\eqref{ph:cut} with an absolute coefficient of $\varepsilon_0$.

\subsubsection{Screening inside the annulus}\label{step:KC3}

We need to separate the response at $j$ from the transmission out
of $X$. We work first with the original boundary condition at $j$.
A tile still at time $T$ has mean strength
\[
 q=p_{\rm mark}\sigma\big(\tau+(1-\tau)e^{-T}\big)\ge e^{-2P-T}.
\]
Assign each site $y$ to the tile $o+[-50L_{\rm c},50L_{\rm c}-1]^2$
centered at $o\in O$ and put $l(y)=d(i,o)$. Adjacent levels differ
by at most $P_*$, and $|l(y)-d(i,y)|\le P_*$. Use regularization
$\delta=N^{-10^4B}$. For one input $k\in X\cup\{j\}$ let
$v=G_\delta U_k$, allowing a zero column. Set $\nu=l$ for an
input in $X$ and $\nu=-l$ for the input $j$. The expected absorption
on the far side of the cut is
\[
 F(t)=\E\left[\delta\sum_{\nu(y)\ge t}|v_y|^2
           +\sum_{\nu(u)\ge t}|U_u^\top v|^2\right]\le1 .
\]
Indeed the total absorption equals $\Im(U_k^\top v)\le\|U^\top v\|$.
At the start use $2.1h\le t\le3.9h$ for the inner inputs and
$-3.9h\le t\le-2.1h$ for $j$. During the outer clock use only
inner inputs and $2.1h\le t\le2.9h$. The far side contains no
source. Summing the imaginary part of the equation there cancels
internal currents, giving
\[
 F(t)=\E\sum_{x\sim y:\,\nu(x)\ge t>\nu(y)}
                 \Im(\bar v_x v_y).
\]

For each crossing choose the tile center on the far side. It lies
within $P_*$ of the cut level in the signed coordinate and still
has its time-$T$ law. The input is at distance at least
$1.1h-O(P_*)$ from this center, outside the insertion square and
its neighbor layer. The endpoints and their six other neighbors
are independent Gaussian sites within radius $50L_{\rm c}+2$ of
the center and outside every candidate cell. The insertion square
may extend into adjacent tiles, but $80L_{\rm c}+1+10L_{\rm c}+1<P_*$
excludes every other cell there. Apply \eqref{eq:SS5} first at
the eight sites, then integrate the exterior and use \eqref{eq:SI1}
at the chosen center. These estimates allow the partially completed
outer tiles. The cost per bond multiplying the mean absorption at
the center is $e^{o(P)}/q$, including $CM^4(1+\log(1/\delta))^8$.
In \eqref{eq:SI1} we may take the error to be $N^{-10^6 B}$.
Indeed the discarded Gaussian boxes in Sections~\ref{step:SI2}
and~\ref{step:SI4} cost at most
\[
 C\delta^{-2}L_{\rm c}\exp(-M^{1+2B_0/3}/2)\le N^{-10^6B}
\]
for box exponent $B_0>36$, since $\log N\le M^2$.

There are at most $4P_*$ crossings per center and at most $2N^2$
bonds in total. Counting the center absorptions in a strip of
half-width $p_0=2P_*$ therefore gives
\begin{equation}\label{ph:screen}
 \begin{gathered}
 F(t)\le A_M\{F(t-p_0)-F(t+p_0)\}+N^{-9\cdot10^5B},
 \qquad A_M=e^{o(P)}/q\ge2,\\
 \log\frac{h}{p_0A_M}\ge\tfrac13\log N-T-2P-o(P)
                                      \ge\tfrac14\log N .
 \end{gathered}
\end{equation}
The last inequality uses $P=o(K)$ and $C_N/12>C_T$.
Since $F(t)\ge F(t+p_0)$, one step of length $2p_0$ multiplies
the preceding bound by $A_M/(1+A_M)$ and adds at most
$N^{-9\cdot10^5B}/(1+A_M)$. Traversing any fixed positive fraction
of the band thus leaves at most
$e^{-cN^{1/4}}+N^{-9\cdot10^5B}\le N^{-10^5B}$ in mean absorption.
This holds at the cuts $l=2.75h$ from $X$ and $l=3.25h$ from $j$,
with several tiles to spare. During the outer clock the inner
band gives the same bound on absorption from $X$ reaching
$Z_o\cup\{j\}$ at every deterministic time.

Off the source, outgoing scattering power is four times channel
absorption. To remove the regularization, \eqref{ph:average} gives
at each deterministic stage
\begin{equation}\label{eq:KC9}
 \E\Tr\Im G_\xi\le C\sqrt M V\quad(\xi=0,\delta),\qquad
 \E\|S_\delta-S\|_{\HS}^2\le C\sqrt M V\delta .
\end{equation}
One may fix the prospective clocks and integrate both branches of
\eqref{ph:density} with their probabilities, even when the used
shifts differ between branches. Thus summing the absorption bound
over inputs and using \eqref{eq:KC9} gives
\begin{equation}\label{ph:outer}
 \E\|S_{X,Z_o\cup\{j\}}\|_{\HS}^2\le N^{-9000B}
\end{equation}
throughout the deterministic-time outer clock, including its start.

To compare with an independent exterior we also need the response
at the changing bonds of the two cuts in $S^+$. For such a bond
let $J_8$ be the eight testing sites, and let $u$ be the response
with additional unit damping on $J_8$. The nearby center receives
expected absorption at most $N^{-10^5 B}$. By \eqref{eq:SI1}
and $e^{o(P)}/q\le N$ from \eqref{ph:screen},
\[
 \E\|u_{J_8}\|^2\le N^{-9\cdot10^4B}.
\]
Writing $C_8=(G_\delta)_{J_8,J_8}$, the resolvent identity gives
$v_{J_8}=(\Id-\ii C_8)u_{J_8}$. Conditional on the exterior and
the differences of the eight potentials, $C_8=(A+m\Id)^{-1}$
with $-\Im A\succeq\delta\Id$ and $m$ an independent Gaussian
of variance $1/(8M)$. If $\|C_8\|>a\ge1$, the least singular
value inequality gives
$\|(A+m\Id-\ii\Id/a)^{-1}\|\ge a/2$. The imaginary trace of
this last inverse is at least $a/4$ by the imaginary part identity.
Averaging over $m$ costs at most $C\sqrt M$ for that trace by
the eight scalar Poisson integrals, counting eigenvalues with
algebraic multiplicity. Hence the conditional tail is at most
$C\sqrt M/a$ and the $2/3$ moment is polynomial in $M$.
H\"older's inequality gives
\[
 \E\|v_{J_8}\|^{1/2}
 \le\big(\E(1+\|C_8\|)^{2/3}\big)^{3/4}
                    \big(\E\|u_{J_8}\|^2\big)^{1/4}.
\]
For $J=X$ or $\{j\}$ let $W_c$ be the endpoints of the changing
bonds at its respective cut. Summing over $O(N^4)$ bond-input
pairs yields
\begin{equation}\label{eq:KC8}
 \E\|\ind_{W_c}G_\delta U_J\|_{\HS}^{1/2}\le N^{-2\cdot10^4B}.
\end{equation}

\subsubsection{Two independent copies}\label{step:KC4}

At the start of the two passes, make an inner copy of $S^+$ by
keeping the tiles at levels $l<3h$ and refreshing all remaining
tiles. In an outer copy keep the complementary tiles and refresh
the tiles at $l<3h$. Each tile includes every potential, branch
choice, clock status and already used shift there. The two
refreshes are independent of each other and of all original
variables. Since the copies retain disjoint sets of independent
tiles, they are independent and each has the original law.
Write
\[
 w=S^+_{jj},\qquad \widehat w=S^{\rm out}_{jj},\qquad
 \mathcal U'=\|S^{\rm in}_{X,Z\cup\{j\}}\|_{\HS}.
\]
We claim the following estimate, which is one-sided for the transmission.
\begin{equation}\label{ph:copies}
 \E|w-\widehat w|+\E\big(\mathcal U^2-(\mathcal U')^2\big)_+
 \le N^{-1000B}.
\end{equation}

At positive $\delta$ take $\chi=\ind_{\{l<2.75h\}}$ for $J=X$
and $\chi=\ind_{\{l\ge3.25h\}}$ for $J=\{j\}$. Primes denote the
inner and outer copies respectively. The two systems agree on
the support of $\chi$ and have identical hopping. Applying the
original inverse pencil to the cut column gives
\[
 G_\delta U_J=\chi G'_\delta U'_J
       -G_\delta[\operatorname{Adj},\chi]G'_\delta U'_J .
\]
For $X$ the first term retains a restriction of the copy's outputs
on $Z\cup\{j\}$. For $j$ it retains the reflection exactly.
The correction in scattering norm is bounded by
\[
 C\|U^\top G_\delta\ind_{W_c}\|_{\HS}
      \|\ind_{W_c}G'_\delta U'_J\|_{\HS}
\]
since the commutator has norm at most eight. The first factor
has second moment at most $C\sqrt M V$ by the imaginary part
identity and \eqref{eq:KC9}, and the second satisfies \eqref{eq:KC8}.
Cauchy--Schwarz bounds the $1/4$ moment of the correction by
$C(\sqrt M V)^{1/8}N^{-10^4B}\le N^{-9000B}$. The reflection
difference and the positive part of the norm difference are each
bounded by $C\sqrt V$ by contraction. Truncate the correction at
this bound, and multiply by at most another $C\sqrt V$ for the
squared norms. Removing $\delta$ on each system costs at most
$C\sqrt V(\sqrt M V\delta)^{1/2}$ in expectation by
\eqref{eq:KC9}. These bounds imply \eqref{ph:copies}.

\subsubsection{Boundary condition at the exterior probe}\label{step:SD2}

To control a fractional moment of the full column at $j$ we vary
the boundary condition at this one probe. At any stage write
$S=\left(\begin{smallmatrix}B_0&v\\v^\top&r\end{smallmatrix}\right)$
with $j$ last. For $|z|<1$, connect a symmetric unitary two-port
with diagonal entries $z,-\bar z$ and common off-diagonal
$\sqrt{1-|z|^2}$. Solving the one feedback equation gives the
Redheffer star product \cite{Redheffer}
\begin{equation}\label{eq:SD3}
 \begin{gathered}
 S(z)=
 \begin{pmatrix}
 B_0+zvv^\top/(1-zr)&\sqrt{1-|z|^2}\,v/(1-zr)\\
 \sqrt{1-|z|^2}\,v^\top/(1-zr)&(r-\bar z)/(1-zr)
 \end{pmatrix},\\
 h_z(r):=1-|S(z)_{jj}|^2
       =\frac{(1-|z|^2)(1-|r|^2)}{|1-zr|^2}.
 \end{gathered}
\end{equation}
The denominator is nonzero and the matrix is symmetric unitary
by conservation of squared norms. Feedback commutes with the
closures in $Z$ by elimination of the same internal variables in
either order. In the inverse pencil the coefficient of
$U_jU_j^\top$ becomes $-\ii(1+z)/(1-z)$, and the response to
the input at $j$ acquires the source factor
$\sqrt{1-|z|^2}/(1-z)$. This follows by rank-one inversion using
$r=1+2\ii U_j^\top G_0 U_j$. The negative imaginary part of the
coefficient is $(1-|z|^2)/|1-z|^2>0$. Hence the transformed
exterior is reciprocal and passive as required by
\eqref{eq:AC10}. All estimates involving the local insertion
or the two-site current were applied before this transformation.

For $R=X$ or $R=\{j\}$ put
\[
 A_R(z)=\|S(z)_{R,R^c}\|_{\HS}^2,
\]
where the complement is taken among all open labels. Aggregating
the copies at included or excluded sites preserves this quantity.
Use superscripts $0,f$ for the start and finish of the two passes.
Then $A_{\{j\}}(z)=h_z(r)$, $r^0=w$ and
$A_X^f(z)=A_{\{j\}}^f(z)=h_z(r^f)$.

Fix a small $\theta>0$ and restrict initially to
$1/2\le |z|\le1-N^{-4B-4}$. Select the event
\[
 \mathcal H_z=\{h_z(\widehat w)>\theta/2\}.
\]
It is measurable with respect to the original tiles at $l\ge3h$
and independent auxiliary variables supplied by the outer copy.
It is independent of the inner copy. In particular, after fixing
the exterior of any actual cell in $Z_i$ and the auxiliary
variables, the indicator is fixed while the local marked variables
and their used shifts are averaged. The selection precedes all fresh
clocks and shifts of both passes.

For any prescribed $c_0>0$ we obtain, by taking $\varepsilon_0$
sufficiently small,
\begin{equation}\label{eq:SD1}
 \begin{aligned}
 \PP(\mathcal H_z^c,\ h_z(w)>\theta)&\le N^{-100B},\\
 \E\ind_{\mathcal H_z} A_X^0(z)&\le
                 c_0\PP(h_z(w)>\theta/4)+N^{-100B},\\
 \E\|S(z)_{X,Z_o}\|_{\HS}^2&\le N^{-100B}
                           \quad\text{during the outer clock}.
 \end{aligned}
\end{equation}
Indeed $h_z$ is $CN^{3(4B+4)}$-Lipschitz on the closed disk by
the denominator bound. Thus \eqref{ph:copies} and Markov's
inequality imply
\[
 \PP(\mathcal H_z^c,\ h_z(w)>\theta)
 +\PP(\mathcal H_z,\ h_z(w)\le\theta/4)\le N^{-500B}.
\]
By \eqref{eq:SD3} and the unit norm of the $j$ column, the change
in the block from $X$ to $Z_o\cup\{j\}$ is bounded in
Hilbert--Schmidt norm by $CN^{4B+4}\|S_{Xj}\|$. This bound also
applies to the block from $X$ to $Z\cup\{j\}$ at the start.
By \eqref{ph:outer} it gives the last line of \eqref{eq:SD1}
and $\E|A_X^0(z)-\mathcal U^2|\le N^{-500B}$, using the bound
$C\sqrt V$ on the sum of the two norms. Finally \eqref{ph:copies}
and independence give
\[
 \E\ind_{\mathcal H_z} A_X^0(z)
 \le \PP(\mathcal H_z)\,\E(\mathcal U')^2+2N^{-500B}.
\]
Since $\E(\mathcal U')^2=\E\mathcal U^2$, the middle line of
\eqref{eq:SD1} follows from \eqref{ph:cut} and the preceding
probability comparison.

\subsubsection{Transmission during the two passes}\label{step:SD3}

We use the single-port comparison of \cite[Lemma~3.3]{OpenAI}
with indicator data. Expand the copies at the closing site outside
$R$, keeping $R$ aggregated. For copy $a$ of strength $b$ let
$\zeta_a=(y+\ii b)/(y-\ii b)$ be its fresh phase, independent of
the disk parameter $z$. By \eqref{eq:SC1} the update on $R\times R$
is $\gamma_a gg^\top$ with $g=S(z)_{Ra}$ and
$\gamma_a=\zeta_a/(1-S(z)_{aa}\zeta_a)$. Average only this phase
at fixed state, writing $\mu_a=\mathsf E_a\gamma_a$. Since
$A_R(z)=|R|-\|S(z)_{RR}\|_{\HS}^2$,
\begin{equation}\label{eq:SD4}
 \mathsf E_a\Delta A_R(z)
 =-2\Re\big(\mu_a g^\top S(z)_{RR}^*g\big)
     -\mathsf E_a|\gamma_a|^2\|g\|^4
 \le 2|\mu_a|\|g\|^2 .
\end{equation}
The increment is zero for a decoupled copy.

Sum \eqref{eq:SD4} over active copies at a deterministic time.
Fixing the exterior and the local surviving subset, average over
the marked variables and the shifts already used in the cell.
Apply \eqref{eq:AC10} with error \eqref{ph:angular} to each source
in $R$ using the transformed reflection. Since the copy fractions
sum to at most one per site, the mean drift is bounded above by
$2\epsilon\E A_R(z)$. A selection
indicator fixed under the local average can be kept on both sides.
For any other event known at the start one can drop its indicator
from the nonnegative right side of \eqref{eq:SD4}. At the terminal
completion of either pass the comparison in Section~\ref{step:KC2}
costs $CV^2e^{-s_*}$ also for selected expectations, since
$A_R(z)\le2V$ and Haar closures have nonpositive conditional drift
by \eqref{eq:SD4}.

For $R=\{j\}$ the unconditional bound throughout both passes is
$\E h_z(r)\le e^{4\epsilon s_*}\E h_z(w)+O(N^{-100B})$.
Integrate the drift with $\ind_{\mathcal H_z^c}$ on the left,
using this unconditional bound on the right. The first line of
\eqref{eq:SD1} controls the initial contribution, giving
\begin{equation}\label{eq:SD5}
 \E\ind_{\mathcal H_z^c}h_z(r^f)
 \le \E\big[h_z(w)\ind_{\{h_z(w)\le\theta\}}\big]
                +C\epsilon s_*\,\E h_z(w)+CN^{-90B}.
\end{equation}
For $R=X$ keep $\ind_{\mathcal H_z}$ on the left. During the
outer clock use $|\mu_a|\le C$ from \eqref{eq:AC8} and the last
line of \eqref{eq:SD1} after dropping the indicator on the right.
This costs $Cs_*N^{-100B}$. During the inner clock the indicator
is fixed under local averaging, giving a growth factor at most
$e^{2\epsilon s_*}$ for the selected expectation. Since
$s_*=O_\kappa(M)$ and $\log M=o(\log N)$, the middle line of
\eqref{eq:SD1} yields
\begin{equation}\label{eq:SD6}
 \E\ind_{\mathcal H_z}h_z(r^f)
 \le 2c_0\PP(h_z(w)>\theta/4)+CN^{-80B}.
\end{equation}

\subsubsection{Integration over the disk}\label{step:SD4}

To recover the half moment of the transmission norm set $p=1/4$,
$x=1-|z|$ and $d\nu=x^{p-2}\,dx\,d\arg z/(2\pi)$ on
$0<x\le1/2$. For any $|r|\le1$ write $b=1-|r|^2$. Then
\begin{equation}\label{eq:SD7}
 \begin{aligned}
 c b^p\le\int h_z(r)\,d\nu&\le C b^p,\qquad
 \int_{x<N^{-4B-4}} h_z(r)\,d\nu\le CN^{-(4B+4)p},\\
 \int h_z(r)\ind_{\{h_z(r)\le\theta\}}\,d\nu
 &\le a(\theta)b^p,\qquad a(\theta)\longrightarrow0
                                     \quad(\theta\downarrow0).
 \end{aligned}
\end{equation}
For $b>0$ take $\phi=\arg(zr)\in[-\pi,\pi]$, using $\arg z$
if $r=0$. The cosine identity gives
$|1-zr|^2\asymp(x+b)^2+\phi^2$ uniformly, since for $|r|<1/2$
both sides are comparable to one. With $x=bu$, $\phi=bv$,
\[
 h_z(r)\asymp F(u,v):=\frac{u}{(1+u)^2+v^2},\qquad
 h_z(r)\,d\nu\asymp b^p u^{p-2}F(u,v)\,du\,dv .
\]
The domain contains $[1/4,1/2]\times[-1,1]$, giving the lower
bound. Integrating the majorant over all $v$ gives
$Cb^p u^{p-1}/(1+u)$, integrable over $(0,\infty)$ with integral
at most $Ct^p$ on $u<t/b$. This also gives the strip estimate.
For the last bound insert $\ind_{\{F\le C\theta\}}$ in the
majorant and use dominated convergence. At $b=0$ all the
integrals vanish.

Add \eqref{eq:SD5} and \eqref{eq:SD6} before integrating over
$N^{-4B-4}\le x\le1/2$. The scattering systems at the endpoints
of the passes use the same shifts for every $z$. Use
$\ind_{\{h_z(w)>\theta/4\}}\le4h_z(w)/\theta$ and the bound
$CN^{(4B+4)(1-p)}$ on the measure of this strip. Since $1-|w|^2$
is the squared transmission from $j$ to $X\cup Z$, while
$1-|r^f|^2$ is the squared transmission to $X$, \eqref{eq:SD7}
gives
\[
 \begin{aligned}
 c\,\mathcal T(P')\le{}&
 (a(\theta)+C\epsilon s_*+Cc_0/\theta)\,
                     \mathcal T(P'\cup Z)\\
 &+CN^{-(4B+4)p}+CN^{-80B+(4B+4)(1-p)} .
 \end{aligned}
\]
Choose first $\theta$ and then $c_0$ small enough for $\delta_*$.
This fixes the required $\varepsilon_0$ in \eqref{ph:cut},
independently of $C_T,C_N$. Since $\epsilon s_*=o(1)$ and
$(4B+4)p=B+1$, this proves \eqref{ph:contract}.
\end{proof}

\subsection{Physical completion and two spatial cuts}\label{step:KC5}

\begin{proof}[Proof of Proposition~\ref{intro:thm}]
The first goal is to prove on the reference torus that, for $s=1/8$,
\begin{equation}\label{ph:reference}
 \E|(H_N-E)^{-1}_{ij}|^s\le CN^{-B/4},\qquad d(i,j)\ge N/20 .
\end{equation}
For the iteration over masks compare \cite[Proposition~10.5]{OpenAI}.
Take $\delta_*=10^{-2(B+2)}$, fix $\varepsilon_0$ by
Lemma~\ref{ph:annulus} and choose $C_T,C_N$ and then the finite
copy count as in Proposition~\ref{ph:small}. Start with
$P'=\varnothing$ and add successively the annuli of radii
$h_k=10^k\lceil N^{1/3}\rceil$ for $k\ge0$ up to $N/10^4$.
The preceding annuli lie in $B_\infty(i,h_k)$ and
$d(i,j)\ge10h_k$. There are at least $\frac12\log_{10}N$
applications of \eqref{ph:contract}. Each is an inequality between
expectations for deterministic masks. No conditioning on earlier
events is needed. Since $\mathcal T\le1$, the geometric sum gives
\begin{equation}\label{eq:KC17}
 \E|S(\varnothing)_{ij}|^{1/2}\le CN^{-B-1}.
\end{equation}

\paragraph{Restoring the product law.}
Keep the Bernoulli marks unchanged. Given the marks, in each marked
cell condition only its vector of shifts on absolute total
displacement at most $d_*$, independently across cells. By
\eqref{ph:total} the total variation cost is at most $CV e^{-s_*}$,
since $d_*/A_*\gg s_*$ and $\log(A_*/\sigma)\to\infty$.
The observable in \eqref{eq:KC17} is bounded by one. By
\eqref{ph:density} the two completed subdensities now sum to
\[
 p_{\rm mark}f_c+(\varphi_M-p_{\rm mark}f_c)=\varphi_M.
\]
Independence across cells and the unchanged exterior variables
restore the physical product Gaussian law on the torus. Thus the
scattering entry $S^\gamma_{ij}$ with only the two probes satisfies
\eqref{eq:KC17} for every such pair, regardless of the translation
chosen for its candidate grid.

\paragraph{Removing the probes.}
Use the determinant identity of \cite[Eq.~(10.15)]{OpenAI}
and Gaussian midpoint averaging as in \cite[\S4.4]{Barez}.
Let $F$ be the compression of $(H_N-E)^{-1}$ to the two probes.
The damped compression is $(\Id-\ii\gamma F)^{-1}F$, so
\[
 S^\gamma_{ij}=\frac{2\ii\gamma F_{ij}}{\det(\Id-\ii\gamma F)} .
\]
For this compression on any physical torus, conditional on
the exterior of the two sites,
\begin{equation}\label{eq:KC18}
 \E\big(\|F\|^v\mid\text{exterior}\big)\le C_v M^{v/2},
 \qquad 0<v<1.
\end{equation}
Indeed, condition also on the difference of the two potentials.
Their independent midpoint of variance $1/(2M)$ shifts both
eigenvalues of the real symmetric two-site Schur complement.
After scaling by $\sqrt M$ the integral at either pole is bounded
uniformly in its location, by bounded density within distance one
and by total mass outside. A repeated site uses the single Gaussian
integral. This argument includes the hopping multiplicities on
the smallest tori. See also \cite[Lemmas~B.1 and~B.2]{ASFH}
for conditional fractional moments and their interpolation.
Using $|\det(\Id-\ii\gamma F)|\le(1+\gamma\|F\|)^2$, H\"older
with exponents $4,4/3$ yields
\[
 \begin{aligned}
 \E|F_{ij}|^s
 &\le (2\gamma)^{-s}
       \big(\E|S^\gamma_{ij}|^{1/2}\big)^{1/4}
       \big(\E(1+\gamma\|F\|)^{1/3}\big)^{3/4}\\
 &\le C N^{1/4}N^{-(B+1)/4}
         (1+\gamma^{1/3}M^{1/6})^{3/4}\le C N^{-B/4}.
 \end{aligned}
\]
This proves \eqref{ph:reference} since $\gamma=N^{-2}$.

\paragraph{Two cuts on arbitrary periodic sides.}
We use a two-cut version of the finite-volume fractional-moment
argument of Aizenman, Schenker, Friedrich and Hundertmark
\cite[Theorem~1.2 and Lemmas~2.2 and~C.1]{ASFH}. For the passage
from a torus to a Dirichlet box see \cite[\S\S5--6]{Barez}.
Here we work directly on periodic tori.

On side $l\ge N$ write $G=(H_l-E)^{-1}$ and take $d(i,j)\ge N/2$.
Copy the potentials in $B_\infty(i,N/6)$ to a reference torus
of side $N$ by the common lattice lift, and those outside
$B_\infty(i,N/4)$ to a second torus of side $l$. Fill the two
complements independently of each other and of the original
sample. The resulting inverses $G',G''$ are independent. Cut
the column $G'\delta_i$ to $B_\infty(i,N/8)$ and $G''\delta_j$
to the exterior of $B_\infty(i,N/3)$. Each cutoff and its
changing bonds lie in the corresponding region of agreement,
since $N/8+1<N/6$ and $N/3-1>N/4$. Applying $H_l-E$ to a cut
column gives its point source plus the commutator
$[\operatorname{Adj},\chi]$ applied to the column, where $\chi$
is the cutoff. The first cut column vanishes at $j$, and the
second vanishes at both endpoints of every first-cut bond.
Applying the two identities in succession and using symmetry and
subadditivity gives
\begin{equation}\label{eq:KC21}
 |G_{ij}|^s\le
 \sum_{(b,c),(d,e)} |G'_{ib}|^s\,|G_{cd}|^s\,|G''_{ej}|^s
\end{equation}
over $O(N^2)$ oriented bond pairs on the respective cuts.

To separate the two outer factors from the middle one, we need
a one-variable comparison. Let $x\sim N(0,1/M)$ and let $f$ be
a ratio of complex affine functions with nonzero denominator
polynomial. For $0<s<1/2$ we have
\begin{equation}\label{eq:KC20}
 (\E|f(x)|^{2s})^{1/2}\le C_s\E|f(x)|^s .
\end{equation}
Rescale to a standard Gaussian $X$ and normalize each nonzero
affine polynomial $aX+b$ by $\max(|a|,|b|)=1$. Then
$\PP(|aX+b|\le t)\le Ct$ for $0<t<1/2$. Indeed the sublevel
interval has length at most $2t/|a|$ when $a\ne0$. For
$0<|a|<1/2$ it lies in $|X|\ge1/(2|a|)$, where the Gaussian
density absorbs $|a|^{-1}$. The constant case is immediate.
Thus the denominator has bounded negative moments of every
order below one. H\"older with exponent $1<q<1/(2s)$ on the
denominator bounds the normalized left side. The normalized
right side is bounded below by restricting to $|X|\le2$ and
numerator modulus above a sufficiently small constant. Undoing
the normalizations proves \eqref{eq:KC20}, with the zero
numerator case immediate.

In a summand of \eqref{eq:KC21} condition on all fresh potentials
and all original ones except the two distinct coordinates $t_c,t_d$.
The first and last factors depend separately on $t_c,t_d$ through
ratios of affine functions by the cofactor formula. The denominator
polynomials are nonzero almost surely by the full determinant
monomial. Apply conditional Cauchy--Schwarz to separate $G_{cd}$,
use \eqref{eq:KC18} at $2s$ on this middle entry and apply
\eqref{eq:KC20} to each of the two independent remaining variables.
The two conditional outer moments multiply. Removing the conditioning
and using independence of the two completed copies therefore gives
\[
 \E\big[|G'_{ib}|^s|G_{cd}|^s|G''_{ej}|^s\big]
 \le C_sM^{s/2}\,\E|G'_{ib}|^s\,\E|G''_{ej}|^s .
\]

Let $A_l(u)=\sup_{d(i,j)\ge u}\E|G_{ij}|^s$, with empty supremum
zero. Every $b$ above has reference distance at least
$N/8-1>N/20$ from $i$, and $d(e,j)\ge d(i,j)-N/2$.
By \eqref{ph:reference} and \eqref{eq:KC21}, for $u\ge N/2$,
\[
 A_l(u)\le C_sM^{s/2}N^{2-B/4} A_l(u-N/2)
 \le\tfrac12 A_l(u-N/2).
\]
The uniform bound \eqref{eq:KC18} starts this iteration and
covers $l<N$ by the diameter. Thus
$\E|G_{ij}|^s\le CM^{s/2}e^{-c d(i,j)/N}$ on every torus.
Interpolating with \eqref{eq:KC18} at $v=3/4$ using
$1/2=(2/5)s+(3/5)(3/4)$ gives
\[
 \E|(H_l-E)^{-1}_{ij}|^{1/2}\le CM^{1/4}e^{-c d(i,j)/N}.
\]
The physical estimate is independent of the auxiliary copy count,
which may depend on $E$. Since $N\le e^{(C_N+1)K}$ and
$K\asymp K_E$ by \eqref{sharp:times}, this proves
\eqref{intro:main} uniformly for $|E|\le 4-\kappa/2$ and all
periodic sides $l$, completing the proof of
Proposition~\ref{intro:thm}.
\end{proof}

\clearpage
\phantomsection\addcontentsline{toc}{part}{V. From decay to the distribution of radii}
{\small\sffamily\bfseries\color{green}\MakeUppercase{V. From decay to the distribution of radii}\par}
\section{Decay on an arbitrary bulk set}\label{sp:sec}
\noindent\textbf{Proof of the decay assertions of Theorem~\ref{thm:bulk}.}
Proposition~\ref{intro:thm} gives \eqref{bulk:fractional}
throughout $I_{\kappa/2}$.
Only this physical estimate is integrated. The auxiliary samples
may be chosen separately at each deterministic energy.

Section~\ref{sec:spectral} now yields \eqref{bulk:variation},
pure point spectrum, simplicity, exponential decay of the eigenfunctions
and the counting identity \eqref{sp:density}. The same reasoning applies
with any smaller fixed edge margin, so all these conclusions are
available on the slightly enlarged intervals used below.
\hfill$\square$

\section{Counting states in a shrinking window}\label{sec:window}

We complete the proof of Theorem~\ref{thm:bulk}. Fix $a,B>0$ and a
deterministic center $E\in I_\kappa$. Set $w_E=K_E^{-1}$ so that
$I_E=[E-aw_E,E+aw_E]$ in \eqref{bulk:scale}.
All estimates below are uniform in $E$ and apply on $\Z^2$ and on
$\T_l$ with $l\ge e^{BK_E}$. The intervals $I_E$ lie in a slightly
larger fixed compact subset of the bulk for large $M$. There is a
fixed $A_0\ge1$ such that
\begin{equation}\label{win:scales}
 A_0^{-1}K_E\le K_v\le A_0K_E
 \qquad (|v-E|\le 2(a+1)w_E).
\end{equation}
Indeed, if $|E|>4(a+1)w_E$, the arguments $|v|+M^{-1}$ and
$|E|+M^{-1}$ differ by at most a factor of two. Otherwise both
lie between $M^{-1}$ and $C_a(1+\log M)/M$, so both heights are
asymptotic to $\log M$. In particular $\log M=o(K_E)$ uniformly.

We use the pure point and simplicity conclusions in the enlarged
interval. At each eigenvalue $v$ there put $P_v=\one_{\{v\}}(H)$,
$m_v(x)=P_v(x,x)=|\psi_v(x)|^2$ and $r_v=\rad(\psi_v)$. Write
\[
 \mathcal N=\E\mu_{oo}(I_E)=\E\sum_{v\in I_E}m_v(o)
\]
with $o$ the origin. Sums over $v$ run over eigenvalues. For constants
$c_-,C_+>0$ to be chosen, let $\mathcal N_s$ and $\mathcal N_>$ be
the same sum in expectation restricted to $r_v\le e^{c_-K_v}$ and
$r_v>e^{C_+K_v}$, respectively. On the torus these three densities
are $l^{-2}$ times the expectations of $n,n_s,n_>$ by translation
invariance. The radius tests are measurable since the diagonal atom
weights are jointly measurable in the sample and $v$, and one need
only test countably many balls.

\subsection{The mass of the window}\label{win:mass}

We first show that on both spaces
\begin{equation}\label{win:den}
 c_a\,\frac{h(E)^2}{M}\le\mathcal N\le C_a\,\frac{h(E)^2}{M}.
\end{equation}
The constants here may also depend on the compact bulk interval.
We use two widths of the Poisson kernel. At either width we need
only a probability tending to one for the comparison on a polynomial
square.

\paragraph{A short evolution.}
Fix $0<t\le1$, put $M'=M/(1+t)$, and take an even comparison torus
of side $N=10\lceil M^{200}\rceil$. Start from the adjacency matrix
with total trial variance $1/M'$ and observe the first continuous
evolution at elapsed time
\[
 s_t=\log\frac{1+t}{t},\qquad
 \frac{1-e^{-s_t}}{M'}=\frac1M,\qquad \frac{e^{-s_t}}{M'}=\frac tM.
\]
Thus the matrix $H_N$ observed at $s_t$ has the physical law. With
probability $1-o(1)$ there is a field $f$ such that
\begin{equation}\label{win:short}
 \begin{gathered}
 F=(H_N-E-(t/M)[f])^{-1},\qquad f=\diag F,\\
 c_0 h(E)\le\Im f_x\le |f_x|\le C_0 h(E)\quad\text{for all }x.
 \end{gathered}
\end{equation}
Here $c_0,C_0$ are independent of the fixed $t$. The size threshold
may depend on $t$.

Apply the free comparison at size $M'$ with total variance
$1/M'$. For $|E|\le(M')^{-.003}$ use Lemma~\ref{fr:root} and
Proposition~\ref{cl:out}, with the pure trial variance allowed in
the proof of \eqref{cl:comparison}. For the remaining energies use
Proposition~\ref{ts:clean}, in particular \eqref{ts:root} and
\eqref{ts:flow}. For each fixed $t$, the side satisfies
$(M')^7\le N\le(M')^{201}$, and the two versions of $h(E)$
at $M'$ and $M$ differ by at most $\log(1+t)$. The time $s_t$
precedes the first correction for
large $M$, and the terminal length fits in the comparison torus.
In both cases $Y=\Im m\asymp h(E)$, $|m|\lesssim h(E)$ and the scaled
field differs from $m/Y$ by $o(1)$ in supremum norm. Multiplying the
field by $Y$ as in \eqref{intro:units} gives \eqref{win:short}.

\paragraph{Comparison with a constant imaginary part.}
Set $\tau=t w_E$, $U=(H_N-E-i\tau)^{-1}$ and $q_x=\Im U_{xx}$.
Using $U-F=U(i\tau\Id-(t/M)[f])F$ and the Ward identities for
both inverses gives, on \eqref{win:short},
\[
 |q_x-\Im f_x|
 \le \big(\tau+(t/M)\|f\|_\infty\big)
       \sqrt{\frac{q_x}{\tau}}\,
       \sqrt{\frac{\Im f_x}{(t/M)\min_z\Im f_z}}
 \le C\sqrt{q_xh(E)}.
\]
Dividing by $h(E)$ and solving the two quadratic inequalities in
$\sqrt{q_x/h(E)}$ yields $c_1h(E)\le q_x\le C_1h(E)$ for all $x$,
again with constants independent of $t$.

The upper estimate passes to expectation by averaging over the
comparison torus first. For $X=N^{-2}\sum_x q_x$, changing one
diagonal entry changes $X$ by at most $2/(N^2\tau)$. Indeed rank-one
interlacing bounds the change of the eigenvalue counting function by
one, and the kernel $u\mapsto\tau/((u-E)^2+\tau^2)$ has total variation
$2/\tau$. The bounded differences variance bound gives
\[
 \Var X\le \frac{C}{N^2\tau^2}=o(1).
\]
The event $\mathcal A=\{X\le C_1h(E)\}$ has probability $1-o(1)$.
By translation invariance and Cauchy--Schwarz,
\[
 \E q_o=\E X\le C_1h(E)+\sqrt{\Var X/\Pr(\mathcal A)}
            = C_1h(E)+o(1).
\]

Write $\mathcal Q_t=\Im\langle\delta_o,(H-E-i t w_E)^{-1}\delta_o\rangle$
for the corresponding quantity on the host. Couple the two potentials
on a common square of side $\lfloor N/2\rfloor$ centered at $o$.
Conjugating by $\exp(c\tau\min\{d_{\rm g}(o,\cdot),N\})$ changes
the hopping by at most $\tau/2$ in operator norm for small absolute
$c>0$. Thus the resolvent entries from $o$ to the boundary are
$O(\tau^{-1}e^{-c'\tau N})$, also for the restriction to this square.
Cutting its $O(N)$ boundary bonds in each operator and using the
resolvent identity gives
\[
 |\mathcal Q_t-q_o|\le CN\tau^{-2}e^{-c'\tau N}=o(1).
\]
Consequently $\E\mathcal Q_1\le C_2 h(E)$, and for each fixed $t$
we have $c_2h(E)\le\mathcal Q_t\le C_2h(E)$ with probability $1-o(1)$.

\paragraph{The two widths.}
Inside $I_E$ the kernel at width $w_E$ is at least
$((1+a^2)w_E)^{-1}$. Outside $I_E$ the kernel at $t w_E$ is at
most $t(1+a^{-2})$ times the one at $w_E$. Hence
\[
 t w_E\big(\mathcal Q_t-t(1+a^{-2})\mathcal Q_1\big)
 \le\mu_{oo}(I_E)\le (1+a^2)w_E\mathcal Q_1 .
\]
Choose $t$ so small that $t(1+a^{-2})C_2\le c_2/2$. The two
estimates $\mathcal Q_t\ge c_2 h(E)$ and $\mathcal Q_1\le C_2 h(E)$
hold together for the same host with probability $1-o(1)$ by a
union bound. On this intersection the mass is at least
$t c_2w_E h(E)/2$, and elsewhere it is nonnegative. Taking expectations
proves \eqref{win:den}.

\subsection{A periodic row at the physical variance}\label{win:row}

We use Proposition~\ref{prop:sharp}
on a square whose side is fixed by the center $E$. In \eqref{sharp:volumes}--\eqref{sharp:reserve} take
\[
 P=bK_E,\qquad L=L_*,\qquad V=L^2,\qquad
 \zeta=\eta_f=V^{-3/4},\qquad \gamma=\mathfrak m^{-1}=M^{-1}+\zeta .
\]
Thus $p=1+\log V=128P+O(\log M)$.
Choose $b>0$ small enough for the preparation and the continuation
below, with $64b<B/2$ so that $L\le l$ on the torus. For each fixed
test energy $u\in I_E$ the quantities $Y=\Im m$ and
$K=\mathfrak m/Y$ are evaluated at $u$. We have $Y\asymp h(E)$
and $K\asymp K_E$ by \eqref{win:scales} and the free estimates.
In particular $p/K\lesssim b$ for large $M$.

\paragraph{A reserve for restriction.}
Use \eqref{intro:units} at energy $u$. In the translated clock
$t=s-\log Y$ the native matrix and the scaled remaining variance are
\[
 H_t^0=Y\big(A+[B(\gamma(1-e^{-s}))]-u\Id\big),\qquad
 \beta_t=Y^2\gamma e^{-s}=K^{-1}e^{-t}.
\]
The independent real diagonal increments have variance rate $\beta_t$.
We stop when the remaining variance in physical units is
$\zeta=V^{-3/4}$, i.e., at
\begin{equation}\label{win:stop}
 S=\tfrac34\log V-\log(Y\mathfrak m),\qquad
 \beta_S=Y^2\zeta,\qquad
 \ell=\sqrt{K/\beta_S}=V^{3/8+o(1)}=o(L).
\end{equation}
The diagonal entries at this time have variance
$\gamma-\zeta=M^{-1}$ in physical units, and the row length
$\ell$ leaves room for restriction to the square.

Except on an event of probability at most $V^{-60}$,
Proposition~\ref{prop:sharp} supplies the native matrix at $j=o(p)$
with the entrance data of Section~\ref{sc-A17-2} and independent
future increments. In particular the empirical tolerance can be chosen
sufficiently small and both orientations in \eqref{eq-A17-17-633}
are available. Apply the \hyperref[flow:continue]{continuation theorem}
conditionally with inverse variance parameter $K$, low moments
$J_0,J_{60}$, failure power $60$ and a sufficiently large fixed order
$k\ge10$. One may use any fixed regular energy label $u_0$ by taking
the real symmetric matrix $H_t^0+u_0\Id$ at energy $u_0$. The times
obey $\log K\ll j<S<p$, $j=o(S)$ and the length condition in
\eqref{win:stop}.
The bound \eqref{eq-A17-17-634} at $S$ gives, for $y_x=\Im\nu_x$,
\[
 \log\max_x(2+|\nu_x|+y_x^{-1})
 \lesssim 1+j+\sqrt{(1+S)p/K}+(1+S)/\sqrt K=o(p).
\]
With $G=(H_S^0-\beta_S[\nu])^{-1}$, $\nu=\diag G$,
$\rho_{xz}=d_{\rm g}(x,z)/\ell$ on the periodic square, the moment
estimate reads
\[
 J_{2k}=\max_x\frac{\beta_S K}{y_x^2}
                  \sum_z\rho_{xz}^{4k}|G_{xz}|^4\le C_k.
\]
Indeed the row weights are $c_z=\beta_S y_z^2/K$ and
$D_{xz}=K|G_{xz}|^2/(y_xy_z)$. The two distance conventions change
the moment by at most a fixed factor.

Write $H_{\rm per}$ for the unscaled matrix at observation, and put
$F=YG$, $f=Y\nu$, $z_x=\Im f_x$. Since $\beta_S=Y^2\zeta$,
we have proved, except on an event of probability at most $2V^{-60}$,
that there is a field satisfying
\begin{equation}\label{win:physical}
 \begin{gathered}
 F=(H_{\rm per}-u-\zeta[f])^{-1},\qquad f=\diag F,\qquad
 z_x>0,\qquad |f_x|+z_x^{-1}\le V^{1/100},\\
 \sum_y\rho_{xy}^{4k}|F_{xy}|^4\le C_k z_x^2/(K\zeta)
 \qquad\text{for every }x .
 \end{gathered}
\end{equation}
Existence in \eqref{win:physical} is a closed condition on the
diagonal potential. The fields range over a compact set, and the
imaginary diagonal in the inverse is bounded away from zero.

By the choice of $\gamma$ this is a test on the physical
periodic potential itself.

\subsection{States with small radius}\label{win:small}

\paragraph{Removing the boundary.}
Periodize a square of side $L$ centered
at each host site $x$, using the same offsets for all $x$. Its site potentials
are independent with variance $M^{-1}$. Fix a deterministic $\zeta$-net of $I_E$
contained in $I_E$ of size $O_a(V^{3/4})$. Put $x\in\cB$ if
\eqref{win:physical} fails on its square for any net point. This
defines a measurable translation-covariant set, and
\begin{equation}\label{win:bad}
 \Pr(x\in\cB)\le V^{-28}.
\end{equation}
Only the estimates in the physical marginal law enter this union
bound. The evolutions at the different energies need no joint coupling.

Apply the restriction argument of Section~\ref{sec:projection}
to the singleton $\{v\}$, substituting
$(F,f,\zeta,\ell)$ for $(G,\nu,\beta_f,\ell_f)$ in \eqref{pr:row}.
The row norm is at most $V^{1/100}/\sqrt\zeta$. To check the
boundary term with the new moment normalization, let $\partial$
be the inner boundary. It has $O(L)$ points at periodic distance
at least $L/4$ from $x$, so \eqref{win:physical} gives
\[
 \sum_{y\in\partial}|F_{xy}|^2
 \le C_k L^{1/2}V^{1/100}(K\zeta)^{-1/2}(4\ell/L)^{2k}
 \le V^{5/8+1/100-k/4+o(1)}=o(\zeta).
\]
The same restriction identity therefore gives, for every unit
eigenvector at $v\in I_E$ and $x\notin\cB$,
\begin{equation}\label{win:atom}
 |\psi_v(x)|^2
 \le\zeta\big((1+V^{1/100})V^{1/100}+o(1)\big)^2
 \le V^{-2/3}.
\end{equation}
Choose $c_-$ small enough that $c_-K_v\le P$ on $I_E$ by
\eqref{win:scales}. The mass on good sites in any closed ball of
radius $e^P$ is at most $C e^{2P}V^{-2/3}=o(1)$.

\paragraph{Counting by translation.}
For every state counted by the small-radius test,
the witnessing ball has mass at least $1/2$, so
$\sum_{y\in\cB}m_v(y)\ge1/3$. In both geometries, by Tonelli's
theorem and translation invariance,
\begin{align}
 \mathcal N_s
 &\le 3\sum_y\E\one_{\{y\in\cB\}}\sum_{v\in I_E}m_v(o)m_v(y)
   \notag\\
 &=3\E\one_{\{o\in\cB\}}\sum_{v\in I_E}m_v(o)\sum_y m_v(y)
 \le 3\Pr(o\in\cB)\le e^{-c_s K_E}
 \label{win:smallmass}
\end{align}
for some $c_s>0$. The penultimate inequality uses Bessel's inequality
at the origin. In particular the choice of a different ball for each
state entails no union over centers.

\subsection{States with large radius and the two normalizations}
\label{win:large}

Let $C_{\rm v}$ denote the constant in the exponent of the length
in \eqref{bulk:variation}. By \eqref{win:scales}, for
$R=\exp(C_{\rm v}A_0K_E)$,
\[
 \E|\mu_{yo}|(I_E)
 \le C\sqrt M\int_{I_E}\exp\!\left(-c\,d(o,y)e^{-C_{\rm v}K_v}\right)\,dv
 \le C\sqrt M\,|I_E|\,e^{-c d(o,y)/R}.
\]
Choose $C_+$ so that $C_+/A_0>C_{\rm v}A_0+1$ and set
$X=\exp(C_+K_E/A_0)$. A state with $r_v>e^{C_+K_v}$ has more than
half its mass outside the closed ball of radius $X$ about $o$.
Since $m_v(o)m_v(y)=|P_v(y,o)|^2\le |P_v(y,o)|$, we obtain
\begin{equation}
 \mathcal N_>
 \le 2\sum_{d(o,y)>X}\E|\mu_{yo}|(I_E)
 \le C\sqrt M\,|I_E|\,R^2 e^{-cX/(2R)}
 \le \exp\!\big(-e^{c_\ell K_E}\big)
 \label{win:largemass}
\end{equation}
for some $c_\ell>0$. Indeed at most $8j$ sites have max distance
$j\ge1$ in either geometry, and $\sum_{j\ge1}j e^{-cj/(2R)}\le CR^2$.
The last inequality uses $X/R\ge e^{K_E}$.

By \eqref{win:den}, division of \eqref{win:smallmass} and
\eqref{win:largemass} by $\mathcal N$ costs at most $C_a M$.
This proves the asserted bounds on the ratios of expected masses,
with a decrease of the positive constants in the decay rates.

On a torus we also have $\E n=l^2\mathcal N$. Changing one potential
changes $n$ by at most two, by interlacing at the two endpoints of
$I_E$. The bounded differences inequality and \eqref{win:den} give
\[
 \Pr\big(n<\tfrac12\E n\big)
 \le \exp\!\left(-c\,\frac{(\E n)^2}{l^2}\right)
 \le \exp\!\left(-c_a\,\frac{l^2 h(E)^4}{M^2}\right)
 \le \exp\!\big(-e^{B K_E}\big).
\]
The last step uses $l\ge e^{B K_E}$ and $\log M=o(K_E)$.
For $n_*$ equal to either $n_s$ or $n_>$, splitting on this event
yields
\[
 \E\frac{n_*}{n\vee1}
 \le 2\frac{\E n_*}{\E n}+\Pr\big(n<\tfrac12\E n\big).
\]
Choosing a common $c>0$ sufficiently small, including
$c\le c_-$ in the small-radius test, we conclude that
\[
 \frac{\E n_s}{\E n}+\E\frac{n_s}{n\vee1}\le e^{-cK_E},
 \qquad
 \frac{\E n_>}{\E n}+\E\frac{n_>}{n\vee1}
 \le \exp\!\big(-e^{cK_E}\big).
\]
On the plane the corresponding conclusions are
$\mathcal N_s/\mathcal N\le e^{-cK_E}$ and
$\mathcal N_>/\mathcal N\le\exp(-e^{cK_E})$.
This completes the proof of Theorem~\ref{thm:bulk}.
\hfill$\square$

\clearpage
\begingroup\small\setlength{\parskip}{1pt}

\endgroup
\end{document}